\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[hmargin=34.5mm,top=28mm,bottom=26mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{pxfonts}

\DeclareMathAlphabet{\mathcal}{OMS}{cmsy}{m}{n}
\AtBeginDocument{\medmuskip=4mu plus 2mu minus 1.5mu
  \thickmuskip=5mu plus 4mu minus 1mu}
\usepackage{microtype,booktabs,xcolor,mathrsfs}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\usepackage[hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
hidelinks,pdfauthor={Roy van Rijn}]{hyperref}
\definecolor{ink}{gray}{0}
\definecolor{copper}{gray}{.34}

\IfFileExists{T1Raleway-LF.fd}{\pdfmapfile{=Raleway.map}}{%
  \AtBeginDocument{\let\raleway\fallbackhead}}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5> rsfs5 <6.5-8> rsfs7 <8-> rsfs10}{}
\definecolor{accent}{HTML}{6C342A}
\newtheoremstyle{book}{10pt plus 2pt minus 1pt}{9pt plus 2pt minus 1pt}{\itshape}{}{\normalfont\scshape}{.}{.66em}{\textcolor{accent}{\thmname{#1}\thmnumber{ #2}}\thmnote{ {\normalfont(#3)}}}
\theoremstyle{book}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{corollary*}{Corollary}
\newtheorem*{lemma*}{Lemma}
\newcommand{\mainletter}{A}
\newtheorem*{theorem*}{Theorem \mainletter}
\DeclareFontFamily{U}{wncyr}{}
\DeclareFontShape{U}{wncyr}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{shaLetters}{U}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{shaLetters}{"58}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cO}{\mathcal O}
\newcommand{\cW}{\mathcal W}
\newcommand{\m}{\mathfrak m}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\subtitle}[1]{\def\papersubtitle{#1}}
\newcommand{\runningtitle}[1]{\def\papermark{#1}}
\makeatletter
\newcommand{\classicface}{\normalfont}
\newcommand{\raleway}[2][m]{\normalfont\fontfamily{Raleway-LF}\fontseries{#1}\fontsize{#2}{11}\selectfont}
\newcommand{\caps}[2][95]{\textls[#1]{\MakeUppercase{#2}}}
\newcommand{\Folio}{\classicface\fontsize{9}{11}\selectfont\thepage}
\def\ps@papers{%
  \def\@oddhead{\raleway{7.8}%
    \ifodd\c@page
      \hfil\caps[112]{\papermark}\hfil\llap{\Folio}%
    \else
      \rlap{\Folio}\hfil\caps[130]{\@author}\hfil
    \fi}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\newcommand{\volumeheading}[2][]{%
  \def\volumeinfo{\caps[120]{Volume #2}%
    \ifstrempty{#1}{}{\kern5.5pt\raisebox{.15pt}{\normalfont\fontsize{7.9}{9}\selectfont\textperiodcentered}%
      \kern5.5pt\caps[120]{Paper #1}}}}
\newcommand{\openerline}[1]{\hbox to\linewidth{\hfil\smash{#1}\hfil}}
\newcommand{\displaytitle}[1]{{\raleway[l]{14.15}\caps[93]{#1}}}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \vspace*{1pt}%
  {\centering
   \vbox{\offinterlineskip
     \kern10.378pt
     \ifdefined\volumeinfo
       \kern-14.6pt\openerline{\raleway{7.8}\volumeinfo}\kern14.6pt
     \fi
     \openerline{\color[gray]{.265}\raleway{7.95}\caps[116]{Hecke Algebras and Arithmetic at 2}}%
     \ifdefined\papersubtitle
       \kern26.8pt\openerline{\displaytitle{\@title}}%
       \kern19.3pt\openerline{\classicface\itshape\fontsize{10.95}{13.5}\selectfont\papersubtitle}%
       \kern23.65pt
     \else
       \vbox to 64pt{\vfil\centering\raleway[l]{14.15}%
         \baselineskip=19.7pt\lineskiplimit=0pt\caps[93]{\@title}\par\vfil}%
       \kern5.75pt
     \fi
     \openerline{\raleway{8.3}\caps[132]{\@author}}}\par
   \vspace{3pt}\rule{26pt}{.40pt}\par}
  \vspace{16pt}}
\renewenvironment{abstract}
  {\small\list{}{\leftmargin=1em\rightmargin=\leftmargin
     \topsep=0pt\partopsep=0pt\parsep=0pt}%
   \item\relax\textsc{Abstract.}\enspace\ignorespaces}
  {\endlist}
\newenvironment{readingguide}
  {\medskip\small\leftskip=1em\rightskip=1em\noindent\emph{Reading guide.}\space\ignorespaces}
  {\par\clearpage}

\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.4ex plus -.5ex minus -.2ex}{1.6ex plus .1ex}%
  {\centering\classicface\fontsize{12}{16}\selectfont\scshape}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.85ex plus -.4ex minus -.2ex}{1.1ex}%
  {\classicface\fontsize{10.95}{13.5}\selectfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex plus -.5ex minus -.2ex}{.8ex plus .2ex}%
  {\normalfont\normalsize\itshape}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.8ex plus .4ex minus .2ex}{-.65em}%
  {\normalfont\normalsize\itshape}}
\renewcommand{\l@section}[2]{%
  \par\begingroup\leftskip=2.9em\rightskip=1.8em\parfillskip=-\rightskip
  \parindent=0pt\interlinepenalty\@M
  \def\numberline##1{\llap{\makebox[2.9em][l]{##1}}}%
  \leavevmode #1\nobreak\hfil\nobreak\hb@xt@1.8em{\hfil #2}\par\endgroup}
\renewcommand{\tableofcontents}{%
  \par\addvspace{19pt}\centerline{\classicface\scshape Contents}\nobreak\vspace{10pt}
  \noindent\hspace*{1em}\begin{minipage}{\dimexpr\linewidth-2em\relax}
    \small\setlength{\parskip}{2.7pt}\csuse{booktoc@\bookid}%
  \end{minipage}\par\vspace{14pt}%
  \noindent\hspace*{1em}\textcolor[gray]{.56}{\rule{\dimexpr\linewidth-2em\relax}{.34pt}}\par\vspace{2pt}}
\AtBeginDocument{%
  \let\baseNormal\normalsize
  \renewcommand{\normalsize}{\baseNormal\fontsize{10.62}{13.5}\selectfont}%
  \normalsize}
\makeatother
\usepackage{etoolbox}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\proofend}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\stage}[2]{\par\Needspace{5\baselineskip}\medskip
  \phantomsection\label{#2}\noindent\textbf{#1}\par\nobreak\smallskip\noindent}
\newcommand{\booklink}[2]{\hyperref[#1]{#2} (p.~\pageref{#1})}
\newcommand{\supplements}{%
  \renewcommand{\thesection}{P\arabic{section}}%
  \renewcommand{\theHsection}{supp.\arabic{section}}%
  \renewcommand{\thesubsection}{\thesection.\alph{subsection}}}

\usepackage{bookmark,zref-abspage}
\hypersetup{pdftitle={Hecke Algebras and Arithmetic at 2},bookmarksdepth=1}
\title{Hecke Algebras and Arithmetic at 2}
\author{Roy van Rijn}
\date{}

\makeatletter
\newcommand{\booktocline}[2]{\csgappto{booktoc@#1}{#2}}
\let\regularaddtocontents\addtocontents
\renewcommand{\addtocontents}[2]{%
  \ifstrequal{#1}{toc}{%
    \protected@write\@auxout
        {\let\label\@gobble\let\index\@gobble\let\glossary\@gobble
         \let\protected@file@percent\@empty}%
        {\string\booktocline{\bookid}{#2}}%
  }{\regularaddtocontents{#1}{#2}}}
\newcommand{\booktarget}[1]{%
  \phantomsection\label{book:#1}\zref@labelbyprops{book:#1}{abspage}}
\newcommand{\bookpage}[1]{\zref@extractdefault{book:#1}{abspage}{1}}
\newcommand{\bookstart}[3]{%
  \normalsize 
  \def\bookid{#1}\setcounter{page}{1}%
  \setcounter{section}{0}\setcounter{equation}{0}\setcounter{theorem}{0}%
  \setcounter{conjecture}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{footnote}{0}%
  \renewcommand{\thesection}{\arabic{section}}%
  \ifnum#2=1\relax
    \def\toclevel@section{2}\def\toclevel@subsection{3}\bookmarksetup{depth=2}%
  \fi
  \booktarget{#1}\pdfbookmark[#2]{#3}{book.#1}}
\makeatother
\newcommand{\xref}[2]{\mbox{\hyperref[#2]{\textup{#1.\ref*{#2}}}}}

\newcommand{\coverline}[4]{%
  {\raleway[#1]{#2}\caps[#3]{#4}\par}}
\newcommand{\cmface}{\normalfont\fontfamily{cmr}\selectfont}
\newcommand{\smallhead}[1]{{\centering\cmface\large\scshape #1\par}}
\newcommand{\entry}[4]{%
  \noindent\hyperref[book:#1]{\makebox[\linewidth][l]{%
    \makebox[2.5em][l]{\cmface #2}\textsc{#3}\enspace\hfill\enspace
    \ifvolumeone\number\numexpr\bookpage{#1}-\bookpage{I}+1\relax
    \else\bookpage{#1}\fi}}\par
  \ifvolumeone\else\smallskip\fi
  \ifstrempty{#4}{}{%
    \vspace{2pt}{\small\itshape\noindent\hspace*{2.72em}#4\par}%
    \ifvolumeone\vspace{16pt}\else\vspace{11pt}\fi}}
\newif\ifvolumeone
\begin{document}

\newgeometry{margin=30mm}
\begingroup
\setlength{\parindent}{0pt}
\thispagestyle{empty}

\vspace*{6pt}
{\centering
  \coverline{m}{7.8}{132}{In five volumes}
  \vspace{18pt}
  \coverline{l}{16.2}{100}{Hecke Algebras and}
  \vspace{10pt}
  \coverline{l}{16.2}{100}{Arithmetic at 2}
  \vspace{8pt}{\small\itshape An investigation into integral structure, arithmetic reconstruction and its limits\par}\vspace{13pt}
  \coverline{m}{8.3}{132}{Roy van Rijn}
  \vspace{3pt}\rule{26pt}{.40pt}\par}
\vspace{26pt}
\smallhead{Contents}
\vspace{15pt}
\entry{introduction}{}{General introduction}{}
\entry{I}{I}{Reconstruction and Structure}{How can arithmetic information reconstruct a Hecke algebra?}
\entry{II}{II}{Integral Geometry and Modular Quotients}{How does integral structure manifest itself geometrically?}
\entry{III}{III}{Selmer Groups, Congruences and Rational Points}{What can we recover about rational points and ranks?}
\entry{IV}{IV}{Randomness and Extremes in Arithmetic Families}{What laws govern arithmetic configurations as they grow?}
\entry{V}{V}{Tate--Shafarevich Groups and the Limits of Reconstruction}{How much arithmetic can remain hidden from every rational component?}
\entry{epilogue}{}{Epilogue. Returning to 431}{}
\entry{computations-index}{}{Computational index}{}
\vspace{19pt}
{\centering\rule{4em}{.35pt}\par}
\vspace{18pt}
{\centering\cmface\large\scshape Two curves at 431\par}
\begin{quotation}
\noindent
The two curves have the same point counts modulo two at good odd
primes. Do the same points of order two reduce to the identity?
The opening calculation follows both curves. The epilogue returns
to the second, over every finite subfield of a single tower.
\end{quotation}
\vfill
{\centering\footnotesize\itshape
Page numbers here refer to this copy. Each text retains its own pagination.\par}

\clearpage
\endgroup
\restoregeometry


\begingroup
\title{General introduction}
\subtitle{An investigation into integral structure, arithmetic reconstruction and its limits}
\runningtitle{General introduction}
\author{Roy van Rijn}
\date{}
\newcommand{\leaf}[2]{\clearpage\phantomsection
  \pdfbookmark[1]{#2}{route\thepage}
  \begin{center}{\raleway{8.3}\caps[120]{#1}\par}\vspace{8pt}
  {\classicface\large\scshape #2\par}\vspace{6pt}
  \rule{26pt}{.4pt}\end{center}\smallskip\noindent}
\bookstart{introduction}{0}{General introduction}
\maketitle
\noindent
At every odd prime of good reduction the two curves
\[
  \begin{aligned}
 E_0\colon\quad &y^2+xy=x^3-1,\\
 E_1\colon\quad &y^2+xy+y=x^3-x^2-9x-8
  \end{aligned}
\]
have point counts of the same parity. Both have conductor \(431\).
We can say more. There is a Galois-equivariant identification of
their points of order two. On each curve exactly one of the three
nonzero points reduces to the identity at two. Does the identification
match those two points?

Both curves have trace \(-1\) at two. All three nonzero points on
each curve are defined over \(\Q_2\), so even the full local action
on the two-torsion agrees. Yet the identification sends the point
reducing to the identity on \(E_0\) to a point with nonzero reduction
on \(E_1\).

This difference can be read in three places. In the first volume
we find the missing information in an integral Hecke algebra.
In the second we add two points inside a modular Jacobian and
test a differential. In the third we compare the two local lines
with a global one. Only the first curve admits a nonzero class
in its two-Selmer group.

The last two volumes take up a question suggested by the second
curve. When a class fails to exist over the rationals, what else
does that rule out? We first vary the twist, keeping track of
which classes lift together. Then we let several quadratic
extensions act at once. We end with \(E_1\) itself, in a tower
where every rational character twist has trivial two-Selmer group.

\begin{quotation}\itshape
How much arithmetic information survives when we decompose an
integral object into its rational components?
\end{quotation}
\noindent
This introduction gives examples and routes through the proofs.
Roman numerals refer to volumes. The three papers of Volume I
are I.1, I.2 and I.3. The sections headed P contain supplementary
arguments.

\leaf{I.1}{Reconstructing a multiplication table}
Let \(\mathcal T\) be the completed integral Hecke order on the
block of the two curves, and set \(A=\mathcal T/2\mathcal T\).
There are four geometric eigenforms in the block. The two
remaining ones are conjugate over \(\Q_2\). Reduction of each
system of eigenvalues gives the same system. The simultaneous
reduction has dimension four. We want its multiplication.

\paragraph{How to obtain a lower bound.}
For a sign operator \(W\) put \(u=1+W\) in the reduction.
Then \(u^2=0\). There is a difference between knowing that
relation and knowing how many independent vectors lie in the
image of \(u\). The action of the involution on the modular
curve supplies the latter information. It can force products
to survive even when they are invisible at all the eigenpoints.

\paragraph{How to obtain an upper bound.}
Keep the sign and the unramified ordinary unit in the local
Galois problem. The equations for the matrices restrict the
products of their entries. In the comparison theorem the two
bounds meet by testing the last possible classes of a finite
local algebra. Every nonzero ideal in such an algebra meets
the socle, the subspace killed by the maximal ideal. Hence a
surjection injective on the socle is an isomorphism.

\paragraph{The prime formula.}
Take the ordinary weight-two block of the binary \(S_3\) system
of a cubic field of negative prime discriminant \(-N\), with odd
class number and complete splitting at two. Measure the marked
depth \(r\) with \(U_N=1\), as in Theorem~\xref{I.1}{th:primenormal}.
On restoring the sign the answer is
\[
  A\simeq \F_2[u,x,z]/(u^2,ux^{r-1},x^r,uz,xz,z^2).
\]
Here \(x\) is a good-trace parameter and \(z\) accounts for
the ordinary unit beyond the trace algebra. The basis contains
\(r\) powers starting with \(1\), then \(r-1\) multiples of \(u\),
then \(z\). Three endpoints span the socle.
\[
 \begin{array}{c|ccc}
 N&431&2351&5791\\ \hline
 r&2&3&4\\
 \dim A&4&6&8
 \end{array}
\]
At \(431\) all products in the radical vanish. The ordinary unit
is still needed to account for its third direction.

\leaf{I.1 and I.3}{How many generators?}
At \(431\) we needed three generators. One can try to count them
without calculating any products. Let \(K_3\) be a cubic field of
odd squarefree discriminant \(\pm N\) in which 2 splits completely.
Its Selmer group consists of square classes with even valuations at
every finite place. The number \(\omega(N)\) counts the primes dividing \(N\).
The dimension on the left below is the minimum number of algebra
generators for the ordinary block. We predict
\[
 \boxed{\dim_{\F_2}\m/\m^2
       =\omega(N)+\dim_{\F_2}\operatorname{Sel}_2(K_3).}
\]
The right side is a proved upper bound. Equality is
Conjecture~\xref{I.1}{conj:cubic-cotangent}. The count starts with
the cubic units, the 2-torsion in the cubic class group and the
primes dividing \(N\). The discriminant removes one direction
from the odd traces. The operator \(T_2\) can restore at most one.

For discriminant \(-p\), \(p\) prime, the target is \(3+h\) where
\(h=\dim_{\F_2}\operatorname{Cl}(K_3)[2]\). Here are cases of equality.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
Hypothesis & Generators & Proof\\\midrule
Odd class number & 3 & \xref{I.1}{th:primenormal}\\
Class number twice an odd number & 4 & \xref{I.3}{th:twice-odd}\\
\(h=1\), transverse dyadic columns & 4 & \xref{I.3}{th:transverse}\\
\(h=1\), aligned columns with the extra bit & 4 & \xref{I.3}{th:aligned}\\
\bottomrule
\end{tabular}
\end{center}
For \(h=1\) there is just one possible loss. The trace algebra
has three generators, but the sign \(1+U_p\) might lie in the
square of the full radical. In one remaining aligned case equality
holds precisely when the number of local maps from the integral
order to \(\Z/4\) differs from eight (Theorem~\xref{I.3}{th:modfour}).
The general question stays open.

The two real cubics of discriminants \(4481\) and \(11321\)
each give four generators (Theorem~\xref{I.1}{th:real}). Even their
radical layers agree. Their products will distinguish them.

At negative composite discriminant the even twists grade the block.
The even part
controls both the generator count and the maximum length detected
by a multiplication pairing. For the latter one must distinguish the
ground field from its algebraic closure (Theorem~\xref{I.1}{th:ci-length}).
The elementary case gives equality in the generator count under
the unit hypothesis of Theorem~\xref{I.1}{th:elementary}.

All 153 stored tables agree with the predicted generator counts
when compared by level (Section~\xref{I.3}{sec:slices}). Among the 66
with four generators, 51 attain the socle bound on the length of
a Gorenstein quotient. Thus even a correct generator count leaves
a question about multiplication.

\leaf{I.2 and I.3}{How far do the data determine the answer?}
The first change of level already raises a question about the
order of operations. We can select the forms new at an added
prime, or we can reduce the integral lattice. A form from the
old level and a newform can have the same residual system.
A rational projector separating them can have a denominator
divisible by two.

Paper I.2 describes the simultaneous old and new equations and
compares their integral quotients. The calculation of saturation
in Section~\xref{I.2}{sec:saturation} is what lets us impose the
conditions at several primes. The sign calculation survives the
passage to the new lines under the hypotheses of that paper.
The scalar-prime situation used for the geometry below has its
own local calculation. A single formula for all added primes
would miss that distinction.

\paragraph{Keeping the field fixed.}
At \(354871=11\cdot32261\) the class group of the imaginary
quadratic field is cyclic of order \(476\). Its characters of
order \(17\) have a common kernel. Squaring has two orbits on
these characters. Thus the splitting field alone does not say
which orbit we used.

Theorem~\xref{I.3}{th:orbit17} distinguishes the two answers by
multiplication. Write \(t\) for the residual value of \(T_7\).
The dimensions below are over \(\F_{16}\).
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Polynomial of \(t\)&Length&Socle dimension&
 \(\dim\m^2/\m^3\)\\\midrule
\(T^4+T+1\)&16&3&5\\
\(T^4+T^3+T^2+T+1\)&16&3&4\\\bottomrule
\end{tabular}
\end{center}
The last column counts products modulo terms of degree at least
three. The two algebras cannot be isomorphic. Even adding length
and type to the splitting field would have left the question open.

The examples point in two directions. One can seek finer arithmetic
data, such as a distinguished place in a class group. One can also
ask what sort of test could distinguish two proposed answers.
The latter question leads beyond the original modular curve.

\leaf{I.3}{A discrepancy invisible at every valuation precision}
Restrict the residual representation at \(431\) to the imaginary
quadratic fields of discriminants \(-7\) and \(-31\). There are
now two ordinary units to mark. The classical deformation problem
has an upper bound on the number of relations in a minimal
presentation. The integral Hecke calculation exceeds that bound.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Discriminant&\(-7\)&\(-31\)\\\midrule
Modulus&256&128\\
Relative embedding dimension&7&6\\
Maximum relations on the Galois side&15&14\\
Relations in the full Hecke algebra&16&15\\\bottomrule
\end{tabular}
\end{center}
This obstruction is unconditional for the specified complexes
and marked problems. The count takes place in the integral image.
At \(-31\) an action on cohomology with binary coefficients would
see only fourteen of the eighteen dimensions of the reduction.
See Theorem~\xref{I.3}{th:persist431}.

\paragraph{What remains conditional.}
Theorem~\xref{I.3}{th:bianchi-full} constructs the representation with
the good traces over the full image. Three local tests remain
(Corollary~\xref{I.3}{th:bianchi-local}). The following conclusions
about the marked map assume that they pass.

At \(-31\) the map first fails to be injective modulo \(64\).
Nevertheless, for the integer ring \(\mathcal O\) of any finite
extension of \(\Q_2\), with uniformiser \(\pi\), the map induces
a bijection on points with values in \(\mathcal O/\pi^h\) for
every \(h\). Increasing the ramification does not help. Such tests
see the integral closure of the defining ideal in the ambient
power series ring (Theorem~\xref{I.3}{th:bianchi-valuation-test}).

A finite local ring with several tangent directions can do better.
At \(-31\) a detector of composition length \(32\) exists and
none of smaller length does (Theorem~\xref{I.3}{th:bianchi-minimum-detector}).
At \(-7\) an obstructed lift selects the cyclic alternative.
Again all the truncated valuation tests agree.

This example concerns how we test an integral algebra. The final
volume concerns a different question about character components.
The analogy will be useful. No Bianchi hypothesis enters that argument.

\leaf{II}{Three lattices on the same rational constituents}
At \(431\) send the two points labelled \(P_3\) into the modular
Jacobian by the dual maps of the optimal quotients. The sum of
the two images detects a missing differential. The computation
in II, Chapter 1 and P4 uses the action on halves of the points.
It puts the distinction between the connected lines into the
geometry of a quotient.

Now add \(41\) and \(61\) and impose newness at both primes.
We can compare the optimal quotient \(O\), the embedded dual
\(D\) and a Shimura Jacobian \(H\) of discriminant \(41\cdot61\).
The rational constituents agree on the selected block. Even the
local order, of rank \(288\), is common to the three objects.
The multiplicity of the residual representation in the torsion
killed by the maximal ideal is quite different.
\[
 \begin{array}{c|ccc}
 &D&H&O\\\hline
 \text{multiplicity}&2&8&18
 \end{array}
\]
On the quotient the two raises give \(2,6,18\) in succession.
On the embedded dual the multiplicity remains two. The comparison
between them passes through a polarisation. Its kernel on this
block has binary dimension \(192\) and length \(622\).

\paragraph{How far apart are the lattices?}
A rational Hecke-equivariant isogeny gives one way to measure
the discrepancy. Minimise the contribution of the chosen maximal
ideal to the two-adic valuation of the degree. Direction matters.
Theorem~\xref{II}{th:minima} gives
\[
            O\longrightarrow H:\quad302,\qquad
            H\longrightarrow O:\quad798 .
\]
These are local contributions. The degree of a global isogeny
also has contributions from the other maximal ideals.

For the proof, follow the embedded dual in
Section~\xref{II}{sec:polarisation}, the transfer of lattices in
Section~\xref{II}{sec:jl-transfer} and the component groups in
Section~\xref{II}{sec:components}. The numerical minimisation comes
last. A comparison of rational endomorphism algebras alone would
not determine even the smaller of the two numbers.

\leaf{III}{One local line and one global line}
Return to the common module \(E_0[2]\simeq E_1[2]\). Write
\(W_i\) for the connected line of the \(i\)-th curve. At \(431\)
the strict Selmer dimension is zero. What remains of the descent
is a test against one global line \(D\).
\[
 W_0=\langle P_1\rangle,\qquad W_1=\langle P_2\rangle,\qquad
 D=\langle P_1\rangle.
\]
Indeed a unit of the cubic field has residues \(5,7,3\) modulo
eight. The two entries congruent to three modulo four give the
vector \((0,1,1)\) of \(P_1\). Theorem~\xref{III}{th:selmerline} yields
\[
   \dim_{\F_2}\Sel_2(E_i/\Q)=\mathbf1_{\{D=W_i\}} .
\]
This is the promised distinction between the curves. It explains
a difference of Selmer dimensions without first finding a rational
point on either curve.

\paragraph{What can be recovered in the opposite direction?}
A congruence identifies torsion modules up to a certain precision.
At a place where the Kummer conditions match, that identification
also carries the local Selmer condition. Volume III asks how much
of the congruence can be reconstructed when we retain statistics
of the two Selmer groups on common twists.

The information retained matters. Knowing an order, knowing
the position of a subgroup in a common space and knowing the
images of chosen generators constitute three different experiments.
Section~\xref{III}{sec:inverse-selmer} specifies the observations in each
reconstruction statement. It also gives examples in which a loss
of the markings makes a product invisible.

\paragraph{Seeing a class on the other factor.}
At \(13361=431\cdot31\), rational points and congruences yield
a different measurement of the same precision. On the specified
positive-density stratum a generator on one factor gives a visible
class of exact order \(32\) on the other. The construction works
in both directions. The order assertion and the passage to the
primitive modular Jacobian are separate steps. See
Theorems~\xref{III}{th:visibleorder} and~\xref{III}{th:visjac}.

\leaf{III}{Two-Selmer ranks detect four-torsion}
How much can we recover from the dimensions alone? Take two elliptic
curves \(E,A\) over a number field \(K\). Twist both by the same
\(d\in K^\times/K^{\times2}\) and write
\(s_E(d)=\dim_{\F_2}\operatorname{Sel}_2(E^d/K)\).
We need only know whether the two numbers stay a bounded distance
apart as \(d\) varies.

\paragraph{Theorem~\xref{III}{th:splitnear}.}
Suppose \(\Gal(K(E[2])/K)=S_3\). Then
\[
 \boxed{\quad\sup_d |s_E(d)-s_A(d)|<\infty
      \quad\Longleftrightarrow\quad E[4]\simeq A[4]
          \ \text{as }G_K\text{-modules}.\quad}
\]
The forward implication is the converse of
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Theorem 7.13} (\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.12})
at \(p=2,\ k=1\) under this image hypothesis.
Their \href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Conjecture 7.15}
(\href{https://arxiv.org/pdf/1203.0620\#page=17}{arXiv 7.14})
asks at \(n=2\) for \(E[2]\simeq A[2]\), which
\href{https://doi.org/10.1090/tran/7563}{Yu, Theorem 2.1}
(\href{https://arxiv.org/pdf/1610.01195\#page=2}{arXiv Theorem 2})
proved without the image hypothesis.
At \(n=4\) the same conjecture asks for \(E[4]\simeq A[4]\).
Bounded kernels and cokernels on \(\operatorname{Sel}_4\) bound the
differences of its two-ranks, and these are the two-Selmer
dimensions up to a uniform error. So the theorem gives
Conjecture 7.15 at \(n=4\) whenever \(E[2]\) has full \(S_3\) image
(Corollary~\xref{III}{cor:fourselmer}). For higher powers of two it
recovers only the four-torsion.

\paragraph{Where does the extra digit enter?}
At a good odd prime where all the two-torsion is rational,
a ramified twist selects one of two local Kummer planes.
To locate a point of order two in that plane we must take a half.
Frobenius acts on this half through the four-torsion.
Changing the unit part of the twist switches the two planes.
It makes the same switch on both curves, so the difference
between their Frobenius actions remains visible.

\paragraph{From one prime to an unbounded gap.}
Suppose the modules agree at two and differ at four. For every
\(m\ge1\) there are infinitely many common twists with
\[
        s_E(d)=2m+O(1),\qquad s_A(d)=O(1).
\]
We can require \(d\) to be a square at any fixed finite set
containing the bad, dyadic and infinite places. The construction
uses \(m\) split primes, each contributing two independent
directions on \(E\), and one more prime to realise the local
choices globally. The bounds are independent of \(m\).
The same construction lets us ask which individual classes
survive (Theorem~\xref{III}{th:keepmarks}).

\paragraph{The two curves at \(431\).}
The gap on the previous page was one. On common twists of
these very curves it is unbounded. Indeed the common two-torsion
has image \(S_3\), so its equivariant identification is unique.
Section~\xref{II}{sec:connected} recovers \(W_i\) from \(E_i[4]\)
as the image of \(P\mapsto(\tau-1)B\), where \(2B=P\) and
\(\tau\) is inertia at two corresponding to \(-1\).
An isomorphism at four would therefore identify \(W_0\) and
\(W_1\). Their distinct positions rule this out.

\leaf{III}{Ranks and the information in a distribution}
At \(5603=431\cdot13\) the coefficient fields of the two
factors have degrees \(108\) and \(87\). These degrees explain
the sizes of the jumps in the rational ranks. Four twists
exhibit all four pairs in the limiting law.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
Twist&First rank&Second rank&Limiting mass of the pair\\\midrule
\(-91\)&0&0&\(1/28\)\\
\(1\)&0&87&\(13/28\)\\
\(5\)&108&0&\(13/28\)\\
\(13\)&108&87&\(1/28\)\\\bottomrule
\end{tabular}
\end{center}
The twists in the first column are individual examples
(Proposition~\xref{III}{th:fivetwists}). The last column comes from
the joint law in order of absolute discriminant. It cannot be
estimated from those four examples.

The arithmetic and analytic conclusions use imported results.
Theorem~\xref{III}{th:individualrank} uses the finiteness preprint
cited there to pass from corank to rank. It applies the split
ordinary converse of Sweeting after pairing twists of complementary
rank. The hypotheses on the ordinary prime enter at this step.

\paragraph{Why the average needs another theorem.}
Exceptional twists of high analytic order could have density
zero and still change a second moment. The uniform tail in
Theorem~\xref{III}{th:ranktail} allows the moment calculation.
In the limiting table the two normalised orders have means
\(1/2\) and joint mean \(1/28\). Their correlation is
\[
                \frac{1/28-1/4}{1/4}=-\frac67 .
\]
With the conductor of the twisted newform as height the answer
is instead \((1-\sqrt{13})/(1+\sqrt{13})\).

The last chapter keeps the Selmer data marked and studies
logarithms of \(L\)-values. A shift to the right of the centre
gives independent Gaussian limits under the stated conditions.
The central result is a transfer from individual laws
(Theorem~\xref{III}{th:logtransfer}). The missing individual lower
tails remain a genuine analytic question.

\leaf{IV}{Growing families of twists}
Write \(A=E_1^{(-17447)}\). On the admissible twists of \(A\)
two fixed classes span a plane. Lifting them from \(2\)-Selmer
to \(4\)-Selmer is tested by a single alternating bit \(B_1\).
If the plane survives, there is a second bit \(B_2\), and then,
on further survival, a third bit \(B_3\).

Choose a squarefree product of \(k\) distinct admissible primes.
Each vector of \(\F_2^k\) specifies a subproduct. We can now ask
for the largest linear space of vectors on which the entire plane
lifts to \(16\)-Selmer at every vertex. The directions are allowed
to share primes. In this formulation we must understand both the
individual tests and their dependence across vertices.

On the first kernel the second test is quadratic. On a space
where it vanishes the third is cubic. Theorem~\xref{IV}{th:overlap-reciprocity}
proves the degree bounds even when multiplying directions
cancels ramified primes. At the heart of the argument are two
auxiliary primes at which one relaxes the local conditions.
Their matrix reads successive bits wherever they are defined.

\paragraph{The threshold.}
Use the two prime populations of Section~\xref{IV}{sec:sixteen}.
Sample uniformly with product at most \(X\) and \(k\to\infty\),
\(k\le C\log\log X\) for fixed \(C>0\). The typical dimension
\(n\) after the first bit is \(k\) with zero first colours and
\(k-1\) with both colours allowed. Put
\[
 d=\left\lfloor\frac{\sqrt{24n+49}-9}{2}\right\rfloor,\qquad
 \mu=\prod_{i\ge1}(1-2^{-i})^{-1}.
\]
Theorem~\xref{IV}{th:sixteen-threshold} gives maximum \(d\) with
probability tending to one if \(d^2+9d+8<6n\). At equality
the number of successful \(d\)-spaces tends to a Poisson variable
of mean \(\mu\). With limiting probability \(e^{-\mu}\) there
is no such space, and the maximum drops by one.

\paragraph{Beyond the third bit.}
At any fixed height \(j\ge3\), the largest surviving dimension
is asymptotic in probability to \((j!n)^{1/(j-1)}\).
The same leading term holds if we ask for \emph{every} admissible
lifting history to occur in a single sample, each on its own
subspace (Theorems~\xref{IV}{th:history-threshold} and~\xref{IV}{th:history-all}).
The law of the history itself retains integer carries
(Theorem~\xref{IV}{th:history-law}).

\paragraph{One more twist.}
In the fixed six-dimensional family of Section~\xref{IV}{sec:twentyninth},
assume (T) and its sampling hypotheses. Suppose \(28\) specified
planes lift to \(32\)-Selmer. The sum of their fifth bits is
asymptotically fair even given the Frobenius observations in any
fixed field. Require any one further plane to lift and a field of
degree \(6\cdot2^{119}\) determines the sum. This degree is sharp.

\paragraph{Choosing a prime after seeing the data.}
On the population with first bit zero, fix primes \(q_1,\ldots,q_s\).
As \(a\) varies over eligible primes outside the list, the bits
\(B_2(aq_i)+B_2(a)\) spell each word with relative density \(2^{-s}\)
by Theorem~\xref{IV}{th:fixed-mark-force}. Searching over \(a\) can thus
produce a perfect run even without persistent bias.

\leaf{III--V}{From dimensions to marked classes}
A dimension tells us how many independent classes survive.
Once we name the classes we can ask which of them pair with
one another, and which come from points.

\paragraph{Prescribing a graph.}
Take an edgeless graph in the construction at \(431\).
Its vertices give independent Selmer classes. Join two vertices
now if their Cassels--Tate pairing is \(1/2\). Given any graph
on these marks, how small can the ambient two-primary group be?
If the binary adjacency matrix on \(n\) vertices has nullity \(d\),
the least order is \(2^{n+d}\) (Corollary~\xref{IV}{cor:marked-minimum}).
For two isolated vertices the minimum is sixteen. Their classes
can be doubles in \((\Z/4)^2\) or independent orthogonal vectors
in \((\Z/2)^4\). Theorem~\xref{IV}{th:marked-completion} gives the
frequency for each ambient group.

\paragraph{Prescribing points.}
Theorem~\xref{III}{th:keepmarks} keeps selected classes on common
twists. Their span can force further classes to survive. Can
we still make precisely the chosen lines come from rational
points? Theorem~\xref{V}{th:marked-kummer} reduces the question
to parity and a linear relation on exterior products. For
sufficiency it uses the low-corank Selmer converse preprint.

Two classes on the plane at \(-17447\) give two binary quartics
\(F,G\) in Section~\xref{V}{sec:twoquartics}. Ask for a rational point on
\[
                        z^2=17447\,t F(x)G(y).
\]
For \(t=1\) the answer is yes. At \(937\) an algebraic Brauer
class obstructs a point despite solubility everywhere locally.
The obstruction is independent of the converse. With the converse,
Theorem~\xref{V}{th:quartic-frequencies} gives failure for \(11/100\)
of locally soluble prime inputs in the limit. Among positive
squarefree inputs prime to \(431\) the corresponding proportion
decays like a constant times \((\log X)^{-5/16}\).

\paragraph{Two different prime questions.}
The surface test uses a fixed extension to read the first
pairing. The next pairing for an individual twisting prime
involves a spin. At field degree \(n\ge8\), for each fixed divisor,
Theorem~\xref{IV}{th:spin-range} saves a power up to primitive
conductor \(R^{2(n-1)/(3n-4)-\eta}\) for small fixed \(\eta>0\)
at norm scale \(R\). Larger conductors outside the specified
factorisation range still stand between this estimate and an
unconditional half-density theorem.

\leaf{IV and V}{Counting vertices and changing the field}
A different statistic counts individual vertices rather than
linear spaces. In the preceding family let \(M\) count the
vertices passing the first two tests, and \(Z_8\) those with
rank zero and exact two-primary group \((\Z/8)^2\).
A vertex counted by \(M\) contributes to \(Z_8\) precisely when
the third bit is one. The origin survives indefinitely and never
contributes.

Theorem~\xref{IV}{th:eight-count} conditions on the first colours,
coarse size ranges and the full quadratic table. On histories of
total probability tending to one, the conditional distribution of
\[
                         \frac{2Z_8-M}{\sqrt M}
\]
approaches the standard normal law. The fraction \(Z_8/2^k\)
tends to \(1/4\) for zero first colours and \(1/8\) for both
colours. Removing the conditioning introduces a discrete shift
of the same order as the Gaussian fluctuation.

\paragraph{Two translates of one cube.}
Fix distinct primes \(a,b\) with first bit zero and draw \(m\)
as above from the same population, omitting \(a,b\). The tables
for \(am\) and \(bm\) have identical quadratic parts. Yet the
limiting frequency of two groups of type \((8,8)\) is \(1/16\)
by Theorem~\xref{IV}{th:two-marks-fixed}. Include \(m\) and \(abm\)
as well. The four second bits sum to \(B_2(ab)+B_2(a)+B_2(b)\).
If this is one, four such groups are impossible. If it is zero,
their limiting frequency is \(1/128\).

\paragraph{Fixing every rational group.}
Set \(T=A^{(19417)}\) and write \(X(B/K)=\Sha(B/K)[2^\infty]\).
Take a totally real multiquadratic field \(F\) of degree \(n=2^r\),
\(r\ge1\). Require that for every character, including the trivial
one, \(T^\chi\) have rational rank zero and
\(X(T^\chi/\Q)\simeq(\Z/4)^2\). The signed traces give
\[
                       \exp X(T/F)\mid 4n .
\]
Theorem~\xref{V}{th:maxsha} attains \(4n\) in infinitely many
fields of each degree. Theorem~\xref{V}{th:sha-multiplicity} counts
the cyclic factors reaching it by a contraction on the span of
the rational Selmer planes. A construction with \(2n\) such
factors makes the planes independent.

The choices of primes are essential. In the restricted family
of three-cycle primes the biquadratic maximum is eight. Allowing
transposition primes raises it to sixteen. The distribution
in Section~\xref{V}{sec:fieldlaw} keeps its own prime population
and conditions on the complete rational lifting histories.

\leaf{V}{The last three questions}
\paragraph{Would all proper subfields suffice?}
Over \(\Q(\sqrt{145})\), adjoining \(\sqrt{1793}\) gives exponent
four, adjoining \(\sqrt{785}\) gives exponent eight. All quadratic
subfields give \((\Z/4)^4\) (Proposition~\xref{V}{prop:explicitfields}).
In degree eight there are seven quadratic fields and seven quartic
fields. One can match the groups \(X(T/K)\) on every proper
subfield, compatibly with actions, pairings, restrictions and
traces, and still obtain either of the following answers upstairs:
\[
       (\Z/4)^{16},\qquad
       (\Z/2)^2\oplus(\Z/4)^{12}\oplus(\Z/8)^2 .
\]
The orders agree. The exponents differ. The auxiliary pairing of
Lemma~\xref{V}{lem:auxpair} distinguishes the two possibilities.
Theorem~\xref{V}{th:properfields} constructs pairs in every degree
\(2^r\) for \(r\ge2\).

\paragraph{Can all the character groups be chosen in advance?}
For \(E_1\) prescribe any doubled finite two-group on each
nontrivial character of a countably generated multiquadratic
tower. Theorem~\xref{V}{th:prescribetower} realises the list.
Over each finite subfield of degree \(n\), signed restriction
identifies the sum of its character groups with \(nX(E_1/F)\).
The same tower supports a fixed torsor for each \(h\ge1\)
whose least detecting Brauer order is \(2^hn\)
(Corollary~\xref{V}{cor:allmultipliers}). Section~\xref{V}{sec:brauer}
also gives a quartic with multiplier four and explicit first fields.

\paragraph{What if every rational group vanishes?}
In another totally real tower every character twist of \(E_1\)
has trivial two-Selmer group. Yet for every finite subfield,
\[
               \exp X(E_1/F)=[F:\Q].
\]
Theorem~\xref{V}{th:pathtower} applies to any elliptic curve over
\(\Q\) with full \(S_3\) image at two and zero two-Selmer.

\medskip\noindent
The next page gives the proof routes through the collection.
\leaf{Reading routes}{Where the arguments meet}
The dependencies are one-way. The three papers of Volume I can
be read in order. Volume II uses I.1 and I.2. Volume III uses
the Hecke calculations and the local geometric comparison.
Volume IV starts from the arithmetic graphs of III. Volume V
draws directly on III and IV. A common example
need not carry the logical weight of a proof.

\paragraph{For the reconstruction method.}
Start with I.1, Sections 1, 4 and 5. Read the sign calculation
in Section 2 for the lower bound and Section 3 for the local
equations. Follow the old and new quotients in I.2. For the first
failure of determination by a splitting field, turn to
Theorem~\xref{I.3}{th:orbit17}. For the limits of valuation tests read
I.3, Appendices D--H, keeping the marked representation hypothesis
in view.

\paragraph{For the two curves.}
Read Section~\xref{I.1}{intro:line}, II, Chapter 1 and P4, then
Theorem~\xref{III}{th:selmerline}. The Selmer dimensions are
one and zero. Theorem~\xref{III}{th:splitnear} explains how large the
gap can become on common twists. To follow the second curve
further, turn to V, Chapter 12. Its proof uses the trace
calculation of V, Chapter 7 and the inverse matrices in
Theorem~\xref{V}{th:pathinverse}.

\paragraph{For the statistical results.}
Begin with III's graph construction, then IV, Chapters 1--6
and P14. For the sharp linear threshold add Chapters 7, 10--13.
Chapters 14--15 count exact groups and treat all fixed heights.
For individual prime spins, compare the unconditional range in
Theorem~\xref{IV}{th:spin-range} with the larger conductors in
Theorem~\xref{IV}{th:spin-required}. Half-density remains conditional.

\paragraph{For the limits of reconstruction.}
Start with the opening example of V. Read IV, Chapters 4--6 for
the common plane and the relaxed matrix. Return to V, Chapters
5--9 for the integral action, the trace bound and the auxiliary
test. For the two towers read IV, Chapters 2--3 on successive
prime choices, then V, Chapters 11--12.

\medskip\noindent
The computational index after the epilogue lists the finite inputs
and tests. The chapters give the proofs of the uniform estimates
and the infinite constructions.
\clearpage
\endgroup

\newgeometry{margin=30mm}
\begingroup
\setlength{\parindent}{0pt}
\thispagestyle{empty}
\volumeonetrue\bookstart{I}{0}{I. Reconstruction and Structure}

\vspace*{6pt}
{\centering
  \coverline{m}{7.8}{120}{Volume I}
  \vspace{3pt}
  {\color[gray]{.265}\coverline{m}{7.95}{116}{Hecke Algebras and Arithmetic at 2}}
  \vspace{23pt}
  \coverline{l}{17.1}{100}{Reconstruction and Structure}
  \vspace{26pt}
  \coverline{m}{8.3}{132}{Roy van Rijn}
  \vspace{3pt}\rule{26pt}{.40pt}\par}
\vspace{26pt}
\smallhead{Contents}
\vspace{15pt}
\entry{I.1}{I.1}{Reconstruction from Sign Actions and Local Galois Equations}{How can the signs certify that no further relation survives?}
\entry{I.2}{I.2}{Integral Level Raising and Multiplicity}{How does a scalar prime change the simultaneous new quotient?}
\entry{I.3}{I.3}{What Determines a Hecke Product?}{How much multiplication can a splitting field distinguish?}
\vspace{19pt}
{\centering\rule{4em}{.35pt}\par}
\vspace{18pt}
{\centering\cmface\large\scshape The example at 431\par}
\[
  \begin{aligned}
    E_0 \colon\quad &y^2+xy=x^3-1,\\
    E_1 \colon\quad &y^2+xy+y=x^3-x^2-9x-8.
  \end{aligned}
\]
\begin{quotation}
\noindent
The local algebra has dimension four. The good odd traces
see only three directions. Paper 1 recovers the missing direction
from the ordinary unit. Paper 2 follows the signs as the level grows.
Paper 3 asks which products can be read from fields and which
relations survive an integral comparison.
\end{quotation}
\vfill
{\centering\footnotesize\itshape
Page numbers here refer to this copy. Each text retains its own pagination.\par}

\clearpage
\endgroup
\restoregeometry


\begingroup
\volumeheading[1]{I}
\title{Reconstruction from Sign Actions\\and Local Galois Equations}
\runningtitle{I.1. Sign Actions and Local Galois Equations}
\author{Roy van Rijn}
\date{}
\bookstart{I.1}{1}{I.1. Reconstruction from Sign Actions and Local Galois Equations}
\maketitle
\begin{abstract}
We reconstruct ordinary weight-two Hecke blocks at two by combining
local Galois equations with the action of Fricke signs on modular
forms. At \(431\) the good odd traces span three dimensions modulo
two. The ordinary unit supplies the fourth. For cubic fields \(K_3\)
of odd squarefree discriminant \(\pm N\) split completely at two, we
conjecture that the embedding dimension of the full block \(A\)
is \(e(A)=\omega(N)+\dim_{\F_2}\operatorname{Sel}_2(K_3)\)
and prove the upper bound. For negative prime discriminant and
odd cubic class number, let \(r\) be the last successful marked lifting
depth with fixed sign. We prove integral comparison and give a
presentation of the full block modulo two of length \(2r\) and
socle dimension three. For a family with \(2\)-class group \(C_2\),
paired weight-one forms give an integral comparison without patching
and a length-twelve algebra with a cubic correction to a quadratic relation.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
This paper develops the method from the example at \(431\).
Appendices A and B give the integral input and the modular-symbol
checks. P2 gives the higher coefficients at a repeated root.
\end{readingguide}
\section{Introduction}\label{intro:I}
\paragraph{The parity of point counts.}
The following elliptic curves have conductor \(431\).
At every odd prime of good reduction their point counts have
the same parity.
\[
 \begin{aligned}
 E_0 \colon\quad &y^2+xy=x^3-1,\\
 E_1 \colon\quad &y^2+xy+y=x^3-x^2-9x-8.
 \end{aligned}
\]
Both have \(a_2=-1\). Their two-torsion groups are isomorphic
as Galois modules. Under this identification, do the same points
reduce to the identity at \(2\)? We shall see how the integral
traces distinguish the two connected lines.

\paragraph{Four eigenforms, one residual system.}
Kilford \cite[Theorems 1 and 2]{I.1-Kil} studied this pair in his proof that multiplicity one can fail at
prime level. His computation identifies the completed integral order.
Here we ask which local equations and sign actions account for it. Over \(\overline{\Q}_2\) there are four eigenforms in the
corresponding block. Two come from the displayed curves. The other two
are conjugate over \(\Q_2\). All four have the same residual system of
eigenvalues.

There are two ways to reduce these data. Reducing the eigenvalues
separately leaves one system. Forming the full integral Hecke order
\(\mathcal T\) first and then reducing preserves a four-dimensional
algebra \(A=\mathcal T/2\mathcal T\). This algebra records congruences between the eigenforms.

Inside \(A\), the operators at good odd primes generate an algebra
of dimension three. What supplies the fourth dimension, and how can we
predict it without first finding all four eigenforms?

The answer begins with a choice in the ordinary local representation.
At \(431\) it accounts for exactly one extra vector. At other prime
levels the same local equations measure the length of an entire chain
of products.

\subsection{Where the fourth direction lives}\label{intro:fourth}
Write \(K=\Q(\theta)\), where \(\theta^3-\theta-8=0\). The field has
discriminant \(-431\) and class number one. Its three embeddings into
\(\Q_2\) will eventually distinguish the two curves. For the moment
their very existence creates a difficulty. The local Galois action on the
residual two-torsion is trivial, so the residual representation cannot
distinguish an ordinary quotient.

\paragraph{A choice that can move while the matrices stand still.}
In the ordinary deformation problem we retain the unramified unit
\(\alpha\) on the quotient. A first-order change can be modelled over
the dual numbers \(k[\varepsilon]/(\varepsilon^2)\), with \(k=\F_2\).
The unit \(1+\varepsilon\) is its own inverse. With the residual
matrices fixed, its two diagonal characters have the prescribed sum
and product, and the ordered ordinary identity has only a multiple of
\(\varepsilon^2\) left to test. Thus a change in the unit can escape
every trace of the underlying matrices.

This gives a candidate direction. Showing that it occurs on modular
forms is the substantial step.

\paragraph{Counting from the other side.}
The local equations bound what can survive. Geometry gives a count in
the opposite direction. The two eigenvalues of the Fricke involution \(W_{431}\)
coincide modulo two. The operator \(u=1+W_{431}=1+U_{431}\)
still has rank one (Theorem~\ref{th:primenormal}, \(r=2\)).
The quadratic \(2\)-class group is trivial, so the fixed-point
term in Theorem~\ref{th:frickequot} is two. The dimension is
therefore \(2\cdot1+2=4\).

Put \(x=T_3+1\) and take \(z=T_2-1\) at this level. The calculation
gives
\[
  \underbrace{\langle 1,u,x\rangle_k}_{\text{good odd traces}}
   \ \oplus\ \underbrace{\langle z\rangle_k}_{\text{ordinary unit}}
   = A,\qquad (u,x,z)^2=0.
\]
Every product among \(u,x,z\) vanishes. The socle,
the subspace killed by the maximal ideal, is consequently the whole
three-dimensional maximal ideal. This explains the failure of the
Gorenstein property in this example.

This leaves a counting question even before we seek the relations.
Why are there three generators? At \(431\) one comes from the
level. The cubic field contributes two independent square classes
of even valuation. Conjecture~\ref{conj:cubic-cotangent} asks if
the same count works for every squarefree cubic system with \(2\)
split completely. Section~\ref{sec:selmer} proves the upper bound.

\paragraph{How many generators?}
Write \(e(A)=\dim_k\m_A/\m_A^2\).
The uniform bound on embedding dimension asked about by
Kilford and Wiese \cite[\S5]{I.1-KW} fails if squarefree levels are
allowed, since \(e(A)\ge\omega(N)\) is unbounded already at
\(p=2\) (Corollary~\ref{cor:growth}), whereas for cubic fields of negative prime discriminant split
completely at two, \(e(A)\) is bounded if and only if the cubic
\(2\)-class rank is bounded (Theorem~\ref{th:oct}).
This leaves their prime-level question open.

\paragraph{What we mean by sign--equation reconstruction.}
Retain the local choices when writing down the Galois equations.
Use the equations to bound the possible products, then test the last
surviving terms on modular forms with the help of the sign action.
When the two bounds agree, no further relation can hold.

\subsection{What the sign counts}\label{intro:sign}
For an involution \(W\) acting on a finite-dimensional vector space \(V\)
in characteristic two, put \(u=1+W\). The identity \(u^2=0\) gives
\(uV\subseteq\ker u\). Rank-nullity now reads
\[
  \dim V=2\dim uV+\dim(\ker u/uV).
\]
Each two-dimensional Jordan block contributes one to \(\dim uV\).
The quotient \(\ker u/uV\) counts the one-dimensional blocks.
In our application the fixed points of the involution on the modular
curve determine this correction.

\paragraph{The correction at prime level.}
Take a cubic field of negative prime discriminant \(-N\) with odd class
number and complete splitting at two. Write \(A\) for the corresponding
ordinary block modulo two, \(C\) for the image of the good odd traces
and \(u=1+U_N\) for the Fricke difference. Here are the three inputs
from the Fricke quotient and descent theorems and the first step of
the prime normal form.
\begin{enumerate}
\item The dimension of \(\ker u/uA\) is twice the order of the
two-primary quadratic class group, hence two by genus theory.
\item \(C\) contains \(u\). Its quotient \(C/uC\) is a single chain
\(k[x]/x^r\), and \(A=C\oplus kz\) with \(z\) in the socle.
\item The sign satisfies \(u^2=0\).
\end{enumerate}
Put \(s=\dim uC\). Since \(uz=0\), we have \(uA=uC\).
The trace calculation gives \(r+s+1\) dimensions. The sign
calculation gives \(2s+2\). Equating the counts yields
\[
              s=r-1,\qquad \dim A=2r.
\]
Multiplication by \(u\) maps \(C/uC\) onto \(uC\). Its kernel is a
one-dimensional ideal of \(k[x]/x^r\), necessarily the span of
\(x^{r-1}\). Thus the sign count forces the precise endpoint
\(ux^{r-1}=0\) and also forces \(ux^{r-2}\ne0\).

\subsection{How to rule out one more relation}\label{intro:criterion}
Suppose the marked deformation problem has supplied a surjection
\(R\twoheadrightarrow T\) of complete Noetherian local algebras over a
complete discrete valuation ring \(W\) with uniformiser \(2\) and common
residue field \(k\). Assume \(T\) is finite free over \(W\).
On \(R/2R\) take elements \(u_i\) with \(u_i^2=0\). Suppose
\(A=T/2T\) is free over
\(P=k[U_1,\dots,U_a]/(U_1^2,\dots,U_a^2)\), where \(U_i\) acts by
\(u_i\). Take \(a=0\) when no sign is known to be free.

One first removes the free signs, then computes the endpoints of
chains allowed by the local equations. Testing these endpoints in
the modular forms suffices even when several chains intersect.

\paragraph{The sign and equation test.}
Set \(S=R/(2,u_1,\dots,u_a)\), \(B=A/(u_1,\dots,u_a)\).
Choose an ideal \(I\) contained in the maximal ideal of \(S\) with \(S/I\)
finite dimensional over \(k\), and choose \(\ell\ge1\) with \(I^\ell B=0\).
Put \(D=S/I^{\ell+1}\).
The map \(R\to T\) is an isomorphism precisely when
\((0:_D I)\to B\) is injective. For the test in \(A\), lift the
images of a basis of this annihilator and multiply each lift by
\(u_1\cdots u_a\). The resulting vectors must be independent.

\textit{Proof.}
The kernel of \(D\to B\), if nonzero, has a last nonzero multiple
by a power of \(I\). It would meet \((0:_D I)\). Injectivity therefore
gives \(D=B\). Now \(I^\ell S=I^{\ell+1}S\), whence \(I^\ell S=0\)
by Nakayama. Thus \(S=B\).

Lift a basis of \(B\) to \(R/2R\). It generates over \(P\), since the
ideal of the \(U_i\) is nilpotent. Freeness on the target gives
\(\dim_k A=2^a\dim_k B\), exactly the upper bound supplied by these
generators. Hence \(R/2R\to A\) is an isomorphism. As \(T\) is
\(W\)-free, the kernel of \(R\to T\) reduces to zero modulo two.
Nakayama kills it. The converse follows by taking \(S=B\).

Finally multiplication by \(U_1\cdots U_a\) embeds \(P/(U_i)\)
into \(P\). Apply this on each free summand of \(A\) to obtain the
claimed test independently of the lifts.\proofend

\subsection{The first lift that fails}\label{intro:lift}
What changes when the prime changes?

Let \(K\) now be a cubic field of negative prime discriminant \(-N\),
with odd class number and complete splitting at \(2\). Take the ordinary
weight-two block attached to its binary \(S_3\) representation, and keep
the ordinary unit and the sign at \(N\) in the deformation problem.

Fix the sign \(U_N=1\) to measure depth. Choose a good-trace parameter
\(x\). Let \(r\) be the largest \(n\) for which a marked lift sends \(x\)
to \(t\) in \(\F_2[t]/(t^n)\). Restore the sign, writing \(u=1+U_N\).
The comparison identifies the marked deformation ring with the
integral Hecke order. Its reduction has the following presentation.
\[
  A=\frac{\F_2[u,x,z]}
           {(u^2,\,ux^{r-1},\,x^r,\,uz,\,xz,\,z^2)}.
\]
Here \(z\) represents the class of \(T_2-1\) modulo the good-trace
algebra. The pure powers of \(x\) give \(r\) terms, the multiples of
\(u\) give \(r-1\), and the ordinary unit supplies the last one.
The three endpoints \(x^{r-1},ux^{r-2},z\) span the socle.

\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
\textbf{Prime}&\textbf{Depth}&\textbf{Trace algebra}&\textbf{Full algebra}&\textbf{Socle}\\
\midrule
431&2&3&4&3\\
2351&3&5&6&3\\
5791&4&7&8&3\\
10487&5&9&10&3\\
\bottomrule
\end{tabular*}
\end{center}
At \(431\) the fundamental unit \(6\theta-13\) has residues
\(1,3,5\) modulo eight in some order. They force \(r=2\). The
finite flat representation lifts from \(\F_2[t]/(t^2)\) to
\(\F_2[t]/(t^3)\). On this same extension the ordered ordinary
equation fails for both choices of the mark. The difference between the two lifting problems locates
the endpoint of the trace chain.

The same counting argument now reads in reverse. Each extra successful
step adds two dimensions to the block and leaves its socle dimension
unchanged. The full residual multiplicity remains two.

\paragraph{What the integral comparison adds.}
Allen's \(2\)-adic \(R=T\) theorem
\cite[\S4, Theorem 4.3]{I.1-AllenWatkins} gives an isomorphism of
complete intersections. It requires a tr\`es ramifi\'ee
residual image of order two at \(2\). Here that image is trivial.
His nearly ordinary lifting theorem
\cite[Theorem 5.2.1(5)]{I.1-Allen5} requires a dyadic place
nonsplit in the inducing CM field, whereas \(2\) splits in
\(\Q(\sqrt{-N})\). Kilford computed the failure of Gorenstein
duality at \(431\) \cite[Theorem 2]{I.1-Kil}, and Wiese's scalar
Frobenius criterion \cite[Corollary 4.4]{I.1-Wmult} rules out
multiplicity one in the presence of the Katz weight-one form.
For the prime family above, we retain the ordinary unit in \(R\)
and use the Fricke count to prove \(R\simeq\mathcal T\)
integrally, including infinitesimal lifts. The presentation
determines the type exactly, three at every depth, and gives
multiplicity two at the full ideal on \(J_0(N)\)
(Theorems~\ref{th:primenormal} and~\ref{th:fulltype}).
This answers \cite[Question 1.9]{I.1-KW} for this family.

\subsection{The next coefficient}\label{intro:contact}
Here is the obstruction at \(431\) in two matrices. Write \(e_{ij}\)
for a matrix unit. Order the embeddings by the unit residues \(3,5,1\).
Over \(k[t]/(t^2)\), the reciprocity calculation of Section~\ref{ch:5} gives the
inertia difference \(H\) and adjusted Frobenius \(M\) as
\[
  H=t e_{12},\qquad M=I_2+t(e_{12}+e_{21}).
\]
With the sign fixed we may send \(x=T_3+1\) to \(t\). The two choices of
ordinary mark are \(\alpha=1+at\) with \(a\in k\). The ordered identity
requires \(H(M-\alpha I_2)=0\).

\paragraph{Why no correction can work.}
Try to lift to \(k[t]/(t^3)\). One may change all three quantities
by terms of degree two. Both factors in the product already vanish
modulo \(t\), so none of these changes affects its quadratic coefficient.
That coefficient is
\[
 e_{12}(e_{12}+e_{21}-a I_2)=e_{11}-a e_{12}.
\]
Its upper left entry is one for either value of \(a\). This proves the
failure of the next marked lift from the first-order readings alone.
The existence of a finite flat continuation without this mark uses
Theorem~\ref{th:flatdepth}.

\paragraph{What the integral point remembers.}
The depth \(r\) belongs to the whole block. At a characteristic-zero
eigenpoint \(\lambda\) we can also measure how long the local
representation stays trivial. Write \(e=v_\pi(2)\) in the coefficient
ring and let \(t_\lambda\) be
the largest integer for which the stable lattice has trivial local
Galois action at two modulo \(\pi^{t_\lambda}\). In this prime-level
family Theorem~\ref{th:wiles} identifies the normalised Wiles defect with
\(2t_\lambda/e\). It is two throughout the block at \(431\).
At \(2351\) two values occur within one block.

The integral point also remembers which line of two-torsion is connected.
That is the information required by the two curves with which we began.

\subsection{Which point reduces to the identity?}\label{intro:line}
Identify the nonzero two-torsion points of \(E_0\) and \(E_1\) by their
abscissae in the same cubic field. Their respective coordinates are
\[
  x_0=\frac{\theta^2-1}{4},\qquad
  x_1=\frac{3\theta^2+7\theta}{8}.
\]
Substitution into the two division polynomials verifies the identification.
For each conjugate the nonzero point is unique. The identification is
therefore Galois equivariant, which explains the parity observation at
the start.

Order the dyadic roots of \(\theta^3-\theta-8\) by their residues below
and call the corresponding nonzero points \(P_1,P_2,P_3\). A point
of negative abscissa valuation on either minimal model reduces to the
identity. The entries in the first two rows follow by substitution.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
\(\theta\bmod32\)&24&13&27\\
\midrule
\(x_0\)&\textbf{negative valuation}&integral&integral\\
\(x_1\)&integral&\textbf{negative valuation}&integral\\

\bottomrule
\end{tabular*}
\end{center}
The two connected lines are consequently \(\langle P_1\rangle\) and
\(\langle P_2\rangle\). The two curves agree even on \(a_2\). The reduction of their
points distinguishes them.

\subsection{Reading the line from traces}\label{intro:return}
There is a way to make the same distinction when no equation of an
elliptic curve is available. At our two rational eigenpoints, choose
inertia \(\tau\) corresponding to \(-1\) by local reciprocity and
put \(H=\rho(\tau)-I_2\) on the integral Tate lattice. The connected
line is stable, the quotient is unramified and the cyclotomic character
takes value \(-1\) on \(\tau\). Thus \(H\) has trace \(-2\) and image
in the connected lattice. Since \(H\) vanishes modulo two,
\(H/2\bmod 2\) has nonzero trace and image exactly the connected line.

Choose \(g_0=1,g_1,g_2,g_3\) whose residual matrices span
\(M_2(\F_2)\). Absolute irreducibility ensures that such a basis
exists. The four values
\[
 \frac{\tr\rho(\tau g_i)-\tr\rho(g_i)}2\bmod 2
     =\tr\big((H/2\bmod 2)\bar\rho(g_i)\big)
\]
determine the matrix by the perfect trace pairing. The value at
\(g_0\) is already known. Three trace differences modulo four therefore
suffice. This is a second use of the integral order at \(431\).

\paragraph{A test for any proposed reconstruction.}
The primes \(13\) and \(37\) give the same nonzero good operator in
the original algebra modulo two. Both act as transpositions on the
two-torsion. Raise the level at one of them and keep the sign variable.
The results of Section~\ref{ch:5} are
\[
 \begin{array}{c|c|c}
  \text{level}&\text{full length}&(T_3+1)^2\\ \hline
  431\cdot13&16&0\\
  431\cdot37&24&\ne0.
 \end{array}
\]
The original trace does not determine the new product. A reconstruction
at the higher level must explain which new equations distinguish these
primes and which sign actions certify the surviving products.

\subsection{What changes when the class number is even?}
For a cubic of discriminant \(-p\), one unramified quadratic
character can change the answer in two distinct ways. It supplies
new products in the radical, and it can change a relation without
changing its leading term. In Section~\ref{sec:balanced-signs} we
separate the two effects.

First count the equations with the tame signs still free.
Theorem~\ref{th:signbalance} removes a redundant square, even
when complex conjugation is scalar. This balances the number of
equations with the dimension of the parameter ring. It does not
by itself prove finiteness. To obtain a lower bound, take the
weight-one dihedral and octahedral systems together before
reduction. The products detected in their joint order give
Theorem~\ref{th:pairedforms}.

For ordinary \(2\)-class group \(C_2\) and the local rows of
Theorem~\ref{th:twelve}, these bounds meet without patching.
The Hilbert function is \(1,4,4,3\). A relation in the resulting
algebra illustrates why its filtration matters:
\[
                 (T+V)^2=TV^2\ne0,\qquad
                 (\bar T+\bar V)^2=0
                 \quad\text{in the associated graded algebra}.
\]
The cubic term lies in the socle. No change of coordinates
removes it. Thus even the associated graded algebra misses a
product, although it records all four tangent directions.
The six examples include level \(4799\).

\paragraph{Plan of the paper.}
Section~\ref{sec:geometry} obtains lower bounds from the sign action.
The equations in Section~\ref{sec:galois} give upper bounds and
determine the products in two length-eight examples. Theorem A in
Section~\ref{ch:4} gives the comparison test. Theorems~\ref{th:primenormal}
and~\ref{th:flatdepth} explain how to find the length at prime level,
and Theorem~\ref{th:wiles} computes the Wiles defect. The repeated-root
case in Section~\ref{sec:raised431} leads to higher coefficients in
Section~\ref{sup:raised}.

\paragraph{Notation.}
At a fixed residual eigensystem we retain nilpotents. Dimension
refers to the special fibre over its residue field unless specified.
Characteristic-zero dimensions count all coefficient embeddings
in the chosen summand.

We use \(\mathcal R\) for the refined deformation ring, \(\mathcal T\)
for the integral Hecke block and \(C_0\subseteq\mathcal T\) for the
algebra of good odd traces. Inside \(A=\mathcal T/2\) their image is
\(C\), with radical \(\mathfrak n\). The full radical is \(\m_A\).

\section{Sign actions and Fricke geometry}\label{ch:2}\label{sec:geometry}

In characteristic two every sign has the same residual eigenvalue.
The question is how many Jordan blocks of size one remain.
Sections~\ref{sec:cover}--\ref{sec:local} exclude them for the
allowed signs by constructing a retraction. For negative discriminant
the full Fricke involution escapes this argument. Its fixed points
serve two purposes. They measure the failure of freeness
(Theorem~\ref{th:frickequot}) and permit a correction of a
weight-four form to weight two (Theorem~\ref{th:frickecancel}).
The second argument uses the fixed-point lemma directly and
does not require the defect formula.

\subsection{The local sign theorem}\label{sec:cubicsigns}

We first prove the lower bound used for the two real cubics.
The same construction will give the involution on the kernel
in the imaginary quadratic case.

Let \(K\) be a cubic field of odd squarefree discriminant \(D=\pm N\)
in which 2 splits completely. Its normal closure has group \(S_3\).
Write \(\bar\rho\) for the natural representation over
\(\F_2\) via \(S_3\simeq\mathrm{GL}_2(\F_2)\). We use the full
weight-two Hecke algebra acting on \(S_2(\Gamma_0(N))\), formed
integrally before reduction at 2. Denote by \(A\) the ordinary
local factor of its reduction given by \(\bar\rho\).
Thus the eigenvalues away from \(2N\) are the Frobenius traces
of \(\bar\rho\) and \(T_2\) is a unit. We justify existence and the
choice of full ideal in Section~\ref{sec:local}.

Let \(\cW\) be the group of divisors of \(N\) under multiplication
modulo squares. We write \(W_d\) for the corresponding involutions,
with \(W_1=1\) and \(W_N\) the Fricke involution.
For a local algebra \(R\) write \(t(R)=\dim\soc(R)\), over its
residue field.

\begin{theorem}\label{th:free}
Let \(H\le\cW\). If \(D<0\), assume \(N\notin H\).
For \(D>0\) impose no restriction on \(H\).
Then \(A\) is free over \(\F_2[H]\) for the multiplication action
of the level involutions. In particular, with
\(A_H=A/(W_d-1:d\in H)\),
\[
 \dim A=|H|\dim A_H,\qquad t(A_H)=t(A)=2M-1\ge3,\qquad
 \dim A\ge 2M|H|,
\]
where \(M\) is the multiplicity at the corresponding full ideal
on \(J_1(N)\).
\end{theorem}

See Sections~\ref{sec:down}--\ref{sec:local} for the proof.

A single repeated eigenvalue modulo 2 gives no information about
how the involution acts on generalised eigenvectors. For instance
two characteristic-zero lines of opposite signs may reduce to the
trivial two-dimensional representation on a split lattice. Freeness
for a single involution \(W\) means that \(\ker(W-1)=\operatorname{im}(W-1)\).
The simultaneous statement for a group is stronger.

\begin{corollary}\label{cor:sign}
Let \(S_{\bar\rho}\) be the characteristic-zero space cut out by
the ordinary residual projector, after extending scalars to a
splitting field. Count eigenspaces with their field embeddings.
For each sign character of an allowed \(H\) the corresponding
subspace has dimension \(\dim A/|H|\). More precisely, for a
character \(\varepsilon\) of the full group the dimension is
\[
 \frac{1}{2^{\omega(N)}}\begin{cases}
 \dim A, &D>0,\\
 \dim A+\varepsilon(N)\Tr(W_N\mid S_{\bar\rho}), &D<0 .
 \end{cases}
\]
In the second case the two Fricke signs may have different totals.
\end{corollary}

\paragraph{Relation to sign formulas.}
Martin gives exact dimensions on the full squarefree newspace
\cite[Proposition 1.4 and Theorem 3.3]{I.1-Martin}, with additional
conditions at 2 and 3. For an odd number of prime factors
he constructs congruences with prescribed signs under splitting
hypotheses \cite[Theorems 1.1 and 1.3]{I.1-MartinC}.
Here we first fix a residual class. Corollary~\ref{cor:frickesigns}
measures the overlap of the two Fricke lattices modulo two.

\paragraph{Multiplicity and modularity lifting.}
Wiese's scalar-Frobenius result
\cite[Corollaries 4.2 and 4.4]{I.1-Wmult} explains why multiplicity one
fails here. The residual system comes from a Katz form of weight one,
and Frobenius at \(2\) acts as the identity. The resulting type \(2M-1\) excludes a perfect
multiplication pairing with values in the residue field. Freeness
over a sign group gives a different constraint. Taking coinvariants
preserves that entire socle dimension while dividing length by
the group order.

Calegari and Geraghty \cite[Theorem 1.4]{I.1-CG} identify a minimal
deformation ring unramified at \(p\) with a weight-one Hecke
algebra for \(p\ge3\). Their discussion of scalar Frobenius
in \cite[Theorem 4.3 and Remark 4.13]{I.1-CG} is especially close.
The proposed adaptation at 2 there excludes dihedral image.
The 2-adic lifting theorem of Khare and Wintenberger
\cite[Theorem 4.1(1)]{I.1-KhW} assumes nonsolvable residual image.
For the dihedral comparisons the image is solvable. We start with an existing
modular system and use a length argument in place of patching
for the specific comparison in Section~\ref{sec:deform}. We make no general
claim about when patching is possible.

\subsection{A free action at an auxiliary level}\label{sec:cover}
Work over the integers \(\mathcal O\) of a sufficiently large
finite extension of \(\mathbb Q_2\), with residue field \(k\).
All scalar extensions used below are harmless for testing freeness.
For a finite 2-group \(G\) in characteristic two the augmentation
ideal is the radical of \(k[G]\). A module \(V\) is free precisely
when \(\dim V=|G|\dim V_G\), by a minimal free cover. Both dimensions
commute with extension of the residue field.

\subsubsection{The residual criterion}

For this subsection and the next, take any odd squarefree \(N\ge5\).
Fix a residual system \(\lambda\) in the weight-two cusp lattice
at \(\Gamma_0(N)\) for the good operators \(T_r\), \(r\nmid N\),
including \(T_2\). Enlarge the coefficient ring so the residue
systems split. Write \(e\) for the corresponding integral good
projector and \(S\) for the reduced cusp lattice. There is no
ordinarity hypothesis.

\begin{theorem}[Residual sign criterion]\label{th:criterion}
Let \(H\le\cW\). Suppose there is a prime \(l>3\), \(l\nmid N\),
such that \(X_1(Nl)\) has genus at least two and
\[
 l\equiv3\bmod4,\qquad
 \left(\frac{-d}{l}\right)=-1\ (1\ne d\in H),\qquad
 \lambda(T_l)\ne0 .
\]
The last test is nonzero Frobenius trace when a residual
representation is given. Then \(eS\) is free over \(k[H]\).
The signs of \(H\) occur with equal multiplicity in the
characteristic-zero summand of \(e\).

If every characteristic-zero eigensystem over \(\lambda\) is new
at all primes of \(N\), then \(e\) is the projector of a single
full residual system. Its reduced full algebra \(A_\lambda\) is
free for multiplication by the involutions. In particular
\[
 \dim A_\lambda=|H|\dim (A_\lambda)_H,\qquad
 t(A_\lambda)=t((A_\lambda)_H).
\]
Newness holds if the good odd traces come from an absolutely
irreducible residual representation ramified at every \(p\mid N\).
\end{theorem}

\Needspace{16\baselineskip}
\paragraph{The retraction.}
Take an odd prime \(s\nmid N\) with \(\lambda(T_s)\ne0\).
The maps of Section~\ref{sec:down} have the following form.
\[
 \begin{array}{ccccccccccc}
 eS&\lhook\joinrel\longrightarrow&S&\xrightarrow{\ i\ }&U&
     \xrightarrow{\ \Tr\ }&\mathcal V_N^{\,0}\otimes k&
     \xrightarrow{\ T_s-(s+1)\ }&S&\xrightarrow{\ e\ }& eS\\
 {\scriptstyle D_e}\downarrow&&&&&&&&&&\downarrow{\scriptstyle 1}\\
 eS&\multicolumn{9}{c}{\xrightarrow{\hspace{51mm}1\hspace{51mm}}}&eS .
 \end{array}
\]
Here \(i(f)=f|w_l\), and \(U,\mathcal V_N^0\otimes k\) come
from logarithmic differentials of trivial character at \(Nl,N\).
The auxiliary level makes \(U\) free. Trace can retain poles,
so \(T_s-(s+1)\) kills residues before projection. On \(eS\)
the composite \(D_e=(T_s-(s+1))T_l\) is invertible. Following
the top row back by \(D_e^{-1}\) gives a retraction.
We can use \(s=l\) here. The diamond version requires
\(s\equiv1\bmod N\) to fix the finer cusp labels.

\begin{corollary}[Residual representations]\label{cor:galois}
Suppose the good system occurs in weight two and its odd traces
come from an absolutely irreducible
\(\bar\rho:G_\Q\to{\rm GL}_2(\F_{2^r})\) of determinant one,
unramified at 2, of odd squarefree conductor \(N\). Scalar
Frobenius at 2 is allowed. All the conclusions of
Theorem~\ref{th:criterion} hold for the full group if the
restriction to \(G_{\Q(\zeta_{4N})}\) is absolutely irreducible.
Otherwise the image permutes two lines. Let \(D_0\) be the
discriminant of the quadratic field cutting out that permutation.
For \(D_0>0\) again take the full group. For \(D_0<0\) take
any \(H\) avoiding \(|D_0|\).
\end{corollary}
\begin{proof}
Work over an algebraic closure and write \(K_0\) for the image
of the cyclotomic kernel modulo \(4N\). Prescribe \(l\equiv3\bmod4\)
and \((p/l)=(-1)^{\lambda_0(p)}\) for \(p\mid N\) by reciprocity,
where \(\lambda_0\) is a linear functional vanishing on \(H\).
In the irreducible case take \(\lambda_0=0\). The span of \(K_0\)
is then the full matrix algebra. Indeed a nonscalar element with
repeated eigenvalue gives a rank-one nilpotent in the span after
subtracting a scalar. Multiplication by a group element moving its
kernel line gives a rank-one matrix with nonzero trace. Thus in
either eigenvalue case the span contains two complementary
eigenprojectors. Irreducibility supplies both off-diagonal matrix
units by multiplication with the projectors. Translating this
span by a coset representative still gives the full algebra,
so some trace in the prescribed coset is nonzero.

If \(K_0\) acts reducibly, it cannot have a unique invariant line,
by normality and global irreducibility. It cannot act by scalars,
since these would be trivial by determinant one and the global
image would be abelian. Hence it fixes precisely two lines and
the global group exchanges them. The resulting quadratic field
is unramified outside \(N\), so \(|D_0|\mid N\). For positive
\(D_0\) take \(\lambda_0=0\), and for negative \(D_0\) prescribe
\(\lambda_0(|D_0|)=1\). This gives \((D_0/l)=1\). The coset
acts diagonally, and contains a nonscalar since \(K_0\) does.
Such a diagonal matrix has nonzero trace in characteristic two.
For negative \(D_0\) and \(|D_0|\in H\), the sign test instead
forces interchange and trace zero.

Chebotarev in the joint extension gives arbitrarily large
suitable primes in both cases. Apply Theorem~\ref{th:criterion}
using ramification at each level prime. Occurrence of the
weight-two system is a hypothesis here. Section~\ref{sec:local} supplies it
for the cubic systems.
\end{proof}

\subsubsection{The action on a fine curve}

Put \({N'}=Nl\), \(\Delta_R=(\mathbb Z/R)^\times/\{\pm1\}\) for
\(R=N,{N'}\). We use \(X_1({N'})\), so no smoothness assertion about
formation of a coarse quotient in characteristic two is needed.
For \(d\mid {N'}\) use matrices
\[
       w_d=\begin{pmatrix}d a& b\\ {N'} c& d e\end{pmatrix},
       \qquad d a e-({N'}/d)b c=1 .
\]
They act on weight-two forms by the determinant-normalised right
slash action, equivalently by pullback of differentials. We record
some matrix details. Conjugation of a matrix of \(\Gamma_0({N'})\)
preserves integrality and the lower-left divisibility by \({N'}\),
and takes its lower-right entry modulo \({N'}\) to the same entry
modulo \({N'}/d\) and its inverse modulo \(d\), by the adjugate formula.
Thus both \(\Gamma_0({N'})\) and \(\Gamma_1({N'})\) are normalised.
Two choices for \(d\) differ on the left by \(\Gamma_0({N'})\).
For \(d,d'\mid {N'}\) the product divided by \(\gcd(d,d')\) is
another such matrix for \(dd'/\gcd(d,d')^2\), as is seen entrywise
at each prime of \({N'}\). The cosets modulo \(\Gamma_0({N'})\) and scalar
matrices are distinct by determinant square classes. The resulting
group acting on \(X_1({N'})\) above \(H\) therefore fits in
\[
             1\longrightarrow\Delta_{N'}\longrightarrow
             \widetilde H\longrightarrow H\longrightarrow1 .
\]
Here a matrix acting trivially on the quotient of the upper half
plane is projectively in the defining group, by comparing at a
point outside the fixed sets of the other countably many matrices.

No \(w_d\) for \(1\ne d\in H\) fixes a complex point on \(X_0({N'})\).
A fixed point in the upper half plane would give a matrix of the
displayed shape after left multiplication by \(\Gamma_0({N'})\)
with trace \(s\) divisible by \(d\) and \(s^2<4d\). Thus \(s=0\),
except that \(d=3\) permits \(s=\pm3\). In the first case the
discriminant is \(-4d\), in the second \(-3\). Each is a nonsquare
modulo \(l\), impossible for a triangular matrix modulo \(l\).
At a cusp a primitive column has its lower entry divisible by a
prime \(p\mid d\) exactly when the transformed primitive column
does not. Indeed \(b,c\) are units at \(p\). If the lower entry
is divisible by \(p\), the new lower entry has valuation exactly one
before removing the common factor \(p\). In the other case the new
upper entry is a unit. The cusp cannot be fixed.

No involution of \(\Delta_{N'}\) fixes a complex point on \(X_1({N'})\)
either. A nontrivial elliptic stabiliser in \(\Gamma_0({N'})\) of even
projective order would require a trace-zero matrix of determinant
one, impossible modulo \(l\equiv3\bmod4\). A cusp stabiliser has
trace \(\pm2\) after choosing an integral representative of
determinant one fixing a primitive line. Its diagonal entries are
both the same sign modulo every prime of \({N'}\), hence give the
identity diamond by squarefreeness. A Sylow 2-subgroup \({\Pi}\) of
\(\widetilde H\) therefore acts freely on \(X_1({N'})\) in characteristic
zero, since a nontrivial stabiliser would contain an involution.

Use the smooth proper model and Tate cusps of
\cite[Theorems 3.2.7, 4.2.1, 4.3.6 and 4.3.7]{I.1-Conrad}.
The genus hypothesis holds for \(l\ge13\) by the map to
\(X_1(l)\), of genus \((l-5)(l-7)/24\) by the projective index
\((l^2-1)/2\), absence of elliptic points and \(l-1\) cusps
(the primitive columns with zero or nonzero lower entry give
\((l-1)/2\) orbits each).

After a finite extension the automorphisms are defined over
the ground field: their tricanonical stabiliser is of finite
type with tangent space zero since \(H^0(T_X)=0\).
Stable-model uniqueness \cite[Tag 0E97]{I.1-Stacks} extends them,
preserving the reduced cusps. Reduction remains faithful.
An element reducing to the identity would agree with it on
every thickening, since each successive difference is a vector
field, hence on the model by separatedness and the intersection
theorem. The fixed locus of a nonidentity element of \(\Pi\)
is locally cut out by one equation from the relative diagonal.
If nonempty it must contain the entire special fibre by the
principal ideal theorem, since the generic action is free.
This contradicts faithfulness.

\subsubsection{Logarithmic differentials and two intermediate groups}

Let \(\mathcal V_R\) be the lattice of differentials on \(X_1(R)\)
with at most simple poles along the cusps, for \(R={N'},N\).
These are the weight-two forms integral at infinity. Here and below the cusp lattice consists of regular differentials.
Indeed a weight-two form is written \(f(q)\,dq/q\) at infinity.
This is the classical differential description \cite[Theorem 1.15
and \S1.3]{I.1-DDT}, with \(q\) the Tate parameter on the fine curve.
The model is smooth with geometrically connected fibres and the
reduced cusp divisor is relatively étale. A rational section integral
at infinity extends, since its only possible vertical pole is on the
single special fibre. Clearing a pole of positive order would give
a nonzero reduction with zero expansion. Reduction gives the full
space by base change, using \(H^1(\Omega^1(\mathrm{cusps}))=0\)
in the logarithmic case and duality and connectedness for regular
differentials. For intermediate groups take invariants of the integral lattice.
This is exactly the lattice of forms for the intermediate level
with integral expansions, since in characteristic zero the diamond
invariants give those forms. In particular
\(\mathcal V_R^0=\mathcal V_R^{\Delta_R}\) corresponds to
\(\Gamma_0(R)\). Invariants are saturated, giving an injection on
reduction. Surjectivity onto modular invariants will be justified
where it is needed.

\paragraph{Which differentials are free?}\label{par:equidiff}
On a smooth projective connected curve \(X\) over an algebraically
closed field \(k\) of characteristic two, let a finite 2-group \(G\)
act faithfully. For a nonempty finite stable set \(B\) put
\(V_B=H^0(X,\Omega_X^1(B))\). We use the residue sequence
\[
 0\longrightarrow H^0(X,\Omega_X^1)\longrightarrow V_B
 \xrightarrow{\rm res} k[B]^0\longrightarrow0,\qquad
 k[B]^0=\ker(k[B]\xrightarrow{\sum} k).
\]
Here surjectivity follows by duality. If \(B\) contains all
ramified points and the second lower ramification groups vanish,
\(V_B\) is free by K\"ock \cite[Corollary 2.3]{I.1-Koeck} and
locality of \(k[G]\). We use this twice, with cusps for a free
action and with the Fricke fixed points for a weakly ramified one.

The poles matter. For an unramified cyclic cover Tamagawa
\cite[p.~551]{I.1-Tama} gives one trivial summand besides the free
part on regular differentials. For a general free action take
\(B\) a single orbit. The residue sequence then presents the
augmentation ideal by a free module. For \(G=C_2^2\) a minimal
presentation starts with two generators, so its kernel has
dimension five. It lies in the radical of the free module and
is killed by the group norm, hence has no free summand.
Redundant generators add only free summands to the kernel.

\Needspace{8\baselineskip}\phantomsection
\begin{lemma*}[Testing a summand on stabilisers]\label{lem:pointtest}
Let \(B\) be any nonempty finite stable set. Without ramification
conditions, a \(k[G]\)-direct summand \(V\)
of \(V_B\) is free if it restricts freely to each point stabiliser.
\end{lemma*}
\begin{proof}
Put \(\mathcal F=\Omega_X^1(B)\). Since \(H^1(X,\mathcal F)=0\),
principal parts give, with \(\eta\) the generic point,
\[
 0\longrightarrow V_B\longrightarrow\mathcal F_\eta
 \longrightarrow\bigoplus_{x\ {\rm closed}}\mathcal F_\eta/\mathcal F_x
 \longrightarrow0 .
\]
Tensor over \(k\) with \(V^\vee\) diagonally. The middle term
is free by normal basis and a rational differential from \(X/G\).
Each orbit on the right is induced from a free stabiliser module,
since tensoring with a free module preserves freeness.
The sequence splits, so \(\operatorname{End}(V)\) is a projective
summand. Its invariant identity is a norm
\(\sum_g gAg^{-1}=1\). Hence \(v\mapsto\sum_g g\otimes A(g^{-1}v)\)
splits the action map \(k[G]\otimes_k V\to V\) with action on the
first factor. This proves freeness.
\end{proof}

\begin{lemma}\label{lem:middle}
The reductions of the upper lattices of logarithmic differentials
for \(\Gamma_0({N'})\) and for \(\Gamma_1(N)\cap\Gamma_0(l)\) are free over
\(k[H]\) and the group ring of the 2-primary effective diamonds at
level \(N\), respectively.
\end{lemma}
\begin{proof}
The free action of \(\Pi\) is \'etale \cite[Tag 07S7]{I.1-Stacks}.
Apply the \hyperref[par:equidiff]{residue sequence calculation}
with the cusps. Freeness descends to \(k\) by coinvariants
and lifts to \(\mathcal V_{N'}\) over \(\mathcal O[\Pi]\) by
lifting a basis and comparing ranks.
Write \(C_R\) for the 2-part of \(\Delta_R\). Then \(C_{N'}\subset {\Pi}\)
and \({\Pi}/C_{N'}=H\). Taking \(C_{N'}\)-invariants of the regular lattice
gives a regular lattice of the quotient by the orbit sums.
Averaging over the odd part of \(\Delta_{N'}\) is an equivariant
projection since that subgroup is characteristic. Hence
\(\mathcal V_{N'}^0\otimes k\) is free over \(k[H]\).
We also need the intermediate lattice
\(\mathcal V_{N'}^1=\mathcal V_{N'}^{\ker(\Delta_{N'}\to\Delta_N)}\),
for \(\Gamma_1(N)\cap\Gamma_0(l)\).
The same argument starting with the restriction to \(C_{N'}\) gives
freeness of \(\mathcal V_{N'}^1\otimes k\) over \(k[C_N]\).
In particular these arguments work when every prime of \(N\)
is \(1\bmod4\). The auxiliary prime has removed the possible
elliptic stabilisers at 2.
\end{proof}

\subsection{Returning to the original level}\label{sec:down}

\begin{lemma}[Retraction criterion]\label{lem:ret}
Let \(G\) be a finite 2-group, \(S,U\) finite \(k[G]\)-modules
and \(e\) an equivariant idempotent on \(S\). Suppose
\[
             S\xrightarrow{\ i\ }U\xrightarrow{\ b\ } S
\]
are equivariant, \(U\) is free and \(D=e b i|_{eS}\) is invertible
on \(eS\). Then \(eS\) is free, even if neither map splits on all
of \(S\).
\end{lemma}
\begin{proof}
The left inverse of \(i|_{eS}\) is \(D^{-1}e b\). In particular
\(U=i(eS)\oplus\ker(e b)\). Every finite projective module over
the local ring \(k[G]\) is free.
\end{proof}

Use the following two rows for sign balance and diamond
descent respectively, with \(S\) the lower reduced cusp lattice.
\[
\begin{array}{c|c|c|c}
\text{lower level}& U &G&\text{projector}\\ \hline
 \Gamma_0(N)&\mathcal V_{N'}^0\otimes k&H&
     \text{good system}\\
 \Gamma_1(N)&\mathcal V_{N'}^1\otimes k&C_N&
     \text{full system}
\end{array}
\]
\Needspace{10\baselineskip}
\subsubsection{Up by a degeneracy map, down by trace}

Use either base group \(\Gamma=\Gamma_0(N),\Gamma_1(N)\), with
\(\Gamma'=\Gamma\cap\Gamma_0(l)\). The corresponding upper
lattices are respectively \(\mathcal V_{N'}^0,\mathcal V_{N'}^1\).
Choose \(w_l\) at level \({N'}\) with diagonal entries congruent to
\(l,1\) modulo \(N\), by taking \(a=c=1,\ le-Nb=1\).
Then \(w_l=\gamma\,\mathrm{diag}(l,1)\) with
\(\gamma\in\Gamma_1(N)\). On lower cusp forms the map \(i\) given by
\(f\mapsto f|w_l\) has expansion \(l f(q_{\rm exp}^l)\).
For the trace back down, coset representatives for
\(\Gamma'\backslash\Gamma\) are the identity and
\[
           l^{-1} w_l\begin{pmatrix}1&j\\0&l\end{pmatrix},
                      \qquad 0\le j<l .
\]
They lie in \(\Gamma_1(N)\) for the nonidentity list, and their
lower rows give the other \(l\) projective classes modulo \(l\).
For the weight-two slash action one has
\[
 \sum_{j=0}^{l-1}h\Big|\begin{pmatrix}1&j\\0&l\end{pmatrix}
       =\frac1l\sum_{j=0}^{l-1}h\big((\tau+j)/l\big)=U_l h .
\]
Consequently
\[
  \operatorname{Tr}(g)=g+U_l(g|w_l),\qquad
  \operatorname{Tr}(f|w_l)=\langle l\rangle^{-1}T_l f .
\]
Indeed \(U_l\) here selects coefficients at multiples of \(l\),
\(w_l^2/l\) has lower-right entry \(l^{-1}\bmod N\), and the
weight-two formula adds \(l(\langle l\rangle f)(q_{\rm exp}^l)\)
to \(U_l f\) for the good operator at the lower level. This proves
integrality since \(w_l\) extends on \(X_1({N'})\) and normalises both
upper groups. The diamond is trivial at \(\Gamma_0\).

For \(\Gamma_0\) these maps commute with \(H\). Representatives
\(w_d\) at level \({N'}\) also represent the operators at level \(N\)
and normalise both groups, so conjugate the trace representatives
into another set. Upstairs \(w_l,w_d\) commute modulo the level
group and scalars. At \(\Gamma_1\) the same reasoning works for
diamonds of level \(N\) lifted to \(\Gamma_0({N'})\), since conjugating
by \(w_l\) leaves their lower-right entry unchanged modulo \(N\).
In particular at \(\Gamma_0\) the lower involutions preserve the
integral expansion lattice by pulling the lower form up unchanged
to level \({N'}\). The same double-coset argument with any good prime
in place of \(l\) shows that the lower involutions commute with
the good Hecke operators, including \(T_2\), in characteristic zero.

\subsubsection{Removing residues before projection}

The trace of a logarithmic differential can have nonzero residues.
Use an odd prime \(s\nmid N\), requiring \(s\equiv1\bmod N\)
in the diamond row. At either lower level put
\[
                b=\bigl(T_s-(s+1)\bigr)\circ\Tr .
\]
This is an integral map from the upper logarithmic lattice into
the lower cusp lattice. To see the assertion at the boundary, take
the determinant-\(s\) representatives
\(\mathrm{diag}(s,1)\) and
\(\left(\begin{smallmatrix}1&j\\0&s\end{smallmatrix}\right)\)
using multiples of \(N\) for the upper right entries, one in each
residue class modulo \(s\). In the diamond row they are identity
modulo \(N\).
At a cusp represented by a primitive column, exactly one image
has content \(s\), since the kernels of the representatives modulo
\(s\) are the distinct projective lines. All others have content
one. In the diamond row dividing by the content leaves the same column modulo \(N\),
and hence the same cusp even at \(\Gamma_1(N)\). Indeed one can
complete the two primitive columns to congruent unimodular matrices
by adjusting their second columns. At \(\Gamma_0(N)\) any good
prime \(s\) suffices since the gcd of the cusp denominator with
\(N\) is preserved. This gcd determines the cusp at squarefree
level. For lower rows \((c,d),(c',d')\) of scaling matrices
with equal gcds, choose a translation \(u\) between them solving
\(c'd-d'c-uc'c=0\bmod N\) prime by prime.
In cusp coordinates the resulting
upper triangular matrix has diagonal \(a,s/a\) for content \(a\).
It multiplies the constant coefficient by \(a^2/s\).
The sum of these multipliers is \(s+s/s=s+1\).
Thus the displayed difference kills all residues, and integrality
follows from the Fourier formula at infinity. The cusp lattice is
saturated, so we can reduce this map modulo the maximal ideal.

\begin{proposition}[Splitting on the lower cusp lattice]\label{prop:split}
For either row of the table, let \(e\) be a \(G\)-equivariant
Hecke projector on the lower cusp lattice whose residual eigenvalues
at \(l,s\) are nonzero on every constituent. Assume the image is stable under diamonds.
Then its reduction \(eS\) is free over \(k[G]\).
\end{proposition}
\begin{proof}
Use the \hyperref[sec:cover]{retraction diagram} with the
appropriate row of the table. Lemma~\ref{lem:middle} gives
a free middle module. The composite on \(eS\) is
\((T_s-(s+1))\langle l\rangle^{-1}T_l\).
The two Hecke operators are units on the chosen summand by their
residues, \(s+1\) vanishes in \(k\), and the diamond is invertible.
No semisimplicity is being assumed for the reduction. Apply
Lemma~\ref{lem:ret}. In particular we need neither an inverse to the
degree \(l+1\) of the forgetful map nor an idempotent cutting out the
original residual system on the upper curve.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
The good projector commutes with the involutions by the good
double-coset formulas. Apply Proposition~\ref{prop:split} to
the first row with \(s=l\). The composite is \(T_l^2\) after
reduction. Lift a free basis to the integral summand. Nakayama
gives a surjection from a free \(\cO[H]\)-module and equal
\(\cO\)-ranks give injectivity. Each copy of the regular
representation contains each sign once in characteristic zero.

Every full maximal ideal over the good system has a characteristic-zero
lift, since each factor is finite torsion-free with nonzero generic
fibre. A lift from a proper divisor would be unramified at a missing
prime by \cite[Theorems 1.22 and 3.1]{I.1-DDT}. When the stated residual
ramification test holds, Chebotarev and Brauer--Nesbitt identify its
residual semisimplification with the given irreducible representation,
a contradiction.

Under the newness hypothesis \(U_p=-W_p\) for each \(p\mid N\).
Indeed tracing \(f|w_p\) to \(N/p\) gives \(f|w_p+U_pf\) by the
coset calculation above. The trace vanishes by newness, since it is
adjoint to inclusion up to normalisation and \(w_p\) exchanges the
old maps. Thus every missing eigenvalue reduces to 1. There is only
one full maximal ideal above the good ideal and their projectors agree.

We explain the duality that passes from forms to algebras.
Integrally the pairing \((T,f)\mapsto a_1(Tf)\) is perfect. In
characteristic zero the operators \(T_j\) detect every coefficient,
and an operator pairing to zero against every form acts as zero
by commutativity with all \(T_j\). The dual lattice is exactly
the lattice of integral expansions, since the \(T_j\) span the
Hecke algebra by the Hecke relations. The pairing therefore
remains perfect on reduction and on each summand.

On this summand multiplication by \(U_p\) is dual to the action
of \(U_p\) on forms, which equals that of \(W_p\) modulo 2.
The dual regular module is regular, proving freeness of the algebra.
The norm identifies coinvariants with invariants as algebra
modules. The socle lies in the invariants since the augmentation
ideal acts through the radical. This gives both identities.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Localisation for cubic fields}\label{sec:local}

\subsubsection{Occurrence and the two auxiliary primes}
Under Theorem~\ref{th:free}, \(\bar\rho\) is induced from a
cubic character over \(\Q(\sqrt D)\). Over \(\F_4\) the
two rotation lines are exchanged by a transposition, proving
absolute irreducibility. Discriminant exponent one gives tame
transposition inertia and conductor exponent one at each
level prime. The restriction at two is trivial. Oddness holds
in the determinant convention in characteristic two.

Use the primes of Corollary~\ref{cor:galois} with \(D_0=D\).
Indeed the normal closure meets \(\Q(\zeta_{4N})\) in
\(\Q(\sqrt D)\) by abelianisation. A nonzero trace here
means a 3-cycle. For the diamond row Chebotarev gives another
3-cycle at \(s\equiv1\bmod N\) by the same intersection.
For \(N=4481\) even \(l=7\) meets the genus test by the map
to \(X_1(4481)\).

By \cite[Theorem 1]{I.1-Wdi} there is a normalised Katz cusp eigenform
of weight one, level \(N\) and trivial character giving this
representation. Under the weight-two doubling map its Hasse and
Fourier Frobenius images span a two-dimensional space with the same
odd eigenvalues and diamonds. The operator at 2 has determinant
one by \cite[(2.3)--(2.4)]{I.1-Wone}. This use of doubling allows scalar
Frobenius. By \cite[Proposition 2.2]{I.1-Wone} this weight-two space
lies in the reduced classical cusp lattice. Choose any full ordinary
local system there arising in this way, enlarging the residue field
if necessary.

Full local projectors at \(\Gamma_1(N)\) commute with the diamonds.
They can be taken integrally by lifting idempotents of the finite
algebra over the complete coefficient ring. Proposition~\ref{prop:split}
applied to the second row shows that the corresponding reduced
summand \(V_1\) is free over \(k[C_N]\).

\subsubsection{Fixed character and type}
The odd part of \(\Delta_N\) acts trivially on \(V_1\) since the
residual diamonds are trivial and the odd part is semisimple.
The reduction of the lattice of trivial-character cusp forms in
this summand is exactly \(V_1^{C_N}\). One inclusion is immediate.
For the other use the norm \(n_C=\sum_{g\in C_N}g\). On a regular
module its image is the invariant space, so the same holds by
freeness. Lift a preimage of a given invariant vector to the
integral cusp lattice, average over the odd part and apply \(n_C\).
This gives an integral invariant form reducing to the desired
vector. In particular the lower system occurs and is ordinary.
Only the effective diamond group is used in this argument.

Let \(\mathbb T\) be the reduced local algebra upstairs. Dualising the
invariant description identifies the corresponding trivial-character
algebra with \(\mathbb T_{C_N}\). The full system at fixed character
specifies the upstairs system uniquely, since all diamonds are
specified. As the dual of a free regular module \(\mathbb T\) is free
over \(k[C_N]\). The norm identifies \(\mathbb T_{C_N}\) with \(\mathbb T^{C_N}\)
as \(\mathbb T\)-modules, and \(\soc(\mathbb T)\) lies in the invariants since
the augmentation ideal is in the maximal ideal. Hence the two
algebras have the same type. Apply \cite[Situation 1.1(II),
Corollaries 4.2 and 4.4]{I.1-Wmult}: the level is odd, the system is
ordinary and absolutely irreducible, the weight-one form exists
and Frobenius at 2 is scalar. Thus this type is \(2M-1\ge3\).

\paragraph{The ordinary residue.}
On the ordinary rational newform quotient the connected part
has cyclotomic inertia and the \'etale quotient is unramified
\cite[Theorem 2.1(a)]{I.1-Wmult}, \cite[(3.1.1)]{I.1-DDT}.
The determinant gives dimension one for each. By Eichler--Shimura
\cite[Theorem 1.29]{I.1-DDT}, \(a_2=\alpha+2/\alpha\) for the
unit Frobenius eigenvalue on the quotient. Trivial residual
restriction gives \(\alpha\equiv a_2\equiv1\).
The conductor fixes every bad residue as in
Theorem~\ref{th:criterion}. Thus the good projector, including
\(T_2\), is full and the residue field is \(\F_2\).

\begin{proof}[Conclusion of Theorem~\ref{th:free}]
Theorem~\ref{th:criterion} now applies to the full cubic
projector, giving freeness and the coinvariant type identity.
Both descend from the splitting field by the dimension test.
The diamond calculation gives \(t(A)=2M-1\).
A local algebra of type at least three has length at least its type plus
one. This proves the bound.

\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:sign}]
Theorem~\ref{th:criterion} gives equal multiplicities on
the allowed subgroups in Theorem~\ref{th:free}. For \(D<0\) each
nonidentity element except \(N\) belongs to an allowed subgroup.
Fourier inversion on \(\cW\) thus retains only the identity and
possibly the Fricke trace. This gives both formulas.
\end{proof}

\subsubsection{The ring on which the equations hold}\label{sec:orders}

Write \(\mathcal T\) for the integral local factor over \(\Z_2\),
\(C_0=\Z_2[T_r:r\nmid2N]\subset\mathcal T\) for the good odd
trace ring and \(C\) for its image in \(A\). We use arithmetic
Frobenius. We first give two facts valid also for rings with
nilpotents. They explain why the traces suffice away from \(2\).

\phantomsection
\begin{lemma*}[Four-matrix trace descent]\label{lem:fourmat}
Let \(B\) be a complete Noetherian local ring with residue field
\(k\), embedded in a finite product of local rings \(B_i\) by local
maps. Suppose two-dimensional representations of a group in the
factors reduce to the same absolutely irreducible representation
over \(k\) after scalar extension, and their tuple of traces lies
in \(B\) on every group element. They descend to a representation
over \(B\), unique up to strict conjugacy for a fixed residual basis.
The identifications over the factors can respect the given reductions.
\end{lemma*}

\begin{proof}
Choose four group elements spanning the residual matrix algebra.
Indeed over \(\bar k\) subtract an eigenvalue from a nonscalar
element to obtain a rank-one matrix. Its left and right translates
span all matrices by irreducibility, so the residual span already
has dimension four over \(k\). Write \(V_j\) for the lifted tuples.
The Gram matrix \((\Tr(V_jV_l))\) is invertible over \(B\).
Pairing with the four \(V_l\) therefore expresses every group
matrix in their \(B\)-span, as can be checked in each factor.
The span is an algebra free of rank four with multiplication
determined by the triple traces.

Lift \(e_{11}\) to an idempotent by iterating
\(v\mapsto3v^2-2v^3\) from any lift. The new error is a multiple of
\((v^2-v)^2\), so completeness gives a limit.
The left ideal it cuts
out is a direct summand, free of rank two. Left multiplication
identifies the algebra with its endomorphisms by reduction and
Nakayama. The matrix units so obtained give the required basis
in each factor by choosing a lift of the first basis vector in
the first summand and applying the lower matrix unit to it.
The same construction identifies two lifts with equal traces
by a change of basis reducing to the identity.
\end{proof}

\phantomsection
\begin{lemma*}[The tame mark]\label{lem:tamemark}
Over a complete Noetherian local ring with finite residue field
of characteristic two, take a continuous two-dimensional lift at
an odd place of residue size \(q\), with residual inertia generated
by a transvection. Assume cyclotomic determinant and inertia trace
two. The inertia coinvariants form a free line. Its Frobenius
value \(U\) satisfies \(U^2=1\) and is compatible with base change.
For the unramified character \(\nu\) with this value the trace and
ordered identities with characters \(\chi_{\rm cyc}\nu^{-1},\nu\)
hold. Conversely these identities force the inertia trace and
determine the mark.
\end{lemma*}

\begin{proof}
Wild inertia and the prime-to-two part of tame inertia are
trivial since the congruence kernel is pro-\(2\). For a generator
\(\tau_p\) of the remaining inertia put \(P_p=\rho(\tau_p)-I\).
Cayley--Hamilton gives \(P_p^2=0\). Choose \(y\) so that
\(P_py,y\) reduce to a basis. Then \(\ker P_p=\operatorname{im}P_p\)
is the first line and contains every inertia difference image.
On this line Frobenius acts by \(qU\), since it conjugates
\(P_p\) to \(qP_p\). Its determinant gives \(U^2=1\).
The diagonal characters give the trace and the right factor
of the ordered identity maps into the first line. Conversely
the trace fixes inertia trace two, and taking the left factor
at \(\tau_p\) forces the right factor to land in \(\ker P_p\).
This determines the quotient character. The basis works after
any base change.
\end{proof}

\paragraph{Application to the integral trace order.}
The characteristic-zero factors are new by Section~\ref{sec:local},
so \(\mathcal T\) embeds in the product of their coefficient rings.
Choose stable lattices in the newform representations
\cite[Theorem 3.1]{I.1-DDT}, aligning their reductions. Chebotarev
puts every trace in the closed ring \(C_0\). By
\hyperref[lem:fourmat]{trace descent} we obtain \(\rho\) over
\(C_0\) of cyclotomic determinant with good odd traces \(T_r\).
At \(p\mid N\) the characters on each triangular representation are
\(\nu\chi_{\rm cyc},\nu\), with \(\nu\) unramified of Frobenius
value \(a_p\) \cite[Theorem 3.1(e)]{I.1-DDT}. Thus inertia has trace
two in \(C_0\) and the \hyperref[lem:tamemark]{tame mark} is
\(U_p\in C_0\). In particular \(A=C[T_2]\) and \((U_p-1)^2=0\)
in \(A\).

\begin{lemma*}[The ordinary lattice]\label{lem:ordinary-lattice}
Let \(T\) be a full local order of \(J_0(N)\) at 2, \(N\) odd.
Assume its localised divisible group is ordinary with multiplicative
connected part and \'etale quotient. Write \(V\) for the covariant
Tate lattice and \(C\) here for its connected sublattice.
Then \(C\) is free of rank one over \(T\), and the
Fricke-modified Weil pairing gives \(V/C=C^\vee(1)\) with
self-adjoint Hecke action.
\end{lemma*}
\begin{proof}
The modified pairing is perfect on the summand since composing
with Fricke makes the Hecke operators self-adjoint.
First \(C\) is free of rank one over \(T\). Over the completed
maximal unramified extension the multiplicative part is a product
of copies of \(\mu_{2^\infty}\), by trivialising its \'etale
Cartier dual. On that product a matrix over \(\Z_2\) acts by
the same matrix on the Lie algebra and on the Tate module
after a choice of roots of unity. The \'etale part has zero Lie
algebra. Thus after unramified base change \(C\) identifies
as a module with the base change of the Lie lattice, free of
rank one by \cite[Proposition 2.2(i)]{I.1-CesManin}. Descend by
reducing modulo the maximal ideal of \(T\), lifting a generator
and comparing ranks. The pairing vanishes on \(C\) since
an inertia element \(\tau\) with cyclotomic character \(-1\)
acts by \(-1\) on each argument and by \(-1\) on the target.
The lattice \(C\) is saturated with half the total rank, so
\(V/C=C^\vee(1)\).
\end{proof}

\Needspace{10\baselineskip}
\subsection{The class quotient for odd-order inductions}\label{sec:negative}

Through Theorem~\ref{th:frickecancel} let \(D=-N\) be
an odd squarefree discriminant with \(N>4\) and \(N\equiv7\bmod8\).
Take an unramified character \(\psi\) of the class group of
\(k_0=\Q(\sqrt D)\), of odd order \(n>1\), trivial above \(2\).
Use the same letter for its reduction and its Teichm\"uller lift.
For a primitive value \(\zeta\) put \(k=\F_2(\zeta+\zeta^{-1})\),
the residual trace field, and \(k'=k(\zeta)\). We impose
no condition on the class number of the reflection field
and no lower bound on the order of the dyadic class. In the
negative cubic case the character of the normal closure has these
properties because level inertia consists of transpositions and
\(2\) splits completely.

\paragraph{One residual system.}
Let \(\Omega/k_0\) be cut out by \(\psi\). Conjugation acts by
inversion, so \(\Omega/\Q\) is dihedral. Write \(K\) for the field
fixed by a reflection. In the residual induction the two
rotation lines are distinct and a reflection exchanges them.
The conductor is \(N\), since each level inertia is a reflection
and has a one-dimensional fixed space. The restriction at \(2\)
is trivial. The intersection with the cyclotomic field of conductor
\(4N\) is \(k_0\) by abelianisation. For \(N\notin H\) the choices in
Section~\ref{sec:local} therefore allow us to prescribe a
generating rotation for both auxiliary primes.
Its trace \(\zeta+\zeta^{-1}\) is nonzero. The Katz form exists
by \cite[Theorem 1]{I.1-Wdi}. The diamond norm and newness arguments
give the same sign criterion and the type \(2M-1\ge3\) over \(k\)
by \cite[Corollaries 4.2 and 4.4]{I.1-Wmult}.

We will localise using only the good odd traces. To see that
they select a single full system, first use the conductor to
force newness at every level prime. Thus \(U_p=\pm1\) in
characteristic zero and \(U_p=1\) residually for \(p\mid N\).
This fixes all odd indices. At level \(\Gamma_1(N)\), with the
residual diamonds trivial, this odd system comes from weight one
by doubling. By \cite[Lemma 2.5(b)]{I.1-Wone} every system above it
is ordinary. The weight-one polynomial at \(2\) is
\((T-1)^2\), so the only residual value is \(1\). This applies
to the fixed-character summand by the lattice injection of
Section~\ref{sec:local}. Thus the odd projector suffices, over
\(k\) for one system and over \(\F_2\) for its Frobenius orbit.

The trace basis of Section~\ref{sec:orders} works over
\(W(k)\) by absolute irreducibility.

\paragraph{The class group.}
Put
\(P=\operatorname{Cl}(k_0)[2^\infty]\), \(G=P/P^2\),
\(d=\omega(N)-1\), and write \(c\) for the projected class of a
prime above 2. Genus theory \cite[Theorems 2.1 and 3.1]{I.1-Stevenhagen}
gives \(\dim_{\F_2} G=d\). The prime discriminants
\(p^*=(-1)^{(p-1)/2}p\) give the genus characters with the single
relation \(D\). Each class has a unique positive representative
since \(D<0\). These give the even quadratic characters of
conductor dividing \(N\). The ramified classes generate \(P[2]\)
with product 1, by the ideal of \(\sqrt D\).

For the rest of this section \(C\subset A\) is the subalgebra
generated by \(T_v\) for \(v\nmid2N\). We construct its quotient
\(\mathcal D\) directly on forms. Write \(J_C=J=\ker(C\to\mathcal D)\).

\paragraph{The dihedral quotient.}
After scalar extension there are compatible surjections
\[
 \theta\colon C_{k'}\twoheadrightarrow k'[P],\qquad
 A_{k'}\twoheadrightarrow
       k'[P][Y]/((Y-c)(Y-c^{-1})),\qquad T_2\mapsto Y .
\]
Put \(O=W(k')\). Form the series whose coefficient at \(a\)
is the sum of \(\psi(\mathfrak a)[\mathfrak a]\) over ideals
of norm \(a\), projecting their classes to \(P\).
The extension \(k'/k\) has degree at most two because
\(\zeta+\zeta^{-1}\in k\). If it is quadratic, its generator
sends \(\zeta\) to \(\zeta^{-1}\). Combine this action on
coefficients with inversion on \(P\). Pairing conjugate ideals
shows that the sums belong to the descended \(W(k)\)-order,
which becomes \(O[P]\) by unramified descent. When \(k'=k\)
use \(O[P]\) itself.

The good prime coefficients span this order over \(W(k)\). Indeed Chebotarev
supplies every pair in \(\mu_n\times P\) at degree-one primes.
For \(a\in P\) with \(a\ne a^{-1}\), values \(1,\zeta\) separate \(a,a^{-1}\)
after extension, since \(\zeta-\zeta^{-1}\) is a unit. For
\(a=a^{-1}\) the second value alone suffices. Spanning descends
by faithful flatness. Reduction gives the class algebra
\(\mathcal D\) of dimension \(|P|\) over \(k\).

Applying integral linear functionals gives series \(g\) of weight
one and character \(\chi_D\). Over a splitting field they are
linear combinations of class theta series for \(\psi\) times
characters of \(P\), all nonreal, hence cuspidal
\cite[\S2]{I.1-CI}. The principal binary norm theta series \(\Theta_0\)
has the same weight and character and reduces to 1 by sign symmetry.
Use \(g\Theta_0\) for the first weight-two copy. For the
second, square a lift of the inverse coefficient-Frobenius
conjugate of \(g\). This gives reductions \(\bar g(q)\) and
\(\bar g(q^2)\), respectively. The two copies of the dual
are independent by the odd spanning coefficients.
The ideal Euler factors give the odd actions by multiplication
on the dual, with \(U_p\) corresponding to the ramified class.
At 2 coefficient extraction sends the first copy to
\((c+c^{-1})\bar g(q)+\bar g(q^2)\) and the second to \(\bar g(q)\),
where \(c+c^{-1}\) acts on the functional defining \(\bar g\).
The two-by-two action is cyclic with the indicated monic equation.
This proves the surjections since their target is local with
the specified residual system.

\paragraph{How large can a single cotangent space be?}
Specialise to the cubic systems of Section~\ref{sec:cubicsigns}
with \(D=-N\). Write \(e(A)=\dim_{\F_2}\m_A/\m_A^2\).

\begin{corollary}[Many level primes]\label{cor:growth}
Every such block satisfies
\[
           \dim A\ge 2^{\omega(N)+1},\qquad e(A)\ge\omega(N).
\]
For every \(r\ge1\) infinitely many such fields have \(\omega(N)\ge r\).
\end{corollary}
\begin{proof}
Take all but one level prime in Theorem~\ref{th:free}.
Their involutions generate a group of order \(2^{\omega(N)-1}\)
and \(M\ge2\), giving the length bound. For the second bound,
pass to the dihedral quotient above. The augmentation ideal of
\(k'[P]\) contributes \(\dim_{\F_2}P/P^2=\omega(N)-1\)
cotangent directions by genus theory. Both factors of
\((Y-c)(Y-c^{-1})\) lie in the maximal ideal before quotienting,
so \(Y-1\) adds one more. Extending the residue field preserves
embedding dimension.

For existence take \(f_b=X^3-17X-2b\), \(b\equiv4\bmod56\).
It has no root modulo \(7\) and a simple root at zero modulo \(2\).
Its discriminant \(4\Delta(b)\), with \(\Delta(b)=17^3-27b^2\),
is a square in \(\Q_2\) since \(\Delta(b)\equiv1\bmod8\).
Hence the cubic splits completely there. For squarefree \(\Delta(b)\)
the field discriminant is \(\Delta(b)\), since the index has no
odd factor and the field is unramified at two.

Choose \(r\) distinct primes \(q\nmid 2\cdot3\cdot7\cdot17\)
with \(51\) a square modulo \(q\). A prime divisor of \(51m^2-1\)
with \(m\) divisible by all primes to avoid supplies the next one.
As \(17^3/27=51(17/9)^2\), choose a simple root of \(\Delta\)
modulo each \(q\) and avoid its root lift modulo \(q^2\).
Impose also \(b\equiv1\bmod17\). This gives a progression
\(b=b_0+Ln\) with \(L=56\cdot17\prod q^2\).

For the quadratic sieve (cf.\ \cite[\S1]{I.1-Xiao}), put
\(F(n)=-\Delta(b_0+Ln)\). At the chosen primes its valuation is
one and at \(2,3,7,17\) it is zero. Each other prime \(p\) gives
at most two roots modulo \(p^2\) by simple lifting. Thus excluding
prime squares for \(p\le B\) leaves a density
\(\prod_{p\le B}(1-\rho(p^2)/p^2)\), with \(\rho\) the root count,
bounded below by a positive constant independent of \(B\).
For \(1\le n\le X\) any \(p^2\mid F(n)\) has \(p\le CX\)
for a fixed \(C\). Larger primes than \(B\) therefore remove at most
\[
        2X\sum_{p>B}p^{-2}+2\pi(CX)
\]
values. Choose \(B\) large and then let \(X\) grow, using
\(\pi(CX)=o(X)\). The surviving values are eventually positive
and strictly increasing.
\end{proof}

\subsection{The geometry common to both Fricke arguments}\label{sec:fixed}

For \(D<0\) the auxiliary-prime test fails at \(d=N\)
(Section~\ref{sec:local}). Instead of removing fixed points on a
cover, we now count and orient them on \(X_0(N)\).

The defect of freeness uses the number of fixed points.
Weight lowering uses their local parameters and the action of
ideal isogenies. We establish the geometric input before making
any hypothesis about multiplication by \(T_2\).
Deuring's reduction theorem predicts ordinary reduction for CM
by either order of conductor \(1\) or \(2\) in the split case,
and the loss of the factor \(2\) in the conductor at good reduction
\cite[Theorem 3.9]{I.1-Delfs}. We give a direct argument on the
special fibre to account also for the marking, the multiplicity
of each fixed point and the ideal action.

\begin{lemma}[Fricke fixed points]\label{lem:frickefixed}
Let \(N>4\) be squarefree with \(N\equiv7\bmod8\). On the
geometric special fibre of \(X_0(N)\) at \(2\) the reduced fixed
set of \(w=W_N\) consists of ordinary noncuspidal points.
After fixing a dyadic orientation it is a torsor under
\(\operatorname{Cl}(\Q(\sqrt{-N}))\). At each point a Serre--Tate
coordinate centred at \(1\) transforms by \(q\mapsto q^{-1}\).
The quotient map has different exponent two. Each \(W_d\)
acts by the product of the ramified classes over \(d\).
\end{lemma}

\begin{proof}
Put \(k_0=\Q(\sqrt{-N})\) and denote the reduced fixed set
by \(D_f\). The cusps are paired by complementary divisors.
A fixed pair
\((E,C_N)\) downstairs gives an endomorphism \(\beta\) of
degree \(N\) with kernel \(C_N\) and
\(\beta(E[N])=C_N\). Thus \(\beta^2=[N]b\) for an automorphism
\(b\), and
\[
              (\Tr\beta)^2=N(2+\Tr b).
\]
Since \(N>4\) is squarefree and \(0\le 2+\Tr b\le4\),
\(\Tr\beta=0\), so \(\beta^2=-N\). This is impossible at a
supersingular point. Over the algebraic closure its elliptic
curve would be \(E_0:y^2+y=x^3\). Indeed in a supersingular
Weierstrass equation the \(xy\) coefficient vanishes. Scale the
\(y\) coefficient to one and translate \(x,y\), allowing a linear
term in the change of \(y\). On this model the changes
\((x,y)\mapsto(x+s^2,y+sx+b)\), \(s\in\F_4,\ b^2+b=s^3\),
form a quaternion group by composition. Two generators
\(i,j\) span with \(1,ij\) a quaternion algebra of dimension
four, exhausting the endomorphism algebra by the Tate module
bound. Its norm is anisotropic at 2 by reducing a primitive
sum of four squares modulo 8. Thus \(\beta^2=-N\) would make
\(\beta\) scalar there since \(-N\) is a 2-adic square,
contradicting trace zero.

The points are therefore ordinary. At each such point
the ring \(\Z[\beta]\) extends to \(\mathcal O_{k_0}\).
Indeed \(\beta\) is the identity on \(E[2]\), since it acts
invertibly on the connected and \'etale factors
\(\mu_2,\Z/2\) over the algebraic closure. Thus \(1+\beta\)
factors through multiplication by 2. This gives
\((1+\beta)/2\), generating the maximal order. Choose the sign
of \(\beta\) by fixing its 2-adic eigenvalue on the \'etale
Tate module. This orientation is unique since the ordinary
automorphisms are \(\{\pm1\}\). It is preserved by isogenies
transporting the action and by Frobenius.

At a fixed point a Serre--Tate parameter \(q\) centred at 1
transforms by \(q\mapsto q^{-1}\). Indeed the quotient
isogeny at the point identifies with \(\beta\), and its dual
with \(-\beta\). Their actions on the \'etale Tate module
are opposite units. The deformation pairing and its
functoriality in \cite[Theorem 2.1(2)--(4)]{I.1-KatzST} give the
assertion, since the prime-to-2 marking lifts uniquely.
Put \(t=q-1\). The invariant \(u=q+q^{-1}=t^2/(1+t)\) has
order two, so it is a parameter on the quotient of degree two.
In characteristic two
\[
           \frac{du}{u}=\frac{dq}{q},\qquad
           du=\frac{t^2}{(1+t)^2}\,dt .
\]
Thus the different exponent is two. We will use the logarithmic
identity again in Section~\ref{sec:descent}.

Here are details of the count. The fixed scheme on the smooth
proper integral model is finite flat. Indeed the fibres are
finite, and locally on the special fibre its equation is
\(w(t)-t\) for a smooth parameter \(t\), of order two modulo 2.
Thus the geometric generic count is \(2|D_f|\). In characteristic
zero the same trace argument gives an endomorphism squaring to
\(-N\), with the marked cyclic group its kernel. Conversely this
condition gives a fixed pair. The two signs give the same kernel.
Over \(\mathbb C\) the lattices are precisely those in \(k_0\),
up to homothety, stable under
\(\Z[\sqrt{-N}]=\Z+2\cO_{k_0}\). If \(\Lambda\) is such a
lattice and \(M=\cO_{k_0}\Lambda\), then
\(2M\subset\Lambda\subset M\). In \(M/2M\) both projections
must be nonzero, since 2 splits. The only choices are the
whole plane and the diagonal, both stable. This gives exactly
two lattices per ideal class. Generic fixed points are simple
since a nonidentity involution in characteristic zero has
derivative \(-1\) at a fixed point.

On the special fibre choose the orientation by the \'etale
dyadic eigenvalue as above. The full quadratic order acts.
Its ideal quotients away from \(2N\) act on pairs and principal
ideals act trivially. The action is free. Indeed any returning
quotient gives an endomorphism of the ordinary curve, whose
endomorphism ring is already the maximal quadratic order.
Its kernel determines the ideal. Locally away from \(2N\) the
Tate lattice has rank one over the quadratic order, by the
distinct eigenvalues of \(\sqrt{-N}\) and maximality, so the
annihilator of the ideal kernel is that ideal. Thus a returning
ideal is principal. The count proves transitivity. For \(d\mid N\), \(W_d\)
takes the quotient by the part of \(\ker\beta\) of order \(d\),
the kernel of the product of the ramified prime ideals over \(d\).
The transported endomorphism has the same \'etale orientation.
Its kernel on the \(d\)-part is the dual subgroup, since
\(\beta^2=[-N]\), and on the complementary part it is the image
of the old kernel. Thus \(W_d\) acts by that ideal class.
Only \(1,w\) fix any one of these points by genus theory.

\end{proof}

\subsection{The defect of the Fricke sign}\label{sec:defect}

We first keep the whole curve. This separates the reason
Fricke can fail to act freely from the choice of a residual
system. Let \(N>4\) be squarefree, \(N\equiv7\bmod8\), and
write \(D_f\) for the reduced geometric fixed set. Put
\[
 S=H^0(X_0(N)_{\overline{\F}_2},\Omega^1),\qquad
 u=1+W_N,\qquad \widehat H(V)=\ker(u|V)/uV
\]
for a space \(V\) in characteristic two with Fricke action.
We use the good odd operators \(T_v\), \(v\nmid2N\), to
localise. The formula also records \(T_2\).

\Needspace{10\baselineskip}
\begin{theorem}[Fricke quotient]\label{th:frickequot}
There is a Hecke-equivariant isomorphism
\[
 \widehat H(S)\ \simeq\
 \ker\left(\overline{\F}_2[D_f]\xrightarrow{\ \sum\ }\overline{\F}_2\right).
\]
On the class torsor of Lemma~\ref{lem:frickefixed}, \(T_v\)
acts by zero for \(v\) inert in \(k_0=\Q(\sqrt{-N})\) and by
the sum of the two ideal translations above \(v\) for \(v\)
split. On basis points \(T_2\) acts by the squaring map on
geometric points and \(W_d\) by its permutation of \(D_f\).

In particular a good odd summand with absolutely irreducible
non-dihedral residual representation is free over
\(\overline{\F}_2[\langle W_N\rangle]\). The same holds for
any refinement by \(T_2\). No auxiliary prime is required.

For the system of Section~\ref{sec:negative}, on the full
algebra \(A\) we have \(u=1+\prod_{p\mid N}U_p\) modulo two
and, after scalar extension,
\[
           \widehat H(A)\simeq\mathcal D\oplus\mathcal D ,
       \qquad \dim A=2|P|+2\dim uA .
\]
The good odd traces act on both copies by the class projection
of Section~\ref{sec:negative}. In particular
\(J_C\ker(u|A)\subset uA\).
\end{theorem}

\begin{proof}
\emph{Residues with moving poles.}
The smooth integral model identifies \(S\) with the reduced
cusp lattice by the expansion test and duality.
Put \(k=\overline{\F}_2,\ w=W_N\). Lemma~\ref{lem:frickefixed} gives
\(\operatorname{ord}_t(w(t)-t)=2\) at each fixed point
in a centred parameter \(t\). The lower jump is one.
For the resulting global module see the cyclic case of
\cite[Theorem 1.1 and the discussion of Valentini--Madan]{I.1-BCKdiff}. To locate its exceptional
summands for Hecke, allow any finite \(w\)-stable pole set
\(B\supset D_f\). The \hyperref[par:equidiff]{residue sequence}
has free middle term for every such \(B\). Hence
\[
 k[D_f]^0\xrightarrow{\sim}\widehat H(k[B]^0)
       \xrightarrow{\sim}\widehat H(S),\qquad
 a\longmapsto[(1+w)\omega_a],
\]
where \(\omega_a\) lifts the residues. For the first arrow
include fixed points. Its inverse restricts invariant vectors
to \(D_f\), since a pair contributes zero to the sum and
is a norm even in \(k[B]^0\). Indeed, add one fixed point to
a single member before taking its norm. The second arrow is
the connecting map, an isomorphism by freeness. These maps
commute with enlarging \(B\).

\emph{Moving the correspondence.}
Apply the pullback and trace defining \(T_v\), \(v\nmid2N\),
to a lift with poles on \(D_f\). All neighbours are ordinary,
and both maps are \'etale there. The result has at worst simple
poles on a larger stable set. Since the correspondence commutes
with \(w\), the same connecting map computes its action by
retaining just the fixed residues.

At a fixed pair the residue sum over order-\(v\) subgroups
cancels on nonstable pairs exchanged by the endomorphism
\(\sqrt{-N}\). Its prime-to-\(v\) isogeny identifies the two
targets up to Fricke. The remaining terms act on the torsor
by the two inverse ideal translations when \(v\) splits,
and give zero when \(v\) is inert. All normalising factors
reduce to one. This proves equivariance for the good odd primes.

\emph{The operator at 2.}
Every \(W_d\) commutes with \(w\) and permutes the poles,
so equivariance follows from functoriality of residues.
For \(T_2\) let \(\Phi\) square coefficients relative to the
\(\F_2\)-model and let \(\operatorname{Car}\) denote Cartier.
In a separating variable \(t\) the rule is
\[
 \operatorname{Car}((a^2+b^2t)\,dt)=b\,dt .
\]
Indeed \(1,t\) form a basis over squares. For \(z=A^2+B^2t\)
this rule kills \(dz\) and sends \(z\,dz\) to \(dz\), so
it is independent of the variable since \(\operatorname{Car}(b^2\omega)=b\operatorname{Car}(\omega)\). It preserves logarithmic poles and takes the
square root of their residues by Laurent expansion.
At the rational cusp infinity, \(\operatorname{Car}\Phi\) replaces
\(a_n\) by \(a_{2n}\) in the expansion against \(dq/q\).
Thus it agrees on \(S\) with \(T_2\). On \(V_{D_f}\) it commutes
with \(w\) and carries the residue at \(x\) unchanged to
the point obtained by squaring its coordinates. This proves
the asserted action. We make no assertion about \(U_p\) on
the entire old space for \(p\mid N\).

\emph{Localising the fixed set.}
Choose an origin on the torsor. Write the class group as
\(H_0\times P\) with \(H_0\) of odd order. The regular class
module contains one copy of the regular \(P\)-module for
each character \(\chi\) of \(H_0\). The sum-zero condition
replaces just the trivial-character copy by its augmentation
ideal. On the \(\chi\)-copy a split prime of class
\((a,d)\in H_0\times P\) acts by
\[
                     \chi(a)d+\chi(a)^{-1}d^{-1}.
\]
Its residual value is \(\chi(a)+\chi(a)^{-1}\). For
\(\chi=1\) every good odd trace is zero. Otherwise the
traces are those of the induction of \(\chi\) from \(k_0\).
These systems cannot coincide with the traces of an absolutely
irreducible non-dihedral representation, by Chebotarev and
Brauer--Nesbitt. Here the determinants all equal one, so
traces determine the characteristic polynomials, including
in the zero-trace case represented by \(1\oplus1\).

Projectors commuting with \(w\) commute with the formation
of \(\widehat H\). Outside this support the quotient is zero,
so all Jordan blocks of \(u\) have size two. This proves
freeness, also on each \(T_2\)-summand.

For the system in Section~\ref{sec:negative}, Chebotarev
tests every \(a\), so independence of the characters of
\(H_0\) selects precisely \(\psi,\psi^{-1}\). They are
distinct since \(n>1\) is odd. Inverting the group basis on
the second summand identifies both actions with the class
projection. The same section shows that the good odd
projector is already the full projector. Coefficient duality
transfers the result to \(A\) since Fricke acts by the level
product modulo two on the new summand and the regular class
algebra is self-dual via the coefficient of the identity in
a product. Finally \(u^2=0\) gives the length formula.
\end{proof}

\begin{corollary}[Congruences between opposite Fricke signs]\label{cor:frickesigns}
Let \(M\) be a Fricke-stable integral cusp summand over
\(\cO=W(k)\), \(k\) finite of characteristic two. Put
\(M^\pm=\ker(W_N\mp1|M)\). With bars denoting images in
\(\bar M=M/2M\), we have
\[
 \frac{M}{M^++M^-}
 \ \xrightarrow[\ \sim\ ]{\ 1+W_N\bmod 2\ }\ u\bar M
 \ =\ \overline{M^+}\cap\overline{M^-}.
\]
This respects operators commuting with Fricke. The common
dimension is \((\operatorname{rank}_{\cO}M-\dim_k\widehat H(\bar M))/2\).
For one system of Section~\ref{sec:negative} it is
\(\tfrac12\dim_k A-|P|\). For a non-dihedral summand as in
Theorem~\ref{th:frickequot} it is half the lattice rank and
\(M\) is free over \(\cO[\langle W_N\rangle]\).
\end{corollary}

\begin{proof}
Both signs together contain \(2M\), since
\(2x=(1+W_N)x+(1-W_N)x\). If \((1+W_N)x=2y\),
torsion freeness gives \(y\in M^+\) and \(x-y\in M^-\).
This proves the kernel assertion. The two signed sums have
the same reduction. Conversely, if \(a\in M^+\) and \(b\in M^-\)
have the same reduction, then \(x=(a-b)/2\in M\) satisfies
\((1+W_N)x=a\). Rank-nullity gives the dimension formula.
Apply Theorem~\ref{th:frickequot}, using coefficient duality
on the dihedral block. In the free case lift a modular free
basis. Nakayama gives a surjection and equal lattice ranks
make it an isomorphism.
\end{proof}

\paragraph{A non-dihedral block at \(127\).}
Set \(h=X^3+X^2+1\) over \(\F_2\) and fix a root \(\alpha\)
in \(k=\F_8\).
We claim the part with residual \(T_3=\alpha\) is one block,
with full order
\[
 W(k)[T_3]=W(k)[W_{127}]
 \simeq \{(a,b)\in W(k)^2:a\equiv b\bmod2\}.
\]

The checker \texttt{check\_fricke\_127.py} factors the cusp
polynomial of \(T_3\) as \(g f\), with \(g=X^3+3X^2-3\) and
\(f=X^7-3X^6-12X^5+39X^4+26X^3-128X^2+64X+16\).
On \(\ker g(T_3)\) the determinants of \(T_3,T_5,T_7\)
are \(3,-1,3\). Since \(g,f\) reduce to \(h,X^4h\), the
\(\alpha\)-lattice has rank two over \(W(k)\).
Now 3 is inert in \(\Q(\sqrt{-127})\). Thus \(T_3\) acts by
zero on the residue module and invertibly on this summand.
Lifting gives a free line over \(W(k)[\langle W_{127}\rangle]\).
As all forms are new, \(W_{127}=-U_{127}\). The full order
contains the group ring and acts by its module endomorphisms
on this line, so equals it. Evaluation at the two signs gives
the displayed local order.

For the generator assertion, let \(a,b\) be the simple lifts
of \(\alpha\) in \(g,f\), respectively. Since
\(f\bmod g=82X^2+136X-176\), we have \(f(a)/2\equiv\alpha^2\).
The factor \(f(X)/(X-b)\) is a unit at \(a\), so \(a-b\)
generates \(2W(k)\). Thus \(T_3\) generates the order.

Reducibility over \(\overline{\F}_2\) would give two odd-order
characters unramified at 127 by unipotent inertia
\cite[Theorem 3.1(e)]{I.1-DDT}, hence trivial by class field theory
since unramified outside 2. The trace at 3 excludes this. If the image were dihedral,
the inducing quadratic field would be unramified outside
\(2,127,\infty\), and all three primes \(3,5,7\) would split
by the nonzero traces on the cubic factor. The nonsquare bits
of \(-1,2,127\) at these primes are the rows
\((1,1,0),(0,1,1),(1,0,0)\), of rank three.
This excludes every such field.

As a check, the script saturates the two sign spaces on
coefficients \(a_1,\ldots,a_{19}\). These detect integrality
at 2 since a nonzero differential in genus ten cannot vanish
to order 19. The combined lattice has three Smith factors
\(2\) and seven units, giving one congruence dimension per
root of \(h\) and exhausting the global count
\((10-5+1)/2=3\) since the class number is five.

\subsection{Weight lowering by Fricke cancellation}\label{sec:descent}

We now need a map out of \(J/J^2\) that detects a whole
copy of \(L\). The Fricke quotient describes \(\ker u/uA\).
To get the required map we prescribe Fourier coefficients. We use
the negative discriminant hypotheses of
Section~\ref{sec:negative}. Write \(J\) for the kernel of the odd trace map to
the descended class algebra \(\mathcal D\). Take
\(L=\mathcal D/(c+c^{-1})\), write \(a_n\in L\) for the
projected ideal sums and put \(E=L[\delta]/\delta^2\).
Let \(\xi(n)=(n-1)/2\bmod2\) for odd \(n\), the additive
character of \(\Q(i)\). Choose a good prime \(\ell\) split in
\(k_0\) with \(\psi(\mathfrak l)=\zeta\) at one prime over it.
Then \(T_\ell\) is a unit on every conjugate system.

Here \(h,j\) are the first diagonal and lower left entries of
\(H=\rho(\tau)-I\) for inertia corresponding to \(-1\) by local
reciprocity. The assertion on these entries will be independent
of the matrix basis because the twisted inertia image is scalar.

\begin{theorem}[Scalar descent]\label{th:frickecancel}
For the same odd-order induction of Section~\ref{sec:negative} assume \(T_2J\subset C\).
For each \(k\)-linear functional \(\lambda:L\to k\) there is a
weight-two cusp form in this block over \(k\) with coefficients
equal to \(\xi(n)\lambda(a_n)\) at odd indices \(n\). Thus
\[
  \Phi\colon C\longrightarrow E,\qquad
  \Phi(T_v)=(1+\delta\xi(v))a_v\quad(v\nmid 2N)
\]
is well defined. It sends \(h,j\) to \(\delta,0\).
\end{theorem}

The proof has three steps. A divided bracket realises the prescribed
odd coefficients in weight four. A correction by a square changes
only the even coefficients. We translate the existence of a
correction into the residue test \eqref{eq:ssobstruction} and show
that the hypothesis \(T_2J\subset C\) reduces the test forms to
class series. Finally Fricke turns the sum over supersingular
points into a sum at the ordinary fixed points of
Lemma~\ref{lem:frickefixed}. There the factor \(c+c^{-1}\)
acts by zero on the prescribed coefficients.

\begin{proof}
The untwisted term already descends. Every polynomial in good
traces is a linear combination of good \(T_n\) by the Hecke
recursions, which also hold for the twisted sums since the twist
squares to one. The coefficient pairing therefore tests every
linear reading of the remaining term. The issue is the field
of definition of that reading.

\emph{Work over the binary field first.}
Let \(f_k=[k:\F_2]\). Use the sum of the \(f_k\) conjugate
projectors, defined over \(\F_2\). Its binary class algebra is
\(\mathcal D\) with scalars restricted to \(\F_2\). Indeed
after extension its components correspond to the distinct trace
systems of \(\psi^{2^i}\), \(0\le i<f_k\), by the odd projector
of Section~\ref{sec:negative}. The same convention applies to
\(C,J,L,E\) until we return to one component. The inclusion
\(T_2J\subset C\) holds throughout this orbit by conjugacy.

For the next steps take a binary functional \(\ell_0:L\to\F_2\).
It lifts to a \(\Z_2\)-linear functional on the class order, by
lifting a \(k\)-linear functional and taking the unramified
coefficient trace. This gives every binary functional by the
perfect trace pairing. We postpone scalar extension because the
divided bracket uses \(\bar f(q^4)=\bar f^4\).

\emph{A weight-four realisation.}
Apply the lifted functional to the ideal sums to get a
weight-one form \(f\) reducing to \(\sum_n\ell_0(a_n)q^n\).
With \(a=\Theta_0\) the principal
norm theta series and \(\partial=q\,d/dq\), put
\[
 \mathcal Q=\tfrac12\bigl(a\partial f-f\partial a-a^3 f+f^4\bigr).
\]
The first two terms form a Rankin--Cohen bracket. Differentiating
the slash laws cancels the extra terms at every cusp. Thus \(\mathcal Q\)
is cuspidal of weight four, level \(N\) and trivial character.

Since \(c=c^{-1}\) in \(L\), the weight-one trace at 2 vanishes.
The ideal recursion gives \(\bar f_{2n}=\bar f_{n/2}\), with
nonintegral subscripts read as zero. The even part of \(\bar f\)
is \(\bar f(q^4)=\bar f^4\). As \(a\equiv1\bmod2\), the numerator
is even. At odd \(n\) the fourth power contributes zero modulo 4
by cyclic permutation of the four indices. Write \(a=1+2b\).
For \(i+j=n\) the correction to \(\partial f-f\) in the other
terms is \(2(i-j-3)f_i b_j\bmod4\), again zero. Thus
\(\overline{\mathcal Q}\) has exactly the prescribed odd coefficients.

\emph{Corrections on the doubled supersingular divisor.}
For restriction to the reduced divisor at full level compare
\cite[\S2.1]{I.1-Ghitza}. We also need the first derivatives and
the action on the quotient by part of the diamonds.
To include levels with elliptic points take \(X_1(N)\)
modulo the Sylow 2-subgroup of the diamonds, including
\(-1\), and call the resulting curve \({\mathsf X}'\). Its remaining
diamond group \(\Delta\) has odd order. The effective
2-subgroup acts freely. Indeed \(N\equiv7\bmod8\) has a prime
factor \(3\bmod4\), excluding a square root of \(-1\). An
automorphism of effective order two stabilising the level
would give such a root on the cyclic subgroup. At the cusps
use squarefreeness as in Section~\ref{sec:cover}. Thus \({\mathsf X}'\) is smooth,
with the Hodge bundle twisted by \(\chi_{-N}\) descending
to a bundle \(\mathcal L\), since \(-1\) acts trivially.
Kodaira--Spencer gives \(\mathcal L^2=\Omega^1(C_\infty)\),
normalised at the Tate curve by \(dq/q\). Use the same
character twist on the residual diamond action. It reduces
to the trivial character. In characteristic two take
\(\Delta\)-invariants throughout. Invariant regular differentials
are precisely those on the coarse curve, by tame descent
(locally use a parameter raised to an odd ramification index).
They lift in weight two by base change. These conventions
include level 345991, where both prime factors are \(1\bmod3\).

Write \(S_i=H^0({\mathsf X}'_{\F_2},\mathcal L^i(-C_\infty))\).
The integral sections used here extend from the Tate cusp by
the irreducible special fibre, as in Section~\ref{sec:cover}.
The section \(A_1=\bar a\) is the Hasse invariant by its expansion.
Write \(\Sigma\) for its simple zero divisor. A weight-four
cusp form with zero odd coefficients is exactly a square from
\(S_2\). Indeed divide it by \(A_1^4\). The resulting function
has zero differential by its expansion, hence is a square
in the function field over the perfect ground field. Its
square root has poles of order at most two along \(\Sigma\)
and vanishes at the cusps. Multiplying by \(A_1^2\) gives the
assertion. Both squaring and multiplication by powers of
\(A_1\) commute over \(\F_2\) with the good odd Hecke operators,
on invariants by the expansion formulas. Thus it suffices
to solve for a correction \(H\in S_2\) satisfying
\[
                  H^2|_{2\Sigma}=\overline{\mathcal Q}|_{2\Sigma}
\]
before projecting. The quotient \((\overline{\mathcal Q}+H^2)/A_1^2\)
is then regular and cuspidal.

\emph{First derivatives.}
At a geometric supersingular point use the local family
\[
             y^2+txy+y=x^3,\qquad \omega=dx/(2y+tx+1).
\]
In characteristic two the Hasse coefficient is \(t\), as one
sees by applying Cartier to \(dx/(tx+1)\). The supersingular
curve is \(E_0\) of Lemma~\ref{lem:frickefixed}.
Prime-to-2 level lifts uniquely in the strict local family.
The simple Hasse coefficient makes \(t\) a parameter by
smoothness and the formal inverse function theorem. Use this
frame at every point, fixing a local generator for the level.

Write \(\operatorname{KS}(\omega^2)=dt/\upsilon(t)\), with \(\upsilon\) a
unit. The change \(x\mapsto\zeta_3 x,\ t\mapsto\zeta_3^{-1}t\)
for a primitive cube root of unity multiplies \(\omega\) by
\(\zeta_3\). Hence \(\upsilon\) is a series in \(t^3\), independent of
the level structure. In these coordinates the bracket in
\(2\mathcal Q\) is \(\upsilon(af'-fa')\), where primes denote \(t\)-derivatives.
This follows also by writing the bracket as \(a^2d(f/a)\)
using Kodaira--Spencer. The derivative of the numerator at
zero is divisible by 4. Indeed \(\upsilon'(0)=0\), \(a(0)\) is even,
\(f''(0)\) is even and \(a''(0)\) is divisible by 4 since
\(\bar a=t\). The terms \(-a^3f+f^4\) have the same divisibility
after differentiation. Thus \(\overline{\mathcal Q}\) has zero linear term
at every point. A square also has zero linear term.
This is why the remaining conditions involve only the values.

\emph{The global condition on the values.}
Write \(K_x=(\upsilon a')(x)\) at \(x\in\Sigma\), reduced modulo 2.
In our frames this is a common nonzero constant. The following
condition is necessary and sufficient:
\begin{equation}\label{eq:ssobstruction}
   \mathcal E_\Sigma(\overline{\mathcal Q},g)=\sum_{x\in\Sigma}
         \frac{\overline{\mathcal Q}(x)g(x)^2}{K_x^2}=0
             \qquad(g\in H^0({\mathsf X}'_{\F_2},\mathcal L)).
\end{equation}
Indeed, for prescribed values \(b_x=\sqrt{\overline{\mathcal Q}(x)}\),
the conditions on a regular differential are
\(\sum b_xg(x)/K_x=0\), by the residues of \(Hg/A_1\).
They suffice by Riemann--Roch. The kernel of restriction on
differentials is \(H^0(\Omega^1(-\Sigma))\), so the image has
codimension \(h^0(\mathcal L)-1\), exactly the rank of the
conditions since only multiples of \(A_1\) vanish on \(\Sigma\).
Squaring gives \eqref{eq:ssobstruction}. This argument works
over the algebraic closure, and the restriction problem descends
by linear algebra since the square roots are unique.

\emph{Which test forms are needed?}
Work on \(\Delta\)-invariants. Reversing a marked isogeny
by its dual returns the marking \(vP\) in place of \(P\).
The resulting diamond acts trivially here.
The pairing in \eqref{eq:ssobstruction} moves a good \(T_v\)
from one argument to the other. In the supersingular frames,
an isogeny with differential multiplier \(u\) contributes
\(u^4\) in weight four. Its dual contributes \(u^{-2}\)
after squaring in weight one. These agree since \(u^3=1\).
Indeed the isogenies between copies of \(E_0\) are defined
over \(\F_4\), since the fourth-power Frobenius is \([-2]\)
by the point count over \(\F_2\). Reversal by duality pairs
the edges with multiplicities since the level stabilisers are
only \(\{\pm1\}\) on the marked cover. The usual factor \(1/v\) is one modulo 2.

Modulo squares, \(\overline{\mathcal Q}\) lies in the prescribed binary orbit.
Indeed its odd coefficients read the \(\delta\) part of the twisted
ideal sums by \(\ell_0\). For each \(v\nmid2N\) the good Hecke
recursion acts on those sums by \((1+\delta\xi(v))a_v\) in \(E\).
Any binary polynomial in the good operators that vanishes on
the residual system thus acts through the radical of \(E\).
Its \(2|P|\)-th power kills the odd part since
\(\dim_k E\le 2|P|\).
The complementary projector therefore kills the odd part.

The residue description makes the pairing invariant under
simultaneous diamond translation. Since \(|\Delta|\) is odd,
we may average both the test forms and the corrections. On invariants the pairing kills
squares, so it suffices to test the corresponding weight-one
summand \(V_1\). This summand is
cuspidal because \(T_\ell\) acts invertibly and kills the
cusp constants on invariants. Indeed at each squarefree
level cusp the prime-to-level isogenies preserve its divisor
label and contribute \(\ell+1\) equal terms modulo 2.

The two copies \(A_1 V_1,V_1^2\) in weight two meet trivially.
Indeed if \(A_1g\) has only even terms, \(g/A_1\) is a square
with at most simple poles, hence constant and then zero by
cuspidality. For \(x\in J\) both \(x,T_2x\) belong to \(C\).
As \(T_2\) sends \(g^2\) to \(A_1g\) by coefficient extraction,
\[
           (T_2x)g^2=A_1(xg)\in V_1^2\cap A_1V_1 .
\]
Here the binary odd algebra acts on both copies by the good
recursions. Both lie in the prescribed orbit by the uniqueness
proved in Section~\ref{sec:negative}. Thus \(J\) kills \(V_1\).
The odd coefficients of \(A_1g\) determine \(g\), and all odd
operators belong to \(C\). Hence
\[
              \dim_{\F_2} V_1\le\dim_{\F_2} C/J=f_k|P|.
\]
The binary class series give equality. Indeed their odd
coefficients separate the binary dual by the class quotient,
or by extending to the \(f_k\) components and using the good
projectors. Each component of \(V_1\) after scalar extension
is cyclic over the corresponding group algebra, since taking
the identity coefficient of a product gives a perfect pairing.

\emph{Removing the integral lifts by residues.}
Choose an integral lift \(\tilde g\) as above. The divisor of
\(a\) consists, after unramified extension, of simple lifts
\(\tilde x\) of the points of \(\Sigma\) by Hensel's lemma.
Write \(\tilde K_x=(\upsilon a')(\tilde x)\) and set
\[
 R_x=\frac{f(\tilde x)^2\tilde g(\tilde x)}{\tilde K_x}.
\]
The residue theorem applied to \(f\tilde g^2/a\) and
\(f^2\tilde g/a\), both differentials regular at the cusps, gives
\[
 \sum_x\frac{f(\tilde x)\tilde g(\tilde x)^2}{\tilde K_x}=0,
                       \qquad \sum_xR_x=0 .
\]
At a zero of \(a\), the numerator \(2\mathcal Q\) equals
\(-\tilde K_x f(\tilde x)+f(\tilde x)^4\).
Multiply by \(\tilde g(\tilde x)^2/\tilde K_x^2\) and sum.
The first term disappears. The second gives
\(\sum R_x^2=-2\sum_{x<y}R_xR_y\).
This is an equality over the unramified integer ring. The
individual \(R_x\) need not be even. It is the square of the
zero sum that makes the sum of squares divisible by 2.
Cancel 2 from the summed equality in that torsion-free ring
and only then reduce. Thus the obstruction is
\[
        \mathcal E_\Sigma(\overline{\mathcal Q},g)=
        \sum_{x<y} r_xr_y,\qquad
        r_x=\bar f(x)^2 g(x)/K_x .
\]
In particular the test depends only on the two reduced
weight-one evaluations. The division used the sum of the
integral residues. Individual terms need not be even.

\emph{Pairing the supersingular residues.}
The numbers \(r_x\) are the residues of
\[
 \omega=\frac{\bar f^{\,2}g}{A_1}
       =(\bar f/A_1)^2(g/A_1)\,\Omega,\qquad
 \Omega=\operatorname{KS}(A_1^2).
\]
All ratios of class forms to \(A_1\) are Fricke invariant.
Indeed for a binary ideal norm lattice with Gram matrix \(G\),
\(\det G=N\), the matrix \(NG^{-1}\) is integrally equivalent
to \(G\) by rotation through a right angle. Poisson summation
gives the same factor \(\sqrt N\,\tau/i\) under
\(\tau\mapsto-1/(N\tau)\) for each theta series, including
\(a\). This proves invariance of the ratios of the integral
linear combinations in Section~\ref{sec:negative}, hence also after reduction.
The differential \(\Omega\) is invariant by functoriality
of the Hasse invariant and Kodaira--Spencer under the
degree-\(N\) isogeny, whose degree is one in the residue field.

Work over the algebraic closure, choosing a primitive \(N\)-th
root for the Fricke lift \(w\) on \({\mathsf X}'\). The Weil pairing
gives the dual generator up to our subgroup, \(w^2=1\), and
\(w\) inverts \(\Delta\). By Lemma~\ref{lem:frickefixed}
every fixed pair downstairs is ordinary. Above it the marking
is unramified since the only automorphisms are \(\{\pm1\}\).
The fibre is a torsor under the odd group \(\Delta\), so
inversion followed by translation has exactly one fixed point.

It follows that the \(r_x\) occur in equal pairs. Thus
\[
           e_2((r_x))=\left(\sum_{\Sigma/w}r_x\right)^2 .
\]
The half sum requires care. The invariant differential
\(\omega\) descends through the separable quotient by \(w\).

At the unique fixed lift, the lemma gives
\(u=q+q^{-1}\) and \(du/u=dq/q\). Hence the descent of the nonvanishing
differential \(\Omega\) has a simple pole. Its residue is
one. Indeed Cartier fixes \(\Omega\) by its Tate expansion
\(dq_{\rm Tate}/q_{\rm Tate}\), and commutes with separable
pullback. The nonzero residue downstairs is therefore fixed
by square root.

The residue theorem on the quotient now gives the exact
remaining test. Write \(\mathcal F\) for the ordinary fixed
pairs downstairs and \(v_g=(g/A_1)|_{\mathcal F}\). Then
\begin{equation}\label{eq:frickehalf}
        \sum_{\Sigma/w}r_x
        =\sum_{x\in\mathcal F} v_{\bar f}(x)^2v_g(x)
        =\langle Fv_{\bar f},v_g\rangle ,
\end{equation}
where \(F\) is pullback by squaring the geometric points and
the pairing is the ordinary sum of products. The final equality
uses rationality over \(\F_2\). There are no cusp residues by
cuspidality. Each supersingular pair contributes just one
residue downstairs because it is unramified.

\emph{The two orientations.}
We describe the operators on \(\mathcal F\) needed to
evaluate \eqref{eq:frickehalf}. Give each fixed pair the orientation
of Lemma~\ref{lem:frickefixed} and write \(\beta\) for the corresponding
endomorphism with square \(-N\).

For a good odd prime \(v\), the action on the ratios is
the sum over order-\(v\) subgroups. The Hasse invariant
identifies the frames and the normalising factor reduces to one.
The nonstable subgroups cancel in pairs. In fact \(\beta\)
acts projectively as an involution, and for a subgroup \(D\)
the isogeny induced by \(\beta\) from \(E/D\) to \(E/\beta D\)
is the Fricke isogeny with the transported level. The two
ratios agree. For inert \(v\) no subgroup remains. For
\(v=\mathfrak v\bar{\mathfrak v}\) split, the two stable
lines are the kernels of the two ideals, giving
\[
             v_{T_vg}=(S_{\mathfrak v}+S_{\mathfrak v}^{-1})v_g .
\]
Indeed the \(v\)-torsion has the two distinct eigenlines
of \(\beta\), and quotient by either transports the order
and the kernel of \(\beta\). The operators are pullbacks by
the ideal quotients, inverse since their product is the
quotient by \(E[v]\). They commute with each other and with
\(F\), by composing the coprime kernels and transporting
the orientation.

Choose an odd prime ideal representing the class of a prime
above 2, of rational prime norm \(b\nmid 2N\), by Chebotarev.
Its two permutations are \(F,F^{-1}\) in some order.
To see this directly, multiply the ideal by the conjugate
dyadic prime to get a principal ideal. The two coprime
kernels together are the kernel of its generator, so the
composition gives the original marked pair. Of the two
dyadic kernels the connected one gives relative Frobenius
and the other its inverse on pairs. Section~\ref{sec:negative} therefore gives
\[
                 (F+F^{-1})v_{\bar f}=v_{T_b\bar f}=0,
\]
because \(\psi\) is trivial at 2 and
\(c+c^{-1}=0\) in the truncation.

Only now extend the bilinear pairing in \eqref{eq:frickehalf}.
Put \(S=S_{\mathfrak l}\). On the evaluations of the \(i\)-th
trace system, \(S+S^{-1}\) has generalised eigenvalue
\(\zeta^{2^i}+\zeta^{-2^i}\). These values are distinct as
\(i\) ranges over the trace orbit. Since \(S+S^{-1}\) is
self-adjoint, the different components are orthogonal. Also
\(F\) commutes with \(S\) and preserves them.

On one component write \(v_g=v_g^++v_g^-\) for the generalised
eigenspaces of \(S\) with eigenvalues
\(\zeta^{2^i},\zeta^{-2^i}\). They are distinct and each space
is totally isotropic, since the adjoint of \(S\) is \(S^{-1}\).
The projections commute with \(F\) and with the surviving ideal
correspondences. Put
\[
             \mathcal P_{\pm}(h,g)=\langle F^{\pm1}v_h^+,v_g^-\rangle .
\]
Both pairings are symmetric on this component of \(V_1\).
Indeed every good odd operator moves across the pairing by
the permutation formula, so they are balanced over the class
algebra. On a cyclic module over a commutative ring a balanced
bilinear form is symmetric, by moving both multipliers to a
single cyclic generator. Thus
\[
 \begin{aligned}
 \langle Fv_{\bar f},v_g\rangle
   &= \mathcal P_+(\bar f,g)+\mathcal P_-(g,\bar f)\\
   &=\langle (F+F^{-1})v_{\bar f}^+,v_g^-\rangle=0 .
 \end{aligned}
\]
This proves the vanishing component by component, hence for
the original binary pairing. No evaluation at a chosen fixed
point is needed.

\emph{Returning to the kernel.}
The corrected form descends by \eqref{eq:ssobstruction}.
Projection to the binary orbit preserves the prescribed odd
part by the same Hecke recursion. For a given \(k\)-linear
\(\lambda\), take \(\ell_0=\operatorname{Tr}_{k/\F_2}\circ\lambda\).
After extension to \(k\) the odd part is the sum of the conjugate
readings. Project to the chosen trace system. Its projector acts
as one on the corresponding twisted sums and zero on the others,
since the coefficient algebras are local and the projectors
are idempotent. We recover \(\xi(n)\lambda(a_n)\) at every odd
index. This proves descent of \(\Phi\), which respects the
coefficient field by uniqueness of the lifts of finite-field
elements through a nilpotent ideal.

We have \(\Phi(h)=\delta,\ \Phi(j)=0\).
Indeed make the simultaneous trace calculation in the block
and the twisted representation. Chebotarev gives all word
traces by good primes since the two images are finite.
The matrix coordinates of Section~\ref{sec:orders} are obtained by the trace
pairing and inverses of units. These inverses are polynomials
in the joint image since the radicals are nilpotent. On the
twisted side the chosen inertia acts by the scalar \(1+\delta\)
in every basis. Reduction modulo \(\delta\) is the class
projection, so \(J\) maps to \(\delta L\) and \(J^2\) to zero.
The coefficient of \(\delta\) therefore gives a
\(\mathcal D\)-linear map \(J/J^2\to L\).
\end{proof}

\subsection{Higher weight and prime powers}\label{app:sign}

In higher weight the cusp bundle itself has vanishing first
cohomology, so we can omit the residue step.

\begin{theorem}[Even weights and exact divisors]\label{th:weights}
Let \(N\ge5\) be odd and \(2\kappa\ge2\) an even weight with trivial
character. Take a residual system of the good Hecke operators
on the cusp lattice at \(\Gamma_0(N)\) in characteristic two.
Let \(H\) be a subgroup of the group of exact divisors
\(d\parallel N\), meaning \(\gcd(d,N/d)=1\), with no nonidentity
square. Suppose \(l>3\) is prime to \(N\), \(X_1(Nl)\) has
genus at least two, \(l\equiv3\bmod4\), \((-d/l)=-1\) for
\(1\ne d\in H\), and the residual \(T_l\) is nonzero.
For weight two and nonsquarefree \(N\), also suppose a good
odd \(s\equiv1\bmod N\) has nonzero residual \(T_s\).
Then the good cusp summand is free over the residue group ring
of \(H\), with equal multiplicities for all signs of \(H\).

If every lift is new at every level prime and every element of
\(H\) is supported on primes occurring to the first power in
\(N\), the full projector is unique and the reduced local Hecke
algebra is free for multiplication by the involutions.
\end{theorem}
\begin{proof}
For exact divisors the matrix calculation of Section~\ref{sec:cover} still
applies, using the full prime powers in the congruences. Multiplication
of cosets uses \(dd'/\gcd(d,d')^2\). The nonsquare condition
separates their determinant square classes on \(H\).
The trace obstruction at an interior fixed point is unchanged.
At a cusp, if \(p^a\parallel d\), the truncated valuation \(v\)
of its primitive denominator at \(p\) becomes \(a-v\).
Indeed the off-diagonal parameters \(b,c\) in \(w_d\) are
units at \(p\). For \(0<v<a\) the image entries have valuations
\(v,a\) before dividing by content, with the endpoint cases
following from the same matrix. Some \(a\) is odd, so there is
no fixed cusp. For a diamond fixing a cusp the diagonal entries
of a stabilising matrix are the same sign modulo every prime
of \(Nl\). The kernel of reduction from units modulo \(Nl\)
to units modulo its radical has odd order. Thus an involutory
effective diamond cannot fix a cusp. The elliptic and reduction
arguments of Section~\ref{sec:cover} now give the same free action of \({\Pi}\).

For \(\kappa>1\) the cusp bundle on \(X=X_1(Nl)\) with
reduced cusps \(B_X\) is
\((\Omega_X^1)^{\otimes\kappa}((\kappa-1)B_X)\), by the
Tate expression \(f(q)(dq/q)^\kappa\) and the same integral
expansion test. Its degree exceeds \(2g(X)-2\), giving base
change and vanishing \(H^1\). Take a rational differential
from \(X/\Pi\) to represent the canonical class equivariantly.
Freeness of the action makes the divisor congruence in
\cite[Theorem 2.1(a)(ii)]{I.1-Koeck} vacuous, giving free sections
and then the trivial-character assertion by the orbit sums
of Lemma~\ref{lem:middle}.

The determinant-normalised slash action gives
\(f|w_l=l^\kappa f(q^l)\), so the same coset sum gives
\[
 \operatorname{Tr}(g)=g+l^{1-\kappa}U_l(g|w_l),\qquad
 \operatorname{Tr}(f|w_l)=l^{1-\kappa}T_l f.
\]
Use Lemma~\ref{lem:ret} directly on cusps for \(\kappa>1\).
For \(\kappa=1\) use Proposition~\ref{prop:split}, since at
repeated factors the chosen \(s\) fixes cusp labels by the
primitive-column argument. Lift a free basis for sign balance.

On the all-new summand \(U_p=-p^{\kappa-1}W_p\) when \(p\parallel N\)
by the trace computation at \(p\). When \(p^2\mid N\) we have
\(U_p=0\). Indeed for \(M=N/p\), \(\delta=\mathrm{diag}(1,p)\),
\(\delta^{-1}\Gamma_0(N)\delta\) is the subgroup of
\(\Gamma_0(M)\) with upper right entry divisible by \(p\).
Tracing \(f|\delta\) with the \(p\) translations gives
\(p^{1-\kappa}U_p f\). Its pairing with every lower form vanishes by
adjunction, since pullback by \(\delta^{-1}\) gives the other
old map. Thus all bad residues are fixed. The same coefficient
duality as in Theorem~\ref{th:criterion} gives the assertion
on the algebra for the stated \(H\).
\end{proof}

At repeated primes \(U_p=0\) loses the sign, and for a square
exact divisor \(v=a/2\) can invalidate the cusp argument.
In odd residue characteristic a projective sign module can
be a single character. At level \(67\) the polynomial of
\(T_7\) is \(x^5+2x^4-13x^3-16x^2+31x+22\), as one can
check with \texttt{check\_sign\_freeness.py}. It takes values
\(22,-20\) at \(0,2\). Thus \(T_7(T_7-8)\) is invertible modulo three,
yet dimension five prevents balance on every summand.

\section{Local Galois equations}\label{ch:3}\label{sec:galois}

The geometry gave lower bounds without a list of generators.
We now work in the other direction. We first impose ordinarity
on matrices over the integral order. For cubic fields, a calculation
with square classes turns those equations into relations on Hecke
operators. We apply this calculation to the length-eight
blocks at \(4481\) and \(11321\). For the general dihedral
argument we will also need the class grading
and the refined deformation problem. The reciprocity test
certifies linear constraints. We also give a lifting test
that distinguishes a global obstruction from the failure
of a local equation.

\subsection{From a field to a multiplication table}\label{sec:rows}

Start with a cubic system as in Section~\ref{sec:cubicsigns},
of either sign of discriminant. We use the representation of
Section~\ref{sec:orders} over the good odd trace order \(C_0\),
its reduction in \(C\), and the full local order \(\mathcal T\)
with reduction \(A=C[T_2]\). A row below means a linear
functional on a space of square classes. It gives a candidate
first-order expression for a Hecke operator.

\paragraph{Ordinarity before reduction.}\label{sec:ordinary}
Let \(\alpha\) be the unit root of \(X^2-T_2X+2\) in \(\mathcal T\)
and \(\psi_2\) the unramified character with that Frobenius value.
For all \(g,h\) in the decomposition group at 2,
\[
 (\rho(g)-\chi_{\rm cyc}(g)\psi_2(g)^{-1}I)
 (\rho(h)-\psi_2(h)I)=0\quad\text{in }M_2(\mathcal T).
\]
In each specialisation the right factor lands in the line killed by
the left factor, by the ordinary quotient in Section~\ref{sec:local}.
Apply the integral injection entry by entry. We never need to choose
a common ordinary line over the order. The order of multiplication
matters when the residual characters coincide.

Take inertia \(\tau\) and a Frobenius lift \(\sigma\) corresponding
under local reciprocity to \(-1,2\). Reduce now, and put
\[
 H=\rho(\tau)-I,\qquad F=\rho(\sigma),\qquad
 t=T_2-1,\qquad s=\Tr F=T_2+T_2^{-1}.
\]
Thus \(\Tr H=0\), \(s=t^2/(1+t)\), and exactly in \(A\)
\begin{equation}\label{eq:ord}
 H^2=0,\qquad H(F-I)=tH,\qquad HF+FH=sH,\qquad
 (F-T_2^{-1}I)(F-T_2 I)=0 .
\end{equation}
In particular the reverse product \((F-I)H\) is \((t+s)H\).

\subsubsection{A space of rows computed in the cubic field}\label{sec:selmer}

At \(p\mid N\) there is one simple and one ramified prime of \(K\).
Let \(\mathcal X\subset K^\times/K^{\times2}\) consist of classes
with even valuations except possibly at these simple primes. Put
\[
 \mathcal Y=(\mathcal X/\langle D\rangle)^\vee,\qquad
 \mathfrak n=\mathfrak m_C .
\]
Then \(\mathcal Y\) maps onto \(\mathfrak n/\mathfrak n^2\).
A row for \(T_r-\Tr\bar\rho(\operatorname{Frob}_r)\), \(r\nmid2N\),
is zero for complete splitting. Otherwise use the nonsquare bit at
the prime of degree two or three. For \(U_p-1\) use the nonsquare
bit at the ramified prime. Remove an even uniformiser power before
taking any such bit. In particular use \(D/p\) in place of \(p\)
there since \(D\) is locally square.

\paragraph{The cubic-field Selmer group.}
Write \(K_3=K\) to distinguish the cubic field from its quadratic
resolvent. Here \(\operatorname{Sel}_2(K_3)\) means the group of
square classes with even valuations at \emph{all finite places},
including those above 2. There is no positivity condition. Sending
\((a)=\mathfrak a^2\) to the class of \(\mathfrak a\) gives
\[
 0\longrightarrow\mathcal O_K^\times/\mathcal O_K^{\times2}
 \longrightarrow\operatorname{Sel}_2(K_3)
 \longrightarrow\operatorname{Cl}(K)[2]\longrightarrow0 .
\]
Indeed every ideal class killed by two gives such a generator,
unique up to a unit and a square. Thus the dimension is \(r_1+r_2+h\)
for signature \((r_1,r_2)\) and \(h=\dim_{\F_2}\operatorname{Cl}(K)[2]\).
The rational primes \(p\mid N\) split off the free valuation bits
of \(\mathcal X\), since each has odd valuation only at its own
simple prime. Hence
\[
 \mathcal X=\operatorname{Sel}_2(K_3)\oplus
              \bigoplus_{p\mid N}\F_2[p].
\]
Since \(D\) has every simple valuation odd, quotienting by its
class removes exactly one dimension. The row surjection and
\(A=C[T_2]\) give
\[
 e(A)\le 1+e(C)\le 1+\dim\mathcal Y
       =\omega(N)+\dim\operatorname{Sel}_2(K_3).
\]

\begin{conjecture}[The cubic cotangent space]\label{conj:cubic-cotangent}
For the full ordinary block of Section~\ref{sec:cubicsigns}, with
odd squarefree discriminant \(D=\pm N\) and 2 completely split,
\[
 \boxed{\displaystyle e(A)=\omega(N)+\dim_{\F_2}\operatorname{Sel}_2(K_3).}
\]
\end{conjecture}
Equality asks for three things. The row map must be an isomorphism,
\(\mathfrak n/\mathfrak n^2\to\m_A/\m_A^2\) must be injective,
and \(T_2-1\) must contribute a new direction.
Theorems~\ref{th:real}, \ref{th:elementary} and \ref{th:primenormal}
give equality for the two real examples, the indicated elementary
case and every negative prime discriminant of odd cubic class number,
respectively.

\paragraph{Why the row map is surjective.}
A functional on \(\mathfrak n/\mathfrak n^2\) gives a representation
\((1+\epsilon\varphi)\bar\rho\) over the dual numbers with determinant
one. For a nonzero functional this specialises the full lattice over
an Artinian quotient of \(C_0\). Its cocycle takes values in the trace-zero matrices. Write
\[
 \mathsf M(v)=\sum v_i n_i=
 \begin{pmatrix}v_3&v_1+v_3\\ v_2+v_3&v_3\end{pmatrix}.
\]
Conjugation permutes the three nonzero square-zero matrices \(n_i\)
as the embeddings of \(K\). Shapiro and Kummer therefore identify
the class with a square class of \(K\). Changing the lifting basis
allows coboundaries from all matrices. Modulo trace-zero matrices
there is one generator, a diagonal matrix unit. Its coboundary on
the stabiliser of \(n_1\) evaluates in coordinate 1 to the sign
character (conjugate by \(1+n_1\)). This accounts precisely for
\(D\). A zero class modulo this ambiguity fixes all traces, hence
the original functional is zero.

Outside \(2N\) the class is unramified. At \(p\mid N\) the
transposition fixes one coordinate and exchanges two. The trace
condition on \(\tau_p\) says the two exchanged coefficients sum
to zero. This sum is the coefficient on \(\tau_p^2\) at the
ramified prime, giving even valuation. At 2 all three characters
are unit classes by the flatness argument below. This constructs
the dual injection into \(\mathcal X/\langle D\rangle\).

For good Frobenius of order two or three in the residual image,
\(\Tr(\varphi(g)\bar\rho(g))\) is the sum on the moving orbit,
by multiplication with the \(n_i\). It evaluates the character on
\(g^2\) or \(g^3\) at the indicated prime. At a level prime choose
a Frobenius lift with trivial residual image and take
\(\bar\rho(\tau_p)=1+n_1\). On the coinvariant line the variation
is the lower right entry of \(\varphi\), the third coefficient,
at this Frobenius of the ramified completion. This proves the
row rules.

\paragraph{The flatness input at 2.}
The rational representation on \(C_0^2\) is a subquotient of a
finite sum of rational Tate modules of \(J_1(N)\), by the
coefficient projections and \cite[(3.1.1)]{I.1-DDT}. Intersect the
subspace with the ambient Tate lattice and take its image.
This lattice and \(C_0^2\) are commensurable. Sandwiching the
latter and the kernel of its dual-number specialisation between
two powers of 2 times the former realises the specialisation as
a subquotient of finite torsion. This torsion is finite flat at 2
by good reduction. Subgroups extend by schematic closure
(torsion-free over the DVR), and the quotient by translation
is finite flat by the torsor construction \cite[Tag 07S7]{I.1-Stacks}.
Indeed the affine quotient is finite by integrality and finiteness
of the original algebra over the base, and flatness descends.

For a dual-number representation with trivial residual action
the following test says that each binary coefficient of the
cocycle is a unit class. Indeed unit characters form a subspace,
and the unramified quadratic character is itself a unit class.
We give both directions for use at higher orders.

\Needspace{6\baselineskip}\phantomsection
\begin{lemma*}[Finite flat test]\label{lem:flattest}
Let \(V\) be a finite binary Galois module over an unramified
finite extension of \(\Q_2\), with trivial composition factors.
Write \(H_i=\rho(i)-I\) for inertia differences. A finite flat
model exists if and only if
\begin{enumerate}
\item \(H_iH_j=0\) for all inertia elements \(i,j\), and
\item over a finite unramified extension on which the image
equals the inertia image, the additive entries of \(H_i\)
are restrictions of Kummer characters of units.
\end{enumerate}
One can take the extension degree divisible by the order of
the image of a fixed Frobenius lift.
In particular, for a module admitting such a model, any binary
character factoring through the image is a unit character.
\end{lemma*}

\begin{proof}
A composition series extends by closure and quotient
\cite[III, Appendix B, Lemma B.1]{I.1-MilneADT}. Each factor
is constant or \(\mu_2\). Indeed the coordinate order has
basis \(1,v=(0,2^a)\) and the coefficient of \(v\otimes v\)
in the coproduct of \(v\) is \(-2^{1-a}\), forcing \(a=0,1\).
An extension with constant subgroup and quotient \(\mu_2\)
splits. The \'etale cover of \(\mu_2\) has a section through
the identity by henselianity, and the section respects the
group law by uniqueness on the connected square. Interchanging
adjacent factors puts the multiplicative ones below the
constant ones. The bottom has \'etale dual and the quotient
is \'etale, so inertia differences map into a fixed subspace.

Over the extension in the statement put \(V_0=\sum_i H_i V\).
An entry \(i\mapsto\lambda(H_i y)\), for \(y\notin V_0\)
and a nonzero binary functional on \(V_0\), occurs on
\((\F_2y+V_0)/\ker\lambda\). This order-four subquotient
is finite flat. Equal factors give unramified classes by
\'etaleness or duality. In the remaining nonsplit case the
fibre over one of the constant quotient is a \(\mu_2\)-torsor
over the valuation ring, hence comes from a unit.
This proves necessity.

Conversely \(V_0\) and \(V/V_0\) are trivial over that extension.
Each entry of the extension matrix is a unit character there,
since an unramified difference is a unit character. A unit \(a\)
gives a model with fibres \(y^2=a^i\), \(i=0,1\), multiplying
coordinates and dividing by \(a\) on a carry. Combine these
extensions by sums, pullback on the quotient and pushout on
the subgroup. Weil restriction back along the finite \'etale
base change is finite flat, as seen after splitting the base.
The original generic module embeds in its generic fibre by
adjunction. Take schematic closure.

For the last assertion, over that unramified extension the image
is the additive space of inertia differences. A binary character
is a linear combination of matrix entries there, so has even
valuation. Valuation parity is unchanged by unramified extension.
\end{proof}

\Needspace{10\baselineskip}
\subsubsection{Reading the quadratic equations}

At each of the three places over 2 take the bits
\(\varepsilon_i=[u\equiv3\bmod4]\) and
\(\gamma_i=[u\equiv3,5\bmod8]\) on the unit part \(u\) of a
class. These are the Hilbert symbols against \(-1,2\) written
additively. Since the residual restriction is trivial, the first
orders of \(H,F-I\) are \(\mathsf M(\varepsilon),\mathsf M(\gamma)\) in \(C\).
Writing \(e_2(v)=\sum_{i<j}v_iv_j\), the six equations in
\(\m^2/\m^3\) from \eqref{eq:ord} are
\begin{equation}\label{eq:quad}
 e_2(\varepsilon)=0,\qquad e_2(\gamma)=t^2,\qquad
 \mathsf M(\varepsilon)\mathsf M(\gamma)=t\mathsf M(\varepsilon).
\end{equation}
Here \(\mathsf M(v)^2=e_2(v)I\). Add the squares of all level shifts.
For \(D>0\) also add \(e_2(\delta)=0\), where \(\delta_i\) is
the sign bit at a real place, since complex conjugation reduces to
the identity and squares to one. These are necessary relations.
Using rows as generators requires only the surjection above.

\subsubsection{Which obstruction is measured by multiplication?}

A second-order lift makes the role of cohomology explicit.
Let \(V=\m/\m^2\), \(V_2=\m^2/\m^3\), and
\(\mu:\operatorname{Sym}^2 V\to V_2\) be multiplication.
Choose a vector-space splitting of the radical modulo \(\m^3\)
and write a determinant-one lift modulo 2 in the form
\[
 \rho(g)=(1+c(g)+b(g))\bar\rho(g),
 \quad c(g)\in M_2(\F_2)\otimes V,\quad b(g)\in M_2(\F_2)\otimes V_2 .
\]
Here \(g\) acts on matrices by conjugation by \(\bar\rho(g)\).
Multiplication and determinant give
\[
 dc=0,\quad \Tr c=0,\qquad
 db(g,h)=\mu\big(c(g)\,g c(h)\big),\qquad
 \Tr b(g)=\mu(\det c(g)).
\]
In the product of cochains we multiply matrices in the indicated
order and project the coefficient tensor to the symmetric square.
There is no division by two. Thus the usual cup obstruction
is the class of \(c\smile c\) in
\(H^2(G_{\Q,2N},\operatorname{End}(\bar\rho))\) with the
coefficient variables carried along. Its image under \(\mu\)
must vanish. Here ramification at infinity is allowed. The trace condition
records the fixed determinant. In characteristic two one must
allow coboundaries from all matrices when taking strict
equivalence, even though first-order values have trace zero.
This accounts for the discriminant quotient in the row calculation.

There is more information in the local lifting problem. At 2
the residual representation is trivial. The two factors of the
ordered ordinary identity have zero constant part, so their
degree-two product uses only the first-order cochains and the
unramified parameter \(t\). No choice of \(b\) changes that
product. For example its value for \((\tau,\sigma)\) is
\[
           \mathsf M(\varepsilon)\bigl(\mathsf M(\gamma)+tI\bigr).
\]
The two square equations and this matrix give \eqref{eq:quad}.
Likewise the real involution and the level line supply the other
squares. The unramified parameter may deform even with constant
first-order representation. Hence ordinary global cup classes
alone would omit a variable.

Let \(Q\) be the span of these local quadrics in the symmetric
square of the formal row generators together with \(t\).
When the generators are independent and the relations complete
in degree two, the multiplication matrices in
Section~\ref{sec:matrices} span exactly the annihilator \(Q^\perp\).
Indeed the dual of the multiplication quotient embeds as that space
of symmetric forms, including their diagonal entries.
Theorem~\ref{th:real} proves both requirements by length. No identification of all local equations with classes
in unrestricted global \(H^2\) is needed.

\subsection{One grading by even quadratic twists}\label{sec:grading}

For the two real cubics of Theorem~\ref{th:real}, degree two suffices.
At negative discriminant the class quotient can already contain
long strings of nonzero powers. Genus characters separate the
directions supplied by the level.

\begin{theorem}[The twist grading]\label{th:twist-grading}
In the odd-order setting of Section~\ref{sec:negative}, let
\(G=P/P^2\) and \(d=\omega(N)-1\). The even quadratic characters
of conductor dividing \(N\) grade \(C,A\) by \(G\). A good
\(T_\ell\), including \(T_2\) in \(A\), has degree read by
\(\chi(\ell)\) for every such character. Both algebras are free of
rank \(2^d\) over their even parts, with fibre
\(E_d=k[y_1,\dots,y_d]/(y_i^2)\).
For a projection onto \(j\) coordinates, \(j\) level shifts with independent
projected derivatives split off \(E_j\) as a tensor factor in both
algebras, leaving the degree-zero parts for that projection.

In the cubic case \(n=3,\ k=\F_2\), put \(B=A_0\) and
\(r_4=\dim_{\F_2}P^2/P^4\). Then \(e(A)=e(B)+d-r_4\), and exactly
\(d-r_4\) independent genus directions split off by level shifts.
\end{theorem}

\paragraph{Proof. Derivations from the adjoint.}
Use the free upstairs algebra \(\mathbb T\) of Section~\ref{sec:local}
over the 2-primary effective diamonds \(C_N\). For the augmentation
ideal \(I\) we have \(\mathbb T/I\mathbb T=A\). The integral local algebra upstairs
is generated by good operators including \(T_2\) and diamonds.
Indeed, for fixed residual diamonds and good system every full
residual system occurs downstairs by the same norm argument applied
to its summand. There it is unique since the \(U_p\) reduce to 1.
Thus the projector is cut out by good operators and diamonds.
Modulo 2 and the diamond augmentation these generate by the
description \(A=C[T_2]\). Nakayama over the integral diamond ring
gives generation, the odd diamond part having trivial character.

The Petersson adjoint preserves this summand. On good operators
it sends \(T_r\) to \(\langle r\rangle^{-1}T_r\) by the inverse
double coset, and it inverts diamonds. Hence it fixes the residual
system and acts on the commutative integral algebra. Denote the
reduced involution by \(\iota\). It fixes \(A\) and acts trivially on
\[
 I\mathbb T/I^2\mathbb T=A\otimes_{\F_2} I/I^2,\qquad I/I^2=C_N/2C_N,
\]
by freeness and inversion. Therefore
\(y\mapsto\iota(\tilde y)-\tilde y\bmod I^2\mathbb T\) is a well-defined
derivation on \(A\). The residual field \(k\) is fixed, so the
derivation kills \(k\) by separability. Pairing with an additive
even character \(\chi\in(I/I^2)^\vee\) gives
\(\partial_\chi(T_r)=\chi(r)T_r\).
These derivations commute and satisfy \(\partial_\chi^2=\partial_\chi\)
on generators and hence everywhere. Their eigenspaces give the
\(G\)-gradings of \(A,C\). Every degree contains a unit in \(C\).
Indeed the real genus field meets \(\Omega\) only in \(\Q\),
since the dihedral group with odd rotation order has abelianisation
of order two and \(k_0\) is imaginary. Chebotarev gives a generating rotation in each
degree, of nonzero residual trace.

\paragraph{Matrix coordinates.}
The trace of a group element is homogeneous of its genus degree
by Chebotarev. If four degree-zero group matrices form a basis,
the inverse trace matrix therefore expresses each group matrix
in coordinates of its degree. This remains true in matrix units
formed over the even part. For instance, lift a generating rotation
to odd order by a power of two and use complex conjugation \(D_c\).
Both have degree zero. Over the splitting field use the rotation's
spectral projectors \(P_1,P_2\) and
\[
 P_2D_cP_1,\qquad P_1D_cP_2/\Tr(P_2D_cP_1D_c).
\]
These are matrix units on the two free eigenlines, since conjugation
exchanges the residual lines and the denominator reduces to one.

On \(C\) the substitution \(a\mapsto a+\epsilon\partial_\chi(a)\),
\(\epsilon^2=0\), carries \(\rho\) to a conjugate of
\(g\mapsto(1+\epsilon\chi(g))\rho(g)\). Their traces agree, so the
four-matrix argument of Section~\ref{sec:orders} identifies their
matrix algebras. Transporting matrix units gives a conjugator
congruent to the identity modulo \(\epsilon\).
This also gives a rule at a ramified level prime. In the tame
basis of Section~\ref{sec:orders}, take inertia \(1+E_{12}\)
and a Frobenius lift \(\Phi\) of trivial residual image.
Frobenius commutes with the transvection in characteristic two,
so \(\rho(\Phi)=U_p I+\beta E_{12}\). Write \(a=\chi(\tau_p)\).
The inertia difference after twisting has columns
\(\epsilon a e_1\) and \((1+\epsilon a)e_1+\epsilon a e_2\).
The first is \(\epsilon a\) times the second. On the resulting
free coinvariant line \(e_1=\epsilon a e_2\), and hence
\[
           \partial_\chi U_p=\chi(\Phi)U_p+\chi(\tau_p)\beta .
\]
This is a derivative formula even when \(U_p\) has no assigned
degree for the character.

The class quotient maps are graded, giving \(Y\) the degree of \(c\), by the
genus character formula on good generators. The representation
on the trace quotient agrees up to matrix algebra isomorphism
with the induction of \(\psi[\cdot]\) reduced modulo 2. Indeed
traces agree by Chebotarev, and traces of products and triple
products determine the basis coordinates and structure constants
in the proof of \hyperref[lem:fourmat]{trace descent}. In particular
\(H\) maps to zero and \(F\) has eigenvalues \(c,c^{-1}\)
in the induced basis.

\paragraph{Splitting off level shifts.}
For \(y\in\m_A\) define \(\pi(y)\in k\otimes_{\F_2}G\) by
\(\chi(\pi(y))=\partial_\chi(y)\bmod\m_A\).
In the graded class quotient \(U_p\) maps to the ramified class.
Thus \(\pi(U_p-1)\) is that class modulo \(P^2\), and products of
level operators give sums of the corresponding classes. This assertion only concerns
the derivative at the residue field. We do not assume homogeneity of
\(U_p\) for characters ramified at \(p\).

Project the grading onto any \(j\) coordinates and let \(B_0\)
be its degree-zero subalgebra. Choose homogeneous units \(v_i\)
in the basis degrees. Products with exponents zero and one are
a \(B_0\)-basis since multiplication by a unit identifies each
component with \(B_0\). Thus the equations are \(V_i^2=v_i^2\),
with fibre \(E_j\) in the coordinates \(V_i/\bar v_i-1\).
The derivatives give its cotangent coordinates. If \(j\) level
shifts have independent projected derivatives, their squares are
zero and they generate this fibre. Nakayama and equal ranks give
\(A=E_j\otimes B_0\) with these very shifts, and similarly for
\(C\). Killing the shifts identifies the quotient with the
subalgebra by restriction. Any remaining grading is taken on
that subalgebra.

Return to \(n=3\), \(k=\F_2\) and put \(B=A_0\) for the full grading.

\Needspace{10\baselineskip}
\paragraph{The cost of a square.}
For a homogeneous unit \(v_g\) of degree \(g\) put
\(L(g)=v_g^2-1\bmod\m_B^2\). This is additive and independent
of the units, since a change multiplies the square by a square
in \(1+\m_B\). Linearising the equations for \(V_i-1\) gives
\[
 G\xrightarrow{L}\m_B/\m_B^2\longrightarrow
 \m_A/\m_A^2\xrightarrow{\pi}G\longrightarrow0 .
\]
Over \(\F_4\), evaluate the graded class quotient at \(Y=c\).
On even parts it maps onto \(\F_4[P^2]\), so \(L\) projects
to squaring \(P/P^2\to P^2/P^4\). Indeed the cotangent space of
a binary group algebra of an abelian 2-group \(Q\) is the scalar
extension of \(Q/Q^2\), by presenting each cyclic factor with
variable \([q]-1\). The kernel of squaring is the image of
\(P[2]\), generated by the ramified classes. Each has a unit lift
\(U_p\) of square one with the prescribed derivative. Even without
homogeneity, write \(U_p-1\) to first order in the \(V_i-1\)
over \(B\). Since \(\m_A^2\subset\m_B A+((V_i-1)(V_j-1):i\ne j)\),
squaring the discarded terms lands in \(\m_B^2 A\).
Hence \(L\) kills these classes. The same calculation for any
square-zero element puts its derivative in \(\ker L\). Thus
\(\pi\{y\in\m_A:y^2=0\}=\ker L\), precisely the \(d-r_4\)
directions that split off by level shifts. This proves the rank and
dimension formula. Conjecture~\ref{conj:cubic-cotangent} now asks
exactly for \(e(B)=1+\dim\operatorname{Sel}_2(K_3)+r_4\).

\subsubsection{What passes from the even part to the full block}

The grading gives more than a count of generators. A single
functional on the algebra measures products by the rank of the
bilinear form \(\lambda(xy)\). How much of the block can such a
measurement recover? The following argument also treats several
functionals at once.

Let \(B\) be a finite-dimensional commutative local algebra over a field
\(k\), with residue field \(k\). Put \(t(B)=\dim_k\operatorname{soc} B\).
For \(s\ge1\) write \(g_s(B;k)\) for the largest length of a quotient
of type at most \(s\), where type is socle dimension. Write \(g_s(B)\)
for the same maximum after extending to an algebraic closure. These
are ranks of explicit matrices. For \(\lambda_1,\ldots,\lambda_s\in B^*\)
stack the \(s\) matrices of the forms \(\lambda_i(xy)\) vertically.
The rank is the length of \(B/\bigcap_i\operatorname{Ann}_B(\lambda_i)\).
The dual of this quotient is generated over \(B\) by the \(\lambda_i\).
Conversely the minimum number of generators of the dual of a local
quotient is its type, by Nakayama and duality. Thus every quotient
under consideration occurs. In particular \(g_1\) is the
maximum rank of a single multiplication pairing, or slice.

\begin{theorem}[Lengths under free complete-intersection extensions]\label{th:ci-length}
Let \(A\) be another such algebra, free of rank \(q\) over \(B\), with
\(A/\mathfrak m_B A\) a complete intersection. Then
\[
 t(A)=t(B),\qquad
 qg_s(B;k)\ \le\ g_s(A;k)\ \le\ g_s(A)=qg_s(B)
 \quad(s\ge1).
\]
In particular equality holds throughout if the maximum for \(B\) is
attained over \(k\), for example over any infinite field. For the
geometric deficit \(\Delta(B)=\dim B-t(B)+1-g_1(B)\) this gives
\[
 \Delta(A)=(q-1)(t(B)-1)+q\Delta(B).
\]
\end{theorem}
\begin{proof}
Write \(F=A/\mathfrak m_B A\). This Artin complete intersection
has socle dimension one. Indeed present it by a regular sequence of
length \(e\) in \(k[[X_1,\ldots,X_e]]\) with all terms in the maximal
ideal. The top Tor of \(F\) with \(k\) has dimension one by the
resolution on the equations, and equals the socle by the resolution
on the variables. By freeness the annihilator of \(\mathfrak m_B\)
in \(A\) is \(\operatorname{soc}(B)\otimes_k F\) as an \(F\)-module,
by multiplication of lifts. Taking its socle proves the type assertion.

Choose \(B/I\) of type at most \(s\) and length \(g_s(B;k)\).
Then \(A/IA\) is free of rank \(q\) over \(B/I\) with the same
special fibre \(F\). By the type assertion it too has type at
most \(s\). This proves the lower bound over \(k\).

For the upper bound we give the deformation in detail, including
inseparable characteristic. Lift the variables to \(\mathfrak m_A\)
and the equations to \(f_i\in B[[X]]\) vanishing in \(A\). Such lifts
exist since \(B[[X]]\to A\) is onto by Nakayama, and the kernel
reduces onto the kernel for \(F\) by flatness of \(A\). With independent
parameters \(t,S_1,\ldots,S_e\) use the local homomorphism
\[
 B[[t,S]]\longrightarrow B[[t,X]],\qquad S_i\longmapsto f_i(X)+tX_i .
\]
This makes the target free of rank \(q\) over the source. First reduce
modulo \(\mathfrak m_B\). A monomial basis of \(F\) generates the
target over the source by successive expansion in the parameters and
completeness, since \((t,\bar f_i+tX_i)\) has finite colength.
This sequence is regular by reducing first by \(t\), so the Koszul
resolution of the residue field gives vanishing of the first Tor.
The generating set is a basis by Nakayama. This is also
\href{https://stacks.math.columbia.edu/tag/00R4}{miracle flatness, Stacks Project, Tag 00R4}
for regular rings of equal dimension and zero-dimensional fibre.
Now lift the same basis over \(B\). On each successive quotient for
the finite filtration by powers of \(\mathfrak m_B\), the proposed
basis map is a direct sum of copies of the one just proved. Thus it
is an isomorphism. The fibre at \(t=S=0\) maps onto \(A\) and has
the same rank over \(B\), so equals \(A\).

Let \(K\) be an algebraic closure of the fraction field of \(k[[t,S]]\).
Modulo \(\mathfrak m_B\) the generic extension is separable. The
Jacobian determinant \(\det(\partial\bar f_i/\partial X_j+tI_{ij})\)
is monic in \(t\) inside \(k[[t,X]]\). It becomes a unit over the
generic point because the reduced-base target is a finite domain
over the source. Hence the relative differentials vanish there.
Indeed the monomial basis gives algebra generators and the differential
identities for formal series follow by continuity, since the finite
module of relative differentials is complete. After extending to \(K\)
we get \(K^q\) modulo \(\mathfrak m_B\). Lift these idempotents over
the nilpotent ideal. Each component is free of rank one over \(B_K\)
and its unit generates, so the geometric generic algebra is \(B_K^q\).

The stacked matrices have maximum rank \(qg_s(B)\) on that product,
by independence on the components. No larger minor can be nonzero
on the special fibre. In a free basis over \(k[[t,S]]\) each such
minor is a polynomial in the coordinates of the functionals and
vanishes identically over \(K\), hence also after specialisation.
Maximal ranks over algebraically closed fields are unchanged by further
field extension by the same polynomial test. This proves the formula.
Over an infinite field a nonzero minor polynomial has a rational
nonzero value.
\end{proof}

Return to the cubic setting of the twist grading. Write \(q=2^d,\ h_2=|P|\) and let \(M\) be the multiplicity on
\(J_1(N)\) as in Section~\ref{sec:negative}. Then
\[
 t(B)=t(A)=2M-1,\qquad
 \dim A\ge 2h_2+q(2M-2),\qquad
 \Delta(A)=(q-1)(2M-2)+q\Delta(B).
\]
Indeed the graded class quotient over \(\F_4\) maps the even part
onto a free quadratic algebra on \(Y/c\) over \(\F_4[P^2]\).
This is a complete intersection of length \(2h_2/q\), so its
socle has dimension one. The kernel therefore contains at least
\(t(B)-1\) dimensions of the socle of \(B\) after scalar extension.

\subsection{When the quadratic 2-class group is elementary}\label{sec:units}

Suppose the cubic class number is odd. Order the square classes
as \((-1,\eta,p_1,\ldots,p_{d+1})\) with \(\eta\) a fundamental
unit of norm \(-1\). We use the following rows in \(\mathcal Y\).
\[
 \begin{aligned}
 h_0&=(1,0,([p_i\equiv3\bmod4])_i),&
 b_0&=(0,1,0,\ldots,0),\\
 z_0&=(0,0,([p_i\equiv3,5\bmod8])_i).
 \end{aligned}
\]
They kill \(D\) since \(D\equiv1\bmod8\). The positive genus
divisors span a \(d\)-space with annihilator
\(\langle h_0,b_0\rangle\) in the \((d+2)\)-dimensional row space.
Restriction to these divisors sends the level rows to the
ramified columns in \(G\). For a divisor prime to \(p\) this
is its Legendre symbol there, and otherwise one uses its signed
complement by multiplying by \(D\). The restriction of \(z_0\)
gives \(c\bmod P^2\) by the symbol at 2.

\begin{theorem}[Elementary case]\label{th:elementary}
Suppose \(P\) is elementary abelian, the class number of \(K\)
is odd, and a fundamental unit of norm \(-1\) has three distinct
residues modulo 8 above 2. Choose any \(d\) independent ramified
columns. Then, with the corresponding level shifts as generators
of \(E_d\),
\[
 A\simeq E_d\otimes_{\F_2}\F_2[x,b,h]/(x,b,h)^2 .
\]
Its Hilbert series is \((1+z)^d(1+3z)\), its length \(4\cdot2^d\)
and its type three.
\end{theorem}
\begin{proof}
Kill the chosen shifts, identifying the quotient with \(B\).
Their rows together with \(h_0,b_0\) span \(\mathcal Y\).
Use \(h,b\) for the images of these last two rows and set
\(x=t+z_0\) in first order. The unit residues can be numbered
\(5,3,1\) by the norm. Then
\[
 \varepsilon=(h,h+b,h),\qquad \gamma=(z_0+b,z_0+b,z_0).
\]
The six equations \eqref{eq:quad} give
\(h^2,x^2+b^2,hx,hb,bx,hx+b^2\), spanning all quadrics
in the three generators. Nakayama gives \(\m_B^2=0\).
The selected signs generate a group of order \(2^d\) missing
Fricke. Theorem~\ref{th:free} forces length at least four in the
quotient. This proves independence. Taking the lifts in \(B\)
and using the splitting proves the presentation even when the
full block has surviving cubics.
\end{proof}

\paragraph{Unit patterns}
The sorted residues of a norm \(-1\) fundamental unit are
\(117\), \(135\), \(557\), \(337\), \(777\), writing triples without commas.
Indeed a repeated entry squares to one, and the product is
seven. In the last two cases \(-\eta\) is positive at the real
place and \(1\bmod4\) at all dyadic places. Thus adjoining its
square root gives a quadratic extension unramified at every
finite place and split at infinity. It is nontrivial since
\(\eta\) is fundamental, so class field theory forces the cubic class number to be even.

All five patterns occur even with \(P=1\). With \(P=C_{16}\),
\(c\) a generator and cubic class number one, all three remaining
patterns occur. The following field calculations are certified
by \texttt{check\_residue\_patterns.py}. Here \(P\) is the
2-primary part of the imaginary quadratic class group.
\[
 \begin{array}{r|l|rrr}
 N&\text{cubic}&|P|&|c|&\text{residues}\\\hline
 431&x^3-x-8&1&1&135\\
 2351&x^3-x^2+6x+16&1&1&557\\
 5791&x^3-x^2-6x+32&1&1&117\\
 3407&x^3-x^2+10x+16&1&1&337\\
 37087&x^3-x^2+28x+128&1&1&777\\\hline
 2631&x^3-x^2+14x-8&16&16&135\\
 3095&x^3-13x-28&16&16&557\\
 12599&x^3+23x-8&16&16&117
 \end{array}
\]

\subsection{The refined deformation problem}\label{sec:deform}

The local upper bounds have a Galois interpretation. We specify
the deformation problem because at scalar Frobenius even the
choice of an ordinary parameter affects the tangent space.

Use the cubic hypotheses of Section~\ref{sec:cubicsigns}. Let
\(G\) be the Galois group of the maximal extension of \(\Q\)
unramified outside \(2N\) and infinity, and put \(\chi=\chi_{\rm cyc}\).
On Artinian local \(\Z_2\)-algebras \(B\) with residue field
\(\F_2\), take lifts \(\rho_B\) of \(\bar\rho\) up to conjugation
by matrices congruent to 1, with determinant \(\chi\).
Include a unit \(\alpha\equiv1\) and let \(\psi\) be the
unramified character at 2 taking arithmetic Frobenius to
\(\alpha\). Impose the following conditions.
\begin{enumerate}
\item Every inertia element at \(p\mid N\) has trace 2.
\item At 2 the underlying finite Galois module \(B^2\) is the
generic fibre of a finite flat commutative group scheme over
\(\Z_2\).
\item For all \(g,h\) at 2 impose
\[
 \begin{gathered}
 \Tr\rho_B(g)=\chi(g)\psi(g)^{-1}+\psi(g),\\
 (\rho_B(g)-\chi(g)\psi(g)^{-1}I)
 (\rho_B(h)-\psi(h)I)=0 .
 \end{gathered}
\]
\end{enumerate}
Call the representing ring \(\mathcal R\). The refinement consists of the
unit and the equations. We do not choose a line over \(B\).
The ordered condition is related to
\cite[Definition 2.5 and Lemma 2.6]{I.1-CS}, which tests an ordered
product against global traces. Our problem uses matrix identities
and also requires finite flatness.

\paragraph{Recovering every tame marking.}
At \(p\mid N\) one can equivalently mark \(U_p\) and impose
the same two displayed identities on \(G_p\) with unramified
character of Frobenius value \(U_p\). The
\hyperref[lem:tamemark]{tame mark lemma} with \(q=p\) makes
forgetting these marks an isomorphism of functors.

These are the matrix identities of Hsu, Pozzi and Wang-Erickson
\cite[Definitions 4.3.4 and 5.2.4]{I.1-HPW} with fixed determinant.
They assume residue characteristic at least three in those
sections and at least five for their main conjectures.
Here we compare actual lifts at 2. We retain finite flatness
and the chosen unit \(\alpha\) there. In fact the constant
binary representation over \(\F_2[e]/e^2\) at 2 admits both
\(1\) and \(1+e\) as ordinary units. Its underlying module has
a constant finite flat model and the products vanish since
\(e^2=0\). This explains why the tame argument cannot remove
the dyadic mark.

\paragraph{Representability.}
Absolute irreducibility gives an unrestricted universal ring by
\cite[Theorem 2.3]{I.1-DL}. The tangent space is finite by
inflation--restriction to the finite splitting field, where the
coefficient action is trivial and the quadratic characters
unramified outside a finite set form a finite group by Kummer
theory. Thus the ring is Noetherian. Adjoin the parameter
\(\alpha-1\) and impose the determinant, inertia and ordinary
equations by a closed ideal.

For the flat condition use the subquotient argument of
\cite[Lemma 2.1 and the following discussion]{I.1-Ram}. We give details since the residual
local representation is reducible. Flat finite modules are
closed under direct sums, submodules and quotients as in
Section~\ref{sec:rows}. Take the intersection of the open ideals for which
the universal representation has flat reduction at 2. Intersections
of finitely many such ideals work by embedding the module into
the direct sum. Every open ideal containing their total intersection
contains a finite intersection by compactness, so its quotient
also works. For a map to \(B\), flatness over its image is
equivalent to flatness after extension to \(B\). One direction
uses the inclusion of the image module, the other a surjection
from finitely many copies onto \(B^2\). This proves the assertion
without a local irreducibility assumption.

\phantomsection
\begin{lemma*}[Integral comparison from the special fibre]\label{lem:integral}
Let \(R\to T\) be a surjection of complete Noetherian local
rings of residue characteristic \(p\) with \(T\) free of
\(p\)-torsion and \(A=T/p\) of finite length. It is an
isomorphism if every sufficiently deep radical quotient of
\(R/p\) has length at most that of \(A\).
\end{lemma*}

\begin{proof}
Those quotients surject onto \(A\), so equality and completeness
give \(R/p\simeq A\). The kernel \(I\) of \(R\to T\) therefore
satisfies \(I\subseteq pR\). Since multiplication by \(p\) on
\(T\) is injective, \(I=I\cap pR=pI\). Now apply Nakayama.
\end{proof}

\subsection{Which linear constraints can reciprocity certify?}\label{sec:tests}

A product calculation may require just one linear combination
of local readings. We describe all combinations forced by
reciprocity. This statement is independent of modularity. A related result of
Dummit and Voight \cite[Theorem 6.1]{I.1-DV} gives maximal isotropy
for the image of the 2-Selmer signature map. Here we retain
both dyadic unit bits and allow odd dyadic valuations on the
test side, so that the Frobenius bits can be read.

Let \(E/F\) be a cubic extension with \([F:\Q]=t\).
Assume 2 splits completely in \(E\) and that above each real
place of \(F\) the algebra is \(\mathbb R\times\mathbb C\).
In the application \(t=4\).
Consider the following groups in \(E^\times/E^{\times2}\).
\[
 \begin{aligned}
 \mathcal H&=\{x:N_{E/F}x=1\text{ in square classes},
                 \ v(x)\text{ even at every finite place}\},\\
 \mathcal U_{\rm test}&=\{\omega:v(\omega)\text{ even at every finite place away from }2\}.
 \end{aligned}
\]
For \(x\in\mathcal H\) the dyadic unit classes give two sum-zero
triples at each of the \(t\) places, one for each of
\(\varepsilon,\gamma\). Write \(\mathcal Y_{\rm loc}\) for the space of all such
formal readings, of dimension \(4t\). Let
\(\operatorname{loc}_2:\mathcal H\to \mathcal Y_{\rm loc}\) record these triples
and put \(V_{\rm loc}=\operatorname{loc}_2(\mathcal H)\). Each test gives a binary row
\[
 r_\omega(e,f)=\sum_{v\mid2}
 \bigl(\varepsilon(u_v)e_v+(m_v\bmod2)f_v\bigr),
 \qquad \omega_v=2^{m_v}u_v .
\]
Here \(e_v,f_v\) are the individual entries of the triples.

Put \(a=\operatorname{rk}_2\operatorname{Cl}(E)-
\operatorname{rk}_2\operatorname{Cl}(F)\) and let \(a_S\) be
the same difference after inverting 2. Use ordinary class groups.

\begin{theorem}[Completeness of the reciprocity tests]\label{th:rowspace}
Without an injectivity hypothesis,
\[
 \dim V_{\rm loc}=t+a-a_S,\qquad
 \{r_\omega:\omega\in\mathcal U_{\rm test}\}=V_{\rm loc}^\perp .
\]
On a subspace \(U\subset \mathcal Y_{\rm loc}\) the available tests are exactly
the forms vanishing on \(U\cap V_{\rm loc}\).

Suppose further that \(b:\mathcal Y_{\rm loc}\to\F_2^t\) reads only inertia
bits and the composite
\[
  \mathcal H\xrightarrow{\operatorname{loc}_2}\mathcal Y_{\rm loc}
     \xrightarrow{b}\F_2^t
\]
is injective on global classes. Then \(a=a_S=0\),
the 2-units of square norm modulo squares map isomorphically
onto \(V_{\rm loc}^\perp\), and every linear form on \(\ker b\)
is the restriction of a test row.
\end{theorem}

\begin{proof}
Every class in \(\mathcal H\) is positive at the real places
by the norm condition. At odd places both valuations are even.
Hilbert reciprocity gives the inclusion in \(V_{\rm loc}^\perp\).

It suffices to use the square-norm subgroup
\(\mathcal U_{\rm test}^0\subset\mathcal U_{\rm test}\). Adding the restriction
of the norm projects to it since the degree is odd, and
constant triples pair trivially. We have
\[
  \dim\mathcal H=t+a,\qquad \dim\mathcal U_{\rm test}^0=3t+a_S .
\]
Indeed classes with even valuations outside a given set
map onto the 2-torsion of the corresponding class group by
halving the divisor outside that set. The kernel consists of
the corresponding units modulo squares. Subtract the dimensions
for \(F\) from those for \(E\), since inclusion splits norm.
The difference in archimedean place counts is \(t\), and
inverting 2 adds another \(2t\). Roots of unity contribute
one bit to each field \cite[Theorem 5.11]{I.1-MilneANT}.

A zero row from \(\mathcal U_{\rm test}^0\) has constant coefficient
triples. They have sum zero, hence vanish. This means even
dyadic valuations and zero inertia bits, exactly everywhere
unramified quadratic characters split at infinity in the
norm kernel. Their dimension is \(a\) by the Hilbert class
field theorem \cite[Theorems 0.4 and 0.8]{I.1-MilneCFT}.
Requiring also splitting above 2 gives the kernel of
\(\mathcal H\to \mathcal Y_{\rm loc}\), of dimension \(a_S\), since it kills
the classes of the primes above 2. In both counts the
norm on square classes preserves unramifiedness by local
reciprocity (an unramified character is trivial on units),
and preserves the splitting requirements. Inclusion splits
it as before. Thus \(\dim V_{\rm loc}=t+a-a_S\), and the row rank is
\(3t+a_S-a\), exactly the codimension. The restriction
assertion follows by extending a form by zero on \(V_{\rm loc}\).

Finally injectivity forces \(\dim\mathcal H\le t\), so
\(a=0\). The localisation kernel is zero too. Hence the
\(3t\)-dimensional norm kernel on 2-units already supplies
all rows without redundancy, and \(\ker b\cap V_{\rm loc}=0\).
\end{proof}

Under the injectivity hypothesis, on any affine set \(p_0+U\) of readings fixed by
earlier calculations, one can prescribe an arbitrary linear
combination of the remaining entries of \(u=p-p_0\) if
\(U\subset\ker b\). Solve for the row on \(U\) first. Evaluating
that row on \(p_0\) then recovers the combination on \(u\),
since it vanishes on \(p\in V_{\rm loc}\). A product can be treated this
way once the dependence on the remaining entries is affine linear.

\paragraph{One row for several coefficients.}
Retain the injectivity hypothesis. Assume \(\mathcal Y_{\rm loc}=S^4\) in the coordinates \((a,b,l,g)\), where
\(S=\F_2[q]/q^t\), and assume \(qV_{\rm loc}\subset V_{\rm loc}\).
Suppose the readings \(p\in V_{\rm loc}\) with \(b=1\) are known modulo
\(q^\nu\), with \(\nu<t\le2\nu\). Write \(p=p_0+u\) with \(b(p_0)=1\)
and \(u\in U=q^\nu(S\times0\times S\times S)\). Then
\[
  \mathfrak d(p)=l+ag=\mathfrak d(p_0)+\lambda(u),\qquad
  \lambda(u)=u_l+g(p_0)u_a+a(p_0)u_g .
\]
Indeed \(u_a u_g=0\). Choose a test whose restriction to \(U\)
is \([q^{t-1}]\lambda\), possible by Theorem~\ref{th:rowspace}.
Since \(r_\omega(q^j p)=0\), \(q^j u\in U\) and \(\lambda\)
is \(S\)-linear,
\[
 [q^{t-1-j}]\mathfrak d(p)=[q^{t-1-j}]\mathfrak d(p_0)+r_\omega(q^j p_0),
              \qquad 0\le j<t-\nu .
\]
Only the row on the unknown coordinates is prescribed. Its
values on the known coordinates supply the answer. When
\(2\nu<t\), the omitted quadratic term can survive.

\subsection{Adjoint classes and the next relation}\label{sec:obstructions}

A tangent calculation gives generators. To recover multiplication
we must decide which simultaneous lifts of those generators exist.
We explain the role of the local conditions, then give a test
which will apply twice.

\paragraph{Which part comes from the class group?}
Over a splitting field \(k\) of characteristic two write
\(\bar\rho=\operatorname{Ind}_{k_0}^{\Q}\psi\) as in
Section~\ref{sec:negative}, and let \(\sigma\) denote conjugation.
In the inducing basis the diagonal and off-diagonal matrices give
\[
 \operatorname{End}(\bar\rho)=
 k[\Gal(k_0/\Q)]\oplus
 \operatorname{Ind}_{k_0}^{\Q}(\psi/\psi^\sigma).
\]
Indeed conjugation interchanges the diagonal units, and the two
off-diagonal lines carry reciprocal characters. The first summand
is a nonsplit extension of the trivial module by itself. Its
trace-zero line is scalar. In passing from trace-zero cocycles
to strict equivalence we must also divide by the coboundary of
a diagonal matrix unit, the additive quadratic character times
the identity. This is the ambiguity \(D\) in Section~\ref{sec:selmer}.

The quotient \(k[P]\) parametrises unramified changes of the
inducing character by \(P\to1+\m_B\) on local Artin \(k\)-algebras
\(B\). This follows from class field theory and the universal
property of the group algebra. Its tangent is
\(\operatorname{Hom}(P,k^+)\). These parameters already
have relations. For a cyclic factor of order \(2^a>1\) the
shift \(Y\) satisfies \(Y^{2^a}=0\). Sending \(Y\) to \(t\)
modulo \(t^{2^a}\) cannot lift one degree further within
this character functor. On restriction to \(G_{k_0}\)
the two character changes are inverse, hence equal to first
order. These classes are diagonal. The off-diagonal summand
measures different deformations. Already for \(P=1\) a unit
of the cubic field will give a nonzero trace tangent.

\paragraph{Lifting with local conditions.}
Let \(G\) be a global Galois group with ramification restricted
to a finite set including the dyadic and infinite places.
Use an absolutely irreducible residual representation over a
finite field \(k\) of characteristic two. Assume the marked
deformation problem is represented in characteristic two by a
complete Noetherian local \(k\)-algebra \(B\) with residue field
\(k\). Allow fixed determinant, finite flatness and the matrix
and mark equations of Section~\ref{sec:deform}. One can also
fix some marks. The image of the tangent in \(H^1(G,\operatorname{End}(\bar\rho))\)
consists of the classes admitting the linearised local conditions
and determinant. This is the adjoint Selmer space for those
conditions. The kernel consists of variations of the marks with
constant representation. Thus the parameters of a presentation
are dual to the full tangent, including this kernel.

Wang-Erickson gives presentations by coherent \(A_\infty\)-operations
with local conditions \cite[Theorems 3.1.1 and 3.4.1, \S4.1]{I.1-WEinf}.
In particular \cite[\S\S13.1--13.2, Propositions 13.1.1 and
13.2.1]{I.1-WEinf} treats non-Eisenstein Hecke algebras. The argument
there for the stable ordinary condition with fixed determinant
assumes a ratio of residual local characters of order at least
three. Here the ratio is trivial. We recall the elementary
small-extension calculation to track the extra unit and the
ordered equations explicitly. The arithmetic work will be to
evaluate their defects and prove completeness for the refined ring.

For a small extension with kernel \(J\) killed by the maximal
ideal, lift the matrices as continuous functions and lift the marks.
Record the defects of the group law and all the imposed equations.
Changing the tentative lifts adds the linearised equations on
continuous matrix cochains and mark increments with values in \(J\).
Take the defects modulo this image. The result is a class in
\(W\otimes_k J\), where \(W\) is the space of equation values
over \(k\) modulo those linearised changes. This works even for
infinitely many equations since \(J\) is finite dimensional.

For finite flatness include the action of every element of
the intersection of the annihilators in \(k[[G_v]]\) of finite
flat local modules. These are linear tests on the matrix
function, extended continuously to the completed group algebra.
Indeed, for a representation killing this intersection, its
open annihilator contains a finite intersection by compactness.
The quotient by that finite intersection embeds as a left
module into a sum of copies of the corresponding flat modules
by evaluation on bases. The given module is a quotient of a
finite sum of such regular modules. Closure under subquotients
and sums proves sufficiency. Necessity follows by definition.

\begin{proposition}[Relations from a small extension]\label{prop:relations}
Choose minimal coordinates \(B=\Lambda/I\) with \(\Lambda=k[[X_1,\ldots,X_e]]\),
\(\mathfrak t=(X_1,\ldots,X_e)\) and \(I\subset\mathfrak t^2\).
Suppose \(\Lambda/I_n=B/\m_B^n\) is known, \(n\ge2\).
Lift its universal pair tentatively to \(\Lambda/\mathfrak t I_n\),
and let \(o\) be the defect class above, with
\(J=I_n/\mathfrak t I_n\). Then
\[
 I_{n+1}/\mathfrak t I_n
   =\operatorname{im}\big(W^\vee\xrightarrow{\ \lambda\mapsto
     (\lambda\otimes1)o\ }J\big).
\]
Thus the successive tests recover \(B\) in the chosen coordinates, starting with \(I_2=\mathfrak t^2\).
For a Hecke quotient the conclusion requires a comparison with
the same marked problem.
\end{proposition}

\begin{proof}
Contracting \(o\) against \(f\in J^\vee\) gives the obstruction
to the corresponding pushout. Indeed vanishing is equivalent
to correcting all equations there, and a change of lifting
basis at the previous stage lifts too. In minimal coordinates
a change of lifted variables by elements of a small kernel
fixes the values of all relations, since they have degree
at least two and the maximal ideal kills the kernel.
Apply this observation to the characteristic-two surjection \(B\to B/\m_B^n\), with
\(P=I,\ Q=I_n\). The kernel consists of the functionals killing
the image of \(I\) in \(J\). Dualising gives the formula since
\(I_n=I+\mathfrak t^n\) and
\(I+\mathfrak t I_n=I+\mathfrak t^{n+1}\).
\end{proof}

\paragraph{Massey powers and local readings.}
On \(k[t]/t^n\) write
\(\rho=(1+\sum_{i=1}^{n-1}a_it^i)\bar\rho\).
The group law gives the repeated defining system
\[
  da_i=\sum_{j=1}^{i-1}a_j\smile a_{i-j},\qquad
  (a\smile b)(g,h)=a(g)\,g b(h)
\]
with conjugation action and matrix multiplication. The sum
for \(i=n\) represents the matrix Massey power for this
defining system. Its class tests the group law alone.
For example at a trivial dyadic restriction the degree \(n\)
defect of the ordered product is the sum of products of
coefficients of positive degrees adding to \(n\). Neither
unknown degree \(n\) matrix enters. This component can
obstruct the lift even without evaluating the global class.

\subsection{Keeping the tame sign}\label{sec:keepsign}

A calculation after imposing \(U_p=1\) cannot by itself
detect a product involving \(u=1+U_p\). We use two ways of
retaining this variable. A twist isolates the other trace
direction at prime level. A matrix identity then recovers
the missing product. The same row calculation will be useful
when we add a second prime.

\begin{lemma}[Removing the sign from the traces]\label{lem:signtrace}
Let \(K\) have negative prime discriminant \(-N\), odd class
number and complete splitting at \(2\). In any Artinian quotient
\(S\) of \(\mathcal R/2\) of Section~\ref{sec:deform}, write
\(C_S\) for the trace algebra, \(u=1+U_N\) and \(\xi\) for
the additive character of \(\Q(i)\). Set
\[
 R(g)=(1+u\xi(g))\rho(g),\qquad C'_S=\F_2[\Tr R(g):g\in G_\Q].
\]
Then \(C_S=C'_S[u]\), \(u^2=0\) and \(e(C'_S)\le1\).
Up to conjugation over \(C_S\), \(R\) is defined over \(C'_S\).
If \(e(C_S)=2\), then \(e(C'_S)=1\). The dimension drop
need not persist in a quotient killing \(u\).
\end{lemma}

\begin{proof}
By \hyperref[lem:fourmat]{trace descent}, conjugate the
representation into \(C_S\). The \hyperref[lem:tamemark]{tame
mark lemma} then puts \(u\) in \(C_S\) with
\(u^2=0\). The twist is its own inverse, giving the generation
claim. It preserves determinant and tame inertia and makes
the coinvariant eigenvalue at \(N\) one, since
\(\xi(\operatorname{Frob}_N)=1\). Apply \hyperref[lem:fourmat]{trace descent}
to this twist.

Apply the \hyperref[lem:flattest]{finite flat test} to
\(\rho\) over an unramified extension killing a Frobenius
power for \((\rho,\xi)\). The entries on inertia and \(\xi\)
embed its inertia image into a binary vector space, since
inertia differences have zero products. Every binary character
of this image is a sum of the coordinate characters, hence
a unit character. This uses flatness only before twisting.

In particular it applies to the inertia readings of every
tangent of \(C'_S\). The row bound of Section~\ref{sec:selmer}
allows just \(-1\) and a fundamental unit modulo the
discriminant. The level row vanishes for the twist and reads
one on \(-1\), since \(N\equiv7\bmod8\). This removes one
dimension. Conversely adjoining \(u\) adds at most one
generator. When \(u=0\) the trace rings coincide.
\end{proof}

\begin{lemma}[Two rows of the ordered equation]\label{lem:tworows}
Over a commutative ring of characteristic two put
\[
 H=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},\qquad
 M=\begin{pmatrix}d&b\\ \ell&d+s\end{pmatrix},\qquad
 P=(H+\lambda_H I)(M-\beta I).
\]
\begin{enumerate}
\item Suppose \(P=0\), \(\kappa\in(w)\), \(w\kappa=0\),
\(b\in(w^2)\), and for \(h\ge2\)
\[
 \ell=w^{h-1}e\quad(e\text{ a unit}),\qquad s\in(w^{h-1}).
\]
Then \(\lambda_H w^{h-1}=w^h=0\).
\item Suppose \(\lambda_H=wz\), \(\kappa(d+\beta)=\kappa b=0\) and
\(wz^2(M-\beta I)=0\). Then
\[
 P_{11}+zP_{12}=w\ell+wzs,\qquad P_{2*}=zP_{1*},
\]
where stars denote rows.
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(\vartheta=d+\beta\). The entries are
\[
 P=\begin{pmatrix}
 \lambda_H\vartheta+w\ell&\lambda_H b+w(\vartheta+s)\\
 \kappa \vartheta+\lambda_H\ell&\kappa b+\lambda_H(\vartheta+s)
 \end{pmatrix}.
\]
In the first case write \(\kappa=wk\). Multiply the upper
right entry by \(k\). Since \(w^2k=0\), both \(kb\) and
\(\kappa s\) vanish. Thus \(\kappa \vartheta=0\). The lower left
entry gives \(\lambda_H\ell=0\), hence \(\lambda_H w^{h-1}=\lambda_H s=0\).
The lower right now gives \(\lambda_H\vartheta=0\) and the upper left gives
\(w^h=0\). In the second case substitute \(\lambda_H=wz\) in
the displayed matrix.
\end{proof}

\Needspace{16\baselineskip}
\subsection{The order of contact with the ordinary condition}\label{sec:contact}

Fix the tame marks. What does adding the dyadic mark do to
the finite flat deformation problem? There are two operations.
An equation cuts down the ring carrying the representation,
and the mark adds one socle line. We describe both locally.

Let \(B\) be a complete Noetherian local algebra over a finite
field \(k\) of characteristic two with residue field \(k\).
For an unramified finite extension \(F/\Q_2\), let
\(\rho:G_F\to{\rm SL}_2(B)\) be continuous, trivial
residually and finite flat on every Artinian reduction.
For \(i\) in its inertia group \(I_F\) and a Frobenius lift \(\sigma\), put
\[
 H_i=\rho(i)-I,\qquad M=\rho(\sigma),\qquad
 \delta_i=\Tr\rho(i\sigma)-\Tr\rho(\sigma),\qquad
 \Delta=(\delta_i:i\in I_F).
\]
Write \(\mathfrak i\) for the ideal of all entries of the
\(H_i\). Over \(B\) adjoin \(\alpha\equiv1\) and impose both
ordinary identities of Section~\ref{sec:deform} for all local
pairs. Denote the resulting complete algebra by \(B^{\rm ord}\).

\begin{theorem}[Dyadic contact]\label{th:contact}
Each \(\delta_i\) is independent of the Frobenius lift,
\(\mathfrak i\Delta=0\), and \(\Delta\) maps to zero in
\(B^{\rm ord}\).

Suppose now that \(B\) has embedding dimension one and
some \(H_\tau\) has first coefficient a nonzero square-zero
matrix. Then \(\Delta=(\delta_\tau)\) and, with \(\bar B=B/\Delta\),
\[
 \operatorname{im}(B\to B^{\rm ord})=\bar B,\qquad
 B^{\rm ord}\simeq \bar B[z]/(\m_{\bar B} z,z^2).
\]
If \(\delta_\tau\ne0\), then \(B\) is Artinian and the order \(h=\max\{a:\Delta\subseteq\m_B^a\}\)
is at least two. For every parameter \(X\) of \(B\),
\[
 B\simeq k[[X]]/(X^{h+1}),\qquad \bar B\simeq k[[X]]/(X^h).
\]
In particular the contact order \(h\) is the length of the
ordinary image on representations.
\end{theorem}

\begin{proof}
The \hyperref[lem:flattest]{finite flat test} gives
\(H_iH_j=0\). Since \((I+H_i)^{-1}=I+H_i\) and the determinant
is one, \(\Tr H_i=0\). Thus
\(\delta_i=\Tr(H_i(M-I))\in\m_B^2\), unchanged on replacing
\(M\) by \((I+H_j)M\) since \(H_iH_j=0\). For the annihilator use
the \(2\times2\) adjugate identity
\[
 \delta_i H_j=H_i M H_j+\operatorname{adj}(M)H_iH_j=0.
\]
Indeed \(MH_jM^{-1}\) is another inertia difference. In
\(B^{\rm ord}\) the character \(\psi\) is unramified and
the determinant is trivial. Thus both \(i\sigma\) and \(\sigma\)
have trace \(\alpha+\alpha^{-1}\), giving \(\delta_i=0\).

In the one-parameter case \(B\) is a quotient of \(k[[X]]\)
and \(\mathfrak i=\m_B=(X)\). Choose the residual basis
with leading matrix \(e_{12}\). A lower shear with entry
\((H_\tau)_{11}/(H_\tau)_{12}\) gives
\[
 H_\tau=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},
 \qquad (w)=(X),\quad X\kappa=0,\qquad
 M=\begin{pmatrix}d_1&b\\ \ell&d_2\end{pmatrix}.
\]
From \(H_iH_\tau=H_\tau H_i=0\) every entry of \(H_i\)
except its upper right is killed by \(X\). Therefore
\[
 \delta_i=(H_i)_{12}\ell,\qquad \delta_\tau=w\ell .
\]
This proves generation. If \(B=k[[X]]\), multiplication by
\(X\) is injective, so \(X\Delta=0\) forces \(\Delta=0\).
Otherwise \(B=k[[X]]/(X^e)\) for some \(e\ge2\).
A nonzero \(\Delta\) then equals the one-dimensional
annihilator \((X^{e-1})\) of \(X\), so \(h=e-1\).

\phantomsection\emph{Restoring the mark.}\label{par:markchoice}
Over \(\bar B\) we have \(X\ell=0\), hence \(d_1d_2=1\).
The upper right of \(H_\tau(M-\alpha I)=0\) forces
\(Xz=0\) for \(z=\alpha-d_2\). The trace equation gives
\(z(z+d_1+d_2)=0\), hence \(z^2=0\).
Conversely set \(\alpha=d_2+z\) in the claimed algebra.
Its inverse is \(d_1+z\). For each \(i\), all but the upper
right entry of \(H_i\) annihilate \(\m_{\bar B}\), and all entries
kill \(z\). Direct multiplication gives
\[
 H_i(M-\alpha I)=(M-\alpha^{-1}I)H_i=0 .
\]
The two Frobenius factors multiply to zero by Cayley--Hamilton.
These products and \(H_iH_j=0\) suffice for all pairs.
Indeed, for \(D_\chi(g)=\rho(g)-\chi(g)I\), expand
\(D_\chi(gg')\) as \(\rho(g)D_\chi(g')+\chi(g')D_\chi(g)\)
in the left factor, and as \(D_\chi(g)\rho(g')+\chi(g)D_\chi(g')\)
in the right. For the traces, the
powers of \(M\) satisfy the same recurrence as those of
\(\alpha,\alpha^{-1}\), and \(\Tr(H_i M^n)=0\).
Continuity finishes the verification. The map from \(\bar B\)
is injective by setting \(z=0\).
\end{proof}

This calculation also applies to a representation over an
ordinary trace image \(\bar B=k[X]/X^h\) with the indicated inertia
direction. Here \(\Delta=0\). Any quotient retaining \(\bar B\)
and the independent mark tangent retains the whole presentation,
since the only added vector is \(z\). With \(X\mapsto t\)
over \(k[t]/t^n\), \(2\le n\le h\), the choices are exactly
\(z\mapsto b t^{n-1}\), \(b\in k\). Only \(b=0\) extends
one more step for \(n<h\). In Proposition~\ref{prop:relations}
this gives two new quadrics and one relation of degree \(h\)
for \(h>2\), or three quadrics for \(h=2\).

\paragraph{Reading the next coefficient without lifting.}\label{par:nexttrace}
On a representation modulo \(X^n\) we can already evaluate
\[
        \Tr\bigl(\widetilde H_\tau(\widetilde M-I)\bigr)
                         \pmod {X^{n+1}}
\]
with arbitrary matrix lifts. Both factors start in positive
degree, so the value is independent of the lifts. Lifting a
change of basis proves conjugation invariance. If the
representation has a flat continuation, the answer is
\(\delta_\tau\) there. In the sheared coordinates this test
reads \(w\ell+\kappa b\). In particular, if \(b\in(X^2)\),
then \(X\kappa=0\bmod X^n\) removes the second term.
This explains the lower entry in Lemma~\ref{lem:tworows}.
That lemma retains the sign variables, which the trace test
alone cannot recover.

\Needspace{6\baselineskip}\phantomsection
\begin{corollary*}[Several dyadic places]\label{cor:manycontact}
Suppose \(s\ge1\) dyadic restrictions over the same \(B\)
each satisfy Theorem~\ref{th:contact} with one parameter,
and the only new conditions are the separate ordinary
identities with independent marks. Put \(\bar B=B/\sum_v\Delta_v\).
The resulting ring is
\[
  \bar B[z_1,\ldots,z_s]/(\m_{\bar B} z_i,z_i^2:1\le i\le s).
\]
If \(\bar B\) has finite length \(h\), the marked ring has length
\(h+2^s-1\) and type two.
\end{corollary*}

\begin{proof}
Take the tensor product of the marked rings over \(B\).
The new basis vectors are the nonconstant square-free
monomials. Since \(h\ge2\), the socle consists of the
last power of the parameter and \(z_1\cdots z_s\).
\end{proof}

\paragraph{Why one parameter matters.}
Take \(B=\F_2[x,y]/(x^2,y^2)\). Send the ramified unit
character of \(-1\) and the unramified quadratic character
to the commuting involutions
\[
 I+H=I+xI+y e_{12},\qquad M=I+y e_{21},
\]
respectively. Both have determinant one. The finite flat
test applies since \(H^2=0\) and the inertia entries come
from a unit. Here \(\mathfrak i=\m_B\) and \(\Delta=0\),
yet the lower left of \(H(M-\alpha I)\) is \(xy\) for
every mark. Thus even the image on representations can
require more than the trace ideal in two variables.

\subsection{The global obstruction on the scalar line}

Theorem~\ref{th:contact} leaves a precise alternative.
The trace ideal on a one-parameter flat ring is either zero
or the last nonzero power of its maximal ideal. To decide
between them in Section~\ref{ch:5} we will construct one further flat lift.
Its global step uses the following form of duality.

\Needspace{6\baselineskip}
\phantomsection
\begin{lemma*}[Scalar local obstructions]\label{lem:scalarobs}
Let \(K/F\) be an odd-degree extension of number fields,
\(\Sigma\) a finite set containing the ramified, dyadic and
infinite places of \(F\), and \(k=\F_2\).
Use the permutation module \(V=k[\operatorname{Hom}_F(K,\bar F)]\)
with its constant line \(k\mathbf 1\). In \(H^2(G_{F,\Sigma},V)\)
take the subspace \(E\) of classes locally zero off \(2\)
and coming from this line at each \(v\mid2\).
Write \(\operatorname{Cl}_\Sigma(K)\) for the ordinary class
group modulo the primes over the finite places of \(\Sigma\).
There is an exact sequence
\[
 0\longrightarrow\operatorname{Cl}_\Sigma(K)/2
  \longrightarrow E\longrightarrow
  \ker\left(\bigoplus_{v\mid2} k\xrightarrow{\ \sum\ }k\right)
  \longrightarrow0 .
\]
\end{lemma*}

\begin{proof}
By Shapiro \cite[II, Proposition 1.11]{I.1-MilneCFT} and its
local decomposition, the kernel of localisation is the
corresponding kernel for \(\mu_2\) over \(K\).
Its dual consists of quadratic characters unramified outside
\(\Sigma\) and trivial at all places over \(\Sigma\)
\cite[I, Theorem 4.10(a)]{I.1-MilneADT}. Splitting at real
places gives exactly the characters of the indicated ordinary
class group by class field theory \cite[Theorem 0.5]{I.1-MilneCFT}.
Dualising gives the left term.

The sum of coordinates retracts the constant line since
\([K:F]\) is odd. Thus the local scalar classes have well-defined
binary invariants. By global duality
\cite[I, Theorem 4.10(b)]{I.1-MilneADT}, a tuple comes from a
global class precisely when it pairs to zero with every
global invariant in the dual module. These invariants are
the multiples of the sum of coordinates by transitivity.
On the scalar line the pairing therefore just adds the local
invariants. This gives both exactness and surjectivity.
\end{proof}

For \(F=\Q\) and odd class number both outer terms vanish.
This step alone requires no splitting at \(2\). Complete
splitting enters the matrix calculation that puts the
obstruction on the scalar line, and the corrections at
the three dyadic places.

\subsection{When the Hilbert function agrees}\label{sec:matrices}

Can the algebras still differ when every graded dimension
agrees? Consider a local \(\F_2\)-algebra of length eight
with Hilbert function \((1,4,3)\). Its multiplication is
determined by the symmetric map
\[
  \mu\colon V\times V\longrightarrow V_2,\qquad
  V=\m/\m^2,\quad V_2=\m^2 .
\]
Indeed \(\m^3=0\), so the choice of lifts is immaterial.
To display the map, apply a variable functional
\(\lambda=(x,y,z)\in V_2^\vee\) to each product. The coefficients
of \(x,y,z\) in entry \((i,j)\) are the three coordinates of
the product of the \(i\)-th and \(j\)-th generators. Consider
\[
 \begin{pmatrix}
 x&0&y&0\\0&x&z&z\\y&z&0&x\\0&z&x&x
 \end{pmatrix}
 \qquad\qquad
 \begin{pmatrix}
 x&x&y&z\\ x&0&y+z&y+z\\y&y+z&0&x\\z&y+z&x&0
 \end{pmatrix}.
\]
Each gives an algebra on \(\F_2\oplus V\oplus V_2\) by setting
\(V_2\m=0\). The three coefficient matrices in each case are
independent. Direct expansion gives the respective determinants
\[
              (x+y)^2(x+z)^2,\qquad (x+y+z)^4.
\]
Both determinants are nonzero polynomials, so no additional
socle vector comes from \(V\). But the reduced degeneracy loci in
\(\mathbb P(V_2^\vee)\) consist of two lines and one line. An algebra
isomorphism would identify these loci by a projective linear map.
Thus the algebras remain distinct even over an algebraic closure.

Here are the fields giving the two laws, in the same order.
The coordinates on \(V_2\) are the products in positions
\((1,1),(1,3),(2,3)\) of the first matrix and
\((1,1),(1,3),(1,4)\) of the second.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Cubic polynomial & Level & Ordered coordinates of \(V\)\\
\midrule
\(X^3-17X-8\) & \(4481\) & \(T_2-1,T_7-1,T_3,T_{17}\)\\
\(X^3-29X-44\) & \(11321\) & \(T_2-1,T_7-1,T_{11},T_{23}\)\\
\bottomrule
\end{tabular}
\end{center}

For example, the \((1,2)\) entries say that
\((T_2-1)(T_7-1)\) vanishes at \(4481\) and equals
\((T_2-1)^2\ne0\) at \(11321\). The determinant argument shows
that changing the generators cannot remove the distinction.

\paragraph{How to certify eight dimensions.}
In each example the field supplies four candidate generators and
seven independent relations among their ten quadratic monomials.
All cubics then vanish. This gives an upper bound of
\(1+4+(10-7)=8\). The lower bound comes from a different source.
Let \(W_N\) denote the Fricke involution and put \(u=1+W_N\).
Since \(u^2=0\), its Jordan blocks have size one or two.
Theorem~\ref{th:free} excludes blocks of size one for these real
cubics. It also shows that the coinvariant algebra \(A/uA\)
retains at least three independent socle elements, that is,
elements killed by its maximal ideal.
Including the unit, the coinvariants therefore have dimension at
least four. Doubling gives eight. This proves at once that the
four generators and the three surviving quadratic products are
independent in their respective degrees. Theorem~\ref{th:real}
carries out both calculations.

\subsection{The two real cubic fields}\label{sec:pair}

\begin{theorem}[The two real cubics]\label{th:real}
The ordinary blocks of the two fields in Section~\ref{sec:matrices} have the
two multiplication laws displayed there, in that order. Each has length eight,
Hilbert function \((1,4,3)\), type three and multiplicity two.
Put \(t=T_2-1\). At \(4481\) set \(a=T_7-1,\ b=T_3,\ c=T_{17}\). A presentation
on \(t,a,b,c\) is
\[
 ta=tc=b^2=0,\qquad a^2=c^2=bc=t^2,\qquad ac=ab .
\]
At \(11321\) set \(p=T_7-1,\ q=T_{11},\ r=T_{23}\). A presentation
on \(t,p,q,r\) is
\[
 tp=qr=t^2,\qquad p^2=q^2=r^2=0,\qquad pq=pr=t(q+r).
\]
\end{theorem}
\begin{proof}
\emph{Field computation.}
Both polynomials are irreducible modulo 7. Their discriminants are
four times the indicated primes. A simple odd root lifts at 2,
and the discriminant is a square in \(\Q_2\), so the remaining
two roots are also rational there. Thus the odd discriminants are
the field discriminants. PARI/GP with \texttt{bnfcertify} gives
class number one in each case and the following fundamental units
at a root \(\xi\), in order.
\[
\begin{array}{c|rr}
4481 &2\xi^2-2\xi-29&-11\xi^2+9\xi+199\\
11321 &-9\xi^2+15\xi+235&-126\xi^2+522\xi+1429
\end{array}
\]
The following triples use the basis \(-1\) followed by these units.
The level prime is last in the list of odd rows. The last two
columns give one triple per place, with 1 denoting a negative sign.
\[
\begin{array}{c|c|c|c}
 N &\text{odd rows in operator order}&
            \text{values modulo }8&\text{real signs}\\ \hline
 4481&110,\ 011,\ 001,\ 011&737,\ 731,\ 777&100,\ 110,\ 100\\
 11321&100,\ 001,\ 011,\ 001&775,\ 751,\ 735&111,\ 100,\ 111
\end{array}
\]
These data are reproducible by residue-field exponentiation,
2-adic evaluation and rational isolation of the real roots in
\texttt{check\_sign\_freeness.py}.

\emph{Local upper bound.}
The first three odd rows form a basis in each case. Thus the
indicated operators generate by the row surjection and Nakayama.
To reproduce the elimination, interpret a bit string as a row,
express it in the first three rows and replace the coefficients
by the corresponding linear combination of the odd generators.
For instance at \(4481\), \(100=a+b+c,\ 010=b+c,\ 001=c\).
Substitution in (\ref{eq:quad}), the level square and the real
equation gives the seven independent quadrics displayed in each
case, initially in the associated graded ring.

At \(4481\) the surviving products are spanned by \(t^2,tb,ab\).
All three are killed by the generators in the homogeneous quotient,
using \(t^3=ta^2=0\) and \(t^2b=bcb=0\). At \(11321\) use
\(t^2,tq,tr\). Here \(t^3=t^2p=0\) and \(t^2q=t^2r=0\).
Thus \(\m^3=\m^4\) and Nakayama gives \(\m^3=0\). The relations
hold on the named lifts and the length is at most eight.

\emph{Global lower bound.}
Since \(D>0\), Theorem~\ref{th:free} applies to \(\{1,N\}\).
The coinvariants have length at least four, forcing length eight
and \(M=2\). This proves independence in both degrees. Reading
the products in the indicated spanning sets gives the two matrices.
\end{proof}

For \(4481\) the retraction can use \(l=7\). The cubic is
irreducible modulo 7 and \((-4481/7)=-1\). On the trivial-character
row take \(s=l\). The return composite is \(T_7^2\) modulo 2.
Each Fricke sign has multiplicity four in this residual system.
Appendix~\ref{app:symbols} gives the modular-symbol check for both fields.

\section{The integral comparison theorem}\label{ch:4}

\subsection{One comparison for different local problems}\label{sec:master}

The comparison has two inputs. Equations in the deformation ring
bound the number of independent products. Forms show which products
survive. We can make the comparison on a smaller quotient, even
when several trace directions interact. An integral basis then
lifts from the surviving products. For the defect we need to know
how their multiplication lifts as well.

Let \(k\) be a finite field of characteristic two and \(W=W(k)\).
Take a surjection \(R\twoheadrightarrow T\) of complete Noetherian
local \(W\)-algebras with residue field \(k\), with \(T\) finite
free over \(W\). In applications \(R\) represents the specified
deformations with their marks. Constructing the map to the full
Hecke order is part of each application. Put \(A=T/2T\).
Choose \(a\ge0\) elements \(u_i\) of \(R/2R\) squaring to zero
such that \(A\) is free over \(k[u_1,\ldots,u_a]/(u_i^2)\).
Take \(a=0\) if no sign can be removed. Set
\[
 S=R/(2,u_1,\ldots,u_a),\quad B=A/(u_1,\ldots,u_a),\quad
 K=\ker(S\to B),\qquad S_*=S/\m_S K .
\]
Thus every relation in \(B\) holds in \(S_*\) after multiplication
by any radical element.

Only for A.2, suppose \(T\) is generically
\'etale of rank \(n>1\). Extend coefficients to a finite extension
\(\cO/W\) of discrete valuation rings with uniformiser \(\pi\), \(e=\nu_\pi(2)\), and put
\(E=T\otimes_W\cO\). For \(\lambda:E\to\cO\), \(J=\ker\lambda\),
use the normalisation of \cite[\S2]{I.1-BKM},
\[
 e\,\delta_\lambda(E)=
  \ell_{\cO}(J/J^2)-\ell_{\cO}\bigl(\cO/\lambda(\operatorname{Ann}_E J)\bigr).
\]

\Needspace{13\baselineskip}
\phantomsection
\begin{theorem*}[Reconstruction and Wiles defect]\label{th:master}
\leavevmode
\begin{enumerate}
\item[\textbf{A.1}] \emph{Comparison.}
The map \(R\to T\) is an isomorphism if and only if
\(\dim_k S_*\le\dim_k B\).
Alternatively choose \(I=(Y_1,\ldots,Y_s)\subseteq\m_S\)
with \(S/I\) finite and \(I^lB=0\). Put \(D=S/I^{l+1}\).
The same comparison holds if and only if
\[
                  (0:_D I)\longrightarrow B
                  \quad\text{is injective}.
\]
It suffices to separate these vectors on \(A\) after multiplying
arbitrary lifts of their images by \(u_1\cdots u_a\).

If \(S\to B\) induces an isomorphism on cotangent spaces, use
common minimal coordinates \(S=\Lambda/P,\ B=\Lambda/Q\)
with \(\Lambda=k[[\mathbf X]]\) and \(\mathfrak t=(\mathbf X)\).
For a represented problem let
\[
 \partial_{S,B}:(Q/\mathfrak t Q)^\vee\longrightarrow
                  \mathcal E
\]
test lifting the object over \(B\) along the pushouts of
\(\Lambda/\mathfrak t Q\to B\) to one-dimensional kernels.
Use a linear obstruction map to a \(k\)-space \(\mathcal E\)
whose vanishing is equivalent to liftability, as in
Section~\ref{sec:obstructions}. Then
\(\ker\partial_{S,B}=(K/\m_S K)^\vee\) under the natural
inclusion. Thus \(R=T\) if and only if \(\partial_{S,B}\) is injective.

\item[] \emph{Testing relations at their own degrees.}
Lift a \(k\)-basis of \(B/IB\) to \(b_1,\ldots,b_d\) spanning
\(S/I\). Take homogeneous module generators \(p\) of the relations
of the corresponding presentation
\[
 k[\mathbf Y]^d\longrightarrow\operatorname{gr}_I B,\qquad
 e_j\longmapsto [b_j].
\]
The comparison holds exactly when each such \(p\), of degree \(h\),
satisfies
\[
                \sum_j p_j(\mathbf Y)b_j\in I^{h+1}S_* .
\]
One may use \(S\) in place of \(S_*\).
On success the lifts of any graded basis, multiplied by all
square-free sign monomials, give a basis of \(A\) and lift to a
\(W\)-basis of \(R=T\).

\item[\textbf{A.2}] \phantomsection\label{th:integralmult}\emph{Integral multiplication.}
Choose \(b\ge0\) with \(J^2\subseteq\pi^b J\). In the generic
fibre put \(L=\pi^{-b}J\), \(E_b=\cO\cdot1+L\).
Write \(\epsilon\) for the identity of \(J[1/\pi]\) and
\(c=\min\{j\ge0:\pi^j\epsilon\in L\}\). Then
\[
 \boxed{\quad e\,\delta_\lambda(E)
     =(n-2)b+\ell_{\cO}(L/L^2)-c
     =(n-2)b+e\,\delta_\lambda(E_b).\quad}
\]
If some divided multiplication \(v\mapsto xv/\pi^b\) on
\(J/\pi J\), \(x\in J\), has square-free characteristic
polynomial with nonzero constant term, \(E_b\) is finite
\'etale. In this case \(E=\cO\cdot1+\pi^b E_b\) and
\(\delta=(n-2)b/e\) at \emph{every} geometric eigenpoint.
In general, adjoining independent factors \(v_i^2+2v_i=0\)
preserves each defect.
\end{enumerate}
\end{theorem*}

\begin{proof}
\emph{The two finite quotients.}
Equality \(S=B\) suffices. Lifts of a basis generate \(R/2R\)
over the truncated sign algebra by nilpotence. Freeness on
\(A\) gives the matching dimension, and the
\hyperref[lem:integral]{special fibre lemma} applies.
The common annihilator of the shifts in a free module is
identified with its coinvariants by \(u_1\cdots u_a\).
The kernel of \(S_*\to B\) is the finite space \(K/\m_S K\).
Its vanishing gives \(K=0\) by Nakayama.

For the other test, \(D\) is finite since every \(I\)-layer
is finite over \(S/I\). Every nonzero ideal in \(D\) meets
\((0:_D I)\) by taking its last nonzero \(I\)-multiple.
Thus injectivity gives \(D=B\), whence
\(I^l S=I^{l+1}S\) and \(I^l S=0\) by Nakayama.
Both converses follow by reduction. The extra power matters
already for \(k[Y]/Y^{l+1}\to k[Y]/Y^l\).

\emph{Which small extensions lift?}
The natural sequence
\[
 P/\mathfrak t P\longrightarrow Q/\mathfrak t Q
       \longrightarrow K/\m_S K\longrightarrow0
\]
is exact since \(K=Q/P\). For a nonzero functional \(f\)
the pushout divides \(\Lambda/\mathfrak t Q\) by \(\ker f\).
A lift is a homomorphism from \(S\) to this ring over \(B\).
Its coordinates can differ from the tautological ones only
by elements killed by the radical. Since \(P\subset\mathfrak t^2\),
this does not change the value of any relation in \(P\).
Thus a lift exists precisely when \(f\) kills the first image.
Duality proves the kernel formula. Equivalently, one can always
use restriction to \(P/\mathfrak t P\) as an abstract obstruction.
The equation test avoids computing \(P\).

\emph{From graded to actual relations.}
The hypotheses imply that \(S/I\) and \(B/IB\) have the
same basis. The same free graded module surjects onto \(\operatorname{gr}_I S_*\).
The stated tests factor this surjection through
\(\operatorname{gr}_I B\), so the two graded modules agree.
Summing dimensions proves the comparison in A.1. When testing in \(S\) the
conditions imply those in \(S_*\), and necessity follows from
equality. Lifting bases through the two filtrations and then
modulo \(2\) proves the basis assertion. To obtain the actual
products one still expands the higher terms in that basis.

\emph{Dividing the augmentation ideal.}
The containment on \(J^2\) makes \(L\) closed under multiplication,
so \(E_b=\cO\oplus L\) is an order with the same generic fibre.
Using \(J=\pi^b L\), we have
\[
 \ell(J/J^2)=(n-1)b+\ell(L/L^2).
\]
In the generic product the line supported at \(\lambda\) is
spanned by \(1-\epsilon\). A scalar multiple \(t(1-\epsilon)\)
belongs to \(E\) exactly when \(t\in\cO\) and \(t\epsilon\in\pi^bL\).
No negative power of \(\pi\) times \(\epsilon\) can be integral
on a complementary factor. Thus the congruence length is \(b+c\),
and for \(E_b\) it is \(c\). These calculations apply also to
a product of local orders.

The value \(c\) can be read from multiplication alone. Solve
for the identity in a basis of \(L[1/\pi]\) and take the least
power of \(\pi\) clearing its denominators. The product columns
give \(\ell(L/L^2)\) by their maximal minors.

Put \(y=x/\pi^b\). In the square-free test multiplication by
\(y\) on \(L\) is invertible, so \(y\epsilon=y\) implies
\(\epsilon\in L\). On \(L/\pi L\) the minimal polynomial
equals the characteristic polynomial, by separability.
Since the regular action is faithful, \(y\) generates this
algebra of dimension \(n-1\). It is a product of separable
fields. Hence \(E_b=\cO(1-\epsilon)\times L\) is \'etale.
After a splitting extension \(E\) consists of tuples agreeing
modulo \(\pi^b\), symmetric in all coordinates. This proves
the assertion for all points, with the valuation rescaled
under ramified extension.

Finally, on adjoining one factor, translate the chosen root
to zero. Its cotangent summand is \(\cO/(2)\). The annihilator
of the new variable is generated freely over \(E\) by the
linear factor for the other root. Its evaluation is \(\pm2\),
so the congruence length also increases by \(e\). Iterate.
This is the finite free case of tensor additivity
\cite[Proposition 3.30]{I.1-BKM}.
\end{proof}

\paragraph{Why a second precision is necessary.}
Even knowing every product modulo two need not determine the
defect. Take the orders \(\Z_2\cdot1+2^b\Z_2^n\) with
\(b\ge1,\ n\ge3\), augmented at the first component.
In the basis of shifted coordinate vectors \(2^b e_i\)
for \(i>1\), the radical modulo two has square zero for every
\(b\). The cotangent length is \((n-1)b\) and a function
supported at the first point has value in \(2^b\Z_2\), giving
defect \((n-2)b\). Even the value of the first shifted
generator at the point is always zero. These are comparison
orders. The Hilbert calculation explains how this integral
structure can be recognised in a Hecke algebra.

\paragraph{How to use the criterion.}
For a single \(Y\) the homogeneous tests are just the ends of
Jordan chains. With all radical generators in \(I\), the tests
are the initial relations of the block. When predicting a
presentation before knowing \(B\), it suffices to bound the
graded pieces upstairs and find that many independent vectors
downstairs. For example, a spanning set of \(d\) tangent
coordinates and equations spanning all \(\binom{d+1}{2}\)
quadrics give length at most \(d+1\). Equality forces the
square-zero algebra. A rank calculation on tangents alone
cannot give these equations. Even \(k[X]/X^h\) has the same
tangent line for every \(h\ge2\).

The divided multiplication uses only the products modulo
\(\pi^{b+1}\) in an integral basis when the square-free test
succeeds. The residual term in A.2 measures the additional
integral calculation otherwise. Section~\ref{sec:wiles}
gives another closed formula when a sign separates two
monogenic trace images.

\subsubsection{The map for cubic systems}

\begin{theorem}[Integral comparison]\label{th:comparison}
For every cubic system of Section~\ref{sec:cubicsigns} there is a surjection
\[
 \mathcal R\twoheadrightarrow\mathcal T,\qquad
 \Tr\rho(\operatorname{Frob}_r)\mapsto T_r\ (r\nmid2N),\qquad
 \alpha\mapsto\text{the unit root of }X^2-T_2X+2 .
\]
For \(H\) as in Theorem~\ref{th:free},
\(\dim_{\F_2} \mathcal R/2\mathcal R\ge2M|H|\).
For the unrestricted fixed-determinant ring without the parameter
the corresponding lower bound is \(M|H|\).
These are vector-space bounds, allowing infinite dimension.

The displayed map is an isomorphism for the two real examples of
Theorem~\ref{th:real} and under the hypotheses of
Theorem~\ref{th:elementary}.
Consequently their presentations also describe \(\mathcal R/2\mathcal R\).
\end{theorem}

\begin{proof}
\emph{Constructing the map.}
Use the representation of Section~\ref{sec:orders} extended from the trace ring
to \(\mathcal T\). Its specialisations give the required inertia
and ordered identities by the integral injection. For flatness
apply the same lattice argument to \(\mathcal T^2\). Its rational
representation is a subquotient of a finite sum of rational Tate
modules, so each Artinian quotient is a subquotient of finite
torsion at a good reduction prime. The unit root exists by
Hensel lifting. The image contains the odd traces and
\(T_2=\alpha+2/\alpha\) in the target, hence is the whole algebra.
The length estimate follows from Theorem~\ref{th:free}.
Without the refinement the image still contains \(C_0\).
Modulo 2 its image contains \(C\), and \(A=C[T_2]\) is spanned
over \(C\) by \(1,T_2\) since
\(T_2^2+sT_2+1=0\) with \(s=\Tr F\in C\).
This gives the second bound. The unrestricted framed ring
also maps onto this trace image after choosing the lifted basis.

\emph{Transporting the upper bounds.}
It suffices to bound the lengths of finite quotients \(S\) of
\(\mathcal R/2\mathcal R\) mapping onto \(A\). These include all sufficiently
deep radical quotients. In \(S\) write \(C_S\) for the ring of
traces and \(T=\alpha\). By \hyperref[lem:fourmat]{trace descent}
the representation is defined over \(C_S\) up to strict conjugacy.
The submodule \(C_S^2\subset S^2\) inherits flatness at \(2\).
The \hyperref[lem:tamemark]{tame mark lemma} puts \(U_p\)
in \(C_S\) with \(U_p^2=1\).

In fact \(S=C_S[T]\). Otherwise a nonzero cotangent functional
killing this subalgebra gives a nonconstant specialisation to
the dual numbers with constant traces and mark. Uniqueness
in trace descent makes the pair constant up to strict conjugacy,
contrary to representability.

Thus the row surjection, the exact ordinary identities with
\(T\) in place of \(T_2\), and all local quadrics hold in \(S\).
For the two real examples, the bound of eight from seven quadrics and
the matching Hecke length are verified together in
Section~\ref{sec:pair}.
For Theorem~\ref{th:elementary} kill the \(d\) chosen level
shifts. The same six products force length at most four in the
quotient. Restoring each square-zero element at most doubles
length, by the surjection from the quotient onto its principal
ideal. The upper bound is \(4\cdot2^d\). Neither argument requires
a twist grading on the deformation ring.

In both cases the bound equals the Hecke length. In particular
it holds on \(S_*\) of \hyperref[th:master]{Theorem A.1}
with no signs removed, proving the comparison.
\end{proof}

\paragraph{Scope of the comparison.}
These special fibres in the comparison cases are nontrivial local Artin rings with
nilpotents, so the refined functor is obstructed. Formal smoothness
would give a power series special fibre. The argument says nothing
of this kind about smoothness of the unrestricted framed ring.

\subsection{Adding each prime once}\label{sec:once}

For a squarefree change the old forms already carry a new
operator. We first determine its algebra, then ask when new
forms can contribute. Throughout this subsection the weight
is two and the character is trivial.

\begin{theorem}[The old quotient and the smooth case]\label{th:once}
Let \(N\) be odd squarefree and \(B\) a full integral Hecke
block over the integers of a finite unramified extension of
\(\Q_2\). Assume absolute residual irreducibility and residual
prime-to-2 conductor \(N\). Take a finite set \(Q\) of primes
away from \(2N\). At \(N\prod_{q\in Q}q\) retain the same
residual good system, dyadic and original level marks, leaving
all the added marks together. Write \(T_q^{(0)}\) for the
operator at level \(N\).

The image on the old space from \(B\) is canonically
\[
  B[U_q:q\in Q]\big/
       (U_q^2-T_q^{(0)}U_q+q:q\in Q).
\]
It is free on squarefree monomials, independently of the order
of addition. The formula commutes with coefficient change for
this quotient. If all residual traces at \(Q\) are nonzero,
this is the entire upper order. After unramified extension
splitting the residual quadratics, each choice of roots then
gives one copy of the base block.

Nonzero residual trace at \(q\) is equivalent to formal
smoothness of the following local problem at any residual
root, after extending the residue field. Take framed lifts of
the unramified residual representation at \(q\) with determinant
cyclotomic and impose the marked trace and ordered matrix
identities of Section~\ref{sec:deform} with unramified mark
\(U_q\). No global smoothness assertion is made.
\end{theorem}

\begin{proof}
\emph{The old image.} In characteristic zero take the translates
\(f(dz)\), \(d\mid\prod_{q\in Q}q\), of each base eigenform
\cite[Theorem 1.22]{I.1-DDT}. On each pair with indices \(d,dq\),
\(q\nmid d\), the two columns of \(U_q\) are
\((a_q,-q)^t,(1,0)^t\). Hence \(U_q\) is a unit in the
integral image (its characteristic polynomial has unit constant
term). The old scalar \(T_q^{(0)}\) is recovered there as
\(U_q+qU_q^{-1}\). All other base operators act unchanged.
This gives a surjection from the displayed free \(B\)-algebra.
Applying the squarefree monomials to the translate with maximal
index gives every basis vector exactly once. Thus the action
is faithful after inverting 2 and hence integrally.

\emph{Excluding new lines.} At a new prime of exponent one,
local compatibility gives Frobenius trace
\(\pm(1+q)\) on the semisimplified local representation
\cite[Theorems 1.27 and 3.1(e)]{I.1-DDT}. This is zero residually.
Thus for nonzero traces all lines come from the base level,
since the original conductor primes cannot be dropped. The
order acts faithfully there and the roots separate by Hensel's
lemma.

\emph{The marked local ring.} Write \(U=U_q\), let \(F\) be
arithmetic Frobenius and \(1+P\) a generator of the pro-2
tame inertia image. Other inertia is trivial by residual
unramifiedness. Besides \(\det F=q\) the equations are
\[
 \Tr F=U+q/U,\quad
 \Tr P=0,\quad P^2=0,\quad
 (F-q/U)P=P(F-U)=0,\quad (U^2-1)P=0 .
\]
Indeed the last equality is the tame relation \(FP=qPF\)
using the ordered products. Conversely these equations give
\(\det(1+P)=1\) and the tame relation. For Frobenius alone
the ordered identity follows by Cayley--Hamilton. For a word
\((1+P)^iF^j\) the extra term is \(iU^jP\), of trace zero.
It gives zero in all the ordered products by the displayed
equations, first for integer powers and then by continuity.

For nonzero residual trace, \(U^2-1\) is a unit. Inertia
vanishes and the simple root lifts uniquely, leaving only
the smooth fixed-determinant matrix \(F\).
At trace zero with nonscalar residual Frobenius, keep the
integral coefficients. Lift a cyclic vector \(y\) and use
\(y,Fy\) as basis. The equations become
\begin{equation}\label{eq:tamepair}
 F=\begin{pmatrix}0&-q\\1&U+q/U\end{pmatrix},\qquad
 P=b\binom{-U}{1}\begin{pmatrix}1&U\end{pmatrix},
 \qquad b(U^2-1)=0 .
\end{equation}
Indeed \(P(F-U)=0\) gives the second column as \(U\) times
the first. The bottom row of \((F-q/U)P=0\) gives the top
entry of the first column as \(-U\) times its bottom entry.
Conversely the formulas give every equation above. Thus
\((b)\) is the intrinsic ideal of inertia differences, although
\(b=P_{21}\) uses the basis.

Reduce now to characteristic two and put \(v=U+1\).
Taking \(b=v=x\) over \(k[x]/x^3\) cannot lift modulo
\(x^4\), since \(bv^2\) would have leading term \(x^3\).
We may keep \(y\) fixed in every lift.
If residual Frobenius is scalar, take
\(F=I+xE_{12},\ P=xE_{21},\ U=1\) modulo \(x^2\).
In any lift modulo \(x^3\), \((F-q/U)P\) has nonzero
coefficient \(E_{11}\) at \(x^2\). Here \(E_{ij}\) are
matrix units. Both failures already occur over the residue
field \(k\), proving necessity.
\end{proof}

\subsection{An integral comparison over a real quadratic field}\label{sec:hilbertfull}
At norm \(40289\) the comparison gives a rank-six order
with five independent tangent directions. The second inertia
generator at the inert dyadic place is decisive for the upper
bound. For the lower bound we use definite quaternionic forms.
In fact the level involution cannot act freely on this block.

\paragraph{What doubling alone gives.}\label{par:hilbertdouble}
For dihedral induction with a class quotient one needs a quotient
\((C_3\times P)\rtimes C_2\) with inversion action.
Over a totally real field one must impose this action,
since the norm of an ideal may give a nontrivial extended
class. The same two trace combinations span the group algebra
and the Kummer construction still cuts out the linearised
cocycles by restriction to the kernel of the model.
Deo, Dimitrov and Wiese \cite[Theorem 0.1]{I.1-DDW} give
dyadic unramifiedness for the cuspidal parallel weight-one
Hilbert pseudo-representation at level prime to the coefficient
prime. We can compare the dyadic marks themselves as follows.

Let \(F\) be totally real, \(k\) a finite field of characteristic
two, and \(B\) a finite local \(k\)-algebra with residue \(k\).
Suppose there is a normalised parallel weight-one cuspidal
eigenform over \(B\) (in the Katz space tensored with \(B\)),
of odd level \(\mathfrak N\) and trivial character. Assume its
good eigenvalues away from \(2\mathfrak N\) generate \(B\)
and write \(a_v\in\m_B\) for its eigenvalues at \(v\mid2\).
Suppose a matching determinant-one representation over \(B\)
is unramified at each \(v\mid2\) with Frobenius trace \(a_v\).
Then both the ring of dyadic refinements of this fixed
representation and the image of the good and dyadic operators
on its doubled weight-two forms are
\[
  B[U_v:v\mid2]/(U_v^2+a_vU_v+1:v\mid2).
\]

Indeed the unramified representation has a finite \'{e}tale
model. The trace condition at Frobenius gives the quadratic.
For all powers the trace follows by recurrence and the ordered
product by Cayley--Hamilton, since each difference is divisible
by the corresponding linear factor in Frobenius. Continuity
gives both identities on the whole group.

On the form side take the partial Frobenius translates
\(V_{\mathfrak d}f\) for squarefree \(\mathfrak d\mid2\),
including the Hasse multiple. Use Dimitrov--Wiese
\cite[Proposition 3.6, Lemma 3.7 and Proposition 4.1]{I.1-DWH}
with \(p=2\). Their operator formulas extend by linearity.
The coefficients at the same squarefree ideals form a triangular
matrix with diagonal one, since the coefficient at \(\mathfrak b\)
is that of \(f\) at \(\mathfrak b/\mathfrak d\), zero for
nonintegral index. Good operators act by the original scalars.
At \(v\) the operator sends a translate indexed by a multiple
of \(v\) to the one with \(v\) removed. For \(v\nmid\mathfrak d\)
it sends \(V_{\mathfrak d}f\) to
\(a_vV_{\mathfrak d}f+V_{v\mathfrak d}f\). Applying squarefree products
to the translate indexed by all dyadic primes gives the basis.
This proves faithfulness of the displayed algebra on this
subspace, including for nonreduced \(B\).

For \(s\) dyadic primes the length is \(2^s\dim_k B\).
Reduction over \(B\) gives \(k[x_v]/(x_v^2:v\mid2)\) with
\(x_v=U_v+1\). The type of the displayed algebra is that of
\(B\). Indeed its socle lies in the free span of squarefree
monomials with coefficients in \(\soc(B)\), where the \(x_v\)
kill exactly the common top monomial with those coefficients.
Thus a field-valued packet alone gives type one. This calculation
identifies a quotient on the forms side. To reach a full
integral block we need different bounds. We obtain them from
relative cubic units and definite quaternionic forms.

\paragraph{The field and level.}

Write \(F=\Q(w)\), \(w^2=w+1\), with \(w>0\). The field has
narrow class number one by Minkowski and the unit of norm \(-1\).
Let \(v=(2)\) and put
\[
 \mathfrak p=(491w-830),\quad {\rm N}\mathfrak p=40289,\qquad
 E:\ y^2+xy=x^3-(1+w)x^2+x+w-1 .
\]
Use \(\bar\rho=E[2]\) and parallel weight two, trivial character.
Let \(\mathcal T\) be the full integral Hecke order on the ordinary
cuspidal block of level \(\Gamma_0(\mathfrak p)\) with this residual
system, including \(T_v\) and \(U_{\mathfrak p}\). We take the order
generated on characteristic-zero forms and complete at the residual
ideal. No lifting assertion about all mod 2 Hilbert forms is involved.

Over Artinian local \(\Z_2\)-algebras with residue \(\F_2\)
use strict lifts of \(\bar\rho\) with cyclotomic determinant,
unramified at finite places outside \(v,\mathfrak p\), with
inertia trace two at \(\mathfrak p\). At \(v\) require the
underlying module to have a finite flat model over \(\cO_{F_v}\).
Mark a variable unit \(\alpha\equiv1\), with unramified
character \(\psi\) of arithmetic Frobenius value \(\alpha\).
Require for all \(g,h\in G_{F_v}\), with \(\chi\) cyclotomic,
\[
 \begin{split}
 \Tr\rho(g)&=\chi(g)\psi(g)^{-1}+\psi(g),\\
 (\rho(g)-\chi(g)\psi(g)^{-1}I)(\rho(h)-\psi(h)I)&=0 .
 \end{split}
\]
There are no additional conditions at infinity. Denote the
representing ring by \(\mathcal R\).

\Needspace{11\baselineskip}
\begin{theorem}[A Hilbert block of type five]\label{th:hilbertfull}
The natural map \(\mathcal R\longrightarrow\mathcal T\) is an
isomorphism of finite free \(\Z_2\)-algebras of rank six. It
takes \(\alpha\) to the unit root of \(X^2-T_vX+4\). Both
special fibres are
\[
                 \F_2[X_1,\ldots,X_5]/(X_1,\ldots,X_5)^2 .
\]
The five generators can be taken to be the operators at
\((2),(2+w),(3),(4-w),(7)\), each shifted by its residue.
The Fricke shift \(1+W_{\mathfrak p}\) has rank one by
multiplication on the special fibre and rank two on the
selected quaternionic module modulo 2.
\end{theorem}

\begin{proof}
\emph{The residual system.}
The discriminant of the displayed equation is \(491w-830\).
Its valuation one gives multiplicative reduction at \(\mathfrak p\),
and the curve has good reduction elsewhere. The nonzero
2-division points give a relative cubic field \(K\) by setting
\(X=4x\), with polynomial
\[
          X^3-(3+4w)X^2+16X+64(w-1).
\]
Its discriminant is \(256(491w-830)\). Below we check that it
is irreducible, with \(v\) split completely in \(K/F\).
Hence the image is \(S_3={\rm GL}_2(\F_2)\), absolutely
irreducible, with transvection inertia at \(\mathfrak p\)
and trivial restriction at \(v\). In particular the conductor
away from 2 is \(\mathfrak p\). The curve is ordinary at \(v\)
with trace \(-1\).

By Freitas, Le Hung and Siksek \cite[Theorem 1]{I.1-FLS5} the
curve is modular. Its compatible system fixes the central
character and level by the determinant and local compatibility
away from the coefficient prime, varying the latter
\cite[\S2.4.1]{I.1-Allen5}. This places the specified system in
our space. Every characteristic-zero constituent in the block
is new at \(\mathfrak p\) by residual ramification. The
local factor is an unramified twist of Steinberg, since the
conductor exponent is one and the central character is trivial.
Thus the tame mark is the Frobenius value on inertia
coinvariants and equals \(U_{\mathfrak p}=\pm1\).

\emph{The map on integral rings.}
The argument of Section~\ref{sec:deform} for representability
applies over \(F\), using finiteness of the square classes
unramified outside a finite set over the splitting field.
Chebotarev puts all traces in the closed order generated
away from \(\mathfrak p\). Apply \hyperref[lem:fourmat]{trace
descent} there. The \hyperref[lem:tamemark]{tame mark lemma}
with \(q=40289\) recovers \(U_{\mathfrak p}\) in that order.
It remains to check the condition at \(v\).

On each eigenline the ordinary stabilisation at \(v\) has
unit eigenvalue \(\alpha\) as in the statement. In parallel
weight two the ordinary quotient of the Galois representation
is unramified with that Frobenius value
\cite[\S2.4.1, arithmetic Frobenius convention]{I.1-Allen5}.
The other character is \(\chi\psi^{-1}\). Hence both identities
hold on the order by its integral embedding into the product of
the rings of integers. Saito \cite[Theorems 0 and 1]{I.1-Saito}
applies in even degree because \(\mathfrak p\) supplies a
discrete-series place. At \(v\) the local factor is spherical,
so the potentially semistable representation has trivial
Weil--Deligne inertia and zero monodromy, hence is crystalline.
We use the Tate-module normalisation. The characters give weights \(0,1\) at both embeddings in the
convention of cyclotomic weight one.

Now regard \(\mathcal T^2\) as a single \(\Z_2\)-lattice.
Its rational representation at \(v\) is crystalline with
these weights. The lattice theorem \cite[Theorem 2.2.1]{I.1-Liu5}
realises this very lattice as the Tate module of a
Barsotti--Tate group over \(\cO_{F_v}\). Finite quotients
are subquotients of its finite flat torsion, so the flat
condition holds on all Artinian reductions. This step controls
the integral lattice across congruent eigenlines.
We obtain a surjection \(\mathcal R\to\mathcal T\), since the
image contains the tame operator, the good odd traces and
\(T_v=\alpha+4/\alpha\).

\emph{Four unit directions and one mark.}
Here \(2\) is inert in \(F\). Type five comes from several
directions at a single dyadic place. The one-parameter
hypothesis of Theorem~\ref{th:contact} will fail.
As in Section~\ref{sec:selmer}, write a first-order lift as
\((1+eZ)\bar\rho\), \(e^2=0\). The three nonzero square-zero
matrices form a permutation basis of the traceless matrices.
Shapiro identifies the cohomology class with a square class
of \(K\). Allowing all matrix coboundaries kills the class
of \(491w-830\), the sign character on the stabiliser of a
letter. Away from \(v,\mathfrak p\) all valuations are even.
At the ramified prime above \(\mathfrak p\) the two exchanged
coordinates sum to zero on tame inertia by the trace condition,
giving even valuation there too. At \(v\) the \hyperref[lem:flattest]{finite flat test}
applies since
\(F_v/\Q_2\) is unramified and the residual action is trivial.
The one free valuation at the simple prime over \(\mathfrak p\)
is removed by the sign class. As \(K\) has class number one,
only units modulo squares remain. These have dimension four
by signature \((2,2)\). With the mark this bounds the tangent
dimension by five. We require no realisation assertion about
these classes for the upper bound.

Here are reproducible inputs for the local calculation.
Take \(Y\) with minimal polynomial
\(Y^6-Y^5-2Y^4-9Y^3-15Y^2-14Y-4\). In increasing order of
powers of \(Y\) the coefficients of ten times \(w,a,b\) are
\[
  \begin{pmatrix}
  28&39&28&4&7&-4\\
  -26&-38&-31&-8&-4&3\\
  2&16&27&6&-2&-1
  \end{pmatrix}.
\]
The cubic root is \(Y^4-2Y^3-Y^2-6Y-4\). The checker verifies
the equations, degree, signature and absolute discriminant
\(125\cdot40289\), certifies class number one by PARI and
checks the unit basis \((-1,w,a,b)\) modulo squares.
At the three dyadic primes the residues modulo 8, written
as pairs in \(1,w\), are
\[
 \begin{array}{c|ccc}
 -1&(7,0)&(7,0)&(7,0)\\
 w &(0,1)&(0,1)&(0,1)\\
 a &(7,1)&(1,7)&(5,0)\\
 b &(3,4)&(5,7)&(3,6)
 \end{array}.
\]
For a local unit \(d\) read the two binary coordinates of
\((d^3-1)/2\bmod2\). These are the evaluations on two fixed
inertia elements. Indeed cubing removes the residue group,
and these two additive coordinates on unit square classes
have common kernel the unramified line. To see the kernel,
units \(1+4c\) give the equation \(Z^2+Z=c\) on extracting
a square root. They are square or unramified according to the
residue trace of \(c\), by Hensel. Both coordinates are onto
jointly by testing \(1+2c\). Local Kummer duality now gives
the required inertia elements. For a Frobenius lift from
reciprocity of 2 the bit is
\(({\rm N}_{F_v/\Q_2}(d)^2-1)/8\bmod2\) by compatibility of
Hilbert symbols with norm.

Use cotangent coordinates \(d_1,\ldots,d_4\) dual to the
listed units and set
\(x=d_1+d_4,\ y=d_2+d_4,\ z=d_3,\ s=d_4,\ t=\alpha-1\).
These denote images in the cotangent space, without presuming
independence. Applying the matrix \(\mathsf M\) of
Section~\ref{sec:selmer} to each triple gives the two inertia
differences and the Frobenius difference from \(\alpha I\)
to first order.
\[
 A=\begin{pmatrix}x&0\\z&x\end{pmatrix},\qquad
 B=\begin{pmatrix}y&z+s\\z&y\end{pmatrix},\qquad
 C=\begin{pmatrix}t&s\\s&t\end{pmatrix}.
\]
The nonsquare bits at the ramified prime are \(0,1,0,1\),
so \(U_{\mathfrak p}-1\) has first part \(y\).
Indeed a Frobenius lift with trivial residual action reads
one exchanged coordinate on the deformed coinvariant line.

In the associated graded of \(\mathcal R/2\) every ordered
product of these matrices vanishes in degree two, since
\(\alpha^{-1}=\alpha\) to first order. From \(AC\) we get
\(xt=xs=zt=zs=0\). Then \(AB\) gives
\(xy=xz=yz=z^2=0\), and \(BC\) gives
\(yt=s^2=ys=st=0\). The squares give \(x^2=y^2=t^2=0\).
Thus the radical has square zero by Nakayama, and length is
at most six.

\emph{The independent lower bound.}
The prediction of this square-zero algebra was recorded
\href{https://github.com/royvanrijn/jacobian-research/commit/93e20f4f648741f1ac8e495b6e7cb59aae855628}{before computing the Hecke action}.
The two parts of \texttt{check\_hilbert\_40289.py} use separate
inputs. The automorphic part uses the curve and level, with
no unit or deformation data.

Use the definite method of Demb\'el\'e and Voight
\cite[Theorem 3.9, Examples 4.4 and 4.6]{I.1-DV5}. The Hamilton
algebra over \(F\) ramifies precisely at the two real places.
The maximal order with basis
\[
  1,\ i,\ k,\ ik,\qquad k=((1+w)+wi+j)/2,\qquad
  i^2=j^2=-1,\quad ij=-ji
\]
has class number one. Its norm-one units modulo signs give
\(\Gamma\) of order 60. Use the integral permutation module
on \(\Gamma\backslash\mathbf P^1(\F_{40289})\).
In characteristic zero the cuspidal part gives the entire
Hilbert cusp space, since the finite discriminant is one.

Reduce \(w\) to \(3448\), take \(i={\rm diag}(r,-r)\) with
\(r^2=-1\), and \(j=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
The 672 orbits index the columns. For a totally positive
generator \(\pi\) of a good prime, send an orbit representative
\(P\) to the sum of the orbits of \(\gamma P\) for the
elements of norm \(\pi\) modulo left norm-one units.
To enumerate, write \(2\gamma\) in Hamilton coordinates over
\(\Z[w]\) and require the sum of their squares to equal
\(4\pi\), checking membership in the order. The search is
exhaustive since \(\Tr((m+nw)^2)=m^2+(m+n)^2+2n^2\).
The checker verifies \(1+{\rm N}(\pi)\) cosets and also
reproduces the five matrices of \cite[Example 4.4]{I.1-DV5}
at norm 61 up to a common permutation.

The following cuts take the generalised eigenspace at the
curve trace modulo 2, in the order displayed. The final row
counts independent shifts cumulatively on the last space.
\[
 \begin{array}{c|rrrrr}
 \pi&2&2+w&3&4-w&7\\ \hline
 a_\pi(E)&-1&2&-4&3&-5\\
 \text{dimension after cut}&7&7&7&6&6\\
 \text{rank of span}&1&2&3&4&5
 \end{array}
\]
The cut at \(4-w\) excludes the constant system, since
\(1+11\) is even and the curve trace is odd.

The selected lattice has rank six by lifting the primary
idempotents in the finite Hecke order. On this lattice first
take just the order generated away from \(\mathfrak p\).
The characteristic-zero Hecke isomorphism identifies the
two generated orders, since a polynomial relation with integral
coefficients can be tested after inverting 2. By simultaneous
diagonalisation this order has rank at most six. Its reduction
has image of dimension at least six, since the five shifts have
pairwise zero products and are independent together with the
identity. Thus the reduction acts faithfully and is local.
The selection is a single residual system containing \(E\).
Its tame operator is recovered integrally as above. No
identification of the two lattices was required.
These six independent operators attain the bound from the
fifteen quadrics. Apply \hyperref[th:master]{Theorem A.1}
with no free sign.

Finally the tangent bound is attained, so \(y\ne0\).
On the Steinberg new line \(W_{\mathfrak p}=-U_{\mathfrak p}\).
Indeed in the model by functions on the local projective line
modulo constants the Fricke matrix exchanges the two Iwahori
orbits. The untwisted \(U\) acts by one, as seen by summing
the translates of the characteristic function of the integers
over the residue classes. The unramified twist multiplies both
operators by its uniformiser value. Thus the shift generates
a one-dimensional ideal. Freeness would require dimension three.

The same shift on the quaternionic module can be read off
from two good primes. In the relative cubic their splitting
types at \(2+w,7\) are \(1+2,3\). A transposition reads
the nonsquare bit on the exchanged pair, and a three-cycle
reads the bit on its orbit, by the trace formula of
Section~\ref{sec:selmer}. In the order \((-1,w,a,b)\),
raising the units to the half-orders of the multiplicative
groups of \(\F_{25},\F_{7^6}\) gives rows \(0001,0100\).
Their sum is \(y\). Since the radical has square zero this
gives the exact identity modulo 2
\[
  1+W_{\mathfrak p}=T_{(2+w)}+(T_{(7)}+1).
\]
The sum of these two shifts has matrix rank two on the
six-dimensional primary space.
\end{proof}

\paragraph{How many equations does the lifting test detect?}
For a square-zero radical of dimension \(e\), the image in
Proposition~\ref{prop:relations} at \(n=2\) is the entire
space of \(e(e+1)/2\) quadrics. Thus we obtain fifteen here.
For a square-zero radical of dimension three the same test gives six. These counts include the local equations
and the dyadic mark. They give no count of independent ordinary
cup classes in global cohomology. In each application it is
the automorphic lower bound that justifies passing from the
deformation ring to the Hecke algebra.

\Needspace{10\baselineskip}
\phantomsection
\begin{corollary*}[The integral order at norm \(40289\)]\label{cor:hilbertdefect}
Let \(W_4=W(\F_{16})\), the unramified quartic order. In
Theorem~\ref{th:hilbertfull} one has
\[
 \mathcal T\simeq \Z_2\cdot1+2(\Z_2\times\Z_2\times W_4).
\]
The six geometric eigenpoints have normalised Wiles defect four.

\end{corollary*}

\begin{proof}
Use the augmentation given by the curve. Subtract the five
curve traces in the table of Theorem~\ref{th:hilbertfull} from
the corresponding Hecke operators, in the same order, to get
\(x_1,\ldots,x_5\). They form an integral basis of the
augmentation ideal \(J\), since together with \(1\) they give
a basis modulo two. The square-zero calculation gives
\(J^2\subseteq 2J\). We need just five products modulo four.
In row convention the coefficient matrix of \(x_2 x_i/2\)
in \(J/2J\) is
\[
 \begin{pmatrix}
 0&1&0&0&1\\
 0&0&1&0&0\\
 1&0&1&0&0\\
 1&0&0&1&0\\
 0&1&0&1&0
 \end{pmatrix},
 \qquad
 \chi(Z)=(Z+1)(Z^4+Z^3+1).
\]
The quartic has no root and is prime to \(Z^2+Z+1\).

Here are details of the precision and lattice check in
\texttt{check\_hilbert\_defect.py}. Use the same \(672\) orbits
as before. Write \(D_i\) for the integral Brandt matrices
shifted by the curve traces. On the selected lattice every
\(D_i^2\) is divisible by two. Thus the reduction modulo four
of that direct summand lies in the common left kernel of
\(D_1^4,D_4^4\). Their horizontal concatenation has rank \(666\)
modulo two. A unit minor therefore leaves at most six free
coordinates in the kernel, and the rank-six summand fills it.
Lift the kernel basis with six identity columns by solving
modulo two for the correction divided by two. Restrict each
\(D_i\) to these rows. The flattened matrices and the identity
have a unit minor of size six. Solving there and checking all
entries gives the products, which we can now divide by two in
the order. Repeating modulo \(16\) with \(D_4^8,D_2^8,D_1^8\)
gives the same coefficients modulo four before division.

Apply \hyperref[th:integralmult]{Theorem A.2} with \(n=6,b=e=1\).
The curve supplies one rational factor. The two irreducible
factors of \(\chi\) give the other rational factor and the
unramified quartic. In particular at the original six points
the cotangent and congruence lengths over a splitting
unramified ring are five and one.
\end{proof}

\section{Prime-level reconstruction and the Wiles defect}\label{ch:5}\label{sec:prime}

For a negative prime discriminant, genus theory gives \(P=1\).
There is only one nonidentity level involution, Fricke, and it
is precisely the sign excluded by Theorem~\ref{th:free}. We
lose the isomorphism between kernel layers in
the free-sign argument of Section~\ref{sec:geometry}. Two tools remain. The Fricke quotient
still controls length, and the square classes of the cubic
field still bound the number of generators. We first separate
the unramified classes, then use the quotient when the cubic
class number is odd.

\subsection{Unramified cotangent directions at prime level}\label{sec:oct}

At prime level the lower bound \(e(A)\ge\omega(N)\) of
Corollary~\ref{cor:growth} gives only one generator. To address
the boundedness question of \cite[\S5]{I.1-KW} here we pass from the
quadratic resolvent to the class group of the cubic field itself.
Bhargava and Ghate \cite[Corollary 7.12 and \S8]{I.1-BG} use
quartic fields and cubic class groups to count forms. Here the
trace of a four-cycle records a class character inside a fixed
residual system. Its value survives reduction modulo 2 even
though it vanishes in the residue field.

\begin{theorem}[A class group quotient]\label{th:oct}
Let \(K\) be a cubic field of discriminant \(D=-N\) with \(N\)
prime. Suppose \(2\) splits completely in \(K\).
Let \(V=\operatorname{Cl}(K)/2\operatorname{Cl}(K)\),
\(\rho_K=\dim_{\F_2} V\), and \(B=\F_2\oplus V\) with \(V^2=0\).
There is a surjection
\[
             A\twoheadrightarrow B[t]/(t^2),\qquad T_2\mapsto1+t .
\]
For \(l\nmid2N\) the image of
\(T_l-\Tr\bar\rho(\operatorname{Frob}_l)\) is the class in
\(V\) of the degree-two prime above \(l\) if the splitting
type is \((1,2)\), and zero otherwise. In particular
\[
       \max(3,\rho_K+1)\le e(A):=\dim_{\F_2}\m_A/\m_A^2\le \rho_K+3 .
\]
\end{theorem}

\begin{proof}
\emph{The quartic field for a character.}
Take \(0\ne\lambda\in V^\vee\). By class field theory it gives
a quadratic extension \(K(\sqrt{x})/K\) unramified at all finite
places and split at the real place. Every finite valuation of
\(x\) is even and its norm is positive, hence a rational square.
Write \(E\) for the normal closure of \(K\). Adjoin to \(E\)
square roots of the three conjugates of \(x\), choosing their
product rational. The resulting Galois group embeds in
\[
  \{(\epsilon_1,\epsilon_2,\epsilon_3)\in\{\pm1\}^3:
       \epsilon_1\epsilon_2\epsilon_3=1\}\rtimes S_3\simeq S_4.
\]
This is the affine action on the four sign triples. The kernel
over \(E\) is nontrivial. Otherwise \(K(\sqrt{x})=E\), impossible
at the real place. The three nonidentity sign changes are
permuted transitively, so the kernel has order four.

The extension over \(E\) is unramified at finite places by
base change. At \(N\) inertia thus has order two and projects
to a transposition in \(S_3\). It is a transposition in \(S_4\),
since double transpositions lie in the kernel. A quartic field
cut out by a point stabiliser has tame discriminant exponent one
at \(N\) and is unramified elsewhere. Complex conjugation also
projects to a transposition, so its discriminant is \(-N\).

\emph{The trace retained modulo 2.}
Since \(N\equiv7\bmod8\), Serre's prime-conductor criterion
\cite[Theorem 8.2, case (c1)]{I.1-BG} gives an odd complex lift
of conductor \(N\) of this octahedral projective representation.
Langlands--Tunnell gives a normalised weight-one newform \(f\)
of that level with these good traces
\cite[Theorem 2.1 and its proof]{I.1-BG}. The determinant is
\(\chi_{-N}\). Indeed conductor exponent one leaves a fixed
line at \(N\), so the other inertia eigenvalue is \(-1\)
by the projective transposition. The determinant differs from
the sign by a character unramified at every finite prime,
necessarily trivial.

For an element with projective eigenvalue ratio \(\xi\), the
trace squared is \(\det(\rho)(2+\xi+\xi^{-1})\), where \(\rho\)
denotes the complex lift here. Thus traces for projective
orders \(1,2,3,4\) are respectively
\[
                   \pm2,\quad 0,\quad\pm1,\quad\pm\sqrt{-2}.
\]
In the last case a four-cycle is odd. Reduce in a sufficiently
large 2-adic coefficient ring \(\cO\) modulo \(2\cO\).
The image \(\epsilon\) of \(\sqrt{-2}\) has square zero and
is nonzero since its valuation is \(1/2\) with \(v(2)=1\).
Reduction to the residue field would lose this direction.

For splitting type \((1,2)\), the Frobenius element exchanges
two conjugates. Its square acts on a root above either exchanged
embedding by the Frobenius of the degree-two prime \(\mathfrak l\)
of \(K\). Its sign there is \((-1)^{\lambda([\mathfrak l])}\).
On the fixed embedding the square acts trivially. Thus Frobenius
has order four in \(S_4\) exactly for bit one. For a three-cycle
every lift to \(S_4\) has order three, and above the identity
the order divides two. In particular \(a_2(f)=0\bmod2\) by
complete splitting in \(K\).

\emph{Realisation in weight two.}
Multiply \(f\) by the principal norm theta series of
Section~\ref{sec:negative} to get a weight-two cusp form of trivial character.
Its reduction \(g\) has expansion \(\bar f(q)\).
For odd good primes the weight-one and weight-two formulas
agree modulo 2. At 2 coefficient extraction and the weight-one
recursion give
\[
           T_2g=\bar f(q^2),\qquad T_2^2g=g .
\]
This construction avoids squaring the coefficients.
The two series span a free module of rank two over \(\cO/2\cO\) by the
coefficients of \(q,q^2\). They belong to the desired summand
by their good residues and the uniqueness in Section~\ref{sec:local}.
The odd good operators act by the scalars just calculated and
\(T_2\) interchanges the pair. Since these operators generate
\(A\), we obtain its action in
\(\F_2[\epsilon,t]/(\epsilon^2,t^2)\), with \(t\) the
interchange matrix plus the identity. This ring embeds in the
matrix ring on the pair by inspection of the off-diagonal and
diagonal entries.

Take these maps for a basis of \(V^\vee\) and combine their
coordinates. The odd shifts have only \(\epsilon\)-coordinates,
the prescribed classes in \(V\). They span \(V\). Otherwise
some nonzero \(\lambda\) kills all of them, in contradiction
with Chebotarev applied to a four-cycle in its \(S_4\)-extension.
The simultaneous image is therefore \(B[t]/(t^2)\), with
\(t\) common to all factors. When \(\rho_K=0\) the dihedral quotient
already gives the assertion, since \(P=1\) by genus theory.

\emph{The upper bound and local inertia.}
At prime level multiplication by \(D\) removes the only possible
odd valuation, at the simple prime above \(N\). Thus
\(\mathcal X/\langle D\rangle=\operatorname{Sel}_2(K)\) via the
splitting of Section~\ref{sec:selmer}. Its dimension is
\(\rho_K+2\), giving \(e(A)\le\rho_K+3\).

More precisely the space of maps \(A\to\F_2[\epsilon]/(\epsilon^2)\)
lifting the residue map injects by the rows and \(T_2-1\) into
\(\operatorname{Sel}_2(K)\oplus\F_2\).
It contains the entire unramified subspace \(V^\vee\oplus\F_2\)
by the quotient just proved. Indeed the Kummer classes of the
class characters have exactly the displayed good rows. Let
\(\delta\) be the dimension of the image of the realised classes
under the three local bits \([x_i\equiv3\bmod4]\) on unit parts
at 2. The kernel of these bits in \(\operatorname{Sel}_2(K)\)
is precisely \(V^\vee\). Vanishing means unramifiedness at 2,
and the norm, a signed square, must then be positive by reduction
of its unit part modulo 4. Thus the real place splits too.
Consequently
\[
                      e(A)=1+\rho_K+\delta,\qquad 0\le\delta\le2 .
\]

Finally \(e(A)\ge3\). Otherwise the image of the trace radical
\(\mathfrak n\) in \(\m_A/\m_A^2\) has dimension at most one,
since the quotient detects \(T_2-1\) separately. Kill a single
\(x\in\mathfrak n\) spanning this image, taking zero if necessary.
In \(A/(x)\) the radical is generated by \(T_2-1\) and the image
of \(\mathfrak n\) lies in its square. The determinant of the
local Frobenius \(F\equiv I\bmod\mathfrak n\) gives
\(\Tr F\in\mathfrak n^2\), so
\((T_2-1)^2=T_2\Tr F\) lies in the fourth power there.
By Nakayama the radical square vanishes. Hence
\(\dim\operatorname{Ann}_A(x)=\dim A/(x)\le2\), contradicting
Theorem~\ref{th:free} since the annihilator contains the socle.
\end{proof}

For example, at \(N=36191\) take \(X^3+41X-106\).
The class group is \(C_2\times C_2\). The degree-two primes
above \(7,11,23\) have respective coordinates \((1,1),(0,1),(1,0)\)
in a common basis, as verified in \texttt{check\_prime\_directions.py}.
Thus \(T_7,T_{11},T_2-1\) are independent in the cotangent space.
The relation \(T_7+T_{11}+T_{23}=0\) in the displayed quotient
need not hold in the block.

For odd cubic class number we get \(e(A)=3\) and the whole
Selmer space occurs. In general the predicted equality \(e(A)=\rho_K+3\)
amounts to \(\delta=2\). Even without this equality, unbounded
embedding dimension in this negative prime-discriminant family
is equivalent to unbounded cubic class group 2-rank in the same
family. We prove neither unboundedness assertion at prime level.

The quadratic class group cannot supply such a sequence. Indeed
in \(\Q(\sqrt{-N})\) conjugation inverts classes. A class killed
by two has a representative \(\mathfrak a\) with
\(\overline{\mathfrak a}=(\alpha)\mathfrak a\), where
\(\alpha\bar\alpha=1\) by positivity. Write
\(\alpha=\beta/\bar\beta\) (take \(1+\alpha\) unless
\(\alpha=-1\), then take \(\sqrt{-N}\)). The invariant ideal
\(\beta\mathfrak a\) is a product of rational ideals and powers
of the sole ramified prime \((\sqrt{-N})\). Thus every such
class is trivial.

\paragraph{A common quadratic calculation at \(2\).}
\phantomsection\label{par:dyadicquadrics}
We use the following observation on both sides of the
integral comparison. Let \(S\) be a Noetherian local
\(k\)-algebra of characteristic two with residue field \(k\)
and radical \(\mathfrak n\). Assume the ordered equations of
Section~\ref{sec:deform} with trivial dyadic residual action.
Take inertia \(\tau\) and arithmetic Frobenius \(F\).
Suppose the first variations of
\(\rho(\tau)-I,\rho(F)-\alpha I\) in
\(\mathfrak n/\mathfrak n^2\) are
\[
                 H=xI+yD,\qquad G=zI+yL
\]
with \(x,y,z\) spanning the cotangent space, \(D,L\)
traceless and \(\Tr(DL)\ne0\). The coordinates need not
be independent. If \(y=0\) the matrix hypotheses can be dropped.
Then \(\mathfrak n^2=0\).

Indeed the ordered identity for the pairs
\((\tau,\tau),(\tau,F),(F,F)\) gives \(H^2=HG=G^2=0\)
in degree two. For the last pair use
\(\alpha^{-1}-\alpha=(\alpha-1)^2/\alpha\in\mathfrak n^2\).
In particular
\[
                 xzI+yzD+xyL+y^2DL=0 .
\]
In characteristic two \(\Tr(DL)\) is the determinant of
the two columns of off-diagonal entries. Thus \(I,D,L\)
span the traceless matrices and \(DL\) completes a basis.
All four coefficients vanish. The two squares give
\(x^2=z^2=0\) as well. If \(y=0\), the three matrix
identities directly give \(x^2=xz=z^2=0\).
Hence \(\mathfrak n^2=\mathfrak n^3\) and Nakayama applies.

\paragraph{Multiplicity without a presentation.}
One linear cut can bound the socle, even if the element used
for the cut does not act freely.

\Needspace{10\baselineskip}\phantomsection
\begin{lemma*}[A dyadic bound on multiplicity]\label{lem:multcut}
Let \(A\) be a full ordinary weight-two block of trivial
character at an odd prime level \(p>3\), over its residue field
\(k\) of characteristic two. Assume absolute irreducibility,
trivial residual restriction at \(2\) and the marked local
identities of Section~\ref{sec:deform}. Write \(H,G\) for the
first variations of \(\rho(\tau)-I,\rho(F)-\alpha I\) at
dyadic reciprocity of \(-1,2\), with \(\tau\) in inertia.
Embed the marked Hecke tangent space into a space of possible
first variations. Suppose that on a subspace of codimension
at most one the coordinates are spanned by \(x,y,z\), with
\[
             H=xI+yD,\qquad G=zI+yL,
\]
where \(D,L\) are traceless and \(\Tr(DL)\ne0\).
The case \(y=0\) is allowed, with no condition on \(D,L\).
Then the residual multiplicity on \(J_0(p)\) is at most two.
It is two if the system occurs in Katz weight one at the same
level with trivial diamonds.
\end{lemma*}

\begin{proof}
Pull the cutting functional back to the Hecke tangent and
lift it to \(Y\in\m_A\), possibly zero. The images of \(x,y,z\)
span the cotangent space of \(A/YA\). The
\hyperref[par:dyadicquadrics]{quadratic calculation} gives
\(\dim_k A/YA\le4\). Since \(Y\) kills the socle, rank-nullity
on the full block gives
\[
  2M-1=\dim_k\soc A\le\dim_k\ker(Y:A\to A)
                    =\dim_k A/YA\le4 .
\]
Here we use \cite[Corollary 2.5 and Proposition 2.6]{I.1-KW}.
Induction from \(\Q(i)\) is excluded since the restriction at
\(2\) is trivial and an element outside the inducing subgroup
exchanges the two lines. Under the weight-one hypothesis
\cite[Situation 1.1(II), Corollary 4.4]{I.1-Wmult} excludes \(M=1\).
\end{proof}

\Needspace{6\baselineskip}
\phantomsection
\begin{corollary*}[Multiplicity from one dyadic test]\label{cor:dyadictype}
Under Theorem~\ref{th:oct} suppose \(\rho_K=1\).
For \(b\in\operatorname{Sel}_2(K)\) let
\(\varepsilon(b),\gamma(b)\) be its three Kummer bits at
\(-1,2\), respectively, at the dyadic places.
If for some \(b\) their images in
\(\F_2^3/\langle111\rangle\) are independent, then
\(t(A)=3\) and the residual multiplicity on \(J_0(N)\) is two.
\end{corollary*}

\begin{proof}
Complete \(-1,b\) to a basis of the three-dimensional Selmer
space. The tangent injection in Theorem~\ref{th:oct} allows us
to discard the last coordinate. The two remaining classes give
\(xI+yD\) on inertia and \(yL\) on Frobenius, where
\(D=\mathsf M(\varepsilon(b)),\ L=\mathsf M(\gamma(b))\),
since \(-1\) has bits \(111,000\). The mark supplies \(z\).
The off-diagonal entries identify the quotient by \(111\)
with \(\F_2^2\), so \(\Tr(DL)\ne0\). Apply the
\hyperref[lem:multcut]{dyadic multiplicity lemma}, using
the weight-one class series of Section~\ref{sec:negative}.
\end{proof}

\paragraph{A limit at prime level.}
In Theorem~\ref{th:oct} take \(E=K,\ F=\Q\) in the
reciprocity theorem. If \(\rho_K>0\), the \(\rho_K\) unramified
directions lie in the kernel of every inertia reading.
The space of all readings has dimension \(1+\rho_K-a_S\),
but the inertia image of the norm kernel has dimension
one. Together with the scalar class of \(-1\) this gives
two possible inertia directions. It does not show that they
occur in the Hecke algebra.

There is also a precise obstruction to applying
Theorem~\ref{th:frickecancel} with the dihedral kernel here.
Since \(P=1\), this kernel is the trace radical. In the
quotient \((\F_2\oplus V)[t]/t^2\) of Theorem~\ref{th:oct}
the trace algebra maps to \(\F_2\oplus V\).
If \(x\in J\) maps to \(0\ne v\in V\), then \(T_2x\)
maps to \(v+tv\), outside this image. Thus \(T_2J\not\subset C\).
This explains why completeness of the arithmetic tests
alone does not settle the cotangent formula.

\paragraph{When the dyadic class is trivial.}
Let \(m\) denote the order of the dyadic class in \(P\).
The expression \(2|P|+8|P|/m\) cannot be a general length formula
when \(m=1\). At 5791 and 2351
the quadratic class numbers are 33 and 63, so \(P=1\).
The cubics \(x^3-x^2-6x+32,\ x^3-x^2+6x+16\) have field
discriminants \(-5791,-2351\), class numbers 5 and 1 and
unit patterns \(117,557\), respectively. The formula would
give 10 at both levels, whereas the lengths are 8 and 6.
Already the dimension of \(L\) is one instead of two.

We will recover both lengths and the power relations from
the fields. Appendix~\ref{sec:primecheck} gives a separate check.

\subsection{A prime-level normal form}\label{sec:normal}

How much weight-two space belongs to one dihedral system?
Kedlaya and Medvedovsky \cite[\S4 and Theorem 12]{I.1-KM} count
systems using the \emph{shallow} Hecke algebra, generated by
\(T_n\) for \((n,2N)=1\) over \(\overline{\F}_2\).
Write \(\mathfrak a\) for the corresponding maximal ideal
and \(S_2(N)\) for their weight-two newspace. Here
\(N\equiv7\bmod8\) and the inducing field is \(k_0=\Q(\sqrt{-N})\).
Their Conjecture~13(iii)(a) asks for
\(\dim S_2(N)_{\mathfrak a}\ge2\) in the ordinary case.
They prove this imaginary quadratic case by doubling weight one
\cite[\S6, Conjecture 13(iii)(a) and Proposition 14]{I.1-KM}.
Taylor proves the full conjecture \cite[Theorem 1.1]{I.1-NT}.%
\footnote{The bound two in \cite[Theorem 1.1(3)(a)]{I.1-NT} is sharp at
\(23\). Theorem~4.2 of
arXiv:2001.01814v1 and \cite[Theorem 2.4.2]{I.1-NTthesis} state
four for the imaginary case \(N\equiv3\bmod4\). Both use the
anemic algebra on \(S_2(\Gamma_0(N))\) and its generalised
eigenspace. At \(23\) this eigenspace is the entire two-dimensional
space.}
In our split cubic subfamily the bound four follows from \(r\ge2\).

We determine each step of the generalised eigenspace
for a cubic subfamily. Each such ideal contributes \(2r\)
to the aggregate \(m(N,1)\) of \cite[\S\S1.1, 4 and 7]{I.1-KM},
an excess of \(2(r-1)\) over the doubling bound. Write
\(S_2(N)[\mathfrak a^j]\) for the forms killed by \(\mathfrak a^j\).

We first isolate the constraint on the Frobenius trace.
The local equation makes the traces of two words equal.
The global unit count puts those words in a group with just
three generators, where equality forces a high order of vanishing.
Write \(\tau\) for inertia at \(2\) as in Section~\ref{sec:rows}.

\phantomsection
\begin{lemma*}[Trace parity]\label{lem:wordparity}
In the negative prime-discriminant cubic case above suppose
the class number of \(K\) is odd, \(2\) splits completely
and the unit pattern is \(117\) or \(557\).
Let \(\rho\) be a determinant-one lift of the residual system
to \(\F_2[x]/x^r\), \(r\ge3\), unramified outside \(2N\)
at finite places, finite flat at \(2\), with inertia of
order two at \(N\). Suppose \(H=\rho(\tau)-I\) has linear
coefficient \(e_{12}\). If \(M\) belongs to the image of
the kernel of the residual representation and \(\Tr(HM)=0\),
then \(\Tr M\in(x^{r-1})\).
\end{lemma*}

\begin{proof}
Let \(\Omega\) be the normal closure of \(K\).
The image \(G\) of \(G_\Omega\)
is a finite \(2\)-group, being trivial modulo \(x\).
We first explain why three conjugates of \(\rho(\tau)\) generate it.

Every binary character of \(G\) is a square class of \(\Omega\)
with even valuations at all finite places. At the level prime
the residual and lifted tame inertia both have order two, so
restriction to \(\Omega\) kills inertia. At \(2\) use complete
splitting and the \hyperref[lem:flattest]{finite flat test} at each conjugate place.
The remaining primes are unramified.

In this situation \(\Omega\) has odd class number. Otherwise
the involution over \(K\) fixes a nonzero unramified quadratic
character, since it acts on a nonzero binary space. Its field
is Galois of degree four over \(K\). At the simple prime above
\(N\) inertia has order two and maps onto
\(\operatorname{Gal}(\Omega/K)\), excluding the cyclic group
of order four. A second quadratic subfield over \(K\) is
therefore unramified at finite places except possibly there.
Multiply its defining class by \(D\) if necessary to remove
this last ramification. Indeed \(\Omega=K(\sqrt D)\) ramifies
at that simple prime and at no other finite prime of \(K\).
The resulting class is a unit modulo squares by odd class
number of \(K\). None of \(-1,\eta,-\eta\) is everywhere
unramified at \(2\), since each has some residue \(3\bmod4\).
This is a contradiction.

Thus every character of \(G\) comes from a unit, giving
at most three independent characters by signature \((0,3)\).
Choose a matrix \(V\) in the global image of order three
lifting a residual three-cycle, by powering a lift. Put
\[
       H_i=V^i H V^{-i},\qquad S_i=I+H_i\quad (i=0,1,2).
\]
The three involutions belong to \(G\). Their linear
coefficients are the three independent nilpotents \(n_i\)
in some order. Hence the entries of the first coefficient
give three independent additive characters on them. They
generate \(G\), since a proper subgroup of a finite \(2\)-group
is contained in an index-two subgroup.

The finite flat test gives \(H^2=0\) and
\(\Tr H=\det H=0\). Put \(y=\Tr(HV)\).
Its linear term is \(x\), since the
three-cycle moves the line of \(e_{12}\). For \(i\ne k\),
\[
 \Tr(H_i H_k)=y^2,\qquad \Tr(H_0H_1H_2)=y^3 .
\]
Indeed \(V^{-1}=I+V\), since \(V-I\) is invertible,
and \(HV H=yH\) by Cayley--Hamilton
on \(HV\). The triple trace is \(\Tr((HV)^3)\), with
the same value in reverse order using \(V^{-1}\).

It follows that every word in the \(S_i\) has trace in
\[
 \begin{cases}
  \F_2[y^2] &\text{for even length},\\
  (y^2+y^3)\F_2[y^2] &\text{for odd length}.
 \end{cases}
\]
For words with no repeated letter expand directly. Otherwise
cyclically write the word as \(S_i B S_i C_1\) and use
\[
 \Tr(S_i B S_i C_1)=
 \Tr(S_i B)\Tr(S_i C_1)+\Tr(B^{-1} C_1).
\]
This follows from the determinant-one trace identity and
\(S_i^2=I\). It proves the assertion by induction since
reversing a word gives its inverse and the product of two
odd trace spaces lies in the even space.

By hypothesis \(M\) and \(S_0M\) have the same trace. They have word expressions
of opposite parity. In the truncated ring the two displayed
spaces intersect only in \((y^{r-1})\). Indeed if
\((1+y)P(y^2)\) has no odd terms, then \(yP(y^2)=0\).
Thus \(\Tr M\in(x^{r-1})\).
\end{proof}

\begingroup\renewcommand{\thetheorem}{B.1}
\begin{theorem}[The prime block from the first failed lift]\label{th:primenormal}
Suppose \(N\) is prime, \(D=-N\), \(2\) splits completely in
\(K\) and the cubic class number is odd. For the refined problem
of Section~\ref{sec:deform} the map \(\mathcal R\to\mathcal T\)
is an integral isomorphism. Put \(u=1+U_N,\ \mathfrak n=\m_C\)
and \(r=\dim C/uC\). Then \(r\ge2\) and for any \(x\) completing
\(u\) to a basis of \(\mathfrak n/\mathfrak n^2\),
\[
 C=\F_2[u,x]/(u^2,ux^{r-1},x^r),\qquad
 A=C\oplus\F_2 z,\qquad z\m_A=0 ,
\]
where \(z\) lifts \(T_2-1\bmod C\). In particular \(t(A)=3\) and
\[
 \dim_{\overline{\F}_2}S_2(N)_{\mathfrak a}=\dim_{\F_2}A=2r,\qquad
 \dim_{\overline{\F}_2}S_2(N)[\mathfrak a^j]=2\min(j,r)
 \quad(j\ge1).
\]
\end{theorem}\endgroup

\paragraph{How to read \(r\).}
Fix \(U_N=1\) and lift \(x\) by the same expression in good
traces. The largest \(n\) for which a marked lift sends \(x\)
to \(t\) in \(\F_2[t]/t^n\) is \(r\), as follows by setting
\(u=z=0\) in the theorem. For the repeated patterns we detect the first failure
by the \hyperref[par:nexttrace]{next trace coefficient}.
The trace difference is zero on the ordinary quotient itself.
Section~\ref{sec:flatdepth} constructs the flat continuation
on which its order is \(r\).

\begin{proof}
\emph{1. Fricke gives the length.}
Both Selmer directions occur by Theorem~\ref{th:oct}.
The entries of \(H\) span the trace cotangent space since
the inertia map on the two classes is injective. The ordered
identity \((T_2-1)H=H(F-I)\) gives
\((T_2-1)\mathfrak n\subset\mathfrak n^2\), so
\(T_2\mathfrak n\subset\mathfrak n\). As \(P=1\) by genus
theory, \(J_C=\mathfrak n\) and scalar descent
(Theorem~\ref{th:frickecancel}) applies. The ordinary quadratic
and doubled class quotient give \(A=C\oplus\F_2(T_2-1)\)
as vector spaces. The sign \(u\) is primitive since its row
takes value one on \(-1\) at the ramified prime.

Both \(C/uC=\F_2[x]/x^r\) and \(uC\) are cyclic over
\(\F_2[x]\) since \(u^2=0\), so their \(x\)-kernels give
\(\dim\soc C\le2\). As \(\soc A\cap C\subset\soc C\),
the lower bound three of Theorem~\ref{th:free} forces equality
and a socle lift \(z\) of \(T_2-1\bmod C\). Thus \(uA=uC\).
Writing \(s_0=\dim uC\), Theorem~\ref{th:frickequot} gives
\[
        r+s_0+1=2+2s_0,\qquad s_0=r-1,\qquad \dim A=2r .
\]
In particular \(C/uC\) embeds in \(A/uA\). For pattern \(135\)
Theorems~\ref{th:elementary} and~\ref{th:comparison} already
give the presentation and integral equality with \(r=2\).
We treat \(117,557\) for a fundamental unit \(\eta\) of norm
\(-1\) in the next two steps.

\emph{2. Detecting contact modulo the sign.}
Use \(\tau,\sigma\) of Section~\ref{sec:rows} and put
\(\sigma_*=\sigma\) for \(117\), \(\sigma_*=\sigma\tau\)
for \(557\). Write \(F_*=\rho(\sigma_*)\). We first exclude
a particular shape of \(F_*\) over \(C/uC\).

Project the integral order onto its image on \(W_N=-1\)
and only then reduce modulo two. Since \(U_N=-W_N\), this
gives a quotient of \(A/uA\). We need no assertion that the
quotient map is injective. Even in this quotient \(T_2\)
lies outside the trace image.
Indeed the cubic class form \(g\) has rational integral
coefficients since \(P=1\). Both \(g\Theta_0\) and \(g^2\)
of Section~\ref{sec:negative} have sign \(-1\) by squaring
the common factor \(\sqrt N\,\tau/i\) from the binary norm
lattices in Theorem~\ref{th:frickecancel}. In the saturated
lattice of forms of this sign with integral expansions, apply
the local projector. Their independent reductions already
belong to the selected system. Odd traces act by scalars on
their span and \(T_2\) interchanges them.

In this integral image \(P_\tau=\rho(\tau)+I\) satisfies
\(\Tr P_\tau=2\), \(P_\tau F_*=\alpha P_\tau\) and
\(P_\tau(\rho(\tau)-I)=0\), by ordinarity and Cayley--Hamilton
since \(\chi_{\rm cyc}(\tau)=-1\). In any lifted trace basis
the following form modulo \(u\) is therefore impossible.
\[
 F_*=dI+b_1 H+s e_{22},\qquad s\in\mathfrak n,\qquad
 s=0\ \text{or}\ (P_\tau)_{22}\equiv0\bmod2
 \ \text{in the sign image}.
\]
Indeed lift the coefficients from the trace order, lifting
zero to zero. Write the error in the integral image as \(2Q\).
Multiplying by \(P_\tau\), taking traces and cancelling two gives
\[
       \alpha=\tilde d+\tilde s(P_\tau)_{22}/2+\Tr(P_\tau Q).
\]
Modulo two the middle term is a multiple of \(s\) and
the last is a sum of multiples of entries of \(H\).
Both lie in the image of \(\mathfrak n\), an ideal in \(A\)
by Step~1. But \(\alpha\) reduces to \(T_2\), a contradiction.
In particular \(F_*\) is nonscalar in \(C/uC\). It is scalar
to first order, since the unit Frobenius bits are zero for
\(117\) and become constant after adding inertia for \(557\).
The rational direction is scalar too. Hence \(r\ge3\).

Now work over \(C/uC\), using the quotient of \(A/uA\)
setting \(z=0\), so finite flatness is preserved. Put the
embedding with residue \(7\) first, with \(n_1=E=e_{12}\).
Normalise the corresponding level inertia to \(I+E\) by the
\hyperref[lem:tamemark]{tame basis}. The tangent class is
\(\eta\) up to \(-1\) and \(D\). Its inertia coefficient is
\(E+\epsilon I\), where \(H^2=0\) and \(x^2\ne0\) force
\(\epsilon=0\). Thus the class is \(\eta\) modulo \(D\).
Put \(w=H_{12}=x+O(x^2)\). A lower shear with entry
\(\gamma=H_{11}/w\in(w)\) gives
\[
 H_0=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},\qquad
 M_0=\begin{pmatrix}d&b\\ \ell&d+s\end{pmatrix},\qquad
 w\kappa=0,\quad b\in(w^2),\quad s=\Tr F_* .
\]
The ordered equation gives \(w\ell=0\). If \(\ell=0\),
write \(b=b_1w\) with \(b_1\in(w)\). Then \(b_1\kappa=0\)
and \(M_0=dI+b_1H_0+s e_{22}\). Lifting the shear from the
trace order makes \((P_\tau)_{22}\) even in the sign image,
giving the excluded form. Therefore \(\ell=w^{r-1}\).
The \hyperref[par:nexttrace]{next trace coefficient} is
\(w^r\bmod w^{r+1}\) since \(\kappa b\) contributes nothing.
Also \(\Tr(H_0M_0)=0\), so the \hyperref[lem:wordparity]{trace
parity lemma} gives \(s\in(w^{r-1})\).

\emph{3. Restoring the sign and the ordinary unit.}
Apply Theorem~\ref{th:contact} to \(C/uC\), where
\(\Delta=0\). Its mark extension surjects onto \(A/uA\)
and both have length \(r+1\).
To control products with \(u\), take a sufficiently deep
radical quotient \(S\) of \(\mathcal R/2\) mapping onto \(A\).
As in Theorem~\ref{th:comparison}, \(S=C_S[\alpha]\) and
\(e(C_S)=2\) by the row bound and projection onto \(C\).
The inertia entries still generate \(\m_{C_S}\). The ordered
equation and ordinary polynomial therefore give
\((\alpha-1)\m_{C_S}\subset\m_{C_S}^2\) and
\(\dim S\le\dim C_S+1\).

By Lemma~\ref{lem:signtrace} the twist \(R=(1+u\xi)\rho\)
has one-parameter trace ring \(C'_S\) surjecting onto \(C/uC\).
Use the same normalised tame basis and shear for
\(H'=R(\tau)-I,\ M=R(\sigma_*)\) over \(C'_S\).
Choose the basis of the twist first, reducing it to
one of the allowed tame bases in Step 2. Since \(w=H'_{12}\)
lifts a parameter and the diagonal starts in degree two, the
shear reduces to one of the choices there. The kernel is \((w^r)\). Thus in the lifted
matrices \(H_0,M_0\) we still have \(w\kappa=0,\ b\in(w^2)\)
and
\[
       \ell=w^{r-1}e\quad(e\text{ a unit}),\qquad
       s=\Tr M\in(w^{r-1}).
\]
Here \((H')^2=0\) follows directly from \(\rho(\tau)^2=I\)
and \(u^2=0\). Put \(\beta=(1+u\xi(\sigma_*))\alpha\).
Since \(\xi(\tau)=1\), multiplying the original ordered
equation by the two twist units gives
\[
 (H_0+uI)(M_0-\beta I)=0 .
\]
Lemma~\ref{lem:tworows}(1) with \(\lambda_H=u,\ h=r\)
first gives \(uw^{r-1}=0\) from the lower left entry,
then \(w^r=0\) from the upper left. Both hold in \(S\)
before we set \(u=0\). In particular \(us=0\).
For either choice of \(\sigma_*\) we have
\(\Tr F_*=\Tr F\), since \(\Tr(FH)=\alpha\Tr H=0\).
Thus \(us=u(1+u\xi(\sigma_*))\Tr F=u\Tr F\).

Since \(C_S=C'_S[u]\), we get \(\dim S\le 2r=\dim A\).
This holds in particular on the quotient \(S_*\) of
\hyperref[th:master]{Theorem A.1}, retaining \(u\).
The \(2r-1\) trace monomials form a basis, also with any
complement \(x=wP+uQ\) in place of \(w\), since \(u^2=0\)
and the two top relations persist. Indeed, \(ux^{r-1}=uw^{r-1}P^{r-1}\)
and \(x^r=w^rP^r+r\,uw^{r-1}P^{r-1}Q\), both zero.
Together with \(z\) this gives the presentation.

\emph{Filtration in all three cases.}
By Section~\ref{sec:negative} the good odd traces select a
single full system with \(T_2=U_N=1\) residually. Coefficient
duality identifies the shallow space with the dual of \(A\)
after scalar extension \cite[Proposition 1.2]{I.1-NT}, and the
shallow image is \(C\). Thus \(S_2(N)[\mathfrak a^j]\) is dual
to \(A/\mathfrak n^j A\) after scalar extension. For \(j\le r\)
the basis consists of \(1,x,\ldots,x^{j-1}\), the \(ux^i\)
with \(0\le i<j-1\), and \(z\), giving \(2j\) dimensions.
At \(j=r\) these exhaust \(A\). In particular the dimension two
at \(j=1\) uses the shallow ideal \(\mathfrak a\). Quotienting by the full
maximal ideal also removes \(z\), leaving the usual one-dimensional
eigenspace on the dual side.
\end{proof}

\subsubsection{Computing the depth from the unit}\label{sec:depthreadings}

The structure theorem reduces the calculation to \(r\).
The lower entry of adjusted Frobenius detects this depth.
We calculate it on \(G_K\).

\Needspace{7\baselineskip}\phantomsection
\begin{corollary*}[Prime-level readings]\label{cor:primereadings}
Under the hypotheses of Theorem~\ref{th:primenormal}, the
residues of a fundamental unit \(\eta\) of norm \(-1\)
give the following depths and lengths.
\[
 \begin{array}{c|c|c|l}
 \eta\bmod8&r&\dim A& N\ \text{with the indicated depth}\\ \hline
 135&2&4&431\\
 557&3&6&2351\\
 117&\ge4&\ge8&10487\ (r=5)
 \end{array}
\]
\end{corollary*}

\begin{proof}
The distinct pattern follows from Theorem~\ref{th:elementary}.
For the repeated patterns work in \(C/uC=\F_2[x]/x^r\),
using the level basis of Theorem~\ref{th:primenormal}
\emph{before} the dyadic shear. Its proof gives
\(\ell=x^{r-1}\) after shearing and \(u\Tr F=0\).
For a lower shear of entry \(\gamma\),
\(\ell=M_{21}+\gamma\Tr M+\gamma^2 M_{12}\).
Since the shear is the identity to order zero, it preserves
the first nonscalar coefficient. If this has nonzero lower
entry in degree \(i\), then \(r=i+1\).

\paragraph{The slope on \(G_K\).}
For \(g\in G_K\) the residual matrix
is \(I+s_g E\), where \(s=\chi_D\). Here \(\chi_a\) denotes
the additive Kummer character of \(a\) over \(K\). Write
\[
\begin{aligned}
 R(g)&=\left(I+x\begin{pmatrix}d_g&p_g\\ c_g&d_g\end{pmatrix}
       +O(x^2)\right)(I+s_gE),\\
 Z_g&=\frac{R(g)_{21}}{R(g)_{11}}
       =xc_g+x^2 Z_2(g)+x^3 Z_3(g)+\cdots .
\end{aligned}
\]
Use \(Z_i\) only when \(i<r\). The row description gives
\(d+p=\chi_\eta,\ c=\chi_{-\eta}\).
Indeed on the splitting field the first is coordinate one of
\(\mathsf M\), the second the sum of the other two, and
\(\operatorname{Nm}\eta=-1\). On \(G_K\) both are characters
by the cocycle rule. The possible difference \(s\) is excluded
by evaluation at \(\tau_N\), where the normalised first-order
matrix vanishes and the units are unramified.

Put \(a_g=R(g)_{11}, b_g=R(g)_{12}\). The determinant gives
\[
 Z_{gh}=Z_g+\frac{Z_h}{a_g^2+a_g b_g Z_h}.
\]
As \(a_g^2=1+x^2d_g+O(x^4)\) and
\(a_g b_g=s_g+xp_g+O(x^2)\), comparison of coefficients gives
\[
 \partial Z_2=s\smile c=\partial d,\qquad
 \partial Z_3=(d+p+s)\smile c
              =\chi_{D\eta}\smile\chi_{-\eta}.
\]
Here \(\partial z(g,h)=z(gh)+z(g)+z(h)\).
In degree three the term from \(Z_h^2\) uses \(c_h^2=c_h\)
and has no cubic coefficient.

The character \(\theta=Z_2+d\) is in the span of
\(\chi_{-1},\chi_\eta\). At the simple prime over \(N\) this
follows for the inertia restriction from the normalisation,
and at the ramified prime the inertia generator is conjugate
to a square acting trivially. Other odd primes are unramified.
At the dyadic places the unit argument above applies, as
\(\theta\) factors locally through the matrix image. Now use
odd class number and the unit theorem.

\paragraph{The distinction between \(557\) and \(117\).}
For \(557\), suppose \(r\ge4\).
The cubic coefficient of \((H')^2=0\) forces
\(Z_2(\tau)=0\). Indeed, writing \(H'=xE+x^2V+\cdots\),
the diagonal of \(EV+VE\) reads \(V_{21}\).
Thus \(\theta(\tau)=0\). At the first embedding both
\(-1\) and \(\eta\) have class \(7\bmod8\), so \(\theta\)
vanishes locally there. The linear coefficient of \(M\)
is \(I\) since the sum of the two bit triples is \((1,1,1)\).
Therefore \(Z_2(\sigma_*)=d_{\sigma_*}=1\).
The first nonscalar coefficient therefore occurs in degree two
with nonzero lower entry, contradicting \(r\ge4\). Hence \(r=3\).

For \(117\) the linear coefficient of \(M\) is zero.
At all three dyadic embeddings \(d\) and \(\theta\) vanish
on the chosen conjugates of \(\sigma\), by the first-order
matrix and the unit bits. Thus \(Z_2\) vanishes there.
The quadratic coefficient of \(M\) preserves the three
residual lines, because conjugation at its first possible
degree uses only the residual matrices. It is scalar.
Nonscalarity over \(C/uC\) forces \(r\ge4\).

\paragraph{Four field inputs.}
At \(431\), \(y^3-y-8=0\) gives a field of discriminant
\(-431\) and class number one. The fundamental unit
\(6y-13\) has pattern \(135\). This is the smallest eligible
prime. The unramified cubic character must kill the dyadic
class in \(\Q(\sqrt{-N})\). For all twenty smaller primes
\(N\equiv7\bmod8\) that class generates the class group,
and at \(431\) it has order seven in a group of order \(21\)
(\texttt{check\_prime\_depth.py}).

For a root \(y\) of the respective polynomial in
Section~\ref{sec:units} take
\[
 \eta_{2351}=355y^2-483y-1657,\qquad
 \eta_{5791}=3y^2-y-39 .
\]
The patterns are \(557\) and \(117\), respectively
(\texttt{check\_prime\_depth.py}).
At 3 the indicated units are nonsquares at the primes of
degrees three and two respectively, so the shifted \(T_3\)
is a complement by the row rule. The same test applies at \(59471\).

The field calculation uses \(y^3-y^2+26y-88\), of field
discriminant \(-59471\) and class number one. A fundamental unit is
\[
 \eta=-6681116846821y^2+1349389099077587y-3758271130585003 .
\]
Its pattern is \(117\). The prime \(3\) is inert and \(\eta\)
is nonsquare there (\texttt{check\_\allowbreak{}59471\_\allowbreak{}field.py}).
The \hyperref[cor:quarticdepth]{Hilbert symbol test} below decides
the depth at both \(5791\) and \(59471\).

\paragraph{A fourth reading at \(10487\).}
Take \(K\) defined by \(y^3-y^2+2y-40\) and its normal
closure \(\Omega\). The field has discriminant \(-10487\),
class number one and norm \(-1\) fundamental unit
\[
           \eta=-22749529y^2-362012235y+1583996347 .
\]
The three residues are \(7,1,1\). We know \(r\ge4\). We will
show first that the cubic reading vanishes, and only then
use a fourth coefficient. All the field inputs below are
verified by \texttt{check\_10487\_field.py}.

Since \((H')^2=0\), \(Z_2(\tau)=0\) as in the \(557\) calculation.
Hence \(\theta=Z_2+d\) is a multiple of \(c=\chi_{-\eta}\)
on \(G_K\). Replacing \(x\) by \(x+x^2\) if necessary makes
\(Z_2=d\). From here on restrict to \(G_\Omega\).
Write \(\eta_1=\eta,\eta_2,\eta_3\) for the conjugates
in the order of the matrices \(n_i\) in Section~\ref{sec:selmer}.
There \(d=\chi_{\eta_3}\), \(c=\chi_{\eta_2}+\chi_{\eta_3}\),
and \(p=\chi_{\eta_1}+\chi_{\eta_3}\).
We claim
\[
  \partial Z_3=\chi_{\eta_1}\smile\chi_{-\eta_1},\qquad
  \partial Z_4=\chi_{\eta_3}\smile\chi_{\eta_2}\quad(r\ge5).
\]
For the second identity let \(R(g)=I+xA_g+x^2B_g+\cdots\).
The slope has quadratic coefficient
\((B_g)_{21}+d_gc_g=d_g\). The upper entry satisfies
\((B_g)_{12}+d_gp_g=d_g\) as well. Indeed conjugate \(g\)
by a lift of the residual matrix interchanging the two basis
vectors. This exchanges the entries of \(A_g\) across the
diagonal and leaves its diagonal coefficient unchanged.
The first-order error of the conjugator adds to the second
coefficient a commutator of two trace-zero matrices, hence
a scalar. Apply \(Z_2=d\) to this conjugate in \(G_\Omega\).
Now in the slope law \(b_g=O(x)\), so through degree four
the increment is
\(a_g^{-2}Z_h+b_g a_g^{-3} Z_h^2\).
The fourth coefficient of its difference from \(Z_h\) is
\[
             d_g Z_2(h)+((B_g)_{12}+p_gd_g)c_h
             =d_g(d_h+c_h).
\]
This proves the claim using only coefficients through degree two.

For a cup \(\chi_a\smile\chi_b\) choose \(\omega\) of norm \(b\)
from \(\Omega(\sqrt a)\). Define \(e(g)\) by
\[
 g\sqrt\omega=(-1)^{e(g)}(\sqrt b)^{\chi_a(g)}
                         (\sqrt\omega)^{(-1)^{\chi_a(g)}} .
\]
Composition gives \(\partial e=\chi_b\smile\chi_a\), so
\(\beta=e+\chi_a\chi_b\) has coboundary \(\chi_a\smile\chi_b\).
For the cubic use \(\omega_3=\sqrt{\eta_1}\), of norm \(-\eta_1\).
For the quartic use an integral unit
\(\omega_4=A+B\sqrt{\eta_3}\) of norm \(\eta_2\).
Here is a compact specification of the certificate.
Take \(z^6+10z^4+25z^2+41948=0\) in \(\Omega\), put
\(a_0=169/532-(3z^4+25z^2)/2128\), and use the roots
\(a_0-z/2,a_0+z/2,1-2a_0\) in order.
The field certificate supplies \(A,B\) and checks \(2A\) integral and
\(A^2-\eta_3 B^2=\eta_2\). The two places with exceptional
first root cover both possible orderings of the last two roots.

The cochains are locally characters at 2 since one input
of each cup splits there. Use the component of \(\omega_i\) when
the first input splits. If \(b\) splits, the action on
\(\sqrt\omega+\sqrt b/\sqrt\omega\) gives the character of
\(\operatorname{Tr}(\omega)+2\sqrt b\), using a nonzero choice. Correct each cochain
by adding the character of a 2-unit. For the cubic use a
generator of the exceptional dyadic prime of \(K\). For the
quartic use a generator of the 27th power of the prime
\(z\equiv223\bmod256\) of \(\Omega\). Before correction these
are exactly the supports of odd valuation, extending the
first prime to \(\Omega\). At both exceptional places
\(z\equiv22,55\bmod256\) the corrected readings are
\[
\begin{array}{c|cc|c}
 &\multicolumn{2}{c|}{(\text{valuation},\text{odd part mod }8)}
    &\text{bit against }2\\ \hline
 3 &(2,7)&(2,1)&0\\
 4 &(0,5)&(0,5)&1
\end{array}
\]
and valuations are even at the four other places.

To see why these bits suffice, the difference between \(Z_i\)
and its corrected cochain is a global character on \(G_\Omega\).
At odd primes the norm cochains are unramified by unit
integrality. Level inertia in the normal closure acts trivially
on the reduced representation since the original inertia
generator squares to one. At 2 all valuations of the difference
are even by the unit argument and the correction. The class
number of \(\Omega\) is 27 and its units modulo squares have
basis the three \(\eta_i\). All three give zero on \(\sigma\).
This also proves independence of the admissible certificates.

Thus \(Z_3(\sigma)=0\). Since \(M\) is scalar through degree
two and \(s=O(x^4)\), the shear changes its lower entry only
in degree at least five. At \(r=4\) this would give
\(\ell=0\), contradicting \(\ell=x^{r-1}\),
so the quartic cochain is defined. Now \(Z_4(\sigma)=1\)
gives \(r=5\). The fourth power survives and the fifth
vanishes, with no modular-form input at this level.
\end{proof}

\paragraph{Beyond the fourth reading.}
The script \texttt{check\_deep\_symbols.py} checks two further
prime levels with class number one and unit pattern \(7,1,1\).
Here the input for the depth is modular symbols.
\[
\begin{array}{r|l|c|c|c|c}
 N&\text{polynomial}&\dim A&r&\operatorname{rank}(T_2+1)^2&u\,\Tr F\\\hline
 10567&x^3-x^2-14x-40&12&6&0&0\\
 10799&x^3-x-40&14&7&4&0
\end{array}
\]
Ranks are on full local homology. We cut by the residual
operators at \(2,3,5,7,11,13\), starting with an inert cubic
prime. At \(10567\) two fixed triangles each kill their edge
since three is a unit. The shifts and Fricke attain half the
homology dimension as in Appendix~\ref{app:symbols}.
We test \(u(T_2+1)^2\) since \(T_2\Tr F=(T_2+1)^2\).
The measured depths force both lower readings to vanish.
The final column checks the trace argument independently.
Section~\ref{sec:flatsearch} reads the depth from one Frobenius word.

The two equal Jordan blocks in the examples are on
plus symbols. In the regular algebra the sizes are
\(r,r-1,1\).

\paragraph{What does the class number determine?}
Let \(2^a\) be the \(2\)-part of the class number of
\(k_0=\Q(\sqrt{-N})\). For prime \(N\equiv9\bmod16\),
Calegari and Emerton \cite[Theorems 1.1 and 1.5,
Corollaries 1.6 and 4.9]{I.1-CEram} give the cuspidal length
\(e_2=2^{a-1}-1\) modulo two at the Eisenstein prime.
Including the Eisenstein series gives length \(e_2+1\),
the largest \(n\) admitting a surjection from their marked
ring to \(\F_2[t]/t^n\).
In our prime family \(N\equiv7\bmod8\), so genus theory gives
\(a=0\) throughout. The cuspidal lengths at \(431\) and
\(10487\) are four and ten (Section~\ref{sec:depthreadings}).

For \(p>3\), Wake and Wang-Erickson
\cite[Theorems 1.2.1 and 14.0.1]{I.1-WWE} give cup and higher
Massey criteria for the Eisenstein rank and finer invariants.
Their squarefree results \cite[\S1.4 and Theorem 1.5.1]{I.1-WWEsq}
also track signs and generators of the Eisenstein ideal.

Here the representation is absolutely irreducible. The tangent
of the ordinary unit can be invisible in adjoint cohomology.
Section~\ref{sec:obstructions} explains how to retain this
parameter in the lifting equations. The distinction from the maximal
truncation in \cite[Corollary 1.6]{I.1-CEram} and the defining
systems in \cite[Theorem 14.0.1]{I.1-WWE} is the comparison of
two local conditions on the same irreducible system at \(2\).
The group law still lifts when the ordinary equation fails.
We identify its obstruction to ordinarity with a trace on
that longer finite flat lift.

\subsection{One added prime and a repeated root}\label{sec:raised431}
The prime calculation suggests a test. Keep the cubic field and
allow ramification at one new prime. There is now an old subspace,
and its two roots agree after reduction. We need to distinguish
products that agree even on this whole old quotient.

\Needspace{12\baselineskip}
\paragraph{Equal old traces, different products.}
At \(431\) use the cubic \(x^3-x-8\). The primes \(13,37\)
are both \(5\bmod8\), have \((431/q)=-1\), and give
transpositions. Even the operators \(T_{13}^{(0)},T_{37}^{(0)}\)
are equal and nonzero in the mod-2 base algebra of length four.
Thus both old quotients modulo two have length eight with
\((U_q+1)^2=T_q^{(0)}U_q\). The full blocks differ already
on a named square.
\[
\begin{array}{c|c|c|c|c}
 q&431q&\text{Hilbert function}&\text{length}&(T_3+1)^2\\ \hline
 13&5603 &(1,4,4,3,3,1)&16&0\\
 37&15947&(1,4,6,6,5,2)&24&\ne0
\end{array}
\]
The local marked problems over characteristic two are isomorphic
by the equations above. Thus the base algebra, marked mod-2
trace, residual Frobenius class, congruence modulo eight and
quadratic splitting data do not determine the full raise at
a repeated root. Both examples are outside the smooth case.

Here are details of the certificate \texttt{check\_squarefree\_431.py}.
Use the integral Manin presentation of Appendix~\ref{app:symbols}
on the product of projective lines for the primes dividing the
level. Lift each bottom row to determinant one and apply continued
fractions to the two endpoints, omitting \(z\mapsto qz\) for \(U_q\).
The factor \(431\equiv11\bmod12\) excludes both elliptic
stabilisers, and \(T_3+1\) removes the rational cusp boundary
modulo two. The cubic is irreducible at \(3,5\), so the desired
system occurs in the successive generalised kernels of
\(T_3+1,T_5+1\) by the old forms. The dimensions are
\[
 73\to8\to8,\qquad1009\to36\to32,\qquad2737\to124\to48 .
\]
The commuting nilpotent shifts of \(T_3,T_5,T_7,T_2,T_{11}\)
and \(U_q\) (at the base use \(T_{13},T_{37}\) instead of
\(U_q\)) together with the identity generate algebras
of dimensions \(4,16,24\). The integral primary projectors lift. Their
cuspidal ranks are half the final homology dimensions by the
two conjugate copies. By the coefficient pairing these are
also the ranks of the full orders. Equality proves faithfulness
after reduction and nilpotence gives locality. Taking powers
of the generated radical gives the table.

Let \(K\) be a cubic field of discriminant \(D=-p\) for a prime
\(p\equiv7\bmod8\). Assume \(2\) splits completely in \(K\),
the class number \(h\) is odd, and a fundamental unit \(\eta\)
of norm \(-1\) has residues \(3,1,5\bmod8\), in this order.
Write \(p\cO_K=\mathfrak r^2\mathfrak s\).
Take an odd prime \(q\) inert in \(\Q(\sqrt D)\), so
\(q\cO_K=\mathfrak p\mathfrak l\) in order of increasing degree.
Require that \(\eta\) be nonsquare at \(\mathfrak l\).
We call these \(q\) eligible. They all give the same nonzero
old \(T_q\) modulo two, as we check below.

\begin{theorem}[The full block at a repeated root]\label{th:raised431}
Let \(A\) be the full mod-\(2\) block at \(pq\) above the
cubic system at \(p\), with residual \(U_q=1\).
Choose a generator \(x\) of \(\mathfrak p^h\) square at
\(\mathfrak r\) and congruent to \(1\bmod4\) at the first
dyadic place. Its square class is unique.
Of its three residues modulo eight exactly one is \(3\) or
\(7\). Delete that entry. The unordered pair left gives

\[
\begin{array}{c|c|c}
 \text{pair}&\dim A& Z^2\\ \hline
 1,5&16&0\\
 5,5&20&\notin\m_A^3\\
 1,1&\ge24&\notin\m_A^3
\end{array}
\]

The last column uses \(Z=T_a+1\) for any prime
\(a\equiv3\bmod4\) inert in \(K\) with \((a/q)=1\).

In the last row one relative norm test, given below, decides
between length \(24\) and length at least \(28\).
For either equal pair, let \(j\) be the first precision
at which the sheared lower Frobenius entry is nonzero
in the fixed-mark trace ring below. Then
\[
                        \dim A=4(j+2).
\]
For every eligible \(q\) the integral Hecke order represents
the refined problem of Section~\ref{sec:deform} with the
unramified mark \(U_q\) and ordered identities of
Theorem~\ref{th:once} at \(q\). In particular we keep finite
flatness and the chosen unit at \(2\).

Fix \(U_p=U_q=1\) in the special fibre. With \(j=2\) for
the unequal pair, the resulting ring for every eligible prime is
\[
     A/(U_p+1,U_q+1)\simeq\F_2[c,z]/(c^j,cz,z^2).
\]
Here \(c\) is the inertia coefficient at \(q\) defined below.
The largest \(n\) allowing a refined lift with these tame
marks and \(c\mapsto t\) over \(\F_2[t]/t^n\) is \(j\).
\end{theorem}

The count in Section~\ref{par:raycounts} uses
only the local normalisation and the three rows above.
For the length we filter with the double root
in degree zero. Each time the ordered matrix equation loses
a column, freeness for the \(p\)-sign forces another pair of
classes to survive. The arithmetic question at the next order
is then a single lower matrix entry.

\begin{proof}
\emph{Normalising the generator.}
For a local unit at an odd prime write \(\nu\) with the prime
as subscript for its nonsquare bit. Use \(\varepsilon_j\)
for the bit of \(3\bmod4\) and \(\gamma_j\) for the bit of
\(3,5\bmod8\) at the \(j\)-th dyadic place. Let \(n\) be the
negative sign bit at the real place. For any generator \(z\)
of \(\mathfrak p^h\) we claim
\[
 \nu_{\mathfrak r}(\eta)=0,\qquad
 \nu_{\mathfrak l}(z)=\nu_{\mathfrak r}(z)
       +\sum_{j<k}\varepsilon_j(z)\varepsilon_k(z).
\]

Compare \(v\mapsto\Tr_{K/\Q}(zv^2)\) with the form for \(1\).
For a diagonal form use the sum of the additive Hilbert symbols
of pairs of diagonal entries. It is basis independent. Indeed
a binary change from \((a,b)\) to \((a+b,ab/(a+b))\)
preserves it by bilinearity and \((t,1-t)=0\), and preserves
the determinant class. Together with rescaling and permutation
this suffices. Choose a common first vector generic in both
orthogonal bases, with nonzero coordinates and nonzero partial
sums of their weighted squares. Such vectors exist over each
infinite local field. Combine the coordinates successively by
the binary change and induct on the orthogonal complement.
Thus we may diagonalise locally while the global sum is zero
by reciprocity \cite[III, Theorem 4.4 and V, Example 5.4]{I.1-MilneCFT}.

At infinity the complex factor is hyperbolic, giving difference
\(n(z)\). At \(2\) the difference is the pair sum above.
At odd primes outside \(p,q\) both forms are unimodular.
At \(p\) the ramified binary factor has a unit entry reducing
to \(2z_{\mathfrak r}\) and another of valuation one, by the
basis of one and a ramified quadratic uniformiser. Together
with the simple factor the difference is
\(\nu_{\mathfrak r}(z)+\nu_p(\operatorname{Nm}z)\), since the
norm reduces to \(z_{\mathfrak s}z_{\mathfrak r}^2\).
Here \(\nu_p(\operatorname{Nm}z)=n(z)+1\) by
\((q/p)=(D/q)=-1\). At \(q\) only the simple factor has
odd valuation. The unramified binary factor has determinant
a nonsquare unit times the local norm of \(z\), giving
\(1+\nu_{\mathfrak l}(z)\). This proves the claim for \(z\).
For \(\eta\) omit the \(q\)-term and use
\(\nu_p(-1)=n(\eta)=1\) and zero dyadic pair sum.

The units \(-1,\eta\) now give the unique normalisation
modulo squares. Reciprocity in \(K\) for \((\eta,x)\) gives
\(\nu_{\mathfrak p}(\eta)=n(x)+\varepsilon_1(x)\).
Taking norms of \(\eta\) at \(q\) and of \(x\) modulo four gives
\[
 \nu_{\mathfrak l}(\eta)
 =[q\equiv3\bmod4]+n(x)+\varepsilon_1(x)
 =\varepsilon_2(x)+\varepsilon_3(x).
\]
Thus exactly one bit, say \(i=2\) or \(3\), is set.
In particular \(x\) is automatically square at \(\mathfrak l\)
and \(\operatorname{Nm}x\) has rational square class
\(-q^*\), with \(q^*=(-1)^{(q-1)/2}q\).

\emph{The two geometric inputs.}
The quadratic discriminant has one prime divisor, so its
class group has odd order by genus theory. The old quotient
modulo two is free on \(1,v=U_q+1\) over the length-four
base with radical square zero, by
Theorems~\ref{th:once} and~\ref{th:elementary}. Put
\[
 u=U_p+1,\qquad t=T_2+1,\qquad
 s=U_q+U_q^{-1}=v^2/(1+v).
\]
On the base the radical has basis \(u,t,s\), where \(s\)
acts by the old \(T_q\). Indeed the rows of \(u,s\) on
\(-1,\eta\) are the two coordinate rows by Section~\ref{sec:selmer}.
For \(s\) use the sum on the moving orbit of the transposition,
which is the bit at \(\mathfrak l\).

Second, multiplication by \(u\) on \(A\) is free in the sense
\(\ker u=uA\). All lines are new at \(p\), so
\(U_p=-W_p\), also on both old translates. The partial
involution has no fixed points on \(X_0(pq)\) in characteristic
two. Cusps are interchanged in the \(p\) coordinate. A fixed
noncusp would give, as in Lemma~\ref{lem:frickefixed}, an
endomorphism squaring to \(-p\) and preserving a line on
\(q\)-torsion, impossible by inertness. Apply the \hyperref[par:equidiff]{logarithmic calculation}
at the cusps. The summand splits off that free module by
\(T_a-(a+1)\) followed by projection and inversion on the
summand, as in Section~\ref{sec:down}. Here any good \(a\)
with nonzero residual trace suffices.
The good projector selects just one
full residual system since the added root is repeated.
Coefficient duality gives the asserted freeness on \(A\).

\emph{The added row.}
We calculate upper bounds in \(A\) and in any sufficiently
deep finite quotient \(S\) of the marked deformation ring
modulo two mapping onto \(A\). Representability and the
surjection follow as in Theorem~\ref{th:comparison}, adjoining
the extra unit and its equations. On old translates use
Cayley--Hamilton for the unramified representation at \(q\),
and on new lines use the triangular local representation.
These checks hold integrally by the faithful characteristic-zero
action, with the traces acting by scalars on old multiplicities.
In \(S\) the variable \(t\) means the chosen unit minus one.

Write \(\chi_z\) for an additive quadratic character.
Choose a Frobenius lift at \(q\) corresponding to \(q\)
under local reciprocity, so that \(\chi_{-q}\) vanishes on it by \((-q,q)_q=1\) in multiplicative notation.
In the cyclic basis of Theorem~\ref{th:once}, with all-ones
matrix \(J\) and identity \(\mathbf1\), we have
\[
  F_q=\begin{pmatrix}0&1\\1&s\end{pmatrix},\qquad
  \rho(\tau_q)-\mathbf1=b(J+v\mathbf1),\qquad bs=0.
\]
Remove the scalar inertia term once and for all by putting
\[
  R=(1+bv\chi_{-q})\rho,\qquad c=b(1+bv).
\]
Then \((bv)^2=0,\ cv=bv,\ cs=0\). The determinant is unchanged,
as is the level parameter at \(p\), since \((-q/p)=1\).
We have
\[
 R(\tau_q)-\mathbf1=cJ=c(F_q+\mathbf1).
\]
In particular \(c\) can be read in any basis by a unit pivot.

Here are details of the coefficient ring after this change.
The \hyperref[lem:fourmat]{trace descent lemma} gives matrices
for \(R\) over its trace ring up to conjugacy, hence \(u,s,c\)
belong to it. They generate it. Indeed every tangent has the
unit condition at \(2\) by the inertia argument of
Lemma~\ref{lem:signtrace}, applied to the original representation
and \(\chi_{-q}\), itself a unit there. This does not assume
flatness of the twist. In Section~\ref{sec:selmer} allow odd
valuations also at the primes above \(q\). By odd class number
the basis modulo \(D\) is \(-1,\eta,x,-q\). On inertia at
\(q\) the fixed bit is \(c\) and both moving bits vanish,
so the rational class \(-q\) has coefficient zero.
The level row \(u\) reads \(-1\) alone. The Frobenius trace
\(s\) reads the degree-two prime on the other classes and so
detects \(\eta\) alone. This is the same row on the base.
The tangent injection proves generation. Recovering \(\rho\)
by the inverse twist, the trace and mark description now gives
\[
 I=(u,s,c,t),\qquad S/I=\Lambda=\F_2[v]/v^2
\]
using the old quotient. Use \(\Lambda\) on the successive
\(I\)-layers, and similarly for \(A\).

\emph{The ordered product.}
Put \(E_j=n_j\) in the order of Section~\ref{sec:selmer},
so \(E_1,E_2\) are the two off-diagonal units, \(E_3=J\)
and \(\sum E_j=\mathbf1\). Take \(\tau,\sigma\) at \(2\)
as in Section~\ref{sec:rows}, corresponding to \(-1,2\).
With \(H=R(\tau)-\mathbf1,\ F=R(\sigma)\), the rows modulo
\(I^2\) are
\[
 H=u\mathbf1+sE_1+cE_i,\qquad
 F-\mathbf1=s(E_1+E_3)+cG,\qquad G=\sum_j\gamma_j(x)E_j .
\]
Also \(Z=u+s+c+\chi_{-q}(\operatorname{Frob}_a)cv\)
modulo \(I^2\). Indeed the row at \(a\) reads norms, and
\((-q^*/a)=-(a/q)=-1\).

If the two remaining bits agree, denote their value by \(\lambda\)
and put \(\nu=\gamma_i(x)+\lambda\), so
\(G=\lambda\mathbf1+\nu E_i\). Otherwise put \(\lambda=\nu=0\).
Define
\[
 \sigma_*=\sigma\tau^\nu,\quad M=R(\sigma_*),\quad
 1+T+\lambda c=(1+t)(1+cv\chi_{-q}(\sigma_*)),\quad
 N=E_i+\epsilon v\mathbf1,\quad \epsilon=\chi_{-q}(\tau).
\]
The original ordered identity becomes exactly
\[
  (H+\epsilon cv\mathbf1)
  (M-\mathbf1+(T+\lambda c)\mathbf1)=0.
\]
We have \(H^2=0\), since twisting multiplies inertia by a
scalar of square one. The ordinary polynomial for the original
Frobenius expresses \(t^2\) in terms of the other products
in \(I^2/I^3\), by \(t^2/(1+t)=\det(\rho(\sigma)-\mathbf1)\).

In this layer \(u^2=cs=0\). Reduce the matrix product modulo
\(uI\) and then \(v\) on the layer. The columns for
\(s^2,sT,cT,c^2\) are
\[
 E_1E_3,\quad E_1,\quad E_i,\quad E_i(G+\nu E_i+\lambda\mathbf1).
\]
The first three are independent and miss \(\mathbf1\).
Indeed the first two span the matrices with image in the
first line. In coordinates \(E_1=e_{21}, E_i=e_{12}\),
the last column completes a basis precisely when
\(\Tr(E_iG)=1\), that is, when the remaining bits differ.
For equal bits the column is zero even before reducing
modulo \(v\). Lifting the pivots over \(\Lambda\) and applying
Nakayama gives
\[
 I^2=\begin{cases}
 uI &\text{unequal},\\
 uI+(c^2)&\text{equal}.
 \end{cases}
\]
Taking the trace before reduction gives \(s^2=\Tr(E_iG)c^2\)
modulo \(I^3\), since scalar terms pair to zero with traceless
matrices. For equal bits we also have \(sT,cT\in uI+I^3\).

For unequal bits \(I^3=0\), and the squares cancel in \(Z^2\).
In \(A/uA\) the classes \(1,s,t\) and their \(v\)-multiples
are independent by the old quotient. If \(c,vc\) fail to add
two dimensions then \(vc\in uA\) by \(v^2c=0\) and the old
quotient. In fact \(vc\in uI\) since \(u,uv\) remain independent
there and \(c=0\) there. Multiply the ordered product by \(v\).
All terms involving \(c\) disappear. The four columns for
\(us,ut,s^2,st\) are \(E_1+E_3,\mathbf1,E_1E_3,E_1\),
a basis. Hence \(vut=0\), contradicting \(\ker u=uA\)
since \(vt\) survives modulo \(u\) on the old quotient.
This proves length \(16\).

\emph{How a missing column forces the next layer.}
Suppose from now on that the bits agree. Work in \(A\).
For \(j\ge3\) put \(L_j=(I^j+uI^2)/uI^2\).
These spaces are spanned by \(c^a,vc^a\) for \(a\ge j\).
Indeed multiply \(I^2=uI+(c^2)\) by \(I\) and use
\(s c=0,\ cT\in uI+I^3\), successively modulo higher
powers. In particular \(L_{j+1}=cL_j\).

In \(I^2/I^3\) take the functional over \(\Lambda\) killing
\(E_1E_3,E_1,N\) and reading one on \(\mathbf1\).
It gives
\[
 w=u(T+\alpha s+\beta c)\in I^3,\qquad \alpha,\beta\in\Lambda .
\]
The classes \(w,vw\) are killed by \(I\) and independent
modulo \(uI^2\). Indeed cancel \(u\) by freeness and pass
to the old quotient modulo \(u\). There \(I^2=0\) and \(t,vt\)
are independent of \(s,vs\).

Whenever \(L_j\) contains this pair, \(c^j,vc^j\) are
independent modulo \(L_{j+1}\). Otherwise \(L_j\) is cyclic
over \(\F_2[c]\) by Nakayama and its \(c\)-kernel has dimension
at most one. Every earlier pair \(c^a,vc^a\), \(1\le a<j\),
then survives in its layer modulo \(uA\). Indeed a combination
in \(uA+I^{a+1}\) lies in \(uI+I^{a+1}\) by the old quotient,
and multiplication by \(c^{j-a}\) contradicts independence.
The old quotient also separates \(s,T\) and their \(v\)-multiples
in degree one. Thus \(j=3\) already gives
\(\dim A/uA\ge 2+6+2=10\).

Moreover \(Z^2=c^2\bmod I^3\) survives modulo the radical
cube. Modulo \(uA+I^3\) that cube lies in the span of
\(v^3,vc^2\) by \(v^2=(1+v)s,\ sc=s^2=sT=cT=0\)
and the determinant equation. The old quotient detects
\(v^3=vs\) there, and \(vc^2\) is independent of \(c^2\).

\emph{The stopping test in every degree.}
We now determine the length without assuming a bound on the
order of the first nonscalar coefficient. Choose coordinates
\(E_i=e_{12}=E,\ E_1=e_{21}\), and use the two rings
\[
             D_0=A/uI^2,\qquad B_0=S/uS
\]
(the second may also be taken with \(S=A\)). In both,
\(sI^2=0\) since \(sc=0\) and \(I^2=uI+(c^2)\).
All entries of \(H,M\) are polynomials in \(u,s,c\).
Choose such expressions upstairs, and denote their pure
parts, obtained by setting \(u=s=0\) in the expressions,
by \(H_c,M_c\). We will show exactly how many coefficients
are intrinsic.

As in Section~\ref{sec:normal} use the lower shear with
entry \((H_c)_{11}/(H_c)_{12}\), dividing in the power
series ring before evaluation. The numerator has order at
least two and the denominator, reusing \(w\), is \(w=c+O(c^2)\).
Take the pure inertia expression traceless. After the shear
write the two pure parts as
\[
 H_c=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},\qquad
 M_c=\begin{pmatrix}d&b_0\\ \ell&d+m_0\end{pmatrix},
 \qquad m_0=\Tr M_c .
\]
In either ring \(w\kappa=0\). Indeed in squaring \(H\)
the discarded first-order terms are \(u\mathbf1+sE_1\).
Their square and their cross terms with \(H_c\) vanish,
and every other discarded term belongs to \(uI+(s^2)\),
annihilated by \(I\). Thus \(c\kappa=0\) and \(\kappa T=0\).
For the latter use \(\kappa\in(c^2)\) and
\(cT\in uI+I^3\), with \(I^3=(c^3)\) in both rings by
multiplication and Nakayama.

Put \(z=\epsilon v c/w\), using the unit \(w/c\).
On \(I^2\) one has \(z^2=0\). In the ordered product the
terms outside the pure part and the mark are exactly
\[
 us(E_1+E_3)+uT\mathbf1+\nu ucN+
 s^2E_1E_3+sT E_1 .
\]
Indeed the linear \(s,u\) terms of \(M\) are
\(s((1+\nu)E_1+E_3)+\nu u\mathbf1\).
The shear changes their products only by terms in
\(sI^2+uI^2\). The remaining product is
\(P=(H_c+wz\mathbf1)(M_c+(1+T+\lambda c)\mathbf1)\).
Apply Lemma~\ref{lem:tworows}(2). Indeed \(\kappa\)
kills \(c,T\) and \(z^2I^2=0\). Thus
\[
 P_*=P_{11}+zP_{12}=w\ell+\epsilon vc\,m_0,\qquad
 P_{2*}=zP_{1*}.
\]
The term \(\epsilon vc\,m_0\) retains the trace contribution
when \(q\equiv1\bmod4\).

In \(D_0\) this gives \(P_*=u(T+\alpha s+\beta c)\)
for some coefficients, as before. In particular
\(vP_*=vw\ell\ne0\), and \(cvP_*=0\). Let
\(j=1+\operatorname{ord}_c\ell\) in the chosen expressions.
Thus \(j\) is finite, \(vc^j\ne0\) and \(vc^{j+1}=0\)
in \(D_0\). Here \(vP_*\ne0\) follows by cancelling \(u\) modulo
\(uI^2\) and passing to the old quotient exactly as above,
and \(cvP_*=0\) follows from \(cI\subset I^2\).
The earlier pairs \(c^a,vc^a\), \(1\le a<j\),
are jointly independent modulo \(uA\). In any dependence,
the right side in \(uA\) lies in \(uI\) by the old quotient.
Take the least exponent \(a\), multiply by \(c^{j-a}\)
and pass to \(D_0\). If its ordinary coefficient is nonzero
multiply also by \(v\). In either case we get \(vc^j=0\).
The old quotient also separates \(1,s,T\) and their
\(v\)-multiples. Consequently \(\dim A/uA\ge 2j+4\).

In \(B_0\) the first row gives \(P_*=0\) and
\[
 w(d+m_0+1+T+\lambda c+z b_0)=0.
\]
The second row of \(P\) therefore vanishes too. Independence
of \(E_1E_3,E_1\) gives \(s^2=sT=0\), hence \(\dim sB_0\le2\).
First take \(S=A\). Killing \(v\) also kills \(s\) and gives
\(c^j=0\). The remaining ring is spanned by
\(1,T,c,\ldots,c^{j-1}\), using the first row for \(cT\)
and the ordinary polynomial for \(T^2\).
Since \(v^2=0\) modulo \(s\), we have
\[
  2j+4\le\dim A/uA\le 2+2\dim A/(u,v)\le 2j+4 .
\]
Thus all pure coefficients through degree \(j-1\) exist
in the trace subring \(\F_2[c]/c^j\) of \(A/(u,v)\).
Choosing the expressions in \(S\) and mapping them to \(A\)
gives the same argument. The very same leading term of
\(\ell\) kills \(c^j\) in \(S/(u,v)\). Therefore
\[
                  \dim S\le 2(2j+4)=\dim A
\]
by \(u^2=0\) and sign freeness. This proves the upper bound
at arbitrary depth, including when a nonscalar upper entry
appears before the lower one.

In particular the fixed-mark trace ring has length \(j\)
and the sheared lower entry is \(c^{j-1}\) in it.
Section~\ref{sec:flatsearch} recovers \(j\) from the field.
Here we give shorter tests for the initial coefficients.

\emph{The quadratic coefficient.}
Work first in the pure ring through degree two.
Normalise a conjugate of inertia at \(p\) fixing the exceptional
embedding to \(\mathbf1+e_{12}\) as in Section~\ref{sec:normal}.
For \(g\in G_K\) write
\[
 R(g)=\left(\mathbf1+c\begin{pmatrix}d_g&p_g\\ C_g&d_g\end{pmatrix}
       +O(c^2)\right)(\mathbf1+\chi_D(g)e_{12}),\qquad
 \frac{R(g)_{21}}{R(g)_{11}}=cC_g+c^2 Z_2(g)+O(c^3).
\]
The fixed bit and the sum of the moving bits give
\(d+p=\chi_x,\ C=\chi_{B_*}\), where
\(B_*=(\operatorname{Nm}x)x\). The normalisation at \(p\)
excludes the discriminant ambiguity. The slope identity of
Section~\ref{sec:depthreadings} gives
\(\partial Z_2=\chi_D\smile C=\partial d\).
Thus \(\theta=Z_2+d\) is a character.

At the simple prime over \(q\) inertia has difference \(c\)
times a square-zero matrix reducing to \(e_{12}\), since
\(F_q^2=\mathbf1\) after killing \(s\). Its linear correction
has lower entry zero by squaring. Thus \(Z_2=d=0\) on that
inertia. At \(\mathfrak l\) the character \(C\) is ramified.
Changing \(c\) to \(c+\kappa c^2\) adds \(\kappa C\) to
\(\theta\), so removes this inertia bit too. This is just
a parameter choice for the slope. It leaves the lower entry
of the second coefficient of \(M\) unchanged since its first
coefficient is scalar. At \(p\) use the normalised inertia and
its square. At \(2\) the unit argument above applies, and all
other odd primes are unramified. Hence \(\theta\) belongs to
the span of \(\chi_{-1},\chi_\eta\).

Two local evaluations make this ambiguity disappear.
At \(\mathfrak l\) take the conjugate of the square of our
Frobenius lift at \(q\). Its matrix is the identity, so
\(\theta\) vanishes there. Only \(\eta\) reads one.
At the exceptional dyadic embedding use \(H^2=0\)
modulo \(uI^2+I^4\). Its cubic term is
\(c^3(e_{12}V_H+V_H e_{12})\) for the pure quadratic
coefficient \(V_H\) of \(H\). The linear part squares to zero
by \(sc=u^2=0\), and \(sI^2\subset uI^2\).
The diagonal and the surviving pair in \(L_3/L_4\)
give \((V_H)_{21}=0\). Thus \(Z_2(\tau)=d_\tau=0\),
eliminating \(\chi_{-1}\). The parameter change does not
affect this reading since \(C(\tau)=0\).

At the exceptional embedding \(M\) has linear coefficient
\(\lambda\mathbf1\). Hence its quadratic lower entry is
\(Z_2(\sigma_*)=d_{\sigma_*}=\lambda\). This ends the
calculation at length \(20\) for two fives.
For two ones the same calculation at all three conjugates
of \(\sigma_*\) gives zero, since the linear coefficient
vanishes. The quadratic coefficient preserves all three lines,
hence is scalar. Thus \(j\ge4\), giving length at least
\(24\). The shear does not change the cubic coefficient in
this case.

\emph{The norm test for two ones.}
Here is a rule using only the field and the generator.
Put \(A_*=Dx\) and choose \(w_*\) of norm \(B_*\) from
\(K(\sqrt{A_*})\). Such an element exists. At the two
nonexceptional dyadic places \(A_*\) splits and at the third
\(B_*\) is square. At \(\mathfrak l\) the first is square.
At \(\mathfrak p\) the second is square since, up to a square,
it is the local norm of the component of \(x\) at \(\mathfrak l\).
Likewise at \(\mathfrak s\) use the square unit at
\(\mathfrak r\). At every other odd place \(A_*\) has even
valuation and \(B_*\) is a unit. At infinity \(B_*\) is positive
at the real place. Apply the cyclic norm theorem
\cite[VIII, Theorem 3.1]{I.1-MilneCFT}.

Use the norm cochain \(\beta\) of Section~\ref{sec:depthreadings}.
We spell out the corrections so that one need not construct
a representation to use the rule.
\begin{enumerate}
\item Choose \(h_0\in K^\times\) so \(\beta+\chi_{h_0}\)
has even valuation as a character at all dyadic places and
vanishes on odd inertia outside
\(\mathfrak s,\mathfrak p,\mathfrak l\).
At a split \(A_*\) use a component of \(w_*\), and at the
exceptional dyadic place use a nonzero
\(\Tr(w_*)\pm2\sqrt{B_*}\), with relative trace.
At the other required odd places both cup factors are
unramified. On inertia read the valuation parity of \(w_*\)
in the unramified extension, the same on both components
in the split case since the norm is a unit. Only finitely
many parities are nonzero. A generator of the \(h\)-th power
of their ideal product works.
\item At \(\mathfrak l\) take a component of \(h_0w_*\),
strip its power of \(q\) and call the nonsquare bit of the
unit \(e\). At each of the two nonexceptional dyadic places
read the local class of \(h_0 w_*\eta^e\), using a component
of \(w_*\), against \(2(-1)^\nu\) by Hilbert symbol.
Let \(\Delta\) be the sum of these two bits.
\end{enumerate}
Then
\[
  \Delta=1\ \Longrightarrow\ \dim A=24,\qquad
  \Delta=0\ \Longrightarrow\ \dim A\ge28 .
\]

To prove the rule, write the pure expansion
\(M=\mathbf1+a_2 c^2\mathbf1+c^3V\bmod c^4\).
The determinant gives \(\Tr V=0\). By the degree-three slope
identity of Section~\ref{sec:depthreadings},
\[
      \partial Z_3=(d+p+\chi_D)\smile C
           =\chi_{A_*}\smile\chi_{B_*}=\partial\beta .
\]
At \(2\), \(Z_3\) is locally a character and a unit class
by the inertia argument. On the required odd inertia it
vanishes, including at \(\mathfrak r\) where the inertia
generator acts through a square. Thus
\(Z_3+\beta+\chi_{h_0}\) belongs to the span of the characters
of \(D,-1,\eta,x,q\) by odd class number.

At \(\mathfrak l\) the chosen Frobenius square has trivial
matrix again. Rational characters kill the square and \(x\)
is locally square. The corrected norm cochain reads precisely
\(e\), since the power of \(q\) contributes zero there.
This fixes the \(\eta\) coefficient. The remaining characters
have equal readings at the two nonexceptional dyadic places.
Consequently \(\Delta\) is the sum of the two \(Z_3\) readings
there, independently of all choices. Since the preceding
coefficients of \(M\) are scalar, these are the two corresponding
lower entries of \(V\) in residual line coordinates.
The three forms \(\Tr(E_j\,\cdot)\) sum to trace. Hence
\(\Delta=V_{21}\) in the exceptional coordinates. Apply the
stopping test, using tracelessness when the entry vanishes.

\emph{Integral comparison.}
For unequal bits \(I^2=uI\) bounds \(S/uS\) by eight
dimensions, so \(\dim S\le16\). For equal bits the stopping
argument already proved the matching upper bound in \(S\).
Thus the finite test of \hyperref[th:master]{Theorem A.1}
holds with both marks retained.

\emph{The fixed marks.}
In \(A/(u,v)\) the twist disappears and \(s=0\).
For equal bits equality in the bounds gives dimension
\(j+1\) with trace image \(\F_2[c]/c^j\) and extra basis
vector \(t\). Apply Theorem~\ref{th:contact} to this trace
image with \(X=c\) and inertia direction \(E_i\).
The free mark tangent survives by the old quotient.
For unequal bits \(I^2=uI\) gives a square-zero radical
after fixing both marks. The eight classes modulo \(u\)
are the six old classes and \(c,vc\). Multiplication by
\(v\) has image spanned by \(v,vs,vt,vc,s\), using
\(v^2=(1+v)s\) and \(sI=0\). Thus \(1,c,t\) survive
independently, giving the same presentation with \(j=2\).
\end{proof}

For the higher coefficients at \(503\cdot193\) and \(1607\cdot11\)
see \hyperref[group:p2]{P2}. The calculation of length \(36\) in
the second case was retrospective.

\subsection{Depth as a dyadic contact order}\label{sec:flatdepth}
In both computations the representation lifts one step further
when we forget the ordinary unit and keep finite flatness.
We prove the two assertions together. For the prime case of
pattern \(135\) we use the trace-form calculation for \(\eta\)
in the normalisation just proved. It does not involve the added
prime, since \(\eta\) is a global unit.

Write \(k=\F_2\), \(D_n=k[t]/t^n\). Use either of the following
sets of hypotheses, always in characteristic two.
\[
\begin{array}{c|c|c|c}
 &\text{fixed tame marks}&\text{parameter }X&h\\ \hline
 \text{Theorem~\ref{th:primenormal}}&U_p=1,\ p=N& x&r\\
 \text{Theorem~\ref{th:raised431}}&U_p=U_q=1& c&j
\end{array}
\]
Here \(h\) denotes lifting length, and \(j=2\) for the unequal
pair. Use the same expression for \(X\) in traces or in the
cyclic basis at \(q\). Let \(R_{\rm fl}\) represent the
following relaxation. Keep strict equivalence, determinant
one, the same ramification set and tame equations, and finite
flatness at \(2\). Omit the dyadic mark and both dyadic
ordinary identities. Representability follows as in
Section~\ref{sec:deform}.

\begin{theorem}[Depth as a dyadic contact order]\label{th:flatdepth}
In either row let \(R_{\rm fix}\) include the dyadic mark
and ordinary identities, still with the displayed tame marks
fixed. For inertia \(\tau\) corresponding to \(-1\) and
any Frobenius lift \(\sigma\), put
\(\delta=\Tr\rho(\tau\sigma)-\Tr\rho(\sigma)\) on \(R_{\rm fl}\).
Then
\[
 \begin{gathered}
  h=\operatorname{ord}_{\m_{\rm fl}}\delta,\qquad
  R_{\rm fl}=k[[X]]/(X^{h+1}),\qquad \delta=X^h\ne0,\\
  R_{\rm fix}\simeq (R_{\rm fl}/\Delta)[z]/(Xz,z^2),
  \qquad \Delta=(\delta)=\soc R_{\rm fl}.
 \end{gathered}
\]
Thus the full Hecke length before fixing marks is \(2h\) in
the first row and \(4(h+2)\) in the second. The last ordinary
representation over \(D_h\) lifts over \(D_{h+1}\) with
the relaxed conditions, so its degree \(h\) global matrix
Massey power for this defining system vanishes.
\end{theorem}

\begin{proof}
Every flat dual-number lift admits the mark \(1\), since the
residual dyadic action is trivial and the determinant is one.
In the fixed-mark presentations of Theorems~\ref{th:primenormal}
and~\ref{th:raised431} the only tangent lost on forgetting
\(\alpha\) is the pure mark. Hence \(k[[X]]\twoheadrightarrow
R_{\rm fl}\). The first-order rows give a nonzero
square-zero inertia tangent. By Theorem~\ref{th:contact}, adjoining
the mark to \(R_{\rm fl}/\Delta\) adds exactly one dimension.
As \(R_{\rm fix}\) has length \(h+1\), the ordinary image has
length \(h\). It remains to construct a flat lift to \(D_{h+1}\) with
\(X=t\). Indeed this would give a surjection from \(R_{\rm fl}\)
onto a ring of length \(h+1\), whereas its quotient by
\(\Delta\) has length \(h\). Thus \(\Delta\ne0\), and the
same theorem gives both presentations and the order \(h\).

Start with \(\rho_h\) over \(D_h\) given by \(X=t,z=0\).
Write \(H_i=\rho_h(i)-I\) for \(i\in I_2\), \(H=H_\tau\)
and \(M=\rho_h(\sigma_*)\). In the sheared basis
\[
 H=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},
 \qquad w=t+O(t^2),\quad w\kappa=0,\quad M_{21}=t^{h-1}.
\]
For \(h>2\) use the two lower-entry calculations. For \(h=2\)
use the first-order rows. In pattern \(135\) the unit is
square at the ramified prime by the trace-form calculation in \S\ref{sec:raised431}. In the raised
case the two remaining bits differ. In both cases inertia
has direction \(e_{12}\) and the lower Frobenius coefficient
is one. All \(H_iH_{i'}\) vanish by ordinarity.

\paragraph{Lifting the group law.}
Let \(\Sigma\) consist of \(2,p,\infty\) and \(q\) when present.
Choose continuous determinant-one matrix lifts to \(D_{h+1}\),
correcting any determinant error by a diagonal factor.
The multiplication defect divided by \(t^h\) has class
\[
 o\in H^2(G_{\Q,\Sigma},V),\qquad V=\operatorname{ad}^0\bar\rho
     =\bigoplus_{i=1}^3 k n_i .
\]
Changing the lifts adds a coboundary. At infinity the residual
involution is a transvection, so the involution lifts in its
normalised basis. At \(p\) inertia and Frobenius are upper
unipotent in a common basis by the tame mark. They lift in
that form since \(p\) is odd. At \(q\) lift the exchange
matrix \(F_q\) and inertia \(I+c(F_q+I)\) by the same
formulas. Thus only the restriction at \(2\) remains.

We show this restriction is scalar. For \(h=2\) the matrix
cup square of the linear coefficient is scalar in cohomology.
Indeed the squares and pairwise commutators of trace-zero
matrices are scalar, and binary cup products commute in
cohomology. The inclusion into all matrices splits locally
as the action is trivial.

Suppose \(h\ge3\). Modulo \(t^{h-1}\) the dyadic representation
is upper triangular with unramified diagonal. For inertia
this follows by multiplying on both sides by \(H\), and for
\(M\) it follows from its lower entry. We first lift this
triangular truncation to an upper triangular determinant-one
representation \(L\) over \(D_{h+1}\). Choose any such lift
of Frobenius with diagonal \(a,a^{-1}\). The upper inertia
coefficient must transform by \(a^2\).

Here are details ensuring that the inertia coefficient lifts
equivariantly. Take an unramified extension of degree \(m\),
a sufficiently large power of two killing both Frobenius
images. The space \(U\) of restrictions of its unit characters
to inertia is free of rank one over \(k[C_m]\). Indeed after
removing squares of residue units the map \(1+2b\mapsto\bar b\)
identifies \(U\) with the additive residue field.
The units \(1+4b\) acquire square roots over an unramified
extension by the \'etale equation \(y^2+y=b\), and a square
root of \(1+2b\) there must reduce to one. Frobenius has
a one-dimensional fixed space on the residue field, hence
one unipotent block of size \(m\). The dual is free too.
By the finite flat test the upper coefficient is an equivariant
map \(U^\vee\to tD_{h-1}\). Lift it along \(tD_{h+1}\to
tD_{h-1}\) with the prescribed Frobenius action. Together
with the lifted Frobenius this defines \(L\), since a Frobenius
lift splits the unramified quotient.

Write \(\rho_h(g)=(I+t^{h-1}D(g))L(g)\bmod t^h\) locally.
Then \(D\) is additive and traceless. Using the same expression
one degree farther preserves determinant since \(2h-2\ge h+1\).
Writing \(L=I+tL_1+\cdots\), the multiplication defect is
\[
 [L_1(g),D(g')]=(L_1)_{12}(g)D_{21}(g')I .
\]
This proves the scalar assertion also in this case.

In the permutation basis \(I=n_1+n_2+n_3\). Thus
\(o\) belongs to \(E\) in the \hyperref[lem:scalarobs]{scalar
obstruction lemma}. Its class group term vanishes by odd
class number. The sum map has just one summand over \(\Q\),
so its kernel also vanishes. Hence \(o=0\).

\paragraph{Preserving the local conditions.}
First the inertia differences of \(\rho_h\) are strictly upper
triangular even in their last coefficient. For \(h=2\) use
the first-order rows. Otherwise the preceding calculation
gives \((L_1)_{12}\smile D_{21}=0\) locally. Both characters
are unit classes by the inertia test and the construction of
\(L\), since valuation parity persists under unramified
extension. The first takes value one on \(\tau\).
On unit classes the Hilbert pairing is the product
of the bits against \(-1\). Indeed \(5,-1\) generate these
classes. The first pairs trivially with units by unramifiedness,
and \(-1\) is no sum of two squares in \(\Q_2\) by reduction
of a primitive solution modulo four. Apply the norm criterion
\cite[III, Theorem 4.4]{I.1-MilneCFT}. Hence \(D_{21}(\tau)=0\).
The diagonal entries of \(D\) vanish on \(\tau\) by the
shear. They too are unit characters. Since restrictions of
unit characters of \(\Q_2\) to inertia are detected by \(\tau\),
this proves the assertion.

Take a global determinant-one lift given by \(o=0\).
All inertia products at \(2\) still vanish since changes in
degree \(h\) multiply entries divisible by \(t\). For each
inertia difference its determinant is zero for the same
reason, so its trace is zero. Over a sufficiently large
unramified extension the new inertia entries are additive.
Their three coordinates in \(V\) may have valuation bits
in degree \(h\). We correct these and the odd conditions by
multiplying the lift by \(I+t^h f\), for a global \(V\)-cocycle
\(f\).

Under Shapiro and Kummer we may prescribe valuation parity
at every prime over \(2,p,q\) independently, taking generators
of odd powers of the prime ideals. The resulting classes are
unramified outside \(\Sigma\). At the three dyadic places
cancel the three bits just found. At \(p\) use the valuation
at \(\mathfrak r\) to cancel the inertia trace error, by the
exchanged-coordinate computation of Section~\ref{sec:selmer}.
This restores the transvection form and leaves a possible
error in \(U_p\). At \(q\), when present, compare to the
explicit local lift above. The difference class has two Kummer
coordinates, at the simple and degree-two primes. Match both
valuations there.

It remains to adjust unramified bits. At \(q\) match the
degree-two bit by \(\eta\), nonsquare there by eligibility.
Then correct \(U_p\) by \(-1\), nonsquare at the ramified
prime and square at the degree-two prime over \(q\).
Finally \(-p\) is nonsquare at the simple prime over \(q\)
and square at the degree-two prime. It represents the
full-matrix coboundary of Section~\ref{sec:selmer}, so does
not change the tame mark at \(p\). The comparison at \(q\)
is now exact up to strict conjugation. In the prime case
only the correction by \(-1\) is needed. All these last
adjustments are units at \(2\). The finite flat test applies.
A substitution inverse to \(t\mapsto t+O(t^h)\) restores
\(X=t\) if necessary.

This is the required lift. Since \(k=\F_2\), the nonzero
socle element is exactly \(X^h\). The lengths before fixing
the marks follow from Theorems~\ref{th:primenormal}
and~\ref{th:raised431}.
\end{proof}

\paragraph{Which curve?}
On the formal parameter disc the flat quotient has ideal
\((X^{h+1})\) and the ordinary trace image has ideal
\((X^h)\). This is a contact calculation on a finite
thickening. The disc parametrises the coefficient ring
before relations. Extending the Galois representation over
the whole disc would be an additional assertion.

In fact dropping \emph{all} dyadic conditions gives at least
two tangent directions. Besides the flat one, twist the
residual representation by \(1+e\chi_2\), \(e^2=0\),
where \(\chi_2\) is the additive character of \(\Q(\sqrt2)\).
This preserves determinant and \(U_p=1\) since
\(p\equiv7\bmod8\). At \(q\), when present, inertia stays
trivial and Frobenius is a scalar multiple of a transvection
with square one and trace zero. Thus both tame identities
hold with \(U_q=1\) by Cayley--Hamilton. At \(2\) the class
of \(2\) has odd valuation, excluding flatness. Since the
residual restriction is trivial, strict conjugation cannot
remove this tangent.

\Needspace{13\baselineskip}
\subsubsection{One field calculation for both depths}\label{sec:flatsearch}

\begin{corollary*}[Stopping rule]\label{cor:flatsearch}
In the two rows of Theorem~\ref{th:flatdepth} put
\(L=\dim_k R_{\rm fl}\). Then \(h=L-1\) and
\[
 \dim A=\begin{cases}
  2(L-1)&\text{at prime level},\\
  4(L+1)&\text{at the repeated root}.
 \end{cases}
\]
On the normalised flat lift over \(D_n\), \(X=t\), compute
\[
 d_n=[t^n]\Tr\bigl(\widetilde H_\tau(\widetilde M-I)\bigr)
\]
using arbitrary matrix lifts by one degree. The first
\(n\ge2\) with \(d_n\ne0\) is \(h\). This test terminates
using only field data.
\end{corollary*}

\begin{proof}
Use Proposition~\ref{prop:relations} with \(X=t\). At the repeated
root take \(X=c\). At prime level pair \(H_\tau\) by trace with a
lift of a three-cycle. Its linear coefficient is one. At precision
\(n\), iterate \(n-1\) times the compositum of quadratic extensions
unramified outside the allowed places, starting at the residual
field. Each step is finite by Kummer theory. All candidates factor
through this tower by the elementary abelian congruence quotients.
Enumerate them with the tame equations and the
\hyperref[lem:flattest]{finite flat test}. By Theorem~\ref{th:flatdepth}
each \(n\le h\) has a unique normalised strict class and a continuation.
Both factors in the product are in \((t)\), so arbitrary continuations
of the matrices give the same coefficient \([t^n]\delta\).
The theorem gives the stopping order and both lengths.
\end{proof}

\paragraph{Reading the depth from one Frobenius word.}
At prime level we can dispense with the search over representations.
Let \(\Omega\) be the normal closure of \(K\). For \(b\ge2\) take
\(\lceil\log_2 b\rceil\) successive composita of all quadratic
extensions unramified away from \(2\), starting at \(\Omega\).
Keep the largest subextension over \(\Omega\) whose dyadic completions
lie in \(\Q_2^{\rm nr}(\sqrt{u}:u\in\mathcal O_{\Q_2^{\rm nr}}^\times)\)
at every place above \(2\).
This condition is closed under compositum and conjugacy. Call the
resulting field \(E_b\).

Choose local lifts \(\tau,\sigma\) of the reciprocity images of
\(-1,2\) at one dyadic place. In \(\mathrm{Gal}(E_b/\Q)\) take an
order-three lift \(v\) of a three-cycle and set
\(\tau_i=v^i\tau v^{-i}\) for \(i=0,1,2\).

\Needspace{8\baselineskip}\phantomsection
\begin{corollary*}[A finite formula for prime depth]\label{cor:worddepth}
Under Theorem~\ref{th:primenormal}, write \(\sigma\) in
\(\mathrm{Gal}(E_b/\Omega)\) as any word \(W\) in the \(\tau_i\).
Let \(a_d\) count modulo two the length-\(d\) subsequences of its
indices that start and end off \(0\) and have consecutive selected
indices distinct. Then, with the empty minimum interpreted as infinity,
\[
 \min(r,b+1)=\min\bigl(b+1,\ 1+\min\{d\ge1:a_d=1\}\bigr).
\]
In particular \(b=\lfloor(N+1)/24\rfloor\) suffices for equality
with \(r\). Two quadratic layers already distinguish \(r=4\)
from \(r>4\) in pattern \(117\).
\end{corollary*}

\begin{proof}
The odd class number argument in the
\hyperref[lem:wordparity]{trace parity lemma} applies also to \(135\).
Every quadratic character over \(\Omega\) here has even valuations
everywhere, hence comes from a unit. The unit space has dimension
three. The conjugates of \(\eta\) pair with the \(\tau_i\) by a
permutation matrix, since exactly one residue is \(3\bmod4\).
Their square roots already occur in the first layer. Thus the
\(\tau_i\) generate the finite \(2\)-group, by testing index-two
subgroups. They are involutions by the local condition.

Take the flat representation of Theorem~\ref{th:flatdepth} over
\(D_{r+1}\) and put \(s=\min(r,b)\). Over \(\Omega\) its reduction
modulo \(t^s\) factors through \(E_b\). Indeed residual and lifted
inertia at \(N\) both have order two, and the
\hyperref[lem:flattest]{finite flat test} gives the local condition
at \(2\). The filtration \(1+t^{2^j}M_2\) has elementary abelian
successive quotients, giving the asserted number of layers.

Lift \(v\) with order three to the compositum with the full
representation field by powering a lift through the \(2\)-kernel.
Write \(V=\rho(v),\ H=\rho(\tau)-I,\ y=\Tr(HV)=t+O(t^2)\).
As in trace parity, \(H^2=0,\ HV^{\pm1}H=yH\) and
\(\Tr(HV^{-1})=y\). Expand the word after left multiplication by \(H\).
Equal neighbouring indices, including the initial and closing \(0\),
give zero. Each remaining term of length \(d\) contracts to
\(y^{d+1}\). Since \(H\in(t)\), precision \(s\) for the word gives
\[
 \sum_{d\ge1}a_d y^{d+1}\equiv\Tr(H\rho(\sigma))=t^r
                 \pmod {t^{s+1}} .
\]
This proves independence up to the first nonzero coefficient. Finally
\(2r\le\dim S_2(\Gamma_0(N))\le(N+1)/12\).
\end{proof}

These are sums of binary Magnus coefficients of a Frobenius word
(compare \cite[\S2]{I.1-Kuramoto} for triple symbols over real quadratic
fields). The first two higher coefficients admit smaller fields.

\Needspace{8\baselineskip}\phantomsection
\begin{corollary*}[The first two decisions for \(117\)]\label{cor:quarticdepth}
Assume Theorem~\ref{th:primenormal} and pattern \(117\).
At the unique place \(\mathfrak p\) with \(\eta=\eta_0\equiv7\bmod8\),
write \(\mathfrak p^a=(\pi)\) with \(a\) odd, for instance \(a=h(K)\).
In \(K_{\mathfrak p}=\Q_2\) put \(\alpha=(\pi/2^a)\sqrt{-\eta}\). Then
\[
 r=4\quad\Longleftrightarrow\quad
 (\alpha,2)_2=-1\quad\Longleftrightarrow\quad\alpha\equiv\pm3\pmod8 .
\]
This test is independent of \(a,\pi\), the sign of the square root
and the choice of norm \(-1\) fundamental unit.
If \((\alpha,2)_2=+1\), then \(r=5\) exactly when \(\sigma\) has nontrivial image in
a dihedral quotient of order eight of \(\mathrm{Gal}(E_4/\Omega)\)
with reflection coordinates \(\chi_{\eta_1},\chi_{\eta_2}\) for the
other two conjugates. These are coordinates on the abelianisation
in a basis given by generating reflections. Such a quotient exists
and the answer is independent of it.
\end{corollary*}

\begin{proof}
For an odd unit \(v\), \((v,2)_2=(-1)^{(v^2-1)/8}\).
All global units are of the form \(\pm\eta^j\), hence read trivially
against \(2\) in pattern \(117\). This handles the sign of the root,
multiplying \(\pi\) by a unit and replacing \(\eta\) by its inverse.
For another choice \((a',\pi')\), the ratio
\((\pi/2^a)^{a'}/(\pi'/2^{a'})^a\) is a global unit.
Both exponents are odd, so the two symbols agree.

Choose the place over \(\mathfrak p\). Index the conjugates so that \(\chi_{\eta_i}(\tau_j)=[i=j]\).
Each letter occurs an even number of times in the word of \(\sigma\), by the unit
bits against \(2\). Write \(p_{ij}=p_{ji}\) for the parity of
subsequences \(ij\), \(i\ne j\). Thus \(a_1=a_2=0\). Counting triples by their middle
letter gives \(a_3=p_{10}+p_{20}\). A middle zero contributes the
number of preceding nonzero letters modulo two, and middle letters
one and two together contribute \(p_{21}+p_{12}=0\).

Put \(i=\sqrt{-1}\). In \(\Omega(i,\sqrt\eta,\sqrt{\pi\sqrt\eta})\)
the first two radicals are independent. Changing the sign of
\(\sqrt\eta\) multiplies the last radical by \(\pm i\). The lifts
which flip \(i\) alone or both first radicals are involutions with
nontrivial commutator. This gives a dihedral group of order eight
with reflection coordinates \(\chi_\eta,\chi_{-\eta}\).
Away from \(2\) all radicands are units. At the two other embeddings
\(\eta\) is square. At \(\mathfrak p\) choose \(\sqrt\eta=i\sqrt{-\eta}\).
Then
\[
 \pi\sqrt\eta=\big((1+i)2^{(a-1)/2}\big)^2\alpha .
\]
The local field is generated by \(i\) and \(\sqrt\alpha\), both
square roots of units. Thus the extension lies in \(E_4\).
The coordinates count zeros and nonzeros respectively, since
\(-\eta\sim\eta_1\eta_2\) modulo squares. Commuting the reflections
gives central bit \(p_{10}+p_{20}\), as central changes of the
letters cancel in pairs. Since \(\sigma\) fixes \(i\), the central
bit records its action on \(\sqrt\alpha\). By local reciprocity
\((-1)^{a_3}=(\alpha,2)_2\), giving the first assertion by the
\hyperref[cor:worddepth]{word formula}.

For any relator in \(\mathrm{Gal}(E_4/\Omega)\) all counts are even
and the same dihedral field gives \(p_{10}+p_{20}=0\). Rotating by \(v\) makes
all three \(p_{ij}\) equal. Their sum is zero since the quadratic
matrix coefficient of the relator is \(\sum_{i<j}p_{ij}I\), by
\(n_i n_j+n_j n_i=I\) for the distinct linear terms of the three
involutions. Here the representation modulo \(t^4\) factors through
\(E_4\) over \(\Omega\). Thus
\(\tau_1,\tau_2\) may map to the two generating reflections and
\(\tau_0\) to the identity. The central reading is \(p_{12}\), unchanged by
central twists. For \(r\ge5\) take a word for \(\sigma\) in
\(E_5\), which projects to one in \(E_4\).
Its matrix \(M\) has quadratic term \(I\sum p_{ij}\) and no linear
term. Since \(a_3=0\) the sum is \(p_{12}\).
By \hyperref[lem:wordparity]{trace parity} the even word trace
\(\Tr M=\det(M-I)\) has fifth coefficient zero and fourth coefficient
\(p_{12}\) in \(y\), and \(\Tr((I+H)M)\) has equal fourth and fifth
coefficients. Their difference \(\Tr(HM)\) thus has fifth
coefficient \(p_{12}\). Now apply the \hyperref[cor:worddepth]{word formula}.
\end{proof}

\Needspace{14\baselineskip}
\paragraph{Checking the first decision.}\label{par:quarticreplay}
Take \(a=h(K)\) and read the two local units modulo eight up to
sign. The last column gives half the stored block length. These
are all twelve \(117\) cases in the prime sample (\S\ref{par:primesample}).
\begingroup\small
\[
\begin{array}{r|rrr|rr@{\qquad}r|rrr|rr}
 N&a&\pi/2^a&\sqrt{-\eta}&(\alpha,2)_2&r&
 N&a&\pi/2^a&\sqrt{-\eta}&(\alpha,2)_2&r\\ \hline
 5791 & 5 & 1 & 3 & -1 & 4 & 23279 & 1 & 1 & 3 & -1 & 4\\
 9439 & 1 & 1 & 3 & -1 & 4 & 25031 & 1 & 3 & 1 & -1 & 4\\
 10487 & 1 & 3 & 3 & +1 & 5 & 28031 & 3 & 1 & 3 & -1 & 4\\
 10567 & 1 & 1 & 1 & +1 & 6 & 28759 & 3 & 3 & 1 & -1 & 4\\
 10799 & 1 & 1 & 1 & +1 & 7 & 30223 & 1 & 1 & 3 & -1 & 4\\
 13487 & 1 & 3 & 1 & -1 & 4 & 38959 & 1 & 3 & 3 & +1 & 5\\
\end{array}
\]
\endgroup
The script \texttt{check\_prime\_sample.py} computes the symbols
from the cubic polynomials before reading the decoded tables.
Exactly the eight rows with symbol \(-1\) have \(r=4\). At \(10487\)
both factors contribute \(-1\), so their product gives \(r\ge5\).
The fourth reading in Section~\ref{sec:depthreadings} gives equality.
Outside the sample, \(59471\) gives the same two residues as \(5791\),
recovering the recorded prediction (\S\ref{sec:59471}) \(r=4\).

\paragraph{Two last successful lifts.}\label{par:lastlifts}
At \(431\) take \(x=T_3+1\). With the unit residues ordered
\(3,5,1\), the rows on \(\tau,\sigma\) are
\((1,0,0),(1,1,0)\), so \(H=t e_{12}\) and
\(M=I+t(e_{12}+e_{21})\) over \(D_2\). At \(10487\)
use the normalisation of Section~\ref{sec:depthreadings}.
The trace difference of Theorem~\ref{th:flatdepth} cuts
out the ordinary trace image.
\[
 \begin{array}{c|c|c|c|c}
 N&R_{\rm fl}&\text{ordinary trace image}&M_{21}
 &\text{last ordinary marks}\\ \hline
 431&D_3&D_2&t&1+at\\
 10487&D_6&D_5&t^4&M_{22}+at^4
 \end{array}\qquad(a\in\F_2).
\]
The mark choices follow from Theorem~\ref{th:contact}.
Both choices have the same next ordered defect, since
\([t^h](H(M-\alpha I))_{11}=1\). At \(10487\) a change
of admissible corrected primitive has zero Frobenius reading
by the unit calculation in Section~\ref{sec:depthreadings}.

\subsection{Type and multiplicity at prime level}\label{sec:type}

The common quotient \(B_h=k[X,z]/(X^h,Xz,z^2)\) obtained by
fixing the tame marks has socle \(\langle X^{h-1},z\rangle\).
A Gorenstein ring can have such a quotient. We therefore compute
the socle again with all the operators present.

\begin{theorem}[Type of the full order]\label{th:fulltype}

At prime level in Theorem~\ref{th:primenormal} the refined integral
\(R=\mathcal T\) has type three. In particular it is non-Gorenstein
and fails to be a complete intersection. The full ideal \(\m\),
including the dyadic operator, satisfies

\[
 J_0(N)[\m](\overline{\Q})\simeq\bar\rho^{\oplus2}.
\]

\end{theorem}

\begin{proof}
The dual of the finite free \(\Z_2\)-order reduces to the
\(k\)-dual of \(A\). Its minimal number of generators is therefore
\(\dim_k\soc A\), by duality and Nakayama. This computes the
type. A complete intersection is Gorenstein.

At prime level \(\soc C=\langle ux^{r-2},x^{r-1}\rangle\)
by the monomial basis. Passing to \(A\) adds the independent
socle vector \(z\). Thus \(e(C)=2,\ e(A)=3,\ t(A)=3\), also for
\(r=2\). Theorem~\ref{th:free} gives \(2M-1=3\) on \(J_1(N)\).
The system has trivial character and is irreducible, so
\cite[Proposition 2.6]{I.1-KW} identifies this multiplicity with
the one on \(J_0(N)\).

\end{proof}

\paragraph{Comparison with earlier results.}
The distinction between the full ideal and the ideal of good
odd traces matters here. The multiplicity in \cite[Question 1.9]{I.1-KW}
is the one for the full ideal, computed at the original level.
For related rank arguments at squarefree level see
\cite[Theorem 1.5.1]{I.1-WWEsq} and the explicit comparisons
of Hsu, Wake and Wang-Erickson
\cite[Theorem 1.1.1]{I.1-HWW1}, \cite[Theorem 1.2.1]{I.1-HWW2}.
Their setting is Eisenstein at primes at least five.
Here the residual system is irreducible and the mark at \(2\)
enters the integral comparison.

\phantomsection\label{cor:primebetti}\paragraph{The prime Betti series.}
Write \(P_k^A(z)=\sum_{j\ge0}\dim_k\operatorname{Tor}_j^A(k,k)z^j\).

At every prime level of Theorem~\ref{th:primenormal},
\[
                      P_k^A(z)=1/(1-3z).
\]
In particular the depth is invisible to all these Betti numbers.

\begin{proof}
At prime level write the presentation as the trivial extension
\[
    A=S\ltimes M,\qquad S=k[x]/x^r,\qquad
    M=(S/x^{r-1}S)u\oplus k .
\]
Here the last summand is the pure unit direction. We reserve
\(z\) for the series variable. We use Gulliksen's formula, recalled
here with its resolution argument. Compare the graded version
in Avramov \cite[(A.5.1)]{I.1-AvCodepth}.

Take minimal free \(S\)-resolutions \(F\) of \(M\) and \(G\)
of \(k\). Over \(A\) use the sum of
\(A\otimes_S(\Sigma F)^{\otimes i}\otimes_S G\) for \(i\ge0\),
where \(\Sigma\) raises homological degree by one and all tensors
are over \(S\). Add to the tensor differential the map removing
the first suspended factor by \(F_0\to M\) and multiplying into
\(A\), zero in other degrees of that factor. Its square vanishes
since \(M^2=0\), and the cross terms cancel by the augmentation
and characteristic two. Splitting \(A=S\oplus M\) leaves \(G\)
and the cones of \(F\to M\) tensored with each remaining tail.
These cones are acyclic since the tails are bounded below and
free in each degree. Each \(S/(x^a)\), \(0<a<r\), has a
rank-one resolution alternating \(x^a,x^{r-a}\). Hence
\(P_k^S=(1-z)^{-1}\) and \(P_M^S=2P_k^S\). Counting the
suspended factors in the minimal resolution gives
\[
 P_k^A=P_k^S\sum_{i\ge0}(zP_M^S)^i,\qquad
 \frac{1}{P_k^A}=\frac{1-zP_M^S}{P_k^S}=(1-z)-2z=1-3z .
\]

\end{proof}

\subsection{The Wiles defect at every prime depth}\label{sec:wiles}

The depth \(r\) gives the length \(2r\) of the whole special
fibre. A different question concerns one characteristic-zero point.
How far does its restriction at \(2\) remain trivial? This determines
the excess of its cotangent length over its congruence length.

Let \(\cO\) be the integers of a finite extension of \(\Q_2\),
with uniformiser \(\pi\), valuation \(\nu(\pi)=1\) and \(e=\nu(2)\).
As in \hyperref[th:master]{Theorem A}, write
\(\Phi_E=J/J^2\) and \(\Psi_E=\cO/\lambda(\operatorname{Ann}_E J)\)
for \(J=\ker\lambda\). B\"ockle, Khare and Manning's
Theorem~1.1 \cite{I.1-BKM} at \(p>2\) measures local scalar congruences at
auxiliary Steinberg primes. Here the local measurement is at the
coefficient prime itself. We calculate both lengths in the order.

\paragraph{Which integral data suffice?}
The square-free test of \hyperref[th:master]{Theorem A} treats
the Hilbert example. For a cyclic trace parameter there is another
way to compute the two lengths. Besides the special fibre we
will need one containment of lattices and one strict inclusion
on a sign. We separate these hypotheses from their arithmetic
verification.

\Needspace{6\baselineskip}
\phantomsection
\begin{lemma*}[A cyclic trace order with two signs]\label{lem:signorder}
Let \(W=W(k)\) for a finite field of characteristic two and
let \(T\) be a generically \'etale finite free local \(W\)-order.
Suppose \(w^2=2w\) and for \(u=\bar w\) and a lift \(x\) we have
\[
 A=T/2T=k[u,\bar x]/(u^2,u\bar x^{r-1},\bar x^r)\oplus kz,
 \qquad z\m_A=0,\qquad r\ge2.
\]
Assume \(2T\subset C_0=W[w,x]\) and the image of \(C_0\) on
\(w=0\) is strictly smaller than the image of \(T\) there.
Then the ranks on \(w=0,2\) are \(r+1,r-1\).
For \(q\) the characteristic polynomial of \(x\) on \(w=2\),
\[
 T=C_0[xq(x)/2],\qquad
 \delta_\lambda(T\otimes_W\cO)=2\min\{1,\nu(\lambda(x))/e\}.
\]
At \(r=2\) every point has defect two.
\end{lemma*}

\begin{proof}
Put \(E=T\otimes_W\cO\), \(d=r-1\), \(b=\lambda(x)\) and
\(t_\lambda=\min\{e,\nu(b)\}\). Reduction modulo \(2T\)
gives \(\ell_W(T/C_0)=1\). We first locate this missing
dimension, then linearise an integral presentation.

\emph{Separating the signs.}
Denote the images of \(T,C_0\) on the sign \(w=i\) by
\(S_i,D_i\) respectively, for \(i=0,2\). Put
\(n_i=\operatorname{rank}_{W}S_i\).
The full order has rank \(2r\). It embeds in \(S_0\times S_2\) and projects onto each factor.
The common quotient, obtained from either factor by dividing out
elements supported on that sign, has dimension \(d\) over \(k\). Indeed \(T\) contains twice the
product by multiplication by \(w,2-w\). Every class in
\((S_0\times S_2)/T\) has a representative \((0,t')\). Sending
this representative to \((0,2t')\bmod 2T\) identifies the quotient
with \(uA\), since \((0,2t')\in2T\) exactly when \((0,t')\in T\)
and \(T\) projects onto \(S_2\). This gives \(d\) by the displayed special fibre.

On each sign \(D_i=W[x]\) is monogenic, with monic polynomial
reducing to \(X^{n_i}\). The trace order in the product consists
of pairs agreeing modulo \((2,X^{\min(n_0,n_2)})\). Indeed it
contains twice the product and reduces there to simultaneous
polynomials. Write \(a_i=\ell_W(S_i/D_i)\). Comparing indices gives
\[
 d+1=\min(n_0,n_2)+a_0+a_2,\qquad n_i\ge d .
\]
The strict inclusion says \(a_0\ge1\). Thus \(a_0=1,\ a_2=0\) and the smaller rank is \(d\).
The common quotient is already reached by simultaneous polynomials
because \(D_2=S_2\) on the second sign. On the first sign these
factor through \(D_0/2S_0\), of dimension \(n_0-1\). Consequently
\(n_0=d+2,\ n_2=d\).

\emph{The divided element.}
Write \(f,q\in W[X]\) for the sign polynomials at \(w=0,2\)
respectively. Set \(G=Xq\). Since \(x^{d+1}=0\) modulo two,
\[
                     y=G(x)/2\in T,\qquad wy=0 .
\]
Its first projection lies outside the monogenic trace image,
since \(G\) is monic of degree \(d+1<\deg f\). Thus adjoining
\(y\) exhausts the length-one extension. In the first sign image a basis is
\(1,x,\ldots,x^d,y\). In \(A\), the annihilator of \(u\) is
\((u)+\langle x^d,z\rangle\) by the assumed presentation.
In particular \(\bar y^2=0\) and \(\bar x\bar y\in uA\).

Choose \(a\in2W\) so \((X-a)G-f\) has degree at most \(d\).
Its coefficients are divisible by four. Indeed on the first sign
\((x-a)y\) vanishes modulo two and is represented by half that
polynomial in the basis just given. Write
\[
 f=(X-a)G-4L,\qquad
 Q=\frac{q(X)-q(a)}{X-a},\qquad H=q+aQ=\frac{G(X)-G(a)}{X-a}.
\]
The order \(T\) has generators \(w,x,y\) with relations
\[
\begin{gathered}
 w^2=2w,\quad wq=wy=0,\quad G=2y,\quad
 (x-a)y=(2-w)L,\\
 y^2=qL+(2-w)(a/2)QL+(G(a)/2)y .
\end{gathered}                                                    \tag{*}
\]
Polynomials here are evaluated at \(x\). The last identity follows
by substituting \(G=(X-a)H+G(a)\) in \(2y^2\) and cancelling two.
The span of the \(x^i\) for \(0\le i\le d\), the \(wx^i\)
for \(0\le i<d\), and \(y\)
is stable under \(x,w\) by the first line and then under \(y\)
by the second. Its \(2d+2\) generators are independent by rank,
so the presentation is complete. Reducing the last relation modulo \((2,w)\) gives
\(0=x^d L(0)\), so \(L(0)\) is even.

\emph{Lengths on the smaller sign.}
We may extend to a splitting DVR since both modules commute with
flat extension and normalised lengths are unchanged. Congruence
ideals are values of elements supported at the selected point.
For \(w=2,\ q(b)=0\), elements supported on that sign form
\(2\cO[X]/q\) there, by the common quotient of dimension \(d\).
Thus \(\ell\Psi_E=e+\nu(q'(b))\), since a single point in the
monogenic order is cut out by \(q/(X-b)\).

For \(\Phi_E\) linearise \((*)\) at \((w,x,y)=(2,b,0)\).
First work in the sublattice with generators
\(dw,dy,V=q'(b)\,dx\), of colength \(\nu(q'(b))\).
The first five equations give
\[
 2dw=2dy=2V=0,\qquad bV=0,\qquad b\,dy+L(b)\,dw=0 .
\]
The remaining row is
\(-L(b)V+(a/2)Q(b)L(b)\,dw-(G(a)/2)\,dy=0\).
It adds nothing. Indeed \(L(b)\in(2,b)\) kills \(V\),
\(G(a)/2\) is even, and \(Q(b)L(b)\) is even since
\(Q\equiv X^{d-1}\bmod2\) and \(b^d\in2\cO\).
The \(V\)-summand has length \(t_\lambda\). On the two other
generators the final row above has entries generating \((b)\) modulo two,
leaving length \(e+t_\lambda\). Thus the excess is \(2t_\lambda\).

\emph{Lengths on the larger sign.}
Now \(w=0,\ f(b)=0\). Write \(c=G(b)/2\) and \(t=t_\lambda\).
Both \(q(b)\) and \(c\) lie in \(2\cO\). For \(\nu(b)\ge e\)
this is immediate. Otherwise \(\nu(b-a)=\nu(b)\) and
\((b-a)c=2L(b)\) with \(L(b)\in(2,b)\) gives \(\nu(c)\ge e\).
Then \(bq(b)=2c\) gives \(\nu(q(b))>e\).
The linearised equations first give \(2dw=0\), and then
\[
 G'(b)\,dx-2dy=0,\qquad
 (c-2L'(b))\,dx+(b-a)\,dy+L(b)\,dw=0 .
\]
The last equation of \((*)\) is redundant also here. Twice its
left side minus twice its right side equals
\[
 H\big((x-a)y-(2-w)L\big)-y(G-2y)-wqL.
\]
After differentiation the coefficients \(H(b),c,q(b)L(b)\)
are even, so its row is an integral combination of the preceding
rows. The displayed two rows on \(dx,dy\) have determinant
\(f'(b)\). Hence \(\ell\Phi_E=e+\nu(f'(b))\).

In the first sign the lattice of elements supported there has
basis \(2,2x,\ldots,2x^{d-1},q,y\), by projection to the second
sign in the basis of \((*)\). Indeed the polynomial part of degree
at most \(d\) must vanish modulo \((2,q)\), and a remainder
divisible by two is cancelled on the smaller sign using \(w\).
For a polynomial \(P\) put
\(P_b=(P(X)-P(b))/(X-b)\). The single-point line is spanned by
\[
 \frac{f(X)}{X-b}=2y+(b-a)q+b(b-a)q_b-4L_b .
\]
The least valuation of its coordinates in this lattice is
\(2t-e\). If \(t<e\), the monic \(q_b\) of degree \(d-1\)
gives this value on \(2x^{d-1}\), with no cancellation from
\(4L_b\). If \(t=e\), all coordinates are divisible by two
and the \(y\)-coordinate is exactly two. Scaling the line to
its primitive vector gives
\(\ell\Psi_E=\nu(f'(b))-(2t-e)\). Again the excess is \(2t\).

Finally if \(r=2\), the polynomial \(q\) is linear, and
\(q(b)\in2\cO\) on both signs forces \(b\in2\cO\).
\end{proof}

\begingroup\renewcommand{\thetheorem}{B.2}
\begin{theorem}[Wiles defect and dyadic triviality]\label{th:wiles}
Under Theorem~\ref{th:primenormal}, at any eigenpoint
\(\lambda:\mathcal T\to\cO\), let
\[
 t_\lambda=\max\{j:\rho_\lambda|_{G_{\Q_2}}\equiv I\bmod\pi^j\}.
\]
Take any \(x\in C_0\) lifting a trace parameter as in that theorem.
Then
\[
 \boxed{\displaystyle
 \delta_\lambda(\mathcal T\otimes_{\Z_2}\cO)
   =\frac{2t_\lambda}{e}
   =2\min\{1,\nu(\lambda(x))/e\}.}
\]
The value is constant on a \(2\)-adic Galois orbit and equals
two throughout a block of depth two.

The Fricke signs \(-1,+1\) have ranks \(r+1,r-1\), respectively.
If \(q\) is the characteristic polynomial of \(x\) on the positive
sign, the integral order is
\[
  \mathcal T=\Z_2[1-U_N,x,xq(x)/2],\qquad
  C_0=\Z_2[1-U_N,x],\qquad [\mathcal T:C_0]=2 .
\]
\end{theorem}\endgroup

\begin{proof}
Put \(T=\mathcal T\) and \(w=1-U_N=1+W_N\).
Use the integral representation over \(C_0\) of
Section~\ref{sec:orders}, and the inertia element \(\tau\),
Frobenius \(F\) and unit root \(\alpha\) of Section~\ref{sec:ordinary}.
In particular \(\chi_{\rm cyc}(\tau)=-1\), \(\det F=1\) and
\(\Tr\rho(\tau)=0\). We have \(T=C_0[\alpha]\) since
\(T_2=\alpha+2/\alpha\) and the unit root lifts uniquely.
Writing \(\mathfrak n_0=\m_{C_0}\), the ordered identity gives
\[
 2(\alpha-1)=\Tr\big((\rho(\tau)+I)(F-I)\big)\in\mathfrak n_0^2.
\]
Both factors vanish residually. Since \(\alpha^2-(\Tr F)\alpha+1=0\),
we obtain \(2T\subset C_0\) and \(2T\subset 2C_0+\mathfrak n_0^2\).
Now \(C_0/2T=C\) has codimension one in \(T/2T\), so
\([T:C_0]=2\). The trace cotangent basis lifts by Nakayama to
\(\mathfrak n_0=(2,w,x)\) and \(C_0=\Z_2[w,x]\).

By Step~1 of the prime-level proof the entries of
\(\rho(\tau)-I\) span the trace cotangent space modulo two.
Their sum on the diagonal is \(-2\), so they generate
\(\mathfrak n_0\) itself. All dyadic differences \(\rho(g)-I\)
have entries in this ideal. Hence
\[
 t_\lambda=\nu(\lambda(\mathfrak n_0))=\min(e,\nu(b)),
 \qquad b=\lambda(x),
\]
since \(\lambda(w)\) is zero or two. This also proves independence
of the parameter and invariance under coefficient conjugation.

For the strict inclusion in the \hyperref[lem:signorder]{cyclic
trace order lemma}, take the two class forms on \(W_N=-1\)
in Step~2 of the prime proof. They need only \(P=1\), even at
\(r=2\). Odd traces act by scalars on their reductions but \(T_2\)
interchanges them, so \(T_2\) lies outside the trace image at
\(w=0\). Newness gives generic \'etaleness. The lemma gives the
sign ranks, divided generator and both defect formulas.
\end{proof}

\Needspace{14\baselineskip}
\paragraph{Two defects at \(2351\).}\label{par:wilesexample}
At \(r=3\) the defect already varies within one sign. In the
\hyperref[cor:primereadings]{field at \(2351\)} the cubic is
irreducible modulo three and the unit is nonsquare there. Its
level and \(T_3\) rows are zero and one, so \(x=T_3-1\) is a
parameter (Section~\ref{sec:selmer}). On rational plus cuspidal
symbols use Appendix~\ref{sec:realcheck} for each Fricke sign.
We list the characteristic coefficients of \(x\) modulo \(64\)
from the constant through the first odd term, and the positive
root valuations with \(v_2(2)=1\).
\[
\begin{array}{c|c|c|c|c}
 W_N&\dim&\text{coefficients}&v_2(b)&\delta_\lambda\\ \hline
 -1&129&0,20,26,42,51&\infty,1,1/2,1/2&2,2,1,1\\
 +1&67&22,40,7&1/2,1/2&1,1
\end{array}
\]
The first constant term vanishes exactly. The Newton polygons
give six roots reducing to zero, all accounted for by Theorem~\ref{th:primenormal}.
As a second check, \texttt{check\_wiles\_2351.py} gives
\((\ell\Phi_E/e,\ell\Psi_E/e)=(3,1)\) on the two linear factors
and \((7/2,5/2)\) on both quadratic factors. Subtract the value
at \(\lambda\) from each nonconstant basis element to obtain a
basis of \(J\). Products give \(J^2\). The discriminant of the
product of the lifted sign factors shows that the six \(x\)-values
are distinct. Thus multiplication \(m\) by \(x-b\) has kernel
\(\operatorname{Ann}_E J\) and \(\Psi_E\simeq m(E)/m(J)\).
The checker takes maximal minors in \(J\) for both images.

\subsection{Counting the three outcomes at a repeated root}
\phantomsection\label{par:raycounts}
Fix \(p,K,\eta\) as in Theorem~\ref{th:raised431}. Recall that
\(2\) splits completely, the class number is odd and the unit
has residues \(3,1,5\) in the given order. Keep \(p\) fixed
and vary the inert prime \(q\) satisfying the nonsquare test
at its degree-two factor. Normalise \(x\) and delete the unique
residue \(3\bmod4\) as in Section~\ref{ch:5}. The distribution is

\[
\begin{array}{c|c|c|c}
 \text{pair}&\dim A&\text{relative density}& Z^2\\ \hline
 1,5&16&1/2&0\\
 5,5&20&1/4&\notin\m_A^3\\
 1,1&\ge24&1/4&\notin\m_A^3
\end{array}
\]
The densities are natural densities among eligible primes,
which themselves have density \(1/4\) among primes.
They persist on fixing any odd class of \(q\bmod8\).
The last column uses \(Z=T_a+1\) for any prime
\(a\equiv3\bmod4\) inert in \(K\) with \((a/q)=1\).
One can fix \(a\) first and impose this last symbol condition
without changing the proportions.

Here \(\mathfrak r,\mathfrak s\) are the ramified and
simple factors of \(p\). We write \(\varepsilon_i,\gamma_i\)
for the bits of \(-1,5\) on dyadic units, \(\nu\) for the odd
nonsquare bit and \(n\) for the real sign bit.

\emph{Counting primes.}
Use the ray class group of \(K\) modulo
\(8\mathfrak r\mathfrak s\infty\), modulo squares.
By the ray sequence and odd class number this is the group
of six dyadic bits, two odd residue bits and one sign bit,
divided by the two unit rows. Raising an ideal to \(h\)
preserves its class here. Thus after normalisation the seven bits
\[
  \varepsilon_2,\ \varepsilon_3,\ \gamma_1,\ \gamma_2,\ \gamma_3,\
  \nu_{\mathfrak s},\ n
\]
are independent uniform coordinates on prime ideals by class
field theory and Chebotarev
\cite[Theorems 0.5, 0.8 and V, Theorem 1.7]{I.1-MilneCFT}
\cite[8.30--8.31]{I.1-MilneANT}.
On degree-one primes, inertness in the quadratic field is
precisely \(\nu_{\mathfrak s}+n=1\) by the norm at \(p\).
Each inert rational prime gives exactly one such prime,
and these rational primes have density \(1/2\).
This also makes the \(O(\sqrt X)\) higher-degree primes of
norm at most \(X\) negligible. Thus the half of the ray classes
cut out by this equation corresponds, up to density zero,
to half the rational primes. The second
condition is \(\varepsilon_2+\varepsilon_3=1\).
The resulting \(32\) of \(128\) classes therefore count rational
primes with no multiplicity. Fixing \(q\bmod8\) fixes \(n\)
and \(\sum\gamma_j\), leaving the two undeleted bits free.
For fixed \(a\) the additional character \((a/q)\) is
independent since \(K(\sqrt a)/K\) ramifies over \(a\), outside
the modulus. Such \(a\) exist by Chebotarev since the normal
closure has unique quadratic field \(\Q(\sqrt D)\ne\Q(i)\).
This proves all the counts.

\section{Balanced sign equations and the length-twelve block}\label{sec:balanced-signs}
The prime formula above uses odd class number. A single unramified
quadratic direction changes both the source of the lower bound and
the algebra one must recover. The key contribution comes from
reducing two weight-one forms in their joint order.
\subsection{The relation count with variable signs}
Assume odd squarefree \(N>4\), absolute irreducibility over the
finite trace field \(k\) of characteristic two, determinant one
residually, trivial restriction at two, transvection inertia at
every prime of \(N\), prime-to-two conductor \(N\) and occurrence
in ordinary weight two at \(\Gamma_0(N)\). For the strict problem
over \(W=W(k)\) use cyclotomic determinant, ramification confined
to \(2N\infty\), trace two on level inertia, finite flatness and
the two ordinary equations with variable unramified quotient
unit \(\alpha\). Write \(A=\mathcal T/2\) for the full block.

Let \(H=\rho(\tau)-I,\ J=\rho(F)-\alpha I\), for the reciprocity
arguments \(-1,2\), with respective traces \(-2,\alpha^{-1}-\alpha\).
Here \(\mathcal R\) is the marked universal ring. We first count
its relations, allowing scalar complex conjugation.
\begin{theorem}[The missing tame equation]\label{th:signbalance}
There is a presentation of \(\mathcal R/2\) by at most \(d\) equations
over the framed dyadic ring modulo two with additional formal variables,
of dimension \(d\). For dihedral image the apparent excess of one
in the unrestricted count disappears. With all tame signs variable,
one of their squares is redundant in the conormal space of the
global presentation, with the real condition already imposed.
If the special fibre is finite the equations
are parameters and its type is three. Neither finiteness nor detection
of the three classes in \(A\) is part of this count.
\end{theorem}

\paragraph{The dyadic input in characteristic two.} Put \(t=\alpha-1\).
Let \(D_0\) be the quotient in this characteristic by the six
\(2\times2\) minors of \([H\ J]\), with the prescribed traces.
The entries of \(H,J\) and \(t\) detect every framed tangent by the binary finite flat
test in Section~\ref{ch:3}. Thus \(D_0\) surjects onto the local ring. The four
parameters \(t,H_{12},J_{21},H_{21}-J_{12}\) reduce it to
\(k[a,b,c]/(a,b,c)^2\), as is seen by taking the minors. Map to the
conjugates by a lower unitriangular shear of slope \(s\) of
\[
 H=\begin{pmatrix}0&U\\0&0\end{pmatrix},\qquad
 J=\begin{pmatrix}\alpha^{-1}-\alpha&v\\0&0\end{pmatrix}.
\]
This is injective. In initial degree in \(t,U,v\) the parameters
become \(t,U,y=vs^2,w=Us^2+v\). The spanning elements
\(1,H_{11},H_{21},J_{11}\) become \(1,Us,Us^2,vs\), independent
over the parameter field since \(y=Us^4+ws^2\) has degree four in
the transcendental \(s\) over \(k(t,U,w)\). This proves freeness
and type three.

These conjugates actually occur on every Artinian truncation of the
target. Prescribe Frobenius \(F=\alpha I+J\) before the shear and take
an unramified extension of degree \(n\), a power of two killing \(F\).
The unit Kummer characters there, restricted to inertia, form the
regular binary module of the cyclic group of order \(n\). Indeed
residue units have odd order, and \(1+2x\mapsto\bar x\) gives the
residue field with its normal basis. The kernel \(1+4\mathcal O\)
gives just the unramified line modulo squares by the equation
\(y^2+y=x\) for a square root of \(1+4x\). Evaluation at the chosen
\(\tau\) over \(-1\) generates the dual regular module. It is
nonzero on the invariant line since \((-1,-1)_2=-1\), and the
cyclic binary group algebra is local with one-dimensional socle.
Map the dual module equivariantly to the additive coefficient ring,
sending this generator to \(U\), with Frobenius acting by
\(\alpha^{-2}\). This defines the upper inertia entry and extends
using the fixed Frobenius lift, since the unramified quotient is
procyclic free on that lift and the conjugation rule is exactly
\(\alpha^{-2}\). The binary finite flat test applies after the
unramified extension. The two triangular characters give the ordered
equations. Shearing back proves that the local surjection has zero
kernel. Only this special-fibre assertion is needed below.

\paragraph{Presenting the global problem.} Write \(S=\{2,\infty\}\cup\{p\mid N\}\),
\(s=\omega(N)\), \(M=\operatorname{ad}^0\bar\rho\),
\(\eta=\dim H^0(\mathbb Q,M^\vee(1))\), and let \(g\) be the kernel
dimension of restriction on \(Z^1(M)\) from \(G_{\mathbb Q,S}\)
to the local groups, using one global frame. Start with \(D_0\)
and the following formal variables.

\begin{itemize}
\item At each tame prime take four. With the second basis vector fixed,
  two specify the first vector \(P_p y\) where \(P_p=\rho(\tau_p)-I\).
  In that basis \(P_p=E_{12}\). Two more give the upper entry and
  lower diagonal entry \(U_p\) of Frobenius, whose first diagonal
  entry is \(U_p^{-1}\). Defer \(r_p=U_p^2-1=0\).
\item At infinity use two coordinates when conjugation is a transvection
  by taking \(y,cy\) as basis. When scalar, use three coordinates
  for a determinant-one matrix near \(I\) and impose trace zero,
  one equation by Cayley--Hamilton. Write \(z=0,1\) respectively.
\item Add \(g\) variables dual to the relative tangent. This suffices
  by tangent surjectivity on coordinate rings. A tangent invisible
  at every place has zero mark variation, and conversely every
  global cocycle restricting to zero is allowed with fixed mark.

\end{itemize}
The power series extension has dimension \(d=4+4s+2+z+g\).
First impose the real equation if present. Let \(L\) be the remaining
kernel for the globally framed problem and \(\mathfrak n\) the
ambient maximal ideal. Push the small kernel \(L/\mathfrak nL\)
out by any linear functional, truncating by a sufficiently high
power of \(\mathfrak n\) first. Artin--Rees preserves that kernel.

\paragraph{Why the signs save \(\eta\) equations.} In each such extension
lift the global matrices set-theoretically with determinant one.
The multiplication defect represents a class in \(H^2(G_{\mathbb Q,S},M)\).
At infinity and two the prescribed matrices are representations,
so both restrictions vanish. At a tame prime the prescribed lifts
have a single defect on the tame relation
\(F_p\tau_p F_p^{-1}\tau_p^{-p}\), namely \(r_p E_{12}\)
in the small kernel since \(U_p^{-2}-1=r_p\) there. Pair with a
global invariant \([B]\) in \(M^\vee(1)=\operatorname{End}(k^2)/kI\)
and write \(gBg^{-1}-B=d_g I\) in the residual action.
The local invariant is \(r_p B_{21}=r_p d_{\tau_p}\) in this basis.
Indeed the scalar pushout splits precisely when the relator vanishes
on lifts. Central changes in the lifts have zero effect since
\(1-p\) is even. This computes the binary local invariant by the
tame presentation, then by extension of scalars over \(k\)
(the omitted inertia has odd order on finite quotients).

Global reciprocity gives
\[
                   \sum_{p\mid N}d_{\tau_p}\,r_p=0
                       \quad\text{in } L/\mathfrak n L .
\]
The map from invariant classes to these coefficient rows is injective.
The additive character \(d\) is trivial at two. If its tame readings
vanish, it is unramified at every finite prime, hence zero over
\(\mathbb Q\). Absolute irreducibility then makes \(B\) scalar.
Thus the tame squares cost at most \(s-\eta\). In the dihedral
basis the odd rotations force a diagonal representative and every
reflection gives the same bit, so the sum of all squares vanishes
in this conormal space. This does not discard a local sign condition
on a separately prescribed local lift.

\paragraph{Remaining relations.} On functionals killing the tame squares
the global defect lies in the kernel of restriction on \(H^2\).
When this vanishes, correct globally. The remaining discrepancies
with the prescribed local matrices lie in the cokernel on \(Z^1\).
Both tests are linear on the successive kernels, by taking the
defects with values in the small kernel before pushout. No nonzero
functional passes both. A compatible global lift would factor through
the framed quotient, with only changes of the \(g\) relative coordinates
by small entries. These cannot change the evaluated relations since
relative minimality excludes linear terms in those coordinates.

The sum of the two test dimensions is at most
\(g+3(|S|-1)+\eta\). Indeed restriction in \(H^2\) has cokernel
of dimension at most \(\eta\), \(\dim Z^1=3-h^0+h^1\), and the
global truncated Euler characteristic \(h^0_\infty-3\) equals the
sum of the local ones \(-3,0,\ldots,0,h^0_\infty\).
Use Milne, Arithmetic Duality Theorems, I.2.8, I.4.10 and I.5.1~\cite{I.1-MilneADT}
and periodicity at the real place. Passing from one global frame
to a strict slice costs three equations by absolute irreducibility.
The total is at most
\[
 z+(s-\eta)+g+3(|S|-1)+\eta+3=d .
\]
In the finite case the parameter sequence is regular by the
Cohen--Macaulay calculation above. In particular a finite special
fibre has exactly three socle classes to test, regardless of the
dimension of the unramified tangent space.

\subsection{A joint weight-one quotient}

Let \(p\equiv7\bmod8\) be prime and \(K\) cubic of discriminant
\(-p\), split completely at two. Use its \(S_3\) system with
\(k=\mathbb F_2\). Put \(h=\dim_k\operatorname{Cl}(K)/2>0\),
\(L=h(h+1)/2\), \(u=U_p-1\), \(t=T_2-1\). Let \(C\subset A\)
be the image of the good odd trace algebra and \(\mathfrak n\)
its radical. In particular we take the image inside the full
reduction, without assuming the odd order saturated.

\begin{theorem}[Products from paired weight-one forms]\label{th:pairedforms}
There are \(h\) good odd traces \(V_i\) of residual transpositions
such that the \(1+h+L\) elements
\[
             1,\qquad V_i,\qquad V_iV_j\quad(i\le j)
\]
and their multiples by \(t\) are independent in \(A\). The \(tV_iV_j\)
are independent even modulo \(\mathfrak m_A^4\).
For a dyadic Frobenius matrix \(F\) as in Section~\ref{ch:3}, multiplication
by \(F-I\) injects the span of the \(V_iV_j\) into
\(M_2(\mathfrak n^3)\). In particular
\[
     \dim\mathfrak n^3\ge\lceil L/4\rceil,\qquad
     \dim A\ge\max\{2(1+h+L)+\lceil L/4\rceil,\ 4(h+L)-2\}.
\]
\end{theorem}

\paragraph{Keeping one more coefficient.} For each nonzero binary class
character \(\lambda\) take the octahedral weight-one form \(f_\lambda\)
of Theorem~\ref{th:oct} and the dihedral weight-one form \(g\) for the same
residual system. For the former the three conjugate square roots of
the class character give an \(S_4\)-extension with quartic
discriminant \(-p\). The inertia and real permutations are
transpositions. The complex lift of conductor \(p\) and its form
use Bhargava--Ghate, Theorems 8.2(c1) and 2.1~\cite{I.1-BG}
(Serre and Langlands--Tunnell). Both determinants are \(\chi_{-p}\).
Take their Fourier expansions \emph{together} in
\[
 B=\{(a,b+c\pi)\in\mathbb Z_2\times\mathbb Z_2[\pi]:
                    a\equiv b\bmod2\},\qquad \pi^2=-2 .
\]
For projective orders \(1,2,3,4\) the octahedral traces are
\(\pm2,0,\pm1,\pm\pi\), respectively. The dihedral traces on
the corresponding \(S_3\) elements are \(2,0,-1,0\), except
that a double transposition projects to the identity.
At \(p\) Frobenius commutes with the linear inertia involution
and is diagonal in its eigenbasis. The projective decomposition
group is cyclic, lying in a torus, and the centralizer of the
transposition in \(S_4\) has exponent two. After adjustment by
inertia Frobenius is scalar of determinant one. Thus both invariant
line values are signs. This also follows for the dihedral form by
the same argument. The Euler recursions give all coefficients in \(B\).

A four-cycle gives \((0,\pm\pi)\). Hence good odd traces generate
\(B\) by Chebotarev, with basis \(1,v=(0,\pi),v^2=(0,-2)\).
In particular \(D=B/2B=k[v]/v^3\). Reducing the two orders
separately would kill \(v^2\).

Multiply the pair by the principal norm theta series, congruent
to one modulo two. This gives a weight-two form over \(B\).
Indeed the three coordinate expansions are integral by the preceding
calculation and lie in the weight-two space over \(\mathbb Q_2\)
by coefficient descent. Use the Fourier lattice in each coordinate.
Write \(G\) for the reduction. Odd good operators act by the paired
traces. The weight-one recursion gives
\[
       T_2G=a_2G+G(q^2),\qquad T_2G(q^2)=G,\qquad
       a_2=(2,a_2(f_\lambda))\bmod 2B\in(v^2).
\]
Here the octahedral Frobenius projects to the identity in \(S_3\).
The pair is free over \(D\) by its first two coefficients and
belongs to the indicated block by its residual operators. Thus
there is a quotient
\[
             A\twoheadrightarrow
       D[t]/(t^2+(1+t)a_2)
\]
of length six, free over \(D\) on \(1,t\). Its fourth radical
power is zero. In this quotient \(u\in(v^2)\) by the sign calculation.
Also \(H=\rho(\tau)-I\) goes to zero. Indeed for every global \(g'\)
the paired traces at \(\tau g'\) and \(g'\) agree by unramifiedness
at two. Chebotarev transfers the identities to the traces over
\(C\), after projection to \(D\), and four residual basis matrices
give a perfect trace pairing. In particular no representation
over a product of reduced residue fields is being substituted for
the paired order.

For a good transposition the coefficient of \(v\) is \(\lambda\)
on the degree-two prime of \(K\), by squaring Frobenius on the
two exchanged roots. In fact the trace equals this bit times \(v\).
Choose primes giving a basis of class readings. They span since
every nonzero character detects a four-cycle. The functions
\(\lambda_i\lambda_j\) with \(i\le j\) are independent on the nonzero
binary vectors by testing singletons and pairs. The product of
the length-six quotients now proves the asserted independence.
In this product the image of \(uA\) has dimension at most two,
spanned by the single tuple \(u\) and \(tu\). Thus
\(\dim A/uA\ge 2(h+L)\). The Fricke quotient formula of Section~\ref{ch:2}
gives \(\dim A=2\dim A/uA-2\), since the imaginary quadratic class
number is odd by genus theory.

\paragraph{A product invisible on the pairs.} Let \(b\in C\) project
nontrivially to some \(D\). If \(b(F-I)=0\), lift to the full
integral order, writing \(\widetilde b(\widetilde F-I)=2Q\).
Put \(P=\rho(\tau)+I\) integrally. We have
\(\operatorname{Tr}P=2\) and \(P\widetilde F=\alpha P\) by the
ordered equation, since \(\chi_{\rm cyc}(\tau)=-1\).
Multiply by \(P\), take traces and cancel two in the torsion-free
order. Reduction gives
\[
                       bt=\operatorname{Tr}(HQ).
\]
The right side vanishes on the pair, while \(bt\ne0\) there.
The argument also works for \(F_*=F\rho(\tau)\), since
\(P\rho(\tau)=P\). The matrix entries of \(F-I\) belong to
\(\mathfrak n\) by trace descent, so taking \(b\) in the indicated
product span proves the injection. Finally \(\mathfrak n^3\)
vanishes on all pairs and adds its entire dimension to the first
lower bound.

\subsection{A minimal comparison with one unramified plane direction}

To compare lengths, we need both Galois equations and classes on forms. The sign count
bounds the number of equations. The paired forms detect a cubic
class which the sign count alone cannot see. We now get all three
classes without a modular-symbol lower bound.

\begin{theorem}[A length-twelve comparison with even class number]\label{th:twelve}
Keep the prime cubic hypotheses above. Assume the ordinary \(2\)-class
group of \(K\) is \(C_2\). Use a basis \(-1,a,\eta\) of classes of
even finite valuation, with \((a)=\mathfrak b^2\) for the nonzero
class in \(\operatorname{Cl}(K)[2]\) and \(\eta\) a unit. Require
the following rows in a common ordering of dyadic places. The first
two columns are the three binary Hilbert symbols against \(-1,2\),
and the last reads the nonsquare unit bit at the ramified prime
over \(p\).
\[
 \begin{array}{c|cc|c}
       &\varepsilon&\gamma&u\\ \hline
 -1    &111&000&1\\
 a     &000&101&0\\
 \eta  &001&\sigma\sigma0&0
 \end{array}
 \qquad \sigma\in\{0,1\}.
\]
Thus the unit residues are \(117\) or \(557\).
Then \(\mathcal R\xrightarrow{\sim}\mathcal T\) integrally.
The full special fibre has length twelve, embedding dimension four,
type three and presentation
\[
 A\simeq k[U,V,X,T]/(U^2,UV,UT,XV,XT,T^2+V^2+TV^2,X^3+V^3).
\]
The associated graded presentation drops just \(TV^2\) from the
quadratic equation. In degree one \(U=u\), \(V,X\) are the trace
coordinates dual to \(a,\eta\) and \(T=t+\sigma(X+u)\). The socle
has basis \(UX^2,V^3,TV^2\) with \(V^3=X^3\ne0\).
The filtered correction cannot be removed by any coordinate change.
\end{theorem}

\paragraph{First, the upper bound in the universal ring.} Write
\(R_2=\mathcal R/2\), with maximal ideal \(\mathfrak m\).
Use the row injection of Section~\ref{ch:3} on the universal tangent.
Conjugation permutes the three nonzero square-zero binary matrices,
so Shapiro gives a Kummer class on \(K\). The extra basis change
by a diagonal matrix unit removes the discriminant class, hence
the possible odd valuation at the simple prime over \(p\).
The trace condition removes ramification at the other prime,
and finite flatness gives even dyadic valuations. The only other
coordinate is the unit mark. Good traces detect the representation
by the four-matrix pairing. Accordingly \(u,V,X,t\) span the
cotangent even if some directions are missing. We take \(V,X\)
in good trace shifts. In the paired quotient \(V=v\bmod v^2\)
and \(X=u=0\bmod v^2\), since the paired first variation is
the class of \(a\). Indeed \(a\) is unramified at finite places,
its signed square norm is positive by the dyadic bits, and its
half ideal prevents it from being square.

Match places \(1,2,3\) to \(n_3,n_2,n_1\) of Section~\ref{ch:3}. Put
\(E=E_{12},\ G=I+E_{21}\). To first order
\[
 H=uI+XE,\qquad F-I=VG+\sigma X(I+E).
\]
Replace \(F\) by \(F_*=F\rho(\tau)^\sigma\).
Its first variation is \(VG+\sigma(X+u)I\). It has unchanged
ordinary trace by the local trace identity modulo two. The ordered equation
\(H(F_*-\alpha I)=0\) gives the four mixed quadrics since
\(I,E,G,EG\) are independent. The determinant of \(H\) and
\(\det(F_*-I)=t^2/(1+t)\) give the two remaining quadrics.

\paragraph{Two obstructions in the same cubic equation.} Work modulo
\(\mathfrak m^4\). We give the cochain calculation to specify
where the argument differs from the case of a cyclic quartic class quotient.
On the copy of \(G_K\)
fixing \(E\) normalise inertia at the simple prime to \(I+E\).
Write \(s=\chi_{-p}\), \(A_g=\rho(g)_{11}, B_g=\rho(g)_{12}\),
\(Z_g=\rho(g)_{21}/A_g\) and, to first order,
\[
 \rho(g)=\left(I+\begin{pmatrix}d_g&p_g\\c_g&d_g\end{pmatrix}\right)
                 (I+s_gE).
\]
The fixed permutation coordinate and the sum of the other two give
\[
 d_g+p_g=\chi_{-1}(g)u+\chi_a(g)V+\chi_\eta(g)X,\qquad
 c_g=\chi_a(g)V+\chi_{-\eta}(g)X.
\]
Use the norm characters for the total sum and the normalised
inertia to remove the ambiguity by \(s\). Also
\(d_g+\chi_{-1}(g)u\in\langle X,V\rangle\) to first order.
Indeed if both vanish only a scalar twist and a pure mark remain,
and a conjugation preserving \(I+E\) centralises \(\bar\rho(G_K)\).

The determinant gives \(Z_{gh}=Z_g+Z_h/(A_g^2+A_gB_gZ_h)\).
Expanding gives
\[
 \partial Z(g,h)=s_g Z_h^2+d_g^2 c_h+p_g c_h^2+s_g c_h^3.
\]
As \(\partial d(g,h)=s_gc_h\) to first order, adding \((A-1)^2\)
removes the first term. Adding \((X^2+V^2)d\) removes the last.
Using \(XV=uV=u^2=0\) in degree two yields
\[
 \partial\big(Z+(A-1)^2+(X^2+V^2)d\big)
 =(\chi_a\smile\chi_a)V^3+
   (\chi_\eta\smile\chi_{-\eta})X^3.                         \tag{BS}
\]
Indeed \(d_g^2c_h=(d_g+\chi_{-1}(g)u)c_h^2\). The computation
uses no lower bound for any graded piece.

If the cubes differed, a binary functional on \(\mathfrak m/\mathfrak m^4\)
would read one on just one of them. Applying it to (BS) gives a
primitive \(z\) for that single cup product. It vanishes on all odd
inertia. At the simple prime this follows from the chosen basis,
at the ramified prime from the square of the tame generator and
elsewhere from unramifiedness. At two, after unramified extension
killing the unit class \(5\), the cup cochains vanish and \(z\)
is a character factoring through the finite matrix image. It is
therefore a unit character by the finite flat test. Both possibilities
are impossible.

\begin{itemize}
\item For the \(V^3\) reading, \(\chi_a+2z\) is a cyclic quartic
  character lifting \(\chi_a\), unramified away from two and
  infinity. Locally at two subtract an unramified quartic lift
  of the low bit. The remaining even character divided by two
  is a unit character, as can be checked after further unramified
  extension killing the lift. Valuation parity is unchanged there.
  Hence the quartic character kills \(1+4\mathbb Z_2\) at each
  dyadic place by the quadratic Hilbert formula. Change \(a\)
  by a square to make \(\mathfrak b\) prime to two. Then \(a\)
  is positive at the real place and \(1\bmod4\) at two.
  Reciprocity makes the value on \((a)\) zero. It also equals twice the value on
  \(\mathfrak b\), hence two modulo four,
  since the unique nonzero ordinary quadratic character detects
  the order-two class. This is the step that would fail for a
  cyclic class group of order divisible by four.
\item For the \(X^3\) reading construct the primitive directly
  for both rows. Let \(w^4=\eta,\ l^2=-\eta\). Read the sign of
  \(g(w)\) relative to \(w\) or \(l/w\) according as \(g\)
  fixes \(w^2\) or not. Add the pointwise product
  \(\chi_\eta\chi_{-\eta}\) to put the cup in the stated order.
  This primitive is unramified on odd inertia. At the first two
  dyadic places \(\eta\) becomes square after unramified extension,
  so one reads a square root of the unit \(w^2\). At the third,
  \(-\eta\) is square and \((w+l/w)^2=2l\) gives odd parity.
  This calculation after unramified extension covers \(557\)
  even though the original cup need not vanish as a local cochain.
  Any other primitive differs by a global quadratic character.
  Its parity divisor would have to be the third dyadic prime
  modulo two. That prime is nonzero in \(\operatorname{Cl}(K)/2\)
  by the reading of \(a\), a contradiction.

\end{itemize}
Thus \(X^3=V^3\) in degree three. Multiplication by any generator
kills this common value, using either expression. The quadrics
now give \(\mathfrak m^4=0\) by Nakayama, with successive spanning
sets of sizes \(1,4,4,3\). In degrees two and three these are
\[
          uX,\ X^2,\ V^2,\ TV
       \qquad\text{and}\qquad uX^2,\ V^3,\ TV^2 .
\]

\paragraph{The lower bound on forms.} In the paired quotient \(V^2=v^2\)
and \(TV^2=tv^2\ne0\). The integral trace argument with \(b=V^2\)
gives \(V^2(F_*-I)\ne0\) in the full block. Its first-order matrix
factor and the mixed quadrics give \(V^2(F_*-I)=V^3G\) exactly
since the fourth power vanishes. Hence \(V^3=X^3\ne0\).
It dies on the pair, proving independence from \(TV^2\).

In the graded block, \(X^2,V^2,TV\) are independent by multiplying
first by \(V\), then by \(X\). Likewise \(X,V,T\) are independent.
If \(u\) lay in their span in degree one, multiplication by \(V\)
would leave just a multiple of \(X\), hence zero by \(u^2=0\).
Then \(u\in\mathfrak m_A^2\), so the third layer has dimension two,
and \(uA\) has dimension at most three. Fricke would give length
at most eight, against at least nine. Thus the embedding dimension
is four. If \(uX\) were dependent in degree two, multiplying by
\(V\) would give \(uX=cX^2\). Multiplying by \(u\) and by \(X\)
gives \(uX^2=0\) and \(c=0\). Then \(u\mathfrak m_A\) lies in
the two-dimensional third layer, again impossible. Thus the length
is at least eleven, even by Fricke and at most twelve. Equality
forces the asserted graded presentation. Direct multiplication
shows the socle is precisely the third layer.

The surjection is an isomorphism modulo two. For its integral
kernel \(I\) we have \(I\subset2\mathcal R\) and
\(I\cap2\mathcal R=2I\) by torsion-freeness of \(\mathcal T\),
so \(I=0\). One can also identify the parameter test explicitly.
The two matrices and mark see all four linear coordinates, so
\(D_0\to R_2\) is onto. Take three kernel equations eliminating
the three independent linear redundancies in the seven coordinates.
After this elimination the six minors give precisely the six
quadrics above to initial order (changing Frobenius by inertia
adds a multiple of \(H\) to \(J\) to first order).
Take a fourth kernel equation lifting the cubic initial relation
proved in (BS). Such a lift exists by the graded relation. In fact
the fourth power vanishes upstairs, so one can take the sum of
the cubes of any two lifts of \(X,V\). The resulting quotient has length at most twelve
and maps onto \(A\). Thus these are parameters. Modulo them the
three-dimensional socle is precisely the displayed top layer.

\paragraph{Recovering the filtered relation.} Inside the full special fibre
take the following specific lifts of the degree-one coordinates.
Write \(s=\operatorname{Tr}F_*\) and
\[
 H=\begin{pmatrix}U&X\\ c&U\end{pmatrix},\qquad
 J_*=F_*-\alpha I=\begin{pmatrix}d&b\\ V&d+s\end{pmatrix}.
\]
Thus \(U=u\bmod\mathfrak m_A^2\), \(d=V+T\bmod\mathfrak m_A^2\),
\(c,b\in\mathfrak m_A^2\), and the quadratic part of \(s\) is
\(V^2+\sigma X^2\). The pair sees \(V^2,TV\) independently in
degree two and kills \(UX,X^2\) there. Indeed its associated graded
has relations \(v^3=0,\ t^2=v^2\), since the paired first
variation \(Gv\) has determinant \(v^2\). As \(H\) vanishes on the
pair, \(c\) is a combination of \(UX,X^2\) modulo the third power.
But \(Xc=U^2=0\) by the determinant and the exact sign square,
and \(UX^2,X^3\) are independent. Hence \(c\in\mathfrak m_A^3\).

The decisive entry is \(b\). On the pair it equals \(v^2\).
To see this before reduction use the joint Artin representation
over \(B\) by the four-matrix lemma. Stable lattices have the
same absolutely irreducible reduction by their traces. Reduction
to \(D\) agrees up to strict conjugation with the projection
of the odd trace representation by the same lemma. Lift the
change of basis to \(B\). The dihedral Frobenius is \(I\) and
the octahedral one is projectively nontrivial since \(Gv\)
is nonscalar. It projects to the identity in \(S_3\), so is
projectively an involution, with trace zero and determinant one.
Write its first diagonal, upper and lower entries as
\[
            A_0+A_1\pi,\qquad B_0+B_1\pi,\qquad C_0+C_1\pi.
\]
The joint order and the linear coefficient \(G\) make \(A_0,A_1,C_1\)
odd and \(B_0,B_1,C_0\) even. The coefficient of \(\pi\) in
the determinant identity gives
\[
               B_0C_1+B_1C_0=-2A_0 A_1.
\]
Consequently \(B_0\equiv2\bmod4\). The upper entry of the pair
reduces to \(v^2\) as claimed. This uses the integral order only
for the two weight-one forms.

It follows that \(b=V^2+\beta X^2+\gamma UX\bmod\mathfrak m_A^3\).
In particular \(bV=V^3\). The equations \(HJ_*=0,\det J_*=0\)
now give
\[
 UV=U(d+s)=0,\quad XV=Us=\sigma UX^2,\quad
 X(d+s)=Ub=\beta UX^2,\quad d^2=ds+bV=TV^2 .
\]
In the last equality \(ds=(V+T)(V^2+\sigma X^2)=V^3+TV^2\).
Put \(V'=V+\sigma UX,\ T'=d+s+V'+\beta UX\).
Then \(UV'=UT'=XV'=XT'=0\),
\((T')^2+(V')^2=T'(V')^2\) and \(X^3=(V')^3\).
These relations span a quotient of length at most twelve by
reduction of monomials, giving the full presentation on dropping
primes. The change from \(u\) to \(U\) preserves the linear class
of the tame sign. It need not preserve its higher coefficients.

Even an unmarked isomorphism cannot remove the correction. Since
\(\mathfrak m_A^4=0\), squaring is well-defined from
\(\mathfrak m_A/\mathfrak m_A^2\) to \(A\). Its kernel has dimension
one, whereas in the graded algebra it has dimension two. Indeed
the extra kernel vector \(T+V\) of the graded square has actual
square \(TV^2\ne0\).

\paragraph{Inputs to the comparison.} The proof uses the construction of the
surjection in Theorem~\ref{th:comparison}
only. Representability uses strict equivalence and closure under
subquotients. On forms, the good and tame formulas are
Darmon--Diamond--Taylor, Theorem 3.1(a,b,e)~\cite{I.1-DDT}.
Part (f) excludes the prime two. Instead use the ordinary
multiplicative and étale pieces of the good reduction Jacobian
(\href{https://arxiv.org/pdf/math/0612318}{Wiese, Theorem 2.1(a)})
and Eichler--Shimura on the étale quotient, as in the
ordinary lattice argument.
The integral identities follow by injection into the product
of the classical factors. Commensurability with the Tate lattice
and closure and quotient in finite flat torsion give finite
flatness on every Artin quotient. The weight-one forms use the
class theta series and the complex octahedral theorem above.
For localisation and the even length identity use the dihedral
\hyperref[th:frickequot]{Fricke quotient} with
\(|P|=1\) and \(\psi\) of order three. This uses the fixed-point
torsor, the Hecke action on residues, the weight-one doubling
criterion \href{https://arxiv.org/pdf/1102.2302}{Wiese, Lemma 2.5(b)}
and coefficient duality. No characteristic-zero modularity
lifting, patched finiteness, adjoint Selmer vanishing, or prior
integral comparison enters.

\paragraph{Field certificates.} The checker \texttt{check\_minimal\_cubic\_twelve.py}
uses Python 3 and PARI/GP with unconditional class-group and
unit certification. It squares a class generator and adjusts a
generator of the principal ideal by units. It checks the three
joint rows, the class of each dyadic prime and the graded and filtered
monomial counts and square ranks independently of Hecke data.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
\(\sigma\) & \(p\) & Defining polynomial\\
\midrule
0 & 4799 & \(y^3-y^2+4y+52\)\\
1 & 5591 & \(y^3-7y-58\)\\
1 & 6967 & \(y^3+19y-4\)\\
1 & 7351 & \(y^3+y-66\)\\
1 & 10079 & \(y^3+11y-36\)\\
1 & 36791 & \(y^3-13y-76\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{verbatim}
python3 replay/check_minimal_cubic_twelve.py
\end{verbatim}

These are six instances of the criterion. Infinitude of the primes
satisfying the rows is open here. At higher class rank the paired
quotients see all the binary quadratic products in the unramified
directions. The count alone gives no uniform control of the next
obstructions or of the image of the entire socle.

\appendix
\section{The integral input at 431}

\phantomsection\label{par:manincert}
The default run of \texttt{check\_manin\_431.py} uses the lower
space. Here are details for reproducing the integral tests.
The operators \(T_1,\ldots,T_{72}\) span the order over \(\Z_2\).
Indeed their duals are Fourier coefficients. A nonzero
differential on the smooth reduction of the genus-\(36\) curve
cannot have order at least \(72\) at infinity, since its divisor
has degree \(70\). Use \cite[Lemma 5.4]{I.1-CesManin}, base change
for differentials and Nakayama.

In the rational PARI basis the column \(v=(1,\ldots,36)^{\rm tr}\)
is cyclic for \(T_3\), verified by the power matrix. Hence
\(S\mapsto Sv\) is injective on its commutant. Take a column
Hermite basis of the \(72\) images after clearing a common
denominator. For \(p\) the characteristic polynomial and
\(a=1,3\), evaluate \(p_a(X)=p(X)/(X-a)\). The coordinates of
\(p_a(T_3)v/p_a(a)\) in the unscaled lattice give the two
denominator exponents.

For the full coefficient order, express the \(72\) operators
as polynomials in \(T_3\) using the same cyclic vector. Reduce
them modulo the irreducible degree-\(24\) factor. The column
lattice of the remainders in the power basis has determinant
valuation \(-9\). A \(2\)-maximal basis computed by
\texttt{nfbasis} at \(2\) has determinant valuation \(-11\)
in the same coordinates. Thus the index at \(2\) is \(2^2\).

Finally the degree-\(24\) factor has a unique monic quadratic
Hensel factor reducing to \((X-1)^2\). Modulo \(256\) it is
\(X^2+34X+129\), checked by division. Its discriminant has
valuation seven. Express \(8T_n\), \(1\le n\le72\), in the power
basis of \(T_3\) by the same cyclic vector. All coefficients
are \(2\)-integral, all remainders modulo the quadratic vanish
modulo \(8\), and the remainder for \(8T_2\) is \(8X\) modulo
\(16\). This proves the claimed description of \(O\). Its index
in its normalisation is four, since the quadratic field is
generated by a square root of twice a unit and has discriminant
valuation three. The Lie lattice above moves exactly one step
towards that normalisation.

\section{Modular-symbol checks and integral data}\label{app:symbols}

We check the products at \(4481,11321\), the depths at
\(2351,5791\) and the prediction at \(59471\).
\small
\subsection{Replaying the modular operators}

\paragraph{Relative homology and the dimension bound.}\label{par:manin}
Several checks use the same integral calculation at primes
\(N\equiv11\bmod12\).
Use Manin symbols indexed by bottom rows in \(\mathbf P^1(\F_N)\)
as in \cite[Theorem 3.13]{I.1-Stein}. The order-two and order-three
permutations are
\[
 (c,d)\mapsto(d,-c),\qquad(c,d)\mapsto(d,-c-d).
\]
The second cycles the edges of the triangle with vertices
\(0,1,\infty\). Neither permutation has fixed points since
\(N\equiv11\bmod12\). After orienting each paired edge, the
triangle relations form a signed incidence matrix with one
column for each edge and one row for each triangle. A spanning
tree eliminates all but one of the triangle equations, the last
being redundant. Thus there is no torsion to remove. The
relative dimension is \((N+1)/6+1\).

For the free edges \([s:1]\) use paths \(\{0,1/s\}\).
Apply the \(p+1\) maps \(z\mapsto pz,(z+a)/p\) for \(0\le a<p\)
and reduce by continued fractions. Fricke sends this path to
\(\{\infty,-s/N\}\) and complex conjugation replaces \(s\) by
\(-s\). Take simultaneous primary spaces by repeated
preimages of zero under the shifted operators. Once the
Eisenstein boundary is removed, a space of dimension \(2d\)
bounds the dimension of the reduced Hecke action by \(d\).
Indeed the projector lifts integrally, and characteristic-zero
cuspidal homology has two copies per eigenform at prime level.
The corresponding order thus has rank \(d\). If the shifts
generate \(d\) independent matrices, the action is faithful
after reduction. If they are also nilpotent, the selected
algebra is local.

\subsection{The operators at 4481 and 11321}\label{sec:realcheck}

There is a separate numerical way to read six named
operators, including those outside the chosen generators.
The following table gives their elements in the two presentations.
Together with the products in Theorem~\ref{th:real} it specifies
their matrices by regular multiplication.
\[
 \begin{array}{c|cccccc}
 N&T_2&T_3&T_7&T_{11}&T_{17}&T_{23}\\ \hline
 4481&1+t&b&1+a&1+a&c&0\\
 11321&1+t&0&1+p&q&1+t^2&r
 \end{array}
\]
For example, the shift at 17 in the second row has zero cotangent
class but is nonzero in the square of the radical.

\paragraph{Finite calculation.}
We used PARI/GP 2.15.4 modular symbols of sign \(+1\)
(\texttt{msinit}, \texttt{mshecke}). Over characteristic zero
the cuspidal part has the faithful action of the cusp Hecke
algebra by the integration pairing \cite[Chs.~8--9]{I.1-Stein}.
A lattice choice is essential for reduction. From a seeded
integral vector \(u\) take \(v=(T_3-4)u\), killing the Eisenstein
quotient. Form the \(\Z_2\)-span \(L\) of \(T_jv\) through
\(\lfloor(N+1)/6\rfloor+1\), which suffices for the integral
Hecke algebra by \cite[Theorem 9.23]{I.1-Stein}.
The two cuspidal dimensions are 373 and 943. In integral
coordinates obtained by dropping a coordinate on which the
Eisenstein functional is odd, the Hermite computations modulo
\(2^{256}\) give index valuations 27 and 71 respectively.
If the index valuation of \(L+2^{256}\Z_2^g\) is \(e<256\),
then \(2^e\Z_2^g\subset L+2^{e+1}\Z_2^g\), hence
\(2^e\Z_2^g\subset L\) by Nakayama. Thus \(L\) has full rank.
The map \(T\mapsto Tv\) onto \(L\) is injective since an operator
killing \(v\) kills its spanning orbit. This gives the regular
action after reduction.

The program \texttt{check\_opening\_operators.py} takes the
twelve commuting matrices for primes through 37. It selects the
joint primary space by \(T_2=1\) residually and by testing the
cubic for a root modulo each odd prime. Both primary spaces
have dimension eight. On the first use the ordered words
\(1,t,a,b,c,t^2,tb,ab\), and on the second use
\(1,t,p,q,r,t^2,tq,tr\). Their restricted matrices are independent
in each case. Thus the regular summand is a single local factor,
since the generated algebra has a unique residual character and
already fills its dimension. Expressing the six matrices in
these bases gives the table. The program checks all 49 products
of nonconstant basis elements in each case. The modular-symbol
calculation relies on the PARI implementation. The arithmetic
proof of Theorem~\ref{th:real} uses none of these matrices.

\subsection{Two prime levels with trivial dyadic class}\label{sec:primecheck}
Here we use the cubics of Section~\ref{sec:units} at \(5791,2351\),
in the order displayed below.
Here is a short check independent of the stored tables.
On integral sign-plus modular symbols as in Section~\ref{sec:realcheck}
reduce the Hecke matrices modulo 2. Intersect successive
generalised eigenspaces for the indicated residues. On the
final space take ranks of successive powers of \(T_3\) minus
its residue, starting with power zero.
\[
 \begin{array}{c|c|c|c}
 N & (T_2,T_3,T_5)\text{ used}&\text{dimensions}&\text{ranks}\\\hline
 5791&(1,0,1)&17,9,8&8,6,4,2,0\\
 2351&(1,1,\text{--})&7,6&6,4,2,0
 \end{array}
\]
The script \texttt{check\_dyadic\_position.py} verifies these
data. For both tests it checks that
the basis evaluates integrally on the path generators with
full column rank modulo 2. Thus it spans the lattice of integral
symbols over \(\Z_2\), stable under all Hecke operators.
The trace one at an odd prime excludes the Eisenstein
line. The desired block cuts out a nonzero invariant direct
summand by its integral idempotent. Its dimension equals the
length by characteristic-zero multiplicity one on prime-level
cuspidal symbols and preservation of rank under reduction.
There are two equal Jordan blocks. A proper nonzero summand
would have a single block of size \(b\), so the powers through
degree \(b-1\) of the shifted operator would span the algebra
of length \(b\). This contradicts Theorem~\ref{th:oct}.
As a check of the presentation, put \(x=T_3-\bar T_3\).
The ranks of \(ux^i\), starting with \(i=0\), are \(2,1,0\)
at 2351 and \(3,2,1,0\) at 5791. In each case the matrices
\[
  1,x,\ldots,x^{r-1},\quad u,ux,\ldots,ux^{r-2},\quad T_2-1
\]
are linearly independent. Their number is the full length, so
the action is faithful and the observed \(x^r=0\) holds in the algebra.

\subsection{The prediction at 59471}\label{sec:59471}

On 20 December 2026, before computing the symbols, we recorded
the prediction by a relative norm calculation at revision
\texttt{1287312c9a6e30be872df05912f0b4a95e8240c6}.
With \(x=T_3+1,\ u=1+W_N\) it gives length eight and
independent \(x^3,ux^2\). The check
\texttt{check\_59471\_symbols.py} cuts out the full \(x\)-primary
space of dimension \(16\) in \(9913\), removing the boundary
where \(T_3=4\). The nilpotent shifts \(x,u,T_2+1\) give
eight independent matrices \(1,x,x^2,x^3,u,ux,ux^2,T_2+1\),
so the \hyperref[par:manin]{dimension bound} verifies the
prediction. The further readings \(z=T_2+1+x^2\),
\(T_5+1=0,\ T_7+1=x+x^2+x^3\) came from the action.

\normalsize

\paragraph{The prime sample.}\label{par:primesample}
Kedlaya and Medvedovsky \cite[Table 2]{I.1-KM} aggregate systems
at each level. The following counts instead use the 77 unique
matches by level with the Kilford--Wiese prime file, under
Theorem~\ref{th:primenormal}. Columns give half-length \(r\).
\[
\begin{array}{c|rrrrrr}
 &2&3&4&5&6&7\\\hline
 135&35&0&0&0&0&0\\
 557&0&30&0&0&0&0\\
 117&0&0&8&2&1&1
\end{array}
\]
All 77 have the predicted Hilbert function
\((1,3,\underbrace{2,\ldots,2}_{r-2})\)
(\texttt{check\_prime\_sample.py}). For the last row see the
individual Hilbert symbols (\S\ref{par:quarticreplay}) in Section~\ref{ch:5}.

\supplements
\setcounter{section}{1}
\section{Higher coefficients at a repeated root}\label{sup:raised}\label{group:p2}
In Theorem~\ref{th:raised431} the first nonzero lower coefficients
for \( (p,q)=(431,17),\allowbreak(503,193),\allowbreak(503,349),\allowbreak(1607,11)\) have orders
\(4,4,5,6\) in \(c\), respectively. The full lengths are \(28,28,32,36\).
The last calculation was retrospective.

Use the hypotheses and notation of Theorem~\ref{th:raised431}. We give the field calculations and distinguish
the predictions from the later modular-symbol checks.

\paragraph{A fourth coefficient and a prediction.}
We calculate the next test in the two examples
\((p,q)=(503,193),(1607,11)\). In both \(\Delta=0\),
so \(j\ge5\). For the first take
\[
 y^3-13y-20=0,\quad \eta=-8y^2+14y+83,\quad x=5y^2-11y-43 .
\]
The two nonexceptional component pairs are both \(3,5\),
the exceptional valuations are \(10,2\), and \(h_0=1,e=0\).
For the second see the cubic norm calculation below.

In the normal closure \(\Omega\) label the conjugates so
\(x_1\) is exceptional at the chosen dyadic place and has
matrix \(e_{12}\). Write \(Z_i\) for the slope coefficients
in the parameter chosen above with \(Z_2=d\).
On \(G_\Omega\) the linear entries are
\(d=\chi_{x_3},\ C=\chi_{x_2}+\chi_{x_3},\
p_g=(\chi_{x_1}+\chi_{x_3})(g)\).
Exactly as at \(10487\), interchanging the axes gives
\((R_2(g))_{12}+d_gp_g=d_g\) for the second matrix
coefficient. The fourth term of the slope law gives
\[
                 \partial Z_4=\chi_{x_3}\smile\chi_{x_2}.
\]
Thus solve \(C_4^2-x_3 H_4^2=x_2\) in \(\Omega\).
Correct the norm cochain by \(\chi_{h_4}\), using
\(h_4=1\) in the first case and
\(h_4=(-y_3^2+3y_3+8)/2\) in the second, with \(y_3\)
the root giving \(x_3\). Call the corrected cochain \(\beta_4\).

Here are the exact inputs checked by
\texttt{check\_raised\_depth.py}. The closure has odd class
number and the three conjugate units give a basis modulo
squares. The norm solution has integral trace, and \(h_4\)
is integral of absolute norm \(1,4\) respectively.
At all six dyadic places one cup factor is square and
the corrected readings have even valuation. At the two
places with \(x_1\) exceptional the components have residue
\(3\) in the first example and \(7\) in the second.
At the prime dividing \(x_1\), the other two \(x_i\)
are local squares, the corrected component is square and
the three unit bits are \(0,1,1\).

Indeed \(Z_4+\beta_4\) is a character with even valuations
away from \(q\). At \(2\) use the unit condition as before,
at \(p\) the square of tame inertia, and elsewhere integrality
and the norm. Thus it is spanned by the three units and the
\(x_i\), which generate the three primes above \(q\).
On the Frobenius square at the prime dividing \(x_1\)
all \(x_i\) read zero by their rational product, and \(Z_4\)
vanishes since \(F_q^2=\mathbf1\). Hence the last two unit
coefficients agree. The coefficient of \(x_1\) is zero
by inertia there. To see this, the inertia difference begins
with \(ce_{12}\), with diagonal of order at least two and
no quadratic upper term by the formula for \(R_2\).
In its square the cubic and quintic diagonal coefficients
force the second and fourth lower entries to vanish.
At \(q\) this comparison is legitimate even for \(j=5\),
since the difference divided by the original parameter
is \(F_q+\mathbf1\), square-zero through degree four.
At \(2\) the same comparison uses \(w\kappa=0\) in \(D_0\)
and \(vc^5\ne0\). Indeed the pure square is scalar and
unchanged by the shear, and no nonzero pure series of
order at most five vanishes there. Thus \(Z_4\) vanishes on both inertia
generators in question. The corrected norm is unramified
at the prime dividing \(x_1\).

At the exceptional dyadic place \(\eta_1\) has residue one
and the other units have residues \(3,5\). The two equal
coefficients therefore cancel on \(\sigma\), and \(x_2,x_3\)
are square. Since \(Z_4\) is a local character there,
\[
 [c^4]\ell=Z_4(\sigma_*)=Z_4(\sigma)=\beta_4(\sigma)
 =\begin{cases}1& (503,193),\\0&(1607,11).\end{cases}
\]
The first equality uses the vanishing linear term, scalar
quadratic term and traceless upper triangular cubic term.
The shear affects the lower entry only from degree five,
and reparametrisation preserves the first nonzero coefficient.

Thus the \href{https://github.com/royvanrijn/jacobian-research/blob/809c50f47cb69a69e506c1e30f07add096d2f5c3/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md\#prediction-at-97079}{prediction at \(97079\)}
is exactly \(28\). At \(17677\) these two norms give at
least \(32\). We next determine where the growth stops.

\paragraph{A reciprocity test through degree six.}\label{sec:depthsix}
The two norms leave a real ambiguity. At \(17677\) and
\(175547\) the first four lower coefficients vanish. We will
separate these cases by a single relation between two ramified
dyadic places. Restriction to a field of degree \(24\)
turns the slope calculation through order six into a test of
quadratic characters.

\emph{Claim.} For the four inputs below the first nonzero lower
coefficient and hence the length are as follows. The field
calculation uses no modular forms.
\[
\begin{array}{r|r|l|c|c}
 p&q&x&\operatorname{ord}_c\ell&\dim A\\ \hline
 431&17 &19y^2-y-87&4&28\\
 503&193&5y^2-11y-43&4&28\\
 503&349&-y^2-y+21&5&32\\
 1607&11&71y^2+403y+607&6&36
\end{array}
\]
For \(431\) take \(y^3-y-8=0,\ \eta=6y-13\). For \(503\)
use the field and unit above, and for \(1607\) take
\(y^3+y^2-18y-40=0,\ \eta=363y^2-611y-5083\).

\emph{Restriction makes the readings linear.}
Here is the test for the pair of ones, with exceptional
residue \(e=3\) or \(7\). Order the conjugates locally so
\((\eta_1,\eta_2,\eta_3)\equiv(1,3,5)\bmod8\) and
\(x_1\) is exceptional, as in these examples. Use axes with
matrices \(e_{12},e_{21},J\) in this order, now denoted by
\(N_1,N_2,N_3\). Put
\[
 L=\Omega(\sqrt{x_2},\sqrt{x_3}),\qquad \nu=[e=3].
\]
The two radicals are independent by their valuations at \(q\).
To test degree \(n\), assume the lower coefficients below it
vanish. The stopping theorem gives the pure lift through
degree \(n\). Use \(Z_2=d\) and take slopes \emph{before}
the dyadic shear. On \(G_L\) both \(C,d\) vanish, so
\(Z=R_{21}/R_{11}=O(c^3)\) and \(R_{11}=1+O(c^2)\).
For \(g,h\in G_L\) we have
\[
 Z(gh)-Z(g)=
 \frac{R_{11}(g)^{-2}Z(h)}
      {1+(R_{12}/R_{11})(g) Z(h)}
 \equiv Z(h)\pmod {c^7},
\]
truncated at the available precision. Thus \(Z_3,\ldots,Z_6\)
as far as defined are characters. The first possible error
has order seven.

\emph{Local rows.}
In the sheared frame write the inertia difference at \(\tau\)
as \(w e_{12}\). Indeed \(w\kappa=0\) in \(D_0\) and
\(vc^j\ne0\) there, so \(\kappa=0\bmod c^j\).
Write the adjusted Frobenius as
\[
 M=(1+a c^2)\mathbf1+O(c^3),\qquad
 b_i=[c^i]M_{12},\quad l_i=[c^i]M_{21}.
\]
Its trace starts with \(a c^4\) and has no quintic term by
the determinant. We use degrees five and six only if \(a=0\).
Thus through each test degree \(n\) the lower entry and trace
have order at least \(n\).

At \(2\) each inertia difference is additive and has zero
products with \(w e_{12}\) on both sides. Hence up to degree
\(n-1\) it is strictly upper triangular. Conjugation by \(M\)
fixes it through degree \(n\), since the trace and lower entry
multiply terms of positive order. Each binary inertia entry
therefore extends to a local character by choosing its value
on Frobenius. It has unit square class by the unit test of
Theorem~\ref{th:raised431}, since valuation parity persists
under unramified extension. Unit characters restrict to a
one-dimensional space on inertia, detected by \(\tau\).
In particular all these entries vanish on the inertia of
\(\Q_2(\sqrt e)\), and \(\sigma_*=\sigma\tau^\nu\) fixes
\(\sqrt e\) by the dyadic Hilbert formula.

There are two split fibres at \(2\), with \(x_1\) exceptional,
and one at \(q\), where \(x_1\) has odd valuation. Each consists
of four places of \(L\) over one place of \(\Omega\).
Use coordinates \((b,d)\) for changes of sign of the two radicals.
On each fibre the origin is unknown. Use one translation per
fibre for \emph{all} degrees. Write \(C=b+d,\ R_*=bd\).
The readings on the inertia generator in these coordinates are
\[
\begin{array}{c|cccc}
 n&3&4&5&6\\ \hline
 Z_n & C &0&R_*+tC&C(d+u')
\end{array}
\]
with two free bits \(t,u'\) per fibre. Neither bit is
required to agree across different fibres.

To verify the table write the local inertia difference in
global coordinates as
\[
 w\begin{pmatrix}AB&A^2\\B^2&AB\end{pmatrix},
\]
where \((A,B)^t\) is the first column of a determinant-one
frame reducing to first column \((1,0)^t\). At \(q\) use the
primitive square-zero matrix \(F_q+1\), absorbing the parameter
change into \(w\). In each case \(w=c+O(c^3)\), since the
quadratic upper entry vanishes by the formula for \(R_2\)
above. A translation changes \(B_1=[c]B\) by \(C\).
Among translations with \(C=0\), it changes \(B_2=[c^2]B\)
by \(d\), by \(Z_2=d\). Choose the origin with \(B_1=B_2=0\)
and rescale the column to give \(A_1=0\), changing \(w\)
by a square unit. At the translated place
\[
 A_1=d,\qquad B_1=C,\qquad B_2=d(1+C)=R_* .
\]
Expand \(wB^2/(1+wAB)\), using \(CR_*=0\). This gives
\(t=1+[c^3]w,\ u'=[c^4]w\).

For Frobenius write the bottom row of the local frame as
\((B,D')\). The lower entry after conjugation is
\[
             B^2 M_{12}+(D')^2 M_{21}+BD'\Tr M.
\]
At a split dyadic place the readings of \(\sigma_*\) in
degrees \(3,4\) are \(l_n\), and in degrees \(5,6\) they are
\(l_n+C b_{n-2}\). In these last degrees the denominator
of the slope is \(1+O(c^3)\) and the numerator starts in
degree five. Changing the first column by a unit and keeping
determinant one leaves \(b_3,b_4\) unchanged.

At the remaining dyadic places let \(i=2,3\) index the
exceptional conjugate and \(j'=[\eta_1\equiv3\bmod8]\).
For each pair there are two places. Label them by \(s=1\)
if the nonexceptional radical among the two is \(1\bmod4\)
and \(s=0\) otherwise. Now \(B_0=1,\ D'_0=1+j'\), since the
residual frame permutes the three nonzero vectors. The
readings of \(\sigma_*\) are
\[
 \begin{cases}
 b_n+(1+j')(l_n+[n=4]a), & n=3,4,\\
 r_{i,j'}+s b_{n-2},&n=5,6 .
 \end{cases}
\]
Indeed the change of \(s\) adds one to \(B_1\), by applying
the other transvection \(N_k\), \(k\in\{2,3\}\setminus\{i\}\),
to the residual first column. At degree six division by the
upper left entry can contribute a product of two cubic
coefficients. Both depend only on the residual permutation,
so this contribution is constant within the pair. Allow new
constants \(r_{i,j'}\) in each degree.

\emph{One relation between places.}
At degree five the four constants cannot vary freely. Let \(h\)
be the cubic inertia reading on the first split dyadic fibre
(\(\eta_2\equiv3\bmod8\)) at the place with both radicals
\(-1\bmod4\). Then
\[
                      r_{2,1}+r_{3,0}=l_5+b_3 h .
\]
To see this choose the radical signs at that reference place.
For a global element with residual permutation \(\pi\), write
\(\xi_i\) for the sign on the radical sent to index \(i\),
including the third radical \(\sqrt{x_1}\). The tangent
cocycle equals
\[
             \sum_i\xi_i N_i + K_0+\pi K_0\pi^{-1}
\]
for a fixed binary matrix \(K_0\). Indeed the signed
permutation cocycle has the required restriction to \(G_\Omega\).
The difference factors through \(S_3\) and
\(H^1(S_3,M_2(\F_2))=0\) for conjugation. Average over the
subgroup of order three. Its centraliser has basis the two
order-three matrices, interchanged by a reflection, so the
remaining module is regular for the quotient of order two.

Write \(v\) for the first-order column at the reference place
plus \(K_0 e_1\), with \(e_1\) the first basis vector.
At a translated place with \(s=0\) the lower coordinate of the
first-order column equals that of \(\pi v+K_0\pi e_1\). The only possible sign contributions
are from index one and the exceptional index. The former has
zero lower row and the latter kills \(\pi e_1\), so neither
contributes to the coordinate in question. At the reference
place \(h=v_2+(K_0)_{21}\). The lower coordinates for
\((2,1),(3,0)\) are
\[
 v_1+(K_0)_{22},\qquad v_1+v_2+(K_0)_{21}+(K_0)_{22}.
\]
They sum to \(h\). At order five the lower entry at \(s=0\)
is \(b_5+B_1b_3+(1+j')l_5\), which proves the relation.

\emph{Elimination by reciprocity.}
Pair \(Z_n\) with any global square class of \(L\) of even
valuation outside \(2q\). At split dyadic places a test
\(2^v u_0\) contributes
\[
 ([u_0\equiv3\bmod4]+\nu v) Z_n(\tau)+v Z_n(\sigma_*).
\]
At ramified dyadic places use just the normalised valuation
times \(Z_n(\sigma_*)\). At \(q\), all the moving components
are squares. The chosen Frobenius square acts trivially on
the lift and corresponds to \(q\) in the unramified quadratic
completion of \(\Omega\) by transfer. It fixes the radicals
since each is a local square or a rational square class
by the norm of \(x\). Thus at the split fibre only the
nonsquare bit of the unit part against inertia contributes.
Above either other prime at \(q\) inertia is squared and
Frobenius is still this square, giving zero. Elsewhere the
characters are unramified, including above \(p\) by the
square of tame inertia. There are no real places.
The sum must vanish by reciprocity
\cite[III, Theorem 4.4 and V, Example 5.4]{I.1-MilneCFT}.

The checker \texttt{check\_raised\_reciprocity.py} verifies
the cubic data and constructs test classes from factored
\(S\)-units, checking directly that the ideal away from \(2q\)
is a square. No completeness assertion about these classes
is needed. It tries the \(4^3\) translations, then the
displayed binary constants. On split fibres it labels each
root by its residue modulo four at \(2\), or by which half
of \([1,q-1]\) contains its nonzero residue trace at \(q\).
All four cases force \(l_3=0\). The remaining alternatives are
\[
\begin{array}{c|c|c|c}
 pq &(l_4,a)& l_5\text{ if }l_4=0 & l_6\text{ if }l_4=l_5=0\\ \hline
 7327,97079 &(0,0),(1,1)&\varnothing&-\\
 175547 &(0,0)&1&-\\
 17677 &(0,0)&0&1
\end{array}
\]
An empty next row excludes the assumed zero because the
stopping theorem supplies a lift to that precision. In the
last two cases omitting the relation between places allows
both fifth bits in these tests. The resulting orders give the
claimed lengths by \(4(\operatorname{ord}_c\ell+3)\).
For a different field this test may leave several possibilities.
In particular it gives no bound on the depth in the family.

\paragraph{Two norm tests with opposite answers.}
Take \(a=3\) except in the final row, where \(a=59\).
The field calculations use
\texttt{check\_\allowbreak{}431\_\allowbreak{}raises\_\allowbreak{}field.py} and
\texttt{check\_\allowbreak{}raised\_\allowbreak{}primes.py} and the fourth-coefficient check. All but the last row have class number one. In the first four \(K\) is given by \(y^3-y-8\)
and \(\eta=6y-13\). The field column uses the theorem and the readings above.
\[
\begin{array}{r|r|c|c|c|c}
 p&q&x\bmod8&\text{field}&\text{symbols}&(T_a+1)^2\\ \hline
 431&13 &175&16&16&0\\
    &37 &113&24&24&\notin\m_A^3\\
    &181&175&16&16&0\\
    &373&535&20&20&\notin\m_A^3\\
 503&37&571&16&16&0\\
 1559&37&553&20&20&\notin\m_A^3\\
 1607&11&131&36&36&\notin\m_A^3\\
 503&193&171&28&28&\notin\m_A^3\\
 1999&17&153&16&16&0
\end{array}
\]

For \(431,37\), \(x=-7y^2+11y+9\).
A norm solution has integral trace and component residues
\(5,7\) at both nonexceptional places. The exceptional
trace expressions have valuation one. The correction
\(h_0=(y^2-y-2)/2\) has absolute norm two, valuations
\(0,0,1\) and first two residues \(3,5\). Against \(-2\)
the components give equal bits, the correction gives opposite
bits and \(\eta\) gives equal bits. Thus \(\Delta=1\).

For \(1607,11\) use \(y^3+y^2-18y-40\) and
\(x=71y^2+403y+607\). The norm solution in the checker
has integral trace, component residues \(5,7\) and \(1,3\)
at places one and three, and exceptional valuations \(2,8\).
Thus \(h_0=1\) suffices. In both examples integral trace and
integral norm ensure integrality, hence units away from \(q\).
Now the two readings against \(-2\) differ. But the trace is
a nonsquare unit at \(\mathfrak l\). Since the norm has
valuation one there, the unit component reduces to the trace,
so \(e=1\). The residues \(3,5\) of \(\eta\) cancel the
difference. Thus \(\Delta=0\). The higher readings above supply the
exact length \(36\).

The \href{https://github.com/royvanrijn/jacobian-research/blob/923ebba58cd0a3b5b18b016c40e786a85b212e85/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md\#prediction-with-a-nonprincipal-prime}{last prediction}
tests why we took the \(h\)-th power. In the field given by
\(y^3-17y-32=0\) the class number is five and the simple prime above \(17\)
is nonprincipal. Its fifth power has normalised generator
\(-27y^2+63y+277\). With \(\eta=-y^2+3y+9\) the remaining
pair is \(1,5\). The prime \(59\) is inert and \((59/17)=1\).

\paragraph{Separate tests.}
The first two rows were known. For the other seven
we recorded predictions before computing upper operators.
At \(17677\) that earlier prediction was only \(\ge28\).
The fourth through sixth readings there are retrospective.
See the
\href{https://github.com/royvanrijn/jacobian-research/blob/c3e819e7f343b5c75cbb4d1b1f1abb0b279c8749/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md\#predictions-from-the-simple-prime-above-q}{next two predictions}
and the
\href{https://github.com/royvanrijn/jacobian-research/blob/2189e808b2b3ae3bbaa6018682e15a625d0182f5/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md\#predictions-over-three-further-cubic-fields}{three further predictions}
together with the nonprincipal case above.
The scripts \texttt{check\_431\_raises\_symbols.py} and
\texttt{check\_raised\_symbols.py} use the rank argument of
Section~\ref{sec:once}. For the first eight rows the base primes are \(11\bmod12\), and \(T_3+1\) removes the boundary.
For the first two runs the primary cuts at \(3,5\) give
\(13105\to88\to32\) and \(26929\to72\to40\).
For rows five to seven use \(3,5,7,2,11,13,q\), omitting
duplicates. Suppressing unchanged dimensions gives
\[
 3193\to60\to56\to32,\quad 9881\to64\to40,\quad
 3217\to76\to72 .
\]
At \(97079\) the dimensions drop as
\(16297\to112\to96\to56\). In the algebras at \(17677,97079\)
we also impose \(u=v=0\), using the partial involution
\(W_p\) and \(U_q\). The quotient dimensions are \(8,6\)
and the first vanishing powers of \(T_3+1\) are \(7,5\),
as checked by \texttt{check\_deep\_symbols.py}.
Indeed \(T_3+1=c+O(c^2)\) in the pure ring.
In the last row \(1999\equiv3\bmod4\) and \(17\equiv2\bmod3\)
exclude the two stabilisers separately. The prime \(5\) is inert in the cubic field and \(T_5+1\) cuts \(6001\) directly to \(32\).
The remaining shifts use \(3,7,2,11,13,17,59\).
The shifted operators and the identity attain half the final
dimension in each case. The test for the square uses the span
of \emph{all} radical words of length at least three.
The two new
\href{https://github.com/royvanrijn/jacobian-research/blob/6b1ccca8a1bfb8ff9522ced2e94e895c0b9a8687/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md\#predictions-at-7327-and-175547}{predictions}
from the degree-\(24\) field give a separate test. The same
symbol calculation gives
\[
\begin{array}{c|l|l|c}
 pq&\text{primary dimensions}&\text{Hilbert function}&\dim A\\ \hline
 7327&1297\to88\to56&1,4,6,6,5,4,2&28\\
 175547&29401\to80\to64&1,4,6,6,5,4,4,2&32
\end{array}
\]
The two lengths were fixed in advance. The Hilbert functions
are measured. At \(7327\) the symbol condition matters.
\((T_{19}+1)^2\) survives modulo the radical cube, whereas
\((T_3+1)^2\) is nonzero inside it. Here \((19/17)=1\)
and \((3/17)=-1\). At \(175547\) take \(a=3\).

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading[2]{I}
\title{Integral Level Raising and Multiplicity}
\runningtitle{I.2. Integral Level Raising and Multiplicity}
\author{Roy van Rijn}
\date{}
\bookstart{I.2}{1}{I.2. Integral Level Raising and Multiplicity}
\maketitle
\begin{abstract}
We determine how old and new conditions interact in integral
weight-two Hecke orders at two. At transvection primes the two
conditions give exact pairs under the hypotheses of Theorem C.
For minimal systems trivial at two, assume integral comparison and
a parameter presentation at the base level. The mixed quotient then
has type \(3^{1+s}\), where \(s\) counts scalar primes at which
newness is imposed. For a fixed icosahedral representation, \(t\)
suitably chosen transvection primes give \(4+2t\) generators with
multiplicity two. At one prime level, four quadratic characters of
a sextic field certify at least six generators with multiplicity two.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
We use the comparison criterion and the fixed-level calculations
of Paper 1. The prefix I.1 refers to that paper.
The sections marked P give supplementary proofs.
\end{readingguide}
\section{Introduction}\label{intro:II}
\paragraph{An integral question about old and new forms.}
A newform at level \(Nq\) can be congruent to a form coming from
level \(N\). Over the fraction field the two spaces are disjoint.
The congruence records how they meet in an integral lattice. Now
add two primes. Impose newness at one and oldness at the other.
Do we recover the same integral relations if we impose the two
conditions in reverse order?

Take \(N\) odd and squarefree. Fix a full ordinary weight-two
\(\Gamma_0(N)\) block at two with absolutely irreducible residual
representation unramified at two. Add a finite set \(Q\) of primes
away from \(2N\) with residual trace zero. Write \(T\) for the full
integral order at the raised level, retaining all original operators
and \(U_q\equiv1\) for \(q\in Q\).

Suppose first that at most one added Frobenius is scalar.
At a transvection prime put \(\delta_q=U_q^2-1\) and let \(b_q\)
generate the ideal of entries of the inertia differences. The
ideal is intrinsic, and any generator will do.

Newness is imposed by \(\delta_q=0\). Oldness is imposed by
\(b_q=0\). The arithmetic assertion is that each element generates the
whole annihilator of the other, integrally and modulo two.

Theorem C shows that the exact pairs survive successive cuts at
other transvection primes. If a scalar prime is present, one may
first impose newness there.

\subsection{Why the equations compose}\label{intro:exact}
For one pair write \(b=b_q\) and \(\delta=\delta_q\).
The equalities \((0:b)=(\delta)\) and \((0:\delta)=(b)\) give the
two-periodic exact complex
\[
  \cdots\longrightarrow T\xrightarrow{b}T
  \xrightarrow{\delta}T\xrightarrow{b}T\longrightarrow\cdots.
\]
In particular multiplication by \(b\) identifies the quotient
\(T/(\delta)\) with the ideal \((b)\) inside \(T\). This last
identification is useful when counting the socle.

\paragraph{A proof that type survives.}
Work over the residue characteristic in a finite local algebra \(R\),
and assume the exact pair survives there. The socle is the subspace
annihilated by the maximal ideal \(\m\). Since \(\delta\in\m\),
\[
 \operatorname{soc}(R)\ \subseteq\ (0:\delta)=(b).
\]
Consequently the submodule \((b)\) has exactly the socle of \(R\).
The isomorphism \(R/(\delta)\simeq(b)\) identifies this subspace
with the socle of the new quotient. Interchanging \(b\) and \(\delta\)
does the same for the old quotient. Repetition proves equality of
types as long as exactness persists.\proofend

For disjoint \(O,J\subseteq Q\) consisting of transvection primes, the
arithmetic identification in Theorem C gives the order old at \(O\)
and new at \(J\) as
\[
       T/\big((b_q)_{q\in O}+(\delta_j)_{j\in J}\big).
\]
The independence of the order of the cuts is now visible in the ideal.

\paragraph{Comparison with earlier sign results.}
Le Hung and Li \cite[Theorem 2.9]{I.2-LHL} prescribe signs for
elliptic curves under Assumption 2.1(1--4). At odd conductor
(4) excludes trivial restriction at two. Theorem C allows this
restriction and non-elliptic systems, requiring nonidentity Frobenius
at all but one added prime. The one-prime result
(Lemma~\ref{lem:newquot}) applies even without ordinarity.

\paragraph{A failure at 41.}
At \(431\cdot41\) Frobenius at \(41\) is scalar. The full
algebra modulo two has dimension 52 and type three.
Its new quotient has dimension 44 and type nine. Here the annihilator
of \(\delta_{41}\) needs three generators. A single complementary
element could never account for this change in type.

\subsection{What it costs to separate the signs}\label{intro:lattice}
The presence of all sign patterns leaves another question. How large
is the quotient of the integral lattice by the sum of its rational
sign spaces intersected with that lattice?

Let \(G=(\Z/2)^m\), let \(\mathcal O\) be an unramified dyadic
coefficient ring and start with \(L=\mathcal O[G]\). Each character
\(\chi:G\to\{\pm1\}\) gives a primitive integral vector
\(\sum_{g\in G}\chi(g)g\). These generate the respective eigensublattices,
since their coordinates are units. For one involution their inclusion
matrix in the group basis is
\[
             \begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
Subtract the first row from the second and then the first column
from the second. Changing a sign gives diagonal entries \(1,2\).
For \(m\) involutions the character matrix is the tensor product of
\(m\) copies of this matrix. Tensoring the invertible row and column
operations gives elementary divisors \(2^i\) with multiplicity
\(\binom mi\).

\paragraph{The Fricke correction.}
In the odd-order dihedral setting of Theorem D, start at a level
\(N\) as in Section~\xref{I.1}{sec:negative} and add \(t\) inert primes. Take all original
and added signs on the simultaneous new lattice. Put
\(m=\omega(N)+t\). The arithmetic theorem identifies the lattice
with \(a>0\) regular copies for all \(m\) signs and \(d\) copies
regular for a complement of the original Fricke involution. On
the latter copies that involution acts by one prescribed sign.
Applying the preceding calculation separately to these summands gives
\[
 \frac{L}{\sum_\chi L^\chi}\ \simeq\
 \bigoplus_{i=1}^{m}(\mathcal O/2^i\mathcal O)^{
      a\binom mi+d\binom{m-1}i}.
\]
The term at \(i=m\) has multiplicity \(a\). Thus the exact exponent
is \(2^m\) even though each involution separately costs only a factor
of two.

\subsection{Two generators for every prime}\label{intro:growth}
Fix either embedding of the \(A_5\) system at \(212651\) over
\(\F_4\). Theorem E selects a sequence of transvection primes starting
with \(631\) and \(3319\). For any finite subset of \(t\) primes the
full special fibre and the reduction of the simultaneously new order
have the following invariants.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
\textbf{Raises}&\textbf{Generators}&\textbf{Relations}&\textbf{Full multiplicity}\\
\midrule
0&4&7&2\\
1&6&9&2\\
2&8&11&2\\
\(t\)&\(4+2t\)&\(7+2t\)&2\\
\bottomrule
\end{tabular*}
\end{center}
One direction per prime is the sign mark. The other is an independent
ramified deformation. Fixing every new sign removes \(t\) directions
and leaves the second contribution intact. The minimal comparison
and resolution theorem give the relation count. For embedding
dimension \(e\), the residue-field series is
\[
       P_k(z)=\frac{1}{(1-3z)(1-z)^{e-3}}.
\]
Its first coefficient records \(e\). Its quadratic coefficient is
\(\binom e2+e+3\), the sum of \(\binom e2\) Koszul relations and
\(e+3\) minimal defining relations.

\paragraph{What stays fixed.}
The image, the original representation and its full multiplicity
remain fixed. The conductor varies. This leaves the prime-level
boundedness question of Kilford and Wiese \cite[Question 1.9]{I.2-KW} open. At prime conductor
in the indicated icosahedral family the corresponding test is instead
\(e=4+m_V\), where \(m_V\) counts the adjoint plane in the largest
semisimple quotient of the residual field's ordinary class group
modulo two after scalar extension.

The seventeen fields in Corollary~\ref{cor:seventeen} illustrate the
distinction. The class calculation and minimal comparison give four
generators and multiplicity two at all seventeen levels. The elementary
column test certifies multiplicity two at fourteen of them without
using the minimal comparison.

\paragraph{The first step beyond four.}
There is a shorter class group test for this prime-level family.
Take the fixed field \(M\) of the normalizer of a Sylow \(5\)-subgroup
and write \(\rho_M\) for the ordinary binary class rank. Theorem~\ref{th:sextic}
gives \(e(A)=4+\lfloor\rho_M/2\rfloor\). One need only distinguish
the adjacent pairs of ranks. At \(p=1\,628\,697\,788\,147\) the
bounds \(2\le\rho_M\le3\) give five generators and eight minimal
relations, with multiplicity still two (Theorem~\ref{th:five}).
This proves no unboundedness assertion at prime level.

\paragraph{Four independent characters.}
An upper bound for the class rank is unnecessary for the next step. It suffices
to exhibit unramified characters and separate them at small primes.
At \(1\,884\,598\,182\,272\,715\,599\), four characters give
\[
 e(A)\ge6,\qquad \dim_k\soc A=3,\qquad M=2
\]
by Theorem~\ref{th:six}. The four characters certify independence.
An exact dimension would also require an upper bound, as at the
first prime. Unbounded growth in Theorem~\hyperref[th:icosagrowth]{E}
comes from adding primes to a fixed system.

\subsection{Which primes change the type?}
Take the system at \(431\) and add \(41,61\). All three nonzero
residual points are rational at each added prime. The full block
has type three, the images new at either one have type nine, and
the image new at both has type twenty-seven. Thus the place to
look for the growth is the quotient imposing newness.
Under the two base hypotheses in Section~\ref{sec:scalar-primes},
the formula for disjoint old and new sets \(O,J\) is
\[
             \dim_k\soc(T_{O,J}/2)=3^{1+s(J)},
\]
where \(s(J)\) counts the scalar primes in \(J\).
Theorem~\ref{th:scalar} treats mixtures with transvections as
well. Its proof lifts parameters from the all-old quotient and
checks the saturation of the resulting simultaneous cuts.

\paragraph{Plan of the paper.}
Theorem~\hyperref[th:branches]{C} describes the simultaneous quotients.
Theorem~\hyperref[th:signlattice]{D} determines their integral sign
lattices under the dihedral hypotheses. Theorem~\hyperref[th:icosagrowth]{E}
concerns an icosahedral system. For the structural input see Paper 1,
Sections~\xref{I.1}{ch:2}--\xref{I.1}{ch:4}. In this paper Sections~\ref{sec:cut}
and~\ref{sup:minimal} give two ways to establish integral comparison.
The first uses explicit trace readings. The second applies at minimal
level with nonsolvable image and has no bound on tangent dimension.
Sections~\ref{sup:cohomology} and~\ref{sup:unified} explain the corresponding
cohomology and class group calculations.

For comparison with these integral results,
Section~\ref{app:boundary} relates the cohomological index to the
Wiles defect.

\section{Simultaneous level raising}\label{ch:11}\label{sec:twists}

A single equation selects the newforms. At a transvection
prime the inertia entries give a second equation selecting the
oldforms. Each equation generates the annihilator of the other.
This is the reason we can change level several times without
losing control of integral congruences.

\subsection{Two complementary equations}\label{sec:transvection}

Let \(B\) be an ordinary full integral weight-two block of
\(\Gamma_0(N)\) over \(\cO=W(k)\), with \(N\) odd squarefree
and \(\bar\rho\) absolutely irreducible and unramified at two.
Add a finite set \(Q\) of primes away from \(2N\) of residual
trace zero. Their Frobenius matrices are transvections or the
identity. Let \(T\) be the full upper block at \(N\prod_{q\in Q}q\),
retaining all original marks including \(T_2\), with each
\(U_q\equiv1\) residually. Set \(\delta_q=U_q^2-1\).
At a transvection prime write \(b_q\) for the generator of the
inertia-entry ideal in (\xref{I.1}{eq:tamepair}). Only its ideal is
intrinsic. All images are integral images on rational subspaces.

\Needspace{17\baselineskip}\phantomsection
\renewcommand{\mainletter}{C}
\begin{theorem*}[Simultaneous old and new conditions]\label{th:branches}
Suppose at most one added Frobenius is scalar. At each transvection
prime \(q\), integrally and modulo two, the complex
\[
 \cdots\xrightarrow{\ b_q\ }T\xrightarrow{\ \delta_q\ }T
       \xrightarrow{\ b_q\ }T\xrightarrow{\ \delta_q\ }\cdots
\]
is exact. It stays exact after imposing old or new conditions
at any other transvection primes in any order, also if we first
require newness at the scalar prime.

For disjoint \(O,J\subseteq Q\), with only transvections in \(O\),
the image old at \(O\), new at \(J\) and unrestricted elsewhere is
\[
             T/\big((b_q)_{q\in O}+(\delta_j)_{j\in J}\big).
\]
Oldness at \(O\)
is equivalent to unramifiedness there even for Artinian systems.
If all added primes are transvections, every such image has the
type of \(B\) and the residual multiplicity at the full ideal
on \(J_0\) is unchanged.

A map \(\theta:B\to S\) to a local Artinian \(\cO\)-algebra
with chosen roots \(a_q\) occurs on both the full old space
from \(N\) and the simultaneous new space exactly when
\[
       a_q^2=1,\qquad \theta(T_q^{(0)})=(q+1)a_q
                              \quad(q\in Q).
\]
Every added sign pattern occurs in characteristic zero.
\end{theorem*}

The assertion about maps means factorisation through the
indicated orders. A weak eigenform need not lift to a single
classical eigenform. No deformation comparison is assumed.
The sign patterns will follow from the common quotient.
Freeness for those signs needs the equivariant map in
Section~\ref{ch:13}.

\Needspace{13\baselineskip}\phantomsection
\begin{lemma*}[Successive exact pairs]\label{lem:exactcuts}
Let \(R\) be finite free and local over \(\cO\), with pairs
\(x_i,y_i\) in its radical. Call a pair exact if the alternating
multiplications are exact, equivalently
\((0:x_i)=(y_i),\ (0:y_i)=(x_i)\).
Suppose each pair is exact after killing any subset of the
\emph{other} \(x_j\), including the empty subset. Then this
holds also when some \(y_j\) are killed instead.

Choose one equation \(a_i\) from each of \(s\) distinct pairs
and let \(c_i\) be its partner. Put \(I=(a_i)\). Then \(R/I\)
is free over \(\cO\), and integrally and modulo two
\[
 R/I\xrightarrow[\sim]{\,\prod c_i\,}
       (0:I)=\bigcap_i c_iR=\Big(\prod_i c_i\Big)R .
\]
The special fibre keeps its socle dimension. The minimal
resolution of \(R/I\) over \(R\) has series \((1-z)^{-s}\)
integrally and after reduction modulo two.
\end{lemma*}
\begin{proof}
One pair gives
\(0\to R/(x_i)\xrightarrow{y_i}R\to R/(y_i)\to0\)
and the reverse sequence. Both quotients embed in \(R\), hence
are free over \(\cO\). Induct on the number of \(y\)'s killed,
allowing arbitrary other \(x\)'s throughout. Just before killing
\(y_i\), the periodic complex at each remaining index is exact
on the middle and left terms by induction. The homology
sequence gives exactness on the right. The sequences split over
\(\cO\), so the argument survives reduction.

For the remaining assertions we need only that each chosen pair
stays exact after any subset of the other chosen equations.
This is a strong sequence of exact zero-divisors in the sense
of \cite[Definition 4.1]{I.2-DGpairs}. Multiplication by \(c_1\)
identifies \(R/(a_1)\) with \((0:a_1)\). Taking the annihilator
of the remaining equations inside it proves the formula by
induction. This submodule contains the whole socle modulo two.
Finally tensor the one-sided periodic resolutions over \(R\).
At each step resolving the earlier quotient first leaves the
next resolution over that quotient, exact in positive degrees.
The total resolution is minimal since all entries are radical.
Each factor contributes \(1/(1-z)\).
\end{proof}

\subsection{Saturation in the two directions}\label{sec:saturation}

Tsaknias and Wiese \cite[Theorem 5, Corollary 6 and the discussion
after Proposition 11]{I.2-TWweak} exclude unramified scalar Frobenius
at \(2\) in residue characteristic two. They ask whether this
hypothesis is needed. The difficulty is proving faithfulness
on the torsion killed by an arbitrary eigenform ideal. At odd
level it suffices to work with one endomorphism, invertible
rationally on the old space. This also handles scalar Frobenius
at the \emph{added} prime.

\Needspace{12\baselineskip}\phantomsection
\begin{lemma*}[The integral new quotient]\label{lem:newquot}
Let \(B\) be a full weight-two block of \(\Gamma_0(N)\) at \(2\)
with \(N\) odd and \(\bar\rho\) absolutely irreducible. Here
\(N\) need not be squarefree and ordinarity is unnecessary.
Let \(q\nmid 2N\) have residual trace zero. Work over \(W(k)\)
with the residual system defined over \(k\). Write \(T\) for the
block at \(Nq\) retaining all the other marks, \(U=U_q\equiv1\)
residually, and \(\delta=U^2-1\). If \(D\) and \(E\) are the
images on the \(q\)-old and \(q\)-new spaces, respectively, then
\[
 D=B[U]/(U^2-T_q^{(0)}U+q),\qquad E=T/(\delta),\qquad
 0\longrightarrow D\xrightarrow{\ \delta\ } T
       \longrightarrow E\longrightarrow0 .
\]
The injection multiplies any lift by \(\delta\). In particular
for a local Artinian \(W(k)\)-algebra \(S\), an old system given
by \(\theta:B\to S\) and a proposed root \(a\in S^\times\)
also occurs \(q\)-new with this root exactly when
\[
             a^2=1,\qquad \theta(T_q^{(0)})=(q+1)a .
\]
\end{lemma*}

\begin{proof}
The translate argument of Theorem~\xref{I.1}{th:once} uses only
\(q\nmid N\) for the old image. All earlier translate
multiplicities are retained. The other marks determine the
lower block since the missing good operator is \(U+q/U\)
in the old image. In characteristic zero \(\delta\) is zero
on the new space and a unit on the old space. Indeed a root
\(\pm1\) on the latter would give \(T_q^{(0)}=\pm(q+1)\),
excluded by the Weil bound. Thus multiplication by \(\delta\)
embeds \(D\) into the kernel on the new space. We must prove
that this inclusion is saturated at \(2\).

Use Ribet's description of the intersection of the old and new
subvarieties of \(J_0(Nq)\)
\cite[\S2, Propositions 1--2, (3) and Theorem 2]{I.2-RibRaise}.
On two copies of \(J_0(N)\) the map to the old subvariety is the
sum of the degeneracy pullbacks. With \(T_0=T_q^{(0)}\), the
operator \(U\) and the composite with the dual map are
\[
 L=\begin{pmatrix}T_0&q\\-1&0\end{pmatrix},\qquad
 G=\begin{pmatrix}q+1&T_0\\T_0&q+1\end{pmatrix},\qquad
 L^2-I=\begin{pmatrix}-1&T_0\\0&-1\end{pmatrix}G .
\]
On the selected \(2\)-primary part the map is injective and
the intersection is exactly the image of \(\ker G\).
Indeed the antidiagonal Shimura kernel and the Cartier dual
discarded in taking its perpendicular both disappear.
A good \(T_s-(s+1)\) invertible on our block by absolute
irreducibility and Chebotarev kills the kernel, and also the dual
by self-adjointness for the polarisation pairing. The quadratic
for \(L\) has just one residual root.

Let \(M\) be the lower summand of the \(2\)-adic Tate module
over \(W(k)\). The action of \(B\) on \(M\) is saturated.
Agashe--Ribet--Stein \cite[Proposition 5.10]{I.2-ARSsat} give
saturation in the endomorphism ring at \(2\nmid N\).
An endomorphism killing \(J_0(N)[2]\) factors through
multiplication by two. Thus the action modulo two is faithful,
also after flat scalar extension and projection to a direct
factor. Clearing powers of two proves saturation. The same
holds for \(D\) on \(M^2\) since the bottom row of \(aI+cL\)
recovers both coefficients.

On \(M[1/2]^2/M^2\) the intersection is therefore
\(\delta^{-1}M^2/M^2\). An element of \(T\) killing the new
space kills that group. Its old component divided by \(\delta\)
preserves \(M^2\), so belongs to \(D\). This proves the
sequence. The common quotient is \(D/(\delta)\), which gives
the two conditions by substitution.
\end{proof}

\begin{proof}[Proof of Theorem C in \S\ref{th:branches}]
\emph{One transvection prime.}
Absorb the other primes into the lower level for now.
Write \(A=T/2T,\ b=b_q,\ \delta=\delta_q\), and use
\(D,E\) from the \hyperref[lem:newquot]{integral new quotient lemma}.
On old translates \(b=0\) and \(\delta\) is invertible
rationally. On new lines the reverse holds by conductor exponent
one. Indeed trace descent (Lemma~\xref{I.1}{lem:fourmat}) with all
translates retained gives the integral matrix model.
Cayley--Hamilton on the old part and triangularity
\cite[Theorem 3.1(d,e)]{I.2-DDT} on the new part give the ordered
equations by torsion-freeness. Thus (\xref{I.1}{eq:tamepair}) holds
and the lemma gives \((0:b)=(\delta)\).
It remains to show that \(bT\) fills the integral old kernel
\((0:\delta)\).

\emph{Why inertia has full rank modulo two.}
Let \(V\) be the upper localised \(2\)-adic Tate lattice over \(W(k)\)
and \(V_k=V/2V\).
The Galois action on \(V\) factors through \(M_2(T)\) in
the following sense. In fact the four group matrices in trace
descent span this algebra over \(T\). Their multiplication
identities hold on the rational Tate module, a sum of the
corresponding two-dimensional representations with translate
multiplicities \cite[Theorem 1.22 and (3.1.1)]{I.2-DDT}, hence on
the lattice. The matrix units identify \(V\) with two copies of
one module. The displayed outer product has a primitive column
and a primitive row. Consequently the rank of \(b\) is twice
that of \(\tau-1\), both rationally and modulo two.

Every inertia-fixed element of \(V_k\) lifts to an inertia-fixed
element of \(V\). Indeed, over the strict henselisation at \(q\)
the N\'eron model identifies unramified \(2^n\)-torsion with
geometric \(2^n\)-torsion of the special fibre. Multiplication by
\(2^n\) is \'etale there, so torsion points lift uniquely with
specified reduction. The component group disappears on this
summand by Ribet \cite[Theorem 3.12]{I.2-RibComp}, since every good
\(T_s-(s+1)\) kills it and one is a unit. On the identity component multiplication by two is
surjective on geometric points, being \'etale with open image
in a connected group.
Thus one can take successive halves, projecting to the summand
at each stage. This proves the lifting assertion. Inertia here
acts through the pro-\(2\) tame quotient by residual
unramifiedness and the matrix action above. Hence \(\tau-1\)
has the same rank in both characteristics, and so does \(b\).

\emph{From the Jacobian to the order.}
Put \(d=\operatorname{rank}_{W(k)}D\). The rational old Tate
space has dimension \(2d\) by the two translates and
the coefficient pairing. It is the kernel of \(b\). Thus
\(\dim_k V_k[b]=2d\).
We need the corresponding dimension on \(A\). Use the exact
sequence of \(A\)-modules
\[
                0\longrightarrow A\longrightarrow V_k
                     \longrightarrow A^\vee\longrightarrow0 .
\]
Here is the fixed-character passage in detail. At \(\Gamma_1\)
use \cite[Situation 1.1(II), Corollary 2.3]{I.2-Wmult} with
trivial residual diamonds. The outside terms are the full
upstairs algebra and its dual. They are free over the effective
diamond \(2\)-group by Proposition~\xref{I.1}{prop:split} and the
coefficient pairing of Section~\xref{I.1}{sec:local}. Indeed at the
upper level \(M\) we can take auxiliary primes \(l\equiv3\bmod4\)
and \(s\equiv1\bmod M\) with nonzero traces. The image of the
kernel of the cyclotomic character modulo \(M\) contains a
nonidentity element of odd order. Otherwise this normal
\(2\)-group would act trivially by absolute irreducibility,
leaving an abelian image. Such an element has nonzero trace.
Inertia at \(2\) fixes the residual field and \(\Q(\zeta_M)\)
and can change the residue modulo four. Chebotarev now gives
both primes. Thus taking diamond invariants is exact on this
sequence by splitting over the group algebra. The norm and the
fixed-character calculation of Section~\xref{I.1}{sec:local} identify
the outer terms, since dualising coinvariants gives
invariants of the dual. The middle term is the full
localised \(J_0(M)[2]\) by \cite[proof of Proposition 2.6]{I.2-KW}.
No condition of newness was used here.

The lemma gives \(\dim_k\delta A=d\) by saturation, and the
rank on \(A^\vee\) is also \(d\). The image of \(\delta V_k\)
in \(A^\vee\) has dimension \(d\), while its kernel contains
\(\delta A\). Thus \(\dim_k\delta V_k\ge2d\), without any
splitting over \(A\). But it lies in \(V_k[b]\), of
dimension exactly \(2d\). Equality forces
\[
            A[b]=A\cap\delta V_k=\delta A .
\]
Indeed the kernel just bounded must equal \(\delta A\).
Therefore \(bA\) has the
dimension of the kernel on the old quotient. That kernel
commutes with reduction since \(D\) is free. Nakayama gives
\(\ker(T\to D)=bT\), as required.

\emph{Several primes.}
For the \hyperref[lem:exactcuts]{exact-pair lemma} take
\(x_q=b_q,\ y_q=\delta_q\). Killing any other \(b_i\)'s removes
those primes and adjoins their old roots by monic quadratics.
This follows one prime at a time by the old kernel calculation.
It is free base change, and the other inertia ideals pull back
by trace descent. Thus the hypothesis of the lemma holds.

If a scalar prime is required new, first apply the
\hyperref[lem:newquot]{one-prime sequence} there, also after
any of these old conditions. On the old term and the full
term every remaining transvection pair is exact by the preceding
argument. Hence it is exact on the scalar new quotient.
Apply the lemma starting there. Every quotient obtained is
torsion-free and has the prescribed rational support, so is
the integral image. Killing inertia gives the assertion for
Artinian systems.

When all primes are transvections the lemma compares the type
of every mixed image with the all-old one. Each old quadratic
preserves type. Take the annihilator of the base radical in
the free basis, then the kernel of \(U_q-1\) on each residual
copy of \(k[v]/v^2\). Apply \cite[Corollary 2.5 and Proposition 2.6]{I.2-KW}
at the two full levels. Induction from \(\Q(i)\) is excluded
since an inertia element at two would exchange the inducing lines.

\emph{The common quotient.}
On the all-old order impose all \(\delta_q=0\). Substituting
\(U_q=a_q\) in the old quadratics gives exactly the stated test.
Taking the group generators as roots gives a quotient of the
simultaneous new order onto \(k[(C_2)^Q]\). For each sign pattern
\(\epsilon\), the element \(n_\epsilon=\prod_q(1+\epsilon_q U_q)\)
vanishes on all other patterns and maps to the nonzero sum of
the group basis. This proves occurrence.
\end{proof}

\Needspace{15\baselineskip}\subsection{All added signs}\label{sec:allsigns}

\Needspace{12\baselineskip}\phantomsection
\begin{corollary*}[The entire base order on each sign]\label{cor:allsigns}
In \hyperref[th:branches]{Theorem C} let \(C\) be any nonzero
Artinian quotient of \(B\) in which \(q+1=T_q^{(0)}=0\) for
all \(q\in Q\). The image new at every added prime surjects
onto \(C[(C_2)^Q]\). For each sign vector the integral image
on that characteristic-zero sign subspace surjects onto \(C\),
preserving every base operator away from \(Q\).
Writing \(d_C=\dim_k(C/2C)\), each
such sign image has rank at least \(d_C\). The full upper order
has rank at least \(4^{|Q|}d_C\).

If residual complex conjugation is nontrivial, for every
\(a\ge1\) there is a positive-density set of primes from which
one may take any finite \(Q\) with \(C=B/2^aB\).
\end{corollary*}

\begin{proof}
Use the group generators as roots in the common quotient.
For the sign assertion let \(f\) vanish on that sign. Then
\(n_\epsilon f=0\) on the simultaneous new space. In the group
algebra the coefficient at the identity of this product is
the evaluation of \(f\) at \(\epsilon\). Thus evaluation factors
through the integral sign image, with no division by \(2^{|Q|}\).
Surjectivity follows since the omitted \(T_q^{(0)}\) map to
zero. Reduction modulo two gives the rank bound.

For each \(J\subseteq Q\) apply this to \(J\) alone. At the
other primes retain both old translates. The old image adjoins
one root by a monic quadratic at each step, including on each
chosen sign space. Thus the \(2^{|J|}\) sign spaces new at \(J\)
and old elsewhere contribute at least
\(2^{|J|}2^{|Q|-|J|}d_C\) in all. Different \(J\)'s have
disjoint rational support by the conductor at the added primes.
Summing gives the full bound.

Use the Chebotarev argument of \cite[Corollary 7]{I.2-TWweak}
with the entire base representation modulo \(2^aB\).
Take the conjugacy class of complex conjugation.
The trace is zero and determinant \(-1\) integrally by oddness
on each characteristic-zero constituent. Hence \(T_q^{(0)}=0\)
and \(q=-1\) in \(C\). The residual involution is a transvection.
\end{proof}

In the prime family of Theorem~\xref{I.1}{th:primenormal} complex
conjugation is nontrivial. Thus the full rank is at least
\(2r\cdot4^{|Q|}\) for these primes, with multiplicity two.
We do not assert that every weak map lifts to a classical eigenform.

\subsection{Passing the comparison through a repeated root}
\paragraph{Above 431.}\label{par:raisedtype}
In \(K=\Q(y)\), \(y^3-y-8=0\), the class number is one and
the fundamental unit \(6y-13\) has residues \(3,1,5\).
Every odd inert prime of \(\Q(\sqrt{-431})\) is a transvection
prime. At the original level Theorem~\xref{I.1}{th:fulltype}
gives type three and multiplicity two. By \hyperref[th:branches]{Theorem C},
any number of these raises preserves multiplicity two for the full
ideal, including the added marks, and gives mixed type three. For one prime with \(6y-13\) nonsquare at the degree-two
place, Theorem~\xref{I.1}{th:raised431} gives rank \(4(j+2)\).
Multiplying the relative densities (\S\xref{I.1}{par:raycounts})
by \(1/4\) gives \(1/8,1/16,1/16\) for \(16,20,\ge24\).

\paragraph{An inertia parameter in the integral order.}\label{par:unitpivot}
Fix the sign \(U_q=\sigma\) on the new factors at a transvection
prime. Allow old factors as well. In a common integral matrix
model write \(D=F_q-\sigma I\), \(P=\rho(\tau_q)-I\).
Choose an off-diagonal unit \(D_{ab}\), possible by the
residual transvection in characteristic two. In the basis
\(De_b,e_b\) we have
\[
 PDe_b=0,\qquad Pe_b=cDe_b,\qquad
 c=P_{ab}/D_{ab},\qquad cD^2=\sigma(q-1)cD .
\]
Indeed on each new point \(D\) maps to the Steinberg line,
on which \(P\) vanishes and \(D\) acts by \(\sigma(q-1)\).
On old points \(P=c=0\). Faithfulness after inverting two
and torsion-freeness give these identities in the order.
Thus \(c\) generates the inertia-entry ideal and \(P=cD\)
modulo two. These identities persist in any quotient.

We return to the refined problem of Section~\xref{I.1}{sec:deform}
over \(\cO=W(k)\) at odd squarefree level with transvection
inertia at the conductor primes. We allow earlier added primes
with the equations of Theorem~\xref{I.1}{th:once}. Let \(D_0\) be the
lower order. Add one transvection prime \(q\), keeping both old
and new forms, with \(U=U_q\) residually one. The forward
comparison below needs only the one-prime lemma, so does not
require the extra residual hypothesis at \(2\) of
\hyperref[th:branches]{Theorem C}.

\begin{theorem}[Integral comparison at a transvection]\label{th:transvection}
If the full refined map at \(N\) is an isomorphism, so is
\(\mathcal R_{Nq}\to\mathcal T_{Nq}\). Put \(\delta=U^2-1\).
There is a generator \(b\) of the ideal of ramification at \(q\)
such that in either upper ring
\[
 \operatorname{Ann}(b)=(\delta),\qquad
 \operatorname{Ann}(\delta)=(b),\qquad
 \mathcal T_{Nq}/(b)=D:=D_0[U]/(U^2-T_q^{(0)}U+q).
\]
Here \(T_q^{(0)}\) is the good operator at the lower level.
The congruence quotient common to the old and new orders is
\(D/(\delta)\). The comparison iterates at any finite set of
such primes. Under the hypotheses of
\hyperref[th:branches]{Theorem C} the converse holds as well.
After a base comparison, imposing any of the simultaneous old
and new conditions at transvection primes gives the corresponding integral
comparison by the same equations.
\end{theorem}

\begin{proof}
Write \(R_+=\mathcal R_{Nq},\ T_+=\mathcal T_{Nq}\).
Extend the surjection of Theorem~\xref{I.1}{th:comparison} by retaining
all translates. Cayley--Hamilton on old forms and triangularity
on newforms give the ordered equations by torsion-freeness.
Each mark supplies its \(U\), with no change at two.

In \(R_+\) itself, (\xref{I.1}{eq:tamepair}) gives \(b\delta=0\).
Killing \(b\) leaves only the old quadratic. By the base comparison
\(R_+/(b)\to D\) is an isomorphism. Hence \(bT_+\) is the
old kernel, equal to \((0:\delta)\) by rational invertibility
on the old part. It fills the rational new part, so
\((0:b)=(\delta)\) by the \hyperref[lem:newquot]{one-prime lemma}.
This proves the pair without any extra hypothesis at two.

Now \(I=\ker(R_+\to T_+)\subset bR_+\).
For \(br\in I\) we have \(r\in\delta R_++I\), so \(I=bI=0\)
by the universal relation and Nakayama. Killing both partners
gives \(D/(\delta)\). Iterate on every subset of primes.
Old roots give free base change, so the
\hyperref[lem:exactcuts]{exact-pair lemma} identifies every
mixed quotient with its integral image as in Theorem C.
Conversely, under \hyperref[th:branches]{Theorem C} the old
kernel is known independently. Killing \(b\) in an upper
isomorphism gives the lower map with a monic quadratic adjoined.
Comparing the free bases \(1,U\) proves descent.
\end{proof}

\phantomsection\label{par:scalar41}

\paragraph{The distinction at a scalar prime.}
At \(431\) take the field \(y^3-y-8=0\). Frobenius is a
transvection at \(7,13\) and scalar at \(41\). Here are the
dimensions and types of the reductions of the integral images.
\[
\begin{array}{c|c|c|c}
 \text{level}&\text{new at}&\dim&\text{type}\\ \hline
 431\cdot7\cdot13&\varnothing&64&3\\
                 &7\text{ or }13\text{ separately}&32&3\\
                 &7,13&16&3\\
 431\cdot41&\varnothing&52&3\\
           &41&44&9
\end{array}
\]
At \(41\), \(K=(0:\delta_{41})\) has dimension \(44\) and
\(\m K\) dimension \(41\). It needs three generators.
Both principality and type preservation fail.

The checker \texttt{check\_squarefree\_431.py} cuts by \(T_3+1,T_5+1\)
to dimensions \(8065,376,128\) and \(3025,136,104\), respectively.
With indices \(2,3,5,7,13\) and also \(17,23,41\) in the second
case, the generated algebras reach half the final dimensions.
Compute each socle by the joint kernel of the shifted generators
modulo the indicated \(\delta_q\)'s. At \(39221\) the checker
also tests the nine combinations of old, new and fixed-sign
equations in Section~\ref{ch:13} in both orders modulo two.
It lifts generators of \((0:\delta_q)/\m(0:\delta_q)\).
Their identification with inertia uses Theorem C.

\paragraph{How far from a free lattice?}
Let \(H_Q\) be the localised \(H^1(X_0(N\prod_{q\in Q}q),\cO)\).
Its generic rank over the full order is two. Write \(h\) for twice
the residual multiplicity at the base.

\begin{theorem}[Integral cohomology under transvection raises]\label{th:cohraise}
In Theorem C take \(t\) transvection primes and no others. For
any mixed image \(T'\) there, let \(H'\) be the projection of
\(H_Q\) onto the corresponding rational summand. Then
\[
 H_Q\otimes_T T'=H',\qquad \operatorname{Tor}_i^T(H_Q,T')=0
 \quad(i>0),\qquad \beta_i^{T'}(H')=\beta_i^B(H_\varnothing)
 \quad(i\ge0).
\]
Here \(\beta_i\) counts generators in degree \(i\) of a minimal
free resolution. Both the top and the socle of \(H'/2H'\)
have dimension \(h\) over \(k\). On the common quotient \(R=k[(C_2)^Q]\),
\(H'\otimes_{T'}R\simeq R^h\). Thus every \(T'\)-linear map
\((T')^2\to H'\) misses at least \((h-2)2^t\) dimensions
modulo two, with this minimum attained after passage to \(R\).
If \(s\) of the added \(U_q\)'s are omitted from the generating
operators of the full order, \(H_Q\) needs exactly \(h2^s\)
generators over the resulting suborder.
\end{theorem}
At \(431\) and \(212651\) the Betti numbers are \(4,8,24,72,\ldots\).
Every full-rank free pair therefore has \(\cO\)-colength at least
\(2^{t+1}\) although the full multiplicity stays two. See P12 for
the proof and the distinction between full and omitted operators.

\section{Changing ramification}\label{ch:12}
In Section~\ref{ch:11} each added prime divided the level once. Here
we allow its square. We fix the residual representation and
ask which integral congruences survive when we admit ramified
quadratic twists. The first example, at level \(67\), shows why
agreement along every edge of a square of twists is insufficient.
The congruence around the square determines a mixed product
after reduction. We then compare this calculation with a cubic
example and ask what a change of level can do for the integral
lattice and the dual Selmer group.

At \(67\) the choice of deformation problem matters.
\begin{center}
\begin{tabular}{@{}rll@{}}
\toprule
Level & Deformation object & Proof\\\midrule
\(67\) & characteristic-zero point quotient & \booklink{cor:change67}{One twist}\\
\(67\cdot7^2\) & characteristic-zero point quotient & \booklink{cor:change67}{One twist}\\
\(67\cdot7^2\cdot23^2\) & characteristic-zero point quotient & \booklink{cor:square67}{Four branches}\\
\(67\) & full refined ordinary ring & \booklink{cor:icosa}{Section~\ref{ch:14}}\\
\bottomrule
\end{tabular}
\end{center}
Here we determine the integral order in the product of the
point fields. Agreement on points leaves open the possibility
of infinitesimal directions in the kernel.

\subsection{The initial block at level 67}

\begin{corollary}[Level 67]\label{cor:67}
For each root \(\alpha\) of \(x^2+x+1\) in a splitting residue
field \(k\), there is precisely one full residual system at
\(\Gamma_0(67)\) with \(T_7=\alpha\). Its algebra is
\(k[u]/(u^2)\), \(u=U_{67}-1\). There is one characteristic-zero
line of each Fricke sign in that class.
\end{corollary}
\begin{proof}
The space has dimension five by the genus formula (index 68,
two cusps, no elliptic points of order two and two of order three).
It is entirely new. The only finite input needed is
\[
 \det(x-T_7)=x^5+2x^4-13x^3-16x^2+31x+22
             \equiv x(x^2+x+1)^2\pmod2 .
\]
Each indicated generalised eigenspace therefore has dimension two.
Take \(l=7\), since \((-67/7)=-1\) and \(X_1(469)\) maps
nontrivially to \(X_1(67)\), of genus greater than one.
By Theorem~\xref{I.1}{th:criterion} each residual system in this space
uses at least two dimensions. Hence there is just one. Its algebra
is free of rank one over the group ring of the involution, so the
map from the group ring is faithful and an isomorphism by dimension.
The traces exclude all the natural cubic representations of Section~\xref{I.1}{sec:cubicsigns}.

\emph{Verification of the polynomial.}
Here is a short coefficient calculation independent of any
residual decomposition. Put \(q(x,y)=x^2+xy+17y^2\), let
\(Q=q\oplus q\) on \(\Lambda=\Z^4\) and write \(B_Q\) for its
polar form. Take \(\Lambda\) and the four lattices
\[
 \{x\in\Lambda:B_Q(x,v)\equiv0\bmod p\}+\Z v/p,
 \quad
 \begin{array}{c|c}
 p&v\\\hline
 2&(0,1,2,1)\\
 2&(0,1,1,2)\\
 3&(0,1,1,0)\\
 5&(0,1,2,11)
 \end{array}
\]
in this order. The Gram matrix of \(\Lambda\) consists of two
blocks \(\left(\begin{smallmatrix}2&1\\1&34\end{smallmatrix}\right)\).
The displayed \(v\) are primitive modulo \(p\) with \(p^2\mid Q(v)\).
The index-\(p\) restriction and index-\(p\) enlargement preserve
determinant \(67^2\) and give integral \(Q\). Locally at 67
nothing changes. At every other prime the new lattice is unimodular,
so its dual also has integral norm there. Hence the scaled inverse
Gram matrix at level 67 is even integral. The five theta series
have weight two and trivial character by \cite[\S2]{I.2-Rouse}.

Apply \(T_2-3\) to each series to obtain cusp forms by the cusp
calculation above, valid also for the good prime 2 in characteristic
zero. Let \(Q_0,Q_7\) have rows the coefficients 1 through 5 of
these forms and of their \(T_7\) images respectively. Counting
through \(2\cdot7\cdot5=70\) and using
\(a_n(T_r f)=a_{rn}(f)+r a_{n/r}(f)\), with nonintegral indices
zero, gives \(\det Q_0=155648\) and the polynomial above as
\(\det(xQ_0-Q_7)/\det Q_0\). Thus the forms are a basis over \(\Q\).
The calculation in \texttt{check\_sign\_freeness.py} takes the
quotient of determinants before reducing the polynomial.
\end{proof}

\paragraph{What changes when we allow ramification at 7?}
Keep the residual representation fixed. In weight two with trivial
character, pass from level \(N\) to \(49N\), retaining the residual
system away from 7 and taking the summand with residual \(U_7=0\).
The same change produces a new quadratic product for two different
residual images. A tame generator at 7 acts by the scalar
\(1+v\). Write \(T_3^0,T_3^+\) for the lower and upper
operators, with the lower block embedded diagonally.
\begin{center}
\begin{tabular}{@{}clcl@{}}
\toprule
Image & Levels & Lengths & Nonzero product modulo 2\\
\midrule
\(S_3\) & \(4481\to219569\) & \(8\to16\)
  & \(vT_3^0=T_3^+-T_3^0\)\\
\(A_5\) & \(67\to3283\) & \(2\to4\)
  & \(v(U_{67}-1)\)\\
\bottomrule
\end{tabular}
\end{center}
In the first row the product survives modulo the radical cube.
In the second it spans the radical square. The cubic comparison
uses a refined universal deformation ring (Corollary~\ref{cor:change4481}).
For \(A_5\) the point quotient suffices here
(Corollary~\ref{cor:change67}). Corollary~\ref{cor:icosa}
also proves the refined integral comparison.

Let \(B\) be the lower integral Hecke block and \(A_0=B/2B\).
The two ways to lift each eigenform are to remove the coefficients
at multiples of 7 or to twist by the quadratic character modulo 7.
Theorem~\ref{th:transport} determines exactly how the resulting
branches meet. The two entries of an integral pair must agree
in \(A_0\), and every such pair occurs. Evaluating \(a+bv\)
on the two branches gives \((a,a-2b)\).

\begin{center}
\begin{tikzpicture}[x=1.09cm,y=1cm,font=\small,
  map/.style={-{Stealth[length=2mm]},draw=ink,line width=.65pt},
  lab/.style={font=\small\itshape,text=ink,inner sep=2pt,fill=white}]
  \node[fill=ink!6,draw=ink!65,line width=.5pt,inner xsep=12pt,
    inner ysep=7pt,align=center] (ring) at (0,0)
    {\textcolor{ink}{\textbf{Integral order}}\\[4pt]
     \(B\times_{A_0}B\)\\[3pt]\(v=(0,-2)\)};
  \draw[map] (ring.east) -- (3.0,0) |- (5.35,.85);
  \draw[map] (3.0,0) |- (5.35,-.94);
  \node[lab] at (4.11,1.15) {invert \(2\)};
  \node[lab] at (4.11,-.64) {modulo \(2\)};
  \node at (9.14,.85) {\(B[1/2]\)};
  \node at (6.84,.85) {\(B[1/2]\)};
  \node at (7.99,.85) {\(\times\)};
  \node[text=ink] at (6.84,1.42) {untwisted};
  \node[text=ink] at (9.14,1.42) {twisted};
  \node at (6.84,.28) {\(v=0\)};
  \node at (9.14,.28) {\(v=-2\)};
  \draw[ink!40] (5.67,-.19) -- (10.34,-.19);
  \node at (8,-.94) {\(A_0\oplus vA_0,\qquad v^2=0\)};
\end{tikzpicture}
\end{center}
Why does \(v\) survive reduction? Its two coordinates are even,
but its half \((0,-1)\) fails the congruence. More generally
\((0,-2x)\) is twice an element of the order exactly when
\(x\in2B\). Thus \(v^2=-2v\) becomes zero modulo 2 while
\(vA_0\) retains a full copy of the lower block. Multiplying
a basis of the lower cotangent space by \(v\) gives independent
quadratic products.

Now also allow ramification at 23 for the \(A_5\) system.
Pairwise congruences modulo 2 miss one condition. The alternating
sum around the square of twists must belong to \(4B\).
For \(T_5\) the branch sum is \(4T_5^0\) in \(B\).
The four level operators give a difference \(\Delta T_5\) in
the upper order. It retains a quadratic term and a cubic
correction modulo 2 (Corollary~\ref{cor:square67}).

\Needspace{11\baselineskip}
\subsection{Changing ramification at several primes}\label{sec:change}

Suppose we allow ramification at two new primes. Do we get
the same integral algebra in either order? Even if we know the
congruence for each pair of neighbouring branches, how can we
tell which quadruples occur? We answer both questions without
requiring a presentation of the original ring.

Let \(k\) be finite of characteristic two and put \(\cO=W(k)\).
Fix an absolutely irreducible residual representation of \(G_\Q\)
over \(k\) and cyclotomic determinant for the lifts. Let \(Q\)
be a finite set of primes such that for every \(q\in Q\)
\[
 q\equiv3\pmod4,\qquad
 \bar\rho\text{ is unramified at }q,\qquad
 \Tr\bar\rho(\operatorname{Frob}_q)\ne0.
\]
Write \(\epsilon_q\colon G_\Q\to\Z/2\) for the additive character
of \(\Q(\sqrt{-q})\). Thus \((-1)^{\epsilon_q(l)}=(l/q)\)
at primes \(l\ne q\), including 2. Its only finite ramified
prime is \(q\). In particular \(\epsilon_q(2)\) is 1 for
\(q\equiv3\bmod8\) and 0 for \(q\equiv7\bmod8\).

Let \(R_0\) represent a problem unramified at every \(q\in Q\),
with strict equivalence as above. For \({Q^{\prime}}\subseteq Q\) allow
arbitrary ramification at the primes in \({Q^{\prime}}\), giving the
problem denoted by \(R_{Q^{\prime}}\), with \(R_\emptyset=R_0\).
Assume all remaining conditions, including any refinements
and the condition at infinity, are stable under the twists
\(z^{\epsilon_q}\) for every \(q\in Q\) and every \(z\equiv1\)
with \(z^2=1\) over Artinian local coefficient rings. This
holds in Section~\xref{I.1}{sec:deform} with the refinement transported as below.
The twist preserves the determinant and is unramified at the
primes dividing \(N\). No sign at infinity is prescribed.

\Needspace{8\baselineskip}
\begin{theorem}[Simultaneous changes of ramification]\label{th:transport}
For a coefficient algebra \(\mathcal A\) put
\[
 C_{Q^{\prime}}(\mathcal A)=\mathcal A[v_q:q\in {Q^{\prime}}]/(v_q^2+2v_q:q\in {Q^{\prime}}),\qquad \delta_q=1+v_q.
\]
Then \(R_{Q^{\prime}}\simeq C_{Q^{\prime}}(R_0)\) for every \({Q^{\prime}}\subseteq Q\).
Restoring unramifiedness at \(Q\setminus {Q^{\prime}}\) gives the split map
\(R_Q\to R_{Q^{\prime}}\) setting \(v_q=0\) for \(q\notin {Q^{\prime}}\).
The same formulas hold for the quotients detected by
characteristic-zero points, provided the lower points are
nonempty and the conditions away from \(Q\) are twist-stable.
Such a quotient means the image in the product of the rings
of integers of finite coefficient extensions over all the
indicated points.

For the Hecke assertion take weight two, trivial character and
odd prime level \(N\notin Q\). Let \(\mathcal T_0\) be a full
integral block with this residual representation. At
\(M_{Q^{\prime}}=N\prod_{q\in {Q^{\prime}}}q^2\) retain the residual system away
from \({Q^{\prime}}\), including at 2 and \(N\), with residual \(U_q=0\)
for \(q\in {Q^{\prime}}\). The resulting full integral block satisfies
\[
 \mathcal T_{Q^{\prime}}\simeq C_{Q^{\prime}}(\mathcal T_0),\qquad
 H_l^{Q^{\prime}}=H_l^0\prod_{q\in {Q^{\prime}}}\delta_q^{\epsilon_q(l)}
           \quad(l\notin {Q^{\prime}}),\qquad U_q=0\quad(q\in {Q^{\prime}}),
\]
where \(H_N=U_N\) and \(H_l=T_l\) at good primes.
In particular, writing \(\alpha\) for the ordinary unit root
when it exists, we have
\[
 \eta_{Q^{\prime}}=\prod_{\substack{q\in {Q^{\prime}}\\ q\equiv3\bmod8}}\delta_q,
 \qquad T_2^{Q^{\prime}}=\eta_{Q^{\prime}} T_2^0,\qquad \alpha_{Q^{\prime}}=\eta_{Q^{\prime}}\alpha_0 .
\]
Restriction to the lines unramified at \(Q\setminus {Q^{\prime}}\)
gives the same split map from the top level. A lower
comparison matching representations and local data extends
compatibly to every \({Q^{\prime}}\). On both sides, for a tame generator
\(\tau_q\) and a Frobenius lift \(g_q\) at \(q\in {Q^{\prime}}\),
\[
             \delta_q=\frac{\Tr\rho(\tau_q g_q)}{\Tr\rho(g_q)}.
\]

For \(\mathcal A\) without 2-torsion the branches of \(C_Q(\mathcal A)\) are
indexed by \(S\subseteq Q\), with \(v_q=-2\) on \(S\) and
zero off \(S\). Evaluation embeds the order in \(\prod_S \mathcal A\).
Its image consists exactly of the tuples satisfying
\[
 \Delta_D x:=\sum_{S\subseteq D}(-1)^{|D|-|S|}x_S
                  \ \in\ 2^{|D|}\mathcal A\qquad(D\subseteq Q).
\]
\end{theorem}

\begin{proof}
\emph{The local restriction.}
Fix \(q\in Q\). Over an Artinian coefficient ring the image of inertia is a
2-group since it reduces to 1. Wild inertia dies. Write \(F_q,S\)
for arithmetic Frobenius and a generator of the 2-part of tame
inertia. Then \(F_q S F_q^{-1}=S^q\). Residual Frobenius has distinct
eigenvalues, so after a faithfully flat unramified extension we may
diagonalise \(F_q\) with eigenvalues \(a,b\). By Cayley--Hamilton
write \(S^q=cS+dI\) with \(c\equiv q\equiv1\) in the residue field,
by reducing the polynomial remainder modulo \((X-1)^2\).
Both \(a/b-c\) and \(b/a-c\) are units. Thus \(S\) is diagonal,
each entry has order dividing \(q-1\), and its order is a power
of two. Since \(v_2(q-1)=1\) and \(\det S=1\), the two entries
agree. Scalarity descends, giving \(S=zI,\ z^2=1\).

\emph{Removing the ramification.}
Apply this calculation at each \(q\in {Q^{\prime}}\), writing the scalar
as \(z_q\). The character \(\epsilon_q\) is 1 on \(\tau_q\)
and zero on every \(\tau_l\) for \(l\ne q\) in \({Q^{\prime}}\).
Twisting by \(\prod_{q\in {Q^{\prime}}}z_q^{\epsilon_q}\) therefore kills
all the inertia actions. This gives a lower lift and the list
of scalars. The same twist reconstructs the original lift.
These operations are inverse on strict classes, naturally in
the coefficient ring. Setting \(z_q=1+v_q\) proves
representability and the formula for \(R_{Q^{\prime}}\). The sections
include the remaining variables. The twists commute and the
trace ratio reads the scalar independently of both choices,
since the denominator is a unit.

\emph{The refinement at 2.}
In Section~\xref{I.1}{sec:deform} twist \(\psi\) by the same unramified character
as \(\rho\). Its square is one, so both sides of the trace
equation acquire the same scalar, as does each factor of the
ordered equation separately. This transports the refinement
in both directions. Fixing its value in advance could destroy
twist stability.

For finite flatness let \(V\) be the underlying generic fibre
and \(z\) the twisting value on Frobenius. Over the unramified
quadratic extension take two copies of a finite flat model.
Descend their product with the two factors interchanged by the
nontrivial automorphism. In its generic fibre
\(x\mapsto(x,zx)\) embeds the twist of \(V\), since
\((zx,x)=(zx,z^2x)\). The schematic closure of the subgroup
is finite flat over \(\Z_2\) by torsion freeness. This requires
no extension of the scalar \(z\) to the chosen model.
On the Hecke side the formula for \(T_2\) follows from the
coefficient twist below. Multiplication by \(\eta_{Q^{\prime}}\) carries
the unit root of \(X^2-T_2^0X+2\) to that for \(T_2^{Q^{\prime}}\).

\emph{Recovering coefficients from branches.}
Write \(v_D=\prod_{q\in D}v_q\). The monic equations make
these squarefree monomials an \(\mathcal A\)-basis. Evaluation of
\(\sum_D b_Dv_D\) and inclusion--exclusion give
\[
 x_S=\sum_{D\subseteq S}(-2)^{|D|}b_D,\qquad
                   \Delta_D x=(-2)^{|D|}b_D .
\]
When 2 is a nonzerodivisor the divisibilities give unique
coefficients and hence suffice. The same divisibilities hold
on every face, since setting the fixed coordinates to 0 or
\(-2\) gives the same algebra in the remaining variables.
For one prime the order is
\(\mathcal A\times_{\mathcal A/2\mathcal A}\mathcal A\). For the point assertion take \(\mathcal A\) to be
the lower point quotient, which has no 2-torsion. Every sign
choice \(z_q=\pm1\) occurs above every lower point, and these
exhaust the lifts by untwisting. The injection just proved
therefore identifies the image on points before reduction.

\emph{Which lines survive?}
Work in characteristic zero over a common splitting field
at level \(M_Q\). The primitive system of each upper eigenform
has residual representation \(\bar\rho\) by the good traces,
Chebotarev and absolute irreducibility. The reduction of a stable
lattice is thus already irreducible. Applying the tame calculation
to its finite reductions gives trivial or ramified quadratic
scalar inertia at each \(q\in Q\). The conductor exponents are
zero and two respectively, since in the latter case there are
no invariants and the Swan conductor is zero. At these primes
away from 2, Carayol's compatibility \cite[\S0.7, Theorem A]{I.2-Carayol}
in the form of \cite[Theorem 3.1(d)]{I.2-DDT} identifies these
exponents with those in the primitive level.

For a primitive form \(f\) of level \(m\mid M_Q\) use the
basis \(f(dz)\), \(d\mid M_Q/m\), of its old space
\cite[Theorem 1.22]{I.2-DDT}. Each \(U_q\) acts on its own
divisor index, fixing all the others. At exponent two it
is zero by \cite[Theorem 1.27(d)]{I.2-DDT}. At exponent zero
the three indices \(1,q,q^2\) give characteristic polynomial
\(X(X^2-a_q(f)X+q)\). Only the simple zero survives since
the quadratic has unit constant term. With \(V_q f(z)=f(qz)\)
the surviving vector in this factor is
\[
                     (1-a_q(f)V_q+qV_q^2)f .
\]
Thus the simultaneous localisation lies in the actual kernel
of every \(U_q\). For forms of level \(N\) the product of these
depletions gives one line per eigenform.

Write \(\xi_q(n)=(n/q)\). Multiplication of coefficients by
\(\xi_q\) preserves the cusp space of level \(M_Q\).
Indeed, put \(P_a=\left(\begin{smallmatrix}1&a/q\\0&1\end{smallmatrix}\right)\).
The sum of translates by \(P_a\) weighted by \(\xi_q(a)\)
and divided by the Gauss sum gives this operation. For
\(\gamma=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)
\in\Gamma_0(M_Q)\) one has \(P_a\gamma P_{a'}^{-1}\in\Gamma_0(M_Q)\)
if \(a'\equiv D^2a\bmod q\), since \(q^2\mid C\) and
\(AD\equiv1\bmod q\). This permutation preserves the weights
and every rational translate vanishes at the cusps.

On the simultaneous kernel these twists are commuting
involutions, since the coefficients at multiples of every
\(q\in Q\) vanish. At \(l\ne q\) the twist multiplies the
eigenvalue by \(\xi_q(l)\), including at \(2,N\), by the
coefficient formulas. It preserves the residual system and
twists the Galois representation by the character of
\(\Q(\sqrt{-q})\), by quadratic reciprocity and the good traces.
It changes just the inertia choice at \(q\) among the primes
in \(Q\) and preserves the conductor at \(N\).

Untwisting at the whole ramified subset gives primitive level
\(N\), since \(N\) is prime and weight two has no cusp forms
at level one. The omitted residual \(T_q\)'s there are fixed
by \(\bar\rho\). Conversely twisting the depleted lower lines
by all subsets gives one line for every such choice, distinct
by inertia and invertibility of the twists. This accounts for
the entire localised space.

\emph{Recovering the integral order.}
Put \(B=\mathcal T_0\). The action on these lines is faithful
because the cusp lattice is torsion-free. Group the lines by
the twisting subset \(S\). The upper generators at \(l\notin Q\)
have entries \(H_l^0\prod_{q\in S}\xi_q(l)\), and \(U_q=0\)
for \(q\in Q\). This gives
\[
             \mathcal T_Q\subseteq C_Q(B)\subseteq\prod_S B .
\]
To reverse the inclusion we must recover every sign and also
the missing lower operators \(T_q^0\). Choose \(g_q\) with
\(\epsilon_q(g_q)=0\), adjusting by \(\tau_q\) if necessary.
In the product of branches the upper traces are
\[
 L_q=\Tr\rho(g_q)=T_q^0\prod_{l\in Q\setminus\{q\}}
                   \delta_l^{\epsilon_l(q)},\qquad
 \Tr\rho(\tau_qg_q)=\delta_q L_q .
\]
In particular \(L_q\) need not be diagonal. Both traces belong
to \(\mathcal T_Q\). For each power of 2 reduce the finitely
many representations simultaneously on stable lattices.
Chebotarev gives a good prime whose Frobenius has the prescribed
conjugacy class in this finite image. Its operator approximates
the entire tuple of traces to that precision. The Hecke order
is a finite \(\cO\)-module, hence closed in the product of
coefficient rings.

Each \(L_q\) is a unit of the local order by the residual trace
hypothesis. Division gives all the \(\delta_q\) before we
need any diagonal \(T_q^0\). Now remove the signs from the
\(L_q\) and from the upper operators away from \(Q\).
This recovers every diagonal generator of \(B\), proving equality.
The trace ratios agree with the deformation parameters and
twisting the lower representation gives the stated operators.

For \({Q^{\prime}}\subseteq Q\) restriction to \(S\subseteq {Q^{\prime}}\) sets
the other variables to zero. The corresponding lines are the
depletions of the level \(M_{Q^{\prime}}\) lines at \(Q\setminus {Q^{\prime}}\).
At a removed prime \(q\) it is the restriction of \(L_q\)
that gives the good operator at \(M_{Q^{\prime}}\). The upper \(U_q\)
remains zero. Thus both the projections and the coordinate
sections compose independently of the order of the changes.
\end{proof}

\subsection{Four branches over level 67}

Fix \(k=\F_4\) and a class of Corollary~\ref{cor:67} with
\(T_7=\alpha\) residually. Let \(B=\mathcal T_0\) be its integral
block at 67. For \(Q=\{7,23\}\) the four levels, in the order
\(\emptyset,\{7\},\{23\},Q\), are \(67,3283,35443,1736707\).
We use this order for the branches as well.

For \({Q^{\prime}}\subseteq Q\) let \(B_{Q^{\prime}}\) be the quotient detected by
integral characteristic-zero lifts with cyclotomic determinant,
ramification allowed only at \(2,67,\infty\) and the primes of
\({Q^{\prime}}\), and inertia trace 2 at 67. Require crystallinity at 2
with Hodge--Tate weights \(0,1\), giving the cyclotomic
character weight one.

\paragraph{The characteristic-zero point quotient.}
We first identify the lower order. Write \(B_0=B_\emptyset\),
\(B_+=B_{\{7\}}\) and \(v=v_7\) for the one-prime problem.

\begin{corollary}[An \(A_5\) system at 67]\label{cor:change67}
The residual image is \(A_5\). The characteristic-zero point
quotient \(B_0\) is the integral full Hecke block at 67.
After allowing ramification at 7, the characteristic-zero point
quotient \(B_+\) is the integral full block at 3283 with residual
\(U_7=0\) from Theorem~\ref{th:transport}. Reducing the map
\(B_+\to B_0\) modulo 2 gives
\[
 k[u,v]/(u^2,v^2)\longrightarrow k[u]/u^2,\qquad
      u=U_{67}-1,\qquad v\longmapsto0 .
\]
In particular \(uv\ne0\) spans the square of the upper radical.
\end{corollary}

\begin{proof}
\emph{Two traces determine the image.}
Use the same five cusp forms \(f_i\) and matrices \(Q_0,Q_7\)
as in Corollary~\ref{cor:67}. Put \(A=Q_7Q_0^{-1}\) and write
\(h_n=(a_n(f_i))_{i=1}^5\) as a column. The counts through 70
already give \(h_{23}=(-8,-28,26,24,-6)^t\), and \(h_1,h_5\)
are columns of \(Q_0\). Direct multiplication gives
\[
 \begin{aligned}
 171h_{23}&=(4A^4+66A^3+50A^2-878A+47I)h_1,\\
 171h_5&=(-28A^4-63A^3+220A^2+332A+70I)h_1 .
 \end{aligned}
\]
Indeed \(A\) carries the column of forms to their \(T_7\)
images. Taking the linear combination for each normalised
eigenform gives the corresponding identities for \(171T_{23}\)
and \(171T_5\) as polynomials in \(T_7\). We may reduce both identities since \(171\) is odd.
In particular \(T_5\equiv T_7^3\bmod 2\), so the residual
traces at \(5,7\) are \(1,\alpha\), respectively.
The determinant is one. The characteristic polynomials
\(X^2+X+1\) and \(X^2+\alpha X+1\) show that the two
Frobenius elements have orders three and five, since the
second polynomial divides the fifth cyclotomic polynomial.

All traces lie in \(\F_4\) by Corollary~\ref{cor:67} and
Chebotarev. If the two elements preserved a common line
over \(\overline{\F}_2\), their product would act on it by
a scalar \(\xi\) of order fifteen. But \(\xi+\xi^{-1}\in\F_4\)
would imply \(\xi^4=\xi\) or \(\xi^{-1}\), impossible.
Thus the representation is absolutely irreducible. Finite-field
descent puts its image in \(\mathrm{SL}_2(\F_4)\simeq A_5\).
Its order is divisible by fifteen. A subgroup of order fifteen
would be cyclic by the Sylow counts, and an index-two subgroup
would be normal. Neither exists in \(A_5\).

\emph{Which deformation quotient?}
We first determine the points, then their integral order.
The first step uses modularity of individual lifts. The second
uses a trace with eigenvalues differing by twice a unit.
Each lower lift is irreducible
by its reduction and odd by its determinant. Its residual image
is nonsolvable and modular. Hence \cite[Theorem A]{I.2-Tung} applies.
The possible twist in that theorem is a character. It is
de Rham at 2, as a subrepresentation of the Hom between
the two de Rham representations. The weight difference forces
the form to have weight two. Comparing determinants now shows
that the square of the character has finite order, so the twist
can be absorbed in a newform with trivial character.

At the coefficient prime 2 use \cite[Theorem 1]{I.2-Saito}.
Crystallinity gives unramified Weil--Deligne parameter with
zero monodromy, hence level prime to 2. The base field has
degree one, so the additional hypothesis in even degree is
vacuous. Away from 2 use \cite[Theorem 3.1(d)]{I.2-DDT}.
At 67 the inertia matrices are unipotent, as they have trace 2
and determinant one. Tame unipotence gives conductor exponent
at most one. Thus the primitive level is 67. Conversely both
lower eigenlines are crystalline at 2 by the same compatibility
and have unipotent inertia at 67 by \cite[Theorem 3.1(e)]{I.2-DDT}. Restricting
to the chosen residual representation picks out exactly the class
of Corollary~\ref{cor:67}, by the trace at 7.

It remains to identify the integral order inside these two
lines. Traces generate the unrefined universal ring
by trace descent (Lemma~\xref{I.1}{lem:fourmat}) and the cotangent
argument of Section~\xref{I.1}{sec:deform}. Thus \(B_0\) is the order generated by good traces,
by Chebotarev. One can take all the points over coefficient
extensions. A stable lattice reduces to the specified representation
after extending the residue field, and a basis lifting a residual
identification gives matrices over the inverse image of \(k\)
in the larger ring of integers. In particular both eigenlines
give points.

The characteristic polynomial already used at 67 factors as
\[
      (X+2)(X^2-X-1)(X^2+X-11).
\]
Each quadratic has one root reducing to \(\alpha\) in \(\cO\).
Those roots differ by twice a unit. Indeed at the first root
\(r\) the second polynomial has value \(2(r-5)\), and its
other root has distinct reduction. Thus \(\cO[T_7]\) consists
of all pairs in \(\cO^2\) agreeing modulo 2. The full integral
block lies inside that order, since both lines have the same
residual system. Hence \(B_0=\mathcal T_0\). Applying
Theorem~\ref{th:transport} gives \(B_+=\mathcal T_+\).
Finally \((67/7)=1\), so the lower sign is unchanged.
By Corollary~\ref{cor:67} the lower fibre is \(k[u]/u^2\).
The basis \(1,v\) over this fibre gives the stated product.
\end{proof}

This proof concerns the image on characteristic-zero points.
Section~\ref{sec:icosa} bounds infinitesimal lifts for the
finite flat ordinary problem. We make no integral comparison
for the unrestricted ring.

\paragraph{The square of twists.}
The same four subsets index two different operations.
For a level indexed by \({Q^{\prime}}\), the coordinate section
\(\iota_{Q^{\prime}}\colon\mathcal T_{Q^{\prime}}\hookrightarrow\mathcal T_Q\)
of Theorem~\ref{th:transport} puts the operator \(T_5^{Q^{\prime}}\)
in the common upper order. For a branch indexed by \(S\),
evaluation sends an element \(t\) of that order to
\(x_S(t)\in B\). We compare the four level operators by
inclusion--exclusion in \(\mathcal T_Q\). Put
\[
 \Delta T_5 :=
 T_5^Q-\iota_{\{7\}}(T_5^{\{7\}})
      -\iota_{\{23\}}(T_5^{\{23\}})
      +\iota_\emptyset(T_5^\emptyset).
\]
What survives if we reduce this element modulo 2 in the upper
order instead of reducing its four branch values separately?

\begin{corollary}[A square over level 67]\label{cor:square67}
For this \(A_5\) system the characteristic-zero point quotient
\(B_Q\) and the full integral Hecke block \(\mathcal T_Q\) at
\(1736707\) with residual \(U_7=U_{23}=0\) are the same order
in \(B^4\). It consists exactly of tuples whose neighbours
agree modulo \(2B\) and whose branch values satisfy
\[
       \Delta_Q x=x_{7,23}-x_7-x_{23}+x_\emptyset\in4B .
\]
With \(u=U_{67}^0-1\) in the diagonal
copy of \(B\), \(v=v_7\) and \(w=v_{23}\), the special fibre is
\(k[u,v,w]/(u^2,v^2,w^2)\).

For \(a=T_5^\emptyset\) in the diagonal copy of \(B\), we have
\[
 \Delta T_5=avw,\qquad
 \Delta T_5\equiv vw+\alpha uvw\pmod{2\mathcal T_Q}.
\]
\end{corollary}

\begin{proof}
\emph{The two inputs at level 67.}
Corollary~\ref{cor:change67} establishes the residual image
and the comparison at 67 independently of the twist at 23.
By the coefficient identities in that proof,
\(T_{23}\equiv1\bmod 2B\), so 23 satisfies the trace hypothesis.

Order the lines by the factors \(X^2-X-1,X^2+X-11\) of the
\(T_7\) polynomial. Then
the polynomial for \(T_5\) gives \(a=T_5^\emptyset=(1+2r,-3)\),
where \(r^2-r-1=0\) and \(r\equiv\alpha\bmod2\). The two
\(U_{67}^0\) signs are opposite, so \(u\) is represented by
either \((-2,0)\) or \((0,-2)\), equal modulo \(2B\).
Subtracting the diagonal \((-3,-3)\) from \(a\) gives
\((2(r+2),0)\). Hence \(a\equiv1+\alpha u\bmod 2B\).

\emph{The integral square.}
Apply Theorem~\ref{th:transport} to \(B\). The two edge
congruences at \(\emptyset\) and the condition modulo \(4B\)
imply the other two edge congruences. Since \((7/23)=-1\)
and \((23/7)=1\), the traces used to recover the signs are
\(L_7=T_7^0(1+w)\) and \(L_{23}=T_{23}^0\).
Also \(U_{67}^Q=U_{67}^0(1+w)\), which explains
the diagonal convention for \(u\).

\emph{Two alternating sums.}
Both characters negate \(T_5\), since \((5/7)=(5/23)=-1\).
In \(\mathcal T_Q\) the four level operators give
\[
 \Delta T_5=a\big((1+v)(1+w)-(1+v)-(1+w)+1\big)=avw .
\]
The last row takes this difference down each column.
The last column takes the alternating sum across each row in \(B\).
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{l|rrrr|r}
 t & x_\emptyset & x_7 & x_{23} & x_{7,23} & \Delta_Q x(t)\\ \hline
 \iota_\emptyset(T_5^\emptyset) & a&a&a&a&0\\
 \iota_{\{7\}}(T_5^{\{7\}}) & a&-a&a&-a&0\\
 \iota_{\{23\}}(T_5^{\{23\}}) & a&a&-a&-a&0\\
 T_5^Q & a&-a&-a&a&4a\\ \hline
 \Delta T_5 & 0&0&0&4a&4a
\end{array}
\]
The tuple \(x(\Delta T_5)\) vanishes modulo \(2B\) in every entry.
Its only possible half, \((0,0,0,2a)\), passes every
edge test and fails the condition modulo \(4B\) since \(a\)
is a unit. Thus \(\Delta T_5\) survives modulo \(2\mathcal T_Q\).
The squarefree basis gives Hilbert function \((1,3,3,1)\).
Substituting \(a\equiv1+\alpha u\bmod 2B\) gives the nonzero
quadratic \(vw\) modulo the radical cube and its cubic correction
\(\alpha uvw\), both from the original theta series.
\end{proof}

\Needspace{11\baselineskip}

\subsubsection{The same change over the real quadratic field}
Return to the field, curve and level of
\S\xref{I.1}{sec:hilbertfull}. The proof of the change of level
uses the trace ratio just established.

\Needspace{10\baselineskip}
\begin{corollary}[Changing Hilbert level]\label{cor:hilberttwists}
Let \(Q\) be any finite set of primes \(\mathfrak q\nmid2\mathfrak p\)
of \(F\) with \({\rm N}\mathfrak q\equiv3\bmod4\) and
\(\Tr\bar\rho({\rm Frob}_{\mathfrak q})\ne0\).
Allow arbitrary ramification at \(Q\) in the preceding problem.
At level \(\mathfrak p\prod_Q\mathfrak q^2\) take the same residual
system away from \(Q\), with residual \(U_{\mathfrak q}=0\).
Then
\[
 \mathcal R_Q\simeq\mathcal T_Q\simeq
 \mathcal T[v_{\mathfrak q}:\mathfrak q\in Q]/
 (v_{\mathfrak q}^2+2v_{\mathfrak q}:\mathfrak q\in Q).
\]
The rank is \(6\cdot2^{|Q|}\) and the special fibre has type
five. For instance \((4-w)\) gives rank twelve, while the
conjugate prime over 11 has zero residual trace.
\end{corollary}

\begin{proof}
A quadratic character ramified at just \(\mathfrak q\) among
finite primes exists by taking the quadratic residue symbol
of a totally positive generator of each ideal prime to
\(\mathfrak q\). Such generators exist and differ by unit
squares. The resulting narrow ray character has nontrivial
inertia by approximation. At infinity a sign twist preserves
parallel weight two and trivial central character.

The tame argument of Theorem~\ref{th:transport} uses only the
residue cardinality and nonzero residual trace. Untwisting the
scalar inertia actions and transporting the ordinary mark
therefore gives the asserted deformation ring, with flatness
preserved by the same unramified descent. There are infinitely
many eligible primes. The unique quadratic subfield of the splitting field
ramifies at \(\mathfrak p\) and so differs from \(F(\sqrt{-1})\).
Use a three-cycle and
nontrivial action on \(\sqrt{-1}\) in Chebotarev.

We detail the local Hecke assertion. Residual ramification at
\(\mathfrak p\) still forces a discrete-series factor there.
At each added prime, compatibility away from 2 and the scalar
inertia calculation on finite reductions show that a constituent
is spherical or its twist by the chosen quadratic character.
Indeed untwisting gives trivial inertia and zero monodromy,
and hence a spherical principal series. Untwisting globally
therefore recovers a lower constituent. Conversely all subsets
of twists occur by the following local computation.

Write \(q={\rm N}\mathfrak q\) and let \(\varpi\) be a uniformiser.
In the induced model for the spherical principal series the
three double cosets for the upper Borel and \(K_0(\varpi^2)\)
have representatives
\[
  1,\quad n=\begin{pmatrix}1&0\\\varpi&1\end{pmatrix},
  \quad j=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\]
according to the bottom row modulo \(\varpi^2\), up to a unit.
For inducing characters \(\mu,\nu\) in normalised induction,
sum right translations by
\(\left(\begin{smallmatrix}\varpi&b\\0&1\end{smallmatrix}\right)\)
over residue representatives \(b\). At \(1,n\) all terms reduce
to the first coset since \(1+\varpi b\) is a unit. At \(j\)
only \(b=0\) returns to its coset and all other terms reduce to
the middle one. The triangular action thus has eigenvalues
\(\sqrt q\,\mu(\varpi),0,\sqrt q\,\nu(\varpi)\), up to a
common normalising power of \(q\). The nonzero roots are
2-adic units by the good Hecke polynomial, so only the simple
zero survives. In the ramified twist the first and last cosets
have stabilisers with arbitrary unit determinant. On the middle
one the two diagonal residues of a stabilising triangular
matrix agree, so its determinant is a square modulo \(\varpi\).
This gives exactly one invariant line, supported on the middle
coset, with \(U_{\mathfrak q}=0\) by evaluation at \(n\).

The trace ratio of Theorem~\ref{th:transport} now recovers
each scalar \(1+v_{\mathfrak q}\) inside the upper order by
Chebotarev over \(F\). Removing these scalars from the operators
and the Frobenius traces at the omitted primes recovers the
diagonal lower order. This proves the integral assertion by
Theorem~\xref{I.1}{th:hilbertfull}. After reduction each added variable
squares to zero, so the socle is the old socle times the
product of all the added variables.
\end{proof}

At the original six points the normalised defect is four
(Paper 1, the integral calculation following Theorem~\xref{I.1}{th:hilbertfull}).
By Theorem A.2 of Paper 1 each twist factor increases the cotangent
and congruence lengths by the same amount. The defect therefore
remains four on every branch.

\subsection{Kernels and the cubic at 4481}
Removing one prime \(q\) gives a kernel \(I=v_q C_{Q\setminus\{q\}}(B)\),
free of rank one over the remaining ring with \(I^2=2I\).
For a subset \({Q^{\prime}}\), the kernel is the sum of the \(Bv_D\)
with \(D\not\subseteq {Q^{\prime}}\). For any of our lower local rings
let \(A_0=B/2B\)
and write \(\m_0,\m_Q\) for the radicals of \(A_0,C_Q(A_0)\).
Since each \(v_q^2=0\) in this fibre,
\[
       \m_Q^j=\bigoplus_{D\subseteq Q}v_D\,\m_0^{j-|D|},
       \qquad \m_0^i=A_0\quad(i\le0).
\]
The Hilbert series is multiplied by \((1+X)^{|Q|}\).
In degree two we get one copy of the old cotangent space for
each prime, and the independent products \(v_qv_l\) for
unordered pairs of distinct primes.

\emph{A different local condition.}
For a single prime write \(v=v_q\). Requiring trace 2 on
inertia imposes just \(2v=0\), since every inertia element
acts by 1 or \(1+v\). The resulting
ring is \(R_0[v]/(v^2,2v)\). Its kernel over \(R_0\) is a
square-zero copy of \(R_0/2\). This condition gives the same
characteristic-zero points as unramifiedness and the same
special fibre as unrestricted ramification. It explains why a
comparison on points alone cannot identify general deformation
rings.

There is a related auxiliary-level freeness and coinvariant
statement in \cite[Corollary 7.5]{I.2-KhWII}. Here the scalar
inertia calculation determines the multiplication. Its range
has a local boundary. If \(q\equiv1\bmod4\), the determinant-one
matrix
\(\operatorname{diag}(1+x,(1+x)^{-1})\) over \(k[x]/x^3\)
commutes with diagonal Frobenius and satisfies \(S^q=S\).
After splitting the eigenvalues it gives a local example scalar
modulo \(x^2\) but nonscalar modulo \(x^3\). Whether a given
global problem realises that second-order term is a separate
question.

For one added prime we use the subscript \(+\) for the upper
ring and write \(v\) for the single parameter.

\begin{corollary}[Changing the condition at 7 for the cubic at 4481]
\label{cor:change4481}
Keeping the conditions of Section~\xref{I.1}{sec:deform} away from 7, the
unramified and unrestricted problems at 7 give the integral full blocks at \(4481\) and \(219569\),
respectively, in the latter case with residual \(U_7=0\).
The upper special fibre has length 16 and Hilbert function
\((1,5,7,3)\). In the splitting of Theorem~\ref{th:transport}
the new quadratic products are \(vt,va,vb,vc\). In particular
\[
           T_3^{+}+T_3^{0}=vb\ne0 \pmod{\m_+^3}.
\]
\end{corollary}
\begin{proof}
The cubic is irreducible modulo 7, so the trace there is 1.
Apply Theorems~\xref{I.1}{th:comparison} and~\ref{th:transport}.
The lower generators \(t,a,b,c\) of Theorem~\xref{I.1}{th:real}
are read in the diagonal copy. In particular \(a=T_7^0-1\)
uses the recovered Frobenius trace, while \(U_7=0\).
The formula for the radical powers gives the Hilbert function
and the four products. Finally \((3/7)=-1\) and \(T_3^0=b\).
\end{proof}

\paragraph{A square detected at 2.}
At 4481 take \(Q=\{11,19\}\). The cubic \(x^3-17x-8\)
has no root modulo either prime, so both residual traces are
one. Both characters are nontrivial at 2. In the common order
at \(4481\cdot11^2\cdot19^2=195734561\), use the sections of
Theorem~\ref{th:transport} to form
\[
 \Delta T_2=T_2^Q-T_2^{\{11\}}-T_2^{\{19\}}+T_2^\emptyset
            =v_{11}v_{19}T_2^\emptyset .
\]
The same difference for the refinement is
\(v_{11}v_{19}\alpha_\emptyset\). The branch values of \(T_2^Q\)
are \(T_2^\emptyset,-T_2^\emptyset,-T_2^\emptyset,T_2^\emptyset\)
in subset order, with alternating sum \(4T_2^\emptyset\).
In the upper special fibre \(\Delta T_2\) is
\(v_{11}v_{19}+t v_{11}v_{19}\) with \(t=T_2^\emptyset+1\).
The terms have orders two and three by the monomial basis
and Theorem~\xref{I.1}{th:real}. Theorem~\xref{I.1}{th:comparison}
therefore gives this same product in the refined deformation
problem, without computing forms at the raised level.

This finishes the calculation of the new products. There
is a separate issue if one wants to use these primes in a
modularity argument. Does a prime that controls the integral
lattice also remove dual Selmer classes? The next proposition
shows why the two tasks require different local conditions.

\subsection{Integral specialisation and a limit on auxiliary primes}\label{sec:scalar}

For the cubic problem take \(N\) prime and one eligible \(q\)
as in Theorem~\ref{th:transport}. Write \(B=\mathcal T_0\) and
let \(S_0,S_+\) be the integral local cusp lattices, with
\(U_q=0\) upstairs. Let \(V=\operatorname{ad}^0\bar\rho\),
and let \(\mathcal L_v\subset H^1(G_v,V)\) be the local tangent
conditions of Section~\xref{I.1}{sec:deform} before dividing out changes of basis
of nonzero trace. Thus take cocycles satisfying the linearised
conditions with some variation of the refinement, modulo
trace-zero coboundaries. Use unramified conditions at good
odd primes and no condition at infinity. Denote by
\(H^1_{\mathcal L^\perp}(\Q,V^\vee(1))\) the classes orthogonal
to these spaces under the local cup products.

\begin{proposition}[Integral control and the scalar restriction]\label{prop:scalarcontrol}
There are integral module identifications
\[
  S_+\simeq S_0\otimes_{\Z_2}\Z_2[C_2],\qquad
  S_+/(\delta_q-1)S_+\simeq S_0 ,
\]
where the group generator acts by \(\delta_q\).
If \((N/q)=-1\), the actual level involution \(W_N\)
acts by \(W_N^0\delta_q\) and \(S_+\) is free over its
integral sign algebra as well. The restriction
of the dual Selmer group to the dual of the new ramified
tangent line at \(q\) is zero. At \(N=37087,\ q=11\)
both the sign assertion and a nonzero surviving dual class occur.
\end{proposition}

\begin{proof}
The coefficient pairing identifies each lattice with the
integral dual of its order. Indeed a functional over \(\Q_2\)
is represented by a cusp form and its values on the \(T_n\)
are exactly the coefficients, which test integrality.
Theorem~\ref{th:transport} gives \(B[C_2]\) upstairs.
The pairing taking the coefficient of 1 in a product identifies
the group ring with its integral dual. This proves both
identifications, with the second given in this basis by
augmentation. Dually the pullback of a lower functional along
the order quotient has the same value on both basis elements,
so the depleted lower copy is the norm submodule.
All lines are new at \(N\) by the conductor. Thus
\(W_N=-U_N\), giving the asserted action. Applying \(W_N^0\)
on the second copy conjugates this action to exchange of the
copies. The specialisation imposes \(W_N=W_N^0\).
The auxiliary diamond action on these trivial-character forms
is trivial. It is distinct from both the level sign and the
inertia scalar.

At \(q\) the quotient of the relaxed tangent space by its
unramified subspace is the line of \(\epsilon_q I\), by the
tame calculation. Its dual restriction on a class \(b\) is
\[
 b\longmapsto
 \operatorname{inv}_q\bigl(\epsilon_q\cup b(I)\bigr)
             =b(I)(\operatorname{Frob}_q)\in\F_2 .
\]
Here \(I\) is the identity matrix and the last equality uses
the unramified character paired with a class of odd valuation.
The same scalar cocycle exists globally. Away from \(q\)
it satisfies all the local tangent conditions, including
finite flatness with the transported refinement. Thus the
other local pairings vanish. Global reciprocity for the
scalar cup product forces this entry to vanish too. The
argument works separately at every added prime. This prevents
these relaxations from killing any old dual class. Compare the
primes of norm \(1\bmod 2^n\) in the nonsolvable setting of
\cite[Lemma 5.10]{I.2-KhWII}.

For \(x^3-x^2+28x+128\) at 37087 the unit calculation of
Section~\xref{I.1}{sec:units} gives residues \(7,7,7\) for the norm \(-1\)
fundamental unit \(\eta\). The cubic has no root modulo 11
and \(37087\equiv6\bmod11\) is a nonsquare. In the permutation
basis of Section~\xref{I.1}{sec:rows} identify \(V^\vee(1)\) with the same
permutation module by the dot product. Shapiro sends the class
of \(-\eta\) to a nonzero dual class, since a fundamental
unit is not a square up to sign. It vanishes at 2 by the
residues, and at infinity by positivity at the real place.
At good odd places both sides are unramified. At 37087 the
permutation module has a singleton and a two-letter orbit.
The singleton component of this dual class vanishes since
the norm is square and the ramified quadratic place contributes
a square residue to the norm. On the two-letter orbit the
primal character over the ramified completion is unramified
by the inertia trace equation on the exchanged coordinates
in Section~\xref{I.1}{sec:rows}. The dual unit is also unramified there. The
dot-product cup pairing is the sum of the local pairings on
the orbits, by Shapiro and corestriction. This proves the
claimed orthogonality.
\end{proof}

\Needspace{10\baselineskip}
\subsubsection{Two sets of auxiliary primes}\label{sec:aux}

In Proposition~\ref{prop:scalarcontrol} adding more scalar
primes cannot reduce the dual group. For the negative prime
discriminants of Theorem~\xref{I.1}{th:oct} we can compute this group
and use a different local condition to kill it.

\begin{theorem}[Class characters and auxiliary primes]\label{th:separateprimes}
Let \(K\) have discriminant \(-N\) with \(N\) prime and 2
split completely. For the local tangent spaces of Section~\ref{sec:scalar},
\[
 H^1_{\mathcal L^\perp}(\Q,V^\vee(1))
      \simeq\operatorname{Hom}(\operatorname{Cl}(K),\F_2).
\]
Write \(\rho_K\) for this dimension. At a completely split good
prime \(t\), relaxing to unrestricted ramification cuts out the
kernel of evaluation on the three primes above \(t\). For any
\(a\ge1\) one can kill the entire group with \(\lceil {\rho_K}/2\rceil\)
such primes \(t\equiv1\bmod 2^a\). This number is minimal among
completely split primes.

Let \(\mathcal U\) be such a set and let \(q\) be a separate prime of
Theorem~\ref{th:transport}, with \((N/q)=-1\).
At level \(M=N\prod_{t\in \mathcal U}t^2\) keep the residual system
away from \(\mathcal U\), retaining \emph{all} local factors at \(\mathcal U\).
At \(Mq^2\) also require residual \(U_q=0\). The full integral
orders and cusp lattices satisfy
\[
  \mathcal T_{Mq^2}=\mathcal T_M[C_2],\qquad
  S_{Mq^2}\simeq S_M\otimes_{\Z_2}\Z_2[C_2],\qquad
  S_{Mq^2}/(\delta_q-1)S_{Mq^2}\simeq S_M .
\]
The level involution \(W_N\) acts freely, and the dual group
for the relaxed problem including \(q\) remains zero.
\end{theorem}

\begin{proof}
Identify both coefficient modules with the permutation module
on the embeddings of \(K\), paired by the dot product as in
Section~\ref{sec:scalar}. Shapiro identifies a dual class with a quadratic
character of \(K\). Locally the pairing is the sum of Hilbert
pairings on the factors. We check the annihilators.

At infinity the dual character must split. At good odd primes
unramified classes annihilate exactly the unramified classes.
At 2 each of the three primal coordinates ranges over the
unit classes. Necessity follows from Section~\xref{I.1}{sec:rows}. Conversely
for any unit \(u\) the two components \(x^2=u^i\), \(i=0,1\),
with product \((i,x)(j,y)=(i+j\bmod2,xy/u^{ij})\)
give a finite flat extension killed by 2 with character
\([u]\). This realises a cocycle \([u]n_i\) for each of the
three rank-one nilpotents of Section~\xref{I.1}{sec:rows}, adding trivial factors
in the underlying four-dimensional binary module. Both ordered
factors vanish residually, and the trace equation holds with
refinement 1. Thus the dual characters at 2 must be unramified,
since the annihilator of units is the unramified line.

At \(N\) the singleton and the exchanged pair give respectively
\(\Q_N\) and a ramified quadratic completion. The inertia trace
condition is exactly that the primal character on the second
factor be unramified. Indeed for a transposition it reads the
sum on the exchanged pair, the value on the square of a tame
generator. Even powers have zero trace variation, and wild
inertia contributes nothing. The singleton is unrestricted.
The dual character must therefore vanish on the singleton
and be unramified on the second factor. The singleton condition
is automatic for an everywhere unramified character split at
infinity. Its Kummer class has positive square norm by parity
of all valuations. The unit part of the norm from the ramified
quadratic factor has square residue, after removing squares.
This proves the asserted identification by class field theory.

At \(t\) the enlarged tangent condition is full, so a dual
class must vanish locally. The three evaluations add to zero
by principality of \((t)\). For existence let \(E\) be the
normal closure of \(K\) and take a basis of \({\rho_K}\) class
characters. Over \(E\), adjoining the conjugate square roots
of their Kummer representatives gives Galois group a submodule
of \(U^{\rho_K}\), with \(U\) the sum-zero permutation plane. It is
all of \(U^{\rho_K}\). Indeed \(U\) is simple with endomorphism ring
\(\F_2\) by the transitive action on its three nonzero vectors
and their stabilisers. A proper submodule of this sum of
simples is killed by a nonzero combination of projections.
That would make a nonzero class character trivial over \(E\),
excluded as in Theorem~\xref{I.1}{th:oct}. The intersection over
\(E\) with \(E(\mu_{2^a})\)
is trivial, since the latter has trivial conjugation action
and \(U^{\rho_K}\) has no trivial quotient. Chebotarev now prescribes
any three evaluation columns of sum zero for a split prime
congruent to one. Group a dual basis in pairs, padding with
zero if needed, and take their sum as the third column.
This proves both existence and minimality.

It remains to check the integral assertion in the presence
of the other old spaces. Locally at \(t\) the residual action
is trivial, so wild inertia dies on every lift and the
conductor exponent is at most two. Decompose the characteristic-zero
cusp space by primitive systems, retaining each entire space
of divisor translates at \(\mathcal U\). The calculation of
Theorem~\ref{th:transport} applies on the separate \(q\)-index.
The zero branch there is precisely the depleted lower space,
and twisting gives the other branch. In fact twisting an entire
space multiplies the translate with divisor \(d\) by \((d/q)\)
as well as twisting its primitive form. Hence it intertwines
each \(U_t\) with \((t/q)U_t\), even on generalised eigenspaces.
Untwisting preserves all exponents away from \(q\), and the
exponent at \(N\) is one by residual ramification.

This gives the inclusion in \(\mathcal T_M[C_2]\) on whole
spaces. The two good trace tuples at \(g_q,\tau_qg_q\)
are scalar on each primitive space including its translates.
Chebotarev and closedness give both tuples integrally as
before, and their ratio gives \(\delta_q\). Removing this
sign recovers the lower generators including the full \(U_t\)'s.
Coefficient duality and \(W_N=-U_N\) now give the lattice
statements as in Proposition~\ref{prop:scalarcontrol}.
Finally an enlarged primal condition at \(q\) only decreases
the dual group. This proves the last assertion.
\end{proof}

For \((N,\mathcal U,q)=(37087,\{193\},11)\) the three class columns
are \(1\), \(0\), \(1\). For \((36191,\{257\},3)\) they are
\((1,1)\), \((1,0)\), \((0,1)\) in a suitable basis. The script
\texttt{check\_\allowbreak{}separate\_\allowbreak{}primes.py} verifies these columns.
Here unrestricted primes supply the dual restriction and
a separate scalar prime controls the lattice. No smoothness
of the unrestricted local rings or comparison with the full
old operators at \(\mathcal U\) follows from this argument.

\section{Integral sign lattices}\label{ch:13}\label{sec:localpairs}

\subsection{The lattice for the added signs}

Return to the notation of \hyperref[th:branches]{Theorem C}.
The quotient \(k[H]\) for the group of added signs already
detects a regular summand modulo two. To determine the whole
integral lattice, we remove the two old translates at each step.
The map doing this must respect the involution even though
\(U_q\) need not commute with it.

\Needspace{16\baselineskip}\phantomsection
\begin{corollary*}[Freeness for the added signs]\label{cor:addedsigns}
Under \hyperref[th:branches]{Theorem C}, put \(\cO=W(k)\),
\(t=|Q|\) and \(H=\langle W_q:q\in Q\rangle\).
Let \(L\) be the integral Hecke order new at all added primes or
its lattice of cusp forms with integral expansions. For
\(m=(\operatorname{rank}_{\cO} L)/2^t\) we have
\[
 L\simeq \cO[H]^m,\qquad
 L\Big/\sum_\chi L^\chi\simeq
   \bigoplus_{i=1}^{t}(\cO/2^i\cO)^{m\binom{t}{i}},
 \qquad L^\chi=\{x:hx=\chi(h)x\ \text{for all }h\in H\}.
\]
Thus the exponent is exactly \(2^t\). Fixing any subset of
these signs in the integral order gives the image on the
corresponding rational sign space, with no torsion.
At prime base level \(p\) of residual conductor \(p\) and image
\(A_5\), all conclusions also hold with \(W_p\) included and
\(t\) replaced by \(t+1\).
\end{corollary*}

\begin{proof}
\emph{Before imposing newness.}
At each sublevel use the good projector, including \(T_2\),
then the original level marks. Each added prime has only one
residual root, on newforms and both old translates. All the
added involutions commute with the good operators and with
the marks at the original primes, by the coprime double cosets.
Thus the required full cusp lattice is a summand for their action.

Choose a large \(l\equiv3\bmod4\) with \((q/l)=1\) at all
added primes and nonzero residual trace. Indeed the residual
field is unramified at two and at those primes, so it is disjoint
from the field generated by \(i\) and their square roots.
A nonidentity element of odd order has nonzero trace here.
Such an element exists since an irreducible two-dimensional
image in characteristic two cannot be a \(2\)-group.
Chebotarev gives \(l\). In the \(A_5\) case we can prescribe
\((p/l)=1\) as well since the image has no abelian quotient.
Here residual ramification forces \(p\)-newness and \(U_p=-W_p\).
Apply Theorem~\xref{I.1}{th:criterion} to the resulting group. The
full cusp summand is free modulo two and a lifted basis gives
integral freeness by Nakayama and equal ranks.

\emph{Removing an old pair integrally.}
Write \(M(Q,J)\) for the cusp lattice with newness imposed at
\(J\subseteq Q\), intersecting the rational subspace with the
integral lattice. Write \(G\) for the added sign group, optionally enlarged by
original involutions supported on primes forced new by the
residual conductor. For this step we require no freeness for
those original involutions. Take \(q\in Q\setminus J\), with
\(J=\varnothing\) if \(q\) is scalar and with the scalar prime
already in \(J\) if one is present and \(q\) is a transvection.
We claim a
\(G\)-equivariant exact sequence
\[
 0\to M(Q,J\cup\{q\})\to M(Q,J)\to
    \cO[\langle W_q\rangle]\otimes_\cO M(Q\setminus\{q\},J)\to0 .
 \tag{OP}
\]
By coefficient duality we need the old injection.
For transvections it is multiplication by \(\delta_q\) by
\hyperref[th:branches]{Theorem C}, even after the earlier
conditions. For the first scalar cut use the
\hyperref[lem:newquot]{one-prime lemma}. Dualising gives the
sequence, so only equivariance remains.

We must account for \(W_q\), which need not commute with
\(U_q\). The old lattice is the pair of translates
\(f(z)+qg(qz)\) of the lower lattice. Indeed on the old algebra
basis \(1,U_q\) over the lower image, the coefficient pairing
reads \(f,T_0f+qg\) with \(T_0=T_q^{(0)}\), an invertible change.
The involution \(W_q\) swaps the translates. At lower level \(M\)
one may use
\[
 \begin{pmatrix}qa&b\\Mq&q\end{pmatrix}
 =\begin{pmatrix}a&b\\M&q\end{pmatrix}
   \begin{pmatrix}q&0\\0&1\end{pmatrix},\qquad qa-Mb=1 .
\]
Earlier involutions act diagonally since both a representative at
level \(Mq\) and its conjugate by \(\operatorname{diag}(q,1)\)
represent the earlier involution at \(M\).
On these translates \(U_q\) has the matrix \(L\) of the
\hyperref[lem:newquot]{integral new quotient lemma}, as one
sees on expansions. That calculation factors \(\delta_q\)
as \(CG_0\) with \(C=\left(\begin{smallmatrix}-1&T_0\\0&-1\end{smallmatrix}\right)\)
and \(G_0\) the symmetric matrix with diagonal \(q+1\) and
off-diagonal \(T_0\). Use \(C^{-1}\delta_q\) for the last arrow
of (OP). The matrix \(G_0\) commutes with the swap, and the map
vanishes on the rational new part. This proves equivariance
on the rational space and hence on the lattice. Since \(C\)
is integral and invertible the map is still onto.

\emph{Passing to the new lattice.}
Impose the scalar prime first if present. Induct on the number
of new conditions in (OP), simultaneously at all sublevels.
The middle term is free by induction. So is the right term,
since the lower group omits just \(W_q\) and the two translates
give its regular factor. Thus the sequence splits over the
group algebra and the kernel is free since this algebra is local.
In particular the mixed order is free for the added signs
already required new: \(W_q=-U_q\) there, so coefficient duality
applies for these signs. Other old conditions just adjoin free
quadratic bases. The same holds with the original \(A_5\) sign
in the case stated.

On a regular module the inclusion of the sum of sign lattices
has matrix the tensor power of
\(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\).
Tensoring its Smith basis changes, with diagonal \(1,2\), gives
the stated multiplicities. The rank is positive by
\hyperref[th:branches]{Theorem C}. Restriction to a subgroup
remains free, so its sign quotient is torsion-free. The map to
the sign image becomes an isomorphism after inverting two and
is therefore already an isomorphism.
\end{proof}

In particular the simultaneous congruence exponent is unbounded
at fixed residual representation and multiplicity two, for example
over \(431\) with any number of inert added primes. This is the
quotient by the sum of the sign lattices. It does not assert a
congruence of this depth between individual eigenforms.

\Needspace{14\baselineskip}\phantomsection
\begin{corollary*}[Exact pairs with prescribed signs]\label{cor:signedcuts}
In \hyperref[th:branches]{Theorem C} take only transvection
primes. Choose at most one row at each prime, with \(\sigma=\pm1\).
\[
\begin{array}{c|cc}
  \text{condition}&a_q\ \text{to kill}&c_q\ \text{to multiply by}\\ \hline
  \text{old}& b_q&\delta_q\\
  \text{new}&\delta_q&b_q\\
  \text{new with }U_q=\sigma&U_q-\sigma&b_q(U_q+\sigma)
\end{array}
\]
Every pair stays exact after imposing any other chosen rows.
Let \(P\) project to the indicated rational subspace. Then
\[
  PT=T/(a_q)_q,\qquad
  T\cap PT[1/2]=\Big(\prod_q c_q\Big)T\simeq PT
\]
as \(T\)-modules. After reduction the product still gives
the joint annihilator. For \(s\) rows the resolution of
\(PT\) over \(T\) has series \((1-z)^{-s}\) in both settings.
In the prime-level \(A_5\) case of the
\hyperref[cor:addedsigns]{added-sign corollary} one may take
\(T\) throughout on a fixed original sign.
\end{corollary*}
\begin{proof}
Fix a prime \(q\) and impose the chosen rows away from \(q\),
initially omitting the sign in each signed new row. Write \(R\)
for this image, \(D=R/(b_q)\), \(E=R/(\delta_q)\). By the
\hyperref[lem:exactcuts]{exact-pair lemma} we have
\[
 0\to D\xrightarrow{\delta_q}R\to E\to0,\qquad
 0\to E\xrightarrow{b_q}R\to D\to0 .
\]
Let \(H\) be the group of signs still to be fixed away from \(q\),
including the original sign if prescribed. Both sequences are
\(\cO[H]\)-linear. Both \(D\) and \(E\) are free over this
ring by the \hyperref[cor:addedsigns]{added-sign corollary}:
the new conditions give freeness and each old root adds a free
quadratic basis. In fact \(E\) is free for \(H\times\langle W_q\rangle\).

Thus both sequences split over \(\cO[H]\). Tensoring with the
chosen character preserves both injections, even at two. Keep
the letters \(R,D,E\) for the resulting integral images and
drop the subscript \(q\) from \(b,\delta\). In particular
\(E\) is still free for its own sign.

Now in \(R\) put \(x=U_q-\sigma,\ y=U_q+\sigma\).
Since \(xy=\delta\), an element killed by \(x\) lies in
\(bR\simeq E\). In \(E\) the annihilators of \(x,y\) are
\((y),(x)\) by freeness. Thus
\((0:x)=byR\) and \((0:by)=xR\), the latter by pulling
\((x)\) back from \(E\). Also \(R/(x)=E/(x)\).
This proves exactness for every row after any subset of the
others. Multiplication by the partners, one at a time, identifies
the final quotient with the joint annihilator by the
\hyperref[lem:exactcuts]{same lemma}, also modulo two.
Rationally an old root cannot equal \(\pm1\), by the Weil bound.
Thus the joint annihilator over the fraction field is precisely
the chosen summand. Intersecting with \(T\) gives the asserted
integral support since \(T\) is torsion-free.
\end{proof}

\paragraph{What the periodic complexes preserve.}
For a Noetherian local ring \(R\) with residue field \(k\), put
\[
 P_k^R(z)=\sum_{i\ge0}\dim_k\operatorname{Tor}^R_i(k,k)\,z^i,
 \qquad
 \mathcal P(R)=P_k^R(z)\frac{(1-z)^{e(R)}}{(1-z^2)^{\operatorname{depth}R}},
\]
where \(e(R)\) denotes embedding dimension. We use the
residue-field theorem of Avramov, Henriques and \c Sega
\cite[\S3.1 and Theorem 6.1]{I.2-AHS}. A quotient by a regular
element or an exact zero-divisor preserves \(\mathcal P\).
In the latter case the two nonzero principal ideals are
each other's annihilators. The generator need not survive
modulo the square of the maximal ideal.

\Needspace{10\baselineskip}\phantomsection
\begin{corollary*}[Betti numbers under change of level]\label{cor:betti}
Suppose every added prime in \hyperref[th:branches]{Theorem C}
is a transvection prime. Let \(R\) be the special fibre of
any of its mixed images, including the full and simultaneous
new orders. Then
\[
      (1-z)^{e(R)}P_k^R(z)=(1-z)^{e(B/2B)}P_k^{B/2B}(z).
\]
In particular the full and simultaneous new special fibres
have identical residue-field Betti numbers. The normalised
formula persists on imposing any signs at primes required
to be new among the added primes.
\end{corollary*}

\begin{proof}
Every row of the \hyperref[cor:signedcuts]{signed table} is
exact modulo two. Hence each preserves \(\mathcal P\).
The full and new embedding dimensions agree since
\(\delta_q=(U_q-1)^2\) modulo two. To compare the all-old ring
with the base, adjoin successive roots \(1+X\). In the local
polynomial ring at \((\m,X)\), both \(X\) and the monic old
polynomial in \(1+X\) are regular nonunits. Their quotients
are the previous and next orders modulo two. Both have depth
zero, so the normalised series agree.
\end{proof}

\Needspace{13\baselineskip}\phantomsection
\begin{corollary*}[The series at every prime depth]\label{cor:threeseries}
At every prime level of Theorem~\xref{I.1}{th:primenormal},
\[
                      P_k^A(z)=1/(1-3z).
\]
In particular the depth is invisible to all these Betti numbers.
For this base, the elementary family of Theorem~\xref{I.1}{th:elementary}
or the icosahedral base \(212651\), every mixed special fibre
\(R\) of the \hyperref[cor:betti]{change of level formula} satisfies
\[
       P_k^R(z)=\frac{1}{(1-3z)(1-z)^{e-3}},\qquad e=e(R).
\]
The formula allows the indicated added signs and, at \(212651\),
the original sign as well. A minimal power series presentation
has \(e+3\) relations.
\end{corollary*}

\begin{proof}

The prime series was computed by the
trivial extension argument in Section~\xref{I.1}{ch:5}.

In the elementary case killing the free sign factors leaves
a square-zero radical of dimension three. The same holds at
\(212651\) on fixing the original sign by Theorem~\ref{th:icosa}
and Corollary~\ref{cor:icosa}. Its minimal covers have three
residue-field summands in the kernel per generator. Thus in
each case \(\mathcal P=(1-z)^3/(1-3z)\), by the exact pairs
for the free signs and the change of level formula.

For clarity, let \(R=S/I\) with \(S=k[[X_1,\ldots,X_e]]\),
\(\mathfrak n=(X_1,\ldots,X_e)\) and \(I\subset\mathfrak n^2\).
A relation among the variables in \(R\) maps to \(I/\mathfrak nI\)
by lifting its coefficients and taking the dot product with
the \(X_i\). This is onto. Its kernel is generated by the
Koszul relations, since a dot product in \(\mathfrak nI\)
can be made zero by changing the lifts in \(I\). Those relations
have independent linear parts, so remain independent modulo
the radical times the syzygy module. Thus
\[
 \dim_k I/\mathfrak nI=[z^2]P_k^R(z)-\binom e2=e+3 .
\]
\end{proof}

\begin{theorem}[Three resolutions at minimal level]\label{th:univbetti}
Let \(A\) be the special fibre in \ref{th:threeclasses} when
the rank test succeeds, or in \ref{th:minimalns}. For \(R=A\)
or any mixed special fibre in the \hyperref[cor:betti]{change of
level formula}, including its allowed added signs, put
\(e=e(R)\) and \(R^\vee=\operatorname{Hom}_k(R,k)\). Then
\[
 P_k^R(z)=\frac{1}{(1-3z)(1-z)^{e-3}},\qquad
 P_{R^\vee}^R(z)=\frac{3-z}{1-3z}.
\]
Thus \(R\) has \(e+3\) minimal defining relations. The residual
multiplicity at the full Hecke ideal is two at the base and after
the transvection raises. For the lattices of Theorem~\ref{th:cohraise}
before fixing signs,
\(P_{H'}^{T'}(z)=4+8z/(1-3z)\).
\end{theorem}
Here \(P_M^L(z)=\sum_i\beta_i^L(M)z^i\). Only the first series
sees \(e\). Section P10.c compares two parameter quotients of
one ring. A type count alone would miss this step.

\subsection{Keeping every original sign}

We determine the integral sign lattice at any base in Section~\xref{I.1}{sec:negative} and after
any number of inert raises.

Use \(\cO=W(k)\). Let \(w=W_N\) and choose a complement
\(H_0\) to \(\langle w\rangle\) among the original involutions,
for instance all but one prime generator. Adjoin \(t\) distinct
odd primes \(q\in Q\) inert in \(\Q(\sqrt{-N})\). Put
\[
 b=\omega(N)-1,\quad h=b+t,\quad d=2|P|/2^b,\qquad
 H=H_0\times\langle W_q:q\in Q\rangle,\quad
 G=\langle w\rangle\times H .
\]
Thus \(G\) includes all \(h+1\) level signs. Let \(E_Q\)
be the integral Hecke image new at all the added primes
in this block, of \(\cO\)-rank \(D_Q\).
Write \(\cO[H]_\epsilon\) for the regular \(H\)-module on
which \(w\) acts by \(\epsilon\).

\Needspace{17\baselineskip}\phantomsection
\renewcommand{\mainletter}{D}
\begin{theorem*}[The integral sign lattice]\label{th:signlattice}
Let \(L\) be \(E_Q\) or the corresponding lattice of newforms
with integral expansions. Put
\(\epsilon_t=(-1)^{t+1}\) and \(a=(D_Q-2^hd)/2^{h+1}\).
As \(\cO[G]\)-modules,
\[
              L\simeq \cO[G]^a\oplus\cO[H]_{\epsilon_t}^{\,d}.
\]
For \(L^\chi=\{x:gx=\chi(g)x\ \text{for all }g\in G\}\),
\[
 \frac{L}{\sum_{\chi} L^\chi}\ \simeq\
 \bigoplus_{i=1}^{h+1}(\cO/2^i\cO)^{\,a\binom{h+1}{i}+d\binom{h}{i}} .
\]
Imposing the signs integrally gives
\[
 \frac{L}{\sum_{g\in G}(g-\chi(g))L}\simeq
 \begin{cases}
     \cO^{a+d}&\chi(w)=\epsilon_t,\\
     \cO^a\oplus k^d&\chi(w)=-\epsilon_t .
 \end{cases}
\]
In fact \(a>0\). Every pattern occurs and every joint sign
projector has exact denominator \(2^{h+1}\) in \(E_Q\).
\end{theorem*}

\begin{proof}
\emph{A single exceptional stabiliser.}
First impose no added newness. Let \(M\) be the integral
cusp lattice in the block and \(V=M/2M\). The good projector
including \(T_2\) selects this full block. Conductor forces
newness at \(N\), and at each added prime both old roots and
both new signs reduce to one. Thus \(V\) is a \(G\)-summand.
Over the algebraic closure it splits off the logarithmic space
with poles at the cusps, by applying \(T_s-(s+1)\), projecting
and inverting on \(V\) as in Section~\xref{I.1}{sec:down}. Take \(s\)
good with nonzero residual trace. We use the smooth model
and expansion test of Theorem~\xref{I.1}{th:frickequot}, valid at
every odd squarefree upper level.

For every subgroup \(J\le G\) missing \(w\), \(V|_J\) is free.
Choose a binary functional on the level divisors zero on \(J\)
and one on \(N\). Prescribe its values as Legendre bits at
a large \(l\equiv3\bmod4\). Then \((-N/l)=1\), so we can
also prescribe a generating rotation by Chebotarev. The
intersection of the dihedral field with the field of \(i\)
and the square roots of the level primes is just \(\Q(\sqrt{-N})\).
Theorem~\xref{I.1}{th:criterion} applies to \(J\).

When \(t>0\), \(w\) has no fixed points. It moves the cusps
and the endomorphism in Lemma~\xref{I.1}{lem:frickefixed} would have
to preserve a line on \(q\)-torsion, impossible by inertness.
Thus \(V\) is free by the stabiliser
test (Lemma~\xref{I.1}{lem:pointtest}). At \(t=0\) the only point stabiliser containing \(w\)
is \(\langle w\rangle\) itself, by the ramified translations
in that lemma. We remove its contribution before applying
the same test.

\emph{Splitting the exceptional summands at the base.}
Put \(u=1+w\) on \(V\). Theorem~\xref{I.1}{th:frickequot} gives
\[
             T=\ker u/uV\simeq k[H_0]^d
             \qquad\text{as an \(H_0\)-module}.
\]
Indeed on each of the two class copies \(H_0\) translates
through \(P[2]\) isomorphically by genus theory.
Freeness descends by coinvariants. Choose an \(H_0\)-linear
section of \(\ker u\to T\) and extend the identity
of \(T\subset V/uV\) to a retraction by self-injectivity
of the regular module (it is the dual of the free module).
Both maps respect \(w\). This splits \(V=T\oplus V'\)
over \(k[G]\). Now \(V'\) is free on \(\langle w\rangle\)
by vanishing of its Fricke quotient, and on every remaining
stabiliser as a summand of a free restriction. Apply the
stabiliser test (Lemma~\xref{I.1}{lem:pointtest}) to \(V'\).

To lift this splitting we need the sign of \(T\). On the
whole base curve of genus \(g\) with \(f=|D_f|\), the \(2f\)
generic fixed points in Lemma~\xref{I.1}{lem:frickefixed} give
positive rank \((g+1-f)/2\) by Hurwitz. This equals the
rank of \(u\) modulo two by Theorem~\xref{I.1}{th:frickequot}.
Apply the rank inequality for reduction of \(1+w\) separately
on \(M\) and its integral complement. Equality of the sums
forces equality on each summand. Thus the saturated negative
lattice reduces onto \(\ker u\). Lift an \(H_0\)-basis of the section of \(T\)
there and a free \(G\)-basis of \(V'\) arbitrarily. Their
orbits give the asserted integral decomposition by reduction
and equal ranks. The same lifting works for free \(V\) at
nonempty raises.

Use the equivariant old-pair sequence (OP) from the
\hyperref[cor:addedsigns]{added-sign corollary}, now retaining
\(w\). Every added prime is a transvection prime, so we may
impose newness in any order.

\emph{One sign reversal per prime.}
If any added prime remains unrestricted, \(M(Q,J)\) is free
over \(\cO[G]\). Induct on the number of cuts in (OP).
The middle and right terms are free by induction, so the left
is projective and hence free. For the last cut the middle term
is still free. By induction on \(t\) the right term is free
plus \(d\) copies of \(\cO[H]_{\epsilon_{t-1}}\).
Over the local ring \(\cO[G]\) a surjection from a free module
is a minimal free cover plus redundant generators mapping to
zero. Indeed lift the minimal generators, extend to a basis
modulo the maximal ideal and then subtract their combinations
from the remaining lifts. The cover of each exceptional copy
is evaluation at \(w=\epsilon_{t-1}\), with kernel
\((w-\epsilon_{t-1})\cO[H]\simeq\cO[H]_{-\epsilon_{t-1}}\).
This proves the lattice formula by ranks. Duality gives the
same formula for the order since all level primes are now new
and the displayed summands are self-dual.

\emph{Indices and positivity.}
Apply the \hyperref[cor:addedsigns]{Smith calculation}
in \(h+1\) variables on each regular summand and \(h\) on each
exceptional summand. In a sign quotient these contribute
\(\cO\) and, respectively, \(\cO\) or \(\cO/2\) according
to the value at \(w\).

Every inert trace vanishes on the doubled class quotient
\(C_*\) of Section~\xref{I.1}{sec:negative}. Thus after scalar
extension the \hyperref[cor:allsigns]{common quotient corollary}
gives
\[
 E_Q/2\twoheadrightarrow C_*[(C_2)^Q],\qquad
 \dim C_*[(C_2)^Q]=2^t\,2|P|=2^h d .
\]
For \(Q=\varnothing\) use the class projection itself.
The target has type one. Over a splitting field \(k[P]\)
is a truncated polynomial ring, and adjoining a root of a
monic quadratic and \(t\) square-zero variables preserves
the complete intersection property. The source has type at least three by
Section~\xref{I.1}{sec:negative} and \hyperref[th:branches]{Theorem C},
since every added prime is a transvection prime. Equality
of lengths is impossible. Hence \(a>0\), and every sign
numerator \(\sum_{g\in G}\chi(g)g\) acts nontrivially
modulo two on a regular summand. This proves the denominator
assertion.
\end{proof}

Restricting to \(w\) and the added signs recovers the formula
with \(h=t\) and multiplicities \(2^ba,2^bd\).

\section{Icosahedral representations and unbounded growth}\label{ch:14}

\subsection{An integral comparison from a weight-one form}\label{sec:icosa}

What would distinguish the full ring from its image on eigenlines?
When \(\bar\rho|_{G_2}=1\), keep the representation constant over
\(k[e]/e^2\) and change only the ordinary unit to \(1+e\).
The trace is unchanged and the two factors in the ordered
identity are multiples of \(e\). This direction always exists on
the deformation side. We give a setting where detecting this one
direction on the Hecke side suffices for the integral comparison.

Let \(k\) be finite of characteristic two and \(\cO=W(k)\).
Take an absolutely irreducible representation
\(\bar\rho:G_\Q\to{\rm SL}_2(k)\) with splitting field
\(\Omega\), ordinary of weight two and trivial character at prime
level \(p>3,\ p\equiv3\bmod4\). Assume transvection inertia at \(p\).
Take \(k\) to be the trace field. Use the full block
\(\mathcal T\) at this system and write
\(A=\mathcal T/2\), \(u=U_p-1\).
Over Artinian local \(\cO\)-algebras with residue field \(k\)
we impose the conditions of Section~\xref{I.1}{sec:deform}. We use
strict equivalence, cyclotomic
determinant, unramified outside \(2,p,\infty\), inertia trace two
at \(p\), underlying finite flat module at 2, both ordinary
identities there and a variable unit \(\alpha\) lifting the
residue of \(T_2\). There is no marked line or extra condition
at infinity. The representability argument and the construction
of \(\mathcal R\twoheadrightarrow\mathcal T\) in
that section apply over \(\cO\) with
\(\alpha-[\bar a_2]\) as parameter, where brackets denote
Teichm\"uller lift. Absolute irreducibility supplies the matrix
basis, ordinarity supplies the unit root and transvection inertia
recovers \(U_p\) over every quotient. In particular \(U_p^2=1\)
already in \(\mathcal R\).

\paragraph{What to test on other residual images.}
The mark-only tangent of Section~\xref{I.1}{sec:obstructions} has
zero underlying adjoint class. The next criterion asks whether
that tangent occurs on forms. Once it does, quadratic relations
suffice under the following independence hypothesis.
Suppose \(\bar\rho|_{G_2}=1\). Take the tangent space of the
refined problem with \(U_p=1\), on \(k[e]/e^2\). Divide out
the subspace where the underlying representation is strictly
equivalent to a scalar twist of \(\bar\rho\), allowing any
admissible mark. Call the quotient \(V_{\rm pr}\). Choose
\(\tau,F\) lifting dyadic reciprocity of \(-1,2\), with
\(\tau\) in inertia and \(F\) arithmetic Frobenius. The
first-order matrices at these elements are well defined modulo
scalars on \(V_{\rm pr}\), since the residual action is trivial.
They are traceless and hence specified modulo scalars by
their two off-diagonal entries. We impose two conditions.
\begin{enumerate}
\item The Fricke subgroup satisfies Theorem~\xref{I.1}{th:criterion}.
\item We have \(\dim_k V_{\rm pr}\le1\), and for a nonzero class its
two columns of off-diagonal entries at \(\tau,F\) are
independent in \(k^2\).
\end{enumerate}

\Needspace{12\baselineskip}
\begin{theorem}[A weight-lowering criterion for the integral comparison]\label{th:icosa}
Suppose 2 splits completely in \(\Omega\) and the completion
at \(p\) is \(\Q_p(\sqrt p)\). Under the two tests above,
each of the following conditions implies the other three.
\begin{enumerate}
\item The ordinary unit direction above factors through \(A\).
\item The residual system away from 2 occurs in Katz weight one
at level \(p\) with trivial diamonds.
\item The multiplicity on \(J_1(p)\) exceeds one.
\item The map \(\mathcal R\to\mathcal T\) is an isomorphism.
\end{enumerate}
When these hold, \(\mathcal T\) has rank eight over \(\cO\),
\(A/uA\) has radical of dimension three and square zero,
and the multiplicity is two. Otherwise \(\dim_k A\in\{2,4\}\).
\end{theorem}

\begin{proof}
The main work is the upper bound. We will leave at most
three parameters after removing the Fricke sign and then
annihilate all their products.

\emph{The local equations after fixing the sign.}
In \(\mathcal R/(2,u)\) a scalar tangent character is a
\(k\)-linear combination of the characters of \(-1,p\) since
only \(2,p,\infty\) can ramify and the dyadic valuation
is even by the finite flat test (Lemma~\xref{I.1}{lem:flattest})
on binary coordinates. Take a Frobenius at \(p\) with
trivial residual image, possible since the decomposition group
equals inertia. On the deformed inertia quotient a scalar twist
evaluates there by its scalar. The character of \(p\) vanishes
there by the specified completion, and that of \(-1\) is
nonzero since \(p\equiv3\bmod4\). Hence \(u=0\) leaves only
the character of \(p\), which takes value one on \(\tau\).

Write \(\mathfrak n\) for the radical of \(\mathcal R/(2,u)\). Modulo
\(\mathfrak n^2\), with \(I\) the identity, we can therefore write
\[
 \rho(\tau)-I=xI+yD,\qquad
 \rho(F)-\alpha I=tI+yG
\]
where \(D,G\) are traceless with independent off-diagonal
columns. Indeed take representatives of a basis of the tangent
image modulo scalar and mark directions, absorbing the scalar
entries in \(x,t\). If there is no such direction
put \(y=0\) and choose any independent pair of columns.
A tangent invisible here is scalar. Its character is zero by
the inertia test and then its mark is zero. Thus \(x,y,t\)
span \(\mathfrak n/\mathfrak n^2\).

Independence gives \(\Tr(DG)\ne0\) when \(y\ne0\).
The quadratic calculation at \(2\) (\S\xref{I.1}{par:dyadicquadrics})
therefore gives \(\mathfrak n^2=0\). This is an upper bound
on the universal quotient, before taking any Hecke image.
Its length is at most four, and \(u^2=0\) gives the bound
eight before fixing the sign.

\emph{From the infinitesimal test to weight one.}
Assume (1). Take the coefficient of \(e\) on Hecke operators.
It vanishes at all odd indices, including the tame powers.
By coefficient duality it gives a weight-two cusp form with
coefficients
\[
       a_{2^j n}=(j\bmod2)\bar a_n\qquad (n\text{ odd}),
\]
since \(T_{2^j n}=T_2^j T_n\) modulo 2. Here \(\bar a_n\)
are the residual eigenvalues. On the smooth fine curve at
level \(\Gamma_1(p)\) this form is a square. After division by the
square of the Hasse invariant the resulting function has zero
differential by its expansion at infinity, hence is a square
over the perfect constant field. The meromorphic weight-one
root is regular and cuspidal by orders of vanishing. Uniqueness
preserves the diamonds. Apply Frobenius to the coefficients of
the root, keeping the exponents fixed, as in the distinction
between the two maps in \cite[Proposition 2.2, Lemma 2.3(a)
and (2.4)]{I.2-Wone}. Its odd coefficients are \(\bar a_n\), and its coefficients at
\(2^j n\) alternate between \(\bar a_n\) and zero. These are
the weight-one eigenform recursions with \(T_2=0\). This gives (2).

\emph{Forcing equality.}
By (2) and scalar Frobenius, \cite[Situation 1.1(II),
Corollary 4.4]{I.2-Wmult} gives (3). Here the Katz form is a
hypothesis of that corollary at 2.

Even without (2), \cite[Corollary 4.2]{I.2-Wmult} gives type
\(2M-1\) at \(\Gamma_1(p)\) for our irreducible ordinary
system. Here \(M\) is the multiplicity on the torsion of
\(J_1(p)\) cut out by the full maximal ideal, including \(T_2\).
Since \((p-1)/2\) is odd,
the trivial even diamond summand gives exactly our block.
The ordinary residue is one by the local quotient and newness
fixes the tame residue. By Theorem~\xref{I.1}{th:criterion} the
quotient \(A/uA\) still has type \(2M-1\) and half the length.
It has square-zero radical by the upper bound. Thus its type
is its length minus one unless it is a field. For \(M=1\)
this gives length one or two. Under (3) its length is at least
four, so exactly four, with \(M=2\). Apply Theorem A.1 (Paper 1)
after removing the free sign. This gives (4), hence (1).
\end{proof}

In the rank-eight case \(A/uA\) has two representation
directions and one independent mark. Its radical squares
to zero, so the mark again adds a socle line. Here weight
one detects the mark, while the column calculation above
controls products in the two representation directions.

\paragraph{Checking the tangent hypothesis for \(A_5\).}
Suppose \(k=\F_4\) and the image is \({\rm SL}_2(k)\simeq A_5\).
Let \(H\) be the upper unitriangular subgroup, the stabiliser
of the first basis vector, and put \(E=\Omega^H\), of degree 15.
Take the square classes of \(E\) of even valuation at every
finite place. At each of a chosen finite list of odd rational
primes splitting completely in \(\Omega\), retain only classes
nonsquare at either zero or eight of the fifteen places.
Call the resulting \emph{set} \(\Sigma\). If 2 splits completely,
record two binary rows at its fifteen places for each survivor.
For a local unit representative \(a\), their entries are
\[
       (a-1)/2,\qquad (a^2-1)/8\pmod2 .
\]
By the dyadic Hilbert symbol they evaluate the quadratic character on local reciprocity
of \(-1\) and \(2\). Let \(S_-,S_2\) be the respective unions
of supports over \(\Sigma\).

Both tests hold if \(\Sigma\) has at most four elements
and \(S_-,S_2\) are nonempty and distinct. For the first test,
\(A_5\) has no abelian quotient, so Chebotarev permits an
order-three element together with \(l\equiv3\bmod4\) and
\((-p/l)=-1\). We prove the second test next.

\emph{Detecting nonscalar tangents.}
Allow all tangents for the moment, even those moving
\(U_p\). Write a tangent lift as \((1+eZ)\bar\rho\). The determinant
makes \(Z\) traceless. Its upper and lower off-diagonal entries
\((b,d)\) form a cocycle with values in the column representation
with action \(\bar\rho^{(2)}\) obtained by squaring the entries.
On \(G_E\) the function \(d\) is additive and unchanged by
matrix coboundaries. Associate to the tangent the square class
over \(E\) of \({\rm Tr}_{k/\F_2}d\).

The kernel consists precisely of the admissible scalar twists
with their marks. Indeed if this binary character vanishes, conjugate
elements of \(G_\Omega\) by diagonal matrices. All nonzero
multiples of \(d\) then have zero binary trace there, so \(d=0\),
and interchanging coordinates gives \(b=0\). The projected
cocycle therefore comes from \(A_5\). On \(H\), with upper entry
\(s\), its value is \((f(s),0)\) by the order-two relation, with
\(f\) additive. Write \(f(s)=a s+b' s^2\). The linear term is
the projection of the matrix coboundary of
\({\rm diag}(a,0)\), and the quadratic term is a column
coboundary. After the first subtraction, restriction detects
the cohomology class by corestriction since the index is odd.
Every column coboundary lifts to a matrix coboundary. What
remains is a scalar additive character. Here strict conjugation
uses all matrices, even when the determinant of the representation
is fixed.

At an odd prime above \(p\) either a tame generator has residual
image in \(H\), in which case the inertia trace equation kills
its lower entry, or one restricts to its square, whose lift is
the identity by Cayley--Hamilton. Elsewhere away from 2 the
character is unramified. At 2 the finite flat test (Lemma~\xref{I.1}{lem:flattest})
on \(1+eZ\) makes all binary entries of \(Z\) unit classes.

At a completely split prime, Frobenius lies in \(G_\Omega\).
On its conjugates the lower entries are all fifteen nonzero
\(k\)-linear forms on the column, once each, given by the
bottom rows of the squared matrices indexed by \(H\backslash A_5\).
Their binary traces have weight zero or eight. Thus our map
lands in \(\Sigma\). It is binary linear with a \(k\)-linear
kernel. The space modulo this kernel has dimension at most one
over \(k\).

If there is a nonscalar direction, its four multiples exhaust
\(\Sigma\). At 2 fix lifts \(\tau,F\) of reciprocity of \(-1,2\)
with \(\tau\) in inertia and \(F\) arithmetic Frobenius.
Taking the four multiples before taking binary traces shows
that the union of supports for each element consists exactly
of the forms nonzero on its column. Distinct nonempty supports imply the two
columns are independent over \(k\). This is the reason for
keeping both rows.

\begin{corollary}[Two icosahedral comparisons]\label{cor:icosa}
Over \(\F_4\), take the \(A_5\) systems of the following quintics, allowing
either coefficient embedding.
\[
\begin{array}{rl}
67:& x^5+2x^3-4x^2+6x-4,\\
212651:& x^5-2x^4+67x^3+150x^2-3240x+6912 .
\end{array}
\]
At both levels the refined integral map is an isomorphism.
At \(67\) the ring is \(\cO[C_2]\) and the residual ordinary
characters at 2 are distinct. At \(212651\) the local
representation at 2 is trivial and Theorem~\ref{th:icosa}
applies with all four conditions true.

For either system and every finite set \(Q\) as in
Theorem~\ref{th:transport}, including \(Q=\{7,23\}\), allow
ramification at \(Q\). Then at level \(p\prod_{q\in Q}q^2\)
with residual \(U_q=0\) the full integral comparison is
\[
  \mathcal R_Q\simeq\mathcal T_Q\simeq
  \mathcal T[v_q:q\in Q]/(v_q^2+2v_q:q\in Q).
\]
\end{corollary}

\begin{proof}
\emph{Identifying the systems.}
We give the finite checks below. Both quintics are irreducible
with square discriminant and a three-cycle. Hence their groups
are \(A_5\), acting on the five points of \(\mathbf P^1(k)\).
Use its identification with \({\rm SL}_2(k)\). The quintic
field discriminants are \(536^2,212651^2\). The only odd
ramification is transvection inertia at the displayed level,
with conductor exponent one. At \(212651\) the two double
roots \(r\) of the polynomial \(P\) at \(p\) both give
\(-2P(r)/(pP''(r))\) a square unit for integral representatives.
Substitution \(x=r+\sqrt p\,z\) and Hensel lifting give
exactly the required local quadratic field. At 2 all five
roots split.

At \(67\) the first polynomial reduces to
\((x-9)(x^2+38x+23)^2\) with irreducible quadratic.
Its discriminant has valuation two, so the index is prime
to \(67\). This gives the two exchanged pairs in inertia.
The dyadic indices \((e,f)\) are \((4,1),(1,1)\)
in the quintic and \((4,3),(1,3)\) in \(E\). Thus the
decomposition group lies in a point stabiliser and has order
at least twelve, so is \(A_4\), with inertia \(V_4\).
The representation is finite flat at 2. Indeed over the
unramified cubic base the three nonzero quadratic components
of the upper unipotent action are cyclically permuted and sum
to zero. Their valuation parities agree, hence vanish. Each
binary entry gives a finite flat extension of \(\Z/2\) by
\(\mu_2\) from a unit \(a\) by taking the two fibres \(z^2=a^i\)
for \(i=0,1\), multiplying coordinates and dividing by \(a\)
on a carry. Pullback and addition of these extensions give
the matrix of entries on the underlying binary module.
Restriction of scalars back to \(\Z_2\) contains the original
generic representation by the diagonal adjunction map.
Take the finite flat closure.

Thus \cite[Theorem 1.2(2)]{I.2-KhW} supplies weight two at level
\(\Gamma_1(p)\) in both cases. Khare and Wintenberger explicitly
separate this conclusion from Katz weight one in the discussion
following their theorem. The character is even and reduces
to one, hence trivial as \((p-1)/2\) is odd. At 67 the trace
at 7 selects Corollary~\ref{cor:67} since the cycle has order
five. With \(A=Q_7Q_0^{-1}\) from the same five cusp forms
and \(h_1,h_2\) the first two columns of \(Q_0\), the theta counts give
\[
 (A+2I)\big(57h_2-(8A^3+2A^2-75A-10I)h_1\big)=0 .
\]
On the quartic factor this gives \(T_2\equiv T_7\) in the
residue field. The unit is ordinary and the two Frobenius
roots are distinct. At \(212651\) the traces at \(3,5\)
have orders one and three in \(k^\times\), respectively.
The check below gives \(T_2\equiv1\) on this whole selection.

\emph{The two field tests.}
The script \texttt{check\_a5\_integral.py} uses the quintic and
the cubic resolvent of the other four roots after fixing one.
The three pairings of four points have stabiliser \(V_4\)
in \(A_4\), giving \(E\). Both fields \(E\) have odd class
number, so it suffices to test units modulo squares, a space
of binary dimension nine. In order, the split primes and the
surviving counts including zero are
\[
\begin{array}{rll}
67&311,1163,1453,2399,3083 &112,40,13,4,1\\
212651&491,773,1433,1487,2251 &124,43,13,10,4 .
\end{array}
\]
For \(212651\) the last four form a plane. The support sets
have sizes \(12,12\) with intersection of size nine.

\emph{Why both class numbers are odd.}
At \(67\) PARI
certifies class number one directly. For \(212651\) let \(K\)
be the quintic and \(D\) the sextic fixed by a dihedral group
of order ten. The latter is obtained by squaring the difference
of the sums of pair products along a pentagon and its complement.
The six values determine the polynomial by interval arithmetic
and integrality.

The permutation characters on \(15,5,6\)
letters satisfy \(\chi_{15}+2=\chi_5+2\chi_6\), by counting
fixed points on the four cycle types. Taking inertia invariants
and Frobenius gives the zeta identity at all primes. The signatures
of \(E,K,D\) are \((3,6),(1,2),(2,2)\) and the discriminants
\(p^6,p^2,p^2\). Thus the class number formula
\cite[Theorem 19.12]{I.2-AVS} gives
\[
                h_E R_E=h_K R_K(h_D R_D)^2 .
\]
Here \(R\) denotes regulator. PARI certifies \(h_K=3,h_D=2\)
and their unit bases. For \(E\) take eight candidate units,
verify integrality and norms, and write \(R'\) for their regulator.
Their quadratic residue bits at the test primes, together with
those of \(-1\), have binary rank nine. Thus their index \(i\)
modulo torsion is odd. Interval determinants give
\(0<R'<2^{60}\) and \(|h_KR_K(h_DR_D)^2/R'-1|<2^{-600}\).

This quotient is \(h_E/i\). To prove \(h_E=i\) we need an
upper bound on the denominator. Omit
one coordinate of the weighted logarithm lattice. No nonzero
vector has sup norm below \(2^{-55}\). Otherwise the omitted
coordinate would have size at most \(8\cdot2^{-55}\), and at a real
embedding the unit would be within \(2^{-50}\) of one of
\(\pm1\). All other conjugates differ from that sign by less
than three, contradicting the nonzero integral norm of the
difference. Packing cubes gives \(R_E\ge2^{-440}\). Hence
\(i<2^{500}\), so \(h_E=i\). This uses no conditional class
number for \(E\).

\emph{Finishing at \(67\).}
The lower-entry test above uses complete
dyadic splitting only for the dyadic step. Here the two primes
of \(E\) over 2 are fixed by the order-three normaliser quotient
\(N(H)/H\). The three conjugates of the binary character sum to
zero by diagonal scaling, so both valuation bits vanish.
The sieve leaves only zero. In a scalar tangent the trace
identity on inertia times Frobenius at 2 forces the twisting
character to be unramified there, since the residual Frobenius
trace is nonzero. The mark is determined by the trace, by the
distinct roots. Only the character of \(-67\) remains, up to
\(k\)-multiples. Thus the cotangent dimension is at most one.
The sign \(u\) is nonzero in the cotangent space of the target
by Corollary~\ref{cor:67}, hence generates the source modulo
2, with \(u^2=0\). Equality and integral injectivity follow
as before. The surjection from \(\cO[C_2]\) sending the generator
to \(U_{67}\) is an isomorphism by equal rank.

\Needspace{20\baselineskip}
\emph{Finishing at \(212651\).}
Only four independent classes modulo the sign are needed.
With \texttt{-{}-symbols} the script uses the relative Manin
symbols of Appendix~\xref{I.1}{app:symbols} (again \(p\equiv11\bmod12\)).
The primary cuts at \(T_3+1,T_5^2+T_5+1\) give binary dimensions
\(35443,58,32\). The first cut removes the boundary.
On the final space put
\[
   a=T_5^4,\qquad V=(1,T_2+1,T_3+1,T_5+a),\qquad U=1+W_p .
\]
One checks \(a^2+a+1=0\), that the last three entries of \(V\)
square to zero, and that \(UV,aUV\) have combined binary rank
eight as matrices. Since \(U^2=0\), adjoining \(V,aV\) doubles
the rank. The integral Hecke order on this selection has
binary residual dimension sixteen by characteristic-zero
multiplicity one on homology (two copies). Thus the sixteen
matrices exhaust its reduction, even without assuming that
reduction acts faithfully. They generate a local algebra over
\(\F_4\), so the selection contains just the specified system
up to coefficient Frobenius. The four entries of \(V\) are
independent modulo \(u\), since \(u\) acts by \(U\).
Thus the surjection \(\mathcal R/(2,u)\to A/uA\) is an
isomorphism by the length-four bound. The pure mark kills \(u\),
so already factors through this small quotient. Apply (1) of
Theorem~\ref{th:icosa}. Weight one was not assumed in this check.
Section~\ref{sec:artinmult} proves it from the field and so
gives a second route to the comparison.

Finally the cycle orders at \(7,23\) are \(5,3\) for the first
quintic and \(3,5\) for the second. Theorem~\ref{th:transport}
applies with the mark transported and finite flatness preserved.
There are infinitely many eligible primes by disjointness
from \(\Q(i)\). No calculation at an upper level is required.
\end{proof}

\subsection{Selecting primes for cotangent growth}

\subsubsection{Which prime adds a direction?}

Fix the system of Corollary~\ref{cor:icosa} at \(p=212651\)
over \(k=\F_4\). For \(q=107,631\), let \(A_q=\mathcal T_{pq}/2\),
\(B=A_q/(U_p+1)\), \(v=U_q+1\), and take \(b\) from
Theorem~\ref{th:transvection}. Keep both marks at \(2,q\)
variable. Write \(V_{\rm pr}(q)\) for tangents of \(B\) modulo
scalar twists up to strict equivalence, including pure marks.

\Needspace{12\baselineskip}
\begin{theorem}[Two directions at \(212651\cdot631\)]\label{th:tworaise}
The full refined integral comparison is an isomorphism at both
levels in the table. The marked tangent dimensions are after
fixing \(U_p=1\).
\[
\begin{array}{c|c|c|c|c}
 q&\dim_k\m_B/\m_B^2&\dim_k V_{\rm pr}(q)&
          \text{inertia in }B&\dim_k A_q\\ \hline
 107&4&1&(b)=(v^2),\ b^2=0&32\\
 631&5&2&b\notin\m_B^2,\ b^2\ne0&\ge48
\end{array}
\]
At \(631\) the classes of \(Y=T_5+T_5^4\) and \(b\) are
coordinates on the two nonscalar directions. Their product
satisfies \(bY\notin\m_B^3+(b^2)\).
\end{theorem}

\begin{proof}
In the degree-fifteen field \(E\) of Section~\ref{sec:icosa},
both \(q\)'s have three places of degree one and six of degree
two, all unramified. Thus residual Frobenius is a transvection
and Theorem~\ref{th:transvection} applies. The
\hyperref[cor:addedsigns]{added-sign proof} gives freeness
for \(W_p=-U_p\) even before imposing newness at \(q\).

\emph{The trace test.}
Temporarily forget the marked trace at \(q\), keeping the
determinant and conditions at \(p,2\). For
\(\rho=(1+eZ)\bar\rho,\ e^2=0\) allow inertia
\(1+e\lambda(\bar F-I)\), including \(\lambda=0\).
Use the binary character \(\Tr_{k/\F_2}Z_{21}\) on \(G_E\)
of Section~\ref{sec:icosa}. At the three
degree-one places conjugate \(\bar F\) to
\(\left(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\right)\).
The inertia reading is zero. The trace derivative is \(sZ_{21}(F)\).
The three values of \(s\) run over \(k^\times\): the fixed
bottom rows are the three nonzero multiples of one row, and
diagonal conjugation scales \(s\) by all nonzero squares.
Thus the three Frobenius bits have weight zero exactly when
the trace derivative vanishes, and otherwise weight two.

For \(\lambda\ne0\) the six moving inertia bits have weight four:
the linear-form count gives eight ones on fifteen rows, equal
in pairs by commutation at \(q\), with zero fixed rows.
Away from \(q\) all valuations are even.
Use the nine unit generators and odd class number of
Corollary~\ref{cor:icosa}. The checker
\texttt{check\_a5\_transvection.py} verifies the six moving
primes are principal. Multiply the \(2^9\) unit classes by each
four-generator product and retain weight zero or eight at each
split prime. The successive counts from \(7680\) are
\[
\begin{array}{c|rrrrrrrrrr}
 &491&773&1433&1487&2251&2309&2393&2441&4957&5051\\ \hline
107&1524&621&234&84&42&21&15&12&12&12\\
631&1500&561&234&114&51&39&24&21&18&12
\end{array}
\]
The four survivors using units alone give fixed weight zero.
The twelve ramified survivors give weight two at \(107\)
and zero at \(631\). We need only necessity.

\emph{The two alternatives in the ring.}
Write \(B_0=\mathcal T_p/(2,u)\). Its radical has dimension
three and square zero by Corollary~\ref{cor:icosa}. The old
trace \(T_q^{(0)}\) vanishes in \(B_0\) since it has zero residue
and the unit test gives zero on every tangent. Thus
\[
 B/(b)=D_*:=B_0[v]/v^2,\qquad
 \operatorname{Ann}_B(b)=(v^2),\qquad v^2\in(b).
\]
The middle equality is the \hyperref[cor:signedcuts]{old row}
after fixing the original sign, since \(\delta_q=v^2\) modulo two.

Write \(v^2=bc\). If \(b\notin\m_B^2\), a tangent detecting
it has the indicated ramified inertia and zero trace derivative
since \(\Tr F=v^2/(1+v)\). This excludes \(107\).
Conversely, suppose \(b\in\m_B^2\). The first-order data are
then exactly the old ones with the additional mark \(v\).
Choose three coordinates \(x,y,t\) lifting a basis of
\(\m_{B_0}\) from the good traces and dyadic mark, so the pure
\(v\)-tangent kills them. All six products among \(x,y,t\)
vanish in \(\m_B^2/\m_B^3\). Indeed the first-order matrices
at 2 are the same \(xI+yD_1,tI+yG_1\) as in
Theorem~\ref{th:icosa} after a linear change among the three
coordinates. The independent columns give
\(xt=yt=xy=y^2=0\) in degree two and the squares give
\(x^2=t^2=0\).

Now \(b\ne0\) by its annihilator. If \(v^2\) vanished in
degree two, every cubic would vanish in degree three and
Nakayama would give \(\m_B^3=0\). The remaining products
\(vx,vy,vt\) are independent already in \(D_*\), leaving
no kernel. Hence \(v^2\) survives, independently of those
three products by projection to \(D_*\). In particular \(c\)
is a unit. Modulo \(\m_B^3\) the ideal generated by \(x,y,t\)
is spanned by them and their three \(v\)-multiples. Killing
this ideal leaves \(k[v]/v^3\). The representation there is constant modulo \(v^2\)
after strict conjugation, since \(v\) moves only the mark.
The coefficient of \(v^2\) therefore gives a first-order
representation with ramified inertia and trace derivative one.
Indeed the matrices lie in \(k+k v^2\) and inherit
the dyadic unit condition by restriction to this submodule.
The ordinary mark at 2 also lies there. At \(q\) the mark
is deliberately forgotten. This excludes \(631\).

The old four tangents comprise the two marks, one scalar
direction and one nonscalar direction. A scalar twist cannot
produce the nonzero inertia column, proving both dimension
counts. Moreover \(Y\) is nonzero on the old nonscalar
direction by the base symbol calculation. It is nonzero
in \(\m_{B_0}\), kills the pure marks, and kills the surviving
scalar twist since \(p\equiv1\bmod5\).

\emph{Multiplication and length.}
The new inertia parameter can itself be read by traces.
In characteristic two \(P=b(F-UI)\), so for a group element
\(g\) with \(\Tr((\bar F-I)\bar\rho(g))\ne0\) we have
\[
 b=\frac{\Tr((1+P)\rho(g))-\Tr\rho(g)}
          {\Tr(F\rho(g))-U\Tr\rho(g)} .
\]
Such \(g\) exists by absolute irreducibility. All these traces
are good Hecke readings by Chebotarev in the finite image.

Multiplication by \(b\) identifies \(D_*\) with
\((b)/(b^2)\), since \((v^2)\subseteq(b)\).
Thus \(B/(b^2)\) has length sixteen. At \(107\) the equality
\((b)=(v^2)\) gives \(b^2=0\). At \(631\) we have
\(c\in\m_B\), so \(b\notin(v^2)\) by Nakayama and \(b^2\ne0\).
In \(B/(b^2)\) the old radical cube vanishes on projection,
so \(\m_B^3\subseteq (b)\). More precisely, every product
of two lifts of elements of \(\m_{B_0}\), and also \(v^2\),
belongs to \(b\m_B\) modulo \(b^2\), since \(b\) is a
cotangent generator. Every triple of the lifted generators
and \(v\) contains such a pair. It follows that
\(\m_B^3\subseteq b\m_B^2+(b^2)\), whereas \(bY\) is outside
this subspace by the identification with \(D_*\).

Finally \(\operatorname{Ann}_B(b^2)=(c)\). Indeed \(b^2c=0\),
and \(b^2a=0\) gives \(ba=bcd\) for some \(d\), hence
\(a-cd\in(bc)\). Thus \(\dim(b^2)=\dim B/(c)\). We show this is at least eight.

First suppose the linear part of \(c\) has no \(v\)-term.
Put \(X=\langle x,y,t,b\rangle\), taking the old lifts as above.
In degree two \(vX\) has dimension four even modulo products in
\(X\). Indeed projection detects the first three products. The
six dyadic quadrics above express every old pair as a combination
of \(bX\), since the pure \(v\)-direction changes no dyadic entry
or mark. Modulo \(b^2\), multiplication by \(b\) identifies the
first radical layer of \(D_*\) with its image in degree two
by the cubic containment above. Thus \(bv\) is independent too.
Cutting by \(c\) kills at most one of these four classes:
in degree two the new relations are multiples of its linear
part, or just its quadratic part if the linear part vanishes.
This leaves at least \(1+4+3=8\) dimensions.

Otherwise write bars for reduction to \(D_*\).
Then \(\operatorname{Ann}(\bar c)=(\bar c)\) and
\(D_*/(\bar c)\simeq B_0\) by changing \(v\) to \(\bar c\).
Write \(c^2=ba\), with \(a\) radical since \(b\) is primitive.
In \(B/(b^2,c)\) the image of \(b\) generates a copy of
\(B_0/(\bar a)\): if \(bz=cs\bmod b^2\), then \(s=cd+be\),
so \(\bar z=\bar a\bar d+\bar c\bar e\), and conversely.
This gives eight dimensions unless \(\bar a\ne0\) in \(B_0\),
when it gives seven. In that case \(b^2\notin(c)\).
Indeed \(b^2=cs\) similarly gives \(b=ad+ce\bmod(v^2)\).
Independence of \(\bar a,\bar c\) in the cotangent space of
\(D_*\) forces \(d,e\) radical, contradicting primitivity of \(b\).
Thus even in the seven-dimensional case the nonzero image
of \(b^2\) contributes the eighth dimension in \(B/(c)\).
Sign freeness now gives \(\dim A_q=2(16+\dim B/(c))\ge48\).
The exact length at \(631\) remains open.
\end{proof}

\subsubsection{Unbounded cotangent dimension at fixed icosahedral image}
\label{sec:icosagrowth}

Keep \(p=212651\) and either system over \(\F_4\). For transvection
primes \(Q\) write \(A_Q\) for the full block modulo two at
\(p\prod_{q\in Q}q\), \(B_Q=A_Q/(U_p-1)\) and
\(e(D)=\dim_k\m_D/\m_D^2\). Define \(V_{\rm pr}(Q)\)
on \(B_Q\) as for one prime.

\Needspace{14\baselineskip}\phantomsection
\renewcommand{\mainletter}{E}
\begin{theorem*}[Cotangent growth with multiplicity two]\label{th:icosagrowth}
There is an infinite sequence of distinct transvection primes
beginning with \(631,3319\) such that for every finite subset
\(Q\) of size \(t\),
\[
 e(A_Q)=4+2t,\qquad e(B_Q)=3+2t,\qquad
                   \dim_k V_{\rm pr}(Q)=1+t .
\]
These dimensions are unchanged on passing to the reduction
of the integral image new at every added prime. Imposing
\(U_q=1\) for all \(q\in Q\) in the special fibre subtracts
\(t\) from both embedding dimensions and leaves \(V_{\rm pr}(Q)\)
unchanged. The full integral comparison is an isomorphism,
and the multiplicity at the full ideal stays two. After the
initial pair each step admits a positive-density set of choices.
\end{theorem*}

We first prove the arithmetic step. It is independent of the
class number of the degree-fifteen field. The use of a quadratic
obstruction and of Chebotarev to keep earlier classes is related
to Le Hung--Li \cite[Lemmas 8.5--8.7 and Proposition 8.8]{I.2-LHL}.
They increase the Selmer rank in a family of abelian varieties.
Here the module is the trace-zero adjoint of one fixed residual
representation. The obstruction will compare two local trace
derivatives of the \emph{same} cocycle.

Let \(\bar\rho:G_\Q\twoheadrightarrow {\rm SL}_2(k)\),
\(M=\mathfrak{sl}_2(k)\) with the conjugation action.
Write a lift over \(k[e]/e^2\) as
\((1+eZ)\bar\rho\). At a prime unramified in the residual field with transvection Frobenius \(v\)
choose arithmetic Frobenius \(\sigma_v\), put \(F_v=\bar\rho(\sigma_v)\),
\(N_v=F_v-I\), and write
\[
             d_v(Z)=\Tr(Z(\sigma_v)F_v).
\]
For \(Z(\tau_v)=\lambda_v N_v\) on a tame generator
this is independent of the Frobenius lift, since
\(\Tr(N_v F_v)=0\). Both readings are invariant under strict
equivalence. By the local equations of Theorem~\xref{I.1}{th:once},
these inertia values and \(d_v=0\) are precisely the first-order
conditions at \(v\). Indeed the ordered equations put the image
of the inertia variation in \(\ker N_v\) and kill
\(\operatorname{im} N_v\), the same line. The mark is free
because \(U_v+v/U_v\) has zero derivative.

\Needspace{11\baselineskip}\phantomsection
\begin{lemma*}[Two prescribed inertia values]\label{lem:icosapair}
Fix a transvection prime \(l\) and a finite set \(S\) of
places away from \(l\) containing \(2,\infty\) and the residual
ramification. Fix any finite list of \(M\)-cocycles unramified
outside \(S\cup\{l\}\) with inertia proportional to \(N_l\)
at \(l\). For a positive-density set of transvection primes
\(q\) outside \(S\cup\{l\}\), each listed cocycle has the same
trace derivative at \(q\) as at \(l\). There is also a cocycle
\(Z\) unramified outside \(S\cup\{l,q\}\), locally a coboundary
on \(S\), with
\[
    Z(\tau_l)=N_l,\quad Z(\tau_q)=N_q,\qquad d_l(Z)=d_q(Z)=0 .
\]
\end{lemma*}

\begin{proof}
\emph{Matching Frobenius and one ray class.}
Choose coordinates with \(F_l=I+X\), \(X=E_{12}\). Write
\(H=\{h_s=I+sX:s\in k\}\) and \(E=\Omega^H\), where
\(\Omega\) is the residual splitting field. The decomposition group at
\(l\) lies in \(G_E\) and specifies a degree-one prime \(L\)
of \(E\). Choose a ray modulus on \(E\) at all places over
\(S\) and at every place over \(l\) \emph{except} \(L\).
Include positivity at the real places and take the finite
exponents large enough for elements congruent to one to be
local squares.

Take the Galois closure over \(\Q\) of the compositum of
the ray class field, \(\Omega\) and the fields of the listed
homomorphisms \((Z_i,\bar\rho)\) into
\(M\rtimes{\rm SL}_2(k)\). In this finite group take the image
of the chosen \emph{lift} \(\sigma_l\). The closure may
ramify at \(l\), so we prescribe a group element here.
Only on restriction to the ray field at \(L\) will we need
an unramified Frobenius. Chebotarev gives a positive-density set of
unramified \(q\) with this conjugacy class. Choose a place
realising that element itself. This gives the prescribed
derivatives, \(F_q=F_l\), and a degree-one prime \(P\) of \(E\)
over \(q\). In the ray field the two restrictions are Frobenius
at \(P,L\), since \(L\) was omitted. Thus
\(P/L=(\alpha)\) with \(\alpha\) satisfying the ray conditions
\cite[V, Theorems 3.5--3.6]{I.2-MilneCFT}.

\emph{Producing the inertia values.}
Let \(\chi:G_E\to\F_2\) be the character of \(\sqrt\alpha\).
Corestrict \(X\chi\) to \(G_\Q\), obtaining \(Z\).
Explicitly, for representatives \(g_i\) of the left cosets
of \(G_E\), sum
\[
       (g_{\sigma i}\cdot X)
       \chi(g_{\sigma i}^{-1}\sigma g_i)
\]
over \(i\) to obtain \(Z(\sigma)\). This is a cocycle by
additivity and \(H\)-invariance of \(X\). Changing the
representatives adds a coboundary, by the same formula.
Locally choose representatives along each decomposition orbit
starting from one fixed representative for that orbit. The
arguments of \(\chi\) then belong to the corresponding local
group in \(G_E\). Thus a local character which is zero
contributes nothing, in particular at all places over \(S\).
At primes unramified in the residual field inertia fixes each coset, so only
ramified characters contribute to inertia.

At \(l,q\) only the identity coset has odd valuation, giving
the two claimed values. At \(l\) all other local characters
are trivial, so the Frobenius value is a multiple of \(X\)
up to a coboundary and \(d_l=0\). The construction leaves
\(d_q\) undetermined. Matching Frobenius in the earlier fields
cannot prescribe this last reading, since \(\alpha\) depends on \(q\).

\emph{The self-pairing at the new prime.}
We calculate a central lifting obstruction over \(E\).
Write \(D=(a,b,c)\) for the matrix with diagonal \(a,a\)
and upper and lower entries \(b,c\). On \(M\times k\) use the
group law
\[
 (D,r)(D',r')=(D+D',r+r'+aa'+bc').
\]
The extra term is bilinear. Lift conjugation by \(h_s\) to
\[
 (a,b,c,r)\longmapsto
     (a+sc,\ b+s^2c,\ c,\ r+s(ac+b^2)).
\]
Indeed the change in \(aa'+bc'\) is \(s(ac'+ca')\), the
polarisation of the last correction. In composing two lifts
the extra terms cancel by \(s^4=s\). Taking the semidirect
product with \(H\) gives a central extension of \(M\rtimes H\)
by the additive group of \(k\). Pull it back along
\((Z,\bar\rho)|_{G_E}\).

At places above \(S\) the obstruction vanishes by conjugacy to
the residual lift. At every other place away from \(l,q\) the
map is unramified, so we can lift Frobenius freely. Consider
\(v=l,q\). On the fifteen cosets \(F_v\) fixes three and
exchanges six pairs, as seen on the nonzero columns of \(k^2\).
At a fixed place use the corresponding conjugate coordinates
with residual Frobenius \(h_s\), \(s\ne0\). The inertia value
is \(sX\) and the Frobenius cocycle value is \(D\), so
\(d_v=sc\). The lift \((sX,0)\) has order two. Conjugation
by a lift of Frobenius changes its central coordinate by
\[
           s(s^2)+sc=1+d_v .
\]
Here the first term comes from \(h_s\) and the second from
the group commutator. This is the defect in the tame relation,
since \(v\) is odd. At a degree-two place residual Frobenius
is trivial and its cocycle value is conjugate to
\(D_0+F_v\cdot D_0\) with \(D_0=Z(\sigma_v)\), by the cocycle
rule for \(\sigma_v^2\). This commutes
in the extension with a lift of \(N_v\), since the commutator
is the matrix trace pairing and \(F_v\) fixes \(N_v\).
The defect there is zero.

To read these defects as local invariants, push out by any
binary linear functional on \(k\), identifying \(\F_2\) with
\(\mu_2\). The resulting local class vanishes exactly when
the defect bit vanishes. Indeed wild inertia has odd order
in every finite quotient and any lift here kills it. Changing
either tame lift by a central element leaves the relation
unchanged, and the tame presentation suffices for existence.
Thus the local Brauer invariant is half the defect bit.
Summing over \(E\) by \cite[VIII, Theorem 4.2]{I.2-MilneCFT}
gives \(3(1+d_l)+3(1+d_q)=0\) in \(k\), since this holds
after every binary functional. Hence \(d_q=d_l=0\).
\end{proof}

\begin{proof}[Proof of Theorem E]
\emph{The first two primes.}
Use Theorem~\ref{th:tworaise} at \(l=631\). Normalise a tangent
with nonzero inertia to have \(\lambda_l=1\), and set its
added mark to one. The proof works also at \(3319\).
Here are the additional checks in \texttt{check\_a5\_transvection.py}.
We have \((-p/3319)=-1\), the same splitting degrees, six
principal moving primes and the same vanishing on the four
old classes. With the ten test primes in the same order the
successive counts are
\[
             1860,\ 669,\ 264,\ 120,\ 69,\ 27,\ 15,\ 15,\ 12,\ 12 .
\]
All twelve read zero at the three fixed places. Thus the
argument excluding a missing ramified tangent applies unchanged.
Moreover at \emph{either} prime the twelve candidates for
the other prime all read zero at the three fixed places.
The three-row trace test therefore gives zero for both cross
derivatives. This last test is needed to keep both tangents
at the joint level.

\emph{Induction.}
Maintain a basis of the base tangents with \(U_p=1\) and
one cocycle \(Z_i\) per selected prime \(q_i\), with inertia
coefficients \(\lambda_{q_j}(Z_i)=\delta_{ij}\), unramified
outside \(2,p,q_i\). All derivatives at the selected primes
vanish, including on the base tangents. Use the
\hyperref[lem:icosapair]{two-prime lemma} with this list,
\(l=631\) and \(S\) consisting of \(2,p,\infty\) and the other
selected primes. The old derivatives still vanish at the new
prime \(q\). Add the cocycle
\[
                         Z_q=Z+Z_l .
\]
Here \(Z_l\) denotes the normalised cocycle at \(631\).
The two inertia values at \(l\) cancel, while the value at
\(q\) is \(N_q\). All derivatives vanish by construction.
At \(2,p\) this tangent is locally equivalent to the original
\(Z_l\), so use its ordinary unit and original tame mark.
In particular finite flatness is retained. The new class
satisfies the local equations with all added marks one.
Since each \(Z_i\) is unramified at every other added prime,
the construction works on every finite subset, even after
omitting \(l\).

\emph{Counting and passing to Hecke algebras.}
Theorem~\ref{th:transvection} applies successively by the
base comparison of Corollary~\ref{cor:icosa}. Hence these are
actual Hecke tangents. On the tangent space with \(U_p=1\)
the map to \(k^Q\) given by inertia is onto. Its kernel is
exactly the three base tangents together with the \(t\) pure
added marks. Indeed vanishing inertia gives a base lift, and
all base derivatives at the added primes vanish. The kernel
modulo scalar twists and marks has dimension one. No scalar
twist accounts for nonzero \(\lambda_q N_q\). This proves
the formulas for \(B_Q\) and \(V_{\rm pr}(Q)\). Releasing
\(U_p\) adds exactly one. The scalar tangent of \(-p\)
is unramified at two, moves \(U_p\) by the local calculation
of Theorem~\ref{th:icosa}, and has zero trace derivative
at every transvection. Indeed a Frobenius at \(p\) trivial
on \(\sqrt p\) acts nontrivially on \(\sqrt{-1}\). At two
the twist is unramified and its binary module is finite
\'etale. All the added marks can vary
independently even with the representation fixed.

Finally \hyperref[th:branches]{Theorem C} preserves full
multiplicity two and cuts out the simultaneous new image
by \(U_q^2-1\). Modulo two these equations are squares in
the radical, so they remove no tangent. All forms are already
new at \(p\) by residual ramification. Fixing the added marks
in this special fibre is a further quotient. By the
\hyperref[cor:addedsigns]{added-sign corollary} the integral
sign quotients are torsion-free and give the actual sign
images. Their reductions therefore realise this same quotient.
\end{proof}

For example, the full and new blocks at
\(212651\cdot631\cdot3319\) both have embedding dimension eight.
After fixing \(U_p\) and both added marks the dimension is five,
of which three directions are nonscalar. Even good traces detect
all three. More generally the \(t\) inertia classes are detected
by the trace differences in Theorem~\ref{th:tworaise}, and the
old nonscalar class by \(Y\). The image of the good trace
algebra therefore has embedding dimension at least \(t+1\).
Here the residual conductor stays prime but the Hecke level
grows. The prime-level question of Kilford--Wiese
\cite[Question 1.9]{I.2-KW} remains separate.

\Needspace{16\baselineskip}\phantomsection
\begin{corollary*}[The minimal resolutions at \(212651\)]\label{cor:icosabetti}
For \(Q\) in \hyperref[th:icosagrowth]{Theorem E}, both \(A_Q\)
and its simultaneous new quotient have
\[
 \boxed{\displaystyle P_k(z)=\frac{1}{(1-3z)(1-z)^{1+2t}}.}
\]
Thus \(\beta_i=\sum_{h=0}^i3^{i-h}\binom{2t+h}{h}\) in both cases.
Their minimal power series presentations over \(k=\F_4\)
have \(4+2t\) variables and \(7+2t\) relations.
More generally impose oldness at \(o\) primes and newness at
any disjoint set. Fix \(s\) signs chosen among \(W_p\) and the
involutions at the required new primes. For the special fibre \(R\) of this integral image,
\[
 e=e(R)=4+2t-o-s,\qquad
 P_k^R(z)=\frac1{(1-3z)(1-z)^{e-3}},\qquad
 \#\{\text{minimal relations}\}=e+3 .
\]
\end{corollary*}

\begin{proof}
The \hyperref[cor:threeseries]{common series calculation}
gives the series and relation count once we know \(e\).
Use the \(A_5\) case of the
\hyperref[cor:addedsigns]{added-sign corollary} also for \(W_p\).

The independently prescribed inertia values in
\hyperref[th:icosagrowth]{Theorem E} show that the \(o\) old
equations give \(o\) independent linear terms. The \(s\) sign
equations give another \(s\), by the pure added marks and
the original scalar twist, all with zero added inertia.
The new equations have no linear terms. This proves the
formula for \(e\).

\end{proof}

For example, the first five Betti numbers at the base are
\(1,4,13,40,121\). Both special fibres at \(5603\) have that list too, although
one has length sixteen and the other eight. Both have embedding
dimension four by the calculation in Section~\xref{I.1}{sec:once}
and the quadratic new equation. The calculation of the full
series at \(212651\cdot631\) does not require the still unknown
length there.

\subsection{Multiplicity from the splitting field}\label{sec:artinmult}

For an icosahedral system the arithmetic needed to compute
multiplicity can be much smaller than the arithmetic needed
to compute the algebra. The first step supplies a lower bound
independently of the dyadic rows.

\begin{theorem}[An icosahedral multiplicity test]\label{th:artinmult}
Let \(\Omega/\Q\) have group \(A_5\), unramified at finite
primes outside \(p>5,\ p\equiv3\bmod4\). Assume nontrivial
complex conjugation, complete splitting at \(2\), and
decomposition group equal to inertia of order two at \(p\).
Use either identification with \({\rm SL}_2(\F_4)\).
The residual representation occurs in weight two at level
\(\Gamma_0(p)\), with multiplicity at least two on \(J_0(p)\).
In the degree-fifteen test of Section~\ref{sec:icosa} one
may first restrict to square classes whose three conjugates
over the quintic have product a square. If at most four classes
survive and the two unions of supports \(S_-,S_2\) of these
survivors are nonempty and distinct,
then the multiplicity is exactly two.
\end{theorem}

\begin{proof}
\emph{The lower bound.}
Embed the group as the icosahedral group in
\({\rm PGL}_2(\mathbf C)\). At \(p\) lift the cyclic local
image using \({\rm diag}(1,-1)\), and elsewhere at finite
places use unramified lifts. Tate's lifting theorem with
prescribed inertia \cite[Theorem 3.1 and Proposition 3.3]{I.2-BG}
gives an irreducible Artin representation of conductor \(p\).
It is odd because complex conjugation is projectively nontrivial.
The determinant is the quadratic character of conductor \(p\)
by the prescribed inertia. The odd Artin theorem
\cite[Theorem 10.1(ii) and Section 10.2]{I.2-KhW} gives the
corresponding weight-one newform, of level \(p\) by the
conductor correspondence.

Reduce at a prime over two. The scalar kernel reduces trivially,
since its squares are determinant values. On elements of
projective orders \(1,2,3\) the reduced traces are \(0,0,1\).
For order five, if \(\zeta\) is the eigenvalue ratio, the
trace squared divided by the determinant is
\(2+\zeta+\zeta^{-1}\). The two classes thus give the two
primitive elements of \(\F_4\), interchanged by squaring.
Together with the determinant these traces give the
characteristic polynomials of the natural representation
up to coefficient Frobenius. This
identifies the semisimplification and hence the irreducible
reduction. Both systems occur by coefficient conjugation.

By the integral \(q\)-expansion principle at good reduction
on \(\Gamma_1(p)\), the normalised form reduces to a nonzero
Katz cusp form \(f\) with trivial diamonds. Its Hasse multiple
and the square of its inverse coefficient-Frobenius conjugate
have expansions \(f(q),f(q^2)\). The odd eigenvalues agree
and \(T_2\) interchanges them since \(a_2(f)=0\), by the
recursions in Section~\ref{sec:icosa}. This gives an ordinary
system of level \(\Gamma_0(p)\) since \((p-1)/2\) is odd.
Now apply \cite[Corollary 4.4]{I.2-Wmult} and
\cite[Proposition 2.6]{I.2-KW}.

\emph{The upper bound.}
Use the full marked tangent with \(U_p\) allowed to move.
The lower-entry injection in Section~\ref{sec:icosa} was
proved on precisely this space modulo scalar twists and the
pure mark. Over the degree-fifteen field the lower entry of
a coboundary is zero, since the residual subgroup is upper
unitriangular. Diagonal conjugation scales the entry by the
three elements of \(\F_4^\times\). Their sum is zero, so the three
conjugate binary characters sum to zero. This is the asserted
product condition on square classes. Thus at most one
nonscalar coordinate \(y\) remains,
and if present its two off-diagonal columns are independent.
A scalar tangent is a linear combination of the characters of
\(-1,p\) with an arbitrary change of the ordinary mark.
Indeed the dyadic valuation is even by the finite flat test.
The character of \(-1\) is allowed, since its dyadic extension
comes from a unit, and is detected on \(\tau\) where
coboundaries vanish. The pure mark is independent of it.

Choose a complement to the scalar and mark subspace.
Keep this complement, the \(-1\) direction and the pure mark.
This costs at most one linear equation. Absorb the scalar parts
of the two matrices into the inertia and mark coordinates.
They are independent coordinates on the two retained scalar
and mark directions. The dyadic
multiplicity lemma (Lemma~\xref{I.1}{lem:multcut}) applies, regardless of which scalar
character moves \(U_p\). Neither sign freeness nor the
integral comparison enters this bound.
\end{proof}

\begin{corollary}[Seventeen prime levels]\label{cor:seventeen}
For each of the seventeen quintics in
\hyperref[tab:a5fields]{the table below}, both coefficient embeddings
give multiplicity at least two. The column test proves equality
at fourteen levels. At \(209939,322403,961643\) it gives only
the lower bound. At the ten primes
\[
 \begin{gathered}
 212651,\ 263083,\ 489659,\ 624731,\ 691931,\\
 821971,\ 903527,\ 947707,\ 948659,\ 966379
 \end{gathered}
\]
the full refined integral comparison holds with rank eight.
\end{corollary}

\begin{proof}
The field inputs in \texttt{check\_a5\_readings.py} give the
signatures, discriminants and splitting at two. Each quintic field
\(K\) has discriminant \(p^2\) and an irreducible degree-fifteen
resolvent defining \(E\). Thus the group lies in \(A_5\) and has
order divisible by fifteen, forcing equality. The regulator argument
of Corollary~\ref{cor:icosa} gives \(v_2(h_E)=v_2(h_K)\).
The two ramified quadratic factors at \(p\) coincide, since their
discriminant classes multiply to a square. Thus decomposition equals
inertia. For a surviving square class \([a]\) write \((a)=I^2\).
The product condition gives zero orbit sum for \([I]\) in
\(\mathrm{Cl}(E)[2]\). Extension from the quintic identifies the
two \(2\)-primary groups, since the norm composite is cubing
and their orders agree. Hence \([I]\) is fixed, so \([I]=0\)
and a unit represents \([a]\). At ten split primes per field the
weight test on units leaves four square classes including zero.
The two
supports each have size twelve. Their intersection has size nine
except at \(209939,322403,961643\), where it has size twelve.
Thus the column test of Theorem~\ref{th:artinmult} alone determines
the multiplicity at fourteen levels.

For the additional conclusion, the two double roots \(r\)
modulo \(p\) in each of the ten cases give nonzero square
residues \(-2P(r)/(pP''(r))\), as checked in
\texttt{check\_a5\_readings.py}. Hence the completion is
\(\Q_p(\sqrt p)\) by Hensel lifting as at \(212651\).
The sign criterion holds since \(A_5\) has trivial
abelianisation. The same field test bounds the projective
tangent with the sign fixed. The weight-one form therefore
gives the comparison by Theorem~\ref{th:icosa}. The symbol
calculation at \(212651\) gives a separate check there.
\end{proof}

\Needspace{14\baselineskip}
\paragraph{The seventeen fields.}\label{tab:a5fields}
In Corollary~\ref{cor:seventeen} use \(x^5+\sum_{j=0}^4 c_j x^j\), constant coefficient first.
{\small
\[
\begin{array}{r|r@{\quad}r|r}
 p&(c_0,\ldots,c_4)&p&(c_0,\ldots,c_4)\\\hline
169019 & -128,376,1,7,-1 & 821971 & -29152,2580,-447,75,-1\\
200483 & -8312,-4658,-899,-83,-1 & 854083 & 16088,6054,1097,57,-1\\
209939 & -8192,-416,46,35,-2 & 903527 & 6726,1409,-452,-2,-2\\
212651 & 6912,-3240,150,67,-2 & 923179 & -61102,17813,624,-214,-2\\
263083 & 1128,1492,798,95,-2 & 947707 & -15214,8045,-1040,18,-2\\
322403 & 1616,676,24,-27,-2 & 948659 & 5568,5888,-764,-60,-1\\
489659 & -46696,-5158,-703,-3,-1 & 961643 & -56272,12580,656,-227,-2\\
624731 & 33184,12132,201,-45,-1 & 966379 & 21148,-9068,1781,-37,-1\\
691931 & 12616,-8620,2406,-225,-2 &  & \\
\end{array}
\]}

\paragraph{The exact result at all seventeen levels.}
We can dispense with the column test for the multiplicity.
The equality of the two class ranks proved above gives \(d=0\)
in Theorem~\ref{th:a5prime}, hence \(a=0\). By the minimal comparison
of Theorem~\ref{th:minimalns}, both coefficient embeddings at all
seventeen levels give multiplicity two, four generators and
seven minimal relations. The column test remains an independent
check at the fourteen levels where it decides equality.

For reducible systems the socle can grow.

\begin{theorem}[The binary Eisenstein block]\label{th:coheis}
Let \(N\) be odd squarefree with \(t\ge2\) prime factors.
Order \(a_i=v_2(p_i-1)\) increasingly, put \(\epsilon=\mathbf1_{a_1>1}\)
and \(d_i=a_i-\epsilon-\mathbf1_{i=1}\). At the binary system
\(T_\ell=\ell+1\) for \(\ell\nmid N\), \(U_p=1\) for \(p\mid N\),
let \(T\) be the full cuspidal block and \(H=H^1(X_0(N),\Z_2)_\m\).
There is a quotient \(H\twoheadrightarrow\bigoplus_i\Z/2^{d_i}\)
with scalar action \(T_\ell=\ell+1,\ U_p=p\). Thus
\[
 \dim_{\F_2}\soc(T/2T)+1\ \ge\
 \dim_{\F_2} H/\m H=\dim_{\F_2}(H/2H)[\m]\ \ge\ \#\{i:d_i>0\}.
\]
The last count is \(t\) if every \(p_i\equiv1\bmod8\), and
\(t-1\) otherwise. Any free pair in \(H\) has colength at least
\(\sum_{i=1}^{t-2}d_i\). On \(Y_0(N)\) at least \(2^t-1\)
generators are needed over the full image on open cohomology.
\end{theorem}
P12 uses the Shimura subgroup and cusp residues. Unbounded
irreducible multiplicity remains open here.

\begin{theorem}[Class group multiplicity and embedding dimension]\label{th:unified}
Take the minimal problem of \ref{th:threeclasses} before the rank test.
Write \(G\) for the residual image, \(\Omega=\overline\Q^{\ker\bar\rho}\) for its splitting field,
\(t=\mathbf1_{\Omega\text{ totally real}}\) and \(s=\omega(N)\). Put
\[
 V=\operatorname{ad}^0\bar\rho/kI,\qquad
 m_V=\dim_k\operatorname{Hom}_{k[G]}
       ((\mathrm{Cl}(\Omega)/2)\otimes_{\F_2} k,V).
\]
For nonsolvable image \(G={\rm SL}_2(k)\), the comparison of \ref{th:minimalns} gives
\[
 e(A)=m_V+s+3+t-\epsilon,\qquad 0\le\epsilon\le1 .
\]
Here \(\epsilon\) is the rank of transgression on these maps into
\(H^2(G,V)\). It vanishes for \(A_5\), giving \(e(A)=m_V+4\)
in \ref{th:a5prime}. For dihedral image with odd rotation order \(e(\mathcal R/2)=m_V+s+2+t\).
In the cubic family of Theorem~\xref{I.1}{th:oct} we have \(m_V=\rho_K\)
and \(m_V+1\le e(A)\le m_V+3\) even without a comparison.
\end{theorem}
Thus at prime level in either the cubic or the nonsolvable family,
unbounded embedding dimension is equivalent to unbounded multiplicity
of \(V\) in the largest semisimple quotient of the class group modulo
two over \(k\). In \ref{th:a5prime} the relative rank satisfies \(m_V\le(\rho_E-\rho_K)/2\le2m_V+1\). P13 tests \(\epsilon\) with two involutions.
Unboundedness itself remains open here.

\section{Congruent newforms and coefficient fields}\label{ch:15}

\subsection{Two lines with opposite root numbers}
Use the repeated-root family of Section~\xref{I.1}{ch:5} and the integral
sign lattice of Theorem D. We first count the lines locally,
then ask how large their global coefficient fields can be.

\Needspace{16\baselineskip}\phantomsection
\begin{corollary*}[Newforms with opposite root numbers]\label{cor:localpairs}
For \(p,q,j\) as in Theorem~\xref{I.1}{th:raised431}, including \(j=2\)
for the unequal pair, the dimensions on the newspace at \(pq\) are
\[
\begin{array}{c|cc}
     &W_q=+1&W_q=-1\\ \hline
 W_p=+1&j+1&j+1\\
 W_p=-1&j-1&j-1
\end{array}
\]
Fix such a prime \(p\), for instance \(431\). For a set of primes
\(q\) of natural density \(1/8\), there are two normalised newforms
of weight two and level \(pq\) with opposite root numbers. They
are congruent modulo \(2\), and each coefficient field has a
place above \(2\) with completion \(\Q_2\).

More generally take the prime system of Theorem~\xref{I.1}{th:primenormal}
at \(p\) and a nonempty set \(Q\) of \(t\) distinct odd primes inert
in \(\Q(\sqrt{-p})\). Let \(D_Q\) be the dimension new at all
primes of \(p\prod_{q\in Q}q\) in this system. For every choice of
the added signs, the dimension with \(W_p=\epsilon\) is
\[
                  D_Q/2^{t+1}+(-1)^{t+1}\epsilon .
\]
Every joint sign occurs. The quotient by the sum of the integral
sign lattices has exponent \(2^{t+1}\), also the exact denominator
of each joint sign projector in the new order.
\end{corollary*}

\begin{proof}
At prime level \(d=2\) by genus theory. For each fixed pattern
of added signs, \hyperref[th:signlattice]{Theorem D} contributes
\(a\) to each original sign and two more to \(\epsilon_t\).
For a single eligible prime the full rank is \(4(j+2)\)
by Theorem~\xref{I.1}{th:raised431}. Subtracting the two translates
of the rank-four base gives \(D_Q=4j\) and \(a=j-1\).
Thus the integral statement behind the table is
\[
 E_{\{q\}}\simeq\Z_2[G]^{j-1}\oplus\Z_2[\langle W_q\rangle]_+^{\,2},
 \qquad
 E_{\{q\}}\Big/\sum_\chi E_{\{q\}}^\chi
       \simeq C_2^{\,2j}\oplus C_4^{\,j-1}.
\]
At either \(W_q\)-sign, fixing \(W_p=-1\) gives
\(\Z_2^{j-1}\oplus\F_2^2\) before removing torsion.
The last row uses the \hyperref[par:scalar41]{two-prime check}.
\[
\begin{array}{c|c|c|c|c}
  \text{level}& Q&D_Q&a&E_Q/\sum_\chi E_Q^\chi\\ \hline
 5603&\{13\}&8&1&C_2^4\oplus C_4\\
 15947&\{37\}&16&3&C_2^8\oplus C_4^3\\
 39221&\{7,13\}&16&1&C_2^7\oplus C_4^5\oplus C_8
\end{array}
\]

The denominator and the occurrence of both original signs
follow directly from \hyperref[th:signlattice]{Theorem D}.

\emph{The two lines over \(\Q_2\).}
By the ray count (\S\xref{I.1}{par:raycounts}) the case
\(j=2\) has density \((1/4)(1/2)=1/8\). The good projector
is defined over \(\Z_2\) since the residual system is binary.
The two sign spaces with \(W_p=-1\) are therefore lines over
\(\Q_2\). All Hecke operators act on each by scalars in
\(\Q_2\). The normalised eigenform on each line thus has all
coefficients in \(\Z_2\) and the completion they generate is
\(\Q_2\). The reductions agree at every index, including the
bad primes. In weight two the Fricke functional equation gives
root number \(-W_pW_q\). The rational signs are Galois invariant,
so the two forms belong to distinct global orbits.
\end{proof}

The density counts the primes selected by \(j=2\). Larger sign
spaces might also contain lines over \(\Q_2\).

\Needspace{15\baselineskip}\phantomsection
\begin{corollary*}[Wiles defect on the two new lines]\label{cor:raiseddefect}
Take \(p,q\) as in Theorem~\xref{I.1}{th:raised431} with \(j=2\).
Let \(E\) be the integral \(q\)-new Hecke image in this block,
retaining both signs. For \(\sigma=\pm1\), let
\(\lambda_\sigma:E\to\Z_2\) be the line with
\(U_p=1,\ U_q=\sigma\), of root number \(-\sigma\).
The lengths at this point, in the notation of
Theorem A (Paper 1), are
\[
\begin{array}{c|ccc}
 \text{order}&\ell\Phi&\ell\Psi&\delta_{\lambda_\sigma}\\ \hline
 E&4&2&2\\
 E_\sigma=E/(U_q-\sigma)&3&1&2
\end{array}
\]
Here \(E_\sigma\) is the integral image on the indicated \(q\)-sign.
For each such \(p\), including \(431\), these \(q\) have natural
density \(1/8\) among primes.
\end{corollary*}

\begin{proof}
Write \(k=\F_2,\ \bar E=E/2E,\ u=1+U_p,\ v=1+U_q\).
In the \hyperref[th:branches]{common quotient} modulo two,
\(v^2=0\) kills the old \(T_q\). The radical of the base has
square zero and basis \(u,T_2+1,T_q\) by the proof of
Theorem~\xref{I.1}{th:raised431}. Thus \(u,v\) are independent
modulo the radical square. Fixing both gives \(k[c,z]/(c,z)^2\)
by the same theorem.
Hence \(e(\bar E)=4\), dropping to three on fixing \(U_q\).

\emph{Congruences.}
The \hyperref[cor:localpairs]{sign table} makes each indicated
space a single line. Its supported lattice is the annihilator
of the evaluation kernel. By \hyperref[th:signlattice]{Theorem D}
there is one regular summand. Hence \(u(1+\sigma U_q)/4\)
has exact denominator four, giving \(\ell\Psi=2\). On fixing
\(U_q\) the \hyperref[cor:signedcuts]{signed quotient} is the
integral image and retains a regular pair for \(U_p\).
The projector \(u/2\) gives \(\ell\Psi=1\).

\emph{Cotangents.}
On the two \(U_p=1\) lines the image is \(R=\Z_2[U_q]\)
since all eigenvalues agree modulo two and \(1,U_q\) give
\((1,1),(1,-1)\). Hence
\(J=\ker\lambda_\sigma=\Z_2(U_q-\sigma)+K\) with \(K=\ker(E\to R)\).
Now \((U_q-\sigma)^2=-2\sigma(U_q-\sigma)\) and
\(2K=(1-U_p)K\subset J^2\). Thus \(2J\subset J^2\)
also on passing to the fixed sign. Since the augmentation
splits, \(J\cap2E=2J\). The cotangent lengths are therefore
the two embedding dimensions above. Both defects follow
since the ramification index is one.
\end{proof}

\Needspace{16\baselineskip}\phantomsection
\begin{corollary*}[Two global degrees]\label{cor:localsigns}
At \(5603\) the two newforms with \(W_{431}=-1\) in this block
have coefficient fields of degrees \(108,87\) over \(\Q\) for
\(W_{13}=+1,-1\), respectively. Neither comes from an elliptic
curve over \(\Q\).
\end{corollary*}

\begin{proof}
We check the new ranks directly at two levels.
On rational plus modular symbols take the cuspidal newspace
and split it by \(W_{431},W_q\). In each piece choose a lattice
stable at \(2\) for \(T_3,T_5\). Count the generalised kernel
of \(T_3-1\) modulo two, then impose \(T_5-1\) in the same way.
These primary ranks lift by idempotent lifting. The relative
symbol calculation in \S\xref{I.1}{sec:raised431}
identifies the joint projector. In order \(++,+-,-+,--\),
\[
\begin{array}{c|c|c|c}
 N &\text{new before localisation}&T_3&T_3,T_5\\ \hline
 5603 &(107,129,108,87)&(3,4,2,1)&(3,3,1,1)\\
 15947&(316,350,329,296)&(13,14,12,11)&(5,5,3,3)
\end{array}
\]
On each of the last two rational pieces at \(5603\) the
characteristic polynomial of \(T_2\) is irreducible over \(\Q\).
Thus \(a_2\) alone has the indicated degree. All conjugates
remain in the same rational sign space, so the coefficient
field can be no larger.
\end{proof}

The script \texttt{check\_431\_signs.py} with \texttt{-{}-new}
gives the table. Its shorter route imposes \(U_q=-W_q\)
on the sign spaces of all plus symbols. The old polynomial
excludes these roots on the \(q\)-old cusp space, \(T_3-1\)
removes the rational cusp boundary, and residual ramification
excludes \(431\)-old forms. This gives the same final column.
Both give base ranks \(1,3\) in order \(+,-\).

\subsection{Two calculations at the original level}
\paragraph{Cutting out the sign.}\label{par:signcut}
In the block \(B\) at \(431\), the sign \(U_{431}=-1\)
has rank one by Theorem~\xref{I.1}{th:wiles}. Write \(e_1\) for its
rational projector. Then \(2e_1=1-U_{431}\) is primitive in
\(B\), since \(e_1\) would otherwise be an idempotent in a
local order. It therefore generates the entire intersection
of its rational line with \(B\). Hence \(B/(1-U_{431})\)
is exactly the integral image on the other sign.

\paragraph{The two curves.}
Use \(E_0,E_1\) on page~1 and order the roots of \(y^3-y-8\)
at two by \(24,13,27\bmod32\). Take an eligible \(q\) and
the normalised \(x\) of Theorem~\xref{I.1}{th:raised431}. Write
\(i=2\) or \(3\) for the position of its unique residue
\(3\bmod4\).

\phantomsection\label{par:both431}\emph{One divisibility test for both curves.}
For either curve \(E_j\) at \(431\), we claim
\[
        4\mid\#E_j(\F_q)\quad\Longleftrightarrow\quad i=2 .
\]
Complete the square to get \(Y^2=F_j(X)\). With the division
roots \(a_0=(y^2-1)/4,\ a_1=(3y^2+7y)/8\), set \(D_j=F'_j(a_j)\).
Direct substitution gives
\[
 F_0=X^3+X^2/4-1,\qquad
 F_1=X^3-3X^2/4-17X/2-31/4,\qquad
 D_1=D_0\big((y^2+5y+8)/8\big)^2 .
\]
Both derivatives have norm \(431/16\). At the degree-one prime
over \(q\), each curve has just one nonzero rational two-torsion
point. In coordinates centred at its root write the equation
as \(Y^2=s(s^2+As+D_j)\). Duplication shows that a half must
have \(s^2=D_j\). Conversely, if \(D_j\) is square, one of
\(A\pm2\sqrt{D_j}\) is square since their product is the
nonsquare discriminant of the quadratic factor. That choice
gives a half. This proves the divisibility test reduces to the
common square class of the derivatives.

The only odd prime dividing \(D_1\) is the ramified prime
over \(431\), where \(x\) is square. The real value of \(D_1\)
is positive. Its dyadic valuations are \(0,-4,0\) and its odd
parts are \(1,1,7\bmod8\). Thus in reciprocity for \((D_1,x)\)
the symbol at the simple prime over \(q\) equals the symbol
at the third dyadic place. It is trivial precisely for
\(x_3\equiv1\bmod4\), proving the claim.

\subsection{Large coefficient fields on two prescribed lines}\label{sec:pairdegrees}

The two lines at \(5603\) above have
global degrees \(108\) and \(87\). To force both degrees to grow
we use congruences with one elliptic curve and find two coefficients
that detect the exact precision. Three questions give different
answers. How long does the line agree with the elliptic curve?
How long is it unramified at the added prime? How far can a weak
eigensystem common to both levels lift if we let the line move?

Let \(E=[1,-1,1,-9,-8]\) be the conductor-\(431\) curve with
\(U_{431}=1\) and \(a_2=-1,\ a_3=3\). Take
\(K=\Q(y)\), \(y^3-y-8=0\), ordering the dyadic roots by
\(24,13,27\bmod32\). Take the eligible primes \(q\) in the
unequal-pair row of Theorem~\xref{I.1}{th:raised431}. Thus \(j=2\).
Write \(\mathcal Q\) for the half with exceptional position
\(i=2\), that is, normalised residues \((1,*,5)\) or \((5,*,1)\)
with \(*=3,7\). For \(\sigma=\pm1\), let \(f_\sigma\) be the new
line above \(E[2]\) at level \(431q\) with \(U_{431}=1,\ U_q=\sigma\).
At its specified place above two put
\[
 \Delta_\sigma=\sigma(q+1)-a_q(E),\qquad d_\sigma=v_2(\Delta_\sigma),
 \qquad t_\sigma=\max\{n:\rho_{f_\sigma}\bmod 2^n
                       \text{ is unramified at }q\}.
\]
We use the Tamagawa exponent convention of Kim and Ota
\cite[Definition 2.12]{I.2-KimOta}. Their congruence-ideal comparison
in Theorem 1.1 assumes \(2\le k\le p-1\), excluding coefficient
prime two. Here we compute with the integral common quotient
of \hyperref[th:branches]{Theorem C}, including its torsion.

\begin{theorem}[Two independent congruence depths]\label{th:pairdegrees}
For every eligible \(q\) with \(j=2\) the two newforms have root numbers
\(-\sigma\) and coefficient field completions \(\Q_2\).
Put \(d=d_\sigma,\ t=t_\sigma\). Then
\[
 t=\begin{cases}
 1 & i=3\quad(d=1),\\
 5 & i=2,\ d=2,\\
 d+2 & i=2,\ d>2 .
 \end{cases}
\]
For \(i=2\) one always has \(d\ge2\). The classical congruence is
\[
 \begin{aligned}
 a_n(f_\sigma)&\equiv a_n(E)\pmod{2^d} &&(q\nmid n),\\
 v_2(a_2(f_\sigma)+1)&=v_2(a_3(f_\sigma)-3)=d &&(i=2).
 \end{aligned}
\]
With both signs fixed the common old and new quotient is
\[
       (\Z/2^{t+1})[\epsilon]/(2\epsilon,\epsilon^2).
\]
There are two maps to \(\Z/2^{t+1}\). Both reduce to
\(f_\sigma\) modulo \(2^t\), and exactly one preserves its
\(T_2\) at the extra digit. At any prime \(\ell\equiv3\bmod4\) inert
in \(K\), their \(T_\ell\) differs from \(a_\ell(f_\sigma)\)
by \(2^t\) exactly when \((\ell/q)=1\).

The set \(\mathcal Q\) has natural density \(1/16\). Within it
\(d_+-2,d_--2\) are independent with mass \(2^{-k-1}\) at \(k\ge0\).
For \(a,b\ge2\) the density among all primes is
\[
         \operatorname{dens}\{q\in\mathcal Q:
                d_+\ge a,\ d_-\ge b\}=2^{-a-b}.
\]
On \(\mathcal Q\), for \(\ell=2,3\) each form satisfies
\[
 [\Q(a_\ell(f_\sigma)):\Q]\ \ge\
    \frac{d_\sigma}{\log_2(|a_\ell(E)|+2\sqrt\ell)} .
\]
In particular for each integer \(B\ge1\) a set of primes of
density \(2^{-4B}\) gives \emph{both} \(a_2\)-degrees greater
than \(B\), with the same residual system and the sign orders
of the \hyperref[cor:raiseddefect]{raised defect corollary}.
\end{theorem}

Dieulefait, Jim\'enez Urroz and Ribet \cite[Theorem 1 and
\S\S2,4]{I.2-DJRlarge} obtain large coefficient fields at squarefree
levels with any prescribed number of factors. Their two-prime
argument uses a varying Eisenstein prime. We use the same norm
estimate with a fixed absolutely irreducible residual representation
at two. The two forms are singled out before any degree estimate.
Martin's Conjecture~A \cite{I.2-MartinMaeda} concerns all squarefree
levels with a fixed number of prime factors. Levels \(431q\) have
relative density zero among the two-prime levels. Even for
\(q\in\mathcal Q\), irreducibility of \(T_2\) on each entire
rational sign space on a common positive-density set remains open.

\begin{proof}
\emph{The first two bits.}
The \hyperref[cor:localpairs]{sign calculation} gives the lines,
their local fields and their root numbers. In the ray count (\S\xref{I.1}{par:raycounts}), fixing \(i=2\) selects half of the
unequal pairs. The exceptional entry and the real sign of the
generator \(z\) are independent free bits. Taking the norm shows
that \(q\bmod8\) is uniform on the four odd classes in \(\mathcal Q\).

By the \hyperref[par:both431]{common divisibility test},
\(4\mid\#E(\F_q)\) precisely for \(i=2\).
Since \(\Delta_+-\Delta_-=2(q+1)\), the two depths are
both one for \(i=3\) and both at least two for \(i=2\).
The Hasse bound makes them finite.

\emph{The common quotient measures the precision on a line.}
Fix \(\sigma\), abbreviating \(d=d_\sigma,\ \Delta=\Delta_\sigma\).
Let \(S\) be the base block with \(U_{431}=1\). This is the
integral image on that sign, since \(1-U_{431}\) generates the
kernel by the \hyperref[par:signcut]{sign calculation above}. Let \(R\) be the \(q\)-new
order in our block modulo \(U_{431}-1,U_q-\sigma\), retaining
all torsion. By \hyperref[th:signlattice]{Theorem D} and
Theorem~\xref{I.1}{th:raised431},
\[
 R=\Z_2\oplus J,\qquad J\simeq\F_2^2,\qquad J^2=0 ,
\]
where the augmentation \(\lambda\) is evaluation on \(f_\sigma\).
Indeed the integral sign module gives the two torsion summands,
and \(J\) injects modulo two where the radical squares to zero.

For \(b\in R\) take the inertia coefficient of
Theorem~\xref{I.1}{th:raised431}, using the \hyperref[par:unitpivot]{unit pivot}. It generates the inertia ideal at
\(q\) in \hyperref[th:branches]{Theorem C}. Taking the common quotient
of the old and new orders, then fixing the signs, gives
\[
 R/(b)= S/(T_q^{(0)}-\sigma(q+1)).
 \tag{*}
\]
Here the old Hecke operator is at the base level. On the old side
impose \(U_q^2=1\) and use the old quadratic at \(U_q=\sigma\).
On the new side impose unramifiedness by killing \(b\).
All operators away from \(q\), including \(T_2\), agree in this
quotient. Since \(b\) lies in the maximal ideal and \(\lambda(b)\ne0\)
by newness, \(bR=\Z_2 b\) meets \(J\) trivially.
By Theorem C we have \(t=v_2(\lambda(b))\), since the entries
of the inertia differences generate \((b)\). Thus the left
length in \((*)\) is \(t+2\).

To compute the right length put \(x=T_3-3\) and
\(X=T_q^{(0)}-a_q(E)\) in \(S\). Both generate the same trace
order \(\Z_2[x]=\Z_2[X]\). Indeed the base radical has basis
\(1+U_{431},1+T_2,T_q^{(0)}\) modulo two by eligibility in
Theorem~\xref{I.1}{th:raised431}. The row of \(T_3\) on the unit is
nonzero by inertness and the nonsquare norm \(-1\bmod3\).
Thus either trace supplies the parameter of
Theorem~\xref{I.1}{th:wiles} after fixing the sign. In particular
\(X=x\,u(x)\) for a polynomial with odd constant term, by the
augmentation at \(E\) and the nonzero tangent.

On the two remaining embeddings of \(S\), the quadratic factor
in the calculation at \(431\) (\S\xref{I.1}{par:manincert}) becomes
\(x^2+40x+240\bmod256\) after translation by three. Thus
\(v_2(x)=2\). To handle possible cancellation write \(x=4z\).
The monic polynomial for \(z\) reduces to
\(z^2+10z+15\bmod16\). Translating by one gives even linear
coefficient and constant term \(2\bmod4\), so
\(v_2(z-1)=1/2\). Since \(u(x)\equiv1\bmod2\), the same
holds for \(X/4-1\). On either embedding we get
\[
 v_2(X-\Delta)=
 \begin{cases}
  1&d=1,\\
  5/2&d=2,\\
  2&d>2.
 \end{cases}
\]
On \(E\) the valuation is \(d\). The determinant on the right
of \((*)\) therefore gives \(t+2=d+2v_2(X-\Delta)\), using
either quadratic embedding in the last term. This gives
the stated values of \(t\). In particular when \(d=2\)
the two quadratic embeddings contribute five in total,
so \(t=2+5-2=5\).

\emph{One more digit.}
Write \(b=\lambda(b)+j_0\) in \(R\). The class \(j_0\) is
nonzero. Indeed \(S/2S\) has square-zero radical of dimension
two and \(X\) is nonzero in it. Thus the right side of \((*)\)
has dimension two modulo two, forcing \(b\ne0\bmod2R\).
Complete \(j_0\) to a basis \(j_0,\epsilon\) of \(J\).
Eliminating \(j_0=-\lambda(b)\) gives the displayed common
quotient, since \(2j_0=0\) and \(t\ge1\). Its characteristic
is exactly \(2^{t+1}\).

Each map from that quotient to \(\Z/2^{t+1}\) sends
\(\epsilon\) to zero or \(2^t\). It agrees with \(\lambda\) modulo \(2^t\) since
\(J\) maps to elements killed by two. Subtracting \(\lambda\)
and dividing by \(2^t\) gives a derivation into the residue
field by the product rule, taking value one on \(b\). In the fixed-sign special fibre \(b=c\)
in the coordinates of Theorem~\xref{I.1}{th:raised431}.
The other tangent only moves the ordinary unit. Thus exactly
one of the two maps agrees with \(\lambda\) at \(T_2\), since
\(T_2=\alpha+2/\alpha\) has unit derivative. Both see the same
change at odd good traces. At an inert \(\ell\) the row for
\(c\) reads the norm of the normalised generator, of square
class \(-q^*\), by the tangent calculation there
(\(q^*=(-1)^{(q-1)/2}q\)).
For \(\ell\equiv3\bmod4\) the symbol is
\((-q^*/\ell)=-(\ell/q)\), proving the test.

\emph{Two individual coefficients.}
For \(i=3\) the congruence is just residual agreement.
Now restrict to \(q\in\mathcal Q\). We have \(t\ge d+2\).
The line itself therefore factors through \((*)\) modulo
\(2^{d+2}\). Under this map \(X\) goes to \(\Delta\), so \(x\)
has exact valuation \(d\). By Theorem~\xref{I.1}{th:wiles}, \(S\)
has basis \(1,x,y'\) with \(2y'=x(x+2)\), since the other
sign has \(T_3=1\). Thus \(y'\equiv x\bmod2^{d+1}\) in the target.
Both \(x,y'\) vanish at \(E\). This proves the claimed congruence
at every index prime to \(q\).

Write \(T_2+1=A x+B y'\) in \(S\). In the quadratic image
\(O=\Z_2[T_3]\) the translated polynomial gives
\(y'\equiv-19x-120\equiv x\bmod 2O\). The same
integral calculation (\S\xref{I.1}{par:manincert}) gives
\(T_2\equiv T_3\bmod 2O\). Since \(x\ne0\bmod 2O\), we have
\(A+B\) odd. Thus \(T_2+1\) also has exact valuation \(d\)
on the raised line.

In fact no classical level-\(431\) eigenform agrees away from
\(q\) to precision \(2^{d+1}\), meaning valuation at least
\(d+1\) with \(v_2(2)=1\). Such a form would be in the same
block by the residual traces and would have \(U_{431}=1\).
We just excluded \(E\). On either other embedding the difference
at three has valuation two if \(d>2\) and \(5/2\) if \(d=2\),
by the calculation of \(v_2(z-1)\) and rationality of the new
coefficient over \(\Q_2\).

\emph{Joint distribution.}
We must count the higher trace and determinant digits while keeping
the ray classes fixed. The image of \(G_\Q\) on \(T_2 E\) is
\({\rm GL}_2(\Z_2)\). Indeed inertia at \(431\) is unipotent
by modularity \cite[Theorem 0.4]{I.2-WilesMod} and \cite[Theorem 3.1(e)]{I.2-DDT}. It contains a transvection
nontrivial modulo two since the cubic discriminant is \(-431\).
Conjugate it to one with a different residual fixed line using
the residual \(S_3\). Taking primitive generators of the two
fixed lines as basis, the two unipotents are upper and lower
elementary matrices with unit entries off the diagonal. Their
closed cyclic subgroups give both elementary groups. These
generate \({\rm SL}_2(\Z_2)\) by elimination, and the determinant
is cyclotomic.

Over \(K\) the image is the preimage of the stabiliser of the
first basis vector modulo two, choosing this vector to correspond
to the root \(a\). Fix one allowed ray class modulo squares in
the count above. Its Frobenius matrices \(g\) reduce to the
nonidentity upper transvection. In the joint image of the ray
group and the Tate representation, the kernel of projection to
the ray group maps onto a subgroup containing
\[
               I+4e_{21},\qquad I+8M_2(\Z_2).
\]
Indeed every square in the image over \(K\) lifts to this kernel.
The first matrix is \((I+2e_{21})^2\), and matrices congruent to
\(I\) modulo eight have square roots congruent to \(I\) modulo
four, by the convergent binomial series.

At each finite precision Chebotarev over \(K\) counts the joint
image uniformly for the conjugacy-invariant conditions in use
\cite[8.30--8.31]{I.2-MilneANT}. Degree-one primes suffice and
there is precisely one above each selected rational prime.
Right multiplication by \(I+4e_{21}\) fixes the determinant and
changes the trace by \(4g_{12}\equiv4\bmod8\). Higher digits
of trace and determinant are jointly uniform. For \(n\ge3\),
multiplication by \(I+2^n Z\) adds the two digits
\[
            \Tr(\bar g\bar Z),\qquad \Tr(\bar Z)
\]
modulo two, independently because \(\bar g\) is nonscalar.
These permutations are used on elements of the finite image
before collecting conjugacy classes.

Consequently, conditional on \(\mathcal Q\), the determinant
\(q\) is uniform on odd residues, and given \(q\) the trace
\(a_q(E)\) is uniform subject to \(a_q(E)\equiv q+1\bmod4\).
All uniformity statements mean at each fixed finite precision.
Hence
\[
       U=(q+1)/2,\qquad V=(a_q(E)-(q+1))/4
\]
are independent uniform \(2\)-adic integers in this sense.
The pair \((V,V+U)\) is again uniform, and the two depths
are \(2+v_2(V),\,2+v_2(V+U)\). This proves the density formula.
In particular, conditional on \(\mathcal Q\), the two Tamagawa
exponents are independent, each equal to five with probability
\(3/4\) and at least \(k\) with probability \(2^{4-k}\) for
\(k\ge6\).

\emph{Global degrees.}
The algebraic integer \(a_\ell(f_\sigma)-a_\ell(E)\) is nonzero
and has valuation \(d_\sigma\) at the specified degree-one place.
Thus its absolute norm from \(\Q(a_\ell(f_\sigma))\) is divisible
by \(2^{d_\sigma}\). Every conjugate
has absolute value at most \(|a_\ell(E)|+2\sqrt\ell\)
by \cite[Th\'eor\`eme 8.2]{I.2-DelWeil}. Taking logarithms proves
the bound. Take \(a=b=2B\) and use \(1+2\sqrt2<4\).
\end{proof}

\paragraph{The extra digit at \(431\cdot31\).}
The signed symbol calculation gives
\[
\begin{array}{c|c|cc|rrr}
 q& U_q & d &t & a_2 &a_3 &a_{19}\\ \hline
 13&+1&4&6&15&211&183\\
 13&-1&2&5&59&7&211\\
 31&+1&2&5&203&119&163\\
 31&-1&2&5&139&119&227
\end{array}
\]
The three coefficients are modulo \(256\), computed on the dual
of the sign cuts by removing
the images of high powers of \(T_3-1,T_5-1\). The columns \(d,t\)
come from the theorem.

For \(q=31\) both raised lines give \((11,55,35)\bmod64\).
The primes \(3,19\) are inert in \(K\), with symbols
\((3/31)=-1,\ (19/31)=1\). Hence the weak lift at level
\(431\) matching \(T_2,T_3\) must give \(35+2^5=3\bmod64\)
at \(T_{19}\). This digit separates the weak lift from
both raised lines.
One can check this directly. In \(S/64S\), reducing the operators
from the base calculation (\S\xref{I.1}{par:manincert}) in the
basis \(1,x,y'\) gives
\[
 \begin{pmatrix}T_2\\T_{19}\\T_{31}\end{pmatrix}=
 \begin{pmatrix}63&16&21\\7&47&52\\4&55&36\end{pmatrix}
 \begin{pmatrix}1\\x\\y'\end{pmatrix}.
\]
The \(T_2,T_3\) readings force \(x=52,\ y'=28\). These values
respect the three basis products and give \(T_{31}=32\) for
either sign, but \(T_{19}=3\). Thus the first two readings
alone would overstate the precision of level lowering.
The check uses the quadratic factor lifted modulo \(2^{20}\)
before division, with denominators dividing eight in the
operator calculation and four in the products.

\section{Scalar primes and simultaneous newness}\label{sec:scalar-primes}

At \(431\cdot41\cdot61=1\,077\,931\) the full block has type \emph{3}.
Requiring newness at either added prime gives type \emph{9}, and requiring
it at both gives type \emph{27}. These are socle dimensions over
\(\mathbb F_2\) after reducing the respective integral images. The
calculation works for any number of split primes. The full socle
comes from the all-old space. Each new condition changes one local
factor from Gorenstein to type three.

\subsection{Statement}

Use the minimal setup of Section~\ref{sup:minimal}.
Thus \(N>4\) is odd squarefree, the absolutely irreducible residual
representation over its finite trace field \(k\) of characteristic
two has conductor \(N\) away from two, transvection inertia at
\(p\mid N\), trivial restriction at two and occurs in ordinary weight
two at \(\Gamma_0(N)\) with trivial character. Put \(W=W(k)\).
Use the refined deformation problem with cyclotomic determinant,
inertia trace two at the conductor, finite flatness and both ordered
and trace identities with variable ordinary unit at two. Use the
full integral Hecke order including the marks.

We need two inputs at the \emph{base level}.

\begin{enumerate}
\item The refined map \(R_0\to T_0\) is an isomorphism.
\item In a frame of the universal lift, \(R_0/2\) is a parameter
   quotient of \(C_0/2\), where \(C_0=D_2[[w_1,\ldots,w_s]]\)
   and \(D_2\) is the marked framed dyadic ring. This means the
   local restriction together with the chosen elements gives a
   surjection with kernel generated by \(\dim(C_0/2)\) elements.

\end{enumerate}
The proof of P10.1 gives both inputs when its three-class test
passes, in particular at 431. The proof of P10.2 gives them for
its nonsolvable systems by including the other local hypersurface
equations in the parameter sequence. See the \hyperref[sup:minimal]{proofs of P10}.
The argument uses the parameter presentation when lifting equations.

\begin{theorem}[Type under scalar level raising]\label{th:scalar}

Raise the level to \(N\prod_{q\in Q}q\) for any finite set of
primes away from \(2N\) with residual Frobenius trace zero.
Such a Frobenius is either scalar (the identity) or a transvection.
Let \(s(J)\) count scalar primes in \(J\). Retain \(U_q\equiv1\)
and impose the marked trace and ordered identities there, allowing
ramification at these primes and nowhere else new. The full
refined comparison \(R_Q\to T_Q\) is an isomorphism. For disjoint
\(O,J\subseteq Q\), let \(T_{O,J}\) be the integral image on the
characteristic-zero subspace old at \(O\), new at \(J\), with no
condition at the other added primes. Write \(I_q\) for the ideal of
inertia differences and \(\delta_q=U_q^2-1\). Then
\[
 T_{O,J}=T_Q/\left(\sum_{q\in O} I_q+(\delta_q:q\in J)\right),
 \qquad
 \dim_k\operatorname{soc}(T_{O,J}/2)=3^{1+s(J)}.
 \tag{S1}
\]
In particular the full type stays three and the simultaneous new
type is unbounded at a fixed residual representation.
\end{theorem}

For saturation the proof uses the one-prime \hyperref[lem:newquot]{integral new quotient lemma}
on \emph{full} orders. Applying that lemma to a previously cut new
order would assume a saturation result we still have to prove.

\subsection{The local factor with the Frobenius root}

Compare \href{https://arxiv.org/pdf/2108.09729v2\#page=27}{Böckle--Khare--Manning, \S{}5.1, (5.1) and Lemmas 5.2--5.4}.
They treat \(p>2\). We adapt their parameter cut. At two the
factor \(U+1\) in \(U^2-1\) cannot be cancelled. Both new signs
must remain in the local calculation.

Write \(F\) for arithmetic Frobenius, \(1+P\) for a generator of
the pro-two tame inertia image, \(U=1+v\), \(M=U^{-1}F-I\) and
\(t=q/U^2-1\). The framed local ring \(L\) at the scalar point
has the following equations over \(W\) in the completed coordinates
\(v,a,b,c,x,y,z\):
\[
 P=\begin{pmatrix}a&b\\ c&-a\end{pmatrix},\qquad
 M=\begin{pmatrix}x&y\\ z&t-x\end{pmatrix},\qquad
 I_2[\,P\ M\,]=0,\qquad \delta P=0 .
 \tag{S2}
\]
Here \(I_2\) means all two-row minors. Indeed the traces are
prescribed, the determinants of \(P,M\) vanish, and the mixed
minors say \(PM=0\) since \(\operatorname{adj}P=-P\). Taking
adjugates gives \((M-tI)P=0\). Thus \(PF=UP\),
\(FP=(q/U)P\), and the tame relation \(FP=qPF\) is precisely
\(\delta P=0\). These equations suffice on Artin rings. Inertia
reduces to the pro-two tame quotient, and in
\((1+P)^i F^j\) the extra term \(iU^jP\) has zero trace and
vanishes in the required ordered products. Frobenius powers alone
satisfy them by the characteristic polynomial. This is the marked
local problem of the old quotient theorem~(\xref{I.1}{th:once})
at a repeated scalar root.

Write \(O_q=L/(P)\) and \(S_q=L/(\delta)\), with \((P)\)
generated by the entries. All three rings are \(W\)-flat
Cohen--Macaulay of relative dimension three. Their respective
types in the order \(L,O_q,S_q\) are \(1,1,3\).

For the old ring use the three free coordinates
\(F_{11}-1,F_{12},F_{21}\), solving for \(F_{22}\) by
\(\det F=q\), and adjoin the root of
\(U^2-\operatorname{tr}(F)U+q\). This is a hypersurface.
Multiplication by \(\delta\) is injective there. Its norm over
the three-variable base is \((q+1)^2-\operatorname{tr}(F)^2\),
a nonzero series even modulo two. Since \(\delta\) kills \((P)\) in
\(L\), we have an exact sequence
\[
 0\longrightarrow O_q\xrightarrow{\ \delta\ } L
     \longrightarrow S_q\longrightarrow0 .
 \tag{S3}
\]

In \(S_q\) the trace \(t=q-1\) is constant. First omit the
independent sign variable. The matrix ring is free of rank four
over \(W[[b,z,c-y]]\) on \(1,a,c,x\). Killing two and the
parameters gives the square-zero algebra on \(a,c,x\), proving
generation by completeness. For independence conjugate
\[
 \begin{pmatrix}0&l\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}q-1&m\\0&0\end{pmatrix}
 \quad\text{by}\quad\begin{pmatrix}1&0\\s&1\end{pmatrix}.
\]
Modulo two the parameters evaluate to \(l,ms^2,ls^2+m\) and
the basis to \(1,ls,ls^2,ms\). With \(w=ls^2+m\), the map
\(s\mapsto ls^4+ws^2\) has degree four over \(k(l,w)\).
In particular the parameters are algebraically independent.
Over \(k(l,w,ls^4+ws^2)\) the basis values span
\(1,s,s^2,s^3\) since \(ms=ws+ls^3\).
Taking lowest total degree in \(l,m\) proves the same for series,
and cancelling common powers of two proves independence over
\(W\). Adjoining \(U^2=1\) tensors the parameter reduction with
\(k[v]/v^2\), preserving its type three.

Now (S3) gives flatness and the Cohen--Macaulay assertion for \(L\).
To compute its type reduce modulo two and impose
\[
                       y=z=b,\qquad t=c .
\]
Then \(cP=0\), so \(c^2=0\) and \(v^2=c\) since
\(t=v^2/(1+v^2)\). Before adjoining \(v\), substitution in
(S2) leaves the basis \(1,a,b,c,x,ab\). The only nonzero
quadratic monomials are
\[
                   ab=bx=cx=x^2 .
\]
Indeed the nine quadratic equations eliminate the other nine
degrees of freedom among the ten monomials, and \(a^2=b^2=0\)
kills every cubic. The pairing into \(k\,ab\) in the order
\(a,b,c,x\) has rows \(0100,1001,0001,0111\), of rank four.
Thus the socle is \(k\,ab\). Adjoining \(v^2=c\) gives socle
\(k\,vab\), by multiplying \(r+vs\) first by \(v\), then by
the other variables. The cut is finite, hence a parameter cut.
This proves type one. As a check the same three parameters give
lengths \(4,12,8\) in (S3), and the old socle generator \(vx\)
maps to \(vcx=vab\).

\subsubsection{Including transvection primes}

For the same sequence (S3) at a transvection prime, all three
types are one. Indeed choose a fixed vector \(e\) such that
\(e,Fe\) is a basis. In that basis the marked equations of
the old quotient theorem read
\[
 F=\begin{pmatrix}0&-q\\1&U+q/U\end{pmatrix},\qquad
 P=h\binom{-U}{1}\begin{pmatrix}1&U\end{pmatrix},
 \qquad h\delta=0 .
\]
The two coordinates of \(Fe\) in the original frame are free.
Thus \(L\) is a power series ring over \(W\) in those two
coordinates centred at their residual values, \(h,v\), modulo
\(h\delta\). Killing \(h\) gives the old ring and killing
\(\delta\) gives the new ring. This proves (S3) and flatness
directly. In the old ring we can again take three coordinates
of a determinant-\(q\) matrix and adjoin the quadratic root,
solving for an entry with unit cofactor.

\subsection{The all-old injection}

Let \(B\) denote the image on translates from level \(N\) with all
the new marks retained. Then
\[
 B=T_0[U_q:q\in Q]/(U_q^2-T_q^{(0)}U_q+q:q\in Q),
 \qquad
 B/2\ \xrightarrow{\ \prod_{q\in Q}\delta_q\ }\ T_Q/2
 \quad\text{is injective}.
 \tag{S4}
\]
The arrow multiplies any lift. To prove this, take the last added
prime \(q\). Its one-prime sequence injects the old quadratic
extension of \(T_{Q-\{q\}}/2\) into \(T_Q/2\). The injection at
the preceding primes extends to this quadratic extension by
the free basis \(1,U_q\). The coefficient \(T_q\) restricts to
\(T_q^{(0)}\) on the earlier old space, so the resulting source
is exactly \(B/2\). The composite is (S4). In particular no
independence of different level-raising congruences was assumed.

The saturation needed here is the one in \hyperref[lem:newquot]{the proof of the integral new quotient lemma}
.
At each odd lower level the old--new intersection of Ribet, \S{}2~\cite{I.2-RibRaise}
loses its Shimura terms by absolute irreducibility.
Agashe--Ribet--Stein, Proposition 5.10~\cite{I.2-ARSsat}
applies at two since the lower level remains odd. The one-prime
cokernel is a torsion-free order, so its injection survives reduction.

\subsection{Lifting parameters from the old quotient}

The key is to choose equations for the full ring \emph{by their images
on the old ring}. We do not need a bound on the number of global
relations at the raised level.

Use the same global frame for all restrictions. There is a diagram
of surjections
\[
\begin{array}{ccccc}
 C=C_0\widehat\otimes_W\widehat\bigotimes_q L_q
    &\longrightarrow&R_Q&\longrightarrow&T_Q\\
 \downarrow&&\downarrow&&\downarrow\\
 C_{\rm old}=C_0\widehat\otimes_W\widehat\bigotimes_q O_q
    &\longrightarrow&R_Q/\sum I_q&\xrightarrow{\ \sim\ }&B .
\end{array}
\tag{S5}
\]
Here \(L_q\) denotes the framed local factor at \(q\), given
by (S2) in the scalar case and by the preceding hypersurface
in the transvection case. The map to the full Hecke order follows
as in the \hyperref[th:transvection]{integral comparison at a transvection}.
Absolute irreducibility gives matrix descent over the order, with
all old translates retained. On old translates use
Cayley--Hamilton, and on newforms use the triangular Steinberg
representation. This gives the local identities by torsion-freeness. The dyadic
condition is unchanged, and the marks and traces supply all the
Hecke generators. This step uses no cyclic vector at a scalar prime.

Killing all the \(P_q\) in the global problem removes the added
ramification and leaves exactly one free choice of a root of the
old quadratic at each prime. This holds on Artin rings. The base
comparison identifies the result with \(B\). Choose the frame
upstairs to reduce over \(B\) to the base frame, lifting the
strict conjugating matrix. Lift the images of the \(w_i\) from
\(R_0\subset B\) to \(R_Q\). The upper left map is surjective
because it is so modulo the inertia ideals and their generators
are images of entries in the local factors. Equivalently, test
on the relative cotangent space and apply completeness.

Write bars for reduction modulo two and let
\(d=\dim\bar C=\dim\bar C_{\rm old}=\dim\bar C_0+3|Q|\).
The kernel of \(\bar C_{\rm old}\to\bar B\) is generated by
\(d\) parameters. Use the base parameters and set the three free
Frobenius coordinates at each \(q\) equal to lifts of their values
from the base representation. The remaining monic quadratics
give precisely \(\bar B\). The kernel of \(\bar C\to\bar R_Q\)
maps onto this old kernel because both vertical quotients on the
left of (S5) kill the same entries. Lift the parameters to a tuple
\(f\) in that upper kernel.

Put \(\Delta=\prod_q\delta_q\). Tensoring (S3) gives
\[
       0\longrightarrow\bar C_{\rm old}
       \xrightarrow{\ \Delta\ }\bar C\longrightarrow Z
       \longrightarrow0 .
 \tag{S6}
\]
The cokernel has a filtration with factors obtained by replacing
one local ring by \(\bar S_q\), taking the others old or full.
This follows by changing one factor at a time. Thus \(Z\), if
nonzero, is Cohen--Macaulay of dimension \(d\). All completed
products here can be taken over the power series rings of local
parameters, over which the factors are finite free. Over \(k\)
exactness also follows by taking finite variable truncations in
the other factors and then the inverse limit.

There is one potential problem. The chosen lifts \(f\) need not
yet be known to be parameters upstairs. Write \(K=\ker(\bar C\to
\bar T_Q)\). This ideal contains a power of the maximal ideal
\(\mathfrak m\). Perturb each \(f_i\) in a sufficiently high
power of \(\mathfrak m\) contained in \(\mathfrak m K\), obtaining
parameters \(g\) in \(\bar C\). At each step avoid the minimal
primes of the preceding cut. For each such prime containing the
current element add a term in the chosen power and all the other
minimal primes, outside this one. This is possible by
incomparability and positive remaining dimension. Thus no infinite
residue field is required. The images of \(g\) still generate the
old kernel by Nakayama.

The tuple \(g\) is regular also on the two outside modules in
(S6) when nonzero. Reducing the sequence gives injections and a
composite
\[
 \bar B\xrightarrow{\ \Delta\ }\bar C/(g)
               \twoheadrightarrow\bar T_Q
\]
equal to (S4). The first two rings have the same type three.
For the first one use \(\bar B=\bar C_{\rm old}/(g)\).
Indeed the dyadic parameter cut has type three, each full and
old local cut has type one, and types multiply over \(k\)
by taking socles one tensor factor at a time. A regular parameter
cut preserves Cohen--Macaulay type. The first map is linear over
\(\bar C\), so its image contains the \emph{whole} socle of the
middle ring. By (S4) the last arrow is injective there. Every
nonzero ideal of an Artin local ring meets its socle, proving
\(K=(g)\).

Finally \(g-f\) has entries in \(\mathfrak m K\), so \(K=(f)\).
The unperturbed equations belong to the deformation kernel.
Consequently \(\bar R_Q\simeq\bar T_Q\), and the integral map
is an isomorphism by torsion-freeness of \(T_Q\) and Nakayama.
This last return to \(f\) is essential for the deformation claim.

\subsection{Changing several conditions}

Lift \(f\) to the integral kernel in (S5), possible by surjectivity.
The lifts generate it by flatness of \(T_Q\) and Nakayama. Replace
the factors of \(C\) at \(O\) by the old rings, those at \(J\)
by the new rings and keep the others full. This product is again
flat Cohen--Macaulay of relative dimension \(d\). The quotient by
the same lifted equations is finite over \(W\) as a quotient of
\(T_Q\). Hence these equations together with two are parameters.
In particular two is regular after the cut. In characteristic zero
\(\delta_q\) vanishes on the new space and is invertible on the
old space by the Weil bound. The inertia ideal is zero on old
translates and the unit ideal on each new component, since
Steinberg inertia is nontrivial. Thus the quotient has exactly
the desired rational action, and flatness identifies it with
the integral image. Its type is the product of the dyadic three
and one additional three for each scalar \(S_q\). This proves (S1).

In fact (S4) identifies the old socle with the full socle. As soon
as one new condition is imposed the full socle maps to zero.
The additional classes become socle classes only in the quotient.
For the full block \href{https://arxiv.org/pdf/math/0612317\#page=9}{Kilford--Wiese, Corollary 2.5 and Proposition 2.6}

give \(t=2M-1\), so the residual multiplicity on the full
Jacobian is two. Indeed the level is odd, the system is ordinary,
and induction from \(\mathbb Q(i)\) would give a nontrivial
permutation of the two inducing lines on inertia at two.
This rules out growth of full type by any sequence of these raises
from such a base. The question for other bases is separate.

\subsection{Two split primes over 431}

Use the splitting field of \(Y^3-Y-8\). The cubic has discriminant
\(-431\) as a field, class number one and unit pattern \(135\).
The quadratic class number is 21. The elementary presentation
and the three-class test at 431 give the base inputs. In detail,
the three dyadic coordinates span the cotangent space and the six
initial minors span the quadrics in them. Four lifts of the linear
kernel in \(\bar D_2\) therefore cut out a quotient of length at
most four. Its map to the length-four base block is an isomorphism.
The first two odd unramified scalar primes give roots
\(7,11,23\bmod41\) and \(12,19,30\bmod61\). Chebotarev gives
infinitely many such primes by complete splitting.
In the two middle columns the other prime is unrestricted whenever present.
\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Primes & Full type & New at 41 & New at 61 & New at all\\
\midrule
41 & 3 & 9 & --- & 9\\
61 & 3 & --- & 9 & 9\\
41 and 61 & 3 & 9 & 9 & 27\\
\bottomrule
\end{tabular}
\end{center}

For the field inputs run \texttt{check\_residue\_patterns.py}.
For the local and single-prime checks run \texttt{check\_scalar\_raises.py}.
Both use Python 3.12.3 and PARI/GP 2.15.4 with assertions enabled.
The latter checks
the quadratic pairing and builds relative Manin symbols from scratch.
The successive dimensions before and after the \(T_3+1,T_5+1\)
primary cuts are \(3025,136,104\) and \(4465,144,112\).
The same \hyperref[ch:11]{saturation test}
gives full lengths 52 and 56 and new lengths 44 and 48.
In each case \(\operatorname{Ann}(\delta_q)\) needs three
generators. The joint row follows from the proof.

As a constraint on any future computation, if the full length at the joint
level is \(n\), the two old subspaces have dimensions
\(2\cdot56\) and \(2\cdot52\), with intersection of dimension
\(4\cdot4\) from the translates of the base block. Thus the
simultaneously new length is \(n-200\). We have not measured \(n\)
or run modular symbols at the joint level.

\appendix
\section{Five generators at prime icosahedral level}\label{app:sextic}

At the prime \(p=1\,628\,697\,788\,147\) the two coefficient embeddings
of an icosahedral system give embedding dimension five. The first
seventeen examples in Corollary~\ref{cor:seventeen}
give four. There is no assertion of least conductor.

The simplification is to use the six Sylow 5-subgroups of \(A_5\).
Their permutation representation has the natural binary representation
between two trivial factors. This gives an exact rounding rule using
one ordinary class group of degree six. Even the distinction between
class ranks two and three is immaterial.

\subsection{An exact test in degree six}

\begin{theorem}[A sextic formula for the prime icosahedral tangent]\label{th:sextic}
Let \(\Omega/\mathbb Q\) have group \(G=A_5\), nontrivial complex
conjugation, complete splitting at 2 and a single finite ramified prime
\(p>5\), with \(p\equiv3\bmod4\) and \(D_p=I_p=C_2\). Let \(M\) be
the fixed field of the normalizer of a Sylow 5-subgroup. Write
\(\rho_M=\dim_{\mathbb F_2}\mathrm{Cl}(M)/2\) for the ordinary class
rank. For either coefficient embedding, let \(A\) be the full
weight-two mod-2 block at \(\Gamma_0(p)\) over \(k=\mathbb F_4\),
including the ordinary mark and variable tame sign. Then
\[
 m_V=\left\lfloor\rho_M/2\right\rfloor,\qquad
 e(A)=4+\left\lfloor\rho_M/2\right\rfloor,\qquad
 e(A/(U_p-1))=3+\left\lfloor\rho_M/2\right\rfloor.
\]
In particular, unboundedness in this family is equivalent to unbounded
ordinary 2-rank in these sextic fields. The example below does not
prove unboundedness.
\end{theorem}
\begin{proof} Write \(S_0(T)\) for global degree-one cohomology with
coefficients in \(T\), unramified at every finite place and zero at
infinity. The prime tangent theorem (Theorem~\ref{th:a5prime})
uses \(V\), the Frobenius twist of the natural column over \(k\), and
\(m_V=\dim_k S_0(V)-1\). Its deformation dimensions give the two Hecke
dimensions by the minimal comparison of Theorem~\ref{th:minimalns}.
Occurrence in weight two follows from Theorem~\ref{th:artinmult}.
The remaining assertion is a calculation with \(S_0\).

On the six letters let \(P=\mathbb F_2^6\), \(U=\ker(\sum:P\to\mathbb F_2)\),
\(C\) the constant line and \(W=U/C\). An involution fixes two letters
by counting the five involutions in each of the six normalizers.
An element of order three fixes none. Choose generators \(r,s\) of
orders five and two with \(rs\) of order three, for instance
\((12345),(12)(34)\) on the original five letters. The subgroup has
order divisible by 30 and \(A_5\) has no subgroup of index two.
On the six letters label \(r=(12345)\) and \(s(6)=1\).
Since \(rs\) has order three, \(s=(16)(25)\).

For \(\alpha^2+\alpha+1=0\) send the class of \(e_i+e_6\) to
\(R^{i-1}(1,0)^t\), where
\[
 R=\begin{pmatrix}0&1\\1&\alpha\end{pmatrix},\qquad
 S=\begin{pmatrix}1&\alpha+1\\0&1\end{pmatrix}.
\]
The five columns are \((1,0),(0,1),(1,\alpha),(\alpha,\alpha),(\alpha,1)\).
Their only binary relation is their sum, and \(S\) gives the displayed
action of \(s\) on the classes. This identifies \(W\) with the underlying
binary column for \(G\simeq\mathrm{SL}_2(k)\). Squaring entries identifies
the two twists over \(\mathbb F_2\). Thus
\(\dim_{\mathbb F_2} S_0(W)=2\dim_k S_0(V)\).

By Shapiro, including its restriction to inertia orbits and real places,
\(S_0(P)\) is the binary dual of the ordinary class group of \(M\).
Here and below we use class field theory \cite{I.2-MilneCFT}
for ordinary unramified characters, Shapiro and Brauer injectivity.
Apply first \(0\to U\to P\to\mathbb F_2\to0\).
The invariant constants map to zero by augmentation, and
\(S_0(\mathbb F_2)=0\) over \(\mathbb Q\). Every class of \(S_0(P)\)
therefore lifts globally. Every lift satisfies the local conditions,
since the sequence splits on every inertia group and at infinity by
a fixed letter. The connecting homomorphism contributes one dimension.
Consequently \(\dim S_0(U)=\rho_M+1\).

Next \(0\to C\to U\to W\to0\) also splits on these same subgroups,
by evaluating at a fixed letter. Thus \(S_0(U)\to S_0(W)\) is injective.
Indeed, a scalar class accounting for a kernel element is itself
unramified and real-trivial. The cokernel has dimension at most one.
To see this, lift a given \(S_0(W)\) class locally at each finite prime
by lifting its unramified Frobenius value. The map \(U^I\to W^I\)
is onto by the inertia splitting, and an unramified class is a
coinvariant for Frobenius on the invariant module. At infinity take zero.
The obstruction in \(H^2(\mathbb Q,C)=\mathrm{Br}(\mathbb Q)[2]\)
is locally zero and hence zero.

In a global lift all remaining inertia restrictions are scalar. At each
odd prime there is just one possible nonzero quadratic inertia character.
Twist additively by the scalar character of the product of those odd
primes, including \(p\) if needed. At two the sequence splits over the
whole decomposition group. The remaining inertia character is the
restriction of a local quadratic character, removable by the rational
classes of \(-1\) and \(2\) since \(5\) is unramified there. This gives
a lift unramified at all finite places. Its real restriction lies in
the image of \(H^1(\mathbb R,C)\), of dimension at most one. Taking
the space of all such lifts and imposing that last condition costs
at most one dimension. We obtain
\[
 \rho_M+1\le 2\dim_k S_0(V)\le \rho_M+2 .
\]
There is only one even integer in the interval. This proves the formula.
\end{proof}
\subsection{The field and the block}

\begin{theorem}[A prime icosahedral block of embedding dimension five]\label{th:five}
Take the splitting field of
\[
 f=x^5-x^4-16856x^3+4125716x^2-219860368x+12448279680 .
\]
The preceding hypotheses hold at \(p=1628697788147\). The full block
has five generators, eight minimal relations and type three. The
fixed-sign block has four generators. The residual multiplicity is two.
\end{theorem}
\begin{proof} The checker \texttt{check\_a5\_sextic.py}
verifies primality, irreducibility, signature \((1,2)\), field discriminant
\(p^2\), five roots over \(\mathbb Q_2\) and local pairs
\((e,f)=(1,1),(2,1),(2,1)\) at \(p\). The square discriminant puts
the group in \(A_5\). For the six pairs of complementary pentagons
on the roots, square the difference of the sums of the edge products.
The polynomial with these six values as roots is integral by symmetry
and is recovered by isolating each coefficient in an interval. It is
irreducible. The group thus has order divisible by both five and six,
so it is \(A_5\). The pentagon pairs have the six normalizers as
stabilizers. The resulting sextic field is isomorphic to that defined by
\[
 g=x^6-x^5+3121x^4+42937x^3-3355698x^2+40558536x-79204608.
\]
It has signature \((2,2)\) and discriminant \(p^2\). Tame inertia
at \(p\) is a double transposition. The decomposition group centralizes
it and preserves its two separate two-letter orbits, leaving only
inertia inside \(A_5\).

We prove \(2\le\rho_M\le3\) below. Substitution gives \(m_V=1\),
so the projective tangent has dimension two. The relation count
\(e(A)+3\), type and multiplicity use the minimal comparison cited
above. This is a field calculation with that comparison as input.
There is no modular-symbol computation at this level.
\end{proof}
For reproducibility, a way to obtain the quintic uses \(h=\sqrt{-3}\),
\(a=19-5h,\ c=21+3h,\ r=21a/c\) and
\(L=\bar a^5 c(1+h)(29+15h)^3/2\). Take the primitive part of the
coefficient of \(h\) in
\[
 L(x+h)^3\big((x+h)^2+r(x^2+3)+(13/49)r^2(x-h)^2\big).
\]
PARI's polynomial reduction gives \(f\). The proof starts directly
from \(f\).

\subsection{Lower bound and unit index}

Use SageMath 10.9 and PARI/GP 2.15.4 in the computations directory.

\begin{verbatim}
sage -python replay/check_a5_sextic.py
\end{verbatim}

PARI's \(\mathtt{bnfinit}\) proposes three units \(u_i\) and two ideals
\(J_i\). The checks use no assertion about the completeness of its
class group or unit group. Check integrality and absolute norm one for
the units and verify \(J_i^2=(a_i)\) by equality of ideal Hermite forms.
The six elements
\[
 -1,\ u_1,\ u_2,\ u_3,\ a_1,\ a_2
\]
give rank six in the binary quadratic residue tests at primes above
\(3\) through \(17\) where all six are units. Dirichlet's theorem
gives unit square-class dimension four. Thus the first four exhaust
it, and neither ideal nor their product can be principal. This proves
\(\rho_M\ge2\) and odd index for the proposed units together with \(-1\).

Write \(R_*\) for the regulator of this subgroup. Interval evaluation
at isolated roots, with complex logarithms of absolute values counted
twice, gives
\[
 89980003007<R_*<89980003008 .
\]
We need a lower bound for the full regulator \(R_M\). In fact
\(R_M=R_*\). Put \(s_i=\log_2|\sigma_i(u)|\) for the two real places
followed by one place from each complex pair. Thus
\(s_4=-(s_1+s_2)/2-s_3\). The following bound on the shortest log vector
keeps the subsequent saturation small.

Cover \([-48,48]^3\) by boxes of radius two about centres
\(c_1,c_2,c_3=-48,-44,\ldots,48\), taking the coordinates independently.
Extend each centre by the same linear rule for \(c_4\), with error
at most four. Any unit in this box satisfies
\[
 \sum_{i=1}^4 2^{-2c_i}|\sigma_i(u)|^2
 \le 3\cdot 16+256=304 .
\]
In the integral basis, form a lower matrix for each squared absolute
value by rounding the real Gram entries after scaling by \(2^{320}\).
Check entry errors below one and subtract \(8I_6\), more than the
operator norm of the error. Combine with weights \(2^{192-2c_i}\).
The resulting integral form is at most \(2^{512}\) times the left side.

For every box the script checks a unimodular basis change and positive
leading principal minors for the reduced matrix \(G\). A vector \(v\)
in these coordinates must satisfy
\(v_i^2\le304\cdot2^{512}(G^{-1})_{ii}\) by Cauchy--Schwarz.
In all 15,625 boxes at most one coordinate can be nonzero. A unit is
primitive, so it must equal a signed basis vector. Exact norms leave
only \(1,-1\). This argument uses reduction only to choose the basis.

The first three log coordinates therefore have lattice covolume at
least \(48^3\) by disjoint translates of the open cube of side 48.
Hence \(R_M\ge 2(48\log 2)^3\), giving index less than \(1\,300\,000\).
For each of the 100,020 odd primes \(\ell\) up to this bound let \(s\)
be the lcm of residue degrees. They are all unramified. The homomorphism
\[
 u\longmapsto (u^{\ell^s-1}-1)/\ell\bmod\ell\mathcal O_M
\]
kills \(\ell\)-th powers, and the three columns have rank three in
every case. Powers are computed modulo \(\ell^2\), in the integral
basis at primes dividing the power-basis index. No odd prime divides
the index, proving the regulator assertion.

\subsection{A class-number bound without GRH}

The \href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes19.pdf}{analytic class number formula}
gives \(\kappa_M=\mathrm{Res}_{s=1}\zeta_M(s)=8\pi^2 h_M R_M/p\).
It suffices to show
\[
 \log\kappa_M<4.24<\log(8\pi^2\cdot16\cdot89980003007/p).
\]
Then \(h_M<16\) and \(\rho_M\le3\). We use the unconditional
\href{https://www.math.u-bordeaux.fr/~kbelabas/research/residue-arxiv.pdf\#page=3}{Weil--Poitou identity in Belabas and Friedman, equation (1)}.
Their residue approximation assumes GRH. Here a one-sided estimate
suffices, so we arrange a sign on the whole critical strip.

Put \(b=14\) and for \(t>0\) set
\[
 r_t(x)=\frac{e^{-t|x|}+(e^{-t|x-b|}+e^{-t|x+b|})/2}{1+\cosh(bt)},
 \qquad D_t(x)=\frac{r_t(x)+r_{1+t}(x)}{1+e^{-|x|}} .
\]
Then \(D_t(x)=e^{-tx}\) for \(x\ge b\). Take
\(F(x)=e^{-|x|/2}D_t(x)/2\), continuous and piecewise analytic,
with the required weighted bounded variation for any \(0<\epsilon<t\).
On both lines \(\operatorname{Im}\gamma=\pm1/2\), the real part of
\(\widehat F(\gamma)\) is the real-axis Fourier transform of
\((r_t+r_{1+t})/4\). It is nonnegative since
\[
 \widehat r_s(y)=
 \frac{2s(1+\cos(by))}{(s^2+y^2)(1+\cosh(bs))}\quad(y\in\mathbb R).
\]
Integration by parts gives uniform decay on the vertical sides of
expanding rectangles in this strip. The harmonic minimum principle
therefore gives nonnegative real part at every zero parameter.

Let \(\Lambda_M(n)\) sum \(\log N\mathfrak p\) over
\(N\mathfrak p^m=n\). Dropping the zero contribution yields
\[
 \sum_{n\ge2}\frac{\Lambda_M(n)}nD_t(\log n)
 \le cD_t(0)+\int_0^\infty(D_t(0)-D_t(x))K(x)\,dx
       +J(t)+J(1+t),
\]
where
\[
 c=\log p-3\gamma_{\rm E}-3\log\pi-4\log2,\quad
 K(x)=\frac3{e^x-1}+\frac1{e^x+1},\qquad
 J(s)=\frac{\mathrm{sech}^2(bs/2)}s .
\]
Indeed the pole term integrates \(r_t+r_{1+t}\) on the positive
half-line. In the two archimedean integrals split
\(D_t(0)-e^{-x/2}D_t(x)\) at \(e^{-x/2}D_t(0)\).
The extra coefficients of \(D_t(0)\) are \(6\log 2\) and
\(\pi/2-\log 2\), respectively, giving \(c\).

Restore the finite difference \(e^{-tx}-D_t(x)\) at \(x=\log n<b\)
to bound \(-\zeta'_M/\zeta_M(1+t)\). Integrate from \(\epsilon\)
to infinity, add \(\log\epsilon\) and let \(\epsilon\downarrow0\).
The left side tends to \(\log\kappa_M\). The four bounds on the right
are as follows.

\begin{enumerate}
\item Since \(r_s(0)=2/(1+e^{bs})\), the constant term is
   \(c(\log2+\log(1+e^{-b}))/b<1.001\).
\item The triangle inequality gives \(r_s(x)\ge r_s(0)e^{-sx}\), so
   \(D_t(0)-D_t(x)\le x(tr_t(0)+(1+t)r_{1+t}(0))/2\).
   Integrating this majorant gives at most
   \(2b^{-2}\int_0^\infty xK(x)\,dx=2b^{-2}(7\pi^2/12)<0.062\).
\item The poles with \(\log\epsilon\) give less than \(0.5-\log b\).
   After \(y=bt\) the constant beside \(-\log b\) is
   \[
    -\int_0^1\frac{\tanh^2(y/2)}y\,dy+
     \int_1^\infty\frac{\mathrm{sech}^2(y/2)}y\,dy+
     \int_b^\infty\frac{\mathrm{sech}^2(y/2)}y\,dy .
   \]
   Discard the negative part below \(0.1\), enclose the remainder
   up to \(b\) on intervals of width \(0.001\), and bound both tails
   together by \(8e^{-b}/b\).
\item Write \(D(x)=\int_0^\infty D_t(x)\,dt\). For \(0<x\le b\),
   discard \(r_{1+t}\) and use \(\cosh(tx)\ge1\) in
   \(r_t(x)=(e^{-tx}+e^{-bt}\cosh(tx))/(1+\cosh(bt))\).
   On \(y\ge0\) the density \(1/(1+\cosh y)\) has mass one,
   mean \(\log4\) and expectation of \(e^{-y}\) equal to \(\log4-1\).
   Jensen's inequality gives
   \[
    D(x)\ge L(x)=\frac{\exp(-x\log(4)/b)+\log4-1}{b(1+e^{-x})}.
   \]
   The checker enumerates all 93,121 prime ideal powers of norm
   \(n\le\lfloor e^{14}\rfloor=1202604\), counting ideals separately.
   Interval summation gives
   \[
    \sum_{n=N\mathfrak p^m\le1202604}
       \frac{1-(\log n)L(\log n)}{mn}<5.1 .
   \]

\end{enumerate}
Together \(1.001+0.062+0.5-\log14+5.1<4.24\), as required.
The replay bounds the log residue by \(3.962\). This proves the
class-rank interval without a complete class-group calculation.

\section{At least six generators at prime level}\label{sec:six-generators}

At the prime \(1\,884\,598\,182\,272\,715\,599\), four quadratic
extensions of a sextic field certify the lower bound. Four small
primes distinguish them one by one. The argument needs neither GRH
nor an upper bound for a regulator or a class number.

\subsection{The prime and its block}

\begin{theorem}[At least six generators with multiplicity two]\label{th:six}
Let \(\Omega\) be the splitting field of
\[
 f=x^5-2x^4-470002x^3-2896404516x^2-6745798382927x-3487480185551130.
\]
It has group \(A_5\). Let \(p=1884598182272715599\). For either coefficient embedding into
\(\mathrm{SL}_2(\mathbb F_4)\), the full weight-two block at
\(\Gamma_0(p)\), reduced modulo two, satisfies
\[
 e(A)\ge6,\qquad e(A/(U_p-1))\ge5,\qquad
 \dim_{\mathbb F_4}\operatorname{soc} A=3.
\]
The residual multiplicity in \(J_0(p)\) is two. The full block
has at least nine minimal defining relations.
\end{theorem}

\paragraph{Proof.} The exact replay \texttt{check\_a5\_six.py}
checks primality, \(p>5\), \(p\equiv3\bmod4\), irreducibility,
one real root, field discriminant \(p^2\) and five distinct roots over
\(\mathbb Q_2\). The action on five letters is transitive, even,
faithful and nontrivial at infinity. Only \(p\) can ramify in the
normal closure. At \(p\) the quintic has pairs
\((e,f)=(1,1),(2,1),(2,1)\). The inertia generator is a double
transposition. Decomposition preserves the two pairs separately, so
evenness gives \(D_p=I_p=C_2\).

Let \(M=\mathbb Q(\theta)\) with
\[
 \begin{aligned}
 g(\theta)&=0,\\
 g&=x^6-x^5-1190626x^4-705716898x^3\\
  &\qquad -221563290355x^2-84458712492925x-8974515698151500.
 \end{aligned}
\]
To identify it, pair each pentagon on the five roots of \(f\) with
its complement. For each of the six pairs square the difference of
the two sums of edge products. These are algebraic integers and
their monic polynomial is rational by symmetry. It is determined
exactly by the following calculation.

\begin{itemize}
\item The five integer root approximations have residual valuations at
  least 1536 and derivative valuations at most four. Hensel's lemma
  gives five roots distinct modulo \(2^{1532}\).
\item For \(B=1+\max_i|[x^i]f|\), all complex roots have modulus at most
  \(B\). The six values have modulus at most \(100B^4\).
  Twice \(64(100B^4)^6\) is below \(2^{1532}\), so centred
  reduction recovers every coefficient uniquely.
\item The polynomial and \(g\) are irreducible. A root of the former
  in \(M\) is checked by exact substitution. Both fields have degree
  six. As checks on the identification, \(M\) has signature \((2,2)\)
  and discriminant \(p^2\).

\end{itemize}
Now the group has order divisible by five and six. Since \(A_5\) has
no subgroup of index two it is all of \(A_5\). A pentagon pair
specifies the group generated by a five-cycle, and conversely. Its
stabilizer is the Sylow normalizer required in the
\hyperref[th:sextic]{sextic formula}.

\paragraph{Four unramified characters.} The four rows in the replay give a
denominator followed by the coefficients in descending order of a
degree-five numerator. Evaluate the ratios \(w_i\) at \(\theta\).
For each one the script verifies integrality and factors the principal
ideal, checks the product back and verifies every exponent is even.
This gives unramifiedness at odd primes. At each of the six places
over two the completion is \(\mathbb Q_2\) and
\[
 w_i/2^{v(w_i)}\equiv1\pmod4.
\]
The unit part is therefore square or in the unramified class of 5.
The two real roots of \(g\) lie in \((-141,-140)\) and
\((1365.14,1365.15)\). Sturm counts and endpoint signs prove
positivity of all four ratios on both intervals. Thus each character
belongs to the \emph{ordinary} class group by
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Artin reciprocity}.

For a simple root \(t\) of \(g\) modulo \(\ell\), use the place with
\(\theta\mapsto t\). All numerators and denominators are units at
these places. The table gives 1 for a nonsquare residue.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}
\toprule
\(\ell\) & \(t\) & \(w_1\) & \(w_2\) & \(w_3\) & \(w_4\)\\
\midrule
37 & 34 & 1 & 0 & 0 & 0\\
311 & 299 & 0 & 1 & 0 & 0\\
113 & 110 & 0 & 0 & 1 & 0\\
151 & 25 & 0 & 0 & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}

Every nonempty product is nonsquare somewhere. Hence the compositum
has degree 16 over \(M\) and \(\rho_M=\dim_{\mathbb F_2}\mathrm{Cl}(M)/2
\ge4\).

\paragraph{Passage to Hecke operators.} The natural representation is absolutely
irreducible (opposite transvections have different fixed lines), has
determinant one and trace field \(\mathbb F_4\) by an element of order five.
Inertia at \(p\) is tame with a one-dimensional fixed space, so the
prime-to-two conductor is \(p\). The restriction at two is trivial.
The weight-one construction in Theorem~\ref{th:artinmult}
applies. In its weight-two doubling, \(a_2=0\) in weight one and
\(T_2\) interchanges the two expansions. This gives ordinarity at
trivial character, with \((p-1)/2\) odd.

Use the full minimal problem with cyclotomic determinant, tame trace
two and variable level sign, finite flatness and both ordered identities
at two with variable ordinary unit. The image is nonsolvable. Thus
Theorem~\ref{th:minimalns}
supplies the integral comparison, type, multiplicity and \(e(A)+3\)
relations. Theorem~\ref{th:unified}, P1 and P13 in the
\hyperref[th:unified]{class group calculation}
and the sextic formula give \(m_V=\lfloor\rho_M/2\rfloor\ge2\).
The projective tangent has dimension \(m_V+1\), and adding the marks
gives \(e(A)=4+m_V\) and \(e(A/(U_p-1))=3+m_V\), as claimed. \(\square\)

This uses the comparison results as inputs. No modular symbols at \(p\),
exact upper bound on the embedding dimension or minimality of the prime
are claimed.

\supplements
\setcounter{section}{0}
\section{One more trace and the prime-level tangent}\label{sec:cut}\label{group:p1}
Use the prime-level problem of Section~\ref{sec:icosa} with
\(\bar\rho|_{G_2}=1\), \(p\equiv3\bmod4\) and the Fricke hypothesis
of Theorem~\xref{I.1}{th:criterion}. Put \(u=U_p-1,\ S=\mathcal R/(2,u)\)
and \(B=A/uA\). Shift good traces by their residual values in both rings.
Here \(V_{\rm pr}\) is the fixed-sign tangent modulo scalar twists
and pure changes of mark.

\begin{theorem}[Four readings for two nonscalar directions]\label{th:cut}
Suppose the completion at \(p\) is \(\Q_p(\sqrt p)\) and
\(\dim_k V_{\rm pr}=2\). Suppose some line in \(V_{\rm pr}\)
has independent off-diagonal columns at \(\tau,F\).
There is a \(k\)-linear combination \(Y\) of shifted traces
cutting out that line, with
\[
                     \dim_k S/YS=4 .
\]
The multiplicity on \(J_1(p)\) is at most two.

More generally, without these completion or tangent conditions,
take any \(Y\) in the radical of \(S\) with \(d=\dim_k S/YS\)
finite. Choose \(e\ge1\) with \(Y^eB=0\) and put
\(S'=S/Y^{e+1}S\). The refined integral comparison is an
isomorphism if and only if the following map has rank \(d\).
\[
      \ker(Y:S'\longrightarrow S')\longrightarrow B .
\]
Equivalently, find \(d\) elements killed by \(Y\) in \(S'\)
and \(d\) linear functionals on \(A\) whose evaluation matrix
on their images multiplied by \(u\) is invertible.

If the \(Y\)-chains in \(B\) are known, suppose there are
\(d\) of them, with initial vectors lifted to \(b_i\in S\)
and lengths \(h_i\). An equivalent test is
\[
           Y^{h_i}b_i\in Y^{h_i+1}S\qquad(1\le i\le d).
\]
Thus a short chain can be tested at its own precision.
\end{theorem}

\begin{proposition}[A scalar direction at \(169019\)]\label{prop:169019}
The space \(V_{\rm pr}\) has dimension at most one for each of the
seventeen quintics in \hyperref[tab:a5fields]{Section~\ref{ch:14}}. For
\[
 p=169019,\qquad P=x^5-x^4+7x^3+x^2+376x-128
\]
it has dimension one. Put \(a=\bar a_3\in\F_4\),
\(Y=T_7+1\), \(Z=T_2+1+Y+aY^2\) and
\(W=T_{11}+1+Y+Y^2\). Then
\[
           B\simeq k[Y,Z,W]/(Y^5,Y^2Z,Y^2W,Z^2,ZW,W^2).
\]
Use the corresponding traces and \(\alpha\) for \(T_2\) in \(S\).
The full refined integral comparison at this level is equivalent
to the following three tests in the deformation ring.
\[
      Y^5=0\bmod Y^6S,\qquad
      Y^2 Z=Y^2 W=0\bmod Y^3S .
\]
\end{proposition}

\begin{theorem}[Integral comparison at \(169019\)]\label{th:169019}
For the system at \(169019\) of Proposition~\ref{prop:169019} the full
refined integral map \(\mathcal R\to\mathcal T\) is an
isomorphism of rank eighteen over \(W(\F_4)\).
The multiplicity is two.
\end{theorem}

Here the three \(Y\)-chains have lengths \(5,2,2\). The longest
involves a scalar twist to first order. The next two examples use
\texttt{check\_cubic\_parity.py} for the ideal obstruction and
\texttt{check\_cubic\_chains.py} for the independent lower bounds.

\begin{theorem}[Integral comparison with two nonscalar directions]\label{th:3407}
For the following two cubic systems the full refined comparison
is an isomorphism. The table gives its rank and the radical order
of \(XY^2\), with \(Y=X+V\).
\[
\begin{array}{c|c|c|c|c|c|c}
 p&\text{polynomial of }\theta&X&V&h&\text{rank}&
       \operatorname{ord}(XY^2)\\ \hline
 3407&Z^3-Z^2+10Z+16&T_5+T_{17}&T_{17}&5&16&5\\
 83591&Z^3-Z^2-4Z+224&T_{37}&T_7&9&24&7
\end{array}
\]
In each algebra \(X^3=V^h\ne0\) and \(XY\) has radical order two.
The \(Y\)-chains have lengths \(h+1,h,3,2\).
After fixing \(u=0\) the marked tangent has dimension three,
with two nonscalar directions. Multiplicity on \(J_0(p)\) is two.
\end{theorem}

\paragraph{The relative class group.}
Return to the hypotheses of Theorem~\ref{th:artinmult} with
\(G=\Gal(\Omega/\Q)={\rm SL}_2(k)\), \(k=\F_4\).
Write \(H\) for the upper unitriangular subgroup, \(B_0=N_G(H)\),
\(E=\Omega^H,\ K=\Omega^{B_0}\) and \(\rho_L=\dim_{\F_2}\mathrm{Cl}(L)/2\).
Let \(V=k^2\) with action by entrywise squares. In \(\mathcal R\)
both the tame sign and ordinary unit vary. Use \(e\) for embedding dimension.

\begin{theorem}[The prime-level tangent and the relative class group]\label{th:a5prime}
Let \(S_0(V)\subset H^1(\Q,V)\) consist of classes unramified
at every finite prime and trivial at infinity. Put
\[
 a=\dim_k S_0(V)-1,\qquad d=(\rho_E-\rho_K)/2 .
\]
Then \(a,d\) are nonnegative integers and
\[
 a\le d\le 2a+1,\qquad
 \dim_k V_{\rm pr}=a+1,\qquad
 e(\mathcal R/2)=a+4,\qquad e(\mathcal R/(2,u))=a+3 .
\]
Of the \(a+1\) nonscalar directions, exactly one dimension
is detected by dyadic inertia. On the Hecke side
\[
                 3\le e(B)\le e(A)\le a+4\le d+4 .
\]
These bounds use no global finiteness theorem. For the resulting
equalities using that input see \ref{th:minimalns}.
\end{theorem}

\begin{corollary}[Multiplicity from the relative class group]\label{cor:a5small}
Write \(M\) for the residual multiplicity. If \(d=0\), then \(e(B)=3\) and \(3\le e(A)\le4\).
If in addition the completion at \(p\) is \(\Q_p(\sqrt p)\)
or the unique nonscalar direction has independent dyadic columns,
then \(M=2\) and \(e(A)=4\). In Corollary~\ref{cor:seventeen}
this gives \(e(B)=3\) throughout and \(e(A)=4\) at the fourteen
levels with independent columns.
\end{corollary}

Let \(S_f(V)\) relax \(S_0(V)\) at two to unit Kummer classes
in both coordinates. Write \(\kappa\) for the projection of the
matrix coboundary of \(\operatorname{diag}(1,0)\) to the off-diagonal
entries. The projective tangent is \(S_f(V)/k\kappa\).
Take characters \(\lambda:\mathrm{Cl}(E)\to k\) satisfying
\(\lambda(b^{-1}C)=t^2\lambda(C)\) when \(b\in B_0\) sends \(e_1\) to \(te_1\).
For \(C\in\mathrm{Cl}(\Omega)\) set
\(f_C(g e_1)=\lambda(N_{\Omega/E}(g^{-1}C))\).
Write \(x,y\) for the two coordinates on \(k^2\).

\begin{proposition}[A linear test for all the unramified directions]\label{prop:a5code}
The space of \(\lambda\) satisfying \(f_C\in\langle x^2,y^2\rangle\)
for a basis of \(\mathrm{Cl}(\Omega)/2\) has dimension \(a\).
It identifies with \(S_0(V)/k\kappa\).
\end{proposition}

\begin{proposition}[Good primes detect the entire projective tangent]\label{prop:a5detect}
Every linear functional on \(S_f(V)/k\kappa\) is realised at
a positive-density set of good primes \(q\) with transvection
Frobenius by the derivative of the Frobenius trace.
Let \(b\) be the dimension of the intersection of the projective
Hecke tangent image in \(S_f(V)/k\kappa\) with \(S_0(V)/k\kappa\).
Then
\[
                    b+1\le e(A)\le b+4,\qquad b\le a .
\]
Thus unbounded embedding dimension is equivalent to unbounded
realised unramified dimension \(b\) in this family.
\end{proposition}

\subsection*{Proofs}

Return to the prime level problem of Section~\ref{sec:icosa}.
With two nonscalar directions a single change of the ordinary
unit need no longer test every possible relation. We give a
replacement. Use a linear combination of good traces to remove
one direction. Restore it by checking the ends of the resulting
multiplication chains. Their number can be small even when
their lengths are unknown.

Assume trivial restriction at 2 and the Fricke hypothesis of
Theorem~\xref{I.1}{th:criterion}. Keep \(p\equiv3\bmod4\) and put
\[
             S=\mathcal R/(2,u),\qquad B=A/uA .
\]
A shifted trace means \(\Tr\rho({\rm Frob}_\ell)-\bar a_\ell\)
in \(S\) for \(\ell\nmid 2p\). We use the same letter for
its image \(T_\ell-\bar a_\ell\) in \(B\).

\Needspace{8\baselineskip}\phantomsection\label{pf:th:cut}
\begin{proof}[\textbf{\ref{th:cut}\quad Four readings for two nonscalar directions}]
\emph{Choosing the trace.}
In the first case the scalar and mark subspace has dimension
two. The argument of Theorem~\ref{th:icosa} leaves at most the
quadratic character of \(p\) and the free mark. Both occur.
Twist by \(1+e_0\chi_p\) with \(e_0^2=0\), where \(\chi_p\)
is the additive quadratic character. At the level prime the
trace condition holds and the Frobenius with trivial residual
image fixes the coinvariant line. At 2 the underlying binary
module is a sum of extensions from the unit \(p\), finite flat
by the two-fibre construction of Section~\ref{sec:icosa}.
The trace and ordered equations hold to first order. This
twist is detected at \(\tau\), where coboundaries vanish.

Good traces span the dual of the tangent space modulo the
pure mark. Indeed if their derivatives all vanish, Chebotarev
gives vanishing for all group elements. Uniqueness in
trace descent (Lemma~\xref{I.1}{lem:fourmat}) makes the lift constant up
to strict conjugacy. Choose a linear form
annihilating the scalar and mark subspace and cutting out the
specified line in its quotient. Represent it by \(Y\).
In \(S/YS\) we now have exactly the three coordinates
of the quadratic calculation (\S\xref{I.1}{par:dyadicquadrics}),
one scalar, one nonscalar and the mark. Thus its radical is
square zero and its length is four.

\emph{Testing the ends of the chains.}
Apply Theorem A (Paper 1) with the free Fricke
sign and \(I=(Y)\). The kernel in \(S'\) has dimension \(d\)
by rank-nullity. The functionals on \(A\) can be taken from
weight-two forms by coefficient duality. In the chain basis
the graded relations are precisely \(Y^{h_i}e_i\). Part (2)
therefore gives the claimed individual precisions.

Finally the socle of \(B\) lies in its kernel of multiplication
by \(Y\), of dimension \(\dim_k B/YB\le d\). Its type is
\(2M-1\) by sign freeness and \cite[Corollary 4.2]{I.2-Wmult}
as in Theorem~\ref{th:icosa}. For \(d=4\) this gives \(M\le2\)
without assuming the comparison.
\end{proof}

\paragraph{How to look for two directions.}
For \(A_5\) the binary character test of Section~\ref{sec:icosa}
requires at least sixteen surviving square classes for two
independent nonscalar tangents over \(\F_4\). We can often
restrict to units even when the class number is even. Let
\(K,E\) be the quintic and the degree-fifteen field there.
The extension \(E/K\) is cyclic cubic. On \(G_E\) conjugation
by a lift of the diagonal subgroup scales the lower entry
by the three elements of \(k^\times\). The coboundary term
has zero lower entry since \(H\) is upper unitriangular.
Hence the three conjugate binary characters sum to zero.
For a corresponding square class \([a]\), write \((a)=I^2\).
The class of \(I\) in \({\rm Cl}(E)[2]\) also has orbit sum
zero. If \(h_E,h_K\) have the same 2-part, extension of
ideals identifies the two 2-primary groups, since the norm
composite is cubing. All these classes are fixed, so \([I]=0\)
and a unit represents \([a]\).

\Needspace{4\baselineskip}\phantomsection\label{pf:prop:169019}
\begin{proof}[\textbf{\ref{prop:169019}\quad A scalar direction at \(169019\)}]
\emph{The field bound.}
For each quintic the discriminant of the field is \(p^2\),
2 splits completely, and the degree-fifteen resolvent is
irreducible. The group lies in \(A_5\) with order divisible
by fifteen, hence is \(A_5\). The quintic indices at \(p\)
are \((1,1),(2,1),(2,1)\). The script applies the regulator
proof of Corollary~\ref{cor:icosa} with the same signatures
and discriminant powers. For the proposed class number \(h\)
it checks
\[
  0<R'<2^{60},\qquad
  |h_K R_K(h_D R_D)^2/R'-h|<2^{-600},\qquad
  v_2(h)=v_2(h_K).
\]
Again the candidate units have odd index \(i<2^{500}\)
by their residue rank and the regulator bound. Thus
\(h_E=ih\) and the unit restriction applies. At ten specified
split primes per field the weight test leaves just four
classes including zero. This proves the bound for this list.
It makes no assertion of exhaustiveness.

\emph{The change of completion.}
At \(169019\) each of the two double roots gives a nonsquare unit
\(-2P(r)/(pP''(r))\), so the completion is
\(\Q_p(\sqrt{-p})\). The scalar character left by \(u=0\)
is now that of \(-p\), unramified at 2. At 7 its value is
one since \((-p/7)=-1\), and the residual trace is one.
Thus setting \(Y=0\) removes this scalar direction. The two
dyadic support sets have sizes twelve and intersection nine,
so any remaining nonscalar direction has independent columns.
We can now apply the quadratic calculation (\S\xref{I.1}{par:dyadicquadrics})
with \(x=0\), absorbing the scalar parts of the
nonscalar direction into \(D,L\). Only that direction and
the mark can remain. Hence \(\dim_k S/YS\le3\).

\emph{The Hecke readings.}
As in Corollary~\ref{cor:icosa}, \cite[Theorem 1.2(2)]{I.2-KhW}
gives weight two and the sign criterion holds by disjointness.
Frobenius at \(3\) has order five and at \(5,7,11\) order
three. The relative symbol calculation with \texttt{-{}-symbols}
takes the primary parts at \(T_5+1,T_7+1\), of successive
binary dimensions \(28171,78,72\) including the starting space.
The first cut removes the boundary. On the final space take
\(a=T_3^{64}\), \(U=1+W_p\) and
\[
             L=(1,Y,Y^2,Y^3,Y^4,Z,YZ,W,YW).
\]
Here \(a^2+a+1=0\), \(T_2+1,Y,T_{11}+1\) are nilpotent
and the matrices \(UL,aUL\) have binary rank eighteen.
Adjoining \(L,aL\) gives rank thirty-six. As at \(212651\),
this exhausts the integral order modulo 2 by characteristic-zero
multiplicity one. The generated algebra is local with residue
field \(k\), so this isolates the indicated system up to
coefficient Frobenius. In particular the residue of \(T_2\)
is one. Each displayed relation for \(B\) vanishes after
multiplication by \(U\), proving the presentation by sign
freeness and the independence of \(L\) modulo the sign.

Now \(B/YB\) has length three. Equality in the tangent bound
forces one nonscalar direction. The three chains for \(Y\)
have lengths \(5,2,2\), with independent ends \(Y^4,YZ,YW\).
Apply the last test of Theorem~\ref{th:cut} to \(1,Z,W\).
The two short chains only require precision three.
\end{proof}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:169019}
\noindent\textbf{\ref{th:169019}\quad Integral comparison at \(169019\).}\par\nobreak

The longer chain comes from a scalar twist to first order.
Removing that twist exposes a matrix of trace one on half the
group. Its lower entry gives a new square class in the same
degree-fifteen field. The readings at 2 determine the relative
positions of two matrices. A reading at the level prime detects
the coefficient that stops the long chain.

\begin{proof}[Proof of Theorem~\ref{th:169019}]
\emph{The one extension to test.}
Write \(I_0=\ker(S\to B)\) and work in
\(S_* = S/\m_S I_0\). Its kernel over \(B\) is killed by
the radical. It suffices to show
\[
             Y^5=Y^2Z=Y^2W=0\quad\text{in }S_* .
\]
Indeed \(1,Z,W\) span modulo \(Y\) by the length-three
bound. These are precisely the three relations of
Theorem A.1 (Paper 1) on the chains in
Proposition~\ref{prop:169019}.

Put \(\chi=\chi_{-p}\), written additively. In the quotient
\(B/(Z,W)=k[Y]/Y^5\) the first-order representation is the
scalar twist by \(1+Y\chi\), up to strict conjugation.
Indeed this twist with mark \(1+Y\) has the prescribed values
on \(Y,Z,W\), since \(\chi\) takes value one at both 7 and 11.
It is admissible by the scalar test above and unramified at 2.
These three coordinates span the cotangent space of \(S\).
Choose such a conjugation, lifting it to \(S_*\). In this
one-variable quotient write
\[
 (1+Y)^{-\chi(g)}\rho(g)\bar\rho(g)^{-1}
       =I+Y^2 C_2(g)+Y^3 C_3(g)\pmod {Y^4},
\]
using exponents zero and one. The scalar discrepancy under
multiplication is \(1+\chi(g)\chi(h)Y^2\bmod Y^4\).
Consequently \(C_3\) is an adjoint cocycle and \(C_2\) is one
up to a scalar. Determinants give
\(\Tr C_2=\chi,\ \Tr C_3=0\).

\emph{Two dyadic matrices.}
Write \(N=\rho(\tau)-I,\ C=\rho(F)-\alpha I\).
In the one-variable quotient their coefficients of \(Y^2\)
are \(A_0=C_2(\tau)\), \(R_0=C_2(F)+aI\), since
\(\chi(\tau)=0,\ \chi(F)=1\). Their linear terms vanish.
As \(\alpha+\alpha^{-1}\) starts with \(Y^2\), the local
equations in degree four give
\[
  A_0^2=A_0R_0=0,\quad R_0 A_0=A_0,\quad
  R_0^2=R_0,\quad \Tr R_0=1 .
\]
Write \(D,G\) for the first-order coefficients of \(W\) in
\(N,C\) before taking this quotient. The coefficients of \(Z\)
are \(0,I\), since \(Z\) alone varies the mark. The off-diagonal
columns of \(D,G\) are independent.

\emph{Reading the second coefficient.}
On \(G_E\) the lower entry of \(C_2\) is additive. Use all
three nonzero binary functionals on \(k\). Their square classes
have even valuations outside \(p\). At 2 restrict first to the
unramified quadratic extension killing \(\chi\). There the action
modulo \(Y^4\) is \(I+Y^2 C_2+Y^3 C_3\). Each binary entry
is now a character of this image, hence a unit character by
the finite flat test (Lemma~\xref{I.1}{lem:flattest}). Unramified
restriction preserves valuation parity.

At \(p\), let \(P_p=\rho(\tau_p)-I\) for a tame generator
and choose a Frobenius \(f_p\) with trivial residual image.
At the three unramified places in \(E\) the residual inertia
matrices in the corresponding bases are upper unipotents with
entries \(s\) running through \(k^\times\). Indeed their
three cosets are given by the diagonal normaliser modulo \(H\).
Here \(\Tr C_2(\tau_p)=1\), whereas
\(\Tr(C_2(\tau_p)\bar\rho(\tau_p))=0\) by the inertia equation.
Thus the lower entries are \(1/s\), giving odd valuation at
exactly two of these places for each binary functional.
At the six ramified places inertia restricts to the square,
with trivial lift since \(P_p^2=0\).

At a completely split test prime with Frobenius \(g\), write
\(b,c\) for the off-diagonal entries of \(C_2(g)\).
Conjugation on \(G_\Omega\) is exact since the normalising
scalar is invariant under conjugacy. Thus the fifteen readings
before binary evaluation are
\[
             b r^2+\chi(g)rs+c s^2,\qquad
                  (r,s)\in k^2\setminus\{0\}.
\]
For \(\chi(g)=0\) the binary weight is zero or eight.
For \(\chi(g)=1\) it is six or ten. Indeed the binary linear
terms translate the nondegenerate pairing on the two copies
of \(k\), possibly adding a constant. For the pairing alone
three nonzero \(r\)'s each contribute two ones.

Use the same ten primes as in Proposition~\ref{prop:169019}.
Here the regulator test gives odd \(h_E\). The checker verifies generators for the three unramified
prime ideals. Among their pair products times the 512 unit
classes, 108 survive. At the six ramified primes every
survivor has nonsquare weight four. This implies
\[
           \rho(f_p)=I+\beta P_p,\qquad
           \beta=\beta_2Y^2+O(Y^3),\qquad \beta_2\ne0
\]
in the one-variable quotient. Indeed Frobenius commutes with
\(P_p\) and acts by one on the coinvariant line. Its first
variation vanishes since \(\chi(f_p)=0\). If \(\beta_2=0\),
then \(C_2(f_p)=0\), giving six zero bits since this same
Frobenius, after conjugation, works at all six ramified places.

\emph{Aligning the dyadic rows.}
The 108 classes give 36 distinct pairs of binary rows at
\(\tau,F\). None of the first rows belongs to the plane
of first rows for the four tangent classes. Thus \(A_0\)
has off-diagonal column independent of that of \(D\).
Choose a basis with \(R_0={\rm diag}(1,0)\), \(A_0=E_{12}\),
possible by the degree-four identities. Rescale \(W\) to write
\[
     D=\begin{pmatrix}d&h\\1&d\end{pmatrix},\qquad
     G=\begin{pmatrix}g&b\\ l&g\end{pmatrix}.
\]
These basis changes may be taken of determinant one since
every scalar is a square in \(k\).

Here is the small enumeration in \texttt{quadratic\_rows}.
Use a common binary basis of the tangent classes to label
the two rows by \(k\)-values \(f_j,g_j\) at the fifteen
dyadic places, via the trace pairing. A different labelling
amounts to common scaling and possibly coefficient Frobenius,
since these give all six binary automorphisms of \(k\).
Scaling can be absorbed in the common scale of \(r,s\) below
as all three binary functionals are tested. For each
\((h,b,l)\in k^3\) with \(b+hl\ne0\) solve
\[
       f_j=h r_j^2+s_j^2,\qquad g_j=b r_j^2+l s_j^2 .
\]
The three binary evaluations of the row pair
\((r_j^2,r_js_j)_j\) must belong to the 36 pairs, by
\(A_0,R_0\) above. Only \((h,b,l)=(1,1,0)\) passes,
itself fixed by coefficient Frobenius.

\emph{Why the tame reading enters one degree later.}
The cocycle \(C_3\) satisfies the tangent conditions with
variable sign. Its trace condition at inertia follows from
that of \(\rho\) after scalar division. The dyadic entries are
unit classes as proved above, hence give a finite flat binary
module by the unit extensions of Section~\ref{sec:icosa}.
The ordinary equations impose no further first-order condition.
The four-class bound was proved even before fixing the sign.
Subtracting a multiple of the \(W\)-tangent therefore makes
\(C_3\) scalar up to a coboundary. Implement this subtraction
by replacing the coordinate \(W\) by \(W+\nu Y^3\) in \(S_*\)
for a suitable \(\nu\). Indeed setting this new coordinate
and \(Z\) to zero modulo \(Y^4\) changes just the third
coefficient by the indicated tangent. This substitution
changes \(Y^2W\) by a multiple of \(Y^5\) and leaves the
other two products fixed.
It suffices to kill the three new products together.

The scalar left in \(C_3\) takes value \(\beta_2\) on
\(f_p\). In fact \(P_p\) has linear coefficient
\(\bar\rho(\tau_p)\), so the coefficient of \(Y^3\) in
\(\rho(f_p)\) acts by \(\beta_2\) on the residual coinvariant
line. The subtracted tangent fixes the sign. A scalar tangent
is a combination of the characters of \(-1,p\), and each takes
value one on \(f_p\) and \(\tau\) since \(p\equiv3\bmod4\)
and the completion is \(\Q_p(\sqrt{-p})\). Coboundaries vanish
at all these residually trivial elements. Hence in the new
coordinates the pure coefficients of degree three of \(N,C\)
are respectively
\[
                A_0+\beta_2 I,\qquad R_0+\lambda I
\]
for some \(\lambda\in k\), on restoring the scalar factor.

\emph{The last multiplication.}
In \(S_*\) abbreviate
\(U=W^2,\ V=ZW,\ J=Y^2W,\ H'=Y^2Z,\ Q=Y^5\).
All lie in the kernel over \(B\), killed by the radical.
In \(N,C\) the terms in \(YZ,YW,Y^4\) and the kernel do
not affect \(N^2,NC\). Indeed \(Y^3Z=Y^3W=Y^6=0\)
and neither matrix has a term linear in \(Y\).
Substitution gives
\[
 \begin{aligned}
 0&=(d^2+1)U+J,\\
 0&=U DG+V D+J(A_0G+DR_0)
             +(H'+\lambda Q)A_0+\beta_2 Q R_0 .
 \end{aligned}
\]
The lower row gives \(V+gU+J=0\) and
\(dV+(1+dg)U=0\). Thus \((1+d(d^2+1))U=0\).
The coefficient never vanishes in \(\F_4\), so \(U=V=J=0\).
The upper row gives \(\beta_2 Q=0\), then \(H'=0\).
This proves all three required relations. Theorem~\ref{th:cut}
gives integral equality, and the socle basis \(Y^4,YZ,YW\)
gives multiplicity two by the type formula.
\end{proof}

At \(169019\) three independent chain ends arise from just
one nonscalar direction. We now treat two such directions.
The sign has to stay in the calculation.

\subsection{An ideal class that stops a cubic chain}\label{sec:3407}

At \(3407\) and \(83591\) there are two nonscalar directions
and the Fricke sign is not free. We prove the same graded cubic
relation in both cases before using modular forms. The products
survive at different depths in the full rings.

\paragraph{A primitive with prescribed local parity.}
For a number field \(K\) in which \(2\) splits completely,
let \(\eta\in K^\times\) have even valuations at all finite places
and local square classes \(1\) or \(-1\) at the dyadic places.
Write \(\chi_b\) for the additive Kummer character of \(b\).
Put
\[
 (\eta)=\mathfrak b^2,\qquad
 \omega(\eta)=[\mathfrak b]+
 \sum_{\substack{\mathfrak p\mid2\\\eta\sim-1\ {\rm at}\ \mathfrak p}}
 [\mathfrak p]\quad\text{in }\operatorname{Cl}(K)/2.
\]
Compare McCallum and Sharifi \cite[Theorem 2.4]{I.2-McS} for the ideal
formula in the \(S\)-class group with the dyadic places inverted.
Here the local restriction at those places contributes the sum.

\Needspace{7\baselineskip}\phantomsection
\begin{lemma*}[Parity of a primitive]\label{lem:halfideal}
The equation \(\partial z=\chi_\eta\smile\chi_{-\eta}\) on \(G_K\)
has a binary solution vanishing on odd inertia and giving a unit
character at every dyadic place if and only if \(\omega(\eta)=0\).
There is no condition at infinity.
\end{lemma*}

\begin{proof}
Take \(w^2=r,\ r^2=\eta,\ l^2=-\eta\).
Define \(z_0(g)\) by the sign in \(g(w)=\pm w\) when \(g(r)=r\),
and \(g(w)=\pm l/w\) otherwise. Composition gives
\(\partial z_0=\chi_{-\eta}\smile\chi_\eta\). Adding the pointwise
product of the two characters reverses the order. The correction
vanishes on odd inertia and on every dyadic decomposition group.

At an odd place both \(r,l\) lie in an unramified extension.
The inertia restriction is the sign on \(\sqrt r\), with parity
\(v(\eta)/2\bmod2\). At a dyadic place where \(\eta\) is square
the local character is \(\chi_r\) with the same parity.
Where \(-\eta\) is square, \(w+l/w\) transforms by the sign
\(z_0\) and has square \(2l\), giving parity \(1+v(\eta)/2\).
Thus the class of the parity divisor is \(\omega(\eta)\).
Any other primitive differs by \(\chi_\beta\) for some
\(\beta\in K^\times\), changing that divisor by a principal
divisor modulo two. Conversely the class vanishes precisely
when such a change cancels all parities. This proves independence
of the primitive, including any choice of norm solution.
\end{proof}

\paragraph{Field hypotheses for the cubic.}
Return to the prime setting of Theorem~\xref{I.1}{th:oct}, writing
\(p=N\), \(D=-p\). Suppose the \(2\)-part of the class group of
\(K\) is cyclic of order divisible by four. Take a Selmer basis
\(-1,a,\eta\) with the following rows, after numbering the
dyadic places. Write \(u=1+U_p\).
\[
 \begin{array}{c|cc|c}
       &\varepsilon&\gamma&u\\ \hline
 -1    &111&000&1\\
 a     &000&101&0\\
 \eta  &001&000&0
 \end{array}
\]
Even valuations and the dyadic bits give the norms of \(a,\eta\)
square classes \(1,-1\). In particular \(\chi_a\)
is unramified at finite places and trivial at the real place.
It lifts to an everywhere unramified \(\Z/4\)-character by the
Hilbert class field theorem \cite[Theorem 0.4]{I.2-MilneCFT}.
The table forces \(\omega(\eta)\ne0\).
Indeed \([\mathfrak b]\) is killed by two, hence divisible by
two in this class group. Only the third dyadic prime contributes
to the sum. Its Frobenius has \(\chi_a=1\) by the third bit of
\(\gamma(a)\). The rows distinguish all eight Selmer classes, so
fixing them leaves no choice of square class.
Also \(a\eta\) passes the multiplicity test (Corollary~\xref{I.1}{cor:dyadictype}).

Use \(R_2=\mathcal R/2\) for the full refined problem of
Section~\ref{sec:icosa}, with radical \(\m\) and \(t=1+\alpha\).
Write \(V,X\) for lifts of the two coordinate functions dual to
\(a,\eta\), respectively, and put \(Y=X+V\). These functions
are defined by the injection of the marked tangent into
\(\operatorname{Sel}_2(K)\oplus\F_2\), by the same row argument
as in Theorem~\xref{I.1}{th:oct}. It uses finite flatness, trace two
on level inertia and strict equivalence, all imposed in
\(\mathcal R\). Thus \(u,V,X,t\) generate \(\m\) even if some
directions are absent.

\Needspace{7\baselineskip}\phantomsection
\begin{lemma*}[The graded cubic relation]\label{lem:classcubic}
Under these field hypotheses the following relations hold in
\(\operatorname{gr}_{\m}R_2\), and hence in the graded Hecke block:
\[
 u^2=ut=uV=Xt=XV=0,\qquad t^2=V^2,\qquad
                       XY^2=X^3=0 .
\]
In each degree \(n\ge4\) the two monomials \(V^n,tV^{n-1}\)
span. No assertion of nonvanishing is needed.
\end{lemma*}

\begin{proof}
Match places \(1,2,3\) to \(n_3,n_2,n_1\) respectively in
Section~\xref{I.1}{sec:selmer}, so place three gives \(E=e_{12}\).
Write \(G=I+e_{21}\). To first order the table gives
\(H=uI+XE,\ F-I=VG\).
As \(I,E,G,EG\) are independent, the ordered equation
\(H(F-I-tI)=0\) gives the four mixed quadratic relations.
The other two follow from \(u^2=0\) and
\(\det(F-I)=t^2/(1+t)\).

\emph{Removing the quadratic correction.}
Work in \(R_2/\m^4\). Choose the embedding of \(K\) fixed
by \(I+E\) and normalise a tame generator above the simple
prime of \(p\) to \(I+E\) by the tame basis (Lemma~\xref{I.1}{lem:tamemark}).
On \(G_K\) write \(s=\chi_D,\ A_g=\rho(g)_{11},\
B_g=\rho(g)_{12},\ Z_g=\rho(g)_{21}/A_g\).
Write the linear part as
\[
 \rho(g)\equiv
 \left(I+\begin{pmatrix}d_g&p_g\\ c_g&d_g\end{pmatrix}\right)
 (I+s_gE)\pmod{\m^2}.
\]
The fixed coordinate and the sum of the moving coordinates of
the permutation module give
\[
 d_g+p_g=\chi_{-1}(g)u+\chi_a(g)V+\chi_\eta(g)X,\qquad
 c_g=\chi_a(g)V+\chi_{-\eta}(g)X .
\]
Indeed the total is the character of the norm, and normalisation
at the simple prime removes the ambiguity by \(s\) since all
three classes are unramified there. Also
\(d_g+\chi_{-1}(g)u\) is in the span of \(X,V\).
To see this, on any tangent killing \(X,V\) only the scalar
twist and pure mark can remain. A conjugacy preserving the
normalised inertia centralises \(I+E\), hence the entire
residual image of \(G_K\). It has no effect on these entries.

By determinant one,
\(Z_{gh}=Z_g+Z_h/(A_g^2+A_gB_gZ_h)\).
Expanding through degree three gives
\[
 \partial Z(g,h)=s_g Z_h^2+d_g^2 c_h+p_g c_h^2+s_g c_h^3.
\]
Here \(A_gB_g-s_g\) has linear part \(p_g\). Matrix multiplication
gives \(\partial d(g,h)=s_g c_h\) to first order. Squaring kills the
error in \(\m^2\), so
\(\partial((A-1)^2)(g,h)=s_g Z_h^2\) modulo \(\m^4\).
The equalities \(XV=uV=0\) in degree two and \(u^2=0\) now give
\[
 \begin{aligned}
 Z'_g&=Z_g+(A_g-1)^2+(X^2+V^2)d_g,\\
 \partial Z'&=(\chi_a\smile\chi_a)V^3+
                    (\chi_\eta\smile\chi_{-\eta})X^3 .
 \end{aligned}
\]
Indeed \((X^2+V^2)c_h=c_h^3\), and
\(d_g^2 c_h=(d_g+\chi_{-1}(g)u)c_h^2\).
All products of three linear entries here are independent of
their lifts. The square in \(Z'\) frees the functional below
from any constraint on quadratic values. The last summand removes
the term \(\chi_D\smile\chi_{-\eta}\) from the \(X^3\) coefficient.

\emph{The two local conditions.}
Let \(j\) be the high bit of the unramified quartic lift of
\(\chi_a\). Binary addition gives \(\partial j=\chi_a\smile\chi_a\).
If \(X^3\ne0\) in degree three, take a binary functional on
\(\m/\m^4\) reading one there and apply it to \(Z'+jV^3\).
This gives a primitive of \(\chi_\eta\smile\chi_{-\eta}\).
It vanishes on odd inertia. At \(p\) the simple inertia is
upper unipotent in the chosen basis and ramified-place inertia
is conjugate to its square, acting trivially.
At each dyadic place the differential vanishes because one
character is zero. After unramified extension killing the
quartic lift, this local character factors through the finite
matrix image. The finite flat test (Lemma~\xref{I.1}{lem:flattest})
makes it a unit character, and valuation parity is unchanged
by unramified extension. The \hyperref[lem:halfideal]{parity lemma}
contradicts \(\omega(\eta)\ne0\). This proves the cubic relation.
The spanning assertion follows by reducing monomials.
\end{proof}

\paragraph{Two short chains.}
Keep \(Y\) fixed. In degree two \(Y\) times \(X,u,V,t\) gives
\(X^2,uX,V^2,tV\). Thus \(\m^2=Y\m\) by Nakayama.
The graded relations give
\[
  Y^2X\in\m^4=Y^2\m^2,\qquad Y^3u\in\m^5=Y^3\m^2 .
\]
Hence there are lifts \(X',u'\) of the same linear classes with
\(Y^2X'=Y^3u'=0\) exactly. This changes neither \(Y\) nor the
tame condition. Here \(u'\) is only a module generator.
In \(A\) the four elements \(1,t,u',X'\) generate over \(\F_2[Y]\),
as they span modulo \(Y\). Consequently at most three Jordan blocks
of \(Y\) have length above two and at most two have length above
three, by counting generators of \(Y^2A,Y^3A\).
Nothing forces \(Y^2X\) itself to be zero.

\paragraph{Returning from an automorphic lower bound.}
There is a useful sufficient test using only three products in
\(A\). Let \(h,k\ge4,\ h+2\le3k-2\). Assume the preceding field
hypotheses and suppose that in the Hecke block, with radical
\(\mathfrak n\),
\[
 \dim A\ge 2h+6,\quad X^3\equiv V^h\bmod\mathfrak n^{h+1},
             \qquad XV,Xt\in\mathfrak n^k .
\]
Then \(\mathcal R\simeq\mathcal T\) of rank \(2h+6\).

Indeed put \(J=\ker(R_2\to A)\) and work in \(R_*=R_2/\m J\),
still writing \(\m\) for the radical. For \(n\ge4\), Nakayama
and the \hyperref[lem:classcubic]{graded cubic relation} give
\(\m^n=(V^n,tV^{n-1})\).
The product bounds hold upstairs up to errors in \(J\), killed
by \(\m\). Thus \(X\m^n\subset\m^{n+k-1}\) for \(n\ge4\).
Multiplying the relation for \(X^3\) by \(V,t\) gives
\[
  V^{h+1},\,tV^h\in X^2\m^k+\m^{h+2}
              \subset\m^{3k-2}+\m^{h+2}=\m^{h+2}.
\]
It follows that \(\m^{h+1}=0\). The first four graded dimensions
are bounded by \(1,4,4,3\) and each remaining one by two.
This gives \(2h+6\) in all. Apply Theorem A.1 (Paper 1)
without removing a sign.

\Needspace{8\baselineskip}\phantomsection\label{pf:th:3407}
\noindent\textbf{\ref{th:3407}\quad Integral comparison with two nonscalar directions.}\par\nobreak

At \(3407\) Kilford and Wiese \cite[Appendix B]{I.2-KW} already
give dimension sixteen, embedding dimension four and Gorenstein
defect two. The
\href{https://github.com/royvanrijn/jacobian-research/blob/3bc0e35ce352f682fa103a882226d6cb70b9af8a/research/arithmetic/HECKE_DEFORMATION_COMPARISON.md#prediction-at-83591}{prediction at \(83591\)}
preceded the modular-symbol calculation. The field test predicted
that \(XY^2\) vanishes in degree three. Survival of \(XY\) in
degree two and the first four Hilbert coefficients were separate
predictions. Neither the order seven nor the rank was predicted.

\begin{proof}[Proof of Theorem~\ref{th:3407}]
\emph{Arithmetic inputs.}
Both fields have discriminant \(-p\), split completely at \(2\)
and have class group \(C_4\). Take
\[
\begin{array}{c|l|l}
 p&a&\eta\\ \hline
 3407&4\theta+5&(\theta^2-5\theta-8)/2\\
 83591&-465505976\theta^2-3089502044\theta-1864816787&
 (-289\theta^2+2013\theta-10852)/4
\end{array}
\]
The script \texttt{check\_cubic\_parity.py} certifies the class
groups and checks the rows by local Hilbert symbols.
The norms are \(1,-16\) and the valuations are even.
Number the places as in the field hypotheses. Their classes
modulo two are \(1,0,1\), and \([\mathfrak b]=0\), so
\(\omega(\eta)=1\) in each field.
The level row and the dyadic rows prove independence.
On \((-1,a,\eta)\) the rows of \(T_5,T_{17}\) at \(3407\)
are \(011,010\), and those of \(T_{37},T_7\) at \(83591\)
are \(001,010\). Thus the displayed traces are valid lifts.
Multiplicity follows already from the
dyadic test (Corollary~\xref{I.1}{cor:dyadictype}).

\emph{The Hecke input.}
The script \texttt{check\_cubic\_chains.py} uses the relative
homology of Appendix~\xref{I.1}{app:symbols}. At both levels \(3\) is inert in \(K\).
The generalised eigenspace for \(T_3=1\) has dimension \(32,48\), respectively.
This removes the boundary. The class forms of
Section~\xref{I.1}{sec:negative} put the desired system in this cut.
Lifting the projector and counting the two homology copies by
characteristic-zero multiplicity one gives rank \(2h+6\)
for the order on the cut. In the reduced action the matrices
\[
 1,V,\ldots,V^h,\quad t,tV,\ldots,tV^{h-1},\quad
 X,X^2,u,uX,uX^2
\]
are independent. Hence the action sees the full reduction.
The four generators commute and are nilpotent, so their algebra
is local and fills the cut. This identifies it with \(A\).

For completeness here is the multiplication. In addition to
\(u^2=V^{h+1}=tV^h=0,\ X^3=V^h\), the checked relations are
\[
\begin{array}{c|l|l}
 &3407&83591\\ \hline
 XV &0& V^6+V^8+tV^6\\
 Xt &0& V^7+V^9+tV^5\\
 uV &V^4+V^5& V^8+t(V^5+V^6+V^8)\\
 ut &t(V^3+V^4)& V^6+V^7+V^8+t(V^6+V^8)\\
 t^2 &(1+t)V^2&(1+t)(V^2+V^4)
\end{array}
\]
These relations span by the displayed basis, reducing first
the mixed products and then the powers of \(t\).
The comparison test applies with \(k=4,6\), respectively.
Thus the graded bounds are attained and \(XY^2\) is
\(V^5\) at \(3407\) and \(V^7+tV^7\) at \(83591\).
For \(Y\) the checked chain starts in decreasing order of length are
\[
 (1,t,u,X+V^3),\qquad (1,t,u+tV^4+tV^5,X+V^5+tV^5).
\]
Finally a scalar tangent in the Selmer space can only come from
\(-1\) modulo \(D\), by the rational square classes unramified
outside \(2p\) with even dyadic valuation. It changes \(u\).
Thus fixing \(u\) leaves a three-dimensional tangent space
whose scalar subspace consists just of the pure mark.
\end{proof}

\subsection{How many directions survive at prime level?}\label{sec:primea5}

We prove the bounds in P1.5 by isolating the unramified classes
in the projected tangent. The single extra dimension is local at two.

Take the fields of Theorem~\ref{th:artinmult}. Thus \(p>5\) is
prime, \(p\equiv3\bmod4\), and \(\Omega/\Q\) has group
\(G={\rm SL}_2(k)\), \(k=\F_4\), with nontrivial complex conjugation,
complete splitting at \(2\) and no finite ramification outside \(p\).
Decomposition and inertia at \(p\) coincide and have order two.
Let \(H\) be the upper unitriangular subgroup and \(B_0\) its normaliser.
Put \(E=\Omega^H,\ K=\Omega^{B_0}\), of degrees \(15,5\).
For a number field \(L\) write \(\rho_L=\dim_{\F_2}\mathrm{Cl}(L)/2\).
Use the refined ring \(\mathcal R\) of Section~\ref{sec:icosa},
with tame sign and ordinary unit both variable, and set
\(A=\mathcal T/2,\ B=A/uA,\ u=U_p-1\).
Write \(e\) for embedding dimension and \(V=k^2\) with action
by the entrywise square of the residual matrices.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:a5prime}
\begin{proof}[\textbf{\ref{th:a5prime}\quad The prime-level tangent and the relative class group}]\leavevmode\par\nobreak
\emph{The projective tangent.}
Write \(S_f(V)\) for the relaxation of \(S_0(V)\) at \(2\)
to the span of Kummer classes of units in each coordinate.
The action there is trivial. On trace-zero matrices modulo scalars,
the upper and lower entries give precisely \(V\). Let \(\kappa\)
be the class obtained by projecting the matrix coboundary of
\({\rm diag}(1,0)\). This lies in \(S_0(V)\). Indeed inertia at
\(p\) and complex conjugation act by transvections, and the
restriction of \(V\) to either involution is free over its group
algebra. The class is nonzero, as will also follow from the
polynomial calculation below.

We claim that the full refined tangent modulo scalar twists and
pure marks is \(S_f(V)/k\kappa\). For a lift
\((1+\epsilon Z)\bar\rho\), the determinant gives
\(Z\in Z^1(\Q,\mathfrak{sl}_2(k))\). At \(p\), put residual
inertia in upper triangular form. Trace two kills the lower entry
of \(Z\) on a generator. Thus the projected class is a coboundary
on inertia, since the transvection difference maps onto the upper
line. Wild inertia has odd order in finite images. At \(2\) apply
the finite flat test of Section~\xref{I.1}{sec:rows}. Strict conjugation
uses all matrices, so in addition to column coboundaries it removes
\(k\kappa\). Once the projection is zero as a cocycle, only scalar
characters and the mark remain.

For surjectivity the obstruction to lifting a \(V\)-cocycle through
\(\mathfrak{sl}_2(k)\) lies in \(H^2(\Q,k)\) with trivial action.
At \(2\) lift by a linear section. At \(p\) first subtract a local
coboundary so the cocycle kills inertia. Its Frobenius value is
in the fixed line, which lifts to the span of the upper matrix
unit fixed by the decomposition group. At infinity lift a coboundary and
elsewhere lift unramified classes by choosing a Frobenius value.
The obstruction vanishes by Brauer injectivity on binary coordinates
\cite[VIII, Theorem 4.2]{I.2-MilneCFT}. Adjust by a lifted coboundary
to give the specified projected cocycle. Any excess ramification
at odd primes other than \(p\) is scalar. Remove it prime by prime
using multiples of the characters of the corresponding rational
primes, each ramified at just that odd prime among odd places.
At \(2\) remove the scalar valuation by the character of \(2\).
Indeed the two off-diagonal entries are already unit classes
and the two diagonal characters coincide. The binary
inertia differences have zero pairwise products and their entries
are unit characters,
so the finite flat test applies. Both ordered equations are automatic
to first order at the trivial dyadic residual representation. At
\(p\) the trace test is unchanged by scalar characters and recovers
the tame mark.

The scalar choices are the two characters of \(-1,p\) with
coefficients in \(k\). Neither a nonzero combination nor a pure
mark is lost to conjugation. A nonzero scalar coboundary would yield a
nonzero binary character factoring through the perfect group \(G\).
The character of \(-1\) changes \(U_p\), by evaluation on a
Frobenius with trivial residual image. Hence fixing \(U_p\) costs
one parameter and leaves the projective image unchanged. The
ordinary mark contributes one free parameter.

\emph{One dyadic dimension.}
Identify \(V\) with its Cartier dual by the binary trace of the
determinant pairing. For \(S=\{2,p,\infty\}\), the image of
\(H^1(G_{\Q,S},V)\) in the sum of the three local \(H^1\)'s is
its own annihilator by Poitou--Tate \cite[I, Theorem 4.10(b)]{I.2-MilneADT}.
Binary orthogonality here is equivalent to \(k\)-orthogonality
on \(k\)-subspaces. The order of the module is invertible
outside \(S\), and \(\mu_2\) is trivial as a Galois module. The real group vanishes. At \(p\) the unramified
line is isotropic and self-annihilating. Indeed the fixed line
contributes one unramified dimension and restriction to tame
inertia adds at most one, since its \(H^1\) is the space of
coinvariants. Local duality gives self-annihilation.
At \(2\) the annihilator of the unramified space is the unit
space, by the Hilbert symbol. Their dimensions over \(k\) are
two and four.

Thus the local conditions \(L_0,L_f\) satisfy
\(L_0^\perp=L_f\supset L_0\). If the global image is \(J\),
then \(((J\cap L_f)+L_0)/L_0\) is its own annihilator in
\(L_f/L_0\), since \((J\cap L_f)^\perp=J+L_0\).
It has dimension one and identifies with \(S_f(V)/S_0(V)\).
This proves the tangent formulas once \(\kappa\ne0\).

\emph{The relative class rank.}
Use the space \(W\) of functions on \(k^2\setminus\{0\}\)
homogeneous of degree two under \(k^\times\), with action by
inverse substitution. Evaluation on five lines gives dimension
five. This is induced from a nontrivial character of \(B_0/H\).
For any module below use the same local conditions defining
\(S_0\). Shapiro \cite[II, Proposition 1.11]{I.2-MilneCFT} identifies
\(S_0(W)\) with one nontrivial eigenspace on
\(\operatorname{Hom}(\mathrm{Cl}(E),k)\). Indeed induction in
stages gives the three eigenspaces of the permutation module
on \(G/H\). Restricting to inertia decomposes it into orbits,
so local Shapiro tests unramifiedness at every prime above the
given prime. The real condition selects ordinary class characters
\cite[Theorems 0.4 and 0.8]{I.2-MilneCFT}.
The invariant summand gives the characters of \(K\), and binary
Frobenius interchanges the other two. Thus \(\dim S_0(W)=d\).

In coordinates \(x,y\) the filtration is
\[
 V=\langle y^2,x^2\rangle\ \subset\
 \langle y^2,x^2,xy\rangle\ \subset\
 W=\langle y^2,x^2,xy,x^2y^3,x^3y^2\rangle .
\]
The indicated functions are independent by evaluation on
\((1,t),(0,1)\). The last two successive quotients are \(k\)
and the natural module \(V'\). For the latter, pair with linear
forms by summing products over the five lines. Products have degree three, so the sum is independent of
representatives. The first three functions pair to zero, and the
last two give the dual basis.
Thus for \(U=W/V\), the invariants are generated by the image
of \(xy\). Since \(W^G=0\), its connecting class is nonzero.
For \(g\) with rows \((r,s),(t,w)\) the difference
\(g(xy)-xy=rs y^2+tw x^2\) is exactly the projected
diagonal coboundary. This identifies the class with \(\kappa\).

At the ramified inertia group and at the real place the two
sequences \(V\to W\to U\) and \(k\to U\to V'\) split as
sequences of modules. For the first, \(V\) is injective over
the order-two group algebra, and for the second \(V'\) is free.
At every other inertia group the action is trivial.
Consequently whenever a class in the middle comes from the
left and satisfies the local conditions, its preimage does too.
Since \(S_0(k)=0\) over \(\Q\), and coefficient squaring
interchanges \(V,V'\), the cohomology sequences give
\[
  \dim\ker(S_0(W)\to S_0(U))=a,\qquad
  \dim S_0(U)\le\dim S_0(V')=a+1 .
\]
This proves both class bounds.

\emph{The automorphic lower bound.}
By Theorem~\ref{th:artinmult} we have multiplicity \(M\ge2\)
and a pure ordinary mark on \(B\) by doubling. The Fricke
criterion of Theorem~\xref{I.1}{th:criterion} holds by perfectness
as in Section~\ref{sec:icosa}. Hence \(A\) is free over
\(k[u]/u^2\) and \(B\) has type \(2M-1\ge3\).
If \(e(B)\le2\), cut by at most one element of its radical
to retain only the pure mark tangent. The pure mark changes only the dyadic unit and in particular
fixes \(U_p\). The resulting algebra has length at most two. Indeed the first variations of
\(\rho(F)-\alpha I\) and \(\rho(F)-\alpha^{-1}I\) are the
same scalar generator, so the ordered identity kills its
square in degree two. Nakayama finishes. But the length of
a principal cut is the dimension of the annihilator of its
generator, at least the type. This contradiction proves the
lower bound. The upper bound follows from the refined
surjection.
\end{proof}

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:a5small}
\begin{proof}[\textbf{\ref{cor:a5small}\quad Multiplicity from the relative class group}]
By Theorem~\ref{th:a5prime} the fixed-sign Hecke tangent fills
the three-dimensional deformation tangent. For the seventeen
fields the equality of the \(2\)-parts of the two class numbers
gives \(d=0\), since extension from \(K\) is split injective on
\(2\)-parts by the odd degree.

For completion \(\Q_p(\sqrt p)\), cut \(B\) by a linear parameter
\(Y\) removing the unique nonscalar direction. The remaining
tangents are the scalar character of \(p\) and the pure mark.
Indeed the character of \(p\) vanishes on a Frobenius at \(p\)
trivial in the residual field, and is ramified at \(2\).
Thus the first variations of \(\rho(\tau)-I,\rho(F)-\alpha I\)
at \(2\) are scalar matrices whose entries on the diagonal form a
cotangent basis. Alternatively, if the two columns are
independent, cut out the remaining scalar character instead.
The surviving nonscalar tangent and pure mark have first variations
\(H=yD,\ G=zI+yL\) with \(\Tr(DL)\ne0\), after absorbing a scalar
part in \(z\). In either case the three ordered products kill the
radical square by the calculation in Section~\xref{I.1}{sec:oct}.
The cut has length three, so \(2M-1\le3\).

Suppose \(e(A)=3\), so \(u\in\m_A^2\). Lift \(Y\) to \(A\).
The tangent space of \(A/YA\) is then the same as for \(B/YB\),
and the same calculation kills its radical square. Hence
\(u=Yb\) for some \(b\in A\). Since \((0:u)=uA\), this gives
\((0:Y)=ubA\). Indeed \(Yx=0\) implies \(x=uz\), then
\(Yz=ut\), so \(z-bt\in uA\). The converse follows from
\(u^2=0\). This cyclic annihilator has dimension three and
contains the three-dimensional socle, impossible for a cyclic
module killed by the radical.
\end{proof}

\paragraph{An exact test on class characters.}
The integer \(a\) can be computed without solving a deformation
problem. Take the eigenspace of class characters
\(\lambda:\mathrm{Cl}(E)\to k\) corresponding to \(W\) in
Theorem~\ref{th:a5prime}. Explicitly, if \(b_0\in B_0\) takes
\(e_1\) to \(t e_1\), impose
\(\lambda(b_0^{-1}C)=t^2\lambda(C)\).
For an ideal class \(C\) of \(\Omega\), form the function
\[
  f_C(g e_1)=\lambda\bigl(N_{\Omega/E}(g^{-1}C)\bigr),
                  \qquad g\in G .
\]
It is well defined since \(H\) fixes \(E\), and belongs to \(W\)
by the eigenspace condition.

\Needspace{4\baselineskip}\phantomsection\label{pf:prop:a5code}
\begin{proof}[\textbf{\ref{prop:a5code}\quad A linear test for all the unramified directions}]
By Shapiro, evaluation at \(e_1\) on \(G_E\) gives \(\lambda\).
Restriction to \(G_\Omega\) corresponds by reciprocity to the
ideal norm, since a prime of residue degree \(f\) maps to
the \(f\)-th power of Frobenius at the prime below. The cocycle rule at \(g e_1\) therefore gives exactly
\(f_C\). The test says that the image in \(S_0(U)\) restricts to
zero on \(G_\Omega\). We must exclude a nonzero inflated class.

On the basis \(x^3y^2,x^2y^3,xy\) of \(U\), the difference
\(h_s-I\), \(h_s=I+s e_{12}\), kills the last two vectors
and sends the first to \(s x^2y^3+s^2xy\).
Every nonidentity \(h_s\) is conjugate to the image of inertia
at \(p\). Thus a cocycle on \(G\) giving the inflated class is a
coboundary on each of these cyclic groups. Its values on \(H\)
are \(A(s)x^2y^3+B(s)xy\) with \(B(s)=sA(s)\).
Both functions are additive since the two vectors are fixed.
Applying additivity to \(B(s+t)\) gives \(sA(t)=tA(s)\).
Taking \(t=1\) gives \(A(s)=sA(1)\). Thus the coboundary
of \(A(1)x^3y^2\) works simultaneously for every \(h_s\).
Corestriction after restriction multiplies by \([G:H]=15\),
a unit in \(k\), so the class vanishes on \(G\).
The kernel calculation in Theorem~\ref{th:a5prime} proves the assertion.
\end{proof}

\Needspace{4\baselineskip}\phantomsection\label{pf:prop:a5detect}
\begin{proof}[\textbf{\ref{prop:a5detect}\quad Good primes detect the entire projective tangent}]
First, restriction to \(G_\Omega\) is injective modulo \(k\kappa\).
Indeed an inflated cocycle on \(G\) restricts to \(H\) as
\(h_s\mapsto (f(s),0)\) by the involution relation, where
\(h_s=I+s e_{12}\). The additive \(f(s)=cs+ds^2\) is the sum
of a multiple of \(\kappa\) and a coboundary. Restriction to
\(H\) detects cohomology by its odd index.

For a basis of \(m=a+1\) classes the combined image on
\(G_\Omega\) is therefore all of \(V^m\). Indeed its binary
span is already the image, stable under \(G\). The binary
group algebra acts on \(V\) through the full matrix algebra
over \(k\), by subtracting the identity from transvections
and multiplying matrix units. Any proper submodule would
therefore give a \(k\)-linear dependence among the restrictions.
Choose a lift of \(h_1\) and multiply by elements of \(G_\Omega\).
We can prescribe the \(m\) lower entries simultaneously.
They are exactly the trace derivatives at \(h_1\) since
\(\Tr(Zh_1)=Z_{21}\) for traceless \(Z\). These derivatives
kill scalar twists and the pure mark, and are conjugacy
invariant. Chebotarev in the finite joint cocycle extension
\cite[8.30--8.31]{I.2-MilneANT} proves the assertion. No ramification at \(q\) was introduced.

At most three scalar and mark dimensions lie in the Hecke
tangent, including the pure mark. The projective image gains
at most one dimension over its unramified subspace by
Theorem~\ref{th:a5prime}. This gives the inequalities.
\end{proof}

For a concrete rank test choose \(q_0\) for the nonzero inertia
coordinate and \(q_1,\ldots,q_a\) extending that functional to a
dual basis. Write \([T_q]\) for the cotangent vector in \(A\)
(the residual trace is zero). Then
\[
 b=\dim_k\langle[T_{q_0}],\ldots,[T_{q_a}]\rangle-
                  \dim_k\langle[T_{q_0}]\rangle .
\]
Indeed the first rank is the dimension of the projective Hecke
image, the second the rank of inertia on it. The primes are
chosen in the base problem. No operator at raised level enters.

The rank test uses only the readings. The global comparison
of \ref{th:minimalns} supplies \(b=a\) by a different argument.
Growth of \(d\) at prime conductors remains open.

\setcounter{section}{2}
\section{Group cohomology and the Wiles defect}\label{app:boundary}\label{group:p3}
Let \(N\) be odd squarefree and \(k\) finite of characteristic two.
Put \(\Gamma=\Gamma_0(N)\), \(\Delta=\{\pm I\}\),
\(\bar\Gamma=\Gamma/\Delta\), \(G={\rm GL}_2(\mathbb A_f)\),
\(P=k[G/K_0(N)]\) and \(\mathcal H^*=\operatorname{Ext}^*_{G,\mathrm{sm}}(P,P)\).
Use trivial coefficients. Localise at a good system \(\chi\)
with \(\chi(T_q)\ne0\) for infinitely many \(q\equiv3\bmod4\).
Write \(V=H^1(\Gamma,k)_\chi\) and \(\mathbb T_\chi\) for the
degree-zero image on \(V\).

\begin{theorem}[Central restriction on modular group cohomology]\label{th:centralderived}
The group cochain complex of \(\Gamma\) has a model with a right action of
a differential graded algebra computing \(\mathcal H^*\).
On cohomology the \(\chi\)-part is stable and has the description
\[
 H^{1+j}(\Gamma,k)_\chi=V z^j\quad(j\ge0),\qquad
 H^0(\Gamma,k)_\chi=0,\qquad
 \operatorname{im}\mathcal H^*=\mathbb T_\chi[z],\quad |z|=1.
\]
Here \(z\) records the generator of \(H^1(\Delta,k)\)
taking value one at \(-I\). A double coset labelled by
\(\alpha\) of degree \(i\) acts by its ordinary operator times
\(a z^i\), where \(\alpha|_\Delta=a z^i\).
For \(\bar\Gamma\) the localised cohomology is concentrated
in degree one, so every operation of positive cohomological
degree on it is zero.
\end{theorem}

\paragraph{An integral index.}
Under Theorem~\xref{I.1}{th:primenormal} take \(\lambda,\cO,\pi,e\) as in
Theorem~\xref{I.1}{th:wiles} and let \(L_\lambda\subset H^1(\Gamma,\cO)\)
be the saturated parabolic eigenlattice. Let \(\eta\) be the norm \(-1\)
fundamental unit. At \(q\nmid 2N\) set \(s=v_2(q-1)\). Label
the \(T_q\) correspondence by the lower right entry followed by
\(\F_q^\times\twoheadrightarrow\Z/2^s\hookrightarrow\cO/2^s\).
Compose its degree-one action on \(L_\lambda\bmod 2^s\) with
the Bockstein for \(2^s\), obtaining \(D_q:L_\lambda\to H^3(\Gamma,\cO)\).
Sum the images over all good primes for \(Z_\lambda\), over those
of residual trace zero for \(Z_\lambda^0\).

\begin{theorem}[A derived Hecke index for the Wiles defect]\label{th:deriveddefect}
Let \(H_2\) be the closed normal subgroup of \(G_\Q\) generated
by a decomposition group at two. Give \(L_\lambda\) the Galois
action by comparison on compact curve cohomology. There are
identifications of \(\cO\)-modules
\[
 Z_\lambda\simeq L_\lambda/2L_\lambda,\qquad
 Z_\lambda/Z_\lambda^0\simeq (L_\lambda)_{H_2}
                = L_\lambda/\pi^{t_\lambda}L_\lambda .
\]
In particular
\[
 \boxed{\quad \ell_\cO(Z_\lambda/Z_\lambda^0)
       =\ell_\cO\Phi_E-\ell_\cO\Psi_E=e\,\delta_\lambda(E),
       \qquad E=\mathcal T\otimes_{\Z_2}\cO .\quad}
\]
One prime generates \(Z_\lambda^0\) at every point of the block.
Take any \(q\) of splitting type \((1,2)\) in \(K\) for which
\(\eta\) is nonsquare at the degree-two
prime. Then \(D_q(L_\lambda)=Z_\lambda^0\).
These primes have relative natural density \(1/4\) for each
fixed \(s\ge1\) among primes with \(v_2(q-1)=s\).

If \(t_\lambda<e\), the indicated unit test is also necessary
among primes of trace zero modulo two. For a prime passing the
test, the nonzero image first occurs at \(j=s\) among Bocksteins
of degree-one labels at \(q\) with coefficients \(\cO/2^j\).
\end{theorem}

\begin{theorem}[The determinant and the central involution]\label{th:detbar}
In Theorem~\xref{I.1}{th:primenormal} take \(W=W(k)\), \(k=\F_4\).
On a transverse framed slice impose the discrete rings of
Section~\xref{I.1}{sec:deform} at \(2,N\) and odd determinant at infinity
by derived pullback. Call the ring \(R_{\rm loc}\).
Trivialise the determinant ratio to the cyclotomic character
globally, compatibly with unramifiedness and evenness, for \(R_{\rm glob}\).
Both have \(\pi_0=\mathcal T\otimes W\), and
\[
 R_{\rm loc}\simeq R_{\rm glob}\widehat\otimes_W^{\mathbf L}
       (W\otimes^{\mathbf L}_{W[\Delta]}W).
\]
On localised \(k\)-homology the last factor acts by divided powers \(P_i\).
For \(D\) dual to \(z\) in Theorem~\ref{th:centralderived},
\(DP_i+P_iD=P_{i-1}\) for \(i\ge1\), \(P_0=1\).
The dual bar complex recovers the Bockstein of Theorem~\ref{th:deriveddefect}.
Degree one does not freely generate over \(\pi_*(R_{\rm loc}\otimes_W^{\mathbf L} k)\).
Fixing determinant before gluing still gives \(\pi_1\ne0\).
\end{theorem}

\begin{theorem}[The real contribution]\label{th:realderived}
Use the minimal problem of P10.1 with residual complex conjugation
a transvection and finite classical special fibre. Take the pointed
cyclotomic determinant fibre globally and at the finite places
\emph{before} gluing, with the slice of Theorem~\ref{th:detbar} and no further
condition at infinity. For this \(R_*\) put \(T=\pi_0 R_*\).
Then \(T\) is finite free over \(W\) and
\[
 R_*\simeq T\widehat\otimes_W^{\mathbf L}
 (W\otimes^{\mathbf L}_Y W),\qquad \pi_1 R_*\simeq T/2T,\qquad \pi_2 R_*=0,
\]
where \(Y\) represents pointed derived characters of the real
Galois group at the trivial character. Truncating the real
fixed-determinant input gives \(T\). In Theorem~\ref{th:detbar} one has
\(\pi_1 R_{\rm glob}\simeq T^2\oplus T/2T\) before fixing
the two finite Frobenius paths.

When \(T\) is the Hecke order, as in \xref{I.1}{th:primenormal} and \ref{th:minimalns} under these
hypotheses, let \(H^+\) be the plus lattice for complex conjugation
\(c\) on localised compact curve homology. Degree one acts faithfully
from degree zero to one on \(T\otimes^{\mathbf L}_{T[c]}H^+\)
via reduction modulo two, with \(c=1\) on \(T\).
\end{theorem}

\subsection*{Proofs}

\subsection{The derived Hecke action and the central involution}\label{sec:derivedaction}

Which degree-one Hecke operations survive localisation? On the open
modular curve the localised target in degree two vanishes.
Group cochains retain the stabiliser \(\Delta=\{I,-I\}\).
The increase in degree comes
entirely from \(\Delta\). We compute the image in every degree.

Let \(N\) be odd and squarefree, \(k\) a finite field of
characteristic two, \(\Gamma=\Gamma_0(N)\subset{\rm SL}_2(\Z)\)
and \(\bar\Gamma=\Gamma/\Delta\). Use trivial coefficients.
Put \(G={\rm GL}_2(\mathbb A_f)\), \(U=K_0(N)\), and
\(P=k[G/U]\). Use the full graded algebra
\[
             \mathcal H^*=\operatorname{Ext}^*_{G,\mathrm{sm}}(P,P)
\]
in smooth \(k\)-representations, with all finite places included.
We use the Ext definition of Venkatesh
\cite[\S\S2.2--2.5]{I.2-VenDH}. His local construction takes the residue
cardinality to be invertible in the coefficient ring. At the place
\(2\) we must justify the action separately. The remark after (23) there
already gives multiplicative restriction to a subgroup fixing
\(G/U\) pointwise. Our question is whether this restriction
accounts for the \emph{entire image} after localisation.
We retain stabilisers and use injective resolutions, since
averaging over pro-\(2\) subgroups is unavailable here.

Fix a system \(\chi\) of good eigenvalues over \(k\) for the
\(T_\ell,\ \ell\nmid2N\). Use the simultaneous generalised
eigenspace, denoted by a subscript \(\chi\). Assume there are
infinitely many primes \(q\nmid2N\) with
\[
             q\equiv3\bmod4,\qquad \chi(T_q)\ne0 .
\]
This holds for an absolutely irreducible residual system
unramified at \(2\). Its field is disjoint from \(\Q(i)\),
and some element has nonzero trace since the matrices span
the matrix algebra after scalar extension. Apply Chebotarev.
Write \(V=H^1(\Gamma,k)_\chi\) and let \(\mathbb T_\chi\) be the
image of the degree-zero Hecke algebra on \(V\).
Here an ordinary double coset operator means its degree-zero
operator, without any condition on \(T_2\).

\Needspace{8\baselineskip}\phantomsection\label{pf:th:centralderived}
\begin{proof}[\textbf{\ref{th:centralderived}\quad Central restriction on modular group cohomology}]\leavevmode\par\nobreak
\emph{The complex.}
Let \(\Lambda={\rm GL}_2^+(\Q)\) be discrete.
We have \(G/U=\Lambda/\Gamma\). Indeed the local lattices
give a rational lattice by intersection. Choose a positively
oriented basis and adjust it by \({\rm SL}_2(\Z)\) to match
the lines at the primes of \(N\), using elementary matrices
and the Chinese remainder theorem. The stabiliser is \(\Gamma\)
since a positive rational unit at every finite place is one.

Take bounded below injective resolutions \(P\to I^\bullet\)
in smooth \(G\)-modules and \(k\to E^\bullet\) in
\(k[\Lambda]\)-modules. Smooth injectives exist by taking
the smooth vectors in the coinduction from the trivial group,
a right adjoint to the exact forgetful functor. Use the complexes
\[
 \operatorname{Hom}^\bullet_\Lambda(I^\bullet|_\Lambda,E^\bullet)
     \quad\text{and}\quad
 \mathcal D=\operatorname{End}^\bullet_{G,\mathrm{sm}}(I^\bullet).
\]
Precomposition gives a right \(\mathcal D\)-action. In both
Hom complexes one may replace the source by \(P\) up to
quasi-isomorphism, since the targets are bounded below injective
complexes and restriction is exact. Thus \(H^*\mathcal D=\mathcal H^*\)
and the first complex computes \(R\Gamma(\Gamma,k)\) by
induction and restriction. This constructs the action before
taking any eigenpart.

\emph{The labels.}
For a representative \(g\) put \(U_g=U\cap gUg^{-1}\).
Compact induction from \(U\) is exact, so its right adjoint
preserves injectives. Evaluation at the base coset gives
\[
 \mathcal H^i=H^i_{\mathrm{cts}}(U,P)
         =\bigoplus_{UgU} H^i_{\mathrm{cts}}(U_g,k).
\]
Indeed continuous cochains on the compact group have finite
image, so one can decompose into finite orbits and apply
Shapiro. On \(\Lambda\) we obtain the pullback, cup product and
transfer formula of \cite[Lemma 2.11]{I.2-VenDH} by the following direct
argument, valid also at two. Restrict
the orbit to \(\Gamma\). For each \(\Gamma\)-orbit choose a
representative \(aU\) with \(a\in\Lambda\). Evaluating an
extension at that coset restricts its label, after conjugation,
to \(\Gamma_a=\Gamma\cap a\Gamma a^{-1}\). Evaluation of the
class being acted on there is pullback by
\(\gamma\mapsto a^{-1}\gamma a\). Composition over
\(\Gamma_a\) is cup product. Summing back over the orbit
is transfer, since the permutation module is both induced
and coinduced and the return map sums its coordinates.
All these groups contain the same central \(\Delta\).

Every label commutes with ordinary \(T_q\) outside a finite
set of places. Indeed both the double coset and a continuous
cocycle use only finitely many local factors by compactness.
At a remaining place \(P\) is the external tensor product
of the local permutation module and that for the other places.
Tensoring an extension on the other factors with the local
identity gives the original label by base-coset evaluation,
and commutes with the local endomorphism.

\emph{Removing the centre.}
For \(q\) as in the hypothesis, \(T_q\) factors through
\(H^*(\Gamma_0(Nq),k)\), and likewise modulo \(\Delta\).
Indeed the orbit of \({\rm diag}(1,q)\) is a single
\(\Gamma\)-orbit by surjectivity onto \({\rm SL}_2(\F_q)\).
Its stabiliser is \(\Gamma_0(Nq)\).
The latter subgroup modulo \(\Delta\) has cohomological
dimension at most one over \(k\). Indeed it has no involution,
since a trace-zero determinant-one lift would give a square
root of \(-1\) modulo \(q\). In the tree for
\({\rm PSL}_2(\Z)=C_2*C_3\) its stabilisers thus have odd order,
and the augmented cellular chains give a projective resolution.
Here the free product follows from the Euclidean algorithm
with generators \(S:z\mapsto-1/z\) and \(ST\), \(T:z\mapsto z+1\).
Up to cyclic conjugation the mixed reduced words are nonempty
products of \(T\) and its lower triangular transpose, hence
nonidentity. The coset graph of the two factors is a tree by
the reduced word description. The same tree gives finite
dimensional cohomology in each degree for \(\Gamma\) by using
resolutions of the finite stabilisers. In degree zero
\(T_q=q+1=0\). This proves the assertion for \(\bar\Gamma\).

\emph{Reading one coefficient.}
For \(n\ge1\) pull a class \(x\in H^n(\Gamma,k)\) back by
multiplication \(\Gamma\times\Delta\to\Gamma\). In the
K\"unneth expansion write
\[
          x\longmapsto 1\otimes x|_\Delta
                     +p_n(x)\otimes z^{n-1}
                     +\text{terms of smaller \(z\)-degree}.
\]
The polynomial ring \(H^*(\Delta,k)=k[z]\) follows also from
the one-periodic resolution with differential \(1+(-I)\).
These coefficients commute with restriction, conjugation
fixing \(\Delta\), and transfer. For transfer, the inverse image of a subgroup
\(H\) containing \(\Delta\) is \(H\times\Delta\), with
coset representatives \((a,1)\). The resulting square of coset
sets is a pullback, so restriction along multiplication carries
transfer from \(H\) to transfer from \(H\times\Delta\). On a
K\"unneth tensor \(b\otimes z^j\) this last map is
\(\operatorname{cor}_H^\Gamma(b)\otimes z^j\) by the projection
formula. In particular \(p_n\) commutes with ordinary Hecke operators. On the subspace where \(T_q\) is invertible
we have \(x|_\Delta=0\), by the degree \(q+1\) on this
coefficient.

On this subspace \(p_n\) is injective. Pull back along the
first leg at \(q\). The group \(\Gamma_0(Nq)\) splits as
\(\Delta\) times the kernel of the quadratic character of
the lower right entry modulo \(q\). The kernel identifies
with the group modulo \(\Delta\) just treated. Hence a class
restricting to zero on \(\Delta\) has only its
\(H^1\otimes z^{n-1}\) component, detected by \(p_n\).
If this vanishes then \(T_qx=0\), proving injectivity.

For a degree-\(i\) label \(h\) with ordinary operator \(T\),
the two highest coefficients in the cup product now give
\[
                   p_{n+i}(xh)=a\,p_n(x)T
                \qquad(x|_\Delta=0).
\]
At the \(T_q\) coset, represented locally by
\({\rm diag}(1,q)\), the lower right entry character defines
a label \(\theta_q\) of degree one, with \(a=1\).
Use its \((n-1)\)-st \emph{cup power on the same coset}.
Applied to \(v\in V\) this gives a class with \(p_n\)-value
\(vT_q\). Project to the \(\chi\)-part by the commuting
ordinary operators. This preserves that value because \(p_n\)
commutes with the projection. Invertibility of \(T_q\) on
\(V\) proves surjectivity.

Finally choose such a \(q\) away from the support of \(h\).
Then \(xh\) remains in the \(T_q\)-invertible subspace for
\(x\) in the \(\chi\)-part. Its \(p_{n+i}\)-value is in \(V\)
since ordinary double cosets commute with the good spherical
operators. Injectivity there proves stability and the formula.
The inverse of \(T_q\) on \(V\) is a polynomial in \(T_q\),
so \(\theta_q T_q^{-1}\) realises \(z\). This gives equality
of the graded images. In particular different such choices of
\(q\) give the same normalised operator on cohomology.
\end{proof}
\subsection{The defect as an index in degree three}\label{sec:deriveddefect}

The two points of view meet at \(2351\). On a fixed Fricke sign
the defect can be one or two. The eigenpoints have the same
residual system, so its derived action over the residue field
cannot distinguish them. We first take the integral eigenlattice.
A degree-one operator followed by a Bockstein then detects the
difference. The degree still comes from the centre.

Work under Theorem~\xref{I.1}{th:primenormal}. Take an eigenpoint
\(\lambda\) as in Theorem~\xref{I.1}{th:wiles} with coefficient ring
\(\cO\), uniformiser \(\pi\) and \(e=\nu_\pi(2)\).
In \(H^1(\Gamma,\cO)\), \(\Gamma=\Gamma_0(N)\), take the
saturated lattice \(L_\lambda\) in the characteristic-zero
parabolic eigenspace. Write \(\eta\) for a fundamental unit of \(K\) of norm \(-1\).

For a good prime \(q\nmid 2N\) let \(s=v_2(q-1)\).
On the \(T_q\) correspondence use the lower right entry modulo
\(q\) followed by a surjection
\(\F_q^\times\to\Z/2^s\hookrightarrow\cO/2^s\).
Write \(\theta_q\) for the resulting degree-one operator by
pullback, cup product and transfer. With \(\beta_j\) the
connecting map for multiplication by \(2^j\) on \(\cO\), put
\[
  D_q(v)=\beta_s\big(\theta_q(v\bmod 2^s)\big)
      \in H^3(\Gamma,\cO),\qquad v\in L_\lambda .
\]
This uses the correspondence of \cite[Lemma 2.11]{I.2-VenDH}
on group cochains as in Theorem~\ref{th:centralderived}.
The label is local at \(q\). Put
\[
 Z_\lambda=\sum_{q\nmid2N}D_q(L_\lambda),\qquad
 Z_\lambda^0=\sum_{\substack{q\nmid2N\\ \bar a_q=0}}D_q(L_\lambda).
\]
Here \(\bar a_q\) is the residual trace. We take images of
the lattice, without projecting torsion onto a rational eigenpoint.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:deriveddefect}
\begin{proof}[\textbf{\ref{th:deriveddefect}\quad A derived Hecke index for the Wiles defect}]
\emph{The integral target.}
Since \(N\equiv7\bmod8\), the lower right quadratic character
at \(N\) splits off \(\Delta=\{\pm I\}\). The quotient by
\(\Delta\) has cohomological dimension at most one at two by
the tree argument in Theorem~\ref{th:centralderived}.
The same holds at level \(Nq\).
The cyclic resolution gives \(H^2(\Delta,\cO)=\cO/2\) and
vanishing in odd degrees. Thus restriction identifies
\(H^2(\Gamma,\cO)\) with \(\cO/2\), and likewise at \(Nq\).
If \(c\) restricts to \(1\), cup product gives
\[
 H^1(\Gamma,\cO)/2 \xrightarrow{\ \smile c\ } H^3(\Gamma,\cO).
\]
This is an isomorphism. Indeed the only term in total degree
three in the extension spectral sequence is
\(H^1(\bar\Gamma,\cO/2)\), and reduction onto it from
\(H^1(\bar\Gamma,\cO)\) is surjective by cohomological dimension.
The parabolic lattice is saturated since the cusp restrictions
take values in torsion-free \(H^1\). Intersecting with the
rational eigenspace preserves saturation. Thus \(L_\lambda\)
has rank two by \cite[Theorem 1.22 and Lemma 1.37]{I.2-DDT}
and newness, and \(L_\lambda\cap 2H^1(\Gamma,\cO)=2L_\lambda\).
Its reduction therefore embeds under the displayed map.

At finite coefficients the pullback, cup and transfer description
uses exactly the restriction and induction argument above, valid
over \(\cO/2^j\) since the permutation modules are free over the
coefficient ring. On integral inputs the composite with \(\beta_j\)
is, up to sign, the correspondence labelled by the Bockstein of
the local character. This follows by lifting that character as a
cochain, taking its coboundary and dividing by \(2^j\).

The label at \(q\) takes value \(2^{s-1}\) at \(-I\).
In the cyclic resolution the next differential doubles this
lift. Dividing by \(2^s\) gives \(1\bmod 2\), so the Bockstein
equals the pullback of \(c\) on the correspondence.
The projection formula now gives
\[
              D_q(v)=\lambda(T_q)\,v\smile c .
\]
The possible sign disappears on this two-torsion group.
For \(j<s\), \(-I\) is a \(2^j\)-th power of a scalar unit
in the local stabiliser at \(q\). Every degree-one label from
this group with values in \(\cO/2^j\) therefore restricts to
zero on \(\Delta\), so its Bockstein acts by zero here.
This threshold concerns production from degree one. The
integral degree-two label itself can be reduced directly.

\emph{The index.}
Some good trace is a unit, by Chebotarev on the three-cycles.
Thus \(Z_\lambda\) is precisely the image under cup product
above of \(L_\lambda/2L_\lambda\). Residual trace zero means
splitting type \((1,2)\) or \((1,1,1)\). Every such trace
belongs to the maximal ideal \((2,1-U_N,x)\) of the integral
good order by Theorem~\xref{I.1}{th:wiles}. Its value therefore has
valuation at least \(t_\lambda\).

The row map in Section~\xref{I.1}{sec:selmer} is an isomorphism here.
Both sides have dimension two by odd class number and
Theorem~\xref{I.1}{th:primenormal}. In the basis of square classes
\(-1,\eta\) the sign shift \(u\) reads one on \(-1\), whereas
a trace of type \((1,2)\) reads zero there since \(-1\) is
square over \(\F_{q^2}\). Thus this trace complements \(u\)
exactly for the stated nonsquare. Type \((1,1,1)\) gives the
zero row. For a complement we can take \(x=T_q\) in Theorem~\xref{I.1}{th:wiles}.
Consequently its image is exactly \(\pi^{t_\lambda}Z_\lambda\).
Otherwise \(T_q\in(2,1-U_N,x^2)\), since the kernel
\(2\mathcal T\) of \(C_0\to C\) lies in
\(2C_0+\m_{C_0}^2\) by the same proof. For \(t_\lambda<e\)
its valuation is strictly larger. This proves the index formula
once we know complements exist.

\emph{The primes.}
Let \(\Omega\) be the normal closure of \(K\). The three conjugates
of the unit give independent square classes over \(\Omega\).
Their product is \(-1\), nonsquare since \(\Omega\) is unramified
at two. A relation of weight two would make all classes equal,
hence equal to \(-1\). But the negative of a fundamental unit
is nonsquare in \(K\) and cannot define \(\Omega/K\), which
ramifies at an odd prime. A relation of weight one is excluded
by conjugation and the product. Adjoining the three roots thus
gives the full signed permutation group \(C_2^3\rtimes S_3\).
Its abelianisation has order four, with quadratic generators
\(\Q(i)\) and \(\Q(\sqrt{-N})\). Its field meets the
two-power cyclotomic tower exactly in \(\Q(i)\).
Fixing \(q\bmod 2^{s+1}\) with exact valuation \(s\) fixes
only the sum of the three sign bits. Half the permutations
are transpositions. Above each, the sum on the moving pair
remains uniform, and is the unit bit by squaring Frobenius.
Chebotarev gives \(1/4\).

\emph{The Galois quotient.}
By duality with the Tate module, \(L_\lambda\) affords the dual
of the representation of Theorem~\xref{I.1}{th:wiles}
\cite[Lemma 1.39 and (3.1.1)]{I.2-DDT}. Duality leaves the ideal of
matrix differences unchanged. Stable lattices are homothetic by
residual absolute irreducibility. The \(\cO\)-span of the global
image is the full matrix algebra by reduction and Nakayama.
The relations defining coinvariants under \(H_2\) are the global
translates of \((g-1)L_\lambda\) for \(g\in G_{\Q_2}\).
Applying matrix units to each column places any of its
entries in either coordinate. The relations therefore generate
\(\pi^{t_\lambda}L_\lambda\), since the entries of the
differences generate \((\pi^{t_\lambda})\).
Cup product followed by passage to the quotient has just this
kernel. Normal closure is essential to this argument.
\end{proof}

\paragraph{Three correspondences at \(2351\).}
Use the polynomial and unit of the prime-level readings (\S\xref{I.1}{cor:primereadings}).
At \(q=13,47,163\) the linear roots are \(3,33,119\).
The norms of the unit on the quadratic factor are \(7,23,131\)
respectively, nonsquares for the first two only. Here are the
valuations \(v_2(a_q)\) on the two signs with \(v_2(2)=1\).
\[
\begin{array}{c|c|c|c|c}
 q&s&W_N=-1&W_N=+1&\text{image on the ramified points}\\\hline
 13&2&2,1,1/2,1/2&1/2,1/2&\pi Z_\lambda\\
 47&1&2,1,1/2,1/2&1/2,1/2&\pi Z_\lambda\\
 163&1&1,1,1,1&1,1&0
\end{array}
\]
Here we use the minimal coefficient rings, of ramification
index two on the quadratic factors. On the two rational points
all three images vanish. The first two correspondences recover
defects one and two within the negative sign. At \(13\) a
degree-one label modulo two alone would miss this difference.

For the table, \texttt{check\_derived\_2351.py} computes the
three ordinary matrices on plus cuspidal symbols and applies
the proved cup product formula. On each sign work modulo \(64\).
If \(X=T_3-1\) has zero-primary dimension \(k\) modulo two,
\(X^{6k}\) kills that summand and is invertible on the other.
Compute the characteristic polynomials on the quotient by its
image and take Newton polygons. The two rational eigenpoints have
integral valuations, so the four half-valuations account for
both quadratic factors. The defect calculation in
the prime-level calculation (\S\xref{I.1}{par:wilesexample}) uses \(T_3\)
and the sign order.

\paragraph{Scope.}
For a fixed point of defect less than two the required
coefficient precisions in degree one are unbounded as \(q\)
varies, by the density assertion. This concerns labels local
at \(q\). The index uses ordinary traces and a central degree
shift, which disappears on the effective quotient.

\subsection{The determinant and the central involution}\label{sec:detbar}

The degree shift has a Galois counterpart even at a congruent
point. We need to distinguish two ways of fixing the determinant. An even character of \(\Q\) unramified at every
finite place is trivial. The derived problem with these local
conditions still remembers the relation at infinity. We compute
it first, then show that its classes survive in the two-dimensional
problem. Only the latter step needs an auxiliary regular prime.

Galatius and Venkatesh compare a degree-raising action on homology
with a degree-lowering one \cite[(15.1), Theorem 15.2]{I.2-GalVen}.
Their exterior algebra description uses the restrictions in
\S13.1, including the absence of congruences. Cai allows
congruences in \cite[Theorem 3.32]{I.2-CaiD}, still at an odd prime.
We use the deformation functors and the local pullback of
\cite[\S\S4--5, 7--8]{I.2-GalVen}. For the operation on the local
factor compare Feng's coaction \cite[\S6, Theorem 6.3]{I.2-FengSH}.
None of these global comparison theorems is invoked.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:detbar}
\begin{proof}[\textbf{\ref{th:detbar}\quad The determinant and the central involution}]
\emph{The two problems.}
Use simplicial Artinian local \(W\)-algebras with residue field
\(k=\F_4\). Tensor products of deformation rings below are derived
and completed at the residual point. Use continuous pointed maps
from the classifying space of the indicated Galois group into
\(B{\rm GL}_d\) of the coefficient algebra, in the homotopy fibre
of reduction at the residual representation. Thus frames are kept
and all intersections of conditions are homotopy pullbacks.
A classical local ring as a condition means the functor of
\emph{derived} maps out of that discrete ring.

Start with \(G_{\Q,S}\), \(S=\{2,N,\infty\}\). At the two finite
places use the discrete framed quotient rings with the conditions
of Section~\xref{I.1}{sec:deform}, including the unit at two. The
intersection-of-ideals argument there works in a local frame.
At infinity require the determinant divided by the cyclotomic
character to be the trivial pointed character, including a path
to it. To remove the three framing parameters choose three matrix
entries of group elements whose differentials along conjugation
are independent, and fix them at lifts of their residual values.
They exist since the simultaneous centraliser is scalar. On
ordinary rings this is a slice by successive lifting through
square-zero kernels, with uniqueness modulo scalars. Keep the
same slice under all changes of level.

Write \(\mathcal X\) for the pointed rank-one problem at the
trivial character, unramified at the finite places of \(S\)
and trivial at infinity. At finite places this uses the full
unramified character functor, with Frobenius free. The local
determinant equations supply its required paths for the ratio.
Thus there is a ring map \(\mathcal X\to R_{\rm loc}\), and
\(R_{\rm glob}=R_{\rm loc}\otimes_{\mathcal X}^{\mathbf L} W\).
This definition uses one compatible trivialisation. Imposing
another independent equation at each finite place could introduce
extra loops. On ordinary rings the global ratio is already trivial
by class field theory, so Theorem~\xref{I.1}{th:primenormal} identifies
both degree-zero rings with \(T=\mathcal T\otimes W\).
For this scalar extension one can fix the slice over \(\Z_2\).
A normalised lift and its mark over an Artin \(W\)-algebra
are defined over the subring generated by their entries over
\(\Z_2\), with residue field \(\F_2\). Flatness descends to
this submodule and is preserved on extending coefficients by the
same subquotient argument. This proves the base change assertion.

\emph{Deformation tools at two.}
We specify the ingredients to which the prime restrictions do
not apply. The framed tangent complex is the reduced continuous
cochain complex with adjoint coefficients shifted by one. In
tangent degree zero one gets cocycles, in degree \(i>0\) one gets
\(H^{i+1}\). This follows by evaluating the pointed mapping
space on \(k\oplus k[n]\), whose linear kernel before delooping
is \({\rm Lie}({\rm GL}_d)\otimes k[n]\), as in
\cite[\S5, Lemma 5.10]{I.2-GalVen}. These functors preserve homotopy
pullbacks along small extensions. Their tangent complexes have
no negative cohomology and the same holds for the pullbacks used
here. We use pro-representability and detection of equivalences
on tangent complexes \cite[Lemmas 3.11, 4.28--4.30, Theorem 4.33]{I.2-GalVen}.
For tangents in degrees zero and one of dimensions \(a,b\), a
classical power series ring in \(a\) variables over \(W\) cut by
a regular sequence of \(b\) minimal relations suffices for
discreteness when there are no other tangent degrees
\cite[Lemma 7.5]{I.2-GalVen}. Indeed truncation gives an isomorphism
on tangent degree zero and an injection from the classical
obstruction space in degree one, hence an isomorphism by dimension.
We use this test only for characters. For the passage from
a Noetherian ring to its Artinian quotients in
\cite[Lemma 7.3]{I.2-GalVen}, apply \cite[Theorems 2.3 and 4.4(i)]{I.2-MorrowAQ}
to the maximal ideal with coefficients \(k\) and exterior
degree one. The relative Andr\'e--Quillen homology groups are
pro-zero. Dualising over \(k\) gives the vanishing in the direct
limit needed in that lemma.

Allowing an extra prime \(q\nmid2N\) and pulling back to
unramified local representations recovers the original derived
problem. On tangents this is the excision square of
\cite[\S8.2]{I.2-GalVen}. Explicitly, on \(\operatorname{Spec}\Z[1/(2N)]\)
use the complement of \(q\) and its henselian neighbourhood,
with intersection the punctured neighbourhood. The finite
adjoint sheaf extends over \(q\). Galois cochains compute
\'etale cochains by \cite[II, Proposition 2.9]{I.2-MilneADT}
since two is invertible. The local terms are the unramified and
full local cochains. Passing to pointed cochains subtracts a
constant square. This also applies to characters and commutes
with the other local conditions.

\emph{An even character with one allowed prime.}
Put \(I_q=(\F_q^\times)_{(2)}\), the maximal two-power quotient,
and identify \(\Delta\) with the subgroup generated by \(-1\)
in \(I_q\). For local lifts of the trivial character
at \(q\) the derived ring is the discrete
\(W[[f]][I_q]\), with \(1+f\) the value on a Frobenius lift.
Indeed local reciprocity gives this classical presentation.
The tangent dimensions are \(2,1\) by local duality and the
\(2\)-cohomological dimension of \(G_{\Q_q}\). The single relation
is \((1+X)^{|I_q|}-1\). The unramified ring is \(W[[f]]\).

Let \(\mathcal X_q\) allow ramification at \(q\) in \(\mathcal X\).
We claim it is the discrete \(W[I_q/\Delta]\). The classical
claim follows by cyclotomic reciprocity, with complex conjugation
corresponding to \(-1\). By excision we may omit \(N\) from \(S\)
for this calculation. The map on first cohomology in the
local conditions is
\[
 \langle -1,2,q\rangle_k\longrightarrow
 H^1(\Q_2,k)/H^1_{\rm ur}(\Q_2,k)\ \oplus\ H^1(\mathbb R,k).
\]
These are Kummer classes. At two the first two are a basis
modulo the unramified class \(5\), and \(q\) has the class of
\(1\) or \(-1\) there. At infinity only \(-1\) is nontrivial.
The map has rank three for \(q\equiv3\bmod4\) and two otherwise.

In degree two the restriction to \(2,\infty\) is an isomorphism.
Indeed the everywhere locally trivial group in degree one for
the restricted set is zero by the valuations at \(2,q\) and the
real sign. Thus the global degree-two classes inject into the
three local groups with image the tuples of invariant sum zero.
The component at \(q\) is determined by the other two. In higher
degrees restriction to the real place is an isomorphism.
Here we used all three parts of \cite[I, Theorem 4.10]{I.2-MilneADT},
with the binary trivial module self-dual up to Tate twist, then
extended scalars.
Consequently the tangent dimensions in degrees zero and one
are \(0,0\) or \(1,1\), with no others. The claimed classical
ring is respectively smooth of relative dimension zero or a
one-relation complete intersection of the required size.

Now impose unramifiedness at \(q\). Frobenius cancels from the
pullback. The local inertia map is the quotient on group rings,
up to inverting the reciprocity convention. We obtain
\[
 \mathcal X\simeq W[I_q/\Delta]\otimes^{\mathbf L}_{W[I_q]} W
       \simeq W\otimes^{\mathbf L}_{W[\Delta]} W .
\]
The second equality is induction from \(\Delta\), since \(W[I_q]\)
is free over \(W[\Delta]\). This is the simplicial group algebra
of \(B\Delta\). The local bar coaction comes from
\(B\Delta\to B I_q\) by the inclusion. Indeed the action
groupoid of \(I_q\) on \(I_q/\Delta\) is equivalent by the identity
coset to the one-object groupoid of its stabiliser. Forgetting
the coset is precisely this inclusion. In the two-sided bar
complex the coaction splits a string of group elements in two.

\emph{Survival in rank two.}
Choose a good \(r\equiv3\bmod4\) with residual Frobenius of
order three. Such primes exist by disjointness from \(\Q(i)\)
as in Theorem~\ref{th:centralderived}. Over \(k\) the eigenvalues
are distinct. In an ordered eigenbasis the framed local problem
is a pair of character problems and two free change-of-basis
coordinates. Here is a derived check. Conjugate the two
characters by matrices with diagonal entries one
and off-diagonal entries in the maximal ideal. In the two
off-diagonal adjoint lines inertia acts trivially and Frobenius
acts by a ratio different from one. Inertia cohomology has
degrees zero and one, the latter twisted by \(r^{-1}=1\) in
\(k\). Thus both lines have zero full local cohomology, and also
zero unramified cohomology. Their pointed complexes contribute
just the two coboundary directions supplied by conjugation.
This proves the assertion by the tangent test, compatibly with
the unramified restriction. No averaging by the Weyl group occurs.

Let \(B\) allow \(r\) globally with only the first eigencharacter
allowed to ramify there, retaining all other conditions of
\(R_{\rm loc}\). Its tame coordinate is the inertia of the
determinant ratio, as the second character comes with an
unramified lift. Consequently
\[
 \begin{gathered}
 W[I_r]\longrightarrow\mathcal X_r\longrightarrow B,\qquad
 \mathcal X_r\simeq W,\\
 R_{\rm loc}\simeq B\otimes^{\mathbf L}_{W[I_r]}W
 \simeq B\otimes^{\mathbf L}_{\mathcal X_r}\mathcal X
 \simeq B\otimes^{\mathbf L}_W\mathcal X .
 \end{gathered}
\]
The first equivalence uses excision and the character coordinates.
The middle one, by associativity, identifies the map from
\(\mathcal X\) with the actual determinant map, including the
path on inertia. Augmenting it gives \(B\simeq R_{\rm glob}\).
We need no discreteness of \(B\). Truncating only \(B\) now gives
a map to \(T\otimes_W^{\mathbf L}\mathcal X\).
In particular the map by multiplication
\[
 T\otimes_W H_*(\Delta,W)\longrightarrow\pi_*R_{\rm loc}
\]
is split injective, since \(T\) is free over \(W\). The same
argument works after derived reduction to \(k\). Here one can work modulo successive powers of
two and with Postnikov truncations. The normalised bar chains
are finite free in each degree and the inverse systems of
homology of these finite reductions are Mittag--Leffler.
The retraction uses \(r\) and an ordering of its eigenvalues.
The inclusion uses only the determinant and degree zero.
In particular we truncate the global factor only to construct
the retraction. The finite local conditions were discrete inputs
from the start.

\emph{The two actions.}
The mod-two bar homology has basis \(\gamma_i\) dual to \(z^i\),
with \(\gamma_0=1\). These bases agree for all choices of prime in
the character calculation. Indeed that calculation is defined
over \(\Z_2\), with just one nonzero class in each degree after
reduction to \(\F_2\), and commutes with unramified scalar
extension by the same tangent test. Since \(z\) is primitive
for group multiplication,
\[
                 \gamma_i \gamma_j=\binom{i+j}{i}\gamma_{i+j}.
\]
On \(H_{1+*}(\Gamma,k)_\chi\) use the ordinary action in degree
zero and the central multiplication
\(\Delta\times\Gamma\to\Gamma\) for the action of \(\gamma_i\).
The ordinary action factors through \(T/2\). The
effective group has no even stabilisers. At the two cusps
\(T_r=r+1\), so the boundary vanishes on localisation.
Integral compact curve cohomology in degree one reduces onto
the mod-two space since degree two is torsion-free. In degree
one over the fraction field we have the two newform copies of
Theorem~\ref{th:deriveddefect}. The central action commutes
with the ordinary correspondences by pullback and transfer.
Thus the projection just constructed gives an action of the
graded homotopy ring after reduction.

Explicitly the splitting by the quadratic character at \(N\)
identifies the homology with \(V^\vee\otimes_k H_*(\Delta,k)\)
starting in degree one. The coordinate in Theorem~\ref{th:centralderived}
is the coefficient in this splitting, since effective
cohomology above degree one vanishes. Hence \(P_i\) multiplies
by \(\gamma_i\), and the transpose \(D\) of the normalised degree-one
operator sends \(\gamma_j\) to \(\gamma_{j-1}\), with \(\gamma_{-1}=0\).
Pascal's identity gives
\[
 DP_i+P_iD=P_{i-1},\qquad DP_1+P_1D=1 .
\]
With \(P_0=1\) these identities determine the raising operators
uniquely. Induct on \(i\), then on the input degree. The
difference of two values is killed by \(D\) in a degree above
one, where \(D\) is injective.
The second equality is the relation (15.1) of \cite{I.2-GalVen} in degree one.
Higher divided powers matter since \(P_1^2=0\) while \(D^2\ne0\).

One can also check the label without first normalising it.
On the character factor a local cohomology label acts by cap
product after restriction to \(\Delta\), by the bar coaction
above. At a regular split Frobenius in the residual coefficient
field, the rank-two local inertia algebra has two factors.
On their group rings determinant sends \([a]\) to \([(a,a)]\),
since one multiplies the two character values. By functoriality
of the bar construction the local coaction on the determinant
classes therefore uses the diagonal \(-I\). Either entry label
restricts to the same class. This agrees with the label in
Theorem~\ref{th:centralderived} after multiplying by the ordinary
correspondence. For repeated residual eigenvalues we compare
only the rank-one label and the ordinary coefficient. We make
no torus decomposition there.

\emph{Integral coefficients.}
Use the derived \(W\)-linear dual of the bar chains, then
extend to the coefficient integers (enlarged unramifiedly
if necessary). This gives \(C^*(\Delta,\cO)\). In particular
the degree-two class is an \(\operatorname{Ext}^1\) from
\(H_1(\Delta,\cO)=\cO/2\), invisible to the ordinary linear
dual of homology. The bar diagonal gives the cup product.
Under the splitting by the character at \(N\), the class
pulled back from this factor is the unique degree-two class
restricting to \(1\) on the centre. The character of \(I_q\) modulo \(2^s\)
sends \(-1\) to \(2^{s-1}\) up to an odd multiple. Its
Bockstein restricts to \(1\) in \(H^2(\Delta,\cO)=\cO/2\)
by the cyclic resolution. Thus dual cup product on this factor
with coefficient \(\lambda(T_q)\) gives exactly \(D_q\)
on the saturated eigenlattice by Theorem~\ref{th:deriveddefect}.
This last comparison, including the index, uses no regularity
of Frobenius at \(q\).

Finally the map to \(R_{\rm glob}\) kills \(\gamma_1\) by augmentation.
Any action factoring through it would violate the displayed
relation on the nonzero localised homology. This proves the
claimed obstruction to descent.

\emph{What remains after fixing the determinant.}
We give a lower bound for the specified derived problem.
For any of the tangent complexes write \(a,b\) for the dimensions
in degrees zero and one and \(d=a-b\), ignoring all higher
degrees. For a discrete ring \(b\) counts minimal relations over
\(W\) in a minimal power series presentation. Indeed the
cotangent sequence identifies its dual with the relation ideal
modulo the ambient maximal ideal times that ideal, as all
relative linear terms vanish. This computation in degree one
requires no regular sequence.

For the pullback defining \(R_{\rm loc}\), let \(U\) be the sum
of the sliced unrestricted global tangent complex and the
two finite local condition complexes. Let \(V'\) be the sum
of the unrestricted framed local complexes at \(2,N\) and
the pointed character complex at infinity. Then
\[
\begin{array}{c|rrr}
 &\text{global slice}&\text{condition at }2&\text{condition at }N\\ \hline
 d\text{ in }U&3&\le1&3\\[1mm]
 &\text{real character}&\text{full at }2&\text{full at }N\\ \hline
 d\text{ in }V'&0&8&4
\end{array}
\]
To see the unrestricted entries put \(M=\operatorname{ad}\bar\rho\),
of dimension four. Complex conjugation is a transvection since
the discriminant is negative. Its centraliser has dimension
two. The global Euler characteristic
\(h^0-h^1+h^2=2-4=-2\) gives \(h^1-h^2=3\) since
\(h^0=1\). The slice removes just the three coboundaries.
For framed finite local tangents add \(4-h^0\) to \(h^1\).
The local Euler characteristics are \(-4,0\) respectively
\cite[I, Theorems 2.8 and 5.1]{I.2-MilneADT}. The real character
has one class in each of degrees one and two of group cohomology.
At \(N\) the tame mark calculation (\S\xref{I.1}{lem:tamemark})
uses two parameters for the first basis vector \(P_N y\)
with \(y\) fixed, a free Frobenius upper entry and \(U_N\)
subject just to \(U_N^2=1\). Conversely these matrices satisfy
the tame relation. Thus \(a=4,b=1\).

At two the residual representation is trivial. By the
finite flat test (\S\xref{I.1}{lem:flattest}) the two unit classes
give arbitrary trace-zero matrices at inertia \(\tau\) and
Frobenius \(\sigma\), and the mark is free to first order.
Indeed the trace identities linearise to trace zero, and
the ordered products have no linear part. Thus \(a=7\).
For \(H=\rho(\tau)-1,\ J=\rho(\sigma)-\alpha I\),
the two matrices of linear terms and \(\alpha-1\) are
independent coordinates, with the matrices of the form
\[
       H_1=\begin{pmatrix}a_1&b_1\\c_1&a_1\end{pmatrix},
 \qquad J_1=\begin{pmatrix}a_2&b_2\\c_2&a_2\end{pmatrix}.
\]
The ordered equations modulo two in degree two give
\(\det H_1,\det J_1\) and all four entries of \(H_1J_1\).
The two Frobenius factors have the same linear part because
\(\alpha^{-1}\equiv\alpha\) to first order. These six quadrics
are independent, as seen from the two diagonal squares and
the mixed monomials \(b_1c_2,a_1b_2,c_1a_2,c_1b_2\).
They force \(b\ge6\) even if some integral relations have
constant terms divisible by two. Reduction maps the integral
relation ideal onto the special-fibre relation ideal.

There are at least two independent functionals on the cokernel
of \(H^1U\to H^1V'\). The real component itself vanishes on
the image, since \(M\) is free over \(k[C_2]\) at the real
place. Indeed the standard module is regular there, and tensoring
a regular representation with its dual gives two regular copies.
For the other functional take the sum of the two finite local
invariants after trace, the differential of determinant.
Both finite conditions have fixed determinant, and global
reciprocity kills this sum on global classes since their real
component vanishes \cite[I, Theorem 4.10(b)]{I.2-MilneADT}.
It is nonzero on the full dyadic term since \(M\) is trivial
there and trace is onto. It is independent of the real
functional, which vanishes on both finite summands.

The tangent of the pullback is the fibre of \(U\to V'\).
Taking dimensions through the cokernel in degree one gives, with \(a(R_{\rm loc})=3\),
\[
 b(R_{\rm loc})=3-d(U)+d(V')
       +\dim\operatorname{coker}(H^1U\to H^1V')
       \ \ge\ 3-7+12+2=10.
\]
The determinant bar contributes exactly one to \(b\), since
its tangent is the loop of the tangent of \(W[\Delta]\).
Hence \(b(R_{\rm glob})\ge9\). On the other hand \(b(T)=6\):
the prime presentation has six minimal monomial relations,
and flatness over \(W\) identifies the reduction of a minimal
relation ideal with the ideal in characteristic two.

Apply relative Hurewicz \cite[Proposition 4.3(ii), (7.11)]{I.2-GalVen}
to \(R_{\rm glob}\to T=\pi_0 R_{\rm glob}\). Relative homotopy
vanishes through degree one and in degree two is
\(\pi_1 R_{\rm glob}\). Thus the relative tangent sequence gives
\[
  0\longrightarrow t^1 T\longrightarrow t^1 R_{\rm glob}
    \longrightarrow
     \operatorname{Hom}^{\rm cont}_T(\pi_1 R_{\rm glob},k),
\]
where \(t^1\) denotes tangent cohomology in degree one.
This proves the bound of three. For \(R_{\rm loc}\) the bound
is four. It persists on reduction to \(k\) by the exact sequence
for multiplication by two, since \(T\) is flat. A homology
module freely generated over this reduced graded ring in degree
one would therefore have at least four times as many generators
over \(T/2\) in degree two as in degree one. But \(P_1\)
already takes degree one onto degree two, \(T/2\)-linearly.
This excludes such freeness.

\emph{Fixing the determinant from the outset.}
For \(R_*\) take the fibre of pointed determinant over the
cyclotomic character globally and at \(2,N\) before imposing
the discrete local rings. Keep the slice, with no further real
condition. Even the two Frobenius trivialisations must now agree.
Equivalently replace \(\mathcal X\) in the definition of
\(R_{\rm glob}\) by the character problem \(\mathcal X_*\)
with the whole local ratio trivialised at \(2,N,\infty\).
The discrete conditions have constant determinant. Since taking
fibres commutes with pullbacks we get \(R_{\rm glob}\to R_*\)
with \(\pi_0R_*=T\).

For the strict count use \(M_0=\ker(\Tr:M\to k)\):
trace is onto on cochains. Its dimension is three and
the real invariant dimension is two. Thus the framed global
value of \(d\) is \(3-(2-3)=4\), reduced to one by the slice.
The framed local values are \(6,3\) and there is no real
target. Hence \(b(R_*)\ge3-(1+1+3)+(6+3)=7>b(T)\),
giving nonzero first homotopy by the same argument.
\end{proof}

The action truncates \(R_{\rm glob}\). These bounds depend on
the derived local conditions. Effective homology, concentrated
in degree one, cannot detect these classes by raising degree.

\subsection{Fixing the determinant before gluing}\label{sec:beforegluing}

Complex conjugation \(c\) and the central matrix \(-I\) give
different groups of order two. The central shift disappears
on the effective modular curve. We first isolate the real factor on the Galois side.
At the end we detect its first homotopy group by imposing
the plus sign a second time on the plus lattice. This
last construction tests degree one only.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:realderived}
\begin{proof}[\textbf{\ref{th:realderived}\quad The real contribution}]
Work over \(W=W(k)\) with the pointed functors and derived
completed products of Theorem~\ref{th:detbar}. Use all primes dividing \(N\) in
the tame condition, with their quotient signs variable. Let
\(D\) denote the discrete framed ring at two. We use only the
local calculation in the proof of \ref{th:threeclasses}: \(D\)
is Cohen--Macaulay, finite free over a power series ring in
four variables over \(W\). We do not assume its global rank test.

\emph{The real local ring.}
Write \(C_\infty=\langle c\rangle\) and let \(Y\) represent
pointed characters of \(C_\infty\) lifting the trivial one.
Set
\[
 Z=W\otimes^{\mathbf L}_Y W,\qquad
 Z_0=W\otimes^{\mathbf L}_{W[C_\infty]} W .
\]
Both augmentations use the trivial character. The unrestricted
framed real ring is smooth of relative dimension two, even
as a derived ring. Indeed a lift \(C\) of the transvection with
\(C^2=1\) is determined by the two entries of \(Cv\), for a
fixed \(v\) with \((Cv,v)\) a basis. In that basis \(C\)
interchanges the vectors. On the full adjoint all positive
group cohomology vanishes by regularity, so the classical
parametrisation gives a tangent equivalence. The determinant
ratio is identically one on this discrete ring. Its derived
fibre is therefore the two-variable smooth ring times \(Z\).
In particular real restriction gives a map \(Z\to R_*\).
Since \(\pi_0Y=W[C_\infty]\), we have \(\pi_0Z=W\) and a
comparison \(Z\to Z_0\).

\emph{The relative tangent calculation.}
Work relative to \(D\widehat\otimes_W^{\mathbf L} Z\).
Fixing the \(Z\)-coordinate replaces the real framed determinant
fibre by its smooth part as an input to the pullback. The
dyadic input is now fixed too. With \(s\) tame primes and
\(M=\operatorname{ad}^0\bar\rho\), the map whose fibre gives
this tangent has the following values of \(d=\dim t^0-\dim t^1\):
\[
\begin{array}{c|rrr}
 &\text{global slice}&\text{tame conditions}&\text{smooth real input}\\ \hline
 \text{source}&1&3s&2\\[1mm]
 &\text{full at two}&\text{full at tame primes}&\text{full real fibre}\\ \hline
 \text{target}&6&3s&1
\end{array}
\]
Here the full targets retain fixed determinant. Indeed the real invariants
of \(M\) have dimension two and \(H^i(C_\infty,M)\) has
dimension one for \(i>0\). The framed real tangent has dimension
two. The remaining counts are those of Theorem~\ref{th:detbar}, using the
Euler characteristics with \(M\) and subtracting the three
global framing directions. More explicitly the framed global
value is \(3-(2-3)=4\) before slicing. Each tame input has
four variables and one relation. In tangent degrees at least two
restriction is an isomorphism: only group cohomology at infinity
remains \cite[I, Theorems 4.10 and 5.1]{I.2-MilneADT}. The tame
hypersurfaces have no tangent in those degrees.

\emph{Why restriction is onto in tangent degree one.}
By Poitou--Tate \cite[I, Theorem 4.10]{I.2-MilneADT}, the dual of
the cokernel of global restriction in group degree two,
including the real place, is
\[
 H^0(\Q,M^\vee(1))=(\operatorname{End}(k^2)/kI)^{G_\Q}.
\]
Here we use the trace pairing and the trivial residual cyclotomic
character. For such a class represented by \(A\), write
\(gAg^{-1}-A=d_g I\), using the residual action. The additive
character \(d\) detects the class by absolute irreducibility.
If it vanishes on all tame inertia, it is unramified at every
finite prime, since the residual action at two is trivial.
There is no nontrivial such character of \(\Q\), by the
discriminant bound. Thus it suffices to obtain the functionals
\(d_{\tau_p}\) from the tame conditions.

At \(p\mid N\) use the basis of \xref{I.1}{lem:tamemark} in which
\(\tau_p=1+E\), \(E=e_{12}\). The class of \(A\) pairs
with \(E\) by \(\Tr(AE)=A_{21}=d_{\tau_p}\).
Over \(k[t]/t^2\) take the tame lift with \(U_p=1+t\), fixed
inertia and fixed upper Frobenius entry. Lift its matrices
to \(k[t]/t^3\) with Frobenius diagonal \(U_p^{-1},U_p\).
For \(F\) this Frobenius, the relation error is
\[
 F(1+E)F^{-1}(1+E)^{-p}=1+t^2E .
\]
Indeed conjugation multiplies \(E\) by
\((1+t)^{-2}=1+t^2\) in this ring, and \((1+E)^p=1+E\).
This computes the image of the obstruction \(U_p^2-1\) of the
tame hypersurface in unrestricted fixed-determinant \(H^2\),
by naturality for the indicated small extension. More explicitly,
push the square-zero kernel out by the invariant functional
\(\Tr(A\,\cdot)\). It becomes central. Changing either lift
changes the evaluated error by zero, since the exponent sums
are \(0,1-p\). A split extension has zero error. Thus if
\(d_{\tau_p}\ne0\) the pushed-out class is nonzero in
\(H^2(\Q_p,k)\), hence detected by the local invariant.
The calculation uses the tame quotient, since wild inertia
has odd order on every finite quotient and is killed here.
Consequently no nonzero dual class annihilates all tame images.
This is where allowing the signs to vary is essential.

\emph{Cutting by a regular sequence.}
The relative tangent is now concentrated in degrees zero and
one, of dimensions \(g,g+4\), by the table. Adjoin \(g\)
variables to \(D\) to give \(B=D[[x_1,\ldots,x_g]]\), mapping
them to lifts of a basis of the relative cotangent space.
Then \(B\widehat\otimes_W^{\mathbf L} Z\to R_*\) is surjective
on \(\pi_0\) by complete Nakayama. Its relative tangent has
just \(g+4\) dimensions in degree one.

We detail the passage from this count to an equivalence.
By relative Hurewicz and the cell construction
\cite[Definition 3.7, Proposition 4.3(ii), \S4.2]{I.2-GalVen},
choose relative paths dual to a basis of that tangent.
Each gives an equation in the source together with a nullhomotopy
in \(R_*\). Attaching the corresponding one-cells gives a map to
\(R_*\) inducing an isomorphism on relative tangents, hence
an equivalence by the tangent test. The attaching elements may
all be taken in \(B\): the source has \(\pi_0=B\), so use paths
to these representatives and concatenate with the chosen
nullhomotopies. Thus the result is the derived zero locus over
\(B\) of \(g+4\) elements, tensored with \(Z\).

Those elements together with two form a system of parameters
of \(B\), by finiteness of \(T/2T\). They are a regular sequence.
The zero locus over \(B\) is therefore discrete by the Koszul
resolution, with ring \(T\) finite free over \(W\). Equivalently
one can compare the derived cut with the discrete quotient on
relative cotangents, using the regular conormal basis and
the continuity in Theorem~\ref{th:detbar}. We have proved, over \(Z\),
\[
             R_*\simeq T\widehat\otimes_W^{\mathbf L} Z .
\]
The splitting uses choices. After replacing the real fibre by
its truncation we base change by \(Z\to W\), leaving \(T\).

\emph{The first homotopy group.}
The map \(Z\to Z_0\) induces an isomorphism on tangents
in degrees one and two. Indeed these are the tangents in
degrees zero and one of \(Y\) and its truncation, by looping.
For \(Y\) both dimensions are one by cyclic cohomology.
For its truncation they are one by the equation \(u^2+2u=0\),
and truncation induces an injection in degree one
\cite[(7.11)]{I.2-GalVen}. Both loop tangents start in degree one.
It follows that the relative tangent vanishes through degree
three: in degree three use also \(t^3Z_0=0\) since
\(W[C_\infty]\) is a hypersurface. The same relative tangent
calculation holds after tensoring with \(T\), by base change.
As the map is an isomorphism on \(\pi_0\), relative Hurewicz
applied successively in degrees one to three gives isomorphisms
on \(\pi_1,\pi_2\).
Here continuous residue-field duals detect vanishing of the
profinite relative modules: a nonzero finite quotient has a
simple quotient. The ordinary bar for \(Z_0\), computed
modulo successive powers of two as in Theorem~\ref{th:detbar}, gives
\(\pi_2 R_*=0\) since \(H_2(C_\infty,W)=0\), and
\[
 T\otimes_W\pi_1 Z\xrightarrow{\ \sim\ }\pi_1 R_*
     \simeq T\otimes_W H_1(C_\infty,W)=T/2T .
\]
The first arrow is multiplication after real restriction,
independent of the choice of splitting. The comparison with
\(Z_0\) is limited: the tangent of \(Z\) continues in every
positive degree, that of \(Z_0\) stops at two.

\emph{Restoring the finite Frobenius choices in Theorem~\ref{th:detbar}.}
There \(U=W[[s_2,s_N]]\) represents the two unramified
characters, with \(s_v\) the Frobenius value minus one. Put
\(L=W\otimes_U^{\mathbf L}W\). The determinant map
\(\mathcal X\to R_{\rm loc}\) factors through
\(\mathcal X_*=\mathcal X\otimes_U^{\mathbf L}W\) by the
constant local determinants. Associativity gives
\[
 R_{\rm glob}\simeq R_{\rm loc}\otimes_{\mathcal X_*}^{\mathbf L} L,
 \qquad R_*\simeq R_{\rm glob}\otimes_L^{\mathbf L}W ,
\]
since \(\mathcal X_*\otimes_{\mathcal X}^{\mathbf L}W=L\).
The second map preserves the dyadic input and the real
determinant path. Indeed the compatible global trivialisation
restricts to that very path at infinity. Thus the tangent of
\(R_{\rm glob}\) relative to \(D\otimes Z\otimes L\) is the
one just calculated for \(R_*\) relative to \(D\otimes Z\),
by base change. Since \(\pi_0 L=W\), the same cell argument
gives \(R_{\rm glob}\simeq T\otimes Z\otimes L\) over
\(Z\otimes L\). All products here are derived and completed.
The Koszul complex for \(s_2,s_N\) gives two free generators
in degree one. Theorem~\ref{th:detbar} adds one further \(T/2T\) for \(R_{\rm loc}\).

\emph{An automorphic complex.}
Assume the classical comparison with the full Hecke order.
Take \(H=H_1(X_0(N)(\mathbb C),W)_{\mathfrak m}\) and
let \(c\) act by complex conjugation. The order generated
on \(H\) by \(T,c\) is \(E=T[C_\infty]\). Indeed absolute
residual irreducibility gives four residual matrices spanning
the full matrix algebra. As in the proof of Theorem C, trace
descent (Lemma~\xref{I.1}{lem:fourmat}) lifts the multiplication
rules to \(T\). They hold on the rational Tate space and hence
on its lattice. The four matrices span \(M_2(T)\) by Nakayama.
The two diagonal matrix units split off two isomorphic summands,
identified by the off-diagonal units. Comparison gives the same
decomposition on \(H\).
In a suitable basis \(c\) interchanges the copies, since
it does so residually and \(c^2=1\). The module is faithful
over \(T\), also modulo two. Indeed, as in Section~\ref{sec:saturation},
an integral operator killing the full two-torsion factors through
multiplication by two. Since \(N\) is odd, saturation
\cite[Proposition 5.10]{I.2-ARSsat} makes it divisible by two in the
Hecke order itself. This injection modulo two persists under flat
scalar extension and projection to our factor.
Thus \(H^+=\ker(c-1)\) is a copy of this module
and \(H^+/2H^+\) is faithful over \(T/2T\).

Impose the plus sign again on this lattice. The algebra and
module of the resulting derived intersection are
\[
 T\otimes_E^{\mathbf L}T\simeq T\otimes_W^{\mathbf L}Z_0,
 \qquad \mathcal C^+=T\otimes_E^{\mathbf L}H^+ .
\]
The splitting and \(Z\to Z_0\) give an action through this
algebra. Explicitly the normalised group bar for \(\mathcal C^+\)
has a copy of \(H^+\) in each degree, with differential zero
in odd degrees and two in positive even degrees. Shuffle with
the one-chain \([c]\) sends a vector to the same vector one
degree higher in even degrees and to zero in odd degrees,
since the insertion signs alternate. Hence \(a\bmod2T\)
acts from degree zero to one by \(v\mapsto av\bmod2H^+\).
This detects the whole module. A single sign cut on the
original \(H\) has no higher Tor, since \(H\) is induced
from the trivial subgroup. The second cut is part of the
construction.
\end{proof}

At an eigenpoint \(\lambda:T\to\cO\) of ramification index
\(e\) the length of \(\pi_1R_*\otimes_{T,\lambda}\cO\) is \(e\).
Thus its normalised length is always one, even when the Wiles
defect varies. The operation uses the real involution on an
already signed lattice. A comparison on a complex without this
second sign condition, or with a global action of derived Hecke
correspondences in all degrees, does not follow.

\paragraph{Four named operations at \(431\).}
Work over \(\F_2\). Follow the operators
\(1,\ a=T_2-1,\ b=T_3-1,\ d=T_{13}\) by the shift just constructed.
They give a basis of the image of first homotopy. The ranks
on the four-dimensional plus space are
\[
\begin{array}{c|rrrrrrrr}
       &1&a&b&a+b&d&a+d&b+d&a+b+d\\ \hline
 \text{rank}&4&2&2&2&2&1&1&1 .
\end{array}
\]
Here is a short check independent of the higher tangent calculation.
As in Appendix~\xref{I.1}{par:manincert} take the full integral relative symbols, with
path evaluations of rank \(73\) modulo two. Take
\(K=\ker(T_5-1)^8\) on their reduction. The boundary has \(T_5=6\)
and the cubic is inert at five. The computed dimension eight
therefore exhausts the desired block by Theorem~\xref{I.1}{th:primenormal} and rational
multiplicity two. The image of \(1+c\) on \(K\) has dimension
four. It computes the reduction of the plus lattice because
\(c\) exchanges the two copies. Passing to the dual gives the
same ranks and relations: for an exchanged pair the norm
identifies coinvariants with invariants. On a basis matrix \(J\)
of this image the four matrices \(J,aJ,bJ,dJ\) are independent
as vectors. All products of two of \(a,b,d\) kill \(J\).
The script \texttt{check\_real\_sign\_431.py} checks these
statements and the seven ranks by binary elimination.

\setcounter{section}{9}
\section{Minimal lifting at two}\label{sup:minimal}\label{group:p10}
Let \(N>4\) be odd and squarefree. Take an absolutely irreducible
\(\bar\rho:G_\Q\to{\rm SL}_2(k)\) of conductor \(N\) away from
two, with \(k\) its finite trace field of characteristic two,
trivial at two and with transvection inertia at every \(p\mid N\).
Assume it occurs in the ordinary weight-two space of trivial
character at level \(N\). Over \(W=W(k)\) take the full marked
problem of Section~\xref{I.1}{sec:deform}, with determinant cyclotomic,
ramification confined to \(2N\infty\), inertia trace two at the
level, finite flatness and both ordinary identities with variable
unit at two. Put \(A=\mathcal T/2\).

\begin{theorem}[Three socle classes without patching]\label{th:threeclasses}
The framed dyadic ring is given by the \(2\times2\) minors of
\([H\ J]\), where \(H=\rho(\tau)-I,\ J=\rho(F)-\alpha I\),
with traces \(-2,\alpha^{-1}-\alpha\) and reciprocity arguments
\(-1,2\), respectively. It is finite free of rank four over a
power series ring in four variables over \(W\).

Choose a frame on the universal strict lift. Adjoin enough power series variables to the framed dyadic ring
modulo two to obtain a surjection
\(C\twoheadrightarrow\mathcal R/2\twoheadrightarrow A\). Put
\(d=\dim C\). Take \(d\) elements \(f_i\) of the first kernel.
The Koszul complex on \(f\), augmented to \(k\), gives a map
\[
  \operatorname{Ext}^d_C(k,C)\longrightarrow C/(f)
                      \longrightarrow A .
\]
If its rank is three then \(\mathcal R\simeq\mathcal T\),
\(A\) has type three and the number of minimal defining relations
of \(A\) is \(e(A)+3\). For \(\mathfrak m_A^n=0\) it suffices to
know the \(f_i\) modulo \(\mathfrak m_C^{n+1}\).
\end{theorem}

\begin{theorem}[Minimal comparison for nonsolvable image]\label{th:minimalns}
With the same local conditions, suppose the residual image is
nonsolvable, for instance \(A_5\). Then
\[
       \mathcal R\xrightarrow{\sim}\mathcal T,\qquad
       \dim_k\soc A=3,\qquad
          \#\text{ minimal relations of } A=e(A)+3 .
\]
There is no bound required on the tangent dimension. The proof
uses finiteness of Khare--Wintenberger, modularity of Tung and
adjoint Selmer vanishing of Newton--Thorne, all with patching
in their proofs. For \(N=p\equiv3\bmod4\) the multiplicity is two.
In the notation of \ref{th:a5prime} and \ref{prop:a5detect},
\(b=a,\ e(A)=a+4,\ e(A/uA)=a+3\). Thus in that family
unbounded embedding dimension is equivalent to unbounded
relative class rank.
\end{theorem}

\paragraph{Two routes to equality.}
At \(431\), coefficient duality detects all three classes in degree
one. In \ref{th:minimalns} duality counts relations and finiteness
makes them parameters. The seventeen systems of Corollary~\ref{cor:seventeen}
have four generators, seven minimal relations and multiplicity two.
For dihedral image the unrestricted count allows one extra relation.
Varying the signs removes it also for scalar complex conjugation,
by Theorem~\xref{I.1}{th:signbalance}.
Finiteness is still needed.

\paragraph{Modularity lifting.}
Under either theorem, a lift to the integers of a finite extension
of \(\Q_2\) satisfying the conditions compatibly on all finite
reductions gives a point of the full order after coefficient
extension. Its traces identify it with a weight-two newform of
level \(N\), trivial character and prescribed ordinary root.
The integral comparison also treats lifts to rings with nilpotents.

\subsection*{Proofs}

The two theorems use the same local calculation. In the first,
three classes certify integral equality even when the image is
dihedral. In the second, a relation count and a finiteness theorem
supply the entire special fibre without any Hecke calculation.
Keeping the unit is important. Over a field of characteristic zero
one can divide by two to recover it. Over the residue field one
can change it without changing the representation.

Snowden \cite[\S\S3--5, especially Proposition 5.1.1]{I.2-SnowMin}
uses an extra Frobenius root and passes from local Cohen--Macaulay
rings to integral comparisons. His matrix calculation in \S3
assumes characteristic different from two. We compute the marked
finite flat ring directly and include the real place in the count.
For the passage through the generic fibre compare Allen
\cite[\S4.6]{I.2-AllenWatkins}, whose integral theorem has different
dyadic hypotheses.

\subsection{The four local basis elements}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:threeclasses}
\begin{proof}[\textbf{\ref{th:threeclasses}\quad Three socle classes without patching}]
Take \(\tau\) in inertia over \(-1\) and \(F\) an arithmetic
Frobenius over \(2\). Thus \(\chi(\tau)=-1,\ \chi(F)=1\).
First treat the dyadic problem in a fixed basis. It is
represented by the local version of the intersection of ideals
in Section~\xref{I.1}{sec:deform}, starting from the framed ring with
one extra variable \(t=\alpha-1\). Write \(D\) for the quotient
of the formal power series ring over \(W\) in \(t\) and six
entries of two matrices by the minors in the statement. In each
matrix use the prescribed trace to eliminate entry \(22\).

There is a surjection from \(D\) to the framed ring. Indeed
\(\det H=\det J=0\) and the ordered equation
\((H+2I)J=0\) says \(\operatorname{adj}(H)J=0\), giving the
four mixed minors. For generation, a framed tangent at two is
an additive matrix character with trace zero and a change of
unit. By the finite flat test (Lemma~\xref{I.1}{lem:flattest}) each
binary coordinate is a unit character. The classes of \(-1,5\)
are distinguished by evaluation on \(\tau,F\), so the entries
and \(t\) detect every tangent. Complete Nakayama gives the
surjection.

\emph{The size and integrity of the matrix ring.}
Use the four parameters
\[
               t,\quad H_{12},\quad J_{21},\quad H_{21}-J_{12}.
\]
After killing them and two, the matrices become
\[
 \begin{pmatrix}a&0\\c&a\end{pmatrix},\qquad
 \begin{pmatrix}b&c\\0&b\end{pmatrix}.
\]
Their minors generate \((a,b,c)^2\). Thus \(1,H_{11},H_{21},J_{11}\)
span \(D\) over the indicated four-variable ring. We verify
independence and at the same time prove that \(D\) is a domain.

In \(W[[t,u,v,s]]\) conjugate
\[
 \begin{pmatrix}-2&u\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}\alpha^{-1}-\alpha&v\\0&0\end{pmatrix}
 \quad\text{by}\quad
 \begin{pmatrix}1&0\\s&1\end{pmatrix}
\]
with this last matrix on the left. The common image line
gives a map out of \(D\). Reduce modulo two and take initial
forms in \(t,u,v\), keeping \(s\) in the coefficients. The
four parameters have initial forms \(t,u,v s^2,u s^2+v\).
The proposed basis has initial forms \(1,us,us^2,vs\).
Put \(w=u s^2+v,\ y=v s^2\). Over \(k(t,u,w)\), \(s\)
is transcendental and \(y=u s^4+w s^2\) has degree four in
\(s\). Hence the parameters are independent and
\[
             [k(t,u,w,s):k(t,u,w,y)]=4 .
\]
Indeed the powers \(1,s,s^2,s^3\) are independent by degrees
modulo four after clearing denominators in \(y\). Since
\(vs=ws+us^3\), the four initial basis elements are independent
over the smaller field. Taking the least total order in any
putative relation, counting the last three basis vectors with
order one, proves injectivity on their span modulo two.
Cancelling common powers of two in the target proves it
integrally. This gives both assertions and shows that \(D\)
is Cohen--Macaulay of type three.

\emph{Why no other dyadic equation is missing.}
Forget the mark on the framed ring. The kernel from the
unrestricted fixed-determinant framed ring vanishes on all
crystalline points of weights \(0,1\) with determinant \(\chi\).
In fact Khare--Wintenberger \cite[Lemma 3.5, \S3.2.2 and
Proposition 3.6]{I.2-KhWII} give the ordinary form in this
residually trivial case. The unramified quotient supplies the
unit and both identities. Every stable lattice is Barsotti--Tate
by \cite[Theorem 2.2.1]{I.2-Liu5}, so all its finite reductions
qualify. The closure of these points in the unmarked space has
relative dimension four by the same Proposition 3.6. The marked
ring is finite over the image of the unmarked ring since
\(\alpha^2-\Tr\rho(F)\alpha+1=0\). Thus it has dimension at
least five. The domain \(D\) has dimension five, so its
surjection is an isomorphism. The same dimension argument
shows that the marked crystalline points are dense: take
the quotient by their common kernel. Its unmarked image is
exactly the crystalline closure. In particular \(D\) is finite
over that closure and agrees with it after inverting two, since
\[
            2\alpha=\Tr((\rho(\tau)+I)\rho(F)).
\]
The dimension argument uses the domain property of \(D\).
A nonzero ideal in \(D\) would lower the dimension, so the
surjection has zero kernel even before reduction. In particular
the presentation covers Artinian lifts with nilpotents.

\emph{The other local factors.}
At \(p\mid N\) put \(P=\rho(\tau_p)-I\). By the
tame mark calculation (Lemma~\xref{I.1}{lem:tamemark}), for fixed \(y\)
with \((Py,y)\) a basis, choose the two entries of \(Py\),
the upper Frobenius entry in this basis, and \(U_p\) with
\(U_p^2=1\). Indeed \(P^2=0\) fixes \(P\) in the basis, and
Frobenius has diagonal \(pU_p,U_p\). These choices also suffice
by the tame relation. Thus the framed ring is a power series
ring in three variables over \(W[C_2]\).

At infinity \(c^2=1,\det\rho(c)=-1\) are equivalent to trace
zero and determinant \(-1\), by Cayley--Hamilton. At a
transvection one off-diagonal entry is a unit and this gives a
smooth ring in two variables. At the identity the ring is
\(W[[a,b,c']]/(a^2+2a+bc')\), with \(1+a\) the first diagonal
entry. These factors are flat complete intersections. In both
cases the relative dimension is two.

Let \(S\) consist of \(2,\infty\) and the primes of \(N\).
The completed local product over \(W\) has relative dimension
\(3|S|\). It is Cohen--Macaulay of type three. Indeed it is
finite free over the product of the parameter rings, and
reduction by two and the parameters tensors the four-dimensional
algebra above with algebras of type one. For the real scalar
case use \(b,c'\) as parameters. Adding formal variables does
not change the type.

\emph{The two surjections.}
Use one global frame. Impose the local conditions by base change, including the unit
at two. The constrained ring
is the completed tensor product of the unrestricted global
ring with the product of the conditions over the unrestricted
local base. All local frames are obtained by restricting the
same representation. Choose three matrix entries transverse to
conjugation and fix them at lifts of their residual values.
They exist by the scalar centraliser. At each small extension
the three independent coboundary coordinates give a unique
adjustment modulo scalar conjugation. This identifies the
slice with the strict deformation functor. Thus adding generators
to the local base and taking a quotient gives \(\mathcal R\).

The map to the full Hecke order follows as in the construction
of Theorem~\xref{I.1}{th:comparison}. Conductor \(N\) forces newness
at each level prime. Absolute irreducibility gives the integral
matrix representation over the trace ring. The tame operators
are recovered there. On ordinary eigenlines the unit is the
unramified quotient value, and \(T_2=\alpha+2/\alpha\).
The identities pass to the torsion-free order. Its rank-two
lattice over the order, regarded over \(\Z_2\), has crystalline
rational representation of weights \(0,1\), so \cite[Theorem
2.2.1]{I.2-Liu5} gives finite flatness on finite quotients.
This gives the second surjection including the mark.
For a larger finite residue field the same slice gives
unramified base change. Indeed a normalised lift over an
Artin ring with enlarged residue is defined over the subring
generated by its entries and mark over \(W\), with residue
\(k\). Flatness descends by submodule closure and ascends
by taking a quotient of a finite direct sum. The localised
Hecke order extends by scalars at the chosen embedding.

\emph{Testing three classes.}
For \(C\) keep only the dyadic factor modulo two and adjoin
variables surjecting onto the remaining generators. Choose any
representative of the universal strict class for the frame.
The tame and real equations can be included among the relations. It is Cohen--Macaulay of dimension \(d\) and
type three. Write \(I=\ker(C\to A)\). Lift the augmentation of
the Koszul complex \(K(f)\) to a free resolution of \(k\)
over \(C\) and dualise into \(C\). In degree \(d\) this gives
the stated map, independent of the lift up to homotopy. Its
image in \(A\) lies in the socle since the source is killed
by the maximal ideal.

If \(f\) is a system of parameters it is a regular sequence.
In this case the first arrow identifies the source with the
socle of \(C/(f)\). Indeed the dual Koszul complex has single
cohomology \(C/(f)\) in degree \(d\). By derived adjunction
\(\operatorname{Ext}^d_C(k,C)=\operatorname{Hom}_{C/(f)}(k,C/(f))\),
with the arrow induced by \(C/(f)\to k\). Every nonzero ideal
of this Artin ring meets the socle. Thus rank three forces
\(I=(f)\), proving the comparison by the
integral comparison lemma (Lemma~\xref{I.1}{lem:integral}).

Here is why one need not even check that \(f\) is a system
of parameters. Let the tuple \(x\) generate \(\mathfrak m_C\). Changing
the tuple to \(f+Mx\), with entries of \(M\) in \(I\), gives
the same map into \(A\). Compare both Koszul complexes to
\(K(f,x)\) by the inclusions on degree-one generators with
coefficient matrices \((1,0)\) and \((1,M)\) in row notation.
Both compositions with a single lift to the free resolution
compute the required map. After dualising and reducing to \(A\)
the maps agree. This also proves the precision assertion since
\(\mathfrak m_C^n\subset I\). In particular one may compute
relations in \((\mathcal R/2)/\mathfrak m^{n+1}\) and use
any representatives in \(C\): each differs from a genuine
relation by an element of \(\mathfrak m_C^{n+1}\).

Perturb the \(f_i\) successively in \(\mathfrak m_C^{n+1}\)
to parameters \(g_i\). At each step avoid the nonmaximal
minimal primes of the preceding cut. For a prime containing
\(f_i\) choose a term outside that prime, in all the others
and in \(\mathfrak m_C^{n+1}\). Such a term exists by
incomparability. Adding the sum of these terms avoids every
prime, also over a finite field. Rank three now gives
\(I=(g)\). Since \(g-f\) has entries in \(\mathfrak m_C I\),
Nakayama gives \(I=(f)\) as well. Conversely
if \(I=(f)\) the map has rank three.

\emph{Counting minimal relations.}
Write \(C=P/J_0\) with \(P\) a power series ring in \(d+3\)
variables. The six minors minimally generate \(J_0\):
the linear cut used above takes them to a basis of the six
quadrics in three variables. Lift \(f\) to \(P\). Since the
tuple is regular modulo \(J_0\), its Koszul syzygies give
\((f)\cap J_0=(f)J_0\): subtract lifts of the Koszul
syzygies from the coefficients of a combination in \(J_0\).
Thus the six generators remain minimal upon adjoining the
\(d\) relations, which are minimal modulo \(J_0\). Eliminating
each independent linear part removes one variable and one
relation, leaving an excess of three.
\end{proof}

\paragraph{The test at \(431\).}
Use only \(C=D/2\). The three independent dyadic linear
coordinates \(h,b,x\) of Theorem~\xref{I.1}{th:elementary} span
the cotangent space of \(\mathcal R/2\): the unit rows
bound its dimension by three including the mark, while the
automorphic lower bound forces the length-four quotient with
radical square zero. More explicitly the six initial
quadrics there span all quadrics in the three coordinates,
and the off-diagonal readings and scalar entries
of \(H,J\) together detect them. Thus \(C\) surjects.
Take four elements of its kernel lifting a basis of the
linear relations on the seven entries including the mark.
After this cut the six minors still kill all quadrics in the
associated graded ring. Hence the cut is a parameter quotient
of length four. Its three socle classes map to the span of
\(h,b,x\) on forms. This uses precisely the row and lower
bound calculations of the elementary case.
More generally coefficient duality lets one test the three
classes against three forms irrespective of the block length.
Using relations known only on forms would give no upper bound.

\subsection{Removing the tangent bound for nonsolvable images}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:minimalns}
\begin{proof}[\textbf{\ref{th:minimalns}\quad Minimal comparison for nonsolvable image}]
The first step counts equations. The second proves that they
cut in the expected dimension. Only then can we recover the
integral ring from its generic fibre.

\emph{Relative equations.}
Put \(M=\operatorname{ad}^0\bar\rho\),
\(\eta=\dim_k H^0(\Q,M^\vee(1))\).
Use one global frame and put \(S=\{2,\infty\}\cup\{p:p\mid N\}\).
Over the unrestricted fixed-determinant framed local base
the unrestricted global framed ring has a presentation with
\(g\) variables and \(r\) relations satisfying
\[
                        g-r\ \ge\ 3(1-|S|)-\eta .
\]
We give the count to highlight the possible extra equation.
Compare \cite[\S4.2, Lemma 4.6]{I.2-KhWII} with independent frames.
Take \(g\) to be the kernel dimension on restricting global
\(Z^1(M)\) to the sum of the local \(Z^1(M)\). The relation
number is bounded by the cokernel dimension on these cocycles
plus the kernel dimension on restriction in \(H^2(M)\).
Indeed, in a small extension with prescribed local lifts,
lift the global matrices with their determinant, possible by
smoothness of determinant. The multiplication errors give the
second-cohomology obstruction, locally zero. After correcting
it the discrepancies with the local lifts are cocycles, taken
modulo restrictions of global cocycles. These two linear tests
bound the number of relations. Explicitly, in a minimal relative
presentation with kernel \(L\) and ambient maximal ideal
\(\mathfrak n\), apply them to the extension with kernel
\(L/\mathfrak n L\), cutting also by a sufficiently high power
of \(\mathfrak n\) so the kernel is unchanged by Artin--Rees.
First take the kernel of the first test on one-dimensional
pushouts, then apply the second there. No nonzero functional
passes both: changing lifted variables by the small kernel
cannot alter any relation, by relative minimality.

By Poitou--Tate, restriction in \(H^2\) has cokernel dimension
at most \(\eta\). For \(h^i=\dim H^i(M)\) use
\(\dim Z^1=3-h^0+h^1\). The truncated Euler characteristics
\(h^0-h^1+h^2\) globally and locally sum as follows
\cite[I, Theorems 2.8, 4.10 and 5.1]{I.2-MilneADT}:
\[
 \chi_{\Q,S}=h^0_\infty-3,\qquad
 \chi_2=-3,\qquad \chi_p=0\ (p\mid N),\qquad
 \chi_\infty=h^0_\infty .
\]
For the last equality use periodicity in positive degrees
at the real place. Subtraction gives the bound.

Here \(M^\vee(1)\) is the space of all matrices modulo scalars.
An invariant class is represented by a matrix whose conjugates
differ from it by an additive scalar character. By
\cite[Lemma 4.3(2)]{I.2-KhWII} this space of invariants is zero
for nonsolvable image. Indeed the projective image is
\({\rm SL}_2(\F_{2^j})\), \(j>1\), which is perfect, so the
character vanishes and the matrix is scalar.
Base change to the local rings of \ref{th:threeclasses} keeps
the same equations. Fixing the frame adds three. We have
at most \(g+3|S|=d\) equations over a Cohen--Macaulay base
of relative dimension \(d\) and type three.

\emph{Finiteness and torsion.}
Khare--Wintenberger \cite[Theorem 10.1]{I.2-KhWII} applies to the
unmarked local closures with signs fixed. The residual image
is nonsolvable, the determinant is cyclotomic, and the trivial
restriction at two has weight two. Use their crystalline ring
of Proposition 3.6 at two, the odd ring at infinity and
\S3.3.4 with unramified character of value \(+1\) at each
level prime. The latter is exactly the \(U_p=1\) ring:
transvection inertia gives the basis above, and all such lifts
have the indicated triangular form. Conversely that triangular
form has inertia trace two and the prescribed quotient, and
the explicit fixed-sign ring is smooth, so its points are dense.
The real ring likewise gives the odd closure. In the scalar
case its displayed equation gives a flat ring with smooth
generic fibre. Thus no reduction of a global deformation ring
has been inserted.

The dyadic ring is finite over its unmarked closure by
\ref{th:threeclasses}. Adjoining its generator is finite also
globally: with a fixed global frame on the slice this is just
base change by the finite local algebra. Equivalently, the
underlying unmarked representation factors through the
unmarked problem, and only the integral element \(\alpha\)
remains to be adjoined. Hence \(\mathcal R/(U_p-1:p\mid N)\)
is finite over \(W\). In \(\mathcal R/2\) let \(I\) be the ideal of the removed
shifts. Each squares to zero, so \(I^{1+\omega(N)}=0\).
Each successive quotient is a finite module over the finite
fixed-sign fibre. This gives finiteness of the whole special
fibre, hence of \(\mathcal R\) by completeness.

Put the tame and real factors in power series coordinates
over the dyadic ring. Each tame factor adds four variables
and one equation. The real factor adds two variables, or
three and one equation. Thus each additional hypersurface
increases the ambient relative dimension and the equation
count by one. Redefine \(d\) to be this ambient relative
dimension. The equations together with two now cut out a zero-dimensional
quotient of a local ring of dimension \(d+1\). There must be
exactly \(d\) equations, and together with two they are a
regular sequence. In particular \(\mathcal R\) is flat over
\(W\) and its special fibre has type three. The count in
\ref{th:threeclasses} gives the excess of three relations. This also explains
why the rank test of \ref{th:threeclasses} uses precisely three
classes for a minimal relative presentation.

\emph{Generic points and tangents.}
Every geometric point in the generic fibre gives a continuous
irreducible odd representation, crystalline at two with weights
\(0,1\). Here we use the identification with the crystalline
closure after inverting two. By \cite[Theorem A]{I.2-Tung} it is
modular up to twist. As in Section~\ref{ch:12}, the twist is
de Rham by the Hom representation, the weight difference forces
weight two, and the determinant makes the twist finite order.
Absorb it in the newform. By \cite[Theorem 1]{I.2-Saito} and
\cite[Theorem 3.1(d)]{I.2-DDT} the level is prime to two and
exactly \(N\): inertia is unipotent at the level primes and
nontrivial even after reduction. The unramified quotient at two
determines the ordinary refinement (its unit value is recovered
by the trace formula above). Thus every point comes from
\(\mathcal T\).

We must exclude nilpotents at these points. Over a finite
coefficient field extension of \(\Q_2\) a dual-number tangent
gives a class in \(H^1(\Q,\operatorname{ad}\rho)\).
The class detects the tangent since the mark is recovered
and absolute irreducibility fixes the normalised frame.
At \(p\mid N\) the inertia representation is constant up to
conjugation by the basis \((Py,y)\). Hence the class is
unramified there, as it is at the other odd primes.

At two the idempotent \((I-\rho(\tau))/2\) cuts out a free
line over the dual numbers. The two orders of the identity
with one argument \(\tau\) give the action \(\chi\psi^{-1}\)
on this line and \(\psi\) on the quotient. Regarded as
representations over the coefficient field both are crystalline,
being unramified up to a Tate twist. For the Hom from the
quotient to the line the four constituents are
\(\chi\psi_0^{-2}\), where \(\psi_0\) denotes the specialised
character. We have \(\psi_0(F)^2\ne1\): otherwise
\(a_2=\pm3\), contradicting the Weil bound
\cite[Th\'eor\`eme 8.2]{I.2-DelWeil}. Thus \(H^0,H^2\) vanish
for this Hom, by local duality. Its \(H^1\) has dimension
four, as does \(H^1_f\) by the Bloch--Kato dimension formula
\cite[Corollary 3.8.4]{I.2-BKMin}, since all four weights are
cyclotomic. Every such extension is crystalline. The tangent, viewed
as a self-extension of the point, therefore satisfies the finite
condition at two. Together with unramifiedness at the odd primes
this puts its class in the global adjoint Selmer group.

The point is non-CM since its residual image is nonsolvable.
Newton--Thorne \cite[Theorem B(1)]{I.2-NTAdj} now kills the global
class. The finite generic fibre is therefore reduced at every
geometric point. The surjection to \(\mathcal T\) is an
isomorphism after inverting two and its kernel vanishes by
flatness.

For prime \(p\equiv3\bmod4\) the effective diamond group has
odd order. Thus the local full block upstairs is the
trivial-character block, and \cite[Situation 1.1(II),
Corollary 4.2]{I.2-Wmult} gives \(2M-1=3\). In
\ref{th:a5prime} the entire deformation tangent now occurs on
forms, including its fixed-sign subspace. This gives both
embedding dimensions and \(b=a\) in \ref{prop:a5detect}.
The inequalities \(a\le d\le 2a+1\) of \ref{th:a5prime},
with \(d\) now denoting half the class-rank difference, give
the assertion about growth.
\end{proof}

\paragraph{The boundary.}
For odd-order dihedral induction, in a rotation basis the
diagonal matrix unit modulo scalars is invariant. Rotations
force every invariant to be diagonal, so \(\eta=1\). The
unrestricted count allows one extra equation. Theorem~\xref{I.1}{th:signbalance} removes it for both real types.
For a real transvection see also Section~\ref{sec:beforegluing}.
Theorem 10.1 of \cite{I.2-KhWII} still requires nonsolvable image. The test in
\ref{th:threeclasses} uses neither that count nor finiteness.
The sign and chain arguments of Sections~\xref{I.1}{ch:4} and~\xref{I.1}{ch:5}
give other ways of proving integral equality in this case.
The general dihedral comparison remains open here.

\clearpage
\subsection{Three resolutions from one dyadic ring}
\Needspace{4\baselineskip}\phantomsection\label{pf:th:univbetti}
\begin{proof}[\textbf{\ref{th:univbetti}\quad Three resolutions at minimal level}]
\emph{Two parameter quotients.}
Write \(C\) for the framed dyadic ring modulo two with the
auxiliary formal variables, and put \(d=\dim C\). We compare
two quotients by regular sequences of length \(d\).
\begin{itemize}
\item For \(A\), use the global equations. In \ref{th:threeclasses}
the rank test makes them a system of parameters in the
Cohen--Macaulay ring \(C\). In \ref{th:minimalns} include the
tame and real hypersurface equations as above. Together with
two these form a regular sequence, so reducing first by two
again leaves a regular sequence in \(C\). Both comparisons
identify the quotient with the Hecke special fibre.
\item For the second quotient, kill the auxiliary variables and
\(t,H_{12},J_{21},H_{21}-J_{12}\). By the free basis in
Theorem~\ref{th:threeclasses}, \(C\) is free over the power
series ring in these parameters. The minors
then give \(E=k[a,b,c]/(a,b,c)^2\).
\end{itemize}
Consequently \(\mathcal P(A)=\mathcal P(C)=\mathcal P(E)\) by
\cite[Theorem 6.1]{I.2-AHS}. The normalisation in Section~\ref{ch:13}
uses the actual embedding dimensions, so equations with a
linear term cause no exception.
Over \(E\) the first kernel of
\(E\to k\) is \(k^3\), so \(P_k^E=1/(1-3z)\). Both endpoints
have depth zero, giving the first formula. The change of level
formula in Section~\ref{ch:13} gives it for every indicated \(R\).
Subtracting \(\binom{e}{2}\) from the quadratic coefficient
as in that section gives \(e+3\) relations.

\emph{The dual.}
The residue-field theorem alone would not compute this series.
For an Artin ring \(R\) here, duality over \(k\) identifies the
dual of \(\operatorname{Tor}_i^R(k,R^\vee)\) with
\(\operatorname{Ext}^i_R(k,R)\). For either parameter quotient
\(S=A,E\), the dual Koszul complex and adjunction give
\[
        \operatorname{Ext}^i_S(k,S)
            \simeq\operatorname{Ext}^{i+d}_C(k,C).
\]
Over \(E\) the dual needs three generators, since the socle
of \(E\) has dimension three. Its minimal cover has kernel of
dimension \(3\cdot4-4=8\), killed by the radical. This gives
\(3+8z/(1-3z)\). For a cut by an exact zero-divisor \(x\) on
a ring \(L\), the alternating resolution gives
\(\operatorname{Ext}^{>0}_L(L/xL,L)=0\) and
\((0:x)\simeq L/xL\). The same adjunction now has shift zero.
The two regular cuts comparing an old root to its base have
the same shift one. Thus every step of the change of level
argument preserves the dual series.

\emph{Cohomology.}
Write \(V=H_\varnothing/2H_\varnothing\).
Use the fixed-character passage in the proof of Theorem C
at the base level. It only uses ordinarity, absolute irreducibility,
odd squarefree level and residual unramifiedness at two. It gives
\[
                        0\to A\to V\to A^\vee\to0 .
\]
The top of \(A^\vee\) is dual to the socle of \(A\), of
dimension three. Tensoring the sequence with \(k\) gives
\[
 k\longrightarrow V/\mathfrak m_A V\longrightarrow k^3\longrightarrow0 .
\]
The middle dimension is three or four. The matrix units make
\(V\) a sum of two isomorphic \(A\)-modules, so it is four.
The modified pairing now gives residual multiplicity two.

In particular the first arrow is injective. This is the step
needed in degree one of the Tor sequence. In higher degrees
freeness of \(A\) suffices. Thus
\(\operatorname{Tor}_i^A(k,V)\simeq\operatorname{Tor}_i^A(k,A^\vee)\)
for \(i>0\), and the series for \(V\) differs from that for
\(A^\vee\) only in the constant term.
Reducing by two preserves
the Betti numbers of the integral lattice since two is regular
on the order and on the lattice. Now apply Theorem~\ref{th:cohraise}
to the mixed projections. No assertion about a further sign
quotient of the cohomology lattice is needed.
\end{proof}

\paragraph{A check in three embedding dimensions.}
In the dyadic ring modulo two set \(t=H_{21}-J_{12}=0\).
With \(x=H_{12},\ y=J_{21}\), impose \(x^i=y^j=0\). The
matrix of minors comes from
\(\left(\begin{smallmatrix}a&x&b&c\\ c&a&y&b\end{smallmatrix}\right)\).
The free basis gives length \(4ij\). These are local models.
The first five free ranks for \(k\) at \((i,j)=(1,1),(2,1),(2,2)\)
are respectively
\[
 (1,3,9,27,81),\qquad (1,4,13,40,121),\qquad (1,5,18,58,179).
\]
The dual has ranks \(3,8,24,72,216\) in all three cases.

\setcounter{section}{11}
\section{Integral cohomology and multiplicity}\label{sup:cohomology}

Two measurements of a lattice are useful here. One asks how many
generators it needs. The other asks how much of it two generators
can cover. In a transvection tower the first number stays constant.
A lower bound on the dimension missed by two generators doubles
at each step when the base multiplicity exceeds one. To make the
first number itself large we also consider an Eisenstein ideal.

\subsection{The resolution of the cohomology lattice}
Take the full operators, including \(T_2\). We can use geometric
cohomology or the Tate lattice, suppressing the twist. The Weil
pairing modified by Fricke makes the Hecke action self-adjoint
\cite[proof of Corollary 3.16]{I.2-CesManin}. In particular the
dimension of the quotient by the maximal ideal is the dimension
of the simultaneous eigenspace on two-torsion. For a residual
representation of multiplicity \(M\) in Theorem C this is \(2M\).
The boundary disappears here by absolute irreducibility, so
\(Y_0\) gives the same localised lattice.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:cohraise}
\begin{proof}[\textbf{\ref{th:cohraise}\quad Integral cohomology under transvection raises}]
\emph{The two maps on the lattice.}
Take one \(q\), keeping the other primes in the lower level.
Write \(V=H_Q\), \(b=b_q\), \(\delta=U_q^2-1\).
Let \(D\) denote the order old at \(q\), of \(\cO\)-rank \(d\).
We need exactness on \(V\) itself. Exactness on \(T\) alone
would not justify tensoring a resolution with \(V\).

We use both rank calculations from the proof of
Theorem C. Lifting inertia invariants gives
\(\dim_k(V/2V)[b]=2d\). On the submodule \(T/2T\) and on the
quotient \((T/2T)^\vee\) of \(V/2V\), multiplication by \(\delta\)
has rank \(d\) each. Since \(b\delta=0\), its rank on \(V/2V\)
is exactly \(2d\). The two ranks are therefore the rational ones.
Both integral images are saturated by Smith normal form. On
rational cohomology the images are complementary, one old and
one new. Hence
\[
             \ker b=\delta V,\qquad \ker\delta=bV .
\]
In particular the projection to the old space has kernel \(bV\)
and the projection to the new space has kernel \(\delta V\).

\emph{Identifying the old lattice.}
Put \(B_0=T_{Q\setminus\{q\}}\) for the lower full order,
\(V_0=H_{Q\setminus\{q\}}\). Multiplication by \(\delta\)
identifies \(V/bV\) with the saturated old sublattice.
The two degeneracy maps identify this sublattice with \(V_0^2\).
Indeed their sum on Jacobians is injective on the selected
two-primary torsion by the Shimura kernel calculation in the
integral new quotient lemma of Section~\ref{ch:11}. Thus the
Tate map is injective modulo two, and its rational image is the
old space. In the degeneracy basis the first vector and its \(U_q\)-translate
are the columns of
\(\left(\begin{smallmatrix}1&T_q^{(0)}\\0&-1\end{smallmatrix}\right)\).
The determinant is a unit. Thus, writing \(\iota_1\) for the first
degeneracy map, the isomorphism is
\[
 V_0\otimes_{B_0}D\xrightarrow{\ \sim\ }\delta V\simeq V/bV,
 \qquad v\otimes f(U_q)\longmapsto f(U_q)\iota_1(v).
\]
The remaining inertia ideals pull back from \(B_0\) under this
free quadratic extension, as in Theorem C. Thus each remaining
pair stays exact on the module after any old cuts. The induction
of the exact-pair lemma of Section~\ref{ch:11} applies to
modules too. In the one-pair sequence the two outer modules are
the two quotients by the partners, and exactness of a remaining
periodic complex passes from the left and middle to the right.
Hence arbitrary new cuts are allowed as well. Each quotient
embeds in its predecessor by the partner, so is torsion-free.
Its rational support identifies it with the projected lattice.

\emph{Changing the order.}
At each cut the alternating resolution of the quotient order
remains exact in positive degrees after tensoring with the current
module. Thus a minimal free resolution descends to a minimal free
resolution at every step. This proves the claimed Tor vanishing
and equality of all Betti numbers with those upstairs. To evaluate
them, choose every prime old. Iterating the old identification
gives \(H_\varnothing\otimes_B D_{\rm old}\), where the all-old
order is free local over \(B\). Minimal resolutions extend along
this map too. In particular every projection needs \(h\)
generators. It also remains self-dual over \(\cO\) as a Hecke
module. For a cut by \(x\) with partner \(y\), the dual of \(L/xL\)
is the orthogonal complement of \(xL\) in the self-dual
lattice \(L\). This is \(L[x]=yL\), and multiplication by
\(y\) has kernel \(xL\). The induced perfect pairing is
\((\bar v,\bar w)\mapsto\langle yv,w\rangle\).
Reduction gives the socle assertion.

On killing the base maximal ideal in \(D_{\rm old}\) each quadratic
becomes \((U_q-1)^2=0\), giving \(R\). Every \(b_q\) and every
\(\delta_q\) dies, so this is a common quotient for all cuts.
The same base change on the module gives \(R^h\).
The image of two vectors has dimension at most \(2\dim_k R\)
there. Equality on this quotient is attained by choosing two basis
vectors of \(R^h\) and lifting them to \(H'\).
For the submodule \(B\) generated by two reductions, write
\(K=\ker(H'/2H'\to R^h)\). Passing to \(R^h\) decreases
the cokernel dimension by exactly \(\dim_k K/(K\cap B)\).
Equality upstairs therefore requires \(K\subseteq B\) as
well as attainment on the quotient.
\end{proof}

\paragraph{The two base levels.}
At \(431\), Theorem~\xref{I.1}{th:primenormal} gives a length-four
ring with radical square zero modulo two. At \(212651\),
Theorem~\ref{th:icosa} and Corollary~\ref{cor:icosa} give this
ring over \(k\) after also killing \(u=U_p-1\).
Here \(A=B/2B\) has length eight, so \(u^2=0\) and
\(\dim_k A/uA=4\) make \(A\) free over \(k[u]/u^2\).
The same holds for the dual and hence for \(H_\varnothing/2\)
by the submodule and quotient used above. Thus reducing first
by the regular element two and then, when needed, by the
exact pair \(u,u\) preserves the module Betti numbers.
In both cases the remaining module has dimension eight and
requires four generators. The kernel of its minimal cover
has dimension \(4\cdot4-8=8\) and lies in the radical of the
cover, so is killed by the radical. Each subsequent kernel
triples in dimension. The series for the lattice is therefore
\[
                4+\frac{8z}{1-3z}.
\]
It differs from the series for the residue field in Section~\ref{ch:13}.

\paragraph{If some operators are omitted.}
For a subset \(S\subseteq Q\) take the closed \(\cO\)-subalgebra
of \(T\) generated by all prime operators except \(U_q\) for
\(q\in S\). Write \(\mathfrak n\) for its maximal ideal.
The trace \(a_q\) of a Frobenius lift at \(q\) belongs to this
subalgebra by continuity and Chebotarev at good primes.
On old translates \(a_q\) is the lower good operator, and on
new constituents it is \((q+1)U_q\) by the Steinberg condition.
Thus \(U_q^2-a_qU_q+q=0\) on the full order by torsion-freeness.
It follows that \(T/\mathfrak n T\) is a quotient of
\(k[(C_2)^S]\). The reverse map follows from \(R\) by setting
the other group generators to one. The two maps fix the
generators. Hence \(H_Q/\mathfrak n H_Q\) is free of rank \(h\)
over this group algebra, with successive radical dimensions
\(h\binom{|S|}{i}\) in degree \(i\). Restoring the omitted
operators cuts the generator count from \(h2^{|S|}\) to \(h\).

For example, at \(431\cdot7\cdot13\) these counts are sixteen,
eight and four when we keep zero, one and two of the added
operators. With both operators retained any pair misses at
least eight dimensions modulo two, even on the image new at
both primes. As a check, on the \(128\) symbols of Section~\ref{ch:11}
impose both complementary equations at each prime, the three
good shifts at \(2,3,5\) and neither added sign. The powers
of the ideal generated by the two shifted roots on this quotient
have dimensions \(16,12,4,0\), starting with power zero.

\subsection{Growth at the full Eisenstein ideal}
Here \(T\) acts on the compact curve. On the open curve we
localise the full image there at the inverse image of the same
residual system in the abstract Hecke algebra. We will not
identify these two orders.
\Needspace{4\baselineskip}\phantomsection\label{pf:th:coheis}
\begin{proof}[\textbf{\ref{th:coheis}\quad The binary Eisenstein block}]
By Ling--Oesterl\'e \cite[Theorems 1 and 6]{I.2-LingO}, the geometric
two-primary Shimura subgroup is the character dual of the two-part
of \((\Z/N)^\times\) modulo \(-1\) and all roots of
\[
                    d^2+1,\qquad d^2+d+1,\qquad (d-1)^2 .
\]
The last two polynomials contribute nothing, by odd order and
squarefreeness. Good operators act by \(\ell+1\) and \(U_p\)
by \(p\). This includes \(T_2\) among the good operators.

Start with cyclic factors of orders \(2^{a_i}\). If some prime is
\(3\bmod4\), only the diagonal minus sign must be killed. Otherwise
the roots of \(-1\) exist and differ by independent local signs.
Kill those signs first, subtracting one from every exponent. All
roots now have the same image, the diagonal element of order two.
In either case killing that diagonal subtracts one from the smallest
remaining exponent. Indeed, for generators \(e_i\) of orders
\(2^{c_i}\) in increasing order replace \(e_1\) by
\(\sum_i 2^{c_i-c_1} e_i\). The diagonal is \(2^{c_1-1}\) times
this new generator. This gives the exponents \(d_i\).

The subgroup is supported at the stated ideal. Dualising the
inclusion into \(J_0(N)[2^\infty]\) gives the claimed quotient
of \(H\) by the modified pairing. Now apply \v{C}esnavi\v{c}ius
\cite[Corollary 3.16, (3.16.1) and (3.16.4)]{I.2-CesManin}, valid
since \(2\nmid N\), to obtain the socle inequality and equality
of dimensions. In the quotient any two Hecke generators span
a subgroup of length at most \(d_t+d_{t-1}\) since all operators act by
integers. Indeed a two-generator subgroup has at most two cyclic
factors of order at least \(2^j\) and no more than the ambient
number, by inclusion on the two-torsion of the \(2^{j-1}\)-multiples.
Sum over \(j\) to get the index bound.

For the open curve the residue sequence surjects from
\(H^1(Y_0(N),\Z_2)\) onto degree-zero divisors on the cusps
up to twist. The cusps are indexed by \(\gcd(c,N)\) for a
reduced fraction \(a/c\). Good correspondences preserve each
index with degree \(\ell+1\). For \(p\mid N\) use the \(p\)
images \((a+ic)/(pc)\). If \(p\mid c\) they have the original
index. Otherwise one has the original index and \(p-1\) have
index multiplied by \(p\). Thus the action is the identity
modulo two. The transpose correspondence gives the same
conclusion by Fricke conjugation. Reduction of the residue
quotient thus supplies \(2^t-1\) generators at this one ideal.
\end{proof}

For instance \(N=17\cdot41\cdot73\cdot89\) gives at least
four generators on the compact curve and fifteen on the open
curve. The exponents are \(1,2,2,3\), so the colength is at least three.
More generally, for \(t\ge3\) primes congruent to
\(1\bmod 2^{a+2}\), \(a\ge1\), the compact lattice surjects
onto \((\Z/2^a)^t\) with scalar Hecke action. Even at fixed \(t\),
the colength of any free pair is therefore unbounded as the
primes vary. Dirichlet supplies the primes.

\paragraph{As a function of level.}
For the product \(N_t\) of the first \(t\) odd primes,
\(\log N_t\sim t\log t\) by the prime number theorem.
On the compact curve the generator count minus two and
the type minus one are both at least \(t-3\), hence at least
\((1-o(1))\log N_t/\log\log N_t\).
This order is maximal for the Shimura contribution since
\(N_t\) is the smallest odd squarefree level with \(t\) factors.
Other classes in the same eigenspace can contribute further.

\clearpage

\setcounter{section}{12}
\section{Class groups and embedding dimension}\label{sup:unified}
The class group enters through its simple quotients. The only possible
loss in passing from these quotients to unramified cocycles is an
extension class. We compute its rank using two elements of the
residual group. This differs in scope from the vanishing criterion
of Deo and Wiese \cite[Theorem 1.5]{I.2-DW}, which excludes the residue
characteristic from the allowed ramification.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:unified}
\begin{proof}[\textbf{\ref{th:unified}\quad Class group multiplicity and embedding dimension}]\leavevmode\par\nobreak
\emph{The local contribution.}
Keep all marks variable in the problem of \ref{th:threeclasses}.
Write \(s=\omega(N)\), \(S=\{2,\infty\}\cup\{p:p\mid N\}\).
For \(Z=\left(\begin{smallmatrix}a&b\\c&a\end{smallmatrix}\right)\), the column \((b,c)^t\) identifies \(V\) with the column representation
with entries squared. Thus \(V\) is absolutely simple and self-dual.
Let \(S_0\subset H^1(G_{\Q,S},V)\) impose unramifiedness at every
finite place and zero at infinity. For \(S_f\) allow Kummer classes
of units in both coordinates at two and all classes at infinity.
We claim
\[
 e(\mathcal R/2)=\dim_k S_f+s+1=\dim_k S_0+s+2+t .
\]

First count cocycles, before strict conjugacy. As in \ref{th:a5prime},
write a lift as \((1+\varepsilon Z)\bar\rho\),
\(\varepsilon^2=0\), with \(Z\) trace zero. At each level prime
normalise residual inertia to \(u(1)\), where
\(u(x)=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)\).
The inertia trace equation kills the lower entry on a generator,
exactly the coboundary condition for the projected cocycle on inertia.
The tame mark (Lemma~\xref{I.1}{lem:tamemark}) is then determined.
At two the finite flat test (Lemma~\xref{I.1}{lem:flattest}) requires unit
characters. At trivial residual restriction both factors of each ordinary product vanish modulo \(\varepsilon\), and the
ordinary trace identity has both sides zero. At infinity an
involution of determinant one in characteristic two has trace zero.

Conversely, every cocycle representing a class in \(S_f\) lifts.
The obstruction through \(\operatorname{ad}^0\bar\rho\) is scalar.
At two and at a trivial real restriction use a linear section.
For nontrivial complex conjugation \(V\) is free over \(k[C_2]\),
so lift a coboundary. At a level prime first lift and subtract a coboundary to kill inertia. The remaining Frobenius value lies on the upper line.
The tame relation at odd residue size shows that the whole decomposition group centralises \(u(1)\), hence fixes
the upper matrix unit lifting that line. This works even when
decomposition exceeds inertia. Elsewhere lift unramified classes.
Brauer injectivity \cite[VIII, Theorem 4.2]{I.2-MilneCFT} now gives
a global lift, since \(k\) is a sum of copies of \(\mu_2\).
Remove any extra odd ramification, necessarily scalar on inertia, by the quadratic characters of the
offending primes and the scalar valuation at two by that of \(2\).
Scalar changes preserve the tame trace. The remaining scalar choices have basis the characters of \(-1\)
and the \(s\) level primes. To \(\dim S_f\) add two coboundary
dimensions since \(V^G=0\), these \(s+1\) choices and one ordinary
unit. Subtract three for conjugation by all matrices modulo scalars.

For the second equality pair \(V\) by determinant followed by binary
trace. The global image \(J\) in the sum of local \(H^1\)'s is
self-annihilating \cite[I, Theorem 4.10(b)]{I.2-MilneADT}. The local
conditions satisfy \(L_0^\perp=L_f\supset L_0\). At each level
prime the unramified line is isotropic and self-annihilating
as in \ref{th:a5prime}. Indeed the fixed line gives one unramified dimension and tame inertia adds at most one by coinvariants. At two the Hilbert symbol pairs unramified
classes trivially with precisely the units. For a trivial real action \(H^1(C_2,V)=V\), while a transvection gives zero. The real group has
dimension \(2t\). Hence \(\dim L_f/L_0=2+2t\), and
\(((J\cap L_f)+L_0)/L_0\simeq S_f/S_0\) is self-annihilating
there since \((J\cap L_f)^\perp=J+L_0\). Its dimension is \(1+t\).

\clearpage
\emph{Descent from the ordinary class group.}
Set \(C=\mathrm{Cl}(\Omega)/2\) and
\(D=\operatorname{Hom}_{\F_2[G]}(C,V)\), of \(k\)-dimension \(m_V\).
This counts copies of \(V\) in the maximal semisimple quotient of
\(C\otimes k\). Restriction gives an exact sequence
\[
 0\longrightarrow H^1(G,V)\longrightarrow S_0
 \longrightarrow D\xrightarrow{\partial}H^2(G,V).
\]
Indeed ordinary class field theory identifies \(C\) with the Galois
group over \(\Omega\) of its maximal elementary abelian two-extension
unramified at finite places and split at real places. Write
\(\Gamma\) for the group over \(\Q\). A map \(\phi\in D\) extends
to a cocycle precisely when the pushout of
\(C\to\Gamma\to G\) by \(\phi\) splits. For a set-theoretic section the
image of its factor set must be the coboundary of the proposed
values on the section. This defines \(\partial\). The extended
class lies in \(S_0\) since any surviving inertia or real image
in \(G\) has order two and \(H^1(C_2,V)=0\) for that action.
Conversely \(S_0\) restricts to ordinary class maps, with kernel the inflated classes.

For odd-order dihedral induction the rotations have odd order
and \(V\) has no rotation invariants. Averaging gives
\(H^i(G,V)=0\) for \(i>0\). Thus \(e(\mathcal R/2)=m_V+s+2+t\),
also \(e(A)\) whenever the
comparison holds. For \(S_3\) the permutation module on three
letters is \(k\oplus V\). Shapiro identifies \(S_0\) for this
permutation module with ordinary class characters of \(K\)
\cite[Theorems 0.4, 0.8 and II, Proposition 1.11]{I.2-MilneCFT}.
Indeed the inertia orbits test inertia at each place above the
given prime, and the real condition tests splitting. The trivial
summand contributes zero over \(\Q\). This gives \(m_V=\rho_K\).
Theorem~\xref{I.1}{th:oct} supplies the Hecke bounds independently of
any integral comparison.

\emph{The nonsolvable images.}
By \cite[Lemma 4.3(2)]{I.2-KhWII} the projective image is
\({\rm PGL}_2(\F_{2^f})\), \(f\ge2\). Determinant-one
representatives are unique and realise every trace in that field,
so \(G={\rm SL}_2(k)\) up to conjugacy, \(k=\F_{2^f}\).
Restriction to \(U=\{u(x):x\in k\}\) is injective on cohomology
by odd index \cite[II, Corollary 1.33]{I.2-MilneCFT}.
Write \(X_i(x)=x^{2^i}\), \(0\le i<f\). These form a basis of
\(H^1(U,k)\) by the root bound. The cohomology ring is
\(k[X_0,\ldots,X_{f-1}]\) by K\"unneth from the cyclic groups
of order two, each with a degree-one polynomial generator by
the periodic resolution. In the upper-line sequence for \(V\)
the connecting maps multiply by \(X_1\) since \(u(x)e_2=e_2+x^2e_1\).
They are injective. Hence
\[
 H^i(U,V)=e_1\big(k[X_0,\ldots,X_{f-1}]/(X_1)\big)_i .
\]
Under \({\rm diag}(a,a^{-1})\) the weights of \(e_1,X_j\)
are \(2,-2^{j+1}\). Restrictions from \(G\) are invariant under this torus. In degree one the sole invariant monomial
is \(e_1X_0\), attained by the projected matrix coboundary of
\({\rm diag}(1,0)\). In degree two we need
\(2^i+2^j\equiv1\bmod(2^f-1)\), hence \(i=j=f-1\).
For \(f=2\) this monomial is killed. Thus \(\dim_k H^1(G,V)=1\)
and \(\epsilon=\operatorname{rank}_k\partial\le1\), zero for \(A_5\).
Consequently \(\dim S_0=m_V+1-\epsilon\). Now \ref{th:minimalns} gives the stated Hecke formula. In
\ref{th:a5prime} this identifies \(a=m_V\), so
\(m_V\le(\rho_E-\rho_K)/2\le2m_V+1\).

\emph{Testing the correction.}
For \(f\ge3\) take any \(b\in k^\times\) with \(b^3\ne1\),
and lifts \(r,s'\in\Gamma\) of \(u(1),u(b)\). Use \([r,s']=rs'r^{-1}(s')^{-1}\). The rank
\(\epsilon\) equals the rank on \(D\) of
\[
 \phi\longmapsto
 \phi([r,s'])+b^2\phi(r^2)+b^{-2}\phi((s')^2)
 \quad\text{in }ke_1 .
\]
Indeed in the pushout write the two squares as \(A e_1,B e_1\).
Left multiply the lifts by \(A e_2,b^{-2}B e_2\), respectively.
They become involutions. Their commutator is the displayed value,
since \((u(x)-1)e_2=x^2e_1\). It is the square of their product,
so lies on the upper line. More generally change the original lifts on the left by
vectors with lower coordinates \(x,y\). The two squares
change by \(xe_1,b^2ye_1\) and the commutator by
\((b^2x+y)e_1\). These changes cancel in the displayed test. On the possible cohomology
generator \(e_1X_{f-1}^2\), the factor set
\((x,y)\mapsto e_1(xy)^{2^{f-1}}\) is symmetric and the squares
at \(1,b\) are \(e_1,b e_1\). Thus the test gives
\((b^2+b^{-1})e_1\ne0\). One pair detects the entire correction,
although each nontrivial cyclic subgroup of \(U\) alone has zero second cohomology.
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading[3]{I}
\title{What Determines a Hecke Product?}
\runningtitle{I.3. What Determines a Hecke Product?}
\author{Roy van Rijn}
\date{}
\bookstart{I.3}{1}{I.3. What Determines a Hecke Product?}
\maketitle
\begin{abstract}
We distinguish two Hecke algebras with the same residual
splitting field at \(354871\), and two with the same Hilbert
function at \(4481\) and \(11321\). In a tower of \(t\) transvection
raises above \(431\), the least field determining a cubic product
has degree \(2^{t(t+1)/2}\) over the field of the first readings.
At negative prime discriminant we isolate the only possible
cotangent loss for a cyclic cubic 2-class group and exclude it
in particular when the class number is twice an odd number.
At \(4799\) an ordinary mark detects a cubic square missed by good
odd traces. Over
\(\Q(\sqrt{-7})\) and \(\Q(\sqrt{-31})\) the relation counts for
the integral Hecke images at \(431\) require one more relation
than the marked Galois rings allow. We construct the underlying
representation with the good traces and reduce the marked
comparison to three local tests at finite precision.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
Paper 1 supplies the local equations and the two real examples.
Paper 2 supplies level raising and the cohomological action.
The prefix I.\(j\) indicates paper \(j\) in this volume.
\end{readingguide}
\section{Introduction}\label{intro:III}
\label{sec:intro}
\paragraph{Two characters of the same field.}
At level \(354871=11\cdot32261\), two residual systems cut out the
same field. Their Hecke algebras have the same length and the same
socle dimension. Can we distinguish them by multiplying two elements?

The class group of \(\Q(\sqrt{-354871})\) is cyclic of order \(476\).
Its sixteen characters of order \(17\) have a common kernel.
Coefficient Frobenius acts by squaring. Since \(2\) has order eight
modulo \(17\) and \(2^4\equiv-1\bmod17\), the two Frobenius orbits
already account for inversion.

Let \(A\) be the full local Hecke algebra modulo two,
\(\m\) its maximal ideal and \(t=T_7\bmod\m\).
Theorem~\ref{th:orbit17} gives these dimensions over \(\F_{16}\).
\begin{center}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
\textbf{Polynomial of \(t\)}&\(\dim A\)&\(\dim\operatorname{soc} A\)&\(\dim\m^2/\m^3\)\\
\midrule
\(T^4+T+1\)&16&3&5\\
\(T^4+T^3+T^2+T+1\)&16&3&4\\
\bottomrule
\end{tabular*}
\end{center}
The last column answers the question. Modulo cubic terms, products
of elements of \(\m\) span five dimensions in the first block and
four in the second. These dimensions persist under scalar extension,
so even over the algebraic closure the blocks are nonisomorphic.
In the calculation we hold the reflection field, its unit and the
ordering of its embeddings fixed. Changing the character changes
the combination of local values that enters the product.

\subsection{When every layer agrees}\label{intro:pencil}
At \(4481\) and \(11321\) all the dimensions agree. Both algebras
have Hilbert function \((1,4,3)\), with \(\m^3=0\). We must examine
the multiplication map itself. Set \(V=\m/\m^2\) and \(W=\m^2\). Multiplication induces
a symmetric bilinear map \(\mu:V\times V\to W\).
For a functional \(l\in W^\vee\), the scalar form \(l\mu\) has a
\(4\times4\) matrix. Consider its determinant as a quartic in \(l\).

\paragraph{Why the determinant distinguishes algebras.}
If the basis of \(V\) changes by \(P\), the scalar matrix \(M\)
becomes \(P^{\rm tr}MP\). Its determinant changes by the nonzero
factor \(\det(P)^2\). A basis change on \(W\) amounts to a linear
substitution in \(l\). Thus the number of distinct line components of the quartic
over the algebraic closure is intrinsic.

The arithmetic multiplication tables of Theorem~\xref{I.1}{th:real} give the following
two quartics, with \(l=(x,y,z)\).
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lev in {0/4481,6.6/11321}{
 \draw[thin] (\x,0) rectangle ++(5.3,1.9);
 \node[above,text=ink] at (\x+2.65,1.91) {\bfseries \lev};}
\draw[black,line width=1.6pt] (.32,.22)--(4.98,1.68);
\draw[black,line width=1.6pt] (.32,1.68)--(4.98,.22);
\draw[black,line width=2.7pt] (6.92,.22)--(11.58,1.68);
\node[below] at (2.65,-.04) {\((x+y)^2(x+z)^2\)};
\node[below] at (9.25,-.04) {\((x+y+z)^4\)};
\end{tikzpicture}
\end{center}
The drawings indicate the supports. The first quartic has two
distinct linear factors, each repeated twice. The second has just one
factor with multiplicity four. No extension of scalars can turn one
configuration into the other.

In the specified Hecke coordinates one can see the distinction in
a single named product. The element \((T_2-1)(T_7-1)\) vanishes at
\(4481\), while at \(11321\) it equals the nonzero square
\((T_2-1)^2\). The quartics explain why changing generators cannot
remove the distinction.

\paragraph{Can one predict the number of generators?}
In the cubic setting of Conjecture~\xref{I.1}{conj:cubic-cotangent},
each level prime and each independent cubic Selmer class contributes
one candidate. For discriminant \(-p\), \(p\) prime, write
\(h=\dim_{\F_2}\operatorname{Cl}(K)[2]\). The prediction is \(h+3\).
For a nontrivial cyclic 2-class group all three odd trace directions
exist. Only the sign \(1+U_p\) can be lost when we adjoin \(T_2\)
(Theorem~\ref{th:cyclic-loss}). Section~\ref{sec:inertia}
gives criteria for its survival. Section~\ref{sec:row-test} asks
a different question. Can a single functional detect a Gorenstein
quotient of the largest length allowed by the socle? One row of
the local matrices can suffice, even when the generator count
remains open.

\subsection{How large a field is needed?}\label{intro:tower}
Let \(K=\Q(\theta)\) with \(\theta^3-\theta-8=0\). In the
squarefree tower of Section~\ref{ch:8} choose \(t\) transvection primes, the
first \(37\), by the successive conditions there. Retain the full
ordinary block, with \(U_q\equiv1\bmod\m\). For the normalised generators \(x_i\) of the chosen degree-one primes
in the cubic field \(K\), put \(\eta=6\theta-13\) and let \(\Omega\)
be the normal closure of \(K\) over \(\Q\). The first readings are fixed in
\[
 B=\Omega\big(\sqrt{\sigma\eta},\sqrt{\sigma x_i}\ :\
             \sigma:K\hookrightarrow\Omega,\ 0\le i<t\big).
\]
Require the varying
prime \(\ell\) to have the Frobenius class of \(3\) in \(B\).
Then \(T_\ell-T_3\) vanishes modulo \(\m^2\).

How much freedom remains in
\[
             (U_{37}+1)(T_\ell-T_3)\pmod{\m^4}\,?
\]
Theorem~\ref{th:whole} gives an injective composite from the symmetric square of
the \(t\)-dimensional parameter space into \(\m^3/\m^4\) after
multiplication by \(U_{37}+1\). Its independent coordinates comprise
\(t\) squares and \(\binom t2\) mixed products. The theorem supplies
the independent Galois variations and proves that the field recording
the representation modulo \(\m^3\) suffices and is minimal.

\begin{center}
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
\textbf{Primes}&\textbf{Squares}&\textbf{Mixed terms}&\textbf{Relative degree}\\
\midrule
1&1&0&2\\
2&2&1&8\\
4&4&6&1,024\\
6&6&15&2,097,152\\
\bottomrule
\end{tabular*}
\end{center}

Already for \(37\) and \(9421\) the mixed term disappears in both
projections to the individual levels. This explains the discrepancy
between four possible pairs of separate readings and eight possible
values of the full product. In general the extension degree is
\(2^{t(t+1)/2}\), relative to \(B\), and the possible values are
equally frequent on the specified Frobenius class.

\subsection{Can an operator see a relation hidden by the filtration?}
At \(4799\) a good odd trace alone cannot detect the cubic
correction of Theorem~\xref{I.1}{th:twelve}. The operator \(T_7+T_2+1\)
does. Its square is zero in degree two and nonzero in degree three.
Theorem~\ref{th:filtered} identifies the successful primes by two
binary tests. They have density \(1/8\) among primes, and the least
governing Galois field has degree \(96\). At \(83591\) even the
choice of lift matters. The primes \(3\) and \(31\) give the same
linear class and different fourth powers (Theorem~\ref{th:fourth}).

\paragraph{What can integral comparisons miss?}
Return to the residual system at \(431\), now over
\(\Q(\sqrt{-7})\). Agreement of the graded reductions of the selected
operators with a Galois upper bound still allows a failure integrally.
At precision \(256\), the kernel of multiplication by two on the
selected image needs three generators, against at most two on
the Galois side. Theorem~\ref{th:obstruction431} rules out the
specified integral identification for this effective complex.
The same test can lose information over a second field. Over \(\Q(\sqrt{-31})\) the
action on binary cohomology sees only fourteen of the eighteen
dimensions of the reduction. Counting relations in the integral
image works in both fields. At precisions \(256\) and \(128\),
respectively, we find \(16\) and \(15\) relations against upper
bounds of \(15\) and \(14\) (Theorem~\ref{th:persist431}).
Appendix~\ref{sec:bianchi-marks} compares the two ordinary units
over the rational trace order. The quotient retains a binary
ideal of length two. For discriminant \(-31\) the normalised
special fibre has an explicit presentation. Theorem~\ref{th:alloperators}
matches the original operator lists on quotients of dimensions
\(17\) at \(-31\) and \(24\) at \(-7\). The additional
description of a missing integral relation in
Theorem~\ref{th:missing31} assumes the existence of the stated
marked representation.

Under the same hypothesis the two rings can be distinguished
modulo \(64\), yet their points agree over every truncated
valuation ring. Which coefficient ring first detects the
difference? Appendix~\ref{sec:detectors} gives a sharp answer at
\(-31\). A local Artin ring of length \(32\) suffices and none
of smaller length does. At \(-7\) an obstructed lift selects
the cyclic kernel. There are two separate existence questions.
Appendix~\ref{sec:bianchi-full} constructs the underlying
representation independently and proves that the computed
operators generate the full image. For the marked map it
remains to check the exceptional Frobenius and inertia at
\(\mathfrak d\), the tame trace and sign above \(431\), and the
ordered finite flat condition with its unit above two. By
Corollary~\ref{th:bianchi-local} these three tests are necessary
and sufficient, modulo \(64\) at \(-31\) and \(128\) at \(-7\).
The assertions about the kernel and the detectors retain this
hypothesis.

\paragraph{Plan of the paper.}
Theorem~\ref{th:oddorder} reconstructs multiplication from a class
quotient and local readings of units. For the sign and local equations
we use Sections~\xref{I.1}{ch:2} and~\xref{I.1}{ch:3} of Paper 1.
Theorem~\ref{th:mindih} gives a second comparison under a minimality
hypothesis. Section~\ref{ch:9} tests how far either approach can go.
For example at \(26855\) the relation \(0\ne w^{16}z^2=z^6\), where
\(w=T_{23}+1\) and \(z=T_3T_{23}^4+1\), obstructs a separation
into tensor factors. Section~\ref{ch:10} counts primes that detect
a specified product. The towers use the change of level from Paper 2,
Theorem~\xref{I.2}{th:transvection}. We end the main text with
regular Witt determinants. Above \(67\) even the full system of
these determinants modulo eight misses a mixed product that is
nonzero modulo two (Corollary~\ref{cor:witt-square}).

\section{Dihedral reconstruction}\label{ch:6}\label{sec:reconstruct}

The real cubic fields of Theorem~\xref{I.1}{th:real} show that even
all graded dimensions together can miss a product. In the imaginary
case the two-primary class quotient adds another source of products.
At \(354871\) cubic products survive. To bound the length we
separate the quotient visible to ideal classes and study its kernel.
The sign and descent results of Section~\xref{I.1}{sec:geometry} give the
lower bound. The local equations of Section~\xref{I.1}{sec:galois} bound
the number of generators and their products.
Fix the inducing character first.
Its values select the part of the unit calculation that enters
the equations at \(2\). We will prove the length and presentation
together, specialise to cubic fields, and then return to the two
characters at \(354871\).

\subsection{The field and the two local coefficients}\label{sec:dihedral}

In a cubic field of odd class number one unit supplies the
nonscalar tangent direction. For a character of higher order
the reflection field has more units, but a specified pair of
rotation characters still sees at most one direction. Two
local coefficients of that direction will control the answer.
At order seven both are needed.

Let \(-N\) be an odd squarefree discriminant congruent to
\(1\bmod8\), \(N>4\), and \(k_0=\Q(\sqrt{-N})\).
Take a class character \(\psi\) of odd order \(n>1\) trivial
at a prime over 2. Let \(\Omega/k_0\) be its cyclic extension,
\(K\) the field fixed by a reflection in
\(\Gal(\Omega/\Q)=D_n\) of order \(2n\).
Thus 2 splits completely in \(\Omega\).
Use the residual induction of \(\psi\), with coefficients
reduced at 2. Write \(k\) for its trace field, and keep
\(P,c,m,C,A,J,L\) as in Section~\xref{I.1}{sec:negative}, now over \(k\).
Here \(P\) is the two-primary part of the class group of
\(k_0\), \(c\) the projected class of a prime above two and \(m=|c|\).
Inside the full special fibre \(A\), let \(C\) be the algebra of good
odd traces. Write \(J\) for the kernel of its class quotient
\(\mathcal D\) and \(L=\mathcal D/(c+c^{-1})\).
One can calculate over a finite extension containing the
\(n\)-th and third roots of unity. Dimensions always refer to
one residual system, over its coefficient field.

\paragraph{Reading a unit.}\label{sec:unitcoeff}

In the induced basis take a rotation \(r\) with eigenvalues
\(\zeta,\zeta^{-1}\), where \(\zeta\) has order \(n\), and a
reflection interchanging the lines. Index the embeddings of
\(K\) by the reflections fixing them, with matrices
\[
 S_i=\begin{pmatrix}0&\zeta^{2i}\\\zeta^{-2i}&0\end{pmatrix},
 \qquad t_i=\zeta^{2i}+\zeta^{-2i},\qquad i\in\Z/n .
\]
Translation by \(r\) adds one to the index. For a unit
\(\eta\) of \(K\) let \(u_i\) be its value in \(\Z_2^\times\)
at the corresponding place, fixing one embedding of \(\Omega\)
at 2. Form the two matrices
\[
 \mathsf D_{\eta}=\sum_i \frac{u_i-1}{2} S_i,\qquad
 G=\sum_i \frac{u_i^2-1}{8} S_i
\]
with coefficients reduced modulo 2. Require
\(a=\sqrt{\det \mathsf D_{\eta}}\ne0\). The first coefficient is
\[
                         \lambda=\Tr(\mathsf D_{\eta}G)/a^2 .
\]
At \(p\mid N\) centre the indices at the vertex fixed by inertia.
There is one simple prime and a ramified prime for each pair
\(\{i,-i\}\), since the normaliser of a reflection subgroup is
itself. Write \(\nu_{p,0},\nu_{p,i}\) for the corresponding
nonsquare bits of \(\eta\), and put
\[
 d_p=\nu_{p,0}+\sum_{i=1}^{(n-1)/2}t_i\nu_{p,i}.
\]
For a set \(I\) of level primes whose classes multiply to
\(c^{m/2}\), the second coefficient is
\[
               b=\sum_{p\in I}\bigl(d_p/a+\xi(p)\bigr),
               \qquad \xi(p)=(p-1)/2\bmod 2 .
\]
Simultaneous conjugation changes neither trace nor determinant.
Reversing the orientation preserves each \(t_i\).
Changing the rotation generator reindexes the same weighted
pairs. The proof explains the correction by \(\xi\).

In the cyclic presentation below, \(X\) lifts a parameter of the
class quotient, \(h,j\) are entries of the dyadic inertia matrix,
and \(Z\) is a shifted and rescaled ordinary operator. Thus the
first two lines of relations record products among traces. The
last line records what adjoining \(T_2\) does to them.

\begin{theorem}[Dihedral reconstruction]\label{th:oddorder}
Suppose \(K\) has odd class number and the above unit and set
\(I\) exist. Assume one of the following conditions.
\[
      m=4,\quad b\ne\lambda
      \qquad\text{or}\qquad
      m\ge8,\quad b\ne0 .
\]
Then \(T_2J\subset J,\ J^3=0\) and \(J/J^2,J^2\) are free
of rank two over \(L\), which becomes the group algebra of
\(P/\langle c^2\rangle\) over a splitting field. We have
\[
 \dim C=|P|+8|P|/m,\qquad \dim A=2|P|+8|P|/m,\qquad t(A)=3 .
\]
The refined deformation ring of Section~\xref{I.1}{sec:deform} over the unramified
coefficient ring \(W(k)\) maps isomorphically to the integral
Hecke block. The finite linear calculation of the proof below gives
a presentation after scalar extension. If \(P=\langle c\rangle\)
and \(Y=T_v/\bar T_v+1\) for a split prime in \(k_0\) of
nonzero residual trace whose projected class generates \(P\),
then
\[
 Y^2J=\begin{cases}0&\lambda=0,\\ J^2&\lambda\ne0.\end{cases}
\]
Here \(v\nmid 2N\). In this cyclic case no further Kummer
calculation is needed. After scalar extension the following
relations on \(X,h,j,Z\) present \(A\), with the first two
lines presenting \(C\) and \(W=\lambda^2 j^2+
\sum_{i\ge1,\,2^i\le m} X^{2^i}\).
\[
 \begin{gathered}
 (h,j)^3=0,\qquad h^2=0,\qquad X^m=b^2j^2,\\
 X^2h=\lambda hj,\qquad X^2j=\lambda(hj+j^2),\\
 Zh=Zj=0,\qquad Z^2=WZ+W^2+\lambda^2j^2 .
 \end{gathered}
\]
\end{theorem}

This determines the rank of the full Fricke shift as well.
By Theorem~\xref{I.1}{th:frickequot},
\[
      \dim(1+W_N)A=\tfrac12(\dim A-2|P|)=4|P|/m .
\]
In the proof we use a different involution to force the lower
bound. Its image in \(P\) is \(c^{m/2}\ne1\), whereas the
Fricke product has trivial image.

\paragraph{Plan of the proof.}
We \hyperref[pr:generators]{bound the generators} and
\hyperref[pr:upper]{impose the local equations} in finite
quotients of the deformation ring. We then pass to the Hecke
block to \hyperref[pr:lower]{prove both layers free}. Equality
of lengths gives the integral comparison. It remains to
\hyperref[pr:products]{compute the products} and
\hyperref[pr:cyclic]{simplify the cyclic presentation}.

Throughout this proof \(T\) denotes the ordinary parameter
in characteristic two, equal to \(T_2\) in the Hecke block.
We work also in every sufficiently deep radical quotient \(S\)
of the refined special fibre mapping onto \(A\). Use \(C_S\)
for its trace ring. The class map on it factors through \(C\).
All dimensions can be checked after extending the residue field.

\begin{proof}
\stage{I. The class quotient and the possible generators}{pr:generators}
We need the doubled class quotient and a bound on the number of
additional trace generators. The latter is a tangent-space
calculation on one pair of rotation characters.

\emph{The block and its class quotient.}
Section~\xref{I.1}{sec:negative} gives the two class quotients of
dimensions \(|P|,2|P|\), the ordinary projector, sign freeness
by Theorem~\xref{I.1}{th:criterion} and type at least three. Apply
Theorem~\xref{I.1}{th:twist-grading} over \(k\).
Sections~\xref{I.1}{sec:orders} and~\xref{I.1}{sec:deform} give the
representation, ordered identities and refined surjection over
\(W(k)\). Unramified coefficient extension in the lattice argument
amounts to taking several copies over \(\Z_2\).

\emph{The nonscalar tangent space.}
Work over a splitting field. The trace-zero matrices are the
sum of the scalar line and the off-diagonal plane \(V\).
The latter has rotation characters \(\zeta^{\pm2}\) and is
a direct summand of the permutation module on the embeddings
by the map
\[
                     (v_i)\longmapsto\sum_i v_iS_i .
\]
Indeed the two Fourier lines with those characters map
isomorphically, since \(n\) is odd, and reflection interchanges
them. A trace tangent as in Section~\xref{I.1}{sec:selmer} is a cocycle modulo
coboundaries from all matrices. The extra coboundary from a
diagonal matrix unit is the scalar quadratic character of \(k_0\).
Thus the scalar part is bounded by rational square classes
generated by \(-1\) and the level primes, modulo \(-N\).
Here finite flatness excludes odd valuations at 2 by applying
the finite flat test (Lemma~\xref{I.1}{lem:flattest}) to binary coordinates.

Embed the plane component in the permutation module by the
Fourier section and use Shapiro. Its square classes have even
valuations everywhere. Indeed the lift of tame inertia squares
to one, so the character on its square at each ramified prime
is zero. At the simple prime it vanishes on inertia itself
because the vector has sum zero and the entries in transposed
pairs agree. At 2 all coordinates are unit classes. Outside
\(2N\) the cocycle is unramified. Odd class number therefore
puts these classes in the span of units of \(K\).

To count their projections restrict to \(G_\Omega\).
Restriction is injective on the plane cohomology since
\(H^1(D_n,V)=0\), by the odd rotation subgroup and \(V^{\langle r\rangle}=0\).
The restriction is equivariant and comes from the conjugate
units in \(\Omega\). Each nontrivial rotation character occurs
once in the units of \(\Omega\) modulo squares after scalar
extension. Indeed the \(n\) complex places form one free
rotation orbit. The logarithm lattice spans its augmentation
space by the unit theorem \cite[Theorem 5.9]{I.3-MilneANT}.
The characteristic polynomial on units modulo torsion reduces
unchanged in degree, with distinct roots since \(n\) is odd.
Torsion adds only a trivial line. Reflection interchanges
the two selected characters, so the invariant tensors with
\(V\) have dimension one. This proves the upper bound. The
projection of \(\eta\) spans this line since its value on
dyadic inertia is \(\mathsf D_{\eta}\ne0\).

On elements of \(G_\Omega\) the projected cocycle is precisely
the sum of the conjugate Kummer readings times \(S_i\).
This gives \(\mathsf D_{\eta},G\) at the local elements for \(-1,2\).
At a level prime choose Frobenius with trivial residual image.
Its components evaluate at the simple and ramified residue
fields, all of degree one. The matrix is \(d_p S_0\) in
centred coordinates since \(S_i+S_{-i}=t_i S_0\).
Thus \(d_p\) is the derivative on the inertia coinvariant.
For later use, at a good prime with reflection Frobenius the
trace derivative is instead
\[
                      \sum_{i=1}^{(n-1)/2} t_i\nu_i ,
\]
where the bits are taken at degree-two places. Indeed the
trace pairs the cocycle with \(S_0\), killing the fixed
coordinate. Each moving pair sums to the reading on the
square of Frobenius.

\emph{Choosing coordinates.}
Take an order-\(n\) lift of \(r\) in the finite image, by
raising a lift to a large power of two congruent to one
modulo \(n\). Its eigenvalues are constant in characteristic
two by separability. On its two ordered eigenspaces define
\(R\) to have eigenvalues the two primitive cube roots in
a fixed order. This auxiliary matrix is a linear combination
of the identity and the lifted rotation. In this proof \(R\)
always denotes this matrix, while \(\mathcal R\) denotes the
deformation ring. The matrix need not be a group element. Conversely fixing \(R\) fixes the rotation.
Since \(\mathsf D_{\eta}/a\) interchanges the eigenlines and squares to one,
we may take simultaneously
\[
 R=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
 \mathsf D_{\eta}/a=\begin{pmatrix}1&0\\1&1\end{pmatrix}
\]
in the residual coordinates. Indeed the displayed matrices
satisfy the inversion relation and scaling one eigenvector
normalises the exchange. Lift the basis with \(R\) constant
by the two eigenprojectors.

Write \(P=\prod_i\langle d_i\rangle\) with \(n_i=|d_i|\ge2\).
Use genus theory to choose sets of level primes \(I_i\) representing
\(d_i^{n_i/2}\), independently of the given set \(I\) for
\(c^{m/2}\). Put \(U(I)=\prod_{p\in I}U_p\). Write
\[
  H=\begin{pmatrix}h&k_{12}\\j&h\end{pmatrix},\qquad
  V=\Tr(FR),\quad X=1+1/V,\quad Z=1+T/V .
\]
Here \(H,F\) are the local matrices of (\xref{I.1}{eq:ord}). We use
\(F'=F\) until the final cyclic calculation.
Take the trace shifts \(Y_i=T_{\ell_i}/\bar T_{\ell_i}+1\)
at good split primes of projected classes \(d_i\) and rotation
\(r\). Such primes exist by Chebotarev, since the odd and
2-primary class quotients are disjoint over \(k_0\).
They read all the positive genus characters by genus
theory. Together with \(h,j\) they span the trace cotangent
space, also in the finite quotients \(S\) of Section~\xref{I.1}{sec:deform}.
In fact \(j\) reads \(a\) on the projected unit and zero
on scalar classes. The scalar \(-1\) reads one on \(h\).
After killing \(j,h\) only the positive genus characters
remain, modulo the scalar coboundary above. This is a spanning
argument in the space of possible tangents, without assuming
their realisation.

The class images of the \(Y_i\) have linear term \(d_i-1\)
in their cyclic factors. Indeed the normalised trace is a linear
combination of \(d_i,d_i^{-1}\) with coefficient sum one.
Thus \(\mathcal D\) has presentation \(Y_i^{n_i}=0\) over the
splitting field. Likewise the class image \(x\) of \(X\) is a
parameter in the algebra of \(\langle c\rangle\), since the
eigenvalues of \(R\) sum to one. Hence
\[
 L=\mathcal D/(x^2),\qquad \dim L=2|P|/m,\qquad
 \beta_i=U(I_i)+1+Y_i^{n_i/2}\in J,\quad \beta_i^2=Y_i^{n_i}.
\]
Here and below \(J\) denotes the class kernel in the current
trace ring. If \(d_0=c\), we may take \(Y_0=X\), since \(F\)
has genus class \(c\) and \(R\) has degree zero. The same
half-power calculation applies to \(1/V\).

Write \(J,\mathfrak n\) also for the odd kernel and trace
radical in \(S\). The normalised trace
units raised to the half-orders read the corresponding
involutions, since the two scalar coefficients sum to one.
In particular the pure \(Y_i\)-part of any element of \(J\)
belongs to \((Y_i^{n_i})\subset J^2\). Nakayama gives
\(J=(h,j)\) and
\(J\cap\mathfrak n^2=\mathfrak nJ\). With \(X=1+1/\Tr(FR)\),
\[
 \beta_c=U(I)+1+X^{m/2}\in J,\quad \beta_c^2=X^m,\quad
 \beta_c\equiv b j+\sigma h\bmod\mathfrak nJ,\qquad
 \sigma=\sum_{p\in I}\xi(p).
\]
Indeed the sign kills the genus characters because
\(c^{m/2}\in P^2\). It reads \(\sigma\) on the scalar
\(-1\), while \(h,j\) both read \(a\) on the projected
unit. This gives exactly the formula for \(b\).

\stage{II. Local equations give the upper bound}{pr:upper}
We have two generators \(h,j\) of \(J\). The next goal is to
make \(X^2\) carry \(J\) into \(J^2\), then compare two expressions
for \(X^m J\) to eliminate \(J^3\). This comparison is the only
reason for the different tests at \(m=4\) and \(m\ge8\).
Write \(k_{12}\) for the upper right entry of \(H\) and
\(l,g\) for the off-diagonal entries of \(F\).
We have \(k_{12}\in\mathfrak nJ\), \(h^2=k_{12}j\).
In the chosen basis \(G_{12}/a=\Tr(\mathsf D_{\eta}G)/a^2\).
Consequently
\[
 s\equiv X^2,\qquad l\equiv X^2+\lambda j,\qquad
 g\equiv X^2+\gamma j
       \pmod{\mathfrak n X^2+\mathfrak nJ}
\]
for some \(\gamma\). Indeed modulo \(J\), \(l=g=s\) by
commutation with \(R\), and \(s\) has leading coefficient
one in \(X^2\). The differences belong to \(J\) and their
linear terms follow from the tangent readings, since the
trace has zero linear term and scalar characters do not
contribute off the diagonal.

Put \(e=T+F_{11}\). The equations
\(eh=k_{12}g,\ ej=hg\) give \(TJ\subset J\) and
\(eJ\subset X^2J+J^2\). Using \(hl=(e+s)k_{12}\) and
\(jl+k_{12}g=sh\) in that order gives
\(X^2J\subset\mathfrak n X^2J+J^2\), hence \(X^2J\subset J^2\).
Substituting back gives the more precise relations
\[
 X^2h\equiv\lambda hj,\qquad
 X^2j\equiv\lambda(hj+j^2)\pmod{\mathfrak nJ^2}.
\]
Applying \(X^2\) again gives \(X^4v\equiv\lambda^2j^2v\)
modulo \(\mathfrak nJ^3\) for \(v=h,j\). The two terms in
\(hj^2\) cancel for \(v=j\). But \(X^mv\equiv b^2j^2v\)
there by the sign square. For \(m\ge8\) the left side is
zero modulo \(\mathfrak nJ^3\). For \(m=4\) subtract the
two expressions. In either case \(j^2J\subset\mathfrak nJ^3\)
by hypothesis. Since \(h^2\in\mathfrak nJ^2\), Nakayama gives
\(J^3=0\). The layers are killed by \(X^2\), so are modules
over \(L\) with at most two generators each, since
\(h^2=k_{12}j\) and \(k_{12}\in\mathfrak n J\).
The ordinary polynomial leaves at most \(2|P|\) dimensions
modulo \(J\). This proves the claimed upper bound in every \(S\).

\stage{III. Two free layers in the Hecke block}{pr:lower}
Now work in \(A\). Part II gives \(T_2J\subset J\), so
Theorem~\xref{I.1}{th:frickecancel} gives the first reading on the
chosen trace component. It remains to show why this one reading
suffices for both generators.

\emph{The two layers agree.}
Put \(u=U(I)+1\), the sign difference attached to \(I\). This sign
is allowed since \(c^{m/2}\ne1\) and the Fricke product maps
to 1. Sign freeness applies to \(A\). The quotient \(A/J\)
has dimension \(2|P|\) by the class quotient and the upper
bound. On each of its two copies of the regular class module
the sign permutes the class basis in pairs by \(c^{m/2}\).
Thus \(A/J\) is free over the sign algebra. The sequence splits
over that algebra, and \(J\) is projective, hence free.
Since \(X^{m/2}J\subset J^2\) and \(X^2J^2=0\),
\[
 uJ\subset J^2\subset\ker(u|_J)=uJ .
\]
Multiplication by \(u\) therefore identifies \(M=J/J^2\)
with \(J^2\) over \(L\).

\emph{Independence of the generators.}
The scalar reading takes \(J\) into \(\delta L\) and kills
\(J^2\). Taking the coefficient of \(\delta\) gives an \(L\)-linear map \(M\to L\) sending \(h,j\) to \(1,0\).
It is essential here to retain all of \(L\), since a relation
may have coefficients in its radical.
In a relation \(ph+qj=0\) this gives \(p=0\). Then \(q\)
kills \(hj,j^2\), hence \(J^2\), hence \(M\) by the sign
isomorphism. Evaluating at \(h\) gives \(q=0\). This proves
both bases. In particular multiplication by \(j\) identifies the
first with the second. The ordinary class quotient has a socle
line, since it is a monic quadratic extension of a local complete
intersection with a double root on the residue field. The socle of
\(A\) maps into that line and meets \(J\) inside \(J^2\)
by the kernel of \(u\). Its intersection has dimension at most
two since \(L\) is a complete intersection. The multiplicity
bound forces type three. The dimension attains the upper bound
in every sufficiently deep \(S\), hence also on the finite
quotient \(S_*\) of Theorem A.1 (Paper 1) with
all signs retained. This proves integral equality.

\stage{IV. Recovering the products}{pr:products}
If \(P=\langle c\rangle\), the displayed presentation in the
theorem is already a recipe. For a general \(P\) we must also
determine how the relations in \(\mathcal D\) lift to \(C\).
The key is that two lifts of a class element that agree modulo
\(J^2\) have equal squares, since \(J^3=0\). We can therefore
work first with a square-zero extension.

\emph{The finite linear system.}
For clarity, \(\beta_i\) and \(\beta_c\) denote the corrected level
operators above. The scalar \(b\) is the unit reading, and
\(k_{12}\) is the upper right inertia entry. Our unknown is a
cocycle with values in the first kernel layer. It will determine
the products because multiplication by \(j\) identifies the
layers.
Write \(\tilde x\) for the polynomial in the \(Y_i\)
representing \(x\) in the box of exponents \(<n_i\).
This polynomial is known by the class model, with the
Frobenius orientations fixed there.
The \(Y_i\) give a section of \(C/J^2\to\mathcal D\)
since \(Y_i^{n_i}=\beta_i^2\). In this split extension by \(M\),
\(X^2=\tilde x^2\) by squaring and \(x^2M=0\). Therefore
\[
             C/(X^2,J^2)=L\oplus M,\qquad M^2=0 .
\]
In particular no part of \(M\) is lost, even when \(x\) is
a dependent parameter.

Fix matrix coordinates over the splitting field. For complex conjugation
with matrix \(D_c\) set
\[
 a_0=\Tr(RD_c),\qquad D_*=(D_c+a_0 I)/(1+a_0).
\]
In the eigenbasis of \(R\) the diagonal entries of \(D_c\) are
both \(a_0\) since its trace is zero. Thus \(D_*^2=1\) and
\(D_*R D_*=R^{-1}\). The denominator is a unit since
\(a_0\) has zero residue. The basis \(I,R,D_*,RD_*\)
has the constant multiplication table of its reduction, so we may
transport matrix units to make \(R,D_*\) constant. Since \(R,D_c\)
have degree zero, the trace rule of Theorem~\xref{I.1}{th:twist-grading}
makes \(h,j,k_{12}\) invariant.

Let \(\rho_0\) be the known induced model over \(L\) in these
coordinates. It can be formed over the splitting field and brought down
using the trace pairing just described. At 2 it is unramified
and \(\rho_0(\sigma)=(1+x)I\) since \(c^2=1\) there.
Solve for
\[
       \rho_1=(1+\phi)\rho_0,\qquad
       \phi\in Z^1(G_{\Q},M\otimes_L\mathfrak{sl}_2(L))
\]
with action by conjugation through \(\rho_0\). Use the following
affine linear conditions.
\begin{enumerate}
\item Keep \(R,D_*\) constant. Prescribe
\(\Tr\rho_1(\operatorname{Frob}_{\ell_i})=\bar T_{\ell_i}(1+Y_i)\) for each \(i\).
If \(Y_0=X\), use instead at index zero the trace
\(1/(1+X)\) on the matrix product \(F'R\).
Prescribe the first diagonal and lower left entries of
\(\rho_1(\tau)-I\) to be \(h,j\).
\item Require no ramification outside \(2N\) and
\(\rho_1(\tau_v)^2=I\) for tame generators at \(v\mid N\),
with wild inertia trivial.
\item At 2 require the binary coefficients of \(\phi\) to be
Kummer characters of units. They are characters since the local
action on the coefficients is trivial.
\end{enumerate}

For a prescribed \(R\) we fix the lifted rotation, and conversely.
An expression with \(R\) is evaluated using its two spectral
projectors. It does not require \(R\) to be a group element.
For finiteness let \(E\) be the field cut out by \(\rho_0\).
Adjoin to \(E\) the square roots of all classes with even
valuations outside \(2N\). This is a finite Galois extension of
\(\Q\), by finiteness of the class group and finite generation
of the units with these primes inverted. The restriction of
\(\phi\) to \(G_E\) is additive and unramified elsewhere, so
the resulting finite group suffices. Choose the rotation lift by
a sufficiently large power of two congruent to one modulo \(n\),
as above.

Existence follows from the actual representation. For the last
condition kill the scalar by the unramified quadratic extension
at 2. Over that base the restriction of \(\rho_1\) is \(1+\phi\).
The representation on \((L\oplus M)^2\) is finite
flat by the lattice argument of Section~\xref{I.1}{sec:rows} applied to this finite
quotient of the trace ring. Extending coefficients just takes copies on underlying
binary spaces. Apply the finite flat test (Lemma~\xref{I.1}{lem:flattest})
to read each binary coordinate of \(\phi\) as a unit class.
Valuation parity descends through the unramified extension.

To prove uniqueness, take the difference of two solutions at
its first nonzero layer for the radical filtration over \(L\).
A coordinate over the splitting field gives a residual trace-zero
cocycle. Its values on the two prescribed inertia entries vanish.
By the tangent calculation these entries detect the projected
unit and the scalar class of \(-1\), leaving only the positive
genus characters modulo coboundaries. The prescribed traces
detect all these characters on the \(d_i\), so the difference
is a matrix coboundary. The infinitesimal conjugating
matrix must commute with \(R,D_*\), both fixed by the
normalisation. It is scalar, hence even the cocycle is zero.
This contradicts the choice of layer.

\emph{From the solution to a presentation.}
All the following data in \(M\) can now be read from \(\rho_1\).
Read \(k_{12},\beta_i,\beta_c,X-\tilde x\) modulo \(J^2\), using the free inertia
coinvariant line for the level values. In reading any element
of \(J\), the additional quotient by \(X^2\) loses nothing
because of the section. Put \(W=s/V\) and
\[
                 \mathsf D_F=F'/V-I-WR^2.
\]
This matrix belongs to \(M_2(J)\), since \(F'\) commutes with
\(R\) modulo \(J\) and \(\Tr(F'R)=V\). Denote its upper and lower
off-diagonal entries modulo \(J^2\) by \(l_*,g_*\).
Multiplication \(\mu\) of two elements in \(M\) is now known
in the basis \(hj,j^2\), since \(h^2=k_{12}j\).

In the eigenbasis of \(R\) let \(\Delta_F\in J^2\) be the product
of the off-diagonal entries of \(\mathsf D_F\), computed by \(\mu\).
The product is unchanged on exchanging the two eigenlines.
In this basis \(\mathsf D_F\) has zero diagonal by its
traces against \(I,R\). Taking the determinant of \(F'/V\) gives
\[
 W+W^2=X^2+\Delta_F,\qquad
 W=\Delta_F+\sum_{i\ge1}X^{2^i}.
\]
The sum stops before \(2^i\ge m+2\) since \(X^m=\beta_c^2\).
In particular \(W\) acts by \(X^2\) on \(J\).

Let \(P_0,E_0\colon M\to J^2\) be the actions of \(X^2,e/V\).
Both multipliers kill the second layer. The ordered equations read
\[
 \begin{aligned}
 E_0(h)&=P_0(k_{12})+k_{12} g_*, & E_0(j)&=P_0(h)+h g_*,\\
 P_0(h)+h l_*&=E_0(k_{12})+P_0(k_{12}),&
 P_0(j)+j l_*+P_0(k_{12})+k_{12} g_*&=P_0(h).
 \end{aligned}
\]
Each product of two elements of \(M\) uses \(\mu\). This system is
invertible over \(L\). Modulo its maximal ideal \(k_{12}\) vanishes,
and the last two equations first determine \(P_0\), then the
first two determine \(E_0\). Since the lower diagonal entry of
\(R\) is zero, the action of \(Z\) is
\[
                   Z_0(v)=E_0(v)+(l_*+g_*)v .
\]

For a presentation in \(Y_i,h,j\), use
\(Q_X=\tilde x^2+\mu(X-\tilde x,X-\tilde x)\)
for \(X^2\). This is an equality in \(C\), since the error
in the reading of \(X-\tilde x\) lies in \(J^2\). With
\(J=(h,j)\) impose
\[
 \begin{gathered}
 J^3=Q_X J^2=0,\qquad h^2=k_{12}j,\qquad
 Y_i^{n_i}=\beta_i^2,\qquad Q_X^{m/2}=\beta_c^2,\\
 Q_Xh=P_0(h),\qquad Q_Xj=P_0(j).
 \end{gathered}
\]
For \(A\) adjoin \(Z\) with
\[
  ZJ^2=0,\qquad Zh=Z_0(h),\qquad Zj=Z_0(j),\qquad
  Z^2=WZ+W+Q_X .
\]
The last equation is the ordinary polynomial divided by \(V^2\).
All coefficients in the kernel products can be lifted arbitrarily
from \(L\) on \(J^2\). Use \(Q_X\) also in the expression for \(W\). The presentations
span at most \(|P|\) and \(2|P|\) words modulo \(J\).
Each layer is generated over \(L\) by at most two elements,
since \(Q_X\) kills both layers and \(h^2=k_{12}j\) with \(k_{12}\)
in the radical times \(M\). Thus the proved lengths give equality.

In the cyclic case \(Y\) and \(X\) have the same
linear term in the quotient parameter. Thus \(Y^2\) and
\(X^2\) act identically on \(J\) by \(J^3=X^4J=0\).
On both layers \(L\) becomes the algebra of dual numbers in \(Y\) over the splitting field.
Since \(1+Y\) is odd, only constants are invariant in \(L\).
Thus the congruences for the action of the even element \(Y^2\)
on the invariant \(h,j\) are exact in the basis \(hj,j^2\).
The resulting matrix is \(\lambda\) times an invertible one.

\stage{V. Why the cyclic case needs only two coefficients}{pr:cyclic}
When \(P=\langle c\rangle\), the genus grading just used
also removes the unknown higher terms from the Frobenius matrix.
We change the Frobenius matrix first and then shift \(Z\).
These choices give the coordinates of the statement.
Replace \(F\) by \(F'=F(1+\gamma H)\) and now use
\(V=\Tr(F'R),\ X=1+1/V,\ W=s/V\). This removes the
linear term of the lower left entry without changing the trace,
determinant, ordered equations or dihedral image. The actions of
\(X^2\) above are unchanged. The sign square gives \(X^m=b^2j^2\)
since \((\mathfrak n J)^2=0\) and \(h^2=0\). Indeed
\(k_{12}\) is invariant with zero linear term, so it vanishes
in \(J/J^2\). The same invariance applies to
\(\mathsf D_F=F'/V-1-WR^2\) since \(F',V,s\) have the same genus
degree. Its upper and lower off-diagonal entries in the first
layer are therefore \(\lambda j,0\). Its trace and its pairing
with \(R\) are zero. Hence the determinant correction
\(\Delta_F\) above is \(\lambda^2j^2\), and
\[
 W+W^2=X^2+\lambda^2j^2 .
\]
This gives the stated polynomial since \(X^{m+2}=0\).
The four ordered equations above now give
\(E_0(h)=0,\ E_0(j)=X^2h\), so \(1+T_2/V\) acts on \(J\)
as \(X^2\). Put \(Z=1+T_2/V+W\). It kills \(J\) and the
ordinary quadratic gives the claimed equation.
Modulo \((h,j)\) at most \(2m\) words remain, and the two
layers add at most four each, using \(1,X\) as coefficients.
The proved lengths show completeness.
\end{proof}

\subsection{The cubic test in every position of the dyadic class}\label{sec:twofactors}

We spell out the specialisation to cubic fields. It gives
binary coordinates for the examples below. Keep the notation
of Section~\xref{I.1}{sec:negative}, with \(n=3\), let \(m=|c|\), and take
\(L=\mathcal D/(c+c^{-1})\). Thus
\(L_{\F_4}=\F_4[P/\langle c^2\rangle]\).
For a set \(I\) of level primes write \(U(I)=\prod_{p\in I}U_p\)
and let \(\epsilon_p\) be the nonsquare bit of the chosen fundamental
unit at the ramified cubic place at \(p\).

\begin{corollary}[Reconstruction from a marked dyadic class]\label{th:position}
Suppose \(K\) has odd class number and a norm \(-1\)
fundamental unit \(\eta\) with ordered dyadic residues
\(1,7,1\) or \(5,7,5\) modulo 8. Suppose \(m\ge4\), and
that for some \(I\) the ramified classes multiply to
\(c^{m/2}\) and \(\sum_{p\in I}\epsilon_p=1\) in \(\F_2\).
Then \(T_2J\subset J,\ J^3=0\), and freely over \(L\)
\[
      J/J^2=Lh\oplus Lj,\qquad J^2=Lhj\oplus Lj^2 .
\]
In particular
\[
 \dim C=|P|+8|P|/m,\qquad
 \boxed{\dim A=2|P|+8|P|/m},\qquad t(A)=3 .
\]
The refined comparison of Theorem~\xref{I.1}{th:comparison} is an
integral isomorphism. A finite linear system over \(\F_2\)
determines presentations of both algebras from the field data.
\end{corollary}

Only the lengths are asserted to depend on \(|P|,m\) alone.
Section~\ref{sec:marked} shows why the multiplication needs more information.
For comparison, Deo and Wiese \cite[Theorems 1.1 and 1.5]{I.3-DW}
give criteria for a deformation to be dihedral. Their number
field criterion excludes ramification at the residue characteristic.
For the prime-level bounds of Kedlaya and Medvedovsky
and Taylor see Section~\xref{I.1}{sec:normal}.

\begin{proof}
Apply Theorem~\ref{th:oddorder} with \(n=3\) and the unramified
cubic character of Section~\xref{I.1}{sec:negative}. Number the exceptional
residue second. Since \(S_0+S_1+S_2=0\), the two patterns both
give \(\mathsf D_{\eta}=S_{\rm exc}\) and \(a=1\). The dyadic Frobenius matrix
\(G\) is zero for \(171\) and equals \(\mathsf D_{\eta}\) for \(575\). Thus
\(\lambda=0\) in both cases. At a level prime \(t_1=1\).
The norm of the unit modulo \(p\) is its simple residue times
the square of its ramified residue. Its norm being \(-1\),
the simple nonsquare bit is \(\xi(p)\). Hence
\[
      d_p=\xi(p)+\epsilon_p,\qquad b=\sum_{p\in I}\epsilon_p .
\]
The two alternatives of the theorem both reduce to \(b=1\).
This explains the need for the correction in \(b\). With three
distinct residues the same cancellation holds but \(\lambda=1\)
for \(135\), so the \(m=4\) test instead requires \(b=0\).

For the binary presentation take the order-three lift itself
for \(R\), with matrix
\(\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)\).
Use \(F'=F\) for \(171\) and \(F'=F(I+H)\) for \(575\).
In the latter case \(G=\mathsf D_{\eta}\), so this removes the nonscalar first
order. It preserves determinant, trace and the ordered equations
by \(H^2=0,\ FH=T^{-1}H,\ \Tr H=0\). It also preserves the
class image and the genus degree. In the system above use \(F'\)
in \(V,X,Z,\mathsf D_F\), with \(Z=1+T_2/V\), before the optional cyclic
change of \(Z\). In particular \(X^2J\subset\mathfrak nJ^2\)
by the congruences with \(\lambda=0\).

All trace coordinates are now binary. Take \(Y_i=T_{\ell_i}+1\)
with the good primes inert in the cubic and reading \(d_i\)
up to inversion, or \(Y_0=X\) if \(d_0=c\). The \(Y_i\) give
the truncated polynomial presentation of the descended class
algebra by faithful scalar extension. The matrix normalisation
uses the binary basis \(I,R,D_*,RD_*\). Thus the system and its
unique solution descend to \(\F_2\), even though descent on the
original group basis includes inversion.
\end{proof}

\subsection{A closed presentation with one higher cyclic factor}\label{sec:single}

\begin{corollary}[One higher cyclic factor]\label{prop:elim}
Suppose \(D=-N\) and \(d\ge1\). Assume the following field conditions.
\begin{enumerate}
\item \(P\simeq C_m\times C_2^{d-1}\), \(m=2^f\ge4\), and \(c\)
has order \(m\). In this corollary write \(n=m/2\).
\item The cubic class number is odd and a fundamental unit of norm
\(-1\) has residues \(1,1,7\) modulo 8 above 2 in some order.
\item The \(d+1\) level rows in \(\mathcal Y\) are independent.
\end{enumerate}
Then
\[
 A\simeq E_{d-1}\otimes_{\F_2} B[X]/(X^2+W+W^2)
\]
where the complete presentation of \(B\) on \(W,Z,a,b\) is
\[
 \begin{gathered}
 W^{n+1}=W^nZ=0,\qquad Z^2=WZ+W^2,\\
 Wa=Wb=Za=Zb=0,\qquad a^2=b^2=W^n .
 \end{gathered}
\]
In particular \(ab,W^n\) are independent. The length is
\(2^d(m+4)\), the type three and the Hilbert series
\[
 (1+z)^d\left(\sum_{j=0}^{m-1}z^j+2z+z^2+z^m\right).
\]

The refined map of Theorem~\xref{I.1}{th:comparison} is an isomorphism.
\end{corollary}

\begin{proof}

Choose a set \(I_0\) representing \(c^{m/2}\). Its complement
represents the same class. Both sums of level rows kill the
positive genus divisors since \(c^{m/2}\in P^2\). The two sums
are independent by the row hypothesis and the sets are nonempty
and disjoint. They therefore span the plane of \(h_0,b_0\) in
Section~\xref{I.1}{sec:units}. At least one reads the unit nontrivially.
Corollary~\ref{th:position} gives the integral comparison, type and
\[
  \dim A=2|P|+8|P|/m=2^d(m+4).
\]
It remains to identify the generators and check that the closed
presentation attains this length.

\emph{Removing the elementary directions.}
The ramified classes span \(L_0=\operatorname{im}(P[2]\to G)\),
complementary to the line of \(c\). Choose \(d-1\) giving a basis
of \(L_0\). By Theorem~\xref{I.1}{th:twist-grading} killing their shifts
leaves the even parts \(C',A'\) for projection along \(c\), with
\(A=E_{d-1}\otimes A'\). On the target this kills a complement
to \(\langle c\rangle\) and leaves the cyclic group algebra. The last two
ramified classes agree there by the product relation and generate
the remaining 2-torsion. Both map to \(c^n\). Write \(u,v_0\) for
their shifts. The remaining grading on \(A'\) is by the line of
\(c\), with odd projection a derivation \(\partial\).

\emph{Three trace coordinates.}
The level rows together with \(z_0\) form a basis of \(\mathcal Y\)
by their restrictions to the genus divisors and the independence
hypothesis. Modulo the chosen \(d-1\) rows the remaining two span
the plane of \(h_0,b_0\). Number the exceptional unit residue second.
Then the inertia rows are \(h_0,h_0+b_0,h_0\), and the three
Frobenius rows are all \(z_0\). Write \(\mathfrak n=\m_{C'}\).
After applying the quotient to the representation, we have
\[
 H=\begin{pmatrix}h&k_{12}\\j&h\end{pmatrix},\qquad
 F=I+\begin{pmatrix}z&l\\g&z+s\end{pmatrix},\qquad
 s=\Tr F=T_2+T_2^{-1}.
\]
Thus \(h,j,z\) represent \(h_0,b_0,z_0\) and
\(k_{12},l,g,s\in\mathfrak n^2\). This only uses the row surjection.

Choose \(R\) of order three lifting a residual 3-cycle by raising
a lift to a sufficiently large power of two in the finite
image. This kills its genus degree. It comes from the quadratic
subgroup and has trace 1 since \(R^2+R+I=0\). Put
\[
 v=\Tr(FR),\qquad w=v+1,\qquad E=T_2+v .
\]
Thus \(v,T_2\) both have degree \(c\bmod P^2\), and
\(w\equiv z\bmod\mathfrak n^2\).

In the cyclic target over \(\mathbb F_4\) put \(x=c-1\).
There \(F,R\) commute, \(F\) has trace \(c+c^{-1}\), and \(H\)
vanishes. This follows from the trace comparison above. The order-three element has eigenvalues
\(\zeta,\zeta^2\), so \(\theta(v)=\zeta c+\zeta^2 c^{-1}\) up to
interchanging them. Thus \(\theta(w)\equiv x\bmod x^2\). Powers
through \(m-1\) give a basis of the descended target by scalar extension.

Take \(a,b\) lifting the remaining two level rows and killing their
images in the dihedral quotient by subtracting combinations of
\(w^2,\ldots,w^{m-1}\), possible since \(\theta(u)=\theta(v_0)=x^n\).
For instance start with \(u,v_0\) themselves. The row bound gives
\(\mathfrak n=(w,a,b)\). For \(J=(a,b)\subset C'\) we have
\[
  u+a=w^n r+P_1,\qquad v_0+b=w^n r'+P_2,
  \qquad r,r'\in1+\mathfrak n,\quad P_i\in\mathfrak nJ .
\]
Indeed our specific subtractions have leading coefficient 1 at
degree \(n\), and one may take \(P_i=0\) for these choices.
Squaring the first equation gives \(w^m\in J^2\). Thus
\(C'/J\) has length at most \(m\), forcing equality and
\(J=\ker(\theta|_{C'})\). In particular \(\partial J\subset J\).
Moreover \(J\cap\mathfrak n^2=\mathfrak nJ\), by reducing the
pure polynomial in \(w\) modulo \(w^m\). Consequently \(J=(h,j)\)
by Nakayama and \(k_{12}\in\mathfrak nJ\).

\emph{Annihilating the kernel.}
The kernel in \(C'\) is the image of the original kernel,
since the class algebra is quotiented by the images of precisely
the same level shifts. Thus \(J^3=0\). In the notation of
Corollary~\ref{th:position} we may use the same order-three
lift for \(R\), so \(w=X/(1+X)\). The corollary gives
\(w^2J\subset\mathfrak nJ^2\), hence
\(\mathfrak n^2J\subset\mathfrak nJ^2\). Put \(e=T_2+1+z\).
The ordered equations give \(eh=k_{12}g,\ ej=hg\), so \(eJ\)
lies in \(\mathfrak n^2J\). As \(E+e=w+z\in\mathfrak n^2\),
we obtain \(EJ\subset\mathfrak nJ^2\) as well.

Now \(I=w^2J+EJ\) is a
\(\partial\)-stable ideal of \(C'\) since \(\partial E=E\).
For \(wq_0+q_1\in I\) with \(q_0\in J^2,q_1\in J^3\),
differentiate modulo \(\mathfrak nJ^2\). As
\(\partial w=1+w\), this gives \(q_0\in\mathfrak nJ^2\).
Consequently \(I\subset w^2J^2+J^3\subset JI+J^3\), giving
\(I\subset J^3\). Thus \(w^2J=EJ=0\). As \(w^m\in J^2\)
and \(\mathfrak n^2J^2=0\), squaring the level comparisons gives
\(w^{m+2}=0,\ a^2=b^2=w^m\).

\emph{An exact equation for Frobenius.} Diagonalise \(R\) over
\(\mathbb F_4\), using its two distinct constant eigenvalues.
Both off-diagonal entries of \(F\) are in \(J\) by commutation
modulo \(J\), and in \(\mathfrak n^2\) by its scalar first order.
Each therefore lies in \(J\cap\mathfrak n^2=\mathfrak nJ\), so
their product lies in \(\mathfrak n^2J^2=0\). Its diagonal
entries \(d_1,d_2\) satisfy \(d_1d_2=1\). From
\(s=d_1+d_2,\ v=\zeta d_1+\zeta^2 d_2\) we obtain over \(\mathbb F_2\)
\[
                     v^2+vs+s^2=1 .
\]
This choice of the trace \(v\) avoids a separate expansion at each
new class-group order. Set
\[
 W=s/v,\quad Z=1+T_2/v,\quad X=1+1/v .
\]
The first two are invariant. The equations give
\(X^2=W+W^2,\ Z^2=WZ+W^2\). In particular \(W\) is a polynomial
in \(X^2\), by iterating \(W=X^2+W^2\) until the last power vanishes.
It follows that \(WJ=ZJ=0\) and \(W^n=X^m=w^m\).

Replace \(a,b\) by invariant lifts in \(J\). For \(a=a_0+a_1\)
in even and odd parts take \(a_0+a_1/v\). This changes \(a\)
by an element of \(wJ\) and preserves its square. Likewise for \(b\).
They still generate \(J\), and \(C'\) is generated by \(w,a,b\) by the cotangent bound. The invariant presentation has \(W^nZ=0\) since \(W^n\in J^2\).
The proposed algebra surjects onto \(A'\), since \(v=1/(1+X)\)
recovers \(w\) and \(Z\) recovers \(T_2\). The relations for
\(B\) leave at most the \(m\) words \(W^i,W^i Z\) with \(i<n\)
and the four words \(W^n,a,b,ab\). The monic equation in \(X\)
at most doubles this number. Equality follows from the length
just proved and \(A=E_{d-1}\otimes A'\).

For the filtration take the words \(1,X,\ldots,X^{m-1}\) and
their products with \(Z\), then \(a,b,X^m,ab\) and their products
with \(X\). These span by the relations, and the length gives
independence. Reduction never lowers total degree in \(X,Z,a,b\),
using \(W=X^2+X^4+\cdots\) and \(X^mZ=0\). Tensoring with
\(E_{d-1}\) gives the asserted Hilbert series.
\end{proof}

At \(12599\) and \(23991\) the order \(m=16\) is the same,
but the extra \(C_2\) in \(P\) at \(23991\) doubles the
dimension from \(40\) to \(80\). At \(38519\) the cyclic group
\(P=C_{32}\) instead gives dimension \(72\). The computational
index lists the cubics. The program
\texttt{check\_one\_cyclic\_factor.py} verifies the class groups,
the order of \(c\), the unit residues and the level rows.

For \(m=4\) the two independent classes above are \(X^5,Xab\).
The proof uses no modular-symbol dimension or theta witness for
this independence.

\subsection{Which finite data determine the block?}\label{sec:transfer}

The calculation in Section~\ref{sec:reconstruct} gives a sufficient quotient of
the Galois group. Its markings matter. We specify them to
distinguish determining an algebra from recovering its inputs.

Let \(E\) be cut out by the truncated dihedral model \(\rho_0\)
in Corollary~\ref{th:position}. Let \(\Gamma\) be the Galois group
over \(\Q\) after adjoining to \(E\) square roots of all classes
of even valuation outside \(2N\). Use the following marks.
\begin{itemize}
\item Keep \(P,c\), its chosen generators and the model \(\rho_0\)
on \(\Gamma\), with the coefficient algebra identified by the
chosen trace parameters. Record their full dihedral
images and that of \(X\) in \(\mathcal D\), including the
orientations in the class model. Mark the elements for \(R,D_c\) and
the chosen good Frobenius elements.
\item Mark the local images at 2, the elements for \(\tau,\sigma\)
and which lift \(F'\) is used. Mark also the subspace of
binary characters on the dyadic image whose pullbacks are
unit classes. Equivalently require vanishing on the image of \(5\)
under local reciprocity.
\item For each level prime keep the images of wild inertia,
a tame generator and a Frobenius lift. Retain the subsets
\(I,I_i\) and their matching with the class data.
\end{itemize}

\begin{theorem}[Transfer from marked finite quotients]\label{th:transfer}
Within Corollary~\ref{th:position} the following assertions hold.
\begin{enumerate}
\item An isomorphism of the marked data above gives isomorphisms
of \(C,A\) preserving \(Y_i,h,j,Z\).
\item For transfer of the actual operators, start instead from
the field cut out by the \emph{full} dihedral model over
\(\mathcal D\). Perform the same Kummer adjunction twice,
using the new field at the second step. In this quotient
mark the dihedral model, inertia subgroups at the level
primes, and the homomorphism from \(G_{\Q_2}\) up to
conjugacy. An isomorphism respecting these marks identifies
the full blocks with \(T_2\) and their odd trace subalgebras.
It identifies the traces at any matched good Frobenius
elements, and the level operators for matched Frobenius
lifts at the corresponding level primes.
\end{enumerate}
\end{theorem}

\begin{proof}
A binary character of the dyadic image pulls back to a
quadratic character of \(\Q_2\). The unramified quadratic
extension is given by 5. Its norm subgroup consists of
elements of even valuation. By symmetry of the Hilbert
symbol the characters arising from unit square classes are
exactly those vanishing on the image of 5 under reciprocity.

Transport the cocycle along the first isomorphism. The
normalisation fixes its matrix coordinates. Uniqueness in
Corollary~\ref{th:position} identifies the two solutions, so
the level readings, \(k_{12},\mathsf D_F\) modulo the second layer and
\(X-\tilde x\) modulo that layer agree. The determinant and
the four ordered equations give identical presentations,
including \(Q_X\). This preserves the ordinary coordinate
\(Z\). Recovering \(T_2=V(1+Z)\) also requires the value of
\(V\) beyond its square and its first-layer reading.

For the second assertion use the universal pair modulo 2,
which lives over \(A\) by Corollary~\ref{th:position}. Its
reduction modulo \(J\) is the dihedral model by the trace
pairing. The kernel over this model lies in \(1+M_2(J)\),
with successive elementary abelian quotients modulo
\(1+M_2(J^2)\) and then 1, since \(J^3=0\). Thus the two
Kummer steps suffice. At each step a quadratic extension
unramified outside \(2N\) has even valuations away from these
places. The entire tower is Galois over \(\Q\).

Pull the universal pair across the marked isomorphism.
In characteristic two the fixed cyclotomic determinant reduces
to one. The inertia traces agree, and the actual local
representation at 2 is unchanged up to conjugacy. Thus
finite flatness and both refined equations hold with the
same parameter. Universality gives a map of blocks in the
opposite direction. The inverse transport gives its inverse
by uniqueness, aligning the residual bases. The odd
subalgebras are generated by all group traces by Chebotarev.
The parameter reduces to \(T_2\), and the free coinvariant
lines recover the matched level operators.
\end{proof}

The second marking is finite. For instance one can record
the images of generators of the relevant local quotient
together with its quotient map. An abstract local subgroup
alone would not test finite flatness. The assertion gives
sufficient data, without claiming their recovery from the
block or an integral transfer.

\Needspace{10\baselineskip}
\subsection{Two characters of the same extension}\label{sec:orbits}

\begin{theorem}[Two actions at one level]\label{th:orbit17}
Let \(N=354871=11\cdot32261\). Take the two orbits of
order-17 characters of the class group of \(k_0=\Q(\sqrt{-N})\),
up to inversion and coefficient Frobenius. Both cut out the
same extension. Both blocks over \(\F_{16}\) have length 16
and type three, with \(\dim C=12\). Put \(t=\bar T_7\)
and \(Y=T_7/t+1\). Then
\[
\begin{array}{c|c|c}
 \text{minimal polynomial of }t&
 \operatorname{rank}(Y^2:J/J^2\to J^2)&
 \dim\mathfrak m_A^2/\mathfrak m_A^3\\\hline
 T^4+T+1&0&5\\
 T^4+T^3+T^2+T+1&4&4
\end{array}
\]
The same ranks hold for \(X^2\) after scalar extension.
Even the unmarked algebras stay distinct over the algebraic closure.
\end{theorem}

\begin{proof}
\emph{The field and the marks.}
See \texttt{check\_order17\_orbits.py} for the finite calculations. The quadratic class group
is cyclic of order 476. In one choice of generator the
exponents at \(2,32261,7\) are \(17,238,453\), respectively.
Thus all order-17 characters kill the dyadic class, \(P=\langle
c\rangle\) has order four and \(I=\{32261\}\) represents \(c^2\).
Since \(2^4=-1\bmod17\), the sixteen faithful characters
of this quotient give two orbits.

Appendix~\ref{app:certificate} identifies the reflection field,
proves its class number odd and specifies the ordering of its
seventeen embeddings. It uses no Hecke data. We now hold this
field and its unit fixed.

\emph{Changing only the character.}
The square of Frobenius at 7 moves one edge. Take it as \(r\)
and write \(z=\zeta^2\), so \(z+z^{-1}=t^4\).
The first unit of the checker has the following residues
modulo eight in the polygon order of the certificate.
\[
                  1,7,5,3,5,5,1,5,5,5,1,1,1,1,3,1,1 .
\]
At 32261 precisely distances five and six give nonsquares.
The checker uses the same quadratic factor to order the
dyadic roots and the pairs at the ramified prime. For
\(E=(\mathsf D_{\eta})_{12}, H=G_{12}\) put \(A_0=E^{17}\). Inversion on the
roots is sixteenth powering. Thus
\[
 \lambda=(EH^{16}+HE^{16})/A_0,\qquad
 b=(z^5+z^{-5}+z^6+z^{-6})/A_0^8 .
\]
Reducing modulo the two factors of \(\Phi_{17}\) in the order
of the table gives
\[
\begin{array}{c|c|c|c}
 \text{polynomial of }z & A_0 &\lambda& b\\\hline
 T^8+T^5+T^4+T^3+1&z^6+z^5+z^2+1&0&z^7+z^4+z^3+z^2+z+1\\
 T^8+T^7+T^6+T^4+T^2+T+1&z^5+z^4+z^2&A_0&1
\end{array}
\]
Both rows have \(A_0\ne0\), \(b\ne0\) and \(b\ne\lambda\).
Theorem~\ref{th:oddorder} applies with \(m=4\). The class of
\(7\) generates \(P\) since its exponent \(453\) is odd. Thus the
two columns of the action of \(Y^2\), in the bases \(h,j\) and
\(hj,j^2\), are those of
\[
                \lambda\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
In particular, under these cyclic hypotheses the rank is zero
exactly when \(EH^{16}=HE^{16}\), equivalently \(H/E\in\F_{16}\).
Otherwise the displayed matrix is invertible over \(L\) and the
rank is four since \(\dim L=2\). The hypothesis on \(b\) ensures
the presentation applies. It is \(\lambda\) that distinguishes
the actions.

To forget the operators, take the quadratic parts of the cyclic
presentation. Since \(b\ne0\), the equation \(X^4=b^2j^2\)
kills \(j^2\) modulo \(\m^3\). In both rows \(h^2,Zh,Zj,Z^2\)
also vanish there. The equations for \(X^2h,X^2j\) kill \(hj\)
precisely when \(\lambda\ne0\). No further quadratic parts arise,
since every defining relation starts in degree at least two.
Thus the common surviving monomials are
\[
                       X^2,\ XZ,\ Xh,\ Xj .
\]
Only the first row retains \(hj\) as a fifth quadratic class.

In the second row \(hj\) has radical order \emph{exactly} three.
Work in the polynomial ring truncated after degree three.
Give a linear functional the values
\[
             hj\longmapsto 1,\qquad
             X^2h,\ X^2j\longmapsto\lambda
\]
and zero on every other monomial. It kills both relations
for \(X^2h,X^2j\), since it kills \(j^2\). It also kills
the other defining relations and all positive-degree multiples
of the relations. Indeed none of their quadratic terms divides
\(X^2h\) or \(X^2j\), and the other cubic terms involve
\(Z\) or belong to \((h,j)^3\). Thus the functional descends
to \(A/\m^4\) after scalar extension and detects \(hj\).
This proves the distinction in Section~\ref{sec:intro} from
the field alone.
\end{proof}

\paragraph{A modular-symbol calculation of the quadratic dimensions.}
We check the last column independently of the unit and length calculations. In
\texttt{check\_354871\_symbols.py} the relative Manin space
has binary dimension \(64525\). Both elliptic stabilisers are
excluded at \(11\). Cut successively by the primary spaces for
\(T_2+1,T_3\) and the product of the two displayed quartics
at \(T_7\). The dimensions are \(1369,265,256\).
Here \(3\) is inert in the quadratic field and \(2\) has
trivial residual Frobenius. The last cut removes the boundary.
Each quartic leaves dimension \(128\).

On either space \(T_7^{256}\) generates the residue field
inside the operator algebra. Subtract the corresponding
field values from the operators at \(2,3,5,7,11,13\).
The shifted products with field scalars span binary dimension
\(64\), attaining half the homology dimension. Indeed the
primary summand lifts integrally by idempotent lifting and
in characteristic zero the two conjugate copies give this
upper bound by coefficient duality. Thus the local image is
the full reduction, as in Appendix~\xref{I.1}{app:symbols}.
Spanning successive radical powers gives, in table order,
\[
            (1,4,5,3,2,1),\qquad (1,4,4,3,3,1)
\]
over \(\F_{16}\). This checks the unmarked distinction.
The ranks on \(J\) and the position of \(hj\) use the
arithmetic identification above.

\subsection{Four blocks from the same calculation}\label{sec:examples}

Changing the character can alter the algebra at a fixed level.
Conversely, changing even the order of the character can leave
the algebra unchanged. The last row below gives a separate test
of the prediction by modular symbols (Appendix~\ref{sec:pencil}).

\begin{corollary}[Four dihedral blocks]\label{cor:dihedral}
Use the characters of the indicated orders from the fields
in the proof. Write \(t=\bar T_v\) and \(Y=T_v/t+1\).
\[
\begin{array}{c|c|c|c|c|c|c|c}
 N& n & k & v & m &\dim C & \dim A &Y^2J\\\hline
 2631&3&\F_2&5&16&24&40&J^2\\
 12599&3&\F_2&3&16&24&40&0\\
 6527&5&\F_4&7&16&24&40&0\\
 17831&7&\F_8&17&4&12&16&J^2
\end{array}
\]
All four have type three and the refined integral comparison.
Over \(\F_{16}\), the blocks at 12599
and 6527 are isomorphic as algebras. The block at 2631 stays
distinct over every common extension.
At 6527 put \(Q_7=T_7^2+T_7+1\). In the Hecke algebra
\[
 T_5^2=Q_7^{16},\qquad Q_7^{17},\ Q_7T_5(U_{107}+1)
                      \quad\text{are independent}.
\]
At 17831 put \(B=U_{1621}+1+Y^2\). Then \(Y^5,Y^3B\)
are independent.
\end{corollary}

\begin{proof}
Here are the field inputs, reproducible by
\texttt{check\_dihedral\_fields.py}. For the last two rows take
the reflection fields defined by
\[
 \begin{aligned}
 &x^5-x^4+13x^3+9x^2-14x-40,\\
 &x^7-2x^6+38x^5-140x^4+217x^3+14x^2-128x-1408 .
 \end{aligned}
\]
Their groups are dihedral of orders 10 and 14, with one
real embedding and field discriminants \((-N)^{(n-1)/2}\).
Both class numbers are one. Inertia at each level prime
is a reflection. Indeed these primes are prime to the group
order and a nontrivial rotation would have discriminant
exponent \(n-1\). Thus the quadratic subfield is \(k_0\)
and the cyclic extension is unramified. The quadratic class
groups are cyclic of orders 80 and 140. The exponents of the
primes over \(2,p,v\) in a choice of generators are
\((5,40,39),(7,70,89)\), respectively, with \(p=61,1621\).
In particular \(I=\{p\}\) works for the class condition,
and every primitive character gives this same extension.

For the reproducibility of the local readings the checker
gives a norm-one unit in each power basis. Fix the polygon
of embeddings by taking a quadratic factor over the reflection
field. Its two roots are the neighbours of the chosen vertex,
and conjugating gives all edges. Since \(n\) is prime these
edges form one polygon. Use the same factor locally at all
places. The dyadic residues in cyclic order, followed by
the nonsquare bits at \(p\) in order of distance from the
simple prime, are
\[
\begin{array}{c|c|c|c|c}
 N&(u_i\bmod8)&(\nu_{p,i})&\lambda& b\\ \hline
 6527 &(1,3,7,7,3)&(0,0,1)&0&t_2\\
 17831&(1,3,7,7,3,3,3)&(0,1,1,0)&t_2+t_3&t_1+t_2
\end{array}
\]
For example, at 1621 the simple root is 436 and the double
roots at distances one through three are \(249,308,847\).
The factor at 436 reduces to \((x-249)^2\).
At both levels \(\mathsf D_{\eta}=\sum_{i\ne0}S_i=S_0\), so \(a=1\).
At 6527 the two Frobenius bits at distance one are equal.
At 17831 exactly the pairs at distances two and three
have unequal bits. The \(t_i\) for distinct positive distances
are distinct and nonzero. Thus Theorem~\ref{th:oddorder}
applies, including the inequality at \(m=4\).

In both examples \(Y^m=X^m=b^2j^2\). Indeed the parameter
change has leading coefficient one, \(X^{m+2}=0\), and
\((\mathfrak nJ)^2=0\) since \(Y^2J^2=0\). Also
\(\xi(p)=0\), so \(U_p+1+Y^{m/2}\equiv b j\bmod\mathfrak nJ\).
At 17831 this gives
\[
             Y^3B=b\lambda Y(hj+j^2),\qquad
             Y^5=b^2 Yj^2 .
\]

Here \(b\lambda\ne0\) by the unit calculation. In the free
second layer, \(Yhj\) and \(Yj^2\) are independent over the
coefficient field because \(1,Y\) form a basis of \(L\) after
scalar extension. The two displayed products are related to
them by an invertible triangular matrix.

At 6527 the rotation at 7 moves a vertex by distance two,
so \(t=t_1\) and \(b=t_2=t^2\). At 5 the simple root is zero
and the adjacent pair has polynomial \(x^2+x+2\).
Only this pair has nonsquare unit. Thus \(T_5\in J\) reads
\(t j\) modulo \(\mathfrak nJ\). Since \(t^2+t+1=0\),
\[
 T_5^2=(t/b)^2Y^{16}=tY^{16}=Q_7^{16},\qquad
 Q_7=tY+t^2Y^2 .
\]
The element \(U_{107}+1+Y^8\) lies in \(J\) and has
\(h\)-coefficient one since \(107\equiv3\bmod4\).
The correction \(Y^8\) kills \(J\). Hence \(Q_7T_5(U_{107}+1)\)
has nonzero \(Yhj\)-coefficient, while \(Q_7^{17}\) spans
the line of \(Yj^2\). Both independence assertions now
follow from the second layer basis.

For the first two rows take the cubics \(x^3-x^2+14x-8\)
and \(x^3+23x-8\) of Section~\xref{I.1}{sec:units}. Both have class number one.
Their quadratic class groups have orders \(48,144\) and are
cyclic. For \(p=877,293\) respectively the exponents at
\(2,p,v\) are \((3,24,35),(3,72,137)\). The norm \(-1\)
units have patterns \(135,117\). In each case centre the
polygon at the unique odd inertia bit. Thus \(a=1\), and
\(\lambda\) is the sum of the other two Frobenius bits, giving
one and zero respectively. At \(p\) the simple and ramified
bits are \(0,1\), so \(b=1\) in both cases. This proves the
first two rows and brings pattern \(135\) into the reconstruction.

For \(\lambda=0\) replace \(j\) by \(bj\) in the cyclic
presentation to remove \(b\). This identifies the algebras at
12599 and 6527 over \(\F_{16}\), which contains the third
and fifth roots of unity.
The coefficient of degree two in the radical Hilbert series
is five when \(\lambda=0\) and four at 2631. Indeed the
quadratic parts of the relations always kill
\(h^2,j^2,Zh,Zj,Z^2\), and kill \(hj\) exactly when
\(\lambda\ne0\). There are no linear relations.
\end{proof}

Proposition~\ref{prop:pencil} extracts the same pair of
products from the Hecke action on plus modular symbols at
\(17831\). It needs neither the unit calculation nor the
predicted dimension to isolate the system.

\subsection{Geometric classification in the cyclic case}\label{sec:geometric}

\begin{corollary}[Cyclic classification]\label{cor:geomclasses}
In Theorem~\ref{th:oddorder} with \(P=\langle c\rangle\),
the data \(m,\lambda,b\) determine the geometric algebra
independently of the character order. For fixed \(m\ge8\)
only the vanishing of \(\lambda\) matters. The two cases both
occur at \(m=16\).

\end{corollary}

\begin{proof}
The determination by these data follows from the cyclic presentation.
Scale \(X\) by \(d\ne0\) and \(h,j\) both by \(v\ne0\).
The new coefficients are \(d^2\lambda/v,d^{m/2}b/v\).
Indeed \(W\) is a polynomial in \(X\) with leading term \(X^2\)
after replacing \(j^2\) by \(X^m/b^2\) when \(m\ge8\).
The transformed polynomial \(W'\) is \(UW\) for a polynomial
unit with constant term \(d^2\), by division after removing
\(X^2\). Replace \(Z\) by \(UZ\). Since \(X^2j^2=0\), this
gives exactly the transformed ordinary equation. Normalise
\(b\) to one and, when nonzero, \(\lambda\) to one over the
algebraic closure, using \(d^{m/2-2}=\lambda/b\) in the latter
case. The degree-two Hilbert coefficients distinguish the two
possibilities by Corollary~\ref{cor:dihedral}, which also gives
the examples.

\end{proof}

\section{Class groups and units}\label{ch:7}\label{sec:products}

\subsection{The cost of extra cubic classes}

\subsubsection{How many generators can one prime require?}\label{sec:normplane}

At squarefree level Corollary~\xref{I.1}{cor:growth} makes the embedding
dimension unbounded by increasing the number of level primes.
At prime level Kilford and Wiese \cite[\S5]{I.3-KW} observed dimensions
\(3,4,5\). Theorem~\xref{I.1}{th:oct} reduces their boundedness question
in the negative cubic family to bounding the cubic \(2\)-class rank.
We give a prime-level example requiring at least fourteen generators.
Thirteen directions come from unramified class characters,
one more from \(T_2-1\). Values of a binary cubic and quadratic
residue tests at small primes certify the thirteen. The lemma
below explains why this search can detect every class character
and what it leaves unmeasured.

For an algebraic integer \(\theta\) with \(K=\Q(\theta)\), consider
nonzero \(a-b\theta\) with \(a,b\in\Z\), square norm, even finite
valuations and dyadic unit parts \(1\bmod4\). These conditions make
the associated quadratic character everywhere unramified and split
at the real place. For a finite list form a binary matrix with
rows indexed by the list. A column at a good rational prime of type
\((1,2)\) evaluates each character at its degree-two prime.
At a place of even valuation read the unit part.

\phantomsection
\begin{lemma*}[A common plane for the class characters]\label{lem:normplane}
In Theorem~\xref{I.1}{th:oct} the maximum rank of these matrices,
allowing the generator, list and primes to vary, is \(\rho_K\).
One generator suffices for all characters simultaneously.
A nonsingular minor of size \(s\) gives \(s\) independent good
Hecke shifts in the cotangent space, independent also of \(T_2-1\).
\end{lemma*}

\begin{proof}
The rank bound and independence follow by evaluating the quotient
of Theorem~\xref{I.1}{th:oct}. The degree-two classes span, as proved
there. It remains to put all the characters into one plane.
We give the short trace-form argument, including the needed
special case of Hecke's theorem on the different. We use that
a nonsingular rational ternary form is isotropic if it is so at all
but one place. Also, two such forms with identical isotropy at all
but one place agree there on isotropy. Indeed diagonalisation
reduces the local test to a Hilbert symbol, whose product is one
\cite[Proposition 14.2.1 and \S14.3]{I.3-VQ}.

Write \(\mathfrak P\) for the ramified prime of \(K\) above \(N\).
The different is \(\mathfrak P\) by tame ramification. To see that
its class is a square, let \(\alpha\) represent an unramified
quadratic character split at infinity. Compare
\(q_\alpha(y)=\Tr_{K/\Q}(\alpha y^2)\) with \(q_1\).
At odd primes away from \(N\), remove local squares to make
\(\alpha\) a unit. The trace lattice is unimodular, so its
reduction has a nonsingular zero and Hensel applies.
At infinity the complex factor gives isotropy. At \(2\) the
three square classes are \(1\) or \(5\) with square product.
The forms are isometric since \(\langle5,5\rangle\simeq
\langle1,1\rangle\) by the two columns \((1,2),(-2,1)\).

Thus the isotropy tests agree at \(N\). Locally \(K\) is the
product of \(\Q_N\) and \(\Q_N(\sqrt{-N})\).
The simple component of \(\alpha\) is square by the norm, and
a rational unit \(b\) represents the ramified component.
The form is \(\langle1,2b,-2Nb\rangle\). It is isotropic exactly
when \(-2b\) is square modulo \(N\), by reduction of a primitive
zero and Hensel lifting. Comparison with \(b=1\) forces \(b\)
square. Every character therefore kills \([\mathfrak P]\).

Choose \(d\in K^\times\) with \((d)=\mathfrak P^{-1}\mathfrak a^2\).
For every such \(\alpha\), including \(1\), the ternary form
\(\Tr(d\alpha y^2)\) is isotropic at infinity and at every odd
prime. Indeed, after removing local squares the coefficient
generates the codifferent, so the trace pairing is unimodular
even at \(N\). The all-but-one test gives a nonzero rational
zero \(y_\alpha\in K\). The plane
\[
 y_1^{-2}\ker\bigl(z\mapsto\Tr(dz)\bigr)
\]
contains \(1\) and \(\alpha(y_\alpha/y_1)^2\) for every character.
Complete \(1\) to a basis with an integral \(\theta\).
It generates the cubic field. Clearing denominators by rational
squares proves the assertion.
\end{proof}

\phantomsection
\begin{corollary*}[Fourteen directions at one prime]\label{cor:fourteen}
Let
\[
 \begin{aligned}
 N&=9150211199044732107852562243564202986835133128423,\\
 F(Z)&=Z^3+5Z^2-3014625194819268192Z\\
     &\hspace{35mm}{}+2277342231454624604806748160 .
 \end{aligned}
\]
The field of \(F\) satisfies Theorem~\xref{I.1}{th:oct} and has
\(\rho_K\ge13\). In the corresponding block \(T_2-1\) and the
following \(T_\ell\) are independent modulo the radical square:
\[
      \ell=5,29,53,59,61,67,71,73,79,89,101,103,113 .
\]
In particular \(e(A)\ge14\) and \(\dim A\ge28\).
\end{corollary*}

\begin{proof}
The following certificate is replayed by
\texttt{check\_prime\_fourteen.py}. It proves primality by the
Lucas criterion. The cubic is irreducible modulo \(7\) and has
discriminant \(-1824^2N\), with \(1824=2^5\cdot3\cdot19\).
At \(2,3,19\) there is a simple root modulo the prime. The remaining
quadratic algebra has square class of discriminant \(-N\), so
it splits at \(2,3\) and is unramified nonsplit at \(19\).
Thus the field discriminant is \(-N\).

For a root \(\theta\), take the seventeen elements
\(4n-d^2\theta\) given by the pairs \((n,d)\) below. They come
from the abscissae \(n/d^2\) in Rubinstein's Mestre data
\cite{I.3-RubData}. Only the displayed integers are needed.
\[
\begin{array}{rr|rr|rr}
n&d&n&d&n&d\\ \hline
128328863922&1&-670899675318&61&281278494&1\\
7626258134&1&-1533106462296&55&317563059&1\\
1296264336&1&-398265942283&28&779886054&1\\
366200171266&25&50675795&1&-82452714759&16\\
347293522504&57&139274954&1&-879413016&5\\
-141229203246&49&236367728&1&&
\end{array}
\]
Read down each pair of columns. All norms are positive squares.
Outside \(2,3,19\) the order is maximal and the two coefficients
are coprime locally. A prime dividing a linear value must come
from a single linear factor, so its valuation is even, also at \(N\).

On the binary space of products take all valuation parities above
\(2,3,19\) and the bits of the dyadic unit parts modulo four.
As masks with the first entry least significant the distinct
nonzero rows are
\[
               89343,\quad94866,\quad127205,\quad69005 .
\]
These have rank four. At \(19\) the valuation on the quadratic
component is half the norm valuation left after removing the
linear component. At each displayed good prime there is one
linear and one quadratic factor. Test squareness on the latter
by taking the quadratic residue bit of the finite-field norm.
Appending the thirteen rows to the four masks gives rank
seventeen. Thus the good primes give an isomorphism on the
thirteen-dimensional local kernel. The products need no longer be linear.
Apply Theorem~\xref{I.1}{th:oct} directly to their characters.
At a transposition the residual trace is zero. The dimension bound uses the doubled
class quotient.
\end{proof}

\phantomsection
\begin{corollary*}[An upper bound for the tail]\label{cor:primetail}
Write \(A_K\) for the block of Theorem~\xref{I.1}{th:oct}.
Uniformly for \(X\ge3\) and integers \(d\ge4\),
\[
 \#\{K:\ |\operatorname{disc} K|<X,\ e(A_K)\ge d\}
 \ \ll\ \frac{X}{(2^{d-3}-1)\log X}.
\]
Here we count isomorphism classes of the eligible cubic fields.
The same bound holds for the number of distinct prime levels
supporting such a block.
\end{corollary*}

\begin{proof}
Recall the part of Heilbronn's correspondence used in
\cite[Corollary 7.12]{I.3-BG}. The proof of Theorem~\xref{I.1}{th:oct}
gives \(2^{\rho_K}-1\) distinct \(S_4\)-quartic fields of
discriminant \(-N\) with cubic resolvent \(K\). To check
distinctness, partition the four sign triples according to
one coordinate. The three partitions recover the three
embeddings of \(K\). The stabiliser of a partition acts on
its two parts by the original quadratic character, since
it fixes that coordinate index. This recovers the character
unambiguously as \(K\) has no nontrivial automorphisms.
For the count use
\(\rho_K\ge d-3\) and sum over resolvents. Bhargava and Ghate
\cite[Theorem 7.11]{I.3-BG} bound the total number of \(S_4\)-quartics
of prime absolute discriminant below \(X\) by \(O(X/\log X)\).
\end{proof}

\paragraph{The remaining growth problem.}
At the prime above, the thirteen independent characters give at
least \(8191\) quartics with one resolvent. Unbounded embedding
dimension here is equivalent to unbounded matrix rank in the lemma. This requires genuinely global input.
For complex cubic fields with finitely many local specifications,
Bhargava and Varma \cite[Theorem 1(b)]{I.3-BVrank} obtain mean
\(\#\operatorname{Cl}(K)[2]=3/2\). Thus at least half in lower
density have odd class number. A prime discriminant is a global
restriction outside that argument. Gillibert and Levin
\cite[Theorem 1.6]{I.3-GLrank} obtain rank at least eleven in a
family of complex cubics without requiring prime discriminant.
Nor does reflection by itself force growth. For the normal closure
\(E\) of \(K\), Lemmermeyer's decomposition
\cite[\S5, (5)]{I.3-Lemrank} gives
\(\operatorname{Cl}(E)_{(2)}\simeq\operatorname{Cl}(K)_{(2)}^2\),
since the quadratic factor has odd class number.
Finally an odd polynomial discriminant for a monic integral cubic
is impossible here. It would make the order maximal at \(2\)
and require three distinct roots over \(\F_2\).

Return to the hypotheses of Corollary~\ref{th:position}.
There is now enough sign freeness to determine the length.
With two independent class directions, which products depend
on more than the class group and the dyadic class?

We first keep the operators named. At \(26855\) a mixed product
is a nonzero pure power. Theorem~\ref{th:norm} then computes
products from a relative norm, and Theorem~\ref{th:markedD4}
reads local data back from them. Finally we forget the names.
Corollary~\ref{cor:twofactorlimit} distinguishes two algebras
with the same abelian data by the ranks of multiplication maps,
just as the pair at \(354871\) uses a count of quadratic products.

\subsection{Two directions at level 26855}\label{sec:mixed}

Consider the least \(N\) with \(D=-N\) odd and squarefree, 2 split
completely in the cubic field and
\(\dim_{\F_2} P^2/P^4=2\). It is
\[
 N=26855=5\cdot41\cdot131,\qquad K=\Q[x]/(x^3-x^2-30x-80).
\]
In \(C\) put \(J=\ker(\theta|_C)\), the kernel of the odd trace
map to the dihedral quotient. The accompanying prediction
\texttt{prediction\_26855.json} specifies \(w,z\) and the equality
\(w^{16}z^2=z^6\ne0\) before the Hecke calculation. We prove it by
first comparing the two powers and then using the free second
layer to prove nonvanishing. Differentiating a level operator
gives the stronger identity for \(z^4+w^{16}\). Here \(d\)
denotes a class above \(3\).

\begin{theorem}[A mixed power]\label{th:mixed}
For \(w=T_{23}+1\) and \(z=T_3T_{23}^4+1\) in the ordinary block,
\[
 0\ne w^{16}z^2=z^6\in J^2,\qquad w^{18}=z^8=0 .
\]
In fact \(z^4+w^{16}=z^2w^{16}=1+T_3^4\). Thus the two powers
\(z^4,w^{16}\) are linearly independent. The block has length
160 and type three. The common mixed class dies in \(A/(w)\) and \(A/(z)\). Over any field
extension there is no tensor product decomposition placing
these two operators in separate factors.
\end{theorem}

The identity rules out separating \(w\) and \(z\) in these
coordinates. The stronger assertion that no change of generators
can produce a nontrivial tensor decomposition requires a different
argument (Theorem~\ref{th:indecomp}).

\paragraph{Field computations.}
The field calculation uses \texttt{check\_field\_26855.py}.
Genus theory requires at least
three prime divisors and splitting requires \(N\equiv7\bmod8\).
Among the 704 squarefree integers in this range through 26855
with at least three prime divisors, 24 have 4-rank two and ten of
these have quadratic class number divisible by three. The checker certifies the
quadratic class groups with PARI/GP. The normal closure must give
an unramified cyclic cubic extension of the quadratic subfield
in which the prime above 2 splits, by the discriminant and splitting
conditions. Thus there must be a nonzero homomorphism from the
quadratic class group to \(\mathbb F_3\) vanishing on that prime.
Only 26855 passes. There the polynomial is irreducible of index two
in its maximal order, has field discriminant \(-26855\), and splits
over \(\mathbb Q_2\). The cubic class number is one. The quadratic
class group is \(C_{48}\times C_4\), so the cyclic cubic quotient
is unique, giving one cubic field up to isomorphism.

\paragraph{Choosing the lifts.}
Over \(\mathbb F_4\) the trace quotient is the group algebra of
\(P=C_{16}\times C_4\). Denote the map by \(\theta\).
Write \(c,d,r\) for the projected classes above \(2,3,23\),
respectively. The first two generate the direct factors, and
\(r\) is an odd power of \(c\). Up to choices of primes the
coordinates returned by the checker are
\[
\begin{array}{c|cccccc}
 \text{prime}&2&3&23&5&41&131\\\hline
 \text{class}&(13,1)&(12,1)&(7,3)&(0,2)&(8,0)&(8,2)
\end{array}
\]
In particular the last three entries are \(c^8d^2,c^8,d^2\).
Both 3 and 23 have degree three in the cubic field. Their traces
map to \(\zeta g+\zeta^2g^{-1}\), with \(\zeta\) a primitive
cube root and \(g=d,r\), allowing inversion. Thus \(\theta(w)\)
generates the augmentation ideal of \(\mathbb F_4[\langle c\rangle]\),
and \(\theta(z)\) is a second parameter with linear term \(d-1\).
We have
\[
    \theta(T_{23}^8)=c^8,\qquad
    \theta(T_3^2)=d^2,\qquad
    \theta((1+z)^2)=c^8d^2 .
\]
The correction \(T_{23}^4\) in \(1+z\) lines up its square with
the ramified class at 5. There are now three elements of \(J\),
\[
       a=U_{131}+T_3^2,\quad b=U_{41}+T_{23}^8,\quad
       b'=U_5+(1+z)^2 .
\]
Since all \(U_p^2=1\),
\[
           b^2=w^{16},\qquad (b')^2=z^4,\qquad
           z^4=a^2+b^2+a^2b^2 .\tag{*}\label{eq:mixedpowers}
\]

\begin{proof}
\emph{The equality and vanishing bounds.}
Put \(\mathfrak n=\mathfrak m_C\). In the basis
\((-1,\eta,5,41,131)\), where \(\eta\) is a fundamental unit of
norm \(-1\), the level rows at 5 and 41 are both \(01000\),
and that at 131 is \(10001\). Write \(j_0,h_0\) for these two
distinct rows, respectively. They are the rows of \(b,b'\) and
of \(a\), since the good powers in those expressions are squares.
They annihilate the positive genus divisors \(5,41\).
The good rows of \(w,z\) restrict there to independent functionals,
by the two Legendre symbols at 23 and 3. Thus these four rows
span the dimension-four formal space modulo the discriminant.
The cotangent bound gives \(\mathfrak n=(w,z,a,b)\).

In \(C/(a,b)\), \((*)\) gives \(w^{16}=z^4=0\). This gives an upper
bound of 64, attained by the dihedral quotient. Consequently
\(J=(a,b)\) and \(J\cap\mathfrak n^2=\mathfrak nJ\). For the
intersection, any pure polynomial in \(w,z\) in the kernel belongs
to \((w^{16},z^4)\) by the 64 independent quotient words, and both
powers lie in \(J^2\). In particular
\[
                         b+b'\in\mathfrak nJ.          \tag{**}\label{eq:mixedfirst}
\]
For the desired equality it remains to show that \(z^2\) kills
squares of elements of \(\mathfrak nJ\).

The unit residues modulo 8 are \(1,1,7\). Number the exceptional
entry second, so the inertia rows are \(h_0,h_0+j_0,h_0\).
The three Frobenius rows coincide. With the local elements of the
ordinary proof, write
\[
 H=\rho(\tau)-1=\begin{pmatrix}h&k\\ j&h\end{pmatrix},\qquad
 F=\rho(\sigma)=1+\begin{pmatrix}v&l\\g&v+s\end{pmatrix},
 \qquad e=T_2+1+v,\quad s=\operatorname{tr}F .
\]
The inertia entries belong to \(J\) by trace comparison. Their
first-order rows give \(h+a,j+b,k\in\mathfrak nJ\), hence
\(J=(h,j)\).

The class at \(41\) is \(c^8\), and its row \(01000\) gives
\(\epsilon_{41}=1\). Corollary~\ref{th:position} applies with
\(I=\{41\}\) and \(m=16\). We obtain \(J^3=0\),
\(T_2J\subset J\) and the integral comparison. In the class
quotient \(\theta(w)^2\) generates the same ideal as \(c+c^{-1}\),
since \(\theta(w)\) is a parameter on the cyclic factor. Hence
\[
 L=\F_2[w,z]/(w^2,z^4),\qquad w^2J^2=z^4J^2=0 .
\]
Here \(L\) acts on both layers, and \(z^4\) already lies in \(J^2\)
by \eqref{eq:mixedpowers}. Also \(w^2J\subset\mathfrak n J^2\), since modulo
\(J\) we have \(w=X\) times a unit in the cyclic class algebra,
and squaring the error contributes nothing on \(J\).
Write \(b+b'=wA_1+zA_2+A_3\) with \(A_1,A_2\in J,\ A_3\in J^2\)
by \eqref{eq:mixedfirst}. In characteristic two
\[
             z^2(b+b')^2=z^2w^2 A_1^2+z^4 A_2^2+z^2 A_3^2=0 .
\]
It is important here to square the element. Expanding the entire
ideal \(\mathfrak n^2J^2\) would also introduce \(wzJ^2\).
Substitution from \eqref{eq:mixedpowers} proves
\(w^{16}z^2=z^6\). Equation \eqref{eq:mixedpowers} also gives the two asserted
vanishing bounds since \(w^{16},z^4\in J^2\). This proves the
equality without using the dimension of the block.

\emph{Why the mixed class survives.}
By the two bases in Corollary~\ref{th:position}, \(h,j\) and
\(hj,j^2\) freely generate the respective layers over \(L\).
The congruences \(a\equiv h,\ b\equiv j\bmod\mathfrak nJ\)
give the same bases after reduction modulo the radical of \(L\).
The two changes of basis are therefore invertible. In particular
\[
                  J^2=L\,ab\oplus L\,b^2 .
\]
In \(C\) its annihilator is exactly \((w^2,z^4,J)\), the kernel
of \(C\to L\). Multiplication by \(b\) identifies the basis
\(a,b\) of \(J/J^2\) with \(ab,b^2\). We obtain
\[
 z^2w^{16}=z^2b^2\ne0,\qquad
 \dim J=2\dim J^2=32,\qquad \dim A=160 .
\]

\emph{Differentiating a ramified level operator.}
Let \(\chi\) be the additive quadratic character of conductor 41
and let \(\partial=\partial_\chi\) be the derivation of Theorem~\xref{I.1}{th:twist-grading}.
Since 23 is a square modulo 41 and 3 is a nonsquare,
\[
 \partial w=0,\qquad \partial z=1+z .
\]
We will show
\[
                  \partial(b+b')\equiv b\bmod\mathfrak nJ .
\]

The level derivative in the theorem gives \(\partial U_5=0\)
since the local character at 5 is trivial.

At 41 choose a Frobenius lift \(\Phi\) with residual image 1.
Here \(-26855/41=-655\equiv1\bmod41\), so the residual local
quadratic field is \(\Q_{41}(\sqrt{41})\). Thus
\(\chi(\Phi)=0\), whereas \(\chi(\tau_{41})=1\).
The ramified term therefore gives
\(\partial U_{41}=\beta\) for the upper right entry of
\(\rho(\Phi)\) in the tame basis.

To read \(\beta\) to first order, use the cocycle matrix \(\mathsf M(v)\)
of Section~\xref{I.1}{sec:rows}, with the simple place numbered first. Its upper
right entry is \(v_1+v_3\). Since \(\Phi\) is residually trivial,
these entries of the vector are the Frobenius evaluations at
the simple and ramified places. Both have residue degree one.
Use representatives \((-1,\eta,5,-655,131)\) for these evaluations,
replacing 41 by \(D/41\) modulo the discriminant. All entries are
units at 41. The two rows are
\[
               00000,\qquad 01000 .
\]
Indeed the rational entries are squares. The unit is a nonsquare
at the ramified place by the level row, and a square at the
simple place since its norm is \(-1\), a square modulo 41.
Thus \(\beta\equiv b\bmod\mathfrak n^2\). Both lie in \(J\)
since \(\partial J\subset J\) and \(\partial b=\beta\).
The intersection formula and \(\partial b'=0\) give the desired
congruence.

\emph{Reading the square.}
In the expansion \(b+b'=wA_1+zA_2+A_3\) above, differentiating
modulo \(\mathfrak nJ\) gives \(A_2\equiv b\bmod\mathfrak nJ\).
Squaring now gives
\[
 z^4+w^{16}=(b+b')^2=z^2 A_2^2=z^2 b^2=z^2w^{16}\ne0 .
\]
Here \(w^2J^2=J^3=0\) removes the other terms and
\(z^2\) kills squares from \(\mathfrak nJ\). Thus \(z^4\)
and \(w^{16}\) are independent, since they are \(1+z^2\)
and \(1\) times the same free basis element. In particular
\(T_3^4+1=z^2w^{16}\) by \eqref{eq:mixedpowers}.
This proof uses the general dihedral quotient of Section~\xref{I.1}{sec:negative}
and no separate theta witnesses at this level.
\end{proof}

\subsubsection{Multiplication on the dihedral kernel}\label{sec:kernel}

There is still a multiplication problem even after the length
is known. The equation \(w^2J^2=0\) makes \(w^2\) act from one
layer to the next. To compute this action we restrict the Galois
representation to a real quadratic field. This turns the dihedral
representation into a scalar twist of the residual one modulo
\(w^2\), so that the row method works again, now over a sextic field.

\begin{theorem}\label{th:kernel}
At level 26855 put \(q=z^2\), \(L=\F_2[w,z]/(w^2,z^4)\).
For the odd trace kernel \(J\subset C\) of Theorem~\ref{th:mixed}
the \(L\)-linear map has matrix
\[
  w^2\colon J/J^2\longrightarrow J^2,\qquad
  \begin{array}{c|cc}
     &a&b\\\hline ab&0&0\\ b^2&0&0
  \end{array}
  \qquad
  (a=U_{131}+T_3^2,\ b=U_{41}+T_{23}^8).
\]
In particular \(C\) has length 96 and complete presentation
on \(w,z,a,b\) with relations
\begin{equation}\label{eq:odd96}
 w^2a=w^2b=0,\qquad b^2=w^{16},\qquad
 a^2=q w^{16},\qquad z^4=(1+q)w^{16}.
\end{equation}
In the full block \(A\), \(JA=J\). Choose an order-three lift
\(R\) as in Section~\ref{sec:single}, and use
\[
 \begin{gathered}
 V=\Tr(FR),\qquad X=1+1/V,\qquad Z=1+T_2/V,\\
 W=X^2+X^4+X^8+X^{16},\qquad \vartheta=(1+X)(1+z).
 \end{gathered}
\]
For \(A\) use the generators \(X,z,a,b,Z\). Replace \(w\) by \(X\)
in \eqref{eq:odd96} and complete the presentation by
\begin{equation}\label{eq:full160}
 Z^2=WZ+W^2,\qquad Za=q\vartheta ab,\qquad Zb=q(ab+\vartheta b^2).
\end{equation}
Thus \(T_2=(1+Z)/(1+X)\). The coordinate \(X\) belongs to \(C\).
\end{theorem}

\begin{proof}
\emph{The square-zero extension.}
Put \(M=J/J^2\). In \(C/J^2\) the quotient map to \(C/J\)
has a ring section given by \(w,z\), since \(w^{16},z^4\in J^2\).
As \(w^2M=0\), killing \(w^2\) in this split extension leaves
the whole kernel layer intact. Thus
\[
             C/(w^2,J^2)=L\oplus M,\qquad M^2=0 .
\]
This construction uses the odd trace algebra. We will use the
ordered ordinary equations in \(A\) to lift its consequences.

\emph{Choice of matrix coordinates.}
Use the rotation \(R\) and conjugation matrix units of
Theorem~\xref{I.1}{th:twist-grading} over \(\F_4\).
Then \(R\) is constant and \(H\) has degree-zero entries since
\(\tau\) is dyadic inertia. Modulo \(J\) this basis agrees with
the induced model up to a constant change, as \(R\) has trivial
2-class component and conjugation exchanges its lines.
Make the constant change to the residual basis of Section~\xref{I.1}{sec:rows},
with the exceptional dyadic place numbered second. We keep the
letters \(h,k,j,v,l,g,s,e\) in this basis. In particular
\(h+a,j+b,k\in\mathfrak nJ\) still hold.

\emph{Restriction to the kernel of the character at 41.}
Let \(F_0=\Q(\sqrt{41})\), \(K'=KF_0\).
On \(G_{k_0}\), for \(k_0=\Q(\sqrt{-26855})\), the two class
factors in the induced model are \(c^i d^j\) and its inverse.
In \(L\) we have
\[
 c=1+w,\qquad c^2=1,\qquad d^2=1+q,\qquad d^4=1 .
\]
Indeed \(r\) is an odd power of \(c\) and \(w\) generates the
augmentation ideal on that cyclic factor. The character at 41
is trivial on \(c\) and nontrivial on \(d\), so \(j\) is even
on \(G_{k_0}\cap G_{F_0}\). There the two factors coincide.
Complex conjugation fixes \(F_0\), giving the same scalar twist
description on all of \(G_{F_0}\). Hence over \(L\oplus M\)
\[
 \rho|_{G_{F_0}}=\lambda(1+\varphi)\bar\rho,\qquad
 \lambda^2=1,\qquad
 \varphi\in Z^1(G_{F_0},M\otimes_{\F_2}\mathfrak{sl}_2(\F_2)).
\]
Here \(\lambda\) uses the section above and the trace-zero
condition follows from the determinant. At 2 it is unramified
with \(\lambda(\sigma)=1+w\). Modulo \(q\) the same construction
works on all of \(G_{\Q}\), since then \(d^2=1\).

\emph{Which square classes can occur?}
The residual image over \(F_0\) is still \(S_3\) since the
quadratic subfield of the normal closure is imaginary. Apply
any binary linear functional on \(M\), including the scalar
extension in its underlying binary space. The permutation basis
\(n_i\) of Section~\xref{I.1}{sec:rows}, Shapiro and Kummer give a square class of
\(K'\). It has even valuations except possibly at the two simple
primes over each of 5 and 131.

Indeed there is no ramification away from \(2N\). At 41 the
inertia of \(F_0\) is killed since \(F_0\) is ramified quadratic
there and tame inertia acts by an involution. At 5 and 131
the field \(F_0\) splits. At a ramified cubic place inertia
uses the square of a tame generator, again killed by \(\rho\).
In both arguments the scalar character is also trivial on the
indicated inertia, by reduction to \(L\).

At 2 kill the scalar \(\lambda\) by the unramified quadratic
extension. The finite flat test (Lemma~\xref{I.1}{lem:flattest})
then shows that every binary coordinate
is a unit class. This descends because the extension is unramified.

\emph{The two residue identities.}
The field \(K'\) has signature \((2,2)\) and class number one.
Thus we need just eight columns, from \(-1\), three fundamental
units and generators of the four simple primes. The following
table gives their residues modulo 8, one digit per column.
Write \(\xi\) for the root of the cubic polynomial defining \(K\).
The checker \texttt{check\_kernel\_26855.py} certifies the class
number and checks the identities for both signs of \(\sqrt{41}\).
\[
 \begin{array}{c|r|c|cc}
 i&\xi\bmod256&\eta\bmod8&\sqrt{41}\equiv3&\sqrt{41}\equiv5\\\hline
 1&43 &1&77153175&71757357\\
 2&14 &7&77775737&71111573\\
 3&200&1&77133113&71737331
 \end{array}
\]
With the bits of Section~\xref{I.1}{sec:rows}, each column satisfies
\[
  \gamma_1+\gamma_3=0,\qquad
  \gamma_2+\gamma_3=\varepsilon_1+\varepsilon_3 .
\]
The three completions use the same choice of \(\sqrt{41}\).
The local residual action is trivial, so coboundaries do not
affect the evaluations. Since \(H=\varphi(\tau)\) and
\(F=(1+w)(1+\varphi(\sigma))\) here, the matrix \(\mathsf M(v)\)
of Section~\xref{I.1}{sec:rows} gives
\[
              l=s=0,\qquad g=(1+w)k
                     \quad\bmod (w^2,J^2).
\]
Repeat the argument modulo \(q\) on \(G_{\Q}\). The classes
now come from \(K\), with generators \(-1,\eta,5,41,131\)
as in Theorem~\ref{th:mixed}. All have
\(\varepsilon_1=\varepsilon_3\), giving \(k=0\) in \(M/qM\).
In particular \(k\in qJ+J^2\) back in \(C\).

\emph{Lifting to an exact zero.}
Because the image of \(l\) modulo \(J\) generates \((w^2)\),
we have \(l=w^2u_0\bmod J^2\) for a unit \(u_0\).
Also \(s\in(w^2,J^2)\), \(g\in (1+w)k+(w^2,J^2)\) and
\(k^2=0\) since \(q^2J=J^3=0\). The ordered equations
\(eh=kg,\ ej=hg\) give
\[
 eJ\subset w^2J+qJ^2,\qquad eJ^2=0 .
\]
Here \(e=T_2+1+v\) belongs to the full block. Using \(k\in qJ+J^2\)
and \(w^2J^2=0\), we get successively
\[
 lh=(e+s)k\in q w^2J,\qquad
 lj=kg+sh\in q w^2J .
\]
For the second inclusion use \(w^2h\in q w^2J\) from the first.
Thus \(w^2J=q w^2J=0\) by nilpotence. The map vanishes in
the original odd trace ring by injectivity into \(A\).
We used \(T_2\) only through the ordinary identities in this lift.
Indeed for \(k=xh+yj\) one may replace \(ek\) by \(xkg+yhg\)
throughout. No matrix of \(T_2\) was computed.

The remaining relations of \eqref{eq:odd96} follow from
\eqref{eq:mixedpowers}, \(J^3=0\) and Theorem~\ref{th:mixed}.
They suffice. In the proposed quotient \(w^{18}=0\).
Modulo \((a,b)\) there are at most 64 words and the ideal is
spanned by \(a,b,ab,b^2\) times \(w^i z^j\) for \(i<2,j<4\),
using the squares to reduce all triples to zero. This gives
\(64+32=96=\dim C\).

\emph{The additional ordinary operator.}
In an eigenbasis of \(R\) the off-diagonal entries of \(F\)
belong to \(J\) since \(F\) commutes with \(R\) modulo \(J\).
They lie in \(qJ+J^2\), because \(F\) is scalar modulo
\((w^2,J^2,q)\) and the section identifies the surviving layer
with \(M/qM\). Their product is therefore zero. The diagonal
entries \(d_1,d_2\) have product one. As in Section~\ref{sec:single},
\(V=\zeta d_1+\zeta^2 d_2\) and \(s=d_1+d_2\) give
\[
 V^2+Vs+s^2=1,\qquad X^2=s/V+(s/V)^2 .
\]
Modulo \(J\), \(V\) is \(\zeta c+\zeta^2 c^{-1}\) up to
inverting \(c\). Its linear term in \(c-1\) agrees with that of \(1+w\).
Thus \(X-w\in(w^2,J)\) and
\(X^2J=0,\ X^{16}=w^{16},\ X^{18}=0\). Iterating the last
display gives \(s/V=W\). Dividing \(T_2^2+sT_2+1=0\) by
\(V^2\) gives \(Z^2=WZ+W^2\).

To keep \(a,b\) as named, compare them with \(h,j\) in \(M/qM\).
The latter are an invariant basis over \(L/qL\). The units
\(1+w,1+z\) have degrees \((1,0),(1,1)\) for the characters
at 5 and 41. Their products with exponents zero or one form the
four one-dimensional components of \(L/qL\). Both characters
are locally trivial at 131, and the character at 5 is locally
trivial at 41. Hence \(a\) is invariant and \(b\) has only
degrees \((0,0),(0,1)\). By the derivative at 41 computed in
Theorem~\ref{th:mixed}, the second component of \(b\) reduces to
\(b\) modulo \(\mathfrak nJ\). Reduction on each individual
component of \(M/qM\) is an isomorphism to \(J/\mathfrak nJ\),
since its spanning unit reduces to 1. We get
\[
        a=h,\qquad b=\vartheta j\qquad\text{in }M/qM ,
\]
where \(\vartheta\) acts there as \((1+w)(1+z)\). Squaring gives
\(h^2=q b^2,\ j^2=(1+q)b^2\). Multiplication by \(j\)
identifies \(M\) with \(J^2\), since it does so modulo \(q\)
by the result for \(b\), and both modules are free of rank two.
Now \(kj=h^2=qj^2\) forces \(k=qj\bmod J^2\).

In the residual basis the two off-diagonal entries of the constant
order-three matrix \(R\) are 1. Thus
\(VZ=e+l+g+\alpha s\) for some \(\alpha\in\F_2\).
On \(J\), \(l,s\) act by zero and \(g\) acts by \((1+w)k\).
The equations for \(eh,ej\) give
\[
       Zh=qhj,\qquad Zj=q(hj+j^2),
\]
since \(V\) acts by \(1+w\) on \(J^2\).
In particular \(ZJ\subset qJ^2\) and \(ZJ^2=0\).
We can therefore substitute \(a=h,\ b=\vartheta j\) modulo \(qJ+J^2\)
in these products. As \(q\vartheta^2=q\) on \(J^2\), this gives
\eqref{eq:full160}.

Finally \(X,z\) generate \(C/J\), and \(a,b,ab,b^2\) generate
its two kernel layers over \(L\) with the same action of \(X\)
as of \(w\). Thus \(X,z,a,b\) generate \(C\) and give the same
presentation by length. The extra relations leave at most the
64 further words \(X^i z^j Z\), \(i<16,\ j<4\), since
\(Zb^2=Za^2=0\). The full length 160 proves completeness.
All presentation generators are defined over \(\F_2\), so the
calculation after scalar extension suffices.
\end{proof}

The relation that led to this calculation was
\[
 \boxed{\quad (T_{23}+1)^{16}(T_3T_{23}^4+1)^2
                  =(T_3T_{23}^4+1)^6\ne0 .\quad}
\]
The two directions cannot be separated by any change of generators.

\subsection{The first coefficient from one norm}\label{sec:norm}

The calculation at \(26855\) used individual operators. We
now ask for a field calculation of the same kind of map in
a family. We stay in the cubic case, so from this point through
Section~\ref{sec:marked} the letter \(n\) denotes the order of
the second class factor. The inducing character has order three.

For the norm calculation specialise Corollary~\ref{th:position}
to three level primes, unit residues \(1,7,1\), and
\[
 P=\langle c\rangle\times\langle d\rangle,\qquad
 |c|=m\ge4,\quad |d|=n\ge4 .
\]
Take \(d_0=c,\ d_1=d\), and let \(p,r\) be the unique level
primes with classes \(c^{m/2},d^{n/2}\), respectively.
Use \(I=I_0=\{p\}\) with \(\epsilon_p=1\), and \(I_1=\{r\}\).
Write \(Y_0=X,\ Y_1=Y=T_\ell+1,\ q=Y^2\), and denote
the two level shifts by \(b_p,b_r\), reserving \(\mathsf U\)
for a matrix below.
Thus \(F'=F,\ Q_X=X^2,\ L=\F_2[X,Y]/(X^2,Y^n)\).
The lengths are \(mn+8n,2mn+8n\). We can recover the
first coefficients without solving the entire system.

Let \(\chi\) be the genus character trivial on \(c\) and nontrivial
on \(d\), and let \(F_0\) be its real quadratic field. It splits
at 2. Put \(K'=KF_0\). For a class \(\delta\) of \(K'\) with even
finite valuations, read \(\varepsilon_i,\gamma_i\) as in Section~\xref{I.1}{sec:rows}
at the three places over one fixed dyadic place of \(F_0\).
For the norm pair them with the places over the other dyadic place. Define
\[
 \kappa=\varepsilon_1+\varepsilon_3,\qquad
 \alpha=\gamma_1+\gamma_3,\qquad \beta=\gamma_2+\gamma_3,
 \qquad \mathsf U=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]

\begin{theorem}[Relative norm formula]\label{th:norm}
With the two-factor hypotheses and coordinates just specified,
there exists a square class \(\delta\) of \(K'\) with even
valuations at all finite places and
\[
                 N_{K'/K}\delta=[-\eta].
\]
The three bits above are independent of this choice and of the
dyadic place of \(F_0\). In the bases \(h,j\) and \(hj,j^2\),
modulo \(Y^4\) on the two layers, we have
\[
       h^2=\kappa q j^2,\qquad
       [X^2]=\alpha q \mathsf U,\qquad [Z]=(\alpha+\beta)q \mathsf U .
\]
For \(n=4\) these are exact. In that case \(\Delta_F=0\) and,
writing \(\epsilon_v\) for the nonsquare bit of \(\eta\) at
the ramified cubic place at \(v\), put
\[
   \lambda_v=\sigma_v\kappa+
        (\epsilon_v+\sigma_v)\chi(\tau_v),\qquad
   \sigma_v=[v\equiv3\bmod4].
\]
Then \(X^m=(1+\lambda_p q)j^2\) and
\(Y^4=(\epsilon_r+\lambda_r q)j^2\). These data give the
entire presentation without solving the larger linear system.
\end{theorem}

\begin{proof}
\emph{The restriction and its conjugate.}
Reduce the square-zero system modulo \(Y^4\). On \(G_{F_0}\)
the representation \(\rho_0\) is a scalar twist of \(\bar\rho\),
as in Theorem~\ref{th:kernel}. Indeed \(c^2=1\) and
\(d^2=1+q\) here, and \(\chi\) reads the parity of the
\(d\)-exponent. The entries of \(\phi\) have genus degree zero
since \(\rho_1\) and the section lift of \(\rho_0\) have the
same homogeneous degree on every group element. Thus on this
subgroup \(\phi\) has four ordinary residual cocycle coefficients,
on \(h,j,qh,qj\). Denote their classes over \(K'\) by
\(a_h,a_j,b_h,b_j\) in additive notation.

On trace-zero matrices let \(\Pi\) retain the two off-diagonal
entries in the eigenbasis of \(R\), killing the scalar part.
In permutation coordinates it adds the sum of the three entries
to each coordinate, since the invariant line is spanned by
\((1,1,1)\) and the other summand is the sum-zero plane.
On square classes it adds the pullback of the norm to \(F_0\)
by Shapiro, since summing the three conjugate Kummer characters
gives the character of the norm.

Let \(\iota\) generate \(\mathrm{Gal}(K'/K)\). We claim
\[
             (1+\iota)b_u=\Pi a_u,\qquad u=h,j .
\]
Indeed on an element outside \(G_{F_0}\) the adjoint action
of \(\rho_0\) differs from the residual one by \(1+q\Pi\).
In the two eigenlines the extra class factors have ratio
\(d^{2i}=1+q\) for odd \(i\), and its inverse is the same.
Complex conjugation interchanges the lines. Conjugate the
restricted cocycle by a lift of \(\iota\) in \(G_K\). For a
global cocycle the conjugated cocycle using the full action
differs by the coboundary of its value on the lift, by the
cocycle identity. Using the residual action alone therefore
multiplies the class by \(1+q\Pi\), whose square is one.
In the Shapiro coordinate fixed by \(G_K\), conjugation with
the residual action is exactly \(\iota\). Comparing coefficients
of \(qu\) proves the claim.

The classes \(a_h,a_j\) come by restriction from \(K\), by
setting \(X=Y=0\) in the system. The dyadic lower left entry
of inertia reads the coefficient of \(\eta\) in the cubic
square-class basis. All other basis elements are rational.
Since this entry is \(j\), the projected classes \(\Pi a_h,\Pi a_j\)
are the restrictions of \(0,[-\eta]\), respectively.
It follows that the norms to \(K\) of \(\Pi b_h,\Pi b_j\)
are \(0,[-\eta]\) already over \(K\). Indeed the only possible
ambiguity is the defining class of \(F_0\), the kernel of
restriction to \(K'\). It has nonsquare norm to \(\Q\) since
\(K\) has odd degree, whereas the two projected classes have
square norm to \(F_0\) and \(-\eta\) has norm one to \(\Q\).

\emph{Parity and independence.}
As in Section~\ref{sec:mixed} the restricted classes have even valuations
except possibly at simple cubic places above level primes
unramified in \(F_0\). At primes ramifying in \(F_0\) the
restricted inertia is killed. At other level primes use the
square of tame inertia on the ramified cubic branch, and at
2 use the unit condition. Projection by \(\Pi\) preserves the
bound since a base class pulls back with even valuation on
the ramified branch. For \(\Pi b_j\), the norm to \(K\) has
even valuations, so the two parities over a split simple place
agree. They can be removed by multiplying by the rational
level prime. At an inert simple place the single parity can
be removed the same way. This keeps the relative norm class
and all three differences of bits. It gives the required \(\delta\).

Any class of relative square norm descends from \(K\). In fact
divide its representative by a square root of the norm to get
an element \(t\) of norm one. Write \(t=v/\iota v\), using
\(v=1+t\) for \(t\ne-1\) and a trace-zero element otherwise.
Modulo squares this is a base class. If the original valuations
satisfy the preceding parity bound, the descended class has even
valuations away from the simple level primes of \(K\). Indeed
\(K'/K\) can ramify only at such primes, since ramification of a
quadratic field is removed over a ramified quadratic completion
at an odd prime. Thus the cubic basis applies. Its elements have
equal first and third inertia bits and all three Frobenius bits
equal. This proves independence, and also gives zero differences
for \(\Pi b_h\). Switching the dyadic place adds the bits of
the relative norm, again with zero differences.

\emph{The two matrices.}
Projection does not change any of the three differences.
Evaluating the cocycle on \(\tau,\sigma\) now gives in \(M/Y^4M\)
\[
       k=\kappa qj,\qquad l_*=\alpha qj,\qquad g_*=\beta qj .
\]
For the last two, the scalar factor of \(\rho_0(\sigma)\)
is removed by division by \(V\), and \(s=0\) in the split
extension since the first-order variation of a scalar matrix
of determinant one is traceless. In the system of
Corollary~\ref{th:position} all four unknown columns vanish
modulo \(q\). Thus \(E_0(k),P_0(k),kg_*\) vanish modulo \(q^2\).
Substitution gives \(P_0(h)=\alpha qhj\) and
\(P_0(j)=\alpha q(hj+j^2)\), then the two stated columns of
\(Z_0\). Also \(h^2=kj=\kappa qj^2\) there.

\emph{The two powers for \(n=4\).}
Now \(q^2J=0\). The off-diagonal entries in the eigenbasis of
\(R\) lie in \(qJ+J^2\), since \(F\) is scalar in the split
extension modulo \(q\). Thus \(\Delta_F=0\).
For \(v=p,r\) we have \(b_v=\sigma_v h+\epsilon_v j\)
modulo \(\mathfrak nJ\). We need only the coefficient of \(Y\)
in the error, since \(X^2J^2=Y^4J=J^3=0\). Apply the genus
derivation for \(\chi\), which kills \(X,h,j\) and sends
\(Y\) to \(1+Y\).

A residual-trivial Frobenius lift
at \(v\) has \(\chi\)-value zero. Indeed on the local quadratic
subgroup the genus character is unramified with value on the
ramified class, which lies in \(P^2\). The ramified derivative formula
of Theorem~\xref{I.1}{th:twist-grading} gives the derivative of \(U_v\) as
\(\chi(\tau_v)\) times the upper right Frobenius entry in the
inertia basis. To first order that entry adds the simple and
ramified evaluations. Rational classes give equal bits, using
\(D/v\) for \(v\) modulo the discriminant. For \(\eta\) the
simple bit is \(\sigma_v\) by norm \(-1\), and the ramified
bit is \(\epsilon_v\). Thus the derivative modulo
\(\mathfrak nJ\) is
\(\chi(\tau_v)(\sigma_v+\epsilon_v)j\). Here we use
\(J\cap\mathfrak n^2=\mathfrak nJ\) and stability of \(J\).
Squaring the expansion gives
\(b_v^2=(\epsilon_v+\lambda_v q)j^2\), as claimed.
\end{proof}

\subsubsection{Two different actions}\label{sec:actions}

In each row of the table \(K\) is generated by a root of the
listed polynomial. The real field \(F_0\) is \(\Q(\sqrt p)\)
and \(r\) is the prime with projected class \(d^{n/2}\).
\[
 \begin{array}{r|l|rr|rrr|rr}
 N&\text{polynomial}&m&n&\ell&p&r&\dim C&\dim A\\\hline
 26855&x^3-x^2-30x-80&16&4&3&41&131&96&160\\
 165783&x^3-x^2-48x-624&4&4&31&73&3&48&64\\
 231519&x^3-x^2+58x-96&16&8&11&337&3&192&320
 \end{array}
\]
The field calculations in \texttt{check\_two\_factors.py}
certify the quadratic and cubic class groups. In each case
\(\epsilon_p=1,\epsilon_r=0\). Here are the residues of a
sextic unit at the two triples of places, in the order specified
by the cubic root \(\xi\).
\[
 \begin{array}{r|ccc|cc|ccc}
 N&\multicolumn{3}{c|}{\xi\bmod256}&
 \multicolumn{2}{c|}{\delta\bmod8}&\kappa&\alpha&\beta\\\hline
 26855&43&14&200&315&513&1&0&1\\
 165783&36&60&161&537&331&1&1&1\\
 231519&46&112&99&315&513&1&0&1
 \end{array}
\]
Each pair multiplies coordinatewise to \(7,1,7\). This verifies
the relative norm class since \(-1,\eta\) are independent in
the dyadic square classes and generate the cubic units modulo
squares. No sextic class number assumption enters this test.

For the first two fields \(h^2=Y^4=qj^2\) and
\(X^m=(1+q)j^2\). At 26855 the \(X^2\) action vanishes.
At 165783 the two actions exchange roles. We get
\[
      \boxed{X^2h=Y^2hj,\qquad X^2j=Y^2(hj+j^2),\qquad ZJ=0.}
\]
Both kernel layers have binary dimension sixteen at each of these
levels.

We can read this change on named operators at 165783. Set
\[
  w=T_{71}+1,\quad Y=T_{31}+1,\quad a=U_3+T_{31}^2,\quad
  b=U_{73}+T_{71}^2,\quad \vartheta=(1+w)(1+Y).
\]
The class at 71 is \(c^{\pm1}\) and 71 is inert in \(K\).
Hence \(w-X\in(X^2,J)\), so \(w^2\) and \(X^2\) act identically
on \(J\). For the characters at 757 and 73 the degrees of
\(1+w,1+Y\) are \((1,0),(1,1)\). Both characters are locally
trivial at 3 and the first is trivial at 73. The derivative
calculation above gives \(\partial_{\chi_{73}}b=j\bmod\mathfrak nJ\).
As in Theorem~\ref{th:kernel}, each component of \(M/qM\)
reduces bijectively to \(J/\mathfrak nJ\). Hence \(a=h,\ b=\vartheta j\)
in \(M/qM\). Since \(q^2J=0\) the products are
\[
    \boxed{w^2a=q\vartheta ab,\qquad w^2b=q(ab+\vartheta b^2).}
\]
These \(a,b\) and \(ab,b^2\) are bases by reduction at the
maximal ideal. Here are the actions side by side, with the
operators named separately at each level.
\[
 \begin{array}{c|c|c|c}
 N &[w^2]\ \text{in the named bases}&\text{image}&\F_2\text{-rank}\\\hline
 26855&0&0&0\\[2pt]
 165783&Y^2\begin{pmatrix}\vartheta&1\\0&\vartheta\end{pmatrix}&Y^2L^2&8
 \end{array}
\]
Indeed \(\vartheta\) is a unit and \(\dim Y^2L=4\). The layer dimensions
alone do not distinguish these actions. The class groups of
the two examples differ, so this comparison does not fix the
class group.

At 231519 the length is 320. The zero from Theorem~\ref{th:norm}
is only the zero map modulo \(Y^4\), namely
\(X^2J\subset Y^4J^2\). Appendix~\ref{app:231519} determines the higher coefficients and the power relations.

\subsection{Which local data do the products recover?}\label{sec:marked}

The three bits of Theorem~\ref{th:norm} have a converse
interpretation. Fix the ordering of the cubic places and
write \(b=[-\eta]\). For a norm solution \(\delta\) let
\[
 u=\delta+\operatorname{res}_{K'/F_0}N_{K'/F_0}\delta
      \quad\text{in }K'^\times/K'^{\times2},\qquad
 \Omega_8=K'(\sqrt b,\sqrt u).
\]
We use additive notation for classes and choose representatives
under square roots. Mark \(K'/K\), \(K(\sqrt b)/K\), and the
three ordered dyadic places. The extra local data are the
inertia and unramified bits of \(u\) at the triple over one
place of \(F_0\), modulo adding \(b\) simultaneously.

\begin{theorem}[Recovering the dyadic restrictions]\label{th:markedD4}
The extension \(\Omega_8/K\) is independent of the solution and
dihedral of order eight. The marked local data above are
equivalent to the three products
\[
                    h^2,\qquad X^2h,\qquad Zh
                  \qquad\text{in }J^2/Y^4J^2
\]
in the marked bases of Corollary~\ref{th:position}.
All three are values of a single connecting homomorphism
for derived base change on the two kernel layers.
\end{theorem}

\begin{proof}
The projection defining \(u\) kills base classes from \(F_0\)
and gives square norm to \(F_0\). Its norm to \(K\) is \(b\),
since the absolute norm of \(\delta\) is square. The ambiguity
in \(\delta\) descends to a class on \(K\) generated by the
rational level primes, \(-1\) and \(\eta\), by the parity
argument in Theorem~\ref{th:norm}. Projection therefore leaves
only \(0,b\). The latter is nonzero even on \(K'\) by its
dyadic residues \(7,1,7\). Conjugation over \(K\) sends
\(u\) to \(u+b\), so \(u,b\) are independent. Thus \(\Omega_8/K\)
is Galois of order eight with a Klein four subgroup on which
conjugation is nontrivial. This identifies the dihedral group.
Its central quadratic step lies over \(K'(\sqrt b)\).
The radicands over \(K'\) have even valuations, allowing
ramification at 2 and infinity.

Let \(e_i,f_i\) be the inertia and Frobenius bits of \(u\).
Both triples have sum zero. Adding \(b\) changes just the first
and third inertia bits, and interchanging the two places of
\(F_0\) has this same effect. Consequently the entire ambiguity
is displayed by
\[
 (e_1,e_2,e_3)=(i,\kappa,i+\kappa),\quad
 (f_1,f_2,f_3)=(\beta,\alpha,\alpha+\beta),\qquad i\in\F_2 .
\]
By Theorem~\ref{th:norm} the coefficients of \(Y^2j^2\)
in the first product and of \(Y^2hj\) in the other two
are \(\kappa,\alpha,\alpha+\beta\). They recover the triples
modulo the indicated ambiguity and conversely determine all
three products. The ordering and the marked generators matter.

For the connecting map let \(P_0\) be a polynomial ring over
\(\F_2\) in symbols \(X,Y,Z,h,j\) acting by the indicated
operators, and let \(I=(X^2,Y^n,Z,h,j)\). Then \(P_0/I=L\)
and \(I\) kills both \(M=J/J^2\) and \(J^2\). The exact
sequence of the layers induces
\[
 \partial\colon
 \operatorname{Tor}_1^{P_0}(L,M)
       =(I/I^2)\otimes_L M\longrightarrow J^2,\qquad
 [a]\otimes v\longmapsto a\tilde v .
\]
Indeed tensor the presentation of \(L\) by \(M\), then lift
the relation to \(J\) and take its boundary
\cite[Tag 00M0]{I.3-Stacks}. Changing the lift adds an element
of \(J^2\), killed by \(a\). Evaluate at
\([h],[X^2],[Z]\) tensored with \(h\) and reduce the target
modulo \(Y^4\). This gives precisely the asserted products.
\end{proof}

\paragraph{Equal abelian marks and different products.}
Compare 165783 with \(67802599=113\cdot4027\cdot149\)
and cubic \(x^3-x^2+210x-3016\). In both rows
\(P=\langle c\rangle\times\langle d\rangle=C_4\times C_4\),
where \(c\) is the dyadic class and \(d\) is read by \(\ell\).
Mark the three level classes in order \(c^2,d^2,c^2d^2\).
Their rational primes have residues \(1,3,5\bmod8\) and
nonsquare bits \(1,0,1\). Both unit triples are \(1,7,1\)
and both lengths are \(48,64\) for the odd and full algebras.
The odd parts of the class groups are not among these marks.
\[
\begin{array}{r|rrrr|ccc|r}
 N&p&r&\ell&v&\kappa&\alpha&\beta&\operatorname{rank} X^2\\\hline
 165783&73&3&31&71&1&1&1&8\\
 67802599&113&4027&5&11&1&0&0&0
\end{array}
\]
The rank is from \(J/J^2\) to \(J^2\). One local sum already
separates the rows. For \(537\) the Frobenius bits in positions
one and three are \(1,0\), whereas for \(771\) they are \(0,0\).
Thus \(\alpha\) changes from one to zero. Since \(n=4\), the
matrix \(\alpha Y^2\mathsf U\) is exact and the image has
dimension \(2\dim Y^2L=8\) or zero.
The field checker
\texttt{check\_two\_factors.py} gives residues \(771,177\)
for a norm solution in the second row, with the cubic roots
ordered \(108,210,195\bmod256\). The class at \(v\) is
\(c^{\pm1}\), with \(v\) inert in the cubic, so
\(T_v+1-X\in(X^2,J)\). The level shift \(U_r+T_\ell^2\)
belongs to \(J\) and has row \(h\). Thus
\[
 (T_v+1)^2(U_r+T_\ell^2)
 \quad\text{is nonzero at 165783 and zero at 67802599}.
\]
Indeed the squared trace shift acts as \(X^2\) on \(J\)
since \(J^3=X^4J=0\). The first matrix is \(Y^2 \mathsf U\) with \(\mathsf U\) invertible
and the shifted level operator is primitive in \(M\).
The second matrix vanishes. This distinguishes the indicated
dyadic restrictions, without recovering an unmarked global tower.

\Needspace{12\baselineskip}\phantomsection
\begin{corollary*}[A norm bit from a density]\label{cor:rankbit}
For the two rows above the density of rank eight is
\(\alpha/12\). The complete distributions and least field
degrees for the three outcomes are
\[
 \begin{array}{c|ccc|c}
 N&R_\ell=0&R_\ell=8&R_\ell=\bot&[E:\Q]\\\hline
 165783&3/4&1/12&1/6&24\\
 67802599&5/6&0&1/6&12
 \end{array}
\]
\end{corollary*}
\begin{proof}
Apply the \hyperref[cor:ranklaw]{squared trace law} with
inducing order three. For \(\alpha=1\) we have \(B=C_2^2\)
and \(\gamma\ne1\). Two of the \(24\) group elements give
rank eight and four give no map. For \(\alpha=0\) we have
\(B=C_2\), \(\gamma=1\), and two of the \(12\) elements give
no map. All remaining elements give rank zero.
\end{proof}

\begin{corollary}[Two factors with the same abelian marks]\label{cor:twofactorlimit}
For general \(P\), even \((P,c,\lambda,b)\) does not suffice.
At 165783 and 67802599 these data agree, but over every extension
of \(\F_2\) the respective values of
\[
      \min_{a\in\m_A,\ a^4\ne0}\operatorname{rank}(a^2:A\to A)
\]
are 28 and 24.
\end{corollary}

\begin{proof}
For the two fields in Section~\ref{sec:marked} we have
\(P=C_4^2\), with the first generator \(c\), and
\(\lambda=0,\ b=1\) by the residues \(171\) and the sign at
\(p\). Use \(X,Y,Z,h,j\) of Corollary~\ref{th:position}
and Theorem~\ref{th:norm}. In both cases \(ZJ=0\),
\(W=X^2+X^4\) and \(Z^2=WZ+X^4\). Thus \(Z^4=0\).
Also \(X^4\) is a unit times \(j^2\), and \(Y^4\in J^2\).
The difference is the action of \(X^2\) on \(J\), with
image \(Y^2J^2\) and zero respectively by
Theorem~\ref{th:markedD4} and the two readings following it.

Write the linear part of \(a\) as
\(dX+eY+fZ+gh+ij\). In
\[
 A/J=R[Z]/(Z^2+X^2Z),\qquad R=k[X,Y]/(X^4,Y^4),
\]
the square acts triangularly on \(R+RZ\) with both diagonal
entries \(d^2X^2+e^2Y^2+\nu X^2Y^2\) for some \(\nu\).
Indeed squares of multiples of \(Z\) are divisible by \(X^2Z\).
If \(d,e\) are not both zero this diagonal has rank eight on
\(R\), by taking a new linear coordinate and absorbing the
last term by a unit. Thus the quotient contributes at least
sixteen. At least one of \(d,e\) is nonzero since all fourth
powers of radical products vanish.

If \(e\ne0\), multiplication on each of \(J/J^2,J^2\) by
\(a^2\) is multiplication by \(e^2Y^2\), of rank eight.
This gives at least 32 in total. If \(e=0\), then
\(a^4=d^4X^4\), so the image contains \(j^2L\) of dimension
eight. On \(J\) the square acts as \(d^2X^2\), since even
\(X^2Y^2J=0\). At the first level this adds a further four
dimensions from \(Y^2Lhj\). Here \(L=k[X,Y]/(X^2,Y^4)\).
All bounds in this second case are attained by \(a=X\).
Indeed on the quotient the rank is sixteen and the kernel
is generated there by \(X^2\). Thus
\[
               X^2 A\cap J=X^4 A+X^2J=j^2L+X^2J .
\]
This proves the two minima and rules out any isomorphism.
\end{proof}

\section{Higher products and governing fields}\label{ch:8}

Two operators can agree to first order and differ in a cubic
product. Which local readings recover the product? We begin at
prime level, vary the dyadic class, then fix the residual system
and determine the least field that governs one product.

\subsection{Two good primes with the same linear term}\label{sec:markedcubic}

Return to prime level, where length determines the unmarked
algebra. Fix \emph{the same two operators} \(X=T_{79}-1\),
\(Y=T_{163}-1\) at the two depth-four examples (\S\xref{I.1}{par:quarticreplay})
\(5791,59471\). We will prove
\[
\begin{array}{c|c|c}
 N & Y\bmod\m^2 & XY\\ \hline
 5791 & X & X^2+X^3\\
 59471 & X & X^2
\end{array}
\qquad X^3\ne0,\quad\m^4=0 .
\]
In each algebra \(X\) can be taken as parameter alongside the
Fricke shift. The isomorphism identifying those parameters
matches both named operators to first order. The displayed
products rule out any isomorphism identifying both exactly.

\begin{theorem}[A cubic product from an octic field]\label{th:markedcubic}
Assume the hypotheses of Theorem~\xref{I.1}{th:primenormal} with
unit pattern \(117\). Write \(\Omega\) for the normal closure of
\(K\), \(k_0=\Q(\sqrt{-N})\), and \(\eta_j\) for the conjugates
of the fundamental unit of norm \(-1\). Put
\[
 A_1=-\sum_j\eta_j,\qquad A_2=-\sum_j\eta_j^{-1},\qquad
 M=k_0[z]/(z^4-2A_1z^2-8z+A_1^2-4A_2).
\]
There is a largest finite Galois field \(F/\Q\) containing
\(\Omega(i)\), unramified over \(\Omega(i)\), such that
\(P=\Gal(F/\Omega)\) is a \(2\)-group with \([P,P]\)
central in \(\Gal(F/\Q)\). It has degree \(96\), with
\[
 \Gal(F/\Omega(i))\simeq Q_8,\qquad
 \Gal(F/M)\simeq C_{12}.
\]
The latter extension is also unramified.

For good primes \(\ell\equiv3\bmod4\) inert in \(K\), put
\(D_\ell=T_\ell-1\). Let \(c_\ell\) be the Artin class in
\(F/M\) of either degree-one prime of \(M\) over \(\ell\),
up to inversion. For any two such primes \(s,t\),
\[
 D_s\equiv D_t\not\equiv0\bmod\m^2,\qquad
 D_sD_t\equiv D_s^2+[c_s\ne c_t]D_s^3\bmod\m^4,\qquad
 D_s^3\notin\m^4 .
\]
The two possible readings occur equally often in relative density.
Among finite Galois fields over \(\Q\) whose Frobenius conjugacy
classes decide equality of these readings, \(F\) is least by
inclusion.
\end{theorem}

\begin{proof}
\emph{Which coefficient?}
Keep the sign \(u\), the twist \(R=(1+u\xi)\rho\) and its trace
ring \(C'=C'_A\) of Lemma~\xref{I.1}{lem:signtrace}.
Thus \(\xi\) is the character of \(\Q(i)\), \(r\ge4\), and
\(C'\) has embedding dimension one with tangent \(\eta\).
The residue norm of \(\eta\) at each of our primes is \(-1\),
a nonsquare. By the row rule \(y=\Tr R(\operatorname{Frob}_s)-1\)
generates the radical of \(C'\). The analogous shift at \(t\)
is \(y+\beta_t y^2\bmod y^3\).
Restoring the sign gives
\[
 D_s=u+(1+u)y,\qquad D_s^2=y^2,\qquad
 D_t-D_s\equiv\beta_t D_s^2\bmod\m^3.
\]
Thus \(D_s\) complements \(u\), and its cube survives by the
normal form. We can compute \(\beta_t\) modulo \((u,y^3)\).
Removing the sign first took care of a possible mixed term \(uy\).

\emph{The field of the second coefficient.}
Define \(F\) initially by the image of \(R\) modulo \((u,y^3)\).
We will identify it intrinsically. In the proof of
Theorem~\xref{I.1}{th:primenormal} we showed that \(\Omega\) has odd
class number and three conjugate dyadic inertia involutions
generate the image over \(\Omega\). Here these involutions are
\(S_j=I+y n_j+O(y^2)\), where the \(n_j\) are the three
nonzero square-zero binary matrices of size two. For \(j\ne k\)
\[
 [S_j,S_k]=I+y^2(n_jn_k+n_kn_j)=I+y^2I=:z_* .
\]
This is central in the full group. Collecting words gives
at most sixteen elements of \(P\). The eight distinct linear
coefficients and \(z_*\ne1\) give equality. An element commutes
with every generator exactly when its three linear coordinates
agree. Thus \(Z=Z(P)\) is cyclic of order four, generated by
\(S_1S_2S_3\) whose square is \(z_*\). The three coordinates
on \(G_\Omega\) are the Kummer characters of the \(\eta_j\).
Their sum is \(\xi\), so \(F\) contains \(\Omega(i)\). The even
words form \(Q_8\), since \(S_1S_2,S_2S_3\) both square to \(z_*\)
and have commutator \(z_*\).

At \(N\) inertia already has order two in the residual image
and the lift still has order two. Away from \(2N\) there is no
ramification. At two the inertia image meets \(Z\) trivially.
Otherwise lift an inertia element giving \(z_*\) back to \(C/uC\).
Its difference from the identity times the corresponding
difference for a generator at that place would have leading
term \(y^3 n_j\ne0\), contradicting the ordered identity for two
inertia elements. The linear coefficient there is a single
\(n_j\) times \(\xi\), by the three unit residues \(1,1,7\).
Its kernel on \(P\) is \(\langle z_*\rangle\). Hence inertia has
order two and \(F/\Omega(i)\) is unramified.

Take the compositum with any field of the stated kind.
The relative commutators over \(\Omega\) are still central,
and the compositum is unramified over \(\Omega(i)\).
Every quadratic character over \(\Omega\) in this compositum
comes from a unit. Indeed its dyadic inertia is trivial or
that of \(-1\), giving even valuations there as well as at odd
places. Use odd class number of \(\Omega\).
There are at most three independent characters by signature
\((0,3)\). Thus lifts of the three inertia generators still
generate the relative \(2\)-group. They are independent on the
known quotient and every proper subgroup lies in one of index
two. Choose them cyclically conjugate by a lift of order three,
obtained by powering a lift of a three-cycle. They remain
involutions and their commutators agree by centrality and have
order at most two. The same bound of sixteen proves maximality.

\emph{The octic field.}
The common kernel of the pairwise sums of the three Kummer
coordinates gives
\[
 F^Z=\Omega(\sqrt{-\eta_1},\sqrt{-\eta_2},\sqrt{-\eta_3}).
\]
Choose the roots with product one. Their four signed sums with
an even number of minus signs have the quartic in the statement
as polynomial. They are distinct since the \(\eta_j\) are
distinct, and recover the roots by pairwise addition and division
by two. Thus \(F^Z\) is the splitting field. Its group of order
24 is \(S_4\), with \(A_4\) fixing \(k_0\).
The stabiliser of a root in \(A_4\) has order three, so \(M\)
has degree eight. Its subgroup \(H\) in the full group is the
preimage of this order-three subgroup. It is cyclic of order
twelve since an order-three lift centralises \(Z\).
Inertia at two meets \(H\) trivially by \(H\cap P=Z\). Inertia
at \(N\) already acts faithfully on \(k_0\). Thus \(F/M\)
is unramified.

\emph{The two readings.}
Each probe projects to a three-cycle in \(S_4\), fixing one
quartic root, and splits in \(k_0\). Hence there are two primes
of degree one in \(M\). Choosing one conjugates Frobenius into
\(H\). Its order-three component is nontrivial and its \(Z\)
component generates \(Z\) since \(\xi=1\). These are the four
generators of \(H\). Inversion preserves trace by determinant
one. Multiplication by \(z_*\) exchanges the two inverse pairs
and adds \(y^2\) to the trace. Thus either choice gives the
same inverse pair, and \(\beta_t=[c_s\ne c_t]\).
Multiplication by \(z_*\) exchanges the two sets of conjugacy
classes, giving equal densities by Chebotarev.

Finally every nontrivial normal subgroup of \(\Gal(F/\Q)\)
contains \(z_*\). A nontrivial intersection with \(P\) must
meet its cyclic centre nontrivially by the class equation.
Otherwise the subgroup centralises \(P\), impossible since
\(S_3\) acts faithfully on the linear coordinates.
If a finite Galois field does not contain \(F\), this lets us
lift \(z_*\) fixing that field. Chebotarev realises Frobenius
elements differing by this lift, with different readings.
In particular even fixing all first-order matrix entries and
any finite abelian readings over \(\Omega\) cannot suffice.
One can lift \(z_*\) as an actual commutator in \(G_\Omega\),
which fixes all those data.
\end{proof}

\paragraph{The same two operators.}
Use the Artin map \cite[Theorems 0.4 and 0.8]{I.3-MilneCFT}.
At \(5791\) the quartic is \(z^4-158z^2-8z-2651\).
The octic class group is cyclic of order \(132\), certified
by \texttt{bnfcertify}. The degree-one prime classes at 79 and
163 reduce modulo 12 to \(\{\pm5\}\) and \(\{\pm1\}\) respectively,
up to changing the generator. At \(59471\) a reduced quartic is
\(z^4-19z^2-32z+4\). For suitable primes above 79 and 163 the
ratio of their ideals is principal times a twelfth power, checked
by an exact ideal identity without assuming the full class group.
This proves the two products at the start of this subsection.

The script \texttt{check\_cubic\_marks.py} constructs both
fields from the units of Section~\xref{I.1}{sec:depthreadings}.
Its separate symbol mode repeats the
cuts in Appendix~\xref{I.1}{sec:primecheck} and Appendix~\xref{I.1}{sec:59471}
and evaluates both operators on the selected spaces.
At \(59471\) the two shifts are already equal. At \(5791\)
their product differs from the square by the nonzero cube.

\Needspace{12\baselineskip}
\subsubsection{Two independent changes in one block}\label{sec:flips}

How many products can vary when one prime moves and all the
abelian readings stay fixed? Put \(D_\ell=T_\ell-1\) at every good prime of residual
order three. At \(3431\) take \(a=T_7,\ b=T_{23}\) and compare \(aD_\ell,bD_\ell\) with \(aD_5,bD_5\).
The four answers below come from a single Frobenius class
in the maximal abelian part over the residual field, in a
precise sense we now give. Entries are taken modulo \(\m^4\).
\[
\begin{array}{c|cc}
 \ell & a(D_\ell-D_5) & b(D_\ell-D_5)\\ \hline
 421 & 0 & 0\\
 13  & 0 & a^3\\
 29  & a^3 & 0\\
 701 & a^3 & a^3
\end{array}
\qquad a^3\notin\m^4 .
\]

Let \(A\) be a finite commutative local \(\F_2\)-algebra with residue
field \(\F_2\), and \(\rho:G_\Q\to{\rm SL}_2(A)\) continuous,
unramified outside finitely many places, with full residual
image \(S_3\). Write \(T_\ell\) for the good Frobenius traces.
Let \(\Omega\subset F\) be the fields cut out by reduction
modulo \(\m,\m^3\), respectively. Put
\[
 P=\Gal(F/\Omega),\qquad B=F^{[P,P]},\qquad
 W=\langle T_p\bmod\m^2:\bar\rho(\operatorname{Frob}_p)
                       \text{ a transposition}\rangle .
\]
Thus \(B\) is the largest subfield of \(F\) abelian over
\(\Omega\). Write \(W^2\subset\m^2/\m^3\) for the span of
all pairwise products, including squares.

\begin{theorem}[Independent cubic readings]\label{th:flips}
One has
\[
           [P,P]=\{(1+z)I:z\in W^2\}.
\]
Fix a good prime \(s\) with residual Frobenius of order three.
For good \(\ell\) of residual order three, the Frobenius classes
of \(\ell,s\) in \(B/\Q\) agree exactly when
\(T_\ell-T_s\bmod\m^3\) belongs to \(W^2\).

On this class take the products
\(a_j(T_\ell-T_s)\bmod\m^4\) for fixed \(a_j\in\m\).
Allow any fixed linear readings of the resulting tuple.
Let \(L\) be the map on \(W^2\) given by multiplication by
the \(a_j\) followed by these readings, of rank \(r\).
The answers are the \(2^r\) elements of \({\rm im}\,L\),
each of relative natural density \(2^{-r}\).

This remains true on fixing any one class above the given
class in a finite Galois extension \(B'/\Q\) containing \(B\)
and abelian over \(\Omega\). Among finite Galois fields over
\(\Q\) containing \(B'\) whose Frobenius classes determine
the answers there up to finitely many primes, the least is
\(B'F^{\ker L}\), of degree \(2^r\) over \(B'\).
\end{theorem}

\begin{proof}
\emph{The commutator image.}
For \(h\in P\) the linear part of \(h-I\) has the form
\(\left(\begin{smallmatrix}d&b\\c&d\end{smallmatrix}\right)\)
by the determinant. Taking \(\Tr(hg)-\Tr g\) for lifts of
\(I+E_{21},I+E_{12}\) reads \(b,c\), respectively.
Both belong to \(W\) by Chebotarev. Modulo \(\m^3\) the
commutator of \(h,h'\) is \((1+bc'+cb')I\).
Conversely take two transposition Frobenius elements \(g,g'\),
conjugated separately to have the two residual matrices above.
Cayley--Hamilton gives \(g^2=I+(\Tr g)g\). Hence
\([g^2,(g')^2]=(1+\Tr g\Tr g')I\), even when the primes
coincide. This proves equality and centrality.

\emph{Recognising the class.}
Over the same class in \(B\), conjugate the two representatives
so they differ by \((1+z)I\). Their trace difference is \(z\)
since the residual trace is one. Conversely use this scalar
to match traces and conjugate to align the residual matrices.
It remains to conjugate inside \(\Gal(F/\Q)\), not just in
the ambient matrix group.

Suppose two representatives agree modulo \(\m^i\), \(i=1,2\).
Their ratio has leading difference \(M\) in degree \(i\),
with \(\Tr M=\Tr(MR)=0\) for the common residual matrix \(R\).
Write \(\theta={\rm Ad}(R)\). Then
\(M+\theta M+\theta^2 M\) centralises \(R\). In the span of
\(I,R\) the two trace conditions force it to vanish. Thus
\(M=(1-\theta)\theta M\). The layer of the congruence subgroup
in the image is stable under \(\theta\), so conjugating by a lift
of \(\theta M\) gives agreement one degree further. This proves
the converse.

\emph{The field bound.}
We have \(F\cap B'=B\) by maximality. Above a representative
of the prescribed class in \(B'\), the lifts in \(FB'\)
are translates by the full central group \(W^2\). Translation
preserves class sizes and the traces distinguish the translates.
Chebotarev gives the densities. The quotient by \(\ker L\)
suffices. If another proposed field misses part of this quotient,
in its compositum with \(FB'\) some element fixing the proposed
field translates by a \(z\) with \(Lz\ne0\). Multiply a lift
of the prescribed representative by this element. Chebotarev
realises both classes infinitely often, with equal proposed
labels and different answers.
\end{proof}

\paragraph{Checking the four rows.}
Use the representation of Section~\xref{I.1}{sec:orders} at \(3431\)
for the cubic polynomial \(x^3-x^2+14x-16\).
The row space of Section~\xref{I.1}{sec:selmer} gives
\(\dim W\le2\). Indeed \(\dim\mathcal X\le2+1+2\) by units,
the class group \(C_2\) and the two allowed valuation bits.
Degree-two rows kill all three independent rational classes
\(-1,47,73\), including their product \(D\). Independence
follows from the odd degree. The row map to the full
cotangent space factors through the odd one.

Here are the symbol inputs, reproducible by
\texttt{check\_independent\_flips.py}. As at \(7223\), the
prime \(47\equiv-1\bmod12\) excludes elliptic stabilisers.
On \(593\) relative symbols the generalised kernel of \(T_3+1\)
has dimension \(48\). It misses the rational cusp boundary
and contains the desired system since \(3\) is inert in the
cubic. The five commuting nilpotents
\(T_2+1,T_3+1,D_5,a,b\) generate with the identity an algebra
of dimension \(24\) with Hilbert function \((1,5,8,7,3)\).
This exhausts the integral rank by the two copies on cuspidal
homology and the coefficient pairing. Thus the reduction is
faithful and the selected algebra local. We find
\[
 \begin{aligned}
 &0\ne D_5\bmod\m^2,\qquad
 b^2=a^2,\quad a^2,ab\ \text{independent in degree two},\\
 &a^2b=0,\qquad ab^2=a^3\ne0\quad\text{in degree three}.
 \end{aligned}
\]
Here the equalities in degrees two and three are in the
associated graded ring. Both \(7,23\) are transpositions. Hence \(W=\langle a,b\rangle\)
in degree one and \(W^2=\langle a^2,ab\rangle\).
In table order the differences \(D_\ell-D_5\) modulo \(\m^3\)
are \(0,ab,a^2,a^2+ab\). Thus the theorem certifies a common
class even before choosing the two product tests. The primes
also agree modulo eight and in their symbols at \(47,73\).
The commutators from \(7,7\) and \(7,23\) change exactly the
first and second answer, respectively. The two tests thus have rank two and the least relative
degree over \(B\) is four. In these four rows the
zero entries remain zero in \(A\), as checked separately.
The density assertion concerns the readings modulo \(\m^4\).

\subsubsection{What one inert prime detects}

For a prime inert in the inducing quadratic field the residual
trace vanishes. How large can multiplication by the trace itself
be? The answer will give both the ideal controlling Fourier
support at prime level and a lower bound for every sign space
after raising the level.

Use the base rings \(C\subset A\), \(J=\ker(C\to\mathcal D)\)
and \(L=\mathcal D/(c+c^{-1})\) of Section~\xref{I.1}{sec:negative}.
Put \(d=2|P|\) and \(l_0=\dim_k L\). Take \(n=3\) for the cubic cases.
At an odd inert prime \(q\), centre the
reflection indices as in Section~\ref{sec:unitcoeff}, now with
Frobenius fixing vertex zero. Write \(\nu_i(q)\) for the nonsquare
bit of the unit \(\eta\) at the degree-two place for \(\{i,-i\}\).
Set
\[
 b_\psi(q)=\sum_{i=1}^{(n-1)/2}
                 (\zeta^{2i}+\zeta^{-2i})\nu_i(q).
\]
Here \(\zeta=\psi(r)\) for the rotation \(r\) indexing the
vertices. For \(n=3\) take a fundamental unit of norm \(-1\).
There is then just one bit. Throughout this calculation \(T_q\)
is the good operator at the base level.

\Needspace{10\baselineskip}\phantomsection
\begin{corollary*}[The inert trace ideal]\label{cor:inertideal}
Assume the hypotheses of one of Theorems~\xref{I.1}{th:elementary},
\ref{th:oddorder} and~\xref{I.1}{th:primenormal}.
The ideal \(\mathfrak b\subset A\) generated by all the inert
\(T_q\) is principal. After extending scalars to the splitting field,
\[
 A/\mathfrak b \simeq
 \big(\mathcal D[Y]/((Y-c)(Y-c^{-1}))\big)\ltimes L,
 \qquad T_2\mapsto Y .
\]
Here \(L\) is a square-zero ideal, with \(Y\) acting by \(c\).
In particular
\[
 \dim_k A/T_qA\ \ge\ d+l_0,\qquad
 \dim_k A/T_qA=d+l_0\quad\Longleftrightarrow\quad b_\psi(q)\ne0 .
\]
Among inert primes the readings are uniform on \(k\). For
characters of the same cyclic extension in distinct orbits under
inversion and coefficient Frobenius, using one common unit satisfying
the hypotheses for each, the readings are jointly uniform.
\end{corollary*}

\begin{proof}
\emph{Two generators before taking the quotient.}
Write \(\mathfrak n=\m_C\) and use the inertia difference \(H\)
of (\xref{I.1}{eq:ord}). We first verify that
\[
 \dim J/\mathfrak nJ=2,\qquad J\cap\mathfrak n^2=\mathfrak nJ,
 \qquad J=(\text{entries of }H),\qquad sJ\subset J^2,\quad s=\Tr F .
\]
For Theorem~\ref{th:oddorder} these are the
\hyperref[pr:generators]{generator calculation} and
\hyperref[pr:upper]{local bound}, since \(s\) maps to \(c+c^{-1}\).
At prime level \(J=\mathfrak n\) and the two inertia rows span
by the first step of Theorem~\xref{I.1}{th:primenormal}.
In the elementary case Theorem~\xref{I.1}{th:twist-grading} splits off
\(\mathcal D\) in \(C,A\) by the level shifts. The remaining
square-zero trace radical has basis the inertia rows
\(h,b\) of Theorem~\xref{I.1}{th:elementary}. Indeed Section~\xref{I.1}{sec:selmer}
bounds the trace cotangent dimension by \(\omega(N)+1\),
and doubling leaves the third coordinate outside the traces. Thus \(J\) is the span
of these two rows over the shift factor, and they stay independent
modulo \(\mathfrak n^2\). In the elementary and prime cases \(c^2=1\), so
\(s\in J\). In all cases \(T_2H=HF\) gives \(T_2J\subset J\).

\emph{Why the scalar class survives the ordinary mark.}
Use \(\Phi\) of Theorem~\xref{I.1}{th:frickecancel}, writing its
square-zero parameter as \(\epsilon\). In a suitable basis take
\(h=H_{11}\) and an off-diagonal entry \(j\) independent of it
modulo \(\mathfrak nJ\). This is possible since the diagonals
agree and \(\Phi(H)=\epsilon I\). Then \(J=(h,j)\) and
\(h^2=H_{12}H_{21}\in jJ\), so \(J^2=jJ\).
Thus \(J\) and \(s\) annihilate \(J/Cj\), a cyclic module
over \(C/(J,s)=L\). The image of its generator \(h\) under
\(\Phi\) is \(\epsilon\), so \(J/Cj\simeq\epsilon L\).
In particular \(Cj\) is intrinsic. The class representation
at \(F\) reduces to \(cI\) over \(L\) because \(c=c^{-1}\)
there. Applying \(\Phi\) to \(HF\) therefore gives
\[
             \Phi(T_2v)=c\Phi(v)\quad(v\in J).
\]
Thus \(Cj=Aj\). This is the step needed to retain a quotient
of the odd traces on adjoining \(T_2\).

The class map together with \(\Phi\) identifies \(C/Cj\)
with \(\mathcal D\ltimes L\), since it surjects on the class
part and gives the entire square-zero ideal on the kernel.
Here \(s\) maps to \((c+c^{-1},0)\) by the twisted trace formula.
Adjoin \(Y=T_2\) with \(Y^2+sY+1=0\) and the action just proved.
There are no further relations, since modulo \(J\) the doubled
class quotient has dimension \(d\) and \(J/Cj\) has dimension
\(l_0\).

\emph{Which prime generates the ideal?}
An inert trace dies in both class maps, hence belongs to \(Cj\).
It generates this ideal if and only if its linear term in the
trace ring is nonzero, since \(j\notin\mathfrak n^2\).
Indeed an element of \(Cj\) in \(\mathfrak n^2\) must belong to
\(\mathfrak n j\), hence cannot generate even over \(A\).
Scalar twists give zero derivative on a reflection. The remaining
derivative is precisely the weighted moving-pair sum above by
Section~\xref{I.1}{sec:selmer} in the cubic case and the
\hyperref[pr:generators]{reflection calculation} in general.
Indeed the tangent bound there is attained, with one nonscalar
direction represented up to scale and scalar twists by \(\eta\).
This gives the dimension test. We show next that generating
primes exist.

\emph{Joint distribution.}
Over \(\Omega\) adjoin square roots of all conjugates of \(\eta\).
This is a finite Galois extension of \(\Q\). Write \(v_i\) for the
sign bits of an element over \(\Omega\) on these roots. Multiplying
a fixed lift of the reflection by this element changes the bit
on a moving pair by \(v_i+v_{-i}\), by squaring the lift. Hence
the change in the reading is
\(\sum_i(\zeta^{2i}+\zeta^{-2i})v_i\).
The available vectors include all cyclic translates of the
dyadic inertia vector \(\varepsilon_i=(u_i-1)/2\bmod2\),
by evaluating at the local reciprocity image of \(-1\)
at each prime above \(2\). Here \(u_i\) are the dyadic values of
\(\eta\) in Section~\ref{sec:unitcoeff}.

Write \(D_\pm=\sum_i\varepsilon_i\zeta^{\pm2i}\). The translates
thus give the sequence
\(D_+\zeta^{2a}+D_-\zeta^{-2a}\), \(a\in\Z/n\).
Both coefficients are nonzero by the unit hypothesis
\(\det\mathsf D_\eta=D_+D_-\ne0\) in Theorem~\ref{th:oddorder}. In the
cubic cases this follows from the nonconstant inertia bits of
\(117,135,557\) (Section~\xref{I.1}{sec:units}). As \(a\) varies the joint values span the product of the trace
fields over \(\F_2\). Indeed any binary functional is a sum
of field traces against scalars. Expanding it on the sequence
for one orbit gives the distinct characters with exponents
\(\pm 2\cdot2^i\), \(0\le i<[k:\F_2]\), relative to that
\(\zeta\). Distinct orbits give disjoint lists. Independence
of characters forces every scalar to vanish.
Thus the change map is onto, and every fibre has the same size.
All reflections are conjugate. Chebotarev gives the asserted
relative densities, and in particular \(\mathfrak b=Cj\).

\end{proof}

\paragraph{The opening pair revisited.}
In Theorem~\ref{th:orbit17} at \(354871\), \(d=8\) and \(l_0=2\). Thus an inert \(T_q\)
has rank at most six on either length-sixteen block. In the
same order as in that theorem we obtain
\[
\begin{array}{c|c|c|c}
 \text{rank six on}&\text{proportion among inert primes}&q&
             (\nu_1,\ldots,\nu_8)\\ \hline
 \text{both}&225/256&23&10000010\\
 \text{first only}&15/256&97&00010011\\
 \text{second only}&15/256&151&10000111\\
 \text{neither}&1/256&3881&00000000
\end{array}
\]
For the last column start at the unique rational root of the
polygon of Appendix~\ref{app:certificate} modulo \(q\). Walk
eight edges over \(\F_{q^2}\) and test the unit by the power
\((q^2-1)/2\). Reversing the walk conjugates each value.
This measures the unsquared operator on the full algebra.
The squared action on the kernel layers in
Section~\ref{sec:primeranks} vanishes at every inert prime.

\subsection{Testing the position of the dyadic class}

So far the dyadic class has generated a direct factor.
The proof of Corollary~\ref{th:position} used only its order
and a sign representing \(c^{m/2}\). We illustrate the
distinction first with a mixed class, then with a square.
In both cases the calculation to watch is the quotient by
\(c+c^{-1}\) that defines \(L\).
\paragraph{A mixed dyadic class at 893751.}
Take \(x^3-x^2+94x+72\) with field discriminant
\(-893751=-3\cdot29\cdot10273\). The cubic class number is one,
the unit pattern is \(5,7,5\), and the quadratic invariant
factors are \(504,2\). In \(P=C_8\times C_2\) the primes
23 and 131 read generators \(d=(7,0), f=(0,1)\) up to
inversion. The dyadic class is \(c=d^2f\) up to inversion.
It is not a square, and \(c^2=d^4\) is a fourth power.
Thus \(\langle c\rangle\) cannot be a direct factor of order
four. The class of 10273 is \(c^2\) and its unit bit is one.

Write \(Y=T_{23}+1,\ Z'=T_{131}+1\). The lengths are 48 and 64.
Here \(L=\F_2[Y,Z']/(Y^4,(Z')^2)\), with socle generator
\(w=Y^3Z'\). The two products
\[
       wT_{59}^2=Y^{11}Z',\qquad
       wT_{59}(T_{67}+1+T_{59})
\]
are independent. Indeed 59 reads a nonsquare unit at the
degree-two prime, so \(T_{59}\in J\) reads \(j\). The prime
67 is inert in the cubic with trivial projected class and is
\(3\bmod4\), so \(T_{67}+1\in J\) reads \(h+j\) by the norm.
These rows suffice since \(w\mathfrak n J^2=0\).
The sign at 10273 gives \(Y^8\equiv j^2\bmod\mathfrak n J^2\)
by squaring its shift by \(1+Y^4\). The products therefore
read \(wj^2,whj\). The field inputs are checked by
\texttt{check\_dyadic\_position.py}.

\paragraph{Hilbert series for a direct factor.}
When \(d_0=c\), take \(Y_0=X\) and write
\(P=\langle c\rangle\times Q\). Use \(F'\) in place of
\(F\) throughout the following calculation. Write \([a]=1+z+\cdots+z^{a-1}\), \(H_D=\prod_i[n_i]\)
and \(H_L=[2]\prod_{i>0}[n_i]\). For \(L\) as in the
theorem let \(\mathfrak l\) be its radical, with nonpositive
powers interpreted as \(L\). The following formula needs only
ranks in \(J^2=L^2\). Put
\[
 V_i=\mathfrak l^{i-2}J^2+
       \sum_b\mathfrak l^{i-n_b} B_b^2,\qquad
 G_V(z)=\sum_{i\ge0}(\dim V_i-\dim V_{i+1})z^i .
\]
Then the radical Hilbert series is
\begin{equation}\label{eq:dirhilb}
 H_{\rm dir}=(1+z)H_D+2zH_L+G_V(z).
\end{equation}

Indeed put \(t=T_2+1\), \(\mathfrak n=\m_C\).
Write \(e=T_2+F_{11}\) for the error term.
The trace \(s\) at 2 lies in \(\mathfrak n^2\) by the
first-order calculation in Section~\xref{I.1}{sec:rows}, so \(t^2=s(1+t)\)
does not lower total degree. Also \(tJ\subset\mathfrak nJ\)
by the estimates for \(eJ\) and the residual diagonal entry.
Consequently in \(\m_A^i\) we need only \(\mathfrak n^i\)
and \(t\) times the pure monomials of degree at least \(i-1\)
in the dihedral box \(0\le a_j<n_j\). The latter are independent
modulo \(C\) by the free ordinary quotient. Here \(eJ\subset\mathfrak n J^2\)
after the bound on \(X^2J\), hence \(eJ^2=0\). Thus \(t\)
acts on \(J^2\) by an element of \(\mathfrak n\), namely
one plus the first diagonal entry of \(F\). A pure power
outside the box contains \(Y_b^{n_b}=B_b^2\), so its product
with \(t\) belongs to the next odd radical power as well.

For the odd powers, pure words in the box survive independently
modulo \(J\). Words with one kernel generator survive independently
modulo \(J^2\) in the two copies of \(L\). The discarded words
with one kernel generator are zero or reduce using
\(X^2J\subset\mathfrak nJ^2\), which preserves the degree bound.
Words with two kernel generators give \(\mathfrak l^{i-2}J^2\)
since \(h^2\in\mathfrak nJ^2\). The pure words outside the box
give exactly the other terms of \(V_i\). This proves
\(\m_A^i\cap J^2=V_i\) and the formula.

At 26855 and 231519 the complementary order is \(n=4,8\)
respectively and \(m=16\). In the presentations of
Theorems~\ref{th:kernel} and~\ref{th:powers231519}, \(X^{16}\)
is a basis vector of \(J^2\) over \(L\), and the other power
is a multiple of it. Since \(n\le16\), this gives
\[
      H_A=(1+z)[16][n]+(2z+z^2+z^{16})[2][n].
\]

\paragraph{What arithmetic is needed?}
Once the field hypotheses are certified, a finite marked
quotient for this test is the compositum of the unramified
extension of \(k_0\) cut out by the cubic character and \(P\),
with \(\Q(i)\) and the normal closure of
\(K(\sqrt{\eta})\). Mark the cubic subfield, the projections
to the cyclic factors and the chosen unit class. Mark the
dyadic decomposition groups, the ramified prime classes
and the Frobenius elements at the good primes used in the
product. Over \(k_0\) the first part has group \(C_3\times P\)
and conjugation acts by inversion. It gives the trace parameter
and \(c\). The character of \(\Q(i)\) supplies the scalar
inertia bit. At the three dyadic places the unit characters
read the unit classes in \(\Q_2^\times/\Q_2^{\times2}\).
At the ramified cubic places their unramified Frobenius bits
give the sign test. These extra quadratic extensions require
no odd finite ramification over the fields carrying the units.
The odd cubic class number and completeness of the chosen
class group and unit data are separate hypotheses.
The proof forces the same answer throughout this regime, so
this survival test cannot distinguish successive unramified
nonabelian layers within it.

\paragraph{A restriction on the tower question.}
Let \(\widetilde K\) be the normal closure of the cubic. On
\(\operatorname{Cl}(\widetilde K)[2^\infty]\) every transposition acts
by inversion, since the norm to its cubic fixed field has
odd order and is 2-primary. Thus the three-cycles act trivially.
Extension and norm between \(\widetilde K\) and \(k_0\) compose to cubing
in either direction on these groups, so the 2-primary group
of \(\widetilde K\) is \(P\). If \(P\) is cyclic the maximal unramified
pro-2 group over \(\widetilde K\) is itself cyclic. Indeed every finite
2-group quotient has cyclic abelianisation, hence is cyclic
by the Frattini quotient criterion. The same holds over
\(k_0\). Thus in the cyclic family there are no two different
second unramified 2-layers to compare. For instance 345991
and 546431 both give \(C_8\) with the dyadic class generating
the squares. Their unit patterns \(557,117\) differ, but the product \(Y^3hj\) of Section~\ref{sec:index} survives in both. This comparison keeps only the
indicated abelian marks.

\Needspace{10\baselineskip}
\subsubsection{When the dyadic class is a square}\label{sec:index}

We specialise Corollary~\ref{th:position} to
\(P=\langle d_0\rangle\times Q\) with \(c=d_0^2\).
Write \(n_0=|d_0|\ge8\)
for the order of the square root, so \(n_0=2m\) with \(m=|c|\) as throughout.
Set \(Y=T_\ell+1\) for a prime reading \(d_0\)
and write \(Z_i\) for the complementary trace shifts.
Put \(D=\F_2[Z_i]/(Z_i^{n_i})\) and denote reduction modulo
all \(Z_i\) by a star. Then \(L=D[Y]/Y^4\) and the lengths
are \((n_0+16)|Q|,(2n_0+16)|Q|\). Indeed \(x^2\) generates
the ideal of \(Y^4\) by scalar extension. In \(C\) itself
\(Y^4\) equals \(X^2\) times a unit modulo \(J^2\), by the
section modulo \(J^2\) in Section~\ref{sec:reconstruct}. Thus
\(Y^4J\subset\mathfrak nJ^2\). Squaring the sign shift
\(U(I)+1+Y^{n_0/2}\) gives \(Y^{n_0}\equiv j^2\bmod\mathfrak nJ^2\).
Consequently \(Y^3hj,Y^3j^2\) are independent in the fibre
and \(Y^3j^2=Y^{n_0+3}\) there.

For \(Q=1\) write \(L_1=Y^3j^2\) and \(W=Y^3hj\).
Multiplication by \(j\) identifies the two layers, so
\(\lambda(jx)=[\delta Y^3]\Phi(x)\) for \(x\in J\)
gives a functional on \(J^2\) with values \(0,1\) on
\(L_1,W\).

\paragraph{The cyclic Hilbert series.}
In \(J^2\) take the length-four chains beginning at \(hj,Y^{n_0}\).
Define \(\epsilon=1\) if at least one of \(Y^4h,Y^4j\)
has nonzero image modulo the \(Y^{n_0}\)-chain, and zero otherwise.
Then
\begin{equation}\label{eq:indhilb}
 H_{\rm ind}=(1+z)[n_0]+2z[4]+z^2[4]+z^{n_0}[4]
                  +\epsilon(z-1)z^4[2].
\end{equation}
Indeed use the word count of \eqref{eq:dirhilb} with \(F'\),
since \(eJ^2=0\). The words entering \(J^2\) from outside the
three chains begin at \(Y^{n_0},Y^4h,Y^4j\). The first gives the
term \(z^{n_0}[4]\), as \(t=T_2+1\) acts on \(J^2\) by a multiple
of \(Y\). The other two words are invariant and
\(Y^4J\subset YJ^2\). Thus modulo the \(Y^{n_0}\)-chain their only
possible nonzero value is \(Y^2hj\), since \(1+Y\) is odd and
the invariant powers are even. When \(\epsilon=1\),
the last two entries of the \(hj\)-chain move from degrees
\(4,5\) to \(5,6\). The correction in the formula
records exactly this change.

Thus \(L_1,W\) have radical orders \(n_0+3,5+\epsilon\).

\paragraph{The two controls.}
At 14351 and 345991 the lengths are 48 and 32.
For \(x^3-x^2+46x-208\) the field discriminant is
\(-345991=-31\cdot11161\), the cubic class number is one and
the dyadic residues are \(5,7,5\). The quadratic class group
is \(C_{312}\), with \(n_0=8\) and \(|c|=4\). Take
\(I_0=\{11161\}\) and \(\ell=11\), as checked by
\texttt{check\_residue\_patterns.py}.
The correction spaces in the localised diamond invariants
have affine dimensions 16 and 8, since a weight-two
correction vanishing on \(\Sigma\) belongs to \(A_1V_1\).
The restriction ranks are 32 and 24. Separate theta checks
of the two products and a supersingular calculation at 14351
are given in the supporting data.

\paragraph{A nontrivial complement at 433223.}
For \(x^3-x^2+14x+248\) the discriminant of the field is
\(-433223=-7\cdot199\cdot311\), the class number is one and
the dyadic residues are \(5,7,5\). The quadratic class group
has invariant factors \(216,2\). In coordinates modulo \(8,2\)
one can take \(c=(6,0)\), \(d_0=(7,0)\), \(d_1=(0,1)\).
The primes 83 and 251 read \(d_0,d_1\) up to inversion.
The ramified classes at 7 and 311 are \((4,0),(0,1)\)
and the unit is nonsquare at the ramified cubic place at 7.
These field calculations are reproduced by
\texttt{check\_index\_two\_complement.py}. Thus \(J^2\) has
dimension 16 and the full length is 64.

Set \(Y=T_{83}+1,\ Z=T_{251}+1\). Then
\[
 \begin{aligned}
           ZY^3T_{13}^2&=ZY^{11}\ne0,\\
           ZY^3T_{13}(T_{359}+1+T_{13})&\ne0 .
 \end{aligned}
\]
Indeed 13 has splitting type \(1+2\) in the cubic and the
unit is nonsquare at the degree-two place. Hence \(T_{13}\)
belongs to \(J\) and reads \(j\), since the degree-two place
kills rational classes. The prime 359 is inert in the cubic
with trivial projected quadratic ideal class. Hence
\(T_{359}+1\in J\), and its row vanishes on the positive
genus divisors. It reads one on \(-1\) and on the unit by
the norm, since \(359\equiv3\bmod4\). Its row is therefore
\(h+j\), by the row rule in Section~\xref{I.1}{sec:rows}. The checker verifies both inputs.

The row errors lie in \(\mathfrak nJ\), and
\(ZY^3\mathfrak nJ^2=0\) since \(Y^4J^2=Z^2J^2=J^3=0\).
Multiplication by \(Z\) embeds \((J^2)_*\) in \(J^2\) by
freeness over \(\F_2[Z]/Z^2\). Thus the first product detects
the forced class in the fibre, and the second detects \(Y^3hj\)
there.

\paragraph{The other unit pattern at 546431.}
Take \(x^3-x^2-22x-280\) at
\(546431=17\cdot32143\). The
\href{https://github.com/royvanrijn/jacobian-research/blob/8fbe53198fe78e87e76c0198d414ca0725a309f8/research/arithmetic/HECKE_DYADIC_CLASS.md\#arithmetic-prediction-at-546431}{prediction}
and \texttt{check\_fricke\_546431.py} use only field data.
The cubic and quadratic class numbers are 1 and 840, the
quadratic group is cyclic and the unit residues are \(1,7,1\).
The projected exponents at \(2,3,83,17\) are \(6,3,0,4\)
up to sign, and the ramified unit bit at 17 is one.
Put \(Y=T_3+1\). The degree-two place at 31 reads a nonsquare
unit, while 83 is inert in the cubic and \(3\bmod4\) with
trivial projected class. Thus \(T_{31},T_{83}+1\) belong to
\(J\) and read \(j,h+j\) by Section~\xref{I.1}{sec:rows}. Since
\(Y^3\mathfrak n J^2=0\), the two independent products are
\[
        Y^3T_{31}^2=Y^{11},\qquad
        Y^3T_{31}(T_{83}+1+T_{31})=Y^3hj .
\]
The odd and full lengths are 24 and 32. No Hecke table at
this level is needed.

\subsubsection{Integral comparison with a surviving kernel cube}\label{sec:7223}

At \(7223=31\cdot233\) the tame markings are still forced.
A modular-symbol calculation gives the length, a nonzero
kernel cube and the low weights used in the deformation
comparison. For the upper bound we recover the leading
off-diagonal coefficient of an adjusted Frobenius from an
integral sign quotient. This goes beyond the range of
Corollary~\ref{th:position} since \(|c|=2\).

\begin{theorem}[The block at \(7223\)]\label{th:smallindex}
For \(K\) defined by \(x^3-x^2-2x-32\), the refined
comparison of Theorem~\xref{I.1}{th:comparison} is an integral
isomorphism. Put
\[
 Y=T_3+1,\qquad q=Y^2,\qquad
 u=U_{31}+1,\quad v=U_{233}+1,\quad t=T_2+1 .
\]
The following relations present the trace ring \(C\)
and then \(A=C[t]\) in characteristic two.
\[
\begin{aligned}
 u^2=v^2=q^3&=0,&quv&=q^2(u+v),\\
 t^2&=0,&t(u+v)&=uv+quv,\\
 &&t(q+v)&=qu+uv+q^2v .
\end{aligned}
\]
The lengths are 20 and 24. We have
\(J=J_A=(u+v,q+v)\), \(J^4=0\) and
\[
             (q+v)^3=q^2v\ne0,\qquad
             J^3=Y^4J=\langle q^2u,q^2v,Yq^2u,Yq^2v\rangle .
\]
\end{theorem}

\begin{proof}
\emph{The field input.}
For the displayed cubic, \texttt{check\_index\_two\_14351.py}
gives class
number one, unit residues \(7,5,5\) in the order used here,
and nonsquare ramified residues at both level primes.
The genus character of 233 reads one at 3 and zero at 2.
In the class quotient \(Y\) generates \(\F_2[Y]/Y^4\).
Both ramified classes give the involution, so \(u,v\) map
to \(q\). These class data follow also from the cyclic
quadratic class group of order 84, genus theory and the fact
that neither ramified ideal is principal (use the principal
norm form).

\emph{The symbol check and the full presentation.}
We give details of the separate symbol computation
\texttt{check\_7223\_symbols.py}. Use the integral Manin
presentation as in Appendix~\xref{I.1}{app:symbols}, now on
\(\mathbf P^1(\F_{31})\times\mathbf P^1(\F_{233})\).
The involution has no fixed point at 31 and the order-three
map has none at 233. Eliminating a spanning tree gives
\(32\cdot234/6+1=1249\) relative generators.
Lift each bottom row to determinant one and apply the
continued-fraction algorithm to both endpoints, omitting
\(z\mapsto pz\) for \(U_p\).
The successive generalised kernels of \(T_3+1,T_7+1\)
have dimensions \(176,48\) modulo two. The cubic is
irreducible at both primes. The first operator already
removes the boundary since the cusps are rational and
\(T_3\) acts there by 4.

On the final space the script checks the displayed relations
and independence of the following matrices:
\[
 \underbrace{Y^i,uY^i,vY^i\ (0\le i<6),\ uv,Yuv}_{20},
 \qquad tY^i\ (0\le i<4).
\]
Here is why this tests one block. The joint integral projector
lifts by primary decomposition over \(\Z_2\). Its cuspidal
homology has rank 48, hence its cusp space has dimension 24
in characteristic zero by the two conjugate copies.
The full Hecke order on this projector has rank 24 by the
coefficient pairing, also in the presence of old forms.
Consequently the 24 independent reductions give a faithful
action of its reduction, generated by commuting nilpotent
shifts and the identity. It is local and contains the cubic
system, so is precisely \(A\). The trace relations span at
most the first 20 words, since multiplication by \(q\) also
gives \(q^2uv=0\). The other relations reduce all \(t\)-words
to the list, using \(t(q+v)^2\) for \(tq^2\).
The class quotient and \(A/J_A\) have lengths 4 and 8.
The displayed trace words belong to \(C\), and the class
quotient separates the four extra words modulo \(C\).
This gives both presentations and the asserted kernel powers.

\emph{Where the local quadrics stop.}
Use the row basis \(-1,\eta,233\) modulo the discriminant.
The level shifts read \((1,1,0),(0,1,0)\), and \(Y\) reads
one on 233. At 2 take \(E=e_{12}\) for the exceptional
embedding. In the first order of the trace radical
\(H=(u+v)I+vE\) and \(F-I=v(I+E)\).
Thus (\xref{I.1}{eq:quad}) and the two sign squares give just
\[
         u^2=v^2=t^2=tu=0,\qquad tv=uv .
\]
Their quotient has basis \(1,u,v,t,uv\) over \(\F_2[Y]\).
The block has Hilbert function \((1,4,5,5,4,3,2)\) by the
matrix products. The first loss is in radical degree four.
\(Y^2uv\) moves to degree five, where it equals the nonzero
\(Y^4(u+v)\). This compares the initial quadrics with the
block. The full refined deformation problem will give equality.

\emph{Two equal linear terms.}
Here is why one cannot assume both tame shifts have genus
degree zero. Put \(D_s=T_s-1\) for good primes inert in the
cubic. The same primary space gives, by direct evaluation
in \texttt{check\_cubic\_marks.py},
\[
 D_{19}=u+(1+u)Y^4+(1+Y)vY^4,\qquad
 D_{19}^2=0,\qquad D_{19}D_7=u(Y^2+Y^4).
\]
For the genus character of 233 the operator \(D_{19}\) has
degree zero and \(1+Y\) has degree one. If both \(u,v\) had
degree zero, the last summand in the first identity would be
a nonzero term of degree one, a contradiction. Freeness for a
level sign on the full algebra therefore cannot justify treating
both signs as elements of the invariant algebra.

There is still a class-group rule in degree three. For such
primes \(s\equiv3\bmod4\) with \((233/s)=1\), write either
class above \(s\) in the quadratic \(2\)-class group as the
\(2b_s\)-th power of a generator. This is possible by the genus
character. The row on \(-1,\eta,233\) is \((1,1,0)\), that of
\(u\), since the unit has norm \(-1\). Modulo the cube of the
trace radical the difference \(D_s-D_{19}\) lies in the span
of \(q,uv,Yu,Yv\). Apply the odd projection of
Theorem~\xref{I.1}{th:twist-grading}. The difference is even,
\(1+Y\) is odd and \(u,v\) have zero derivative at the residue
field. Modulo the radical square this kills the \(Yu,Yv\) coefficients.
In the class quotient the inverse odd character values add
to one and the class factors coincide, giving \(D_s=b_s q\)
there. Since \(D_{19}\) maps to \(q\), it follows that
\[
 D_s\equiv u+(1+b_s)q+c_s uv\bmod\m^3,\qquad
 D_sD_{s'}\equiv(b_s+b_{s'})uY^2\bmod\m^4 .
\]
Here \(b_7=0,\ b_{19}=1\). The cubic survives by the radical
dimensions above, since \(Y^3,uY^2,vY^2,uvY,tY^2\) span
degree three. An arithmetic proof of the lower bound without
the symbol calculation remains open.

\emph{Lifting the first coefficients.}
Take a sufficiently deep Artinian quotient \(S\) of
\(\mathcal R/2\) mapping to \(A\), with trace ring \(C_S\)
and ordinary unit \(T\). The argument of
Theorem~\xref{I.1}{th:comparison} and the three rows just read
give \(C_S=\F_2[Y,u,v]\) inside \(S\), with the corresponding
trace and tame lifts. Give \(Y\) weight one and \(u,v\)
weight two. Write \(O_d\) for the ideal of words of weight
at least \(d\) in \(C_S\), also using this convention in \(C\).
Apart from \(u^2=v^2=0\) there is no relation in weights
below six, by the homogeneous trace presentation in \(C\).
All leading coefficients in those weights therefore transfer
from \(C\) to \(C_S\).

Write
\[
 H=\begin{pmatrix}h&j\\ k&h\end{pmatrix},\qquad
 F_* = F(I+H)=\begin{pmatrix}a&g\\ l&d\end{pmatrix},\qquad
 s=a+d .
\]
Modulo the class kernel \(H=0\), \(F_*=(1+q)I\) since
the dyadic class is the involution. Combining this with the
three rows fixes even the pure \(Y^2\) terms:
\[
 h=u+v+O_3,\quad j=q+v+O_3,\quad k,g,l\in O_3,\quad
 a=1+u+O_3,\qquad s\in O_6 .
\]
The last estimate follows from the determinant and \(u^2=0\).
The trace kernel in \(C_S\) is \((h,j)=(u+v,q+v)\):
the last pair cuts out the class quotient, and its images
modulo the radical times that ideal are unchanged by the
errors in \(h,j\). Indeed an error in the kernel of weight
at least three has no constant coefficients on this pair.

We have \(jk=h^2\in O_6\) and \(jl+kg=sh\) by the ordered
equations. Multiplication by \(q+v\) is injective from
weight three to five on the graded pieces, as seen on
\(Yq,Yu,Yv\). Thus \(k,l\in O_4\).
We next show
\[
                         l=q(q+v)+O_5 .
\]

\emph{Removing the scalar character.}
It suffices to work in \(C\) for this coefficient. Twist by
\(1+u\xi\) as in the proof of Lemma~\xref{I.1}{lem:signtrace}. This kills the
31 shift and leaves the 233 shift unchanged. The twisted trace
ring is generated by \(Y'=Y+u+uY\) and \(v\).
Indeed the dyadic unit argument there works unchanged, the
level row at 31 removes one of the three possible tangents,
and the two displayed tangents remain independent in \(C\).
Apply trace descent (Lemma~\xref{I.1}{lem:fourmat}) to the twist,
using a change of basis congruent to the identity.
Its lower Frobenius entry agrees with \(l\) through weight
four. Scalar twisting does not affect that coefficient, and
a strict conjugation rescales \(l\) by a unit and adds
multiples of \(s\) and of \(g\) times a squared radical entry.
Since \(Y'^2=q\), the only possible weight-four terms are
\(q^2,qv\). From \(jl\in O_7\) and \(q^2v\ne0\) in \(C\)
their coefficients are equal. This uses the weight grading
of the verified trace presentation, in which \(O_7\) has
no component of weight six.

\emph{Forcing the coefficient by an integral trace.}
Take \(\Lambda=\mathcal T/(U_{233}-1)\).
It is torsion-free: the single sign acts freely modulo two
by Theorem~\xref{I.1}{th:free}, and lifting a free basis gives
integral freeness by Nakayama and equal ranks.
Let \(\mathfrak a=(U_{31}-1,T_3-1)\) in \(\Lambda\).
Modulo \(2,\mathfrak a\) the unit root \(\alpha\) remains
nonconstant by the doubled class quotient at \(Y=0\).

Lift the matrices to \(\Lambda\) using the integral representation.
Write \(H=\rho(\tau)-I\) with diagonal \(h,-2-h\).
Integrally \(F_*H=-\alpha^{-1}H\) since
\(\chi(\tau)=-1\) and \(\chi(\sigma)=1\). Taking traces gives
\[
             2(d+\alpha^{-1})=(a-d)h+lj+gk .
\]
If \(l\in O_5\), all three products on the right have weight
at least seven modulo two. More precisely choose word lifts
of each factor using its indicated weight. The errors in
the products are in \(2(2,\mathfrak a)\), since all factors
reduce into the trace radical. Each lifted word of weight
at least seven belongs to \(2(2,\mathfrak a)\) as well.
Indeed \(v=0\) here, \((U_{31}-1)^2=-2(U_{31}-1)\), and
the weight-six words \(Y^6,uY^4\) vanish modulo two in
this quotient by the Hecke presentation. Each occurs with
an extra radical factor. Division by two would give
\(\alpha^{-1}=1\) modulo \(2,\mathfrak a\), a contradiction.
This proves the asserted coefficient.

\emph{Closing the deformation bound.}
Return to \(S\). Put \(e=T+a\). The identity \(HF_*=TH\)
gives \(eh=jl,\ ej=hg+sj,\ ek=hl\). In particular
\(e(h,j)\subset O_5\). Since \(k\in(h,j)\cap O_4\),
we have \(k\in O_2(h,j)\) by independence of the initial
forms of \(h,j\) and their \(Y\)-multiples. Thus \(hl\in O_7\),
and \(jl=sh+kg\in O_7\) as well. In weight six these two
relations give
\[
                 q^3=0,\qquad q^2(u+v)+quv=0 .
\]
The associated graded trace ring therefore has length at
most 20 by the same word list. Since \(T\) preserves the
kernel \((h,j)\) and is quadratic over the traces, adjoining
it adds at most four dimensions. This meets the Hecke lower
bound in every \(S\). The special fibre lemma (Lemma~\xref{I.1}{lem:integral})
gives the integral isomorphism.
\end{proof}

\subsection{The presentation at 231519}\label{sec:table231519}
At \(231519\) the kernel cube vanishes. The issue is the
coefficient of a product between the two remaining layers.

\begin{theorem}[Complete presentation at 231519]\label{th:powers231519}
With \(Y=T_{11}+1,\ q=Y^2\), use the normalisation of
Section~\ref{sec:lift} with vertex zero at \(129\). Put
\[
  K_1=q+q^3,\qquad L_1=q^2+q^3,\qquad G_1=q+q^2 .
\]
Then the trace algebra has the following presentation on
\(X,Y,h,j\), writing \(J=(h,j)\).
\[
 \begin{gathered}
 J^3=X^2J=Y^8J=0,\qquad h^2=K_1j^2,\\
 \boxed{X^{16}=(1+q+q^2+q^3)j^2,\qquad Y^8=K_1j^2.}
 \end{gathered}
\]
For the full block put \(W=X^2+X^4+X^8+X^{16}+L_1j^2\)
and adjoin \(Z\) with
\[
 \begin{aligned}
 ZJ^2&=0,& Z^2&=WZ+W+X^2,\\
 Zh&=K_1hj+L_1j^2,& Zj&=G_1hj+K_1j^2 .
 \end{aligned}
\]
\end{theorem}

For the proof see Appendix~\ref{app:231519}. Reciprocity gives
\(L_1=K_1G_1\) and hence \(X^2J=0\). The boxed power relations
need the additional readings in \S\ref{sec:power}.

\subsection{Unbounded information in a single cubic product}\label{sec:fliptower}

At \(3431\) two multipliers read two coordinates. Above \(431\)
we can fix one multiplier throughout a tower. We must choose
each prime so that no earlier square falls into the radical cube.

The first two primes, \(37\) and \(9421\), illustrate the question.
The two projected readings together give four answers. The whole
product gives eight. Which field detects the missing bit? We first
construct the tower, then determine what the projections see.
In \S\ref{sec:whole} we recover the least field for the whole product.

\Needspace{6\baselineskip}
\begin{theorem}[One product in a squarefree tower]\label{th:fliptower}
Let \(\Omega\) be the splitting field of \(y^3-y-8\).
There are distinct primes \(q_0=37,q_1,q_2,\ldots\) such that,
in the full mod-\(2\) block \(A_r\) of this residual system at
\[
 N_r=431\prod_{i=0}^r q_i,\qquad
 U_{q_i}\equiv1\bmod\m_r,
\]
the single product
\[
       (U_{37}+1)(T_\ell-T_3)\pmod{\m_r^4}
\]
admits \(r\) independent binary linear readings on
\(\m_r^3/\m_r^4\). Here \(\ell\) runs through good primes
with the same Frobenius class as \(3\) in the field \(B\)
of Theorem~\ref{th:flips} for \(A_r\). In particular all
\(T_\ell-1\) agree modulo \(\m_r^2\).

Even on fixing any further finite abelian data over \(\Omega\)
as in that theorem, every binary word occurs with relative
density \(2^{-r}\). A governing field over the fixed input
needs relative degree at least \(2^r\) for the product and
exactly \(2^r\) suffices for the readings. Each reading
factors through a six-dimensional quotient of the block.
\end{theorem}

\begin{proof}
\emph{Choosing compatible primes.}
Use the notation of Theorem~\xref{I.1}{th:raised431} at \(p=431\).
Here \(K=\Q(y)\) with \(y^3-y-8=0\) has class number one. Order the dyadic places by
the residues \(3,1,5\) of \(\eta=6y-13\). Choose the normalised
generators \(x_i\) of the simple primes \(\mathfrak p_i\) so that
\[
 \operatorname{Nm}x_i=-q_i,\qquad
 x_i\bmod8=(1,1,3),\qquad
 \nu_{\mathfrak l_j}(x_i)=0\quad\text{for all }i,j ,
\]
where \(\mathfrak l_j\) is the degree-two prime above \(q_j\)
and \(\nu\) denotes the nonsquare bit.
All \(q_i\) are inert in the quadratic field. Start with
\(x_0=-7y^2+11y+9\) at \(37\).

For each new prime prescribe the same dyadic residues, residues
at \(\mathfrak r,\mathfrak s\) above \(431\), and real sign as
\(x_0\). Prescribe residue one at each earlier \(\mathfrak l_j\).
The Chinese remainder theorem with the real sign gives a
representative for a ray class with these generator conditions. Take a new
degree-one prime therein by the ray class prime theorem
\cite[Theorems 0.5 and 0.8]{I.3-MilneCFT}\cite[8.30--8.31]{I.3-MilneANT}.
Its generator has negative norm, and its norm modulo \(431\)
gives the same quadratic inertness as for \(37\). The dyadic
residues give \(q_i\equiv5\bmod8\). The normalisation in
Theorem~\xref{I.1}{th:raised431} gives eligibility and the diagonal
condition \(\nu_{\mathfrak l_i}(x_i)=0\).

For the reverse condition, apply Hilbert reciprocity to
\(x_i,x_j\) in the cubic for \(i\ne j\). The real and dyadic
contributions are both one in additive notation. The two
remaining possible bits at the simple primes are therefore equal.
The same reasoning over \(\Q\) for \(-q_i,-q_j\) gives equality
of the rational bits \cite[III, Theorem 4.4 and V, Example 5.4]{I.3-MilneCFT}.
At \(q_j\) the rational bit for \(-q_i\) is the sum of the
simple and degree-two bits for \(x_i\), by the residue norm.
Thus \(\nu_{\mathfrak l_j}(x_i)=\nu_{\mathfrak l_i}(x_j)\).
For a concrete prefix one can follow \(37\) by
\(9421,14821,15053,123853,186709\).
The script \texttt{check\_independent\_flips.py} checks the
normalisations and all ordered pairs directly.

\emph{Keeping one square.}
For each \(0\le i\le r\) fix \(U_{431}=U_{q_i}=1\)
in the single raise at \(431q_i\). The pair left by the
residue test is \(1,1\), so the fixed-mark presentation of
Theorem~\xref{I.1}{th:raised431} has exponent at least four.
Killing its socle generator \(z\) and \(c_i^3\) gives
\[
                        H_i=\F_2[c_i]/c_i^3 .
\]
Here \(c_i\) is the inertia coordinate of that theorem.
The scalar correction contains \(U_{q_i}+1\), so disappears.
Thus the inertia difference at \(q_i\) has linear term
\(c_iJ\) in the cyclic basis. At \(q_j\), \(j\ne i\), the
moving orbit reads \(\nu_{\mathfrak l_j}(x_i)c_i=0\),
so \(T_{q_j}\in(c_i^2)\).

\emph{Restoring the other marks.}
In the full block at \(N_r\) take the old quotient from
\(431q_i\), then pass to \(H_i\). The old-image argument of
Theorem~\xref{I.1}{th:once} applies even though \(q_i\) need not
belong to the residual conductor. Indeed the independent
translates of each newform at the smaller level, including
any earlier old multiplicities, gain a separate two-dimensional
factor at each new prime \cite[Theorem 1.22]{I.3-DDT}.
The companion matrices commute with the original action and
their squarefree monomials on the last translate form a basis.
This proves the same free presentation over the smaller order
before reduction. All added roots reduce to one.

Write \(T_{q_k}=d_{ik}c_i^2\) in \(H_i\) for \(k\ne i\),
where \(d_{ik}\in\F_2\). The added equation for
\(w_k=U_{q_k}+1\) is \(w_k^2=(1+w_k)d_{ik}c_i^2\).
For \(i\ne0\) send \(w_k\) to \(d_{ik}c_i\) for
\(k\ne0,i\) and retain
\(w=w_0\). This gives a surjection
\[
 A_r\twoheadrightarrow
 H_i[w]/(w^2-(1+w)d_{i0}c_i^2).
\]
The right side is free on \(1,w\) over \(H_i\). Its radical
fourth power vanishes since \(w^4=c_iw^2=c_i^3=0\), and its
third power has basis \(wc_i^2\).
Taking this coefficient defines the \(i\)-th reading.

\emph{Separating the commutators.}
At the top level trace descent (Lemma~\xref{I.1}{lem:fourmat})
applies even with old multiplicities, since good traces act
by scalars on each newform component. In the \(i\)-th quotient
Chebotarev gives equality of traces with the single raise.
Uniqueness up to conjugacy therefore lets us compute scalar
commutators in the smaller representation.

For each \(i\) take a tame inertia generator at \(q_i\) and
a conjugate whose residual change of basis carries \(J\)
to a different nonzero square-zero matrix. Both elements
fix \(\Omega\). Their commutator maps to \((1+c_i^2)I\)
in the \(i\)-th quotient by the matrix calculation of
Theorem~\ref{th:flips}. In every other quotient the
representation is unramified at \(q_i\), giving the identity.
Since \(3\) is inert in the cubic, the trace at \(3\) is a unit.
Translation by this commutator therefore changes the product
by \(wc_i^2\) in exactly one quotient. The resulting matrix
of readings is the identity. Theorem~\ref{th:flips} proves
the assertions. For the lower bound one may even start with
less abelian data. Adjoining \(B\) to both the input and a
governing field can only decrease the relative degree.
\end{proof}

The six-dimensional quotients forget interactions between
different ramified directions. First we keep all their old
translates together. This gives a quotient in which every
ordered pair of distinct primes contributes a cubic class.
Section~\ref{sec:whole} then computes what this projection loses.

\Needspace{8\baselineskip}
\begin{corollary}[The simultaneous quotient]\label{cor:joint}
In Theorem~\ref{th:fliptower} put \(t=r+1\ge2\),
\(Q=\prod_{i=0}^{t-1}q_i,\ U_Q=\prod_{i=0}^{t-1}U_{q_i}\)
and \(w_j=U_{q_j}+1\).
The block has a quotient with Hilbert series
\[
                        (1+tX)(1+X)^t .
\]
There are good primes \(\ell_i\) over the class of \(3\) in
\(B\) for which the \(t(t-1)\) classes
\[
         w_j(T_{\ell_i}-T_3)\quad(i\ne j)
\]
are linearly independent in \(\m_r^3/\m_r^4\).
For a \emph{single} varying probe \(\ell\), the product
\[
                 (U_Q+1)(T_\ell-T_3)\pmod{\m_r^4}
\]
has \(t\) independent readings under the same abelian restrictions,
with all words of relative density \(2^{-t}\). The product
in this quotient has least relative governing degree \(2^t\).
\end{corollary}

\begin{proof}
Take the old quotient from the base block reduced to its
residue field and, separately, those from each \(H_i\),
now including \(i=0\). Denote them by
\[
 \begin{split}
 D_*&=\F_2[w_j:0\le j<t]/(w_j^2:j<t),\\
 D_i&=H_i[w_j:j\ne i]/
       (w_j^2-(1+w_j)d_{ij}c_i^2:j\ne i).
 \end{split}
\]
In \(D_i\) we have \(w_i=0\). Use the image of \(A_r\) in their product.
This distinction matters since the quotients have a common
residual system.

There is an element \(X_i\) supported on the \(i\)-th component
with value \(c_i\). Indeed take the trace difference on
\(\tau_i g,g\) for inertia at \(q_i\) and
\(\Tr(J\bar\rho(g))=1\) in its cyclic basis. Such a \(g\)
exists by the full residual image. All other components are
unramified at \(q_i\). In \(D_i\) both traces come from \(H_i\),
so the difference is \(c_i+\alpha c_i^2\). Add \(\alpha\)
times its square. These trace arguments use the same
identification on old components as in the theorem.

The image is generated by the \(X_i,w_j\). After matching
the \(D_*\)-component by a polynomial in the \(w_j\), each
remaining component vanishes modulo \(c_i\), since reduction
there gives the same values on good traces, \(T_2\),
\(U_{431}\) and all the surviving marks as in \(D_*\) with \(w_i=0\). Such components
are generated separately by the \(X_i\) and their multiples.
The complete relations are
\[
 X_iX_k=0\ (i\ne k),\quad X_i^3=w_iX_i=0,\qquad
 w_j^2=(1+w_j)\sum_{i\ne j}d_{ij}X_i^2 .
\]
Indeed, writing \(w_S=\prod_{j\in S}w_j\), reduction gives
\[
 w_S,\qquad X_iw_S,\ X_i^2w_S\quad(i\notin S
 \text{ in the last two families}).
\]
Each substitution reduces the number of \(w\)-factors
and never lowers total degree. Projection first to \(D_*\),
then to the monic free bases in \(D_i\), proves independence.
These are therefore bases by radical degree as well, giving
\((1+X)^t+t(X+X^2)(1+X)^{t-1}\).

Choose \(\ell_i\) by Chebotarev to represent the product of
the \(i\)-th inertia commutator with Frobenius at \(3\) in
the finite image through degree two. The commutator is
trivial on \(B\). The trace difference is in \(\m_r^2\)
and has image \(X_i^2\) modulo the third power. Thus the
displayed classes map to distinct basis monomials. Finally
\(U_Q+1\equiv\sum_j w_j\bmod\m_r^2\). For each \(i\) read
the coefficient of \(X_i^2w_j\) with \(j=(i+1)\bmod t\).
The commutators give the identity matrix on these readings.
Conversely \(T_\ell-T_3\) vanishes in \(D_*\) and comes from
\(H_i\) in \(D_i\). Since it lies in \(\m_r^2\), its image
is \(\sum_i\epsilon_i X_i^2\) for bits \(\epsilon_i\).
The readings recover precisely these bits, so determine even
the whole product in this quotient. Theorem~\ref{th:flips}
gives the density and least degree.
\end{proof}

For example, take just \(37,9421\) at level \(150236687\).
Read the coefficients of \(X_0^2w_1,X_1^2w_0\) in
\((U_{9421}+1)(T_\ell-T_3)\) and
\((U_{37}+1)(T_\ell-T_3)\), respectively. The two
commutators and their product, together with the identity,
give \(10,01,11,00\) relative to the probe \(3\).
Each occurs with relative density \(1/4\).

\subsubsection{The least field for the whole product}\label{sec:whole}

For the same two primes the full product with \(U_Q+1\)
gives eight answers, as does the product with \(U_{37}+1\).
The third bit measures the product of the two inertia
parameters, invisible in both old projections. We transfer
a simultaneous Galois lift to the full Hecke algebra by
Theorem~\xref{I.2}{th:transvection}. Its proof in Section~\xref{I.2}{ch:11} uses
only the local calculation and saturation.

Use the primes of Theorem~\ref{th:fliptower}, including \(37\).
Write \(t=r+1,\ A=A_r,\ \m=\m_r,\ w_i=U_{q_i}+1\), and use
\(F,B,\Omega,W\) of Theorem~\ref{th:flips} for this full block.
Here \(F\) records the representation modulo \(\m^3\).
For a nonempty subset \(S\) of the \(t\) indices write
\(w_S=\prod_{j\in S}w_j\).

\begin{theorem}[The whole product in the tower]\label{th:whole}
One has \(\dim W=t\). For \(s=|S|\) the two maps
\[
 \operatorname{Sym}^2 W\longrightarrow W^2
       \xrightarrow{\ w_S\ }\m^{s+2}/\m^{s+3}
\]
are injective. For a varying prime \(\ell\) in the Frobenius
class of \(3\) in \(B\), the least governing field over \(B\) for
\[
             w_S(T_\ell-T_3)\pmod{\m^{s+3}}
\]
is \(F\), and
\[
                [F:B]=2^{\binom{t+1}{2}} .
\]
Each of these values has the same relative natural density.
The same assertions hold with \(B,F\) replaced by \(B',B'F\)
on any class above the given one as in Theorem~\ref{th:flips}.
For degree three one can use any nonzero binary linear combination
of the \(w_j\), in particular \(U_{37}+1\) or \(U_Q+1\)
with \(Q=\prod_i q_i\), the latter taken to first order.

Both fields can be constructed without the Hecke block.
Let \(\sigma\) run over the three embeddings of \(K\) into
\(\Omega\), with \(\eta,x_i\) as in Theorem~\ref{th:fliptower}.
For the simultaneous quadratic lift \(R\) below, write \(F_R\)
for its field. Then
\[
  B=\Omega\bigl(\sqrt{\sigma\eta},\sqrt{\sigma x_i}:\sigma,i\bigr),
  \qquad [B:\Omega]=2^{3(t+1)},\qquad F=BF_R .
\]
For \(\ell\) varying over \emph{all} good primes the least
Galois field over \(\Q\) for the displayed product is \(F\)
itself, of degree \(6\cdot2^{3(t+1)+\binom{t+1}{2}}\).
\end{theorem}

\begin{proof}
\emph{The upper bound.}
Write \(k=\F_2\). The refined comparison at \(431\) follows
from Theorem~\xref{I.1}{th:primenormal}. All the added Frobenius
elements are transvections, so Theorem~\xref{I.2}{th:transvection}
identifies the full marked ring at every step.

On a tangent of \(A\) write the inertia difference at \(q_i\)
as \(b_i(\bar F_i+I)\), with \(F_i\) a Frobenius lift.
Here and below we use the same letter for an inertia parameter
and its linear term. In the permutation basis of
Section~\xref{I.1}{sec:selmer} its fixed bit is \(b_i\) and its
two moving bits are zero. Thus, modulo the discriminant,
the possible square classes are spanned by
\[
                       -1,\ \eta,\ x_0,\ldots,x_{t-1}.
\]
Indeed the valuations at the degree-two primes are zero
modulo two, and the cubic has class number one. At \(q_j\)
the trace derivative is zero by \(\Tr F_j=U_{q_j}+U_{q_j}^{-1}\).
It reads the bit on the moving orbit as in the added row
of Theorem~\xref{I.1}{th:raised431}. This also works for \(x_j\)
since its moving valuations vanish. Every \(x_i\) gives zero
and \(\eta\) gives one. Hence the coefficient of \(\eta\)
vanishes. Rational classes give zero on transposition traces.
Dualising shows \(W\subseteq\langle b_i\rangle\).

\emph{Keeping all the quadratic terms.}
Put \(C=k[c_0,\ldots,c_{t-1}]/\mathfrak c^3\),
\(\mathfrak c=(c_i)\). We first construct a determinant-one
representation \(R\) over \(C\), with linear cocycles \(Z_i\)
the Kummer classes of \(x_i\) in the permutation module
\(V=\operatorname{ad}^0\bar\rho\). We want inertia trace zero
at \(431\), and at \(q_i\) we require
\[
      R(\tau_i)=I+c_i(R(F_i)+I),\qquad
      s_i=\Tr R(F_i)\in\mathfrak c^2 .
      \tag{IN}
\]
Choose the tame generator \(\tau_i\) and a Frobenius
lift \(F_i\) with \(\chi_{-q_i}(F_i)=0\), possible since
this character is ramified.
At \(2\) all three local characters of \(x_i\) are trivial
except for the third, represented by \(3\) modulo eight.
Thus for \(g\in G_2\) we have
\[
       R(g)-I\equiv\chi_3(g)\Big(\sum_i c_i\Big)n_3
                \pmod{\mathfrak c^2},\qquad n_3^2=0 ,
\]
where \(\chi_3\) is the binary Kummer character of \(3\).
We require the quadratic entries there to be unit characters.

Here are the existence and correction arguments. Take
\(\Sigma=\{2,431,\infty,q_0,\ldots,q_{t-1}\}\).
Lift the linear representation to determinant-one matrices.
The group-law defect has coefficients in \(V\otimes\mathfrak c^2\).
It vanishes locally in cohomology. At \(2\) the displayed
linear formula already gives a representation. At infinity
lift the involution in a cyclic basis. At \(431\) tame inertia
has trace zero through degree one by the even ramified valuation.
It is a transvection in an adapted basis. Frobenius commutes
with it, so is upper triangular with equal diagonal entries.
Take Frobenius with residual image \(I\). Its diagonal is
one through degree one by the square residues of the \(x_i\)
at the ramified prime \(\mathfrak r\). Lift both matrices
as upper unipotents.
At \(q_i\) lift \(R(F_i)\) arbitrarily with determinant one.
The trace is already zero to first order. Formula (IN)
gives commuting inertia of square one and determinant one
by Cayley--Hamilton and \(c_i s_i=0\). This checks all local
lifts, including the mixed coefficients. The
scalar obstruction lemma (Lemma~\xref{I.1}{lem:scalarobs}) of Section~\xref{I.1}{ch:3},
applied coefficient by coefficient, kills the global obstruction.

For a resulting global lift the entries at \(2\) are additive
after subtracting \(I\), since all products of two linear
terms there vanish. At each \(q_i\) compare inertia with the
chosen local lift. The discrepancy for each quadratic monomial
is a vector in \(V^{\bar F_i}\), since the residual inertia is
trivial and \(q_i\) is odd. Its two coordinates are the
valuations at the simple and degree-two primes, by local
Shapiro. At \(431\) only the trace error needs correction,
by the ramified valuation. Prescribe these bits and the three
dyadic valuation corrections simultaneously by a global
\(V\)-cocycle for each monomial. This is possible by Kummer
theory since all the corresponding primes in the cubic are
principal. No unramified bits have to be prescribed. Changing
Frobenius in degree two leaves the inertia formula (IN)
unchanged. This proves the asserted existence of \(R\).

\emph{Restoring the marks.}
Allow the quadratic traces \(s_i\) to take their actual values.
Form the finite free \(C\)-algebra
\[
       D=C[v_i:0\le i<t]/(v_i^2-(1+v_i)s_i:i<t).
\]
Its basis is the squarefree monomials in the \(v_i\).
Together with the monomial basis of \(C\) this basis respects
radical degree, since reduction never lowers degree.
In particular \(C\) injects even into \(D/\m_D^3\).

Put \(\chi_i=\chi_{-q_i}\) and set
\[
 \xi(g)=\prod_i(1+c_i v_i\chi_i(g)),\qquad
 \rho=\xi R,\qquad U_i=\xi(F_i)(1+v_i),\qquad\alpha=1.
\]
Every factor of \(\xi\) squares to one since
\(c_i^2v_i^2=0\). At \(q_i\) the trace equation follows from
\(s_i=v_i^2/(1+v_i)\), and
\[
  \rho(\tau_i)-I=c_i(1+c_i v_i)\xi(F_i)
                      \bigl(\rho(F_i)+U_i I\bigr).
\]
The scalar coefficient kills \(U_i^2-1\).
Consequently both products of this inertia difference with
the appropriate Frobenius factors vanish by Cayley--Hamilton.
Its square and trace vanish as well. This gives the marked
identities on the whole group by taking powers. At \(431\)
the twist is unramified.

At \(2\) every \(\chi_i\) equals \(\chi_3\), since
\(-q_i\equiv3\bmod8\). Write \(\xi=1+a\chi_3\) locally,
where \(a\in\mathfrak cD,\ a^2=0\). Modulo
\(\mathfrak c^2 D\) every difference \(\rho(g)-I\) is
\(\chi_3(g)((\sum c_i)n_3+aI)\). The square of the matrix
in parentheses is zero, so all ordered products vanish
exactly. The traces vanish by the determinant and the
square-zero linear term. The entries of the differences
remain unit characters, since the cross term uses
\(\chi_3(g)^2=\chi_3(g)\). The
finite flat test (Lemma~\xref{I.1}{lem:flattest}) applies.
Thus the marked pair gives a homomorphism \(A\to D\)
by the full comparison.

\emph{Reading the field.}
The images of \(w_i,b_i\) to first order are \(v_i,c_i\).
In fact \(b_i\in W\). Take the trace difference on
\(\tau_i g,g\), with \(\bar\rho(g)\) a transvection distinct
from \(\bar F_i\). Both traces have transposition rows by
Chebotarev, and the difference reads \(b_i\). The map to
\(D\) is therefore surjective by Nakayama. For all \(i\le j\)
and all \(S\) the products in question have distinct leading
monomials \(v_S c_i c_j\), including when \(i\) or \(j\)
belongs to \(S\). This proves the two injections and the claim
about linear combinations. By Theorem~\ref{th:flips} the central
translations run through all of \(W^2\). Multiplication by
\(w_S\) reads these translations faithfully even for \(s>1\),
since errors in \(\m^3\) disappear modulo \(\m^{s+3}\).
The same Chebotarev argument gives both minimality and density.

\emph{The abelian input.}
Call the displayed Kummer field \(B_0\). On \(G_\Omega\) the
three coordinates of a Shapiro cocycle are the Kummer
characters of the three conjugates. The linear terms of \(R\)
therefore recover all the \(\sigma x_i\) characters. In
\(D/\m_D^3\) the scalar twist contributes only mixed \(c_i v_i\)
terms beyond the identity. Thus a matrix trivial there has
trivial \(R\)-component by the monomial basis, so \(F_R\subset F\).

To recover the unit, use the dual-number lift with cocycle
\(\epsilon Z_\eta\) at \(431\), with \(\epsilon^2=0\) and
ordinary mark one. This is allowed since the ramified valuation
is even, the dyadic characters are units and the ordered
products vanish. The trace at every \(q_i\) is \(\epsilon\)
by eligibility. Keep inertia trivial at all these primes and
take \(U_i=1+v_i\) in
\[
 D_\eta=k[\epsilon,v_0,\ldots,v_{t-1}]/
           (\epsilon^2,\ v_i^2-(1+v_i)\epsilon:i<t).
\]
The comparison gives a map from \(A\). With weight two on
\(\epsilon\) and one on each \(v_i\), the basis
\(\epsilon^a v_J\), \(a=0,1\), respects these weights by
monic reduction. In particular \(\epsilon\) survives modulo
the radical cube. Hence \(B_0\subseteq B\).
The \(3t\) prime classes are independent even modulo units,
by the disjoint simple-prime supports of the three conjugates
above each \(q_i\). For the three unit classes, at any dyadic
place the residues are \(3,1,5\) in some order. The classes
of \(3,5\) are independent, and varying the place permutes the
three entries transitively. This proves \([B_0:\Omega]=2^{3(t+1)}\).

\emph{No other abelian characters.}
For \(h\in P\) the linear part \(L_h\) of \(h-I\) has entries
in \(W+\langle u\rangle\), where \(u=U_{431}+1\).
Indeed the only remaining tangent class after the \(x_i\)
is \(-1\), detected by the \(431\)-mark at the ramified prime.
The discriminant ambiguity is a matrix coboundary and vanishes
on \(G_\Omega\). The off-diagonal entries lie in \(W\) since
the remaining character is scalar. As \(\Tr L_h=0\) and
\(u^2=0\), we have \(L_h^2\in W^2 I\).
Thus \(h^2\in[P,P]\) by Theorem~\ref{th:flips}, so \(B/\Omega\)
is elementary abelian.

The class number of \(\Omega\) is odd. Otherwise the involution
of \(\Omega/K\) fixes a nonzero unramified quadratic character,
giving a Galois extension of degree four over \(K\). The only
finite ramification in \(\Omega/K\) is at the simple prime
over \(431\), since the decomposition group there is the
inertia group of order two. Its inertia in the degree-four
extension still has order two. The fixed field of this inertia
is therefore quadratic over \(K\) and unramified at every
finite place. But \(K\) has narrow class number one, since
it has one real place and class number one
\cite[Theorem 0.5 and p.~6]{I.3-MilneCFT}.

Every quadratic character of \(B/\Omega\) is a unit class
at the dyadic places by the finite
flat test (Lemma~\xref{I.1}{lem:flattest}) on the full representation modulo \(\m^3\).
At \(431\) the inertia generator squares to one already
upstairs, so there is no ramification over \(\Omega\).
Thus odd valuations can occur only at the \(3t\) places over
the \(q_i\). Since \(\Omega\) is totally imaginary of degree
six, its units modulo squares have dimension three
\cite[Theorem 5.9]{I.3-MilneANT}.
Kummer theory and odd class number give the upper bound
\(3+3t\). Hence \(B=B_0\).
On \([P,P]\) the scalar twist in \(D\) is trivial and the
quadratic monomials \(c_i c_j\) separate the commutators.
This proves \(F=BF_R\) for any of the indicated lifts.

\emph{Minimality without a prescribed class.}
The field \(F\) suffices since the multiplier has order \(s\).
Suppose a finite Galois field determines the product outside
finitely many primes. Let \(h\in G_\Q\)
fix the proposed field. By Chebotarev in the compositum with
\(F\), the answers on \(gh,g\) agree for every \(g\in G_\Q\). The matrices of \(g\) span
\(M_2(A)\) by residual absolute irreducibility and Nakayama.
The trace pairing therefore gives
\[
           w_S(\rho_A(h)-I)=0\bmod\m^{s+3},
\]
where \(\rho_A\) denotes the full representation.
In \(D\), read successively the coefficients of \(v_S\),
\(v_S c_i\) and \(v_S c_i c_j\). The first two readings
force \(R(h)=I\bmod\mathfrak c^2\). The scalar twist cannot
affect the last readings since its leading terms have one \(c_i\)
and one \(v_i\), and a repeated \(v_i\) introduces two more
inertia factors. Hence \(R(h)=I\). In \(D_\eta\) the independent
term \(\epsilon v_S\) forces the unit cocycle to vanish on
\(h\) as well. The same coefficient argument works with any
nonzero linear combination of shifts by choosing one nonzero
index. Thus \(h\) fixes \(F_R\) and all the displayed square
roots, so it fixes \(F\).
\end{proof}

\paragraph{A check at \(15947=431\cdot37\).}
The primes \(3,11\) are inert in \(K\), and \(-1,-37\)
are nonsquares at both. Thus they give the same class in \(B\).
Indeed, align the residual three-cycles. Cubing reads on each
orbit the quadratic symbol of the norm, here \(-1\) or \(-37\).
Equal cubes suffice since the kernel of the orbit sum on a
binary triple consists of differences under cyclic permutation,
which conjugation removes. The symbol calculation in
\texttt{check\_squarefree\_431.py} gives
\[
 T_{11}-T_3\equiv T_7^2\bmod\m^3,\qquad
 (U_{37}+1)(T_{11}-T_3)\in\m^3\setminus\m^4 .
\]
Thus the two probes realise both answers in the first block.

\paragraph{What first changes in higher degree?}
For any \(d\ge3\) take \(s=d-2\). On the class of \(3\) in \(B\)
all these products vanish below degree \(d\) while the probe trace can already
vary in degree two. For a stronger question keep the multiplier
\(U_{37}+1\) linear and insist that the trace itself agree
through degree \(d-2\). The next example does this twice at
one level.

\Needspace{8\baselineskip}
\begin{corollary}[Later changes of the probe]\label{cor:laterprobe}
At \(431\cdot37\cdot9421\cdot12653\) take the same residual
system and added roots one. For each \(d=4,5\) there are good
primes \(\ell\) with
\[
 T_\ell-T_3\in\m^{d-1},\qquad
 (U_{37}+1)(T_\ell-T_3)\in\m^d\setminus\m^{d+1}.
\]
One may require the class of \(3\) in any prescribed finite
Galois field over \(\Q\) abelian over \(\Omega\), and also
in the field of the full representation modulo \(\m^{d-1}\).
\end{corollary}

\begin{proof}
Add \(q_2=12653\) to the pair \(37,9421\), using
\(x_2=33y^2-13y-127\). It has the same normalisation.
Of the nine bits \(\nu_{\mathfrak l_j}(x_i)\) only entries
\((1,2),(2,1)\) are one, as checked in
\texttt{check\_independent\_flips.py}.
In the tangent calculation above write \(z\) for the coefficient
of \(\eta\). The three Frobenius trace equations give
\(z=z+b_2=z+b_1=0\). Thus inertia at \(9421\) is trivial
modulo \(\m^2\).

Take the old quotient from the two-prime construction \(D\)
in Theorem~\ref{th:whole}, adjoining \(v=U_{12653}+1\)
with \(v^2=(1+v)T_{12653}^{(0)}\) as in
Theorem~\ref{th:fliptower}. The old trace is \(c_1\) plus
terms of degree at least two by the residue row. Assign weight
two to \(c_1\) and one to \(c_0,v_0,v_1,v\).
The three monic reductions never decrease weight, first
reducing \(v\), then the two earlier marks. Hence the \(n\)-th
radical power maps into the span of basis monomials of weight
at least \(n\).

Commute a generator at \(9421\) with a conjugate of one at
\(37\) for \(d=4\), and with a conjugate at \(9421\) for \(d=5\).
Choose different residual nilpotent directions in each pair.
In the full block these commutators are trivial modulo
\(\m^{d-1}\). In the old quotient their leading differences
from \(I\) in weight \(d-1\) are \(c_1 c_0 I,c_1^2 I\)
respectively, by the matrix bracket. On multiplying Frobenius
at \(3\) by the commutator and taking the trace difference,
the leading scalar persists. Multiplication by \(w_0\) gives
\(v_0c_1c_0,v_0c_1^2\), basis terms of exact weights four
and five. Chebotarev in the compositum with the full image and
the prescribed abelian field gives the required primes.
\end{proof}

The linear multiplier question for arbitrary \(d\) remains open
here. Agreement of the trace itself through degree \(d-1\)
would force every product with a radical multiplier to agree
through degree \(d\).

\paragraph{Comparison with the Eisenstein case.}
Individual operators raise a different question. In the
Eisenstein case the good traces modulo two factor through
\(\mathrm{Gal}(E/\Q)\), where \(E\) is the
\(2\)-Hilbert class field of \(k_0\), cyclic over \(k_0\)
\cite[Theorems 1.5 and 4.4]{I.3-CEram}.
In Theorem~\ref{th:fliptower} the block and its length stay
fixed as \(\ell\) varies. Even fixing the prescribed abelian
data over the residual splitting field, the whole cubic
product with \(t=r+1\) added primes requires relative
governing degree \(2^{t(t+1)/2}\) by Theorem~\ref{th:whole}.

\subsection{Two applications to sign lattices}
Use the integral sign lattice of Paper 2, Theorem D, with
\(b=\omega(N)-1\), \(t\) added inert primes, \(d=2|P|/2^b\)
and \(a\) the multiplicity of the regular summand. Write
\(D_\varnothing\) for the dimension at the base level.
In the three
families of the \hyperref[cor:inertideal]{inert trace ideal}
one has the sharper \(2^{b+1}a\ge\dim L\) for \(t>0\):
the common quotient on each added pattern already has
dimension at least \(2|P|+\dim L\).

At \(354871\), \(b=1,\ |P|=4,\ D_\varnothing=16\) in
both blocks. Thus \(a=2,\ d=4\), the sign dimensions are
\(2,6,6,2\) in order \(++,+-,-+,--\), and the quotient
by the four sign lattices is
\((\cO/2)^8\oplus(\cO/4)^2\) over \(\cO=W(\F_{16})\).
These are simultaneous congruences. They leave individual
eigenform depths unspecified.

\section{The limits of reconstruction}\label{ch:9}\label{app:slices}
Three assumptions have different jobs. The odd class number
controls descent. The position of the dyadic class affects the
kernel. At an added prime a scalar Frobenius can change even the
type of the new quotient. Here is the last distinction in numbers.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Added to \(431\)&Full type&Simultaneous new type\\\midrule
\(7,13\) (transvections)&3&3\\
\(41\) (scalar)&3&9\\\bottomrule
\end{tabular}
\end{center}
The calculation in Section~\xref{I.2}{ch:11} needs
the integral new quotient. We first examine the two boundaries
that can already occur before raising the level.

\subsection{The conductor and the extra direction at 13823}

The prime-level obstruction concerned a single element
\(x\in J_C\) for which \(T_2x\) leaves \(C\). We can measure all
such failures at once, also at composite level. In the negative
cubic setting write \(J_C=\ker(C\to\mathcal D)\) and \(J_A=AJ_C\).
The conductor
\[
  \mathfrak f=\{a\in C:T_2a\in C\},\qquad D_1=C/\mathfrak f
\]
is the largest ideal of \(A\) contained in \(C\), since \(A\)
is generated as a \(C\)-module by \(1,T_2\).
The ordinary quadratic gives
\[
 C/\mathfrak f\xrightarrow{\ \sim\ } A/C,\qquad
       a\longmapsto T_2a\bmod C ,
 \qquad
 A/\mathfrak f=D_1[T]/(T^2+sT+1).
\]
The first is an isomorphism of \(C\)-modules. The second follows
by reducing to a linear remainder and using the first.
The ideal \(\mathfrak f\) is contained in \(J_C\) by the free quadratic class
quotient. In particular
\[
         J_A/J_C\simeq J_C/\mathfrak f,\qquad
         \dim A=\dim C+\dim D_1 .
\]
Compare the prime-level index theorem of
\cite[Theorem 1.1]{I.3-NTindex}. These formulas concern the image of
the trace order after reduction and keep its module structure.

The genus directions and the cubic class characters play
different roles in this quotient. Write \(T(D_1)\) for its
tangent space \((\m_{D_1}/\m_{D_1}^2)^\vee\). Via the row
injection of Section~\xref{I.1}{sec:rows} regard it as a subspace of
\(\mathcal X/\langle D\rangle\). Write \(V=\operatorname{Cl}(K)/2\operatorname{Cl}(K)\),
\(\rho_K=\dim_{\F_2} V\) and view \(V^\vee\) there by Kummer
theory. These are characters unramified at finite places and
trivial at the real place. Put
\[
  U_K=T(D_1)\cap V^\vee,\qquad
  G_{\rm gen}=\langle p^*:p\mid N\rangle/\langle D\rangle .
\]

\begin{proposition}[Inertia and the conductor]\label{prop:conductor}
Let \(K\) be a cubic field of negative odd squarefree discriminant
\(D=-N\) in which \(2\) splits completely. Put \(d=\omega(N)-1\).
Then
\[
 T(D_1)=G_{\rm gen}\oplus U_K,\qquad
 e(D_1)=d+\dim U_K,\qquad d\le e(D_1)\le d+\rho_K.
\]
For each \(p\mid N\) write
\(p\cO_K=\mathfrak s_p\mathfrak r_p^2\) and put
\(V_{\rm ram}=\langle[\mathfrak r_p]:p\mid N\rangle\subset V\).
Then
\[
 V_{\rm ram}^{\perp}\subset U_K,\qquad
 A\twoheadrightarrow
   \big(\F_2\oplus(V/V_{\rm ram})\big)[t]/(t^2).
\]
Here the vector summand is square-zero and the trace rule of
Theorem~\xref{I.1}{th:oct} holds modulo \(V_{\rm ram}\).
In particular \(e(D_1)\ge d+\rho_K-\dim V_{\rm ram}\).
At prime level \(U_K=V^\vee\), so
\[
  e(D_1)=\rho_K,\qquad
  \delta=\dim_{\F_2}(\mathfrak f+\m_A^2)/\m_A^2 .
\]
At \(13823=23\cdot601\) the stored block attains the upper
bound \(e(D_1)=1+1\). Put \(y=T_7+1,\ b=T_5\). In the
conductor quotient we have
\[
  D_1=\F_2[y,b]/(y^2b,\ b^2+y^4),\qquad
  1+W_N=yb+y^5,\qquad b^2=y^4\ne0 .
\]
The first-order reading dual to \(b\) is the unramified
cubic class character.
\end{proposition}

\begin{proof}
\emph{The upper bound.}
For a dyadic inertia element \(\tau\) the ordered identity
gives \(T_2(\rho(\tau)-I)=(\rho(\tau)-I)F\) over \(C\).
Thus the entries of \(\rho(\tau)-I\) belong to \(\mathfrak f\),
and the trace representation over \(D_1\) is unramified at \(2\).
A tangent character in Section~\xref{I.1}{sec:rows} therefore gives an
unramified square class at each dyadic place.

Remove the valuation bits at the simple primes over \(p\mid N\)
by multiplying by the corresponding \(p^*\). Each \(p^*\) has
even valuation at the ramified prime and is unramified at \(2\)
since \(p^*\equiv1\bmod4\). The remaining class has even
valuation everywhere and is unramified at all finite places.
Its norm is a signed square. At \(2\) each local unit part is
\(1\bmod4\), so the sign is positive. The unique real place
therefore splits. Class field theory puts the remainder in
\(V^\vee\). The simple valuations distinguish the \(p^*\)
modulo their product \(D\), so the sum with \(V^\vee\) is direct
and the genus space has dimension \(d\).

\emph{Every genus direction occurs.}
Since \(\mathfrak f\subset J_C\), the map \(D_1\to\mathcal D\)
is onto. The graded class quotient of Theorem~\xref{I.1}{th:twist-grading}
therefore supplies all genus derivatives. On split primes they
read the \(p^*\) bits times the residual trace, and on inert primes
both readings vanish. These are the rows of the \(p^*\), since
\(\mathsf M(111)=I\) and good traces generate \(D_1\).

\emph{Which octahedral lifts have level \(N\)?}
For \(0\ne\lambda\in V^\vee\), use the same three conjugate
square roots as in the proof of Theorem~\xref{I.1}{th:oct}. The
argument giving projective image \(S_4\), oddness and
unramifiedness over the normal closure works prime by prime.
We claim that the minimum conductor of a complex lift is
\[
             N\prod_{\substack{p\mid N\\
                   \lambda([\mathfrak r_p])=1}}p .
\]
Indeed the local splitting field at \(p\) is the ramified
quadratic completion \(K_{\mathfrak r_p}\). The simple branch
contributes nothing further, since
\([\mathfrak s_p]=-2[\mathfrak r_p]\) in the class group.
On each of the other two branches the extension is split or
the unique unramified quadratic extension of that completion,
according to the bit \(\lambda([\mathfrak r_p])\).
Thus the projective decomposition group has order two or
four. It centralises the transposition generating inertia,
so in the latter case it is Klein four. The tame conductor
exponents are respectively one and two, and the local minima
can be attained simultaneously
\cite[Theorem 3.1 and Proposition 3.3]{I.3-BG}.

For characters killing \(V_{\rm ram}\) choose these minimal
lifts. At every ramified prime the fixed line forces determinant
\(-1\) on a generator of inertia, hence the global determinant
is \(\chi_{-N}\). Langlands--Tunnell
\cite[Theorem 2.1]{I.3-BG} and multiplication by the principal
theta series now give the same four-cycle readings and free
pair \(1,T_2\) as at prime level. Combining a basis of
\(V_{\rm ram}^{\perp}\) gives the claimed quotient by the same
Chebotarev argument (use the residual class quotient if the
basis is empty). Its odd projection kills \(\mathfrak f\)
by freeness on the pair, proving the inclusion.

For example, at \(3431=47\cdot73\) take \(x^3-x^2+14x-16\).
The class group is \(C_2\), the two ramified bits are zero
and the degree-two prime over \(7\) is nonprincipal.
Hence \(e(D_1)=2\). The image of \(T_7\) generates the
square-zero summand, so \((T_2-1)T_7\ne0\) even modulo \(C\).
In fact \(T_7\in J_C\) since \(7\) is inert in the quadratic
field. At \(13823\) both ramified bits are one, so the minimum
conductor for the nonzero character is \(13823^2\).
The field checks are in \texttt{check\_ramified\_classes.py}.

\emph{Prime level.}
The quotient in Theorem~\xref{I.1}{th:oct} is free quadratic over
its odd image \(B\), with basis \(1,T_2\). Thus its odd
projection kills \(\mathfrak f\). Since \(e(B)=\rho_K\)
and \(d=0\), the upper bound is attained.
Since \(s=\Tr F\in\mathfrak n^2\), the displayed quadratic for
\(A/\mathfrak f\) adds one tangent dimension. Subtract from
\(e(A)=1+\rho_K+\delta\).

\emph{The composite example.} At \(13823\), \texttt{check\_index\_two\_tables.py} checks that
multiplying the eight elements
\[
                   1,y,y^2,y^3,y^4,y^5,b,yb
\]
by \(T_2\) gives independent vectors modulo \(C\), and that the
stated relations map to zero there. They span since \(y^6=y^2b^2=0\).
The class projection has kernel \((b)\) in \(D_1\) with basis
\(b,yb,y^4,y^5\). This accounts for the four extra dimensions
when extending \(J_C\) to \(J_A\). The stored length \(52\) splits as \(44+8\).
The Fricke shift has rank 22 on the full table, giving the
independent count \(2\cdot4+2\cdot22\) by
Theorem~\xref{I.1}{th:frickequot}.

Neither relation in the presentation has a linear term, so
\(e(D_1)=2\). The cubic class group is \(C_2\) and \(d=1\).
Thus \(U_K=V^\vee\) here as well. The genus generator can be
represented by \(601\), a square at \(2\).
The degree-two prime at 5 represents the nonzero class by the
field check in the same script. A rational unit at 5 reads zero
in the quadratic residue extension. At 7 the degree-three
prime is principal and 601 is a nonsquare modulo 7. These
are precisely the two dual readings claimed.
\end{proof}

Thus the conductor test is exact for this complex lift. The
table at \(13823\) shows that the corresponding mod-2 direction
can occur even when the lift needs higher level. Determining
the remaining directions and their products in general is open.

\subsection{What slice ranks detect}\label{sec:slices}

For a finite local algebra \(R\) with residue field \(k\), a
functional \(\lambda\) gives the slice
\(B_\lambda(x,y)=\lambda(xy)\). Its rank is the length of
\(R/\operatorname{Ann}(\lambda)\), where the annihilator is
taken for the dual module action. For nonzero \(\lambda\) this
quotient is Gorenstein, since the orthogonal complement of its
maximal ideal is its socle line. Conversely a functional nonzero
on the socle line of a Gorenstein quotient detects every nonzero
ideal there. Thus the largest rank measures the largest Gorenstein
quotient. The kernel on \(\soc R\) alone gives the bound
\(\dim R-t(R)+1\).

At 4481 and 11321 a nonzero restriction to \(\m^2\)
contributes two ranks in addition to the matrix rank in Section~\xref{I.1}{sec:matrices}.
Indeed the unit pairs with a socle vector, leaving the form on
\(\m/\m^2\). Each such restriction has 32 extensions. Evaluating
at the seven nonzero triples gives
\[
\begin{array}{c|rrrrrrr}
 \text{rank}&0&1&2&3&4&5&6\\\hline
 4481&1&1&30&0&96&64&64\\
 11321&1&1&30&0&32&64&128
\end{array}
\]
Both reach six. At the second level twice as many functionals do so.

For quotients of type at most \(s\) write \(g_s(B;k)\) for
the largest length over \(k\) and \(g_s(B)\) for the geometric
maximum. In particular \(g_1\) is the maximum slice rank over
an algebraic closure. Theorem~\xref{I.1}{th:ci-length} multiplies
\(g_s\) by the rank of a free extension with complete intersection
fibre. Over the ground field we have only the lower bound in general.

\paragraph{Why the field matters.} Over \(\mathbb F_2\) take \(B\) with basis
\(1,x,y,z,a,b\) and only the products \(x^2=a,\ y^2=b,\ z^2=a+b\)
nonzero among radical basis elements. The middle matrix is
\(\operatorname{diag}(u,v,u+v)\) for \(u=\lambda(a),v=\lambda(b)\).
Its maximum ranks are 2 rationally and 3 geometrically, so the maximum
slice ranks are 4 and 5. For \(A=B[\epsilon]/(\epsilon^2)\) the
geometric maximum is 10. The rational maximum is 9, strictly
between 8 and 10. In fact for slice matrices \(P,Q\) on \(B\),
\[
 \operatorname{rank}\begin{pmatrix}P&Q\\Q&0\end{pmatrix}
 =2\operatorname{rank}Q+\operatorname{rank}(P|_{\ker Q\times\ker Q})
\]
by eliminating a nonsingular complement of \(\ker Q\). If \(Q\)
has rank at most two this gives at most eight. Otherwise \(Q\) has
rank four and its radical lies in the maximal ideal with just one
direction outside the socle. The last contribution is at most one,
attained by detecting the square of this direction.

\paragraph{Reduction to the even part.}
At negative squarefree discriminant apply
Theorems~\xref{I.1}{th:twist-grading} and~\xref{I.1}{th:ci-length}
to \(B=A_0\), \(q=2^{\omega(N)-1}\). Then
\[
  \dim A-g_s(A)=q\bigl(\dim B-g_s(B)\bigr),\qquad
  \Delta(A)=2(q-1)+q\Delta(B)\quad(t(A)=3).
\]
Here \(\Delta\) measures the shortfall from the type bound.
At prime level \(B=A\). At composite level the rule needs neither a
tensor splitting nor an identification of \(B\) with a smaller level.

\begin{proposition}[A deficit from the tensor factor]\label{prop:tensorslice}
Let \(A=E_j\otimes B\) have type three, with \(B\) local
of residue field \(k\) and \(E_j=k[e_1,\ldots,e_j]/(e_i^2)\).
Over every extension of \(k\) the maximum rank is at most
\(\dim A-2^{j+1}\). In Theorem~\xref{I.1}{th:elementary} the maximum
is exactly \(2^{d+1}\), giving deficit \(2^{d+1}-2\) from
the type bound.
\end{proposition}
\begin{proof}
Theorem~\xref{I.1}{th:ci-length} gives \(t(B)=3\) and
\(g_1(A)=2^jg_1(B)\le2^j(\dim B-2)\).
In the elementary case killing two independent radical generators of
the second factor leaves \(E_{d+1}\), already Gorenstein over \(k\).
\end{proof}

\paragraph{The 153 decoded tables.}
For the characteristic-two records with residue field \(\F_2\)
in the Kilford--Wiese data \cite{I.3-KW}, we use the companion tables
decoded in descending lexicographic monomial order. Each has type
three. Group the 140 prime records by the deficit \(\dim A-2-g_1(A)\).
\[
 \begin{array}{c|rrr|r}
    &0&2&4&\text{total}\\\hline
  e(A)=3&80&0&0&80\\
  e(A)=4&51&3&1&55\\
  e(A)=5&0&2&3&5
 \end{array}
\]
The 13 composite records all have negative discriminant.
Their deficits equal \(2(q-1)\), the minimum allowed by the
multiplication rule. Twelve have \(q=2\) (eleven with \(e=4\),
one with \(e=5\)). At \(3471=3\cdot13\cdot89\) we have
\(q=4,\ e=5\). Here the field alone explains the deficit six.
The cubic \(x^3-x^2+6x-24\) has field discriminant \(-3471\),
splits at 2 and has class number one. The unit residues are
\(1,3,5\) and the quadratic class group is \(C_{30}\times C_2\)
(\texttt{check\_genus\_splitting.py}). Thus \(P=C_2^2\), and
Theorem~\xref{I.1}{th:elementary} and Proposition~\ref{prop:tensorslice}
give length 16 and maximum rank eight.

The generator counts predicted by Conjecture~\xref{I.1}{conj:cubic-cotangent}
agree with the observations as multisets at each level
(\texttt{check\_arithmetic\_fingerprints.py}). At \(28279\) this
does not pair the four fields individually. The comparison uses
only the given lists.

The certificates give both bounds over every extension. A binary
functional attains each stated rank. For each positive deficit
there is also a subspace \(U\subset\m/\soc R\) whose products
vanish. If \(s=\dim(\m/\soc R)\), the restricted matrix has
rank at most \(2(s-\dim U)\) by its zero \(U\times U\) block.
Adding the unit row and column costs at most two. This upper
bound matches the functional in every deficient case.

The companion directory \texttt{hecke-slice-profiles} supplies
the full data. Its program \texttt{check\_slice\_profiles.py}
checks the algebras, the ranks and the bounds using the following
files in \texttt{data}.
\[
 \begin{array}{ll}
 \text{153 multiplication tables}&\texttt{decoded\_gf2\_lexdesc.json}\\
 \text{22 certificates}&\texttt{singular\_factor\_certificates.json}
 \end{array}
\]
These counts concern the decoded tables.
The original archive encoding and the identification of every
record with its modular origin have not been independently replayed.
No survey count enters the reconstruction proofs.

\subsection{A test that survives a change of generators}

If the named \(w,z\) lay in distinct tensor factors, the equality
would give \(w^{16}\otimes z^2=1\otimes z^6\). Applying the residue
map to the first factor contradicts nonvanishing. To go further
we need to control all possible lifts, including those involving
\(T_2\).

Let \(R\) be a finite commutative local algebra over a field \(k\)
of characteristic two, with residue field \(k\). Write
\[
 I_r(R)=(y^{2^r}:y\in\m_R),\qquad
 K_r(R)=\{y\in\m_R:y^{2^r}=0\}.
\]
In a tensor product \(R=B\otimes_k D\) of such algebras,
\[
 I_r(R)=I_r(B)\otimes D+B\otimes I_r(D),\qquad
 R/I_r(R)=(B/I_r(B))\otimes(D/I_r(D)).
\]
Indeed the radical is the sum of the two extended radicals and
Frobenius is additive. Thus the quotient lengths must factor
at every \(r\), as must the Hilbert series by the tensor product
filtration. Indeed the degree-\(n\) graded piece is the direct sum
of the tensor products of graded pieces of degrees \(i,j\) with
\(i+j=n\), by choosing bases adapted to both filtrations. A sharper test retains the map on degree one.

\begin{proposition}[Frobenius obstruction]\label{prop:frob}
Suppose \(s\ge r\), \(I_s(R)\ne0\) and \(I_r(R)I_s(R)=0\).
Put \(R_*=R/\operatorname{Ann}_R(I_s(R))\).
If the image of \(K_r(R)\) in \(\m_{R_*}/\m_{R_*}^2\) is
zero, every tensor decomposition of \(R\) has a factor \(k\).
\end{proposition}
\begin{proof}
Suppose \(R=B\otimes D\). The factors embed as subalgebras, so
are finite local with residue field \(k\). A nontrivial idempotent
would persist, and the residue map restricts to each factor.
After interchanging them \(I_s(B)\ne0\). A product of nonzero
elements from separate factors is a nonzero pure tensor, so
\(I_r(D)=0\), hence \(I_s(D)=0\). It follows that
\[
 R_*=(B/\operatorname{Ann}_B I_s(B))\otimes D .
\]
Indeed one can test annihilation of \(I_s(B)\otimes1\) coefficient
by coefficient in a basis of \(D\). The map \(D\to R_*\)
has a retraction by the residue map of the first factor. It is
therefore injective on cotangent spaces. But \(\m_D\subset K_r(R)\)
inside \(R\), so its image there is zero. Nakayama gives \(D=k\).
\end{proof}

\Needspace{10\baselineskip}
\subsection{The full block is tensor indecomposable}

\begin{theorem}[Level 26855]\label{th:indecomp}
Over \(k=\overline{\F}_2\) the entire ordinary block \(A\) at
26855 is tensor indecomposable. In fact
\[
 I_4(A)=(w^{16}),\qquad I_2(A)I_4(A)=0,\qquad
 A/\operatorname{Ann} I_4(A)\simeq k[w,z]/(w^2,z^4).
\]
Every fourth-power-zero element is in \(JA+\m_A^2\).
In particular \(\dim I_4(A)=8\), and \(I_5(A)=0\).
\end{theorem}
\begin{proof}
Extend all rings and ideals to \(k\). Theorem~\ref{th:mixed}
gives \(w^{16}z^2=z^6\ne0\). It also gives the independence
of \(z^4,w^{16}\) over \(k\).

\emph{The Frobenius ideals.}
Write \(T=T_2\), \(s=\operatorname{tr}F=T+T^{-1}\) and
\(\mathfrak n=\m_C\). The earlier calculation gave
\[
 \mathfrak n=(w,z,J),\quad J^3=0,\quad
 w^2J^2=0,\quad w^{16},z^4\in J^2,\qquad
 C/J=k[w,z]/(w^{16},z^4).
\]
In this quotient \(s=c+c^{-1}\) has initial degree two in the
parameter \(w\) on the cyclic group algebra of \(\langle c\rangle\).
Hence \(s=w^2 u(w)+j\) in \(C\), with \(u(0)\ne0,\ j\in J\).
In particular \(sJ^2=0\). Since \((T+1)^2=sT\), we have
\[
 (T+1)^{16}=s^8T^8=w^{16}u(w)^8T^8,\qquad
 (T+1)^4=s^2T^2 .
\]
Together with \(w^{18}=z^8=0\) these identities give
\(I_4=(w^{16})\), \(I_2I_4=0\), and \(I_5=0\).
Also \(JA\) annihilates \(I_4\).

\emph{The last nonzero ideal.}
Put \(A_*=A/\operatorname{Ann} I_4\). From the ordinary equations
above, \(e=T+1+v\) satisfies \(eJ\subset w^2J+\mathfrak nJ^2\).
Thus \(eJ^2=0\), so \(T=1+v\) in \(A_*\), with \(v\in C\).
Consequently \(A_*\) is a quotient of \(k[w,z]/(w^2,z^4)\).
By the basis of \(J^2\) in the proof of Theorem~\ref{th:mixed},
\(w^{16}=b^2\) freely generates a copy of this algebra as a
module. Hence the quotient is an isomorphism and multiplication
by \(w^{16}\) identifies \(A_*\) with the eight-dimensional
ideal \(I_4\). The Hilbert series of \(A_*\) is
\((1+x)(1+x+x^2+x^3)\).

\emph{Fourth powers in the full block.}
We must exclude a cancellation using the additional generator
\(T\). Write \(y=P+QT\), with \(P,Q\in C\), using
\(T^2=1+sT\). If \(y^4=0\), then
\begin{equation}\label{eq:fourth}
 0=(P+Q)^4+Q^4s^2+Q^4s^3T .
\end{equation}
In the dihedral quotient \(1,Y\) are free over \(C/J\). The
\(Y\)-coefficient therefore forces
\(\bar Q^{\,4}w^6=0\) there. In the truncated polynomial basis
this says \(Q\in(w^3,z)+J\), since the pure powers
\(1,w,w^2\) contribute the distinct surviving terms
\(w^6,w^{10},w^{14}\). Write \(Q=w^3 R+zS+j'\), \(j'\in J\).
Then
\[
 Q^4s^2=(w^{12}R^4+z^4 S^4)(w^4u(w)^2+j^2)
        =w^{16}R^4u(w)^2\in k w^{16}.
\]
Indeed \(w^2J^2=J^3=0\), \(w^{18}=0\) and \(I_2I_4=0\).
Multiplication by \(s\) kills this expression, so the last
term of \eqref{eq:fourth} is zero.

It follows that \((P+Q)^4\in k w^{16}\). In \(C/J\) this
forces \(P+Q\in(w^4,z)+J\). Write
\(P+Q=w^4R'+zS'+j''\) with \(j''\in J\). Its fourth power is
\[
 R'(0)^4 w^{16}+S'(0)^4z^4,
\]
where \((0)\) denotes the residue. Indeed \(w^4,z^4,J^4\)
annihilate both displayed powers. Independence now gives
\(S'(0)=0\). Thus \(P+Q\in\mathfrak n^2+J\). Since \(Q\in\mathfrak n\), we get
\(y=(P+Q)+Q(T+1)\in\m_A^2+JA\).
Since \(JA\) dies in \(A_*\), Proposition~\ref{prop:frob}
applies with \(r=2\) and index \(4\) for the nonzero ideal.
\end{proof}

In particular the obstruction uses only the last nonzero Frobenius
ideal and the image of the fourth-power kernel on its annihilator
quotient.

\subsection{Slice rank and the limits of the argument}\label{sec:limits}

For type three the deficit measures the gap between \(\dim R-2\)
and the maximum slice rank (Section~\ref{sec:slices}).
Here we calculate it from the presentation, then compare the
calculation with two stored tables outside the hypotheses.

\Needspace{12\baselineskip}
For \(x^3-x^2-20x-92\), the field discriminant is \(-14351\),
the class number is one and the unit residues are \(5,7,5\).
The quadratic class group is \(C_{144}\). On its 2-part
the classes above \(2,3,11\) have exponents \(6,13,6\)
up to signs. The cubic splitting types at \(3,7,11\) are
\((3),(1,2),(3)\). The class at 113 is the involution and the
unit is nonsquare at the ramified cubic place there. Thus
\(n_0=16,\ \ell=3,\ p=113\). The field inputs are
checked by \texttt{check\_index\_two\_14351.py}.

\begin{corollary}[Length and slice rank at 14351]\label{th:indextwo}
For \(N=113\cdot127=14351\) put \(Y=T_3+1\).
The odd trace kernel \(J\) is also the full kernel, and
\[
  J^3=0,\qquad J/J^2,\ J^2\ \text{are free of rank two over }
   \F_2[Y]/Y^4 .
\]
The lengths of \(C,A\) are \(32,48\). The refined integral
comparison of Theorem~\xref{I.1}{th:comparison} is an isomorphism.
The genus-invariant algebra \(B\) and \(A\) have type three.
Their maximum slice ranks over every field extension are
respectively 20 and 40, giving deficits 2 and 6. In \(B\)
the embedding dimension is four and the second socle has dimension
eight.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{th:position}, with \(I=I_0=\{113\}\).
Put \(b=U_{113}+1+Y^8\), so \(b^2=Y^{16}\).

\emph{The extra deficit.}
Use \(F'=F(I+H)\) as in the proof of Corollary~\ref{th:position}.
Set \(q=Y^2,\ V=\Tr(F'R),\ Z=1+T_2/V\), where \(R\) here
is the order-three matrix. The normalisation in Section~\ref{sec:reconstruct}
makes \(h,j\) invariant, and \(V,T_2\) are even since
\(c\in P^2\). Put \(I=B\cap J\).
By Theorem~\xref{I.1}{th:twist-grading} the odd unit \(1+Y\)
gives \(A=B\oplus YB\) and \(J=I\oplus YI\).
Consequently \(I^2=B\cap J^2\),
\(I/I^2,I^2\) are free over \(\F_2[q]/q^2\) on the indicated
pairs of generators and \(t(B)=t(A)=3\). A basis of \(B\) is
\[
 q^i,\ q^iZ\ (0\le i<8),\qquad h,j,qh,qj,\qquad hj,j^2,qhj,qj^2 .
\]
Indeed the pure words are a basis modulo \(I\) by the free
ordinary quotient. The upper bound and the expression for
\(V\) give
\[
 q^2 I+ZI\subset qI^2,\qquad q^3I=ZI^2=q^2I^2=0 .
\]
For \(Z\), the difference \(V+F'_{11}\) is a combination of
\(s,l,g\), so use the estimate for \(eJ\) and take invariants
in \(\mathfrak nJ^2=YJ^2\).
Also \(q^8=b^2\in I^2\) with \(q^8\equiv j^2\bmod qI^2\).
Modulo \(I\) the trace equation \(V^2+Vs+s^2=1\) gives
\(Z^2=(s/V)Z+(s/V)^2\), with \(s/V\in(q^2)\) there.
These equations imply \(q^6 Z^2=0\), since \(q^8Z=q^{10}=0\).

Now the following 14-dimensional subspace has all products zero.
\[
    qI+I^2+
       \langle q^5,q^6,q^7,\ q^3 Z,q^4 Z,q^5 Z,q^6 Z,q^7 Z\rangle .
\]
Here \(qI+I^2\) has dimension six. This gives the upper bound
\(2(24-14)=20\) for any slice, over any field extension.

For equality choose a functional taking value one on
\(q^7Z,qhj\) and zero on \(q^8,q^9\). These prescriptions
are compatible since \(q^9=qj^2\) and \(q^8\) has leading
term \(j^2\) in \(I^2\). Restrict the pairing to the sixteen
pure words and \(h,j,qh,qj\). A vector in its radical has zero
pure coefficients in degrees \(0,\ldots,4\) in \(q\).
Indeed test successively against \(q^{7-i},q^{7-i}Z\) for
\(i=0,\ldots,4\). The \(I\)-part pairs to zero, higher terms
do not contribute, and the two by two matrix on degree \(i\)
has off-diagonal entries one and lower diagonal entry zero.
The remaining pure terms kill \(I\). On the four other vectors
the cross pairing of \(h,j\) with \(qh,qj\) is invertible
since \(h^2\in qI^2\) and the functional detects \(qhj\).
Their coefficients therefore vanish. The same pure-word
test finishes degrees \(5,6,7\). This proves rank at least 20.

Thus \(g_1(B;\F_2)=g_1(B)=20\). The free quadratic extension
gives \(g_1(A;\F_2)=g_1(A)=40\) by Theorem~\xref{I.1}{th:ci-length}.

\emph{The second socle.}
Write \(\mathfrak b=\m_B\). The three independent elements
\(qhj,qj^2,q^7Z\) exhaust the socle by the type calculation.
We claim
\[
 \operatorname{Ann}_B(\mathfrak b^2)
      =I^2+\langle qh,qj,q^6Z,q^7Z\rangle .
\]
Each displayed element multiplies \(\mathfrak b\) into the
socle by the relations above. Conversely \(q^2x=0\) leaves only
degrees six and seven in the pure words of \(x\) modulo \(I\).
Discard the displayed subspace. Pairing with \(qh,qj\) now
forces the coefficients of \(j,h\) to vanish, in that order.
The remaining terms \(q^6,q^7\) have independent products
\(q^8,q^9\) with \(q^2\). This proves the claim.

Finally \(V^2+Vs+s^2=1\) holds even modulo \(I^2\), by taking
the determinant in the eigenbasis of \(R\). Both off-diagonal
entries of \(F'\) there belong to \(I\) after scalar extension.
Write \(\xi(q)\in(q^2)\) for a polynomial lifting \(s/V\)
modulo \(I\). Modulo \(qI+I^2\) we have
\(q^8=0,\ Z^2=\xi Z+\xi^2\), since \(ZI\subset qI^2\).
Thus the pure words split off a subalgebra isomorphic to
\(B/I\) in this quotient. Its radical kills the two remaining
classes \(h,j\), which multiply to zero there. This gives
\(e(B)=2+2=4\), so the second socle modulo the socle has
dimension \(5>e(B)\).
\end{proof}

\paragraph{The same deficit with different kernels.}
At \(7223,13823,14351\) the dyadic class has index two in cyclic
\(P\), of order \(n_0=4,4,16\), respectively
(\texttt{check\_index\_two\_14351.py}). Let \(\mathfrak b\)
be the radical of the even part \(B\), and \(u=U_p+1\)
for \(p\mid N,\ p\equiv3\bmod4\). Put
\[
 Z_B=\operatorname{Ann}_B(\mathfrak b^2)+
       \bigl(\mathfrak b^2\cap\operatorname{Ann}_B(u\mathfrak b)\bigr).
\]
In the three named tables \((\dim B,\dim Z_B)\) is respectively
\((12,8),(26,15),(24,14)\). In each, \(Z_B^2=0\) and a binary
functional attains the resulting bound
\(2(\dim B-\dim Z_B)=\dim B-4\), valid over every extension.
Theorem~\xref{I.1}{th:ci-length} therefore gives
\(g_1(A;\F_2)=g_1(A)=\dim A-8\) in all three cases.

To see the distinction, take \(Y=T_\ell+1\) for \(\ell=3,7,3\),
respectively. The checker \texttt{check\_index\_two\_tables.py}
generates \(C\) from good odd traces and \(J_C\) from \(Y^{n_0}\),
the \(U_v+1+Y^{n_0/2}\) for \(v\mid N\) and the listed inert traces.
It checks the power basis and odd images in the class quotient,
then the doubled basis and ordinary equation modulo
\(J_A=J_C+T_2J_C\).

At \(7223\) the length is \(24=2(n_0+4)\), yet
\(\dim J_A^3=\dim Y^4J_A=4\). The sign square gives only \(Y^4\)
and a bound on \(Y^8J_A\) cannot kill \(Y^4J_A\).
At \(13823\) the cubic class number is two, so there is an extra
square-class direction. Here \(\dim J_C=40\) and \(\dim J_A=44\),
so even stability under \(T_2\) fails. The index alone therefore
implies neither conclusion of Corollary~\ref{th:position}.

\subsection{Two boundaries of the prime-level formula}\label{sec:boundaries}

Put \(d=\dim C/uC\), taking both \(C\) and \(A\) over the
residue field of one ordinary refinement.

\begin{proposition}[Failure of the length equality]\label{prop:boundaries}
Dropping either the odd class number or the complete splitting
hypothesis in Theorem~\xref{I.1}{th:primenormal} can destroy the
equality \(\dim A=2d\). For the following negative prime
discriminants the dimensions are
\[
\begin{array}{c|c|c|c|r|r|r|r}
 N& K\text{ defined by}&h(K)&2\text{ in }K&\dim C&\dim uC&2d&\dim A\\ \hline
 3407&x^3-x^2+10x+16&4&\text{split}&11&5&12&16\\
 23&x^3-x-1&1&\text{inert}&1&0&2&1
\end{array}
\]
The failure at \(3407\) is compatible with the integral
isomorphism of the two-direction comparison in Theorem~\xref{I.2}{th:3407}. Its ideal obstruction
uses the full class group modulo two. In the
scalar obstruction lemma (Lemma~\xref{I.1}{lem:scalarobs}) we instead
invert the primes above two, which generate this class group.
\end{proposition}

\begin{proof}
The script \texttt{check\_prime\_boundaries.py} certifies the
fields. In the homology cut of the two-direction comparison in Theorem~\xref{I.2}{th:3407} the shifts
at \(3,5,7,11,13,2\) together with \(u\) already generate all
sixteen dimensions. Omitting the dyadic
shift gives a subalgebra \(C_*\subset C\) of dimension \(11\)
with \(\dim uC_*=5\). To see equality, \(e(A)=4\) forces the
image of the radical of \(C_*\) in \(\m_A/\m_A^2\) to have
dimension at least three. But \(e(C)\le3\) by the row bound
of Section~\xref{I.1}{sec:selmer} and the computation of the Selmer
dimension in Theorem~\xref{I.1}{th:oct}, since \(\operatorname{Cl}(K)=C_4\).
Thus the shifts from \(C_*\) span the cotangent space of \(C\)
itself and generate \(C\).

At \(23\) the cubic class form \(g\) has \(a_2(g)=1\bmod2\)
since dyadic Frobenius has order three. The two forms
\(g\Theta_0,g^2\) constructed as in Section~\xref{I.1}{sec:negative}
are independent by their leading terms and fill the space of
dimension two. The odd operators act by scalars, with \(u=0\).
Coefficient extraction at \(2\) sends the first reduction to
the sum of the two, and the second to the first. Thus
\(T_2\) has polynomial \(X^2+X+1\), giving two distinct
one-dimensional blocks over \(\F_4\). The shallow system
still has dimension two. As a separate check, PARI gives
\(X^2+X-1\) for the characteristic polynomial of \(T_2\)
on the characteristic-zero space.
\end{proof}

\subsection{Which cotangent directions survive?}\label{sec:cotangent}

For cubic discriminant \(-p\), \(p\) prime and 2 completely split,
Conjecture~\xref{I.1}{conj:cubic-cotangent} predicts \(e(A)=h+3\).
Put \(n=|\operatorname{Cl}(K)|,\ h=\dim_{\F_2}\operatorname{Cl}(K)[2]\).
For \(h=1\) use the dyadic columns defined below.

\begin{center}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lll@{}}
Hypothesis & \(e(A)\) & Proof or test\\\hline
\(h=0\) (odd \(n\)) & 3 & Theorem~\xref{I.1}{th:primenormal}\\
\(n\equiv2\bmod4\) & 4 & Theorem~\ref{th:twice-odd}\\
\(h=1,\ b\in\{101,110\}\) & 4 & Theorem~\ref{th:transverse}\\
\(h=1,\ b=011,\ \lambda=1\) & 4 & Theorem~\ref{th:aligned}\\
\(h=1,\ 4\mid n,\ b=011,\ \lambda=0\) & \(3\) iff \(N_4=8\), else \(4\) & Theorem~\ref{th:modfour}\\
\(h=1,\ 4\mid n,\ b=000\) & 3 or 4 & Sign test only
\end{tabular}
\end{center}
Here \(N_4\) counts local maps of the integral order to \(\mathbb Z/4\).
The last row and the general case \(h\ge2\) remain open here.
For \(p<200000\) a census conditional on GRH gives just two fields
in the last row, at \(p=51343,72871\). Both class groups are
certified cyclic of order four. In either field the three dyadic
classes are \(0,2,2\) up to permutation. Halving gives a binary
column of weight two.
The weight is even since the three dyadic primes multiply to
\((2)\). These field calculations leave \(e(A)\) undecided.

For \(z\in\operatorname{Sel}_2(K)\) let \(\varepsilon(z),\gamma(z)\)
be its three Hilbert bits against \(-1,2\), respectively.
When \(h=1\), let \(a\) give the nonzero ordinary unramified
quadratic character. Order the places so that
\(\varepsilon(\eta)=100\) for some \(\eta\)
(Proposition~\ref{prop:total-sign}). Put \(b=\gamma(a)\),
\(\lambda=\gamma_1(\eta)\). Since the norm is a signed square,
\(b\) has even weight.

\paragraph{The common reduction.}
Write \(k=\F_2\), \(t=T_2-1\), \(u=1+U_p=1+W_p\) modulo two,
and \(\mathfrak n,\mathfrak m\) for the radicals of the good odd
trace algebra \(C\) and full block \(A=C[t]\).
By Theorem~\xref{I.1}{th:oct} and Proposition~\ref{prop:conductor},
\[
  \max(3,h+1)\le e(A)=1+h+\delta\le h+3 .
\]
Thus the mark and \(h\) class directions leave two inertia
directions to account for. For \(h=0\) the bounds coincide.
For \(h=1\) we show that only \(u\) can be lost.

\begin{proposition}[The octahedral sign and the half ideal]\label{prop:half-sign}
Let \(a\) give a nontrivial ordinary unramified quadratic character
\(\chi_a\), written additively, with \((a)=\mathfrak b_a^2\).
For \(f_a\) of Theorem~\xref{I.1}{th:oct} and
\(v=(0,\sqrt{-2})\) in the reduced joint order (\xref{I.1}{th:pairedforms}),
\[
 a_p(f_a)=(-1)^{\chi_a(\mathfrak b_a)},\qquad
                   u\longmapsto\chi_a(\mathfrak b_a)v^2 .
\]
The bit is quadratic. If identically zero with \(h>0\), then
\(\dim A\ge4(h+h(h+1)/2)+2\). This applies if the 2-class group
has no direct factor of order two.
\end{proposition}
\begin{proof}
Write \(p\mathcal O_K=\mathfrak s\mathfrak r^2\). Over \(K\)
the projective group fixes one coordinate in the even-sign model
of \(S_4\). Its four-cycles have precisely
\(\chi_a=\chi_{-p}=1\) (square the exchanged signs), so
\(L=K(\sqrt{-pa})\) cuts out the rotations. In the conductor-\(p\)
lift a generating rotation \(R\) has determinant \(-1\) and
\(R^4=-I\). Scalars have determinant one, so the image over \(L\)
is cyclic of order eight. Inertia \(W\) at \(\mathfrak s\) fixes
\(\sqrt a\), is involutory and inverts projectively. Preserving
the trace forces \(WRW^{-1}=R^3\).

The extension is unramified since \(L\) is totally imaginary
and the determinant detects all inertia at \(p\), killed over
\(K\) at \(\mathfrak r\) and over \(L\) at \(\mathfrak s\).
By \cite[V, Theorem 3.5]{I.3-MilneCFT},
\(\operatorname{Art}_L(\mathfrak c\mathcal O_L)=(-I)^{\chi_a(\mathfrak c)}\).
Indeed the split product \(R^jR^{3j}\) and inert square
\((R^jW)^2\) both give \(R^{4j}\) away from \(p\).
At \(\mathfrak S\mid\mathfrak s\), Frobenius commutes with \(W\)
by tameness, hence is the scalar \(a_p(f_a)\) by residue degree
one. Now \((\sqrt{-pa})=\mathfrak S(\mathfrak r\mathfrak b_a)\mathcal O_L\)
and \(\chi_a(\mathfrak r)=0\) by the
\hyperref[sec:normplane]{different calculation}. The dihedral
sign is positive by principality of the quadratic ramified ideal.
On the pair \(U_p\) extracts coefficients at multiples of \(p\),
and \((0,-2)=v^2\).

The half-ideal class depends linearly on \(a\) and is killed by
two, hence is a double under the sufficient hypothesis. When all
bits vanish, the paired forms detect \(1+h+h(h+1)/2\) trace
monomials and their ordinary multiples modulo \(uA\).
The Fricke quotient (\xref{I.1}{th:frickequot}) gives the bound.
\end{proof}

\begin{proposition}[A trace-form formula for the total sign]\label{prop:total-sign}
For either sign of \(D=\pm N\) as in Section~\xref{I.1}{sec:rows},
let \(r\) be the real sign bits of a row class and \(s_p\) its
nonsquare bit at the ramified prime over \(p\mid N\) after removing
an even uniformiser power. With \(e_2(v)=\sum_{i<j}v_iv_j\),
\[
 [1+W_N]=\sum_{p\mid N}s_p=e_2(\varepsilon)+e_2(r).
\]
For \(D<0\) two dyadic rows coincide. With the exceptional row
first, the inertia matrix at \(-1\) to first order is
\(\left(\begin{smallmatrix}u&\varepsilon_1+\varepsilon_2\\0&u\end{smallmatrix}\right)\)
with \(u=[1+W_N]=\varepsilon_2=\varepsilon_3\).
\end{proposition}
\begin{proof} Signs multiply, giving the first equality to first order.
For even valuations compare \(\operatorname{Tr}_{K/\mathbb Q}(z y^2)\)
at \(z\) and \(1\) as in the \hyperref[sec:normplane]{trace-form argument}.
For a diagonalisation \(\langle a,b,c\rangle\) the changes in
the negative bits of \((-ab,-ac)_v\) sum to zero by reciprocity
\cite{I.3-MilneCFT}. Put \(\nu=\mathbf1_{D<0}\) and
\(s=\sum r_i=\sum\varepsilon_i\), since the norm has class
\((-1)^s\).

Odd places away from \(N\) contribute zero by unimodularity.
At \(p\mid N\) a rational unit \(b\) represents the ramified
component, whose norm is a square. Thus the local form is
\(\langle(-1)^s,2b,2Db\rangle\), giving change
\(s_p(z)+s[p\equiv3\bmod4]\), in total \(\sum s_p(z)+\nu s\).
At two the bit is
\((1+\varepsilon_1+\varepsilon_2)(1+\varepsilon_1+\varepsilon_3)\),
giving change \(s+e_2(\varepsilon)\). At infinity the change is
\((1+\nu)s+e_2(r)\), since a complex factor gives isotropy
and in the totally real case precisely the mixed signs change the bit.

Summing proves the formula. To allow the simple valuations it
suffices to add rational classes \(q\mid N\). They translate the
dyadic vector by \([q\equiv3\bmod4]111\), changing \(e_2\)
by this same bit, and preserve the real signs. At \(q\) use
\(D/q\) since \(D\) is square in the ramified completion. The
product of the residue symbols is
\[
       \left(\frac{D/q}{q}\right)
              \prod_{p\mid N,\ p\ne q}\left(\frac q p\right)
           =\left(\frac{-1}{q}\right)
\]
by quadratic reciprocity and \(D\equiv1\bmod4\). This finishes
the extension, and the formula descends modulo the class of \(D\).

For \(D<0\), \(\ker\varepsilon\) on the Selmer group consists of
ordinary unramified characters by the norm and the real place.
Thus the image is a plane containing \(111\) by the unit and ideal
class sequence and \(-1\). Rational classes add nothing. Two
coordinates coincide, so \(e_2\) gives their common value.
Apply the row matrix \(\mathsf M\).
\end{proof}

\begin{lemma}[The sign in a three-generator block]\label{lem:signloss}
If \(h=1\) and \(e(A)=3\), then \(u\in\mathfrak m^2\) and
\(\operatorname{soc}A\subseteq\mathfrak m^2\).
\end{lemma}
\begin{proof} Let \(S\) be
the image of the integral Hecke order on the \(W_p=+1\) space.
We use two consequences of Fricke geometry (\xref{I.1}{th:frickequot})
\[
 S/2S=A/\operatorname{Ann}_A u,\qquad
                 \mathfrak n\operatorname{Ann}_A u\subset uA .       \tag{C1}
\]
Indeed the Hurwitz count and summand rank inequalities of
Section~\xref{I.2}{ch:13} give \(\operatorname{rank}S=\dim uA\)
by coefficient duality. An operator projecting into \(2S\)
can be adjusted by twice a lift to vanish there, so \(1+W_p\)
kills the difference. This gives containment of the kernel in
\(\operatorname{Ann}_A u\), hence equality by rank. Dualise the
vanishing of the good radical on the two class lines (odd quadratic
class number) for the other assertion.

On the weight-one pair (\xref{I.1}{th:pairedforms}) the quotient is
\(B=D[t]/(t^2+(1+t)a_2)\) with \(D=k[v]/v^3,\ a_2\in(v^2)\).
The traces map onto \(D\), say \(V\mapsto v\), and \(u\in(v^2)\)
there. By (C1), \(V\operatorname{Ann}_A u\) maps into \(v^2B\),
so \(S/2S\) maps onto \(B/vB=k[t]/t^2\).

Suppose \(X=u\) or a socle element survives to first order.
Its image lies in \(v^2B\) (use \(VX=0\) for the socle).
Thus \(V,X,t\) form a cotangent basis and the trace image is
the plane \(V,X\), by the quotient modulo \(v\). Inertia entries
span \(X\) since they vanish on the pair and the unramified trace
bound is one (\xref{I.1}{th:oct}). In degree two \(tX,t^2\) are trace
products by \(tH_s=H_s(F-1)\) for inertia differences and
\(t^2=(1+t)\Tr F\) with \(\Tr F\in\mathfrak n^2\)
(\xref{I.1}{sec:rows}). Thus \(X^2=0\) gives
\(\mathfrak m^2=V\mathfrak m\) by Nakayama. Then \(\ker V\)
is the socle since \(\dim A/VA=3\) and the type is at least three.

\emph{Division on the positive sign.}
Given this trace plane and \(\mathfrak m^2=V\mathfrak m\),
we also allow the alternative \(u\in\mathfrak m^2,\ X\mathfrak m^2=0\).
In the integral order \(\mathcal T\) every lift of a trace radical
element has form \(Vr+\epsilon X+2s\) with \(\epsilon=0,1\).
At reciprocity of \(-1,2\) write \(P=\rho(\tau)+I,F=\rho(\sigma)\).
Since \(\Tr P=2,\ PF=\alpha P\) for the ordinary unit \(\alpha\),
expanding in these lifts gives
\[
 2(\alpha-1)=\Tr(P(F-I))=VQ+cX^2+2R,\qquad
 R\in\mathfrak l=(2,V,X)\mathcal T .
\]
If \(X=u\) or a socle element, \(\bar Q\in\ker V\).
In the alternative \(X^2\) and \(V\bar Q\) lie in the socle, so
\(\bar Q\mathfrak m^2=0\). Either way \(X,\bar Q\) annihilate
\(u\), so both lifts are even in \(S\) by (C1). Dividing there by
two gives \(\alpha-1\in\mathfrak l S\), impossible since on \(B/vB\)
the ideal vanishes and \(\alpha-1\) maps to \(t\).
\end{proof}

\paragraph{The scalar direction at arbitrary class rank.}
\begin{theorem}[Weight-one parity and scalar descent]\label{th:scalar-all}
Let \(W\) be the binary Katz weight-one cusp space at the same
good maximal ideal. With \(\xi(n)=(n-1)/2\bmod2\) on odd integers,
\[
  \dim_k W=\dim_k(A/C)\equiv1\bmod2,
\]
and there is a surjection
\[
  C\twoheadrightarrow k[\delta]/\delta^2,\quad
  T_\ell\longmapsto (1+\delta\xi(\ell))\operatorname{Tr}\bar\rho
                         (\operatorname{Frob}_\ell)
                  \quad(\ell\nmid2p).
\]
In particular \(e(C)\ge h+1\) for \emph{every} cubic 2-class rank \(h\).

\end{theorem}
\paragraph{Proof. The tests.}
Use the curve and bundles of Section~\xref{I.1}{sec:descent} with the
integral \(\chi_{-p}\)-twist, taking odd diamond invariants.
Write \(M=\mathcal L(-Z)\), \(A_1\) for the Hasse invariant
and \(\mathfrak f\) for the conductor of Proposition~\ref{prop:conductor}.
Then
\[
 W\simeq(A/C)^\vee\simeq(C/\mathfrak f)^\vee .
\]
Indeed \(U_p\in C\), so the annihilator of \(C\) consists of forms
with odd coefficients zero, exactly the \(g^2\) for \(g\in W\)
by Hasse division (\cite[Theorem 1.1 and \S4]{I.3-NTindex}).
Squaring respects the good operators and the mark is unique
residually. The conductor isomorphism gives the second equality.
Every nonzero good submodule thus contains the residual theta
eigenline \(kg_0\).

\paragraph{Parity.}
Localise throughout. A good odd \(T_\ell\) of residual trace one
kills the cusp quotient modulo two since the Tate formula sums
\(\ell+1\) equal values on each diamond orbit. Thus \(M\subset
\mathcal L\) induces cohomology isomorphisms at every precision.
The good correspondences give a common projector on each finite
diagram. Serre duality pairs \(H^1(M_k)\) with \(W\) perfectly,
reversing isogenies by Kodaira--Spencer (the degree, normalisation
and diamond all act as one modulo two).

Let \(W_i\) be the reductions of sections modulo \(2^i\). In
\[
 0\to H^0(M)/2^i\to H^0(M/2^i)\to H^1(M)[2^i]\to0
\]
reduction acts on the last term by \(2^{i-1}\), so
\(\operatorname{codim}W_i\) counts torsion divisors of length
less than \(i\). The reductions of \(H^1(M)[2^{i-1}]\) are
therefore exactly \(W_i^\perp\). Indeed their pairings with lifts
are killed by \(2^{i-1}\) in \(\Z/2^i\), hence even.
For \(f\in W_i\) pair the reduced connecting cocycle
\(z_{jk}=(f_k-f_j)/2^i\) of local lifts with \(W_i\).
Changing the lift by twice a section modulo \(2^{i-1}\) changes
its class by precisely \(W_i^\perp\). Thus the radical consists
of those lifting one step further, namely \(W_{i+1}\).

On a two-affine cover the differential cocycle
\[
 (f_k^2-f_j^2)/2^{i+1}=f_jz_{jk}+2^{i-1}z_{jk}^2
\]
vanishes in the torsion-free \(H^1(\Omega^1)\). Even at \(i=1\)
the square term has zero trace. Indeed
\(\operatorname{tr}(z^2)=\operatorname{tr}(A_1z)^2\) by applying
Cartier to the principal parts \((z/A_1)^2\Omega\), where
\(\Omega=\operatorname{KS}(A_1^2)\) is fixed by its expansion
\(dq/q\). The lift \(a_0\) of \(A_1\) by the principal theta
series pairs trivially with the integral torsion class.
Thus the form is alternating and each drop is even.

The stable dimension counts characteristic-zero eigenforms by
primitivity and multiplicity one
\cite[\S\S1.7--1.9 and Theorems 4.1 and 4.6]{I.3-DSforms}.
Complex conjugation multiplies good eigenvalues by \(\chi_{-p}\)
and preserves the residual system. A fixed form is induced from
\(\Q(\sqrt{-p})\) since a self-twist intertwiner has scalar
square and two exchanged eigenlines. Conductor \(p\) forces
the inducing character to be unramified. Odd quadratic class
number makes reduction injective on these characters, leaving
exactly the inverse pair of the cubic theta series. Hence
\(\dim W\) is odd.

\paragraph{A balanced form.}
On the supersingular divisor \(\Sigma\) use the frames of the
Fricke proof, with \(K_x=1\). Fourth-power Frobenius is \([-2]\)
up to a diamond, so \(f(x)^4=f(x)\). Set
\[
 B(f,g)=e_2\big((f(x)^2g(x))_{x\in\Sigma}\big).
\]
Frobenius makes this binary and squaring gives symmetry.
All triple products sum to zero by residues after division by
\(A_1\). Thus the lists sum to zero, and so does the cross term
\(\sum_x f(x)^4g(x)g'(x)\), proving bilinearity.

For good \(\ell\) take \(e_2\) of the list \((m_e f(y))^2g(x)\)
over marked isogenies \(e:x\to y\) with differential multiplier
\(m_e\). Group by source. Row sums give \(B(T_\ell f,g)\) after
applying \(e_2\). The within-row correction
\(\sum_x g(x)^2 E_\ell(f)(x)^2\) vanishes by residues of
\(g E_\ell(f)/A_1\), where \(E_\ell(f)\) is \(e_2\) of the
\(\ell+1\) pullbacks. This symmetric weight-two section descends
and is regular at the cusps by Tate expansion after adjoining
\(\ell\)-th roots. Grouping by target gives \(B(f,T_\ell g)\)
since the dual multiplier is \(m_e^{-1}=m_e^2\) over \(\F_4\)
and diamonds act trivially. Again the correction
\(\sum_y f(y)^4 E_\ell(g)(y)\) vanishes by residues.

Fricke \(w\) permutes the residues of \((f/A_1)^2(g/A_1)\Omega\)
and acts as \(U_p\) under multiplication by \(A_1\).
For \(wf=f\) the half sum of Section~\xref{I.1}{sec:descent} gives
\(B(f,f)=\langle Pv_f,v_f\rangle^2\) on the ordinary fixed pairs,
with \(v_f\) the values of \(f/A_1\) and \(P\) pullback by squaring.
Split-prime translations \(S\) commute with \(P\) and have odd
order. A prime in the dyadic class gives \(S=P^{\pm1}\) and
residual eigenvalue zero, hence \(Pv_f=P^{-1}v_f\) by semisimplicity
of \(P+P^{-1}\). A split prime of residual trace one similarly
gives \(v_f=(S+S^{-1})v_f\). By transposition the pairing is zero.
If \(B\) were nondegenerate, \(\ker(1+w)^\perp=(1+w)W\) would
give a nondegenerate alternating form on the odd-dimensional
quotient \(\ker(1+w)/(1+w)W\). Thus the radical is nonzero and
by balance contains \(g_0\).

\paragraph{Descent.}
Apply the divided bracket of Section~\xref{I.1}{sec:descent} to the
theta lift \(f_0\) of \(g_0\), whose reduction has even part
\(g_0^4\) by splitting. Its reduction \(\bar Q_0\) has the required
odd coefficients \(\xi(n)(g_0)_n\), zero first derivatives in
the supersingular frames and the prescribed good system modulo
squares. The good projector, diamond average and cusp calculation
leave the tests \(g\in W\). Here \(g\) need not lift globally.
Only \(g^2\) must lift modulo four. Squares of local lifts
\(\tilde g\) glue at this precision since the differences are even,
and the resulting differential lifts integrally by base change.

At the lifted zeros of \(a_0\) put \(R_x=f_0^2\tilde g/\tilde K_x\)
with \(\tilde K_x=\upsilon a_0'\) there. In the residue argument
the sum of \(f_0\tilde g^2/\tilde K_x\) vanishes modulo four by
the lifted differential times \(f_0/a_0\), and \(\sum R_x=0\)
modulo two by residues. Thus \(\sum R_x^2=-2e_2((R_x))\) modulo
four. Summing the doubled bracket before division now gives
\[
 \sum_x\bar Q_0(x)g(x)^2/K_x^2=B(g_0,g)=0 .
\]
The descended coefficients and those of \(A_1g_0\) define the
claimed map since good Hecke polynomials reduce to sums of good
\(T_n\). Trace descent identifies \((1+\delta\xi)\bar\rho\).
Tame recovery gives value \(\xi(p)=1\) on \(u\). Scalar inertia
at \(-1\) separates this tangent from the \(h\) class directions.
\hfill\(\square\)

\paragraph{Adjoining the mark.}
Let \(I\) be the ideal of dyadic inertia entries in \(C\).
The ordered equations give \(tI\subset\mathfrak n I\),
\(I\subseteq\mathfrak f\) and \(\mathfrak m^2=\mathfrak n^2+t\mathfrak n\).
Hence \(C\cap\mathfrak m^2=\mathfrak n^2+t\mathfrak f\).
Since \(A/\mathfrak nA=k[t]/t^2\) by the class quotient,
\[
 e(A)=1+e(C)-\operatorname{rank}\kappa,\qquad
 \kappa:\frac{\mathfrak f}{I+\mathfrak n\mathfrak f}
 \longrightarrow\frac{\mathfrak n}{\mathfrak n^2},\quad b\longmapsto tb .
\]
A trace tangent extends to \(A\) precisely when it kills this image.

\begin{theorem}[All three trace directions and the sign test]\label{th:cyclic-loss}
For \(h=1\), \(e(C)=3\) and the kernel of the trace cotangent
map is \(\operatorname{im}\kappa\subseteq k\cdot[u]\). In particular
\[
 e(A)=3+\mathbf1_{u\notin\mathfrak m^2}.
\]
Thus equality in the conjecture is equivalent to extension of
the scalar tangent.
\end{theorem}
\begin{proof}
The row bound (\xref{I.1}{sec:rows}) gives \(e(C)\le3\).
If \(e(A)=4\) there is no loss. Otherwise \(e(A)=3\) by the
class quotient (\xref{I.1}{th:oct}). The \hyperref[th:scalar-all]{scalar tangent}
detects \(u\), which dies by the \hyperref[lem:signloss]{sign lemma}.
The trace image has dimension two, proving the assertion.
The \hyperref[prop:total-sign]{repeated bit} then vanishes, leaving
the nonscalar inertia direction \(100\).

By the unramified row bound and the pair, \(C/I\) is generated by
one trace \(V\). Thus \(\mathfrak f/I=(V^{\dim W})\), so there
is just one test, whether \(tV^{\dim W}\in\mathfrak n^2\).
\end{proof}

\subsection{When both inertia directions survive}\label{sec:inertia}

Suppose \(h=1\). If the conjecture fails, \(e(A)=3\) and
the surviving tangents are the pure mark and \(a,\eta\).
Indeed the repeated inertia bit on the basis \(-1,a,\eta\)
cuts out exactly this trace plane. For the matrices \(\tau,F\)
at reciprocity of \(-1,2\), use
\[
 P=\tau+I,\quad H=P\bmod2,\quad J=F\tau^\sigma-\alpha I
 \quad(\sigma=0,1).
\]
Integrally \(\Tr P=2,\ PJ=0,\ \det J=0\) by the ordinary
equations of Section~\xref{I.1}{sec:rows}. Write \(F_*=F\tau^\sigma\).

\paragraph{One quartic character for two cases.}
Use (BS) of Theorem~\xref{I.1}{th:twelve} to degree three, either
in \(C/I\) with \(x=0\), or with \(V,x\) dual to \(a,\eta\)
and \(xV=0\) in degree two. Normalise simple tame inertia to
\(I+E\), \(E=e_{12}\), as in Section~\xref{I.1}{sec:orders}.
On \(G_K\) fixing \(E\), put \(A_g=\rho_{11}(g)\),
\(B_g=\rho_{12}(g)\), \(Z_g=\rho_{21}(g)/A_g\) and
\(d_g=A_g-1\) to first order. With the sign coordinate zero,
(BS) reads
\[
 \begin{aligned}
 Z'_g&=Z_g+(A_g-1)^2+(x^2+V^2)d_g,\\
 \partial Z'&=(\chi_a\smile\chi_a)V^3+
                    (\chi_\eta\smile\chi_{-\eta})x^3.
 \end{aligned}
\]
Indeed the fixed coordinate and the sum of the others are
\(\chi_a V+\chi_\eta x,\ \chi_a V+\chi_{-\eta}x\).
A pure mark changes no entry since its basis change centralises
\(I+E\), hence \(\bar\rho(G_K)\). Mixed cubics vanish.

Extracting \(V^3\) and killing \(x^3\), when possible, gives
\(z\) with \(\psi=\chi_a+2z\) quartic. Both readings vanish on
odd inertia by the tame normalisation and its square.
At real conjugation \(c\), trace and determinant give
\(Z_c=(A_c-1)^2/(A_cB_c)\).
Writing \(A_cB_c=1+p_c\) to first order gives
\(Z'_c=d_c^2p_c+(x^2+V^2)d_c\). Its \(V^3\) term vanishes
since \(d_c+p_c\) reads \(\chi_a(c)=0\) on \(V\).

In \(C/I\) the character is unramified at two. In the full block
it kills \(1+4\Z_2\) there. After unramified extension killing
the class of 5 both cups vanish as cochains, so the readings
are characters of the finite flat matrix image and hence unit
characters. For \(\psi\) subtract a local unramified lift of its
low bit and divide by two, testing the resulting unit character
after a further unramified extension killing the lift.

\subsubsection{Class number twice an odd number}

\begin{theorem}[Four generators at class number twice an odd number]\label{th:twice-odd}
If \(|\operatorname{Cl}(K)|\equiv2\bmod4\), then \(e(A)=4\),
\(\mathfrak f=I\) and \(C/I\simeq k[v]/v^3\). In particular
\(\dim W=3\). No Frobenius condition is needed.
\end{theorem}
\begin{proof}
The unramified row bound (\xref{I.1}{th:oct}) leaves \(C/I\)
generated by one trace \(V\), and the weight-one pair
(\xref{I.1}{th:pairedforms}) maps it onto \(k[v]/v^3\) with \(V\mapsto v\).
If \(V^3\ne0\), work modulo \(V^4\). The cubic equation above
with \(x=0\) now gives a quartic lift of \(\chi_a\), unramified
at every finite place and trivial at infinity. By class field theory
\cite[V, Theorem 3.5]{I.3-MilneCFT} it factors through the ordinary
class group, impossible at this class number.

Thus \(C/I=k[v]/v^3\). Since \(tI\subset\mathfrak n I\),
the quotient \(A/I\) is defined. The pair is free of rank two
over \(C/I\), so the monic ordinary equation makes it all of
\(A/I\). Comparing coefficients of \(t\) gives \(\mathfrak f=I\).
The assertions follow by duality and the sign test.
\end{proof}

For \(x^3+47x+216\) of field discriminant \(-418751\) the class
number is two and all Frobenius columns vanish. The proof here
gives no general multiplicity conclusion.

\subsubsection{Transverse columns without a class-number bound}

\begin{theorem}[Four generators from transverse dyadic rows]\label{th:transverse}
If \(h=1\) and \(\varepsilon(\eta),\gamma(a)\) are independent modulo \(111\),
then \(\delta=2,\ e(A)=4\) and the residual multiplicity is two.
\end{theorem}
\paragraph{Proof. The trace coordinates.}
Permute the places and multiply \(\eta\) by \(a\) if necessary.
Since \(\gamma\) has even weight, we can arrange
\[
 \begin{array}{c|cc}
     &\varepsilon&\gamma\\ \hline
 -1  &111&000\\
 a   &000&101\\
 \eta&001&\sigma\sigma0
 \end{array}
 \qquad(\sigma=0,1).
\]
The dyadic test (\xref{I.1}{cor:dyadictype}) on \(\eta\) or \(a\eta\)
gives multiplicity two, hence socle dimension three.
By the Fricke quotient (\xref{I.1}{th:frickequot}) and genus theory,
\(u^2=0,\ \dim uA=(\dim A-2)/2\).

Suppose \(e(A)=3\). Take \(F_*=F\tau^\sigma\), write
\(J=\left(\begin{smallmatrix}d&b\\ V&d+L\end{smallmatrix}\right)\)
and put \(G=I+e_{21}\). Match the places to \(n_3,n_2,n_1\) in
the row formula and take \(x=H_{12}\). To first order
\[
 H=xE,\qquad
 F_*-I=VG+\beta x I,\qquad d=V+\beta x+t,\quad t=T_2-1 .
\]
The change to \(F_*\) cancels the \(E\) term. Thus \(x,V,d\)
are independent, \(b,L\in\mathfrak m^2\), and \(HJ=\det J=0\)
gives \(xV=xd=d^2=0\) in degree two.

On the weight-one pair of the sign lemma, \(H=0,\ V=v\bmod v^2\)
and \(d=t+v\bmod v^2\). Thus \(V^2,Vd\) are independent in degree
two and \(V^2d\ne0\). We also need \(b=v^2\) there. As in
Theorem~\xref{I.1}{th:twelve}, the dihedral Frobenius is \(I\) and
the octahedral one has projective order two by its linear term
\(G\). Lift the basis change from trace descent and write its
diagonal entries as \(\pm(A_0+A_1\pi)\), off-diagonals as
\(B_0+B_1\pi,C_0+C_1\pi\), with \(\pi^2=-2\).
Then \(A_0,A_1,C_1\) are odd and \(B_0,B_1,C_0\) even.
The determinant gives \(B_0C_1+B_1C_0=-2A_0A_1\), hence
\(B_0=2\bmod4\), proving the claim.

\paragraph{The two chains.}
Keep \(V_0,d_0\) for the actual entries of \(J\).
The quadrics leave only \(x^j,V^j,dV^{j-1}\) in degree \(j\ge3\).
Thus we may achieve \(xV=0\) exactly by successive corrections,
changing \(V\) by powers of the original \(x\) to cancel the first
term and \(x\) by terms in \(V_0,d_0\) to cancel the other two.
Modulo \(M=VA\) similarly change \(d\) by higher powers of \(x\)
to make \(xd=0\). Nilpotence terminates both procedures.

Let \(l\) be the nilpotence index of \(x\) modulo \(M\).
Then \(1,d,x,\ldots,x^{l-1}\) form a basis there since
\(d^2\in(x^3)\). Thus \(V,Vd\) generate \(M\) over \(k[V]\)
by Nakayama and \(xV=0\), so \(\dim\ker(V|M)\le2\).
A socle vector outside \(M\) maps to \(x^{l-1}\) by the sign
lemma and multiplication by \(x\). Since the socle has dimension
three, such a vector exists and \(\ker(V|M)=M\cap\operatorname{soc}A\)
has dimension two. Multiplying the vector by \(x\) gives \(x^l=0\)
in \(A\). Also \(xd\in\ker(V|M)\), so \(x^2d=0\).
If \(l=2\), \(\dim\ker V=\dim A/M=3\) puts \(x\) in the socle,
contradicting the \hyperref[lem:signloss]{sign lemma}. Thus \(l\ge3\) and
\[
 A=k\oplus kd\oplus\langle x,\ldots,x^{l-1}\rangle\oplus M.
\]

\paragraph{The plane curve on \(M\).}
Since \(xM=0\) and the changes start in degree two,
\(V_0,d_0\) generate the action on \(M\).
Set \(x=0\) in quadratic and higher expansions of \(b,L\) in
\(x,V_0,d_0\), obtaining \(b_0,L_0\). The coefficient of \(V_0^2\)
in \(b_0\) is one by the pair, where the adjusted \(x\) has order
at least two and \(d_0^2\) order at least three. By the determinant
\(M\) is cyclic on \(V\) over
\[
 R=k[[V_0,d_0]]/(d_0^2+d_0L_0+V_0b_0).
\]
With weights \(2,3\) the initial equation \(d_0^2+V_0^3\)
gives graded ring \(k[s^2,s^3]\), since initial forms multiply.
An ideal of least order \(r\) contains all terms of order
at least \(r+2\) by successive cancellation. If order \(r+1\)
is missing the ideal is principal by the same cancellation,
giving type one. Since \(R/\operatorname{Ann}_R M\) has type
two, its defining ideal consists of all terms of order at least \(r\).

Give \(V\) weight two and set \(m=r+2\). The basis of \(M\)
is \(V^i,dV^i\) for \(i\ge1\) of weights \(2,4,5,\ldots,m-1\),
since \(V,d\) have the same leading terms as \(V_0,d_0\).
Weights add up to the cutoff \(m\). Thus \(\dim A=m+l-2\)
and \(m\ge8\) by \(V^2d\ne0\).

\paragraph{Fricke selects the cutoffs.} Write \(u=h_0+g(x)\) with
\(h_0\in M\), since there is no linear \(d\) term. Let \(a_0\)
be the weight of \(h_0\) and \(b_1\) the least power in \(g\),
taking infinity for zero. Squaring separately gives
\(2a_0\ge m,\ 2b_1\ge l\). The product \(dg\) vanishes. The rank
of multiplication by \(u\) is therefore
\[
  1+\max(0,m-a_0-2)+\max(0,l-b_1-1)
   \ \le\ \lfloor m/2\rfloor+\lfloor l/2\rfloor-2 .
\]
The three terms count \(u\) itself, multiplication of \(h_0\)
by positive orders \(2,3,\ldots\), and the multiples \(x^ig\)
for \(i\ge1\). These last two spaces are disjoint.
Fricke requires \((m+l-4)/2\). Thus both \(m,l\) are even,
\(a_0=m/2\), and \(b_1=l/2\).

\paragraph{The two cubic readings.}
Now \(l\ge4\), so \(x^3\) survives modulo \(M\) in degree three.
Also \(V^3\) has weight six whereas the \(M\)-component of
\(\mathfrak m^4\) has weight at least eight by the spanning
monomials above. Thus their two coefficients on
\(\mathfrak m/\mathfrak m^4\) extract the separate cups from \(Z'\).

Choose \((a)=\mathfrak b_a^2,(\eta)=\mathfrak b_\eta^2\)
prime to two. The \(x^3\) reading forces
\(\chi_a(\mathfrak b_\eta)=1\). Indeed the fourth-root primitive
of Theorem~\xref{I.1}{th:twelve} has parity divisor \(\mathfrak b_\eta\)
plus the third dyadic prime. Away from two the valuation of
\(\sqrt\eta\) is half that of \(\eta\). After unramified extension
one takes a root of \(\sqrt\eta\) at the first two dyadic places
and of \(2\sqrt{-\eta}\) at the third. The primitives differ by
a global quadratic character, so the divisor vanishes in
\(\operatorname{Cl}(K)/2\). The third prime has bit one by
\(\gamma(a)\).

For the quartic reading \(\psi\), positivity of \(a\) and
\(a\equiv1\bmod4\) at two give by reciprocity
\(0=\psi((a))=2\chi_a(\mathfrak b_a)\). The
\hyperref[prop:half-sign]{sign proposition}
now gives \(u=0\) on the pair. There \(g(x)=0\) as well,
since \(x\) maps to the radical square and \(b_1\ge2\).
Consequently \(h_0\) cannot start in weight four or five by
independence of \(V^2,Vd\) there. Thus \(m=2a_0\ge12\).

Now \(\eta\) is \(1\bmod4\) at the first two dyadic places and
\(-1\bmod4\) at the third. Reciprocity on \((\eta)\) gives
\[
                   2z(\tau)=2\chi_a(\mathfrak b_\eta)=2
                       \quad\text{in }\mathbb Z/4 .
\]
Here the third place is precisely the embedding used for
\(H\). As \(H=xE\) to first order, \(Z'_\tau=H_{21}\)
modulo \(\mathfrak m^4\).

We can now read the contrary bit in one entry of \(HJ=0\).
Both \(H_{21},H_{22}\) lie in \(\mathfrak m^2\) and vanish
on the pair. Their \(M\) components have weight at least six
and zero coefficient of weight seven. Indeed the pure powers
starting with \(x^2\) vanish on the pair, as do \(V^3\) and
all weights at least eight, whereas \(V^2,Vd,dV^2\) have
independent images. In
\[
                       H_{21}d_0+H_{22}V_0=0
\]
the pure powers contribute nothing to \(M\), and replacing
\(d_0,V_0\) by \(d,V\) affects only weights at least ten in
\(M\). Weight eight kills the coefficient of \(V^3\) in
\(H_{22}\). Weight nine then kills that coefficient in
\(H_{21}\), since \(dV^3\) survives and \(H_{22}\) has no
weight-seven term. This contradicts \(z(\tau)=1\).

\subsubsection{Aligned columns with a nonzero first bit}

\begin{theorem}[Four generators from the connected Tate lattice]\label{th:aligned}
Suppose \(h=1\) and \(\gamma(a)=011\) in the ordering
\(\varepsilon(\eta)=100\). If \(\lambda=\gamma_1(\eta)=1\),
then \(e(A)=4\) and the residual multiplicity is two.
\end{theorem}

\paragraph{Proof. Both aligned cases.}
The bit \(\lambda\) is unchanged by replacing \(\eta\) by
\(a\eta\). For \(\lambda=1\) the column \(\gamma(\eta)\)
is \(110\) or \(101\), giving multiplicity two by
the dyadic test (\xref{I.1}{cor:dyadictype}).

Suppose \(e(A)=3\). For either bit take \(F_*=F\),
\(x=H_{12},\ V=F_{12},\ d=J_{22}\). The row formula
(\xref{I.1}{sec:rows}) gives to first order
\[
 H=xe_{12},\qquad J=\begin{pmatrix}d&V\\\lambda x&d\end{pmatrix}.
\]
Indeed \(V\) reads one on \(a\), the lower left entry reads
\(\gamma_2+\gamma_3=\gamma_1\) and the pure mark varies \(d\).
Thus \(x,V,d\) form a cotangent basis.

Now take \(\lambda=1\). From \(HJ=0\) and \(\det J=0\) we get
\(x^2=xd=d^2+Vx=0\) in degree two. Hence
\[
 \mathfrak m^2=V\mathfrak m,\quad
 \dim A/VA=3,\quad \dim A/V^2A\le5.
\]
Indeed the first equality follows by Nakayama, and modulo \(V^2\)
only \(Vx,Vd\) can be needed beyond degree one.

\paragraph{A short chain in the Tate module.}
The integral matrix units of Section~\xref{I.1}{sec:orders} are
combinations of group elements. They act on the local Tate
lattice by agreement on each generic constituent, splitting it
as \(\mathcal L^2\). Put \(L=\mathcal L/2\mathcal L\).
Reduce the saturated ordinary sequence of Section~\xref{I.1}{sec:local},
suppressing the twist,
\[
  0\longrightarrow A\xrightarrow{(l_1,l_2)}
   L\oplus L\longrightarrow A^\vee\longrightarrow0 .
\]
Here \(A^\vee\) is the binary linear dual. In particular \(L\)
is faithful. Its top and socle both have dimension two by
duality and multiplicity two. The coordinates \(l_1,l_2\) must
generate \(L\). Otherwise a basis change would send the
three-dimensional socle of \(A\) injectively into the socle of
a single copy of \(L\). The injection also gives
\[
             \operatorname{soc}L\subseteq\mathfrak m^2L\subseteq VL .
\]
Indeed the two coordinate projections of the image of
\(\operatorname{soc}A\) span \(\operatorname{soc}L\) by dimension,
and the sign lemma puts that image in \((\mathfrak m^2 L)^2\).

For every column \((c_1,c_2)^t\) of \(H\) or \(J\) we have
\(c_1l_2=c_2l_1\). Indeed before reduction the columns of
\(\rho(\tau)-I\) and \(F-\alpha I\) lie on the connected line
on every generic factor, since the quotient is unramified with
Frobenius \(\alpha\). The cross products vanish in the lattice by
torsion-freeness. In particular
\[
          V l_2=d l_1 \quad\text{exactly},\qquad
          x l_2=d l_1=0,\quad d l_2=x l_1 \quad\bmod VL.
\]
Thus \(L/VL\) has radical spanned by \(x l_1\). We claim
\[
                     x l_1\in\ker(V|L)+VL .
\]
This is immediate if its image vanishes. Otherwise \(\dim L/VL=3\).
Reducing the exact sequence modulo \(V^2\) gives
\(\dim L/V^2L\le\dim A/V^2A\le5\), since a matrix and its
transpose have equal rank. Thus multiplication by \(V\) from
\(L/VL\) onto \(VL/V^2L\) has a kernel. Lifting a nonzero
kernel vector and subtracting an element of \(VL\) gives a
vector killed by \(V\) with nonzero image in \(L/VL\).
For any vector killed by \(V\), its products by
\(\mathfrak m\) are in \(\operatorname{soc}L\) by
\(\mathfrak m^2=V\mathfrak m\). Its image therefore belongs to
the socle of \(L/VL\), which is precisely the line of \(x l_1\)
by the displayed actions of \(x,d\). This proves the claim.

\paragraph{Returning to the sign.} Write
\(x l_1=z+V(r l_1+s l_2)\) with \(Vz=0\) and \(r,s\in A\).
Then \(X=x-Vr-ds\) satisfies \(Xl_1=z\), so
\[
            VXl_1=0,\qquad VXl_2=dz\in\operatorname{soc}L .
\]
Faithfulness gives \(VX\in\operatorname{soc}A\).
In particular \(V^2X=0\). On the
weight-one pair (\xref{I.1}{th:pairedforms})
we have \(x=0\), \(V=v\bmod v^2\), and \(d=t\bmod v\).
Thus \(V^2d=v^2t\ne0\) there, forcing \(s\in\mathfrak m\).
Hence \(V,X\) still span the good trace plane, and
\(X\mathfrak m^2=XV\mathfrak m=0\). Since \(u\in\mathfrak m^2\),
division on the positive sign in the \hyperref[lem:signloss]{sign lemma}
gives the contradiction.

For \(\gamma(a)=0\) we lose the coordinate \(V\).
For \(\lambda=0\) the quadrics no longer force \(x^2=0\),
but the same first orders yield a test modulo four.

\subsubsection{Aligned columns with zero first bit}

\begin{theorem}[Ordinary lines and homomorphisms modulo four]\label{th:modfour}
Suppose \(h=1,\ 4\mid|\operatorname{Cl}(K)|\),
\(\varepsilon(\eta)=100,\ \gamma(a)=011,\ \lambda=0\).
Multiplying \(\eta\) by \(a\) if necessary gives
\(\gamma(\eta)=000\). Write \(p\mathcal O_K=\mathfrak s\mathfrak r^2\).
Choose \(\Delta\) with
\[
  (\Delta)=\mathfrak r\mathfrak b^2,\qquad
                   \beta=\gamma_1(\Delta).
\]
The bit is independent of both choices.

Let \(N_4\) count local maps from the integral Hecke order
\(\mathcal T\) to \(\mathbb Z/4\). Count a map in \(L_4\)
if its representation at two admits a free direct summand line
with quotient character unramified of Frobenius the specified
ordinary unit \(\alpha\). Count the map just once. Then
\[
\begin{array}{c|r|rr}
  &N_4& L_4\ (\beta=0)& L_4\ (\beta=1)\\ \hline
 e(A)=3&8&2&2\\
 e(A)=4,\ N_4=0&0&0&0\\
 e(A)=4,\ N_4>0&16&6&2
\end{array}
\]
In particular \(e(A)=4\) if and only if \(N_4\ne8\). There is
also a test involving only classical eigenforms. If \(\beta=1\),
all eigenforms in the block with \emph{unramified} dyadic coefficient
completion have the same \(U_p\) sign, even if \(e(A)=4\).
The statement concerns their local completions at the specified
places. It does not assert their existence.
\end{theorem}
\paragraph{Proof. The field bit.} The \hyperref[sec:normplane]{different calculation}
gives \([\mathfrak r]\in2\operatorname{Cl}(K)\). Any two choices
of \(\Delta\) differ by an even-valuation class and
\(\gamma_1\) vanishes on the basis \(-1,a,\eta\).

Fix the residual basis of the trace rows (\xref{I.1}{sec:rows}).
Thus \(G_K\) fixes the first vector and the first dyadic place
corresponds to \(e_{12}\). Write \(\rho_4\) for the representation
on any of the maps counted by \(N_4\). The function
\[
              c(g)=\rho_4(g)_{21}/2\bmod 2,\qquad g\in G_K,
\]
is an additive character since both diagonal entries are odd.
Its Kummer class is positive at the real place and has valuation
parity exactly \(\mathfrak r\). Here are the local checks.

\begin{itemize}
\item Complex conjugation has residual upper transvection and squares
  to one. The upper left entry of its square forces the lower
  left entry to vanish modulo four.
\item At \(\mathfrak s\) write a tame generator as \(I+P\). Then
  \(P^2=0\) and \(P_{12}\) is odd, so again \(P_{21}=0\).
  At \(\mathfrak r\) take the square of a conjugate whose
  residual transvection moves the first vector. The square is
  \(I+2P'\) with \(P'_{21}\) odd. These are the only possible
  odd-prime contributions by minimality.
\item At two write \(\rho_4=I+2M\), with additive binary entries.
  In any lifted basis every entry of \(M\) is a unit character.
  Indeed the finite flat lattice argument (\xref{I.1}{sec:rows})
  applies to this finite quotient of the integral trace
  representation. For an entry in column \(i\) take the preimage
  of the line of \(e_i\) under reduction, then quotient the
  doubled subgroup by the kernel of the selected coordinate.
  This extension of two trivial binary modules is finite flat
  by closure and quotient. Its underlying group can be cyclic
  of order four. The order-two factors are constant or
  multiplicative. Equal types give unramified action by étaleness
  or duality, a constant subgroup with multiplicative quotient
  splits by the henselian section, and in the remaining case
  the fibre above one is a \(\mu_2\)-torsor over \(\mathbb Z_2\).
  This last argument needs no exponent-two assumption.
  In particular the three conjugate lower entries give even
  valuations at all three places.
\end{itemize}

Consequently \(M_{21}(F)=\beta\), with \(F\) at reciprocity of
2. Also \(M_{21}(\tau)=0\), with \(\tau\) at reciprocity of
\(-1\). Indeed pair the Kummer class of \(c\) with \(\eta\)
by Hilbert reciprocity. The real term vanishes by positivity,
and the only possible odd term is the ramified-prime bit of
\(\eta\), zero by the \hyperref[prop:total-sign]{total sign formula}.
The sum at two is precisely the first inertia bit, since
\(\varepsilon(\eta)=100\).

\paragraph{Why three generators force a lift.}
Suppose \(e(A)=3\). Use \(H=\rho(\tau)-I,\ J=\rho(F)-\alpha I\)
integrally. Their reductions have the aligned first orders above
with \(\lambda=0\), and \(x,V,d\) are a cotangent basis.

On the generic fibre all columns of \(H,J\) lie on the connected
ordinary line in each field factor. Choose an even integer \(s\)
such that the functional \(c_1+s c_2\) is nonzero on each line.
Only finitely many slopes are forbidden. Let
\(r=c_2/(c_1+s c_2)\in\mathcal T[1/2]\) on these lines. For
each column \(c\), including a zero column,
\[
       (c_1+s c_2)r=c_2,\qquad
       I_r=\{z\in\mathcal T:zr\in\mathcal T\}.
\]
The three columns giving \(x,V,-d\) in first order show that
\(I_r\) contains lifts of generators of the special-fibre radical.

The slope cannot belong even to the positive Fricke image \(S\)
after projection. By the \hyperref[prop:half-sign]{half-ideal formula}
the sign \(u\) is zero on the paired weight-one quotient
\(B\), since the cyclic 2-class group has order divisible by four.
Thus (C1) of the \hyperref[lem:signloss]{sign lemma}
sends \(\operatorname{Ann}_A u\) into \(v^2B\), as multiplication
by \(V\) on \(B\) is \(v\) times a unit. Consequently \(S/2S\)
maps onto \(B/v^2B=k[v,t]/(v^2,t^2)\).
There \(V=v,\ d=t+v\) are independent in degree one, whereas
the second column of \(J\) would give \(d=Vr\) there.

Nor can \(2r\) be integral in \(\mathcal T\). Its reduction
would be killed by the radical, since \(I_r\) surjects onto
that radical. It would therefore annihilate \(u\), so would
vanish in \(S/2S\). Cancelling two in \(S\) would make the
projected slope integral. We have proved \(2\notin I_r\).
Since \(I_r\) contains a power of two and the quotient modulo
two is \(k\), Nakayama gives
\[
          \mathcal T/I_r\simeq \mathbb Z/2^i,\qquad i\ge2.
\]
At the resulting point modulo four, \(H_{11}+sH_{21}=0\)
gives \(H_{11}=0\), so \(H_{22}=2\) by the trace.
This is the only use of the choice of slope.

\paragraph{Counting and signs.} When nonempty the set of maps modulo
four is a torsor under the binary tangent space. One adds twice
a derivation at the residual point. Thus there are \(2^{e(A)}\)
maps. By the field calculation and the two traces, write
\[
  H/2=\begin{pmatrix}1+z&X\\0&z\end{pmatrix},\qquad
  J/2=\begin{pmatrix}D&Y\\\beta&D\end{pmatrix}
  \quad\bmod 2 .
\]
Here the trace of \(J\) is \(\alpha^{-1}-\alpha=0\bmod4\).
The coordinates \(X,Y,D\) vary freely by the same three
tangents. For \(e(A)=3\), \(z=1\) throughout by the slope
calculation and the zero variation of \(H_{22}\). For
\(e(A)=4\) the extra tangent \(-1\) varies \(z\) independently.
Moreover \(z+(1+U_p)/2\bmod2\) is constant across the maps
by the repeated inertia row of the total sign.

All the local entries are unit characters, hence determined
by reciprocity on \(-1,2\). The unramified mark also factors
through these two readings modulo four. Thus a line exists
exactly when the columns of \(J/2\) belong to the image of
\(H/2\), which has rank one. Any lift of this binary line
works, since the columns before division are doubled. For
\(z=1\) the line is \((X,1)\), requiring
\(D=\beta X,\ Y=XD\). For \(z=0\) the line is \((1,0)\),
requiring \(\beta=D=0\) with \emph{both} \(X,Y\) free. Thus
\(z=1\) contributes two maps for either bit, while \(z=0\)
adds four for \(\beta=0\) and none for \(\beta=1\).

Over an unramified coefficient ring with residue field \(k'\)
project the doubled terms modulo four by a binary functional
\(k'\to k\) taking one to one. This gives a ring map on elements
reducing into \(k\), since the doubled ideal is square-zero.
The difference from the resulting binary point is twice a
\(k'\)-valued derivation, so the matrices and sign relation persist.
The classical ordinary line saturates over the DVR. Thus \(H/2\)
has rank and trace one, forcing \(z(1+z)=0\). For \(\beta=1\)
this leaves only \(z=1\), determining the sign since \(1,-1\)
differ modulo four.

The field bits at \(18047,1253887\) are \(0,1\), respectively.
A count conditional on one lift does not prove existence.

\subsection{A row test for the largest Gorenstein quotient}\label{sec:row-test}

The same connected lattice tests sharpness of the type bound
for either sign of the discriminant, even when the scalar tangent
in \(A\) is undecided.

\begin{theorem}[Sharp slice rank from one dyadic row]\label{th:row-slice}
Allow \(D=\pm p\) with \(p\) an odd prime, still with 2 split
completely. Put \(t_A=\dim_k\operatorname{soc}A\).
Suppose for some \(\{i,j,l\}=\{1,2,3\}\) the following map is injective.
\[
    \operatorname{Sel}_2(K)\longrightarrow k^3,\qquad
    z\longmapsto
      \big(\varepsilon_j(z),\varepsilon_l(z),\gamma_i(z)\big).
\]
Thus the two inertia bits and the Frobenius bit come from
three \emph{different} places.

Then there is a binary functional \(\lambda\in A^\vee\) with
\[
  \mathfrak m A^\vee=\mathfrak m\lambda,\qquad
  \max_{\mu\in A^\vee}\operatorname{rank}(\mu(xy))
       =\dim_k A-t_A+1.
\]
Thus a largest Gorenstein quotient loses just a hyperplane
of the socle. The proof does not require the embedding-dimension
formula or the multiplicity-two prediction.
\end{theorem}
The first equality gives the weakly almost Gorenstein criterion
of \cite[Definition 5.2 and Theorem 5.10]{I.3-DKT}. We give a direct
proof to retain the binary functional.

\paragraph{Proof. The criterion.}
Take \(H=\rho(\tau)-I,\ J=\rho(F)-\alpha I\) at reciprocity of
\(-1,2\), reduced in \(A\). It suffices that one residual row
\(f\) make the entries of \(fH,fJ\) span \(\mathfrak m/\mathfrak m^2\).
Use \(f\) as first row of a basis change. The
\hyperref[th:aligned]{connected lattice argument} up to the
saturated sequence works for either discriminant sign and any
multiplicity. It gives
\[
 0\longrightarrow A\xrightarrow{(b,c)}L^2
       \longrightarrow A^\vee\longrightarrow0 .
\]
The modified Weil pairing gives \(L^2\simeq(L^\vee)^2\)
over \(A\), hence \(L\simeq L^\vee\) by Krull--Schmidt.

For every column \((y,z)\) of the conjugated matrices,
\((y\ell,z\ell)\in A(b,c)\) for every \(\ell\in L\).
Indeed the corresponding integral operator lands in the connected
part generically by ordinarity, hence integrally by saturation.
The first entries still generate \(\mathfrak m\), since right
multiplication by the inverse basis change preserves their span.
Thus \(\mathfrak m L\subseteq Ab\).
Let \(M=\dim_k\operatorname{soc}L=\dim_k L/\mathfrak mL\)
by duality. If \(M=1\), faithfulness gives \(L\simeq A\simeq A^\vee\).
Otherwise passing to tops gives \(t_A\ge2M-1>M\).
Hence \(b\notin\mathfrak m L\), since the connected inclusion
would embed \(\operatorname{soc}A\) in a single copy of
\(\operatorname{soc}L\). Thus \(\mathfrak m L=\mathfrak m b\).

Choose \(\varphi\in L^\vee\) corresponding to \(b\) under
self-duality. Dualising the inclusion gives a surjection
\((L^\vee)^2\to A^\vee\), hence \(\mathfrak m A^\vee\)
is spanned by \(z\mapsto\varphi(zrb),\varphi(zrc)\)
for \(r\in\mathfrak m\). Since \(\mathfrak m c\subseteq\mathfrak m b\),
we obtain \(\mathfrak m A^\vee=\mathfrak m\lambda\) with
\(\lambda(z)=\varphi(zb)\). Its annihilator lies in
\(\operatorname{Ann}_A(\mathfrak m A^\vee)=\operatorname{soc}A\).
By Nakayama \(\lambda\notin\mathfrak m A^\vee\) since
\(\mathfrak m A^\vee\ne0\). It therefore loses just a hyperplane
of the socle, the minimum possible by the
\hyperref[sec:slices]{slice correspondence}.

\paragraph{Finding the row.}
In the trace rows (\xref{I.1}{sec:rows}) multiply by \(D\) if needed
to remove the simple valuation, without changing dyadic bits.
Thus a tangent has \(z\in\operatorname{Sel}_2(K)\) and mark
variation \(t\), with
\[
 H=\sum_s\varepsilon_s(z)n_s,\qquad J=\sum_s\gamma_s(z)n_s+tI .
\]
Choose the nonzero row \(f\) killing \(n_i\). Then \(fn_j,fn_l\)
are independent by their distinct row spaces and sum to \(f\).
So \(fH=fJ=0\) gives \(\varepsilon_j=\varepsilon_l=0\)
and \(\gamma_j=\gamma_l=t\). The signed square norm gives
\(\gamma_i=0\), hence \(z=0\) by injectivity and then \(t=0\).
This suffices since \(A=C[T_2]\).

For negative discriminant the \hyperref[prop:total-sign]{repeated rows}
give \(\varepsilon_2=\varepsilon_3\). Take \(i=2\) or 3.
The two retained bits leave only unramified classes
(\xref{I.1}{th:oct}). This suffices when \(h=0\), and when \(h=1\)
and \(\gamma(a)\ne0\) we can choose \(\gamma_i(a)=1\).
Sharpness alone does not determine the multiplicity.

\paragraph{Test against the stored tables.}
Among the 140 prime records of Section~\ref{sec:slices} the test
selects exactly the 131 attaining the bound (109 negative and
22 positive discriminants), comparing multisets at \(28279\).
This gives no general converse. At \(15641\) inertia has full
rank three but every class with inertia supported at \(i\) has
\(\gamma_i=0\). At \(37087\) a nonzero class vanishes at all
three places.

The comparisons and the linear count modulo four are reproduced by
\texttt{check\_cotangent\_rows.py}. For the field inputs use
\texttt{check\_cotangent\_rows.gp}. It certifies the class groups,
checks the Hilbert bits and, at \(139967,20759,154423\),
also checks the sign via the ideal class of the prime in the sextic field.

\section{Distributions of blocks and Hecke operators}\label{ch:10}

\subsection{Sampling fields and their blocks}

Corollary~\xref{I.1}{cor:growth} gives arbitrarily large individual
blocks. For example, taking \(b=29908\) in its cubic family gives
\[
 N=24151183615=5\cdot13\cdot29\cdot79\cdot157\cdot1033 .
\]
A single residual system then has length at least \(128\) and
embedding dimension at least six. How much weight do systems
with many ramified primes carry in the aggregate?

Let \(\mathcal K(X)\) consist of isomorphism classes of cubic
fields of negative odd squarefree discriminant \(-N\), with
\(N<X\) and complete splitting at \(2\). Each field gives a distinct
block, even at a shared level. Indeed equality of good traces
gives isomorphic
residual representations by Chebotarev and Brauer--Nesbitt,
hence the same normal closure. Its cubic subfields are conjugate.
Write
\[
 r=\omega(N),\quad w_K=2^{r+1},\quad
 h_j(K)=\dim_{\F_2}\m_{A_K}^j/\m_{A_K}^{j+1},\quad L=\log\log X .
\]
Here \(A_K\) is the full ordinary block of
Section~\xref{I.1}{sec:cubicsigns}, with length at least \(w_K\)
by the same corollary. A maximal allowed group has
\(2^{r-1}\) characters, so weighting by their number is
equivalent to weighting by \(w_K\).

\subsection{How large is a typical block?}\label{sec:distribution}

Choose a field uniformly, or choose a pair consisting of a
field and a sign character of a fixed maximal allowed group.
The typical number of ramified primes doubles in the second count.
This difference explains how a sparse set of blocks can supply
almost the entire lower bound for the sum of the lengths.

\begin{theorem}[Size and radical layers of cubic blocks]\label{th:blockstats}
Put
\[
 c_0=\frac1{6\pi^2},\qquad
 G=\frac12\prod_{p>2}\left(1-\frac{2}{p(p+1)}\right).
\]
Then
\[
 |\mathcal K(X)|\sim c_0 X,\qquad
 \sum_{K\in\mathcal K(X)}\dim A_K\ \ge\
 \sum_{K\in\mathcal K(X)}w_K\ \sim\ 2c_0G X\log X .
\]
Use either uniform sampling (\(a=1\)) or probabilities proportional
to \(w_K\) (\(a=2\)). In each case the variables
\[
 \frac{r-aL}{\sqrt{aL}},\qquad
 \frac{h_j(K)-(aL)^j/j!}{(aL)^{j-1/2}/(j-1)!}
           \quad(1\le j\le J)
\]
converge jointly, for fixed \(J\), to copies of the \emph{same}
standard normal variable. In particular this gives the law of
the embedding dimension \(h_1\). Under both rules
\(\mathbb E(2^{h_1-r})\ll1\).
\end{theorem}

For all but a proportion tending to zero of the fields,
\(\dim A_K\ge(\log N)^{\log 2-o(1)}\).
Yet the fields with \(|r-2L|\le L^{2/3}\) alone supply
\((1-o(1))\sum_K w_K\). Their number is
\[
              \frac{X}{(\log X)^{2\log 2-1+o(1)}} .
\]
Indeed on this set \(w_K=(\log X)^{2\log 2+o(1)}\).
Use the windows of radius \(L^{2/3}\) about the two
Gaussian centres. Using \(h_1\ge r\), the exponential bound also gives
\(\sum_K 2^{h_1(K)}\asymp X\log X\) by the second sampling rule.

\begin{proof}
We first count fields with prescribed ramification, then pairs
of a field and a divisor of its discriminant. Finally we control
the difference between the ramification count and the actual
Hecke dimensions.

\emph{Ramification probabilities.}
For odd squarefree \(d\) put \(g(d)=\prod_{p\mid d}(p+1)^{-1}\),
and set \(g(d)=0\) otherwise. Write \(A_d(X)\) for the number
of our fields with \(d\mid N\). For each fixed \(0<b<1/2\)
there is \(\delta>0\) such that
\begin{equation}\label{eq:statlevel}
 A_d(X)=c_0 Xg(d)+R_d,\qquad
 \sum_{d\le X^b}|R_d|\ll_b X^{1-\delta}.
\end{equation}
Use Bhargava--Taniguchi--Thorne
\cite[(3), Theorems 1.3, 1.4 and Table 1]{I.3-BTTstats}.
Specify total splitting at \(2\), partial ramification at
primes of \(d\), and exclude total ramification elsewhere.
At odd primes partial ramification is tame of index two and total ramification has discriminant exponent at least two,
so these are precisely the required specifications, also at \(3\).
Among fundamental discriminants the local fraction at \(2\) is
\((2^2/6)/(2^2+2)=1/9\), multiplying \(3/(2\pi^2)\).
At an odd prime the corresponding ratio is \(p/(p^2+p)\).
In their averaged error take \(U=2,t=1\) and sum over \(r=d\).
The result is \(O_\epsilon(X^{2/3+2b/3+\epsilon})\).
The secondary terms cost \(O_\epsilon(X^{5/6+\epsilon})\)
in total since the partial-ramification ratio for them is
\(O(1/p)\) by the same table.

\emph{Counting divisors supported on small primes.}
We need the following observation both for these cubics and
for quartics. On a collection of integers \(n\le X\) with
repetitions suppose that for squarefree \(d\le X^\alpha\)
the count of multiples is at most \(CXf(d)+|E_d|\), where
\(f\) is nonnegative multiplicative, \(f(p)=1/p+O(p^{-2})\)
apart from finitely many primes, and
\(\sum |E_d|\ll X^{1-\beta}\) in that range,
for fixed \(\alpha,\beta>0\). Then uniformly for \(2\le y\le X\),
\begin{equation}\label{eq:statprefix}
 \sum_n 2^{\#\{p\mid n:p\le y\}}\ll X\log y .
\end{equation}
The summand counts squarefree divisors supported on primes
at most \(y\). Put \(\gamma=\alpha/2\). We may cap \(y\) at
\(X^\gamma\) at cost \(2^{1/\gamma}\), since \(n\) has at most
\(1/\gamma\) larger prime factors. Divisors up to \(X^\alpha\)
contribute \(O(X\log y)\) by the Euler product and Mertens' estimate.
In a larger divisor multiply the primes in increasing order
until the product \(d\) first exceeds \(X^\gamma\).
Thus \(X^\gamma<d\le X^\alpha\).
If the last prime used in forming this prefix is \(p\), at most \(2^{\log X/\log p}\)
completions are possible for a given \(n\).
Since \(d\le p^p\), the multiplier is \(X^{o(1)}\)
uniformly, so the total error is \(O(X^{1-\beta+o(1)})\).

Group the last prime by \(Y^{1/2}<p\le Y\) with
\(Y=y,y^{1/2},y^{1/4},\ldots\). For a fixed
\(B>2\log(2)/\gamma\) the main term in one range is at most
\[
 CX\exp\left((2\log 2-B\gamma)\frac{\log X}{\log Y}\right)
 \prod_{\ell\le Y}\left(1+f(\ell)\ell^{B/\log Y}\right)
 \ll_B X\log Y ,
\]
where the product runs over primes. Indeed inserting
\((d/X^\gamma)^{B/\log Y}\) gives the bound, and the change
in the logarithm of the product is
\(O_B(\sum_{\ell\le Y}(\log\ell)/(\ell\log Y))=O_B(1)\).
Summing the geometric series proves \eqref{eq:statprefix}.

\emph{Divisors near the square root.}
The related asymptotic for \(6\)-torsion in quadratic fields
is due to Koymans, Lemke Oliver, Sofos and Thorne
\cite[Theorem 1.1 and \S3.1]{I.3-KLOSTstats}.
For a leading term here one can work with
\eqref{eq:statlevel} at fixed exponents below \(1/2\).
A squarefree \(N\) has \(2^r\) divisors. We claim that
\[
 \lim_{\eta\downarrow0}\limsup_{X\to\infty}
 \frac1{X\log X}\sum_K
 \#\{d\mid N:X^{1/2-\eta}<d<X^{1/2+\eta}\}=0 .
\]
If \(k\) prime factors of \(N\) exceed \(X^{2\eta}\), fix the
part of a divisor supported on the other primes.
Admissible subsets of the \(k\) primes form an antichain,
since adding even one prime multiplies the divisor by more
than the ratio of the endpoints. A random ordering has at most one such initial
segment, and a given subset of size \(j\) occurs with probability
\(1/\binom kj\). Thus there are at most \(\binom{k}{\lfloor k/2\rfloor}\)
subsets. For \(k\ge H\) this gives \(O(2^r/\sqrt H)\)
per field. For \(k<H\) discard the large primes at cost
\(2^H\). By \eqref{eq:statprefix} with \(y=X,X^{2\eta}\)
the two bounds together cost
\(O((H^{-1/2}+2^H\eta)X\log X)\).
Take \(\eta\) to zero and then \(H\) to infinity.

Set \(D=X^b,\ b=1/2-\eta\) for \(0<\eta<1/4\).
The number of pairs \((K,d)\) with \(d\mid N,\ d\le D\) is
\[
 \sum_{d\le D} A_d(X)\sim c_0G X\log D .
\]
Indeed \(\sum_{d\le D}g(d)=G\log D+O(1)\) by convolution with
\(1/n\), as detailed below. Count also the complementary divisors.
Overlap requires \(N\le D^2\), costing \(o(X\log X)\)
for fixed \(\eta\) by \eqref{eq:statprefix} at \(D^2\).
All missed divisors lie in the middle interval.
Letting \(\eta\downarrow0\) now gives
\(\sum_K2^r\sim c_0G X\log X\).

\emph{The two Gaussian laws for ramification.}
Use the moment argument of Lemke Oliver and Thorne
\cite[Theorem 1.1 and \S3]{I.3-LOTstats}.
For \(a=1\) sample a field uniformly. For \(a=2\) first sample
a uniform pair with \(d\le D\) as above, keeping \(b\) fixed.
The two independent-prime models have probabilities
\[
           \nu_a(p)=\frac a{p+a}\quad(p>2).
\]
To see the change, for an odd squarefree \(q\) with at most
\(m\) prime factors sum over the pairs with \(q\mid N\).
Their main term divided by \(c_0 X\) is
\begin{equation}\label{eq:tilt}
 \sum_{d\le D}g(\operatorname{lcm}(d,q))
 = G\nu_2(q)\log D+O_m\big(\nu_2(q)\log(2q)\big),
\end{equation}
extending \(\nu_a\) multiplicatively on odd squarefree integers.
In fact after extracting \(g(q)\) the summand has local
weight \(b_p=1\) at primes of \(q\) and \(b_p=g(p)\)
elsewhere, supported on squarefree integers.
It is the convolution of \(1/n\) with the multiplicative function \(v\) having
local polynomials \((1-Z/p)(1+b_pZ)\).
Outside \(q\) the nonconstant coefficients are \(O(p^{-2})\)
at odd primes. Thus \(\sum_n|v(n)|\ll_m1\), and with a factor \(\log(2n)\)
it is \(O_m(\log(2q))\). Summing the harmonic series gives
\eqref{eq:tilt}, since at \(p\mid q\) the ratio including
the extracted factor is \(2g(p)/(1+g(p))\).
Taking \(q=1\) also proves the formula for \(G\).

Put \(z=X^{\exp(-L^{1/4})}\). For every fixed \(m\), the
first \(m\) moments of the number of odd primes up to \(z\)
dividing \(N\) agree with those of the independent Bernoulli
sum with probabilities \(\nu_a(p)\), up to \(o(L^{-B})\) for
every fixed \(B\). Indeed expand a power into tuples and take
\(q\) to be the product of their distinct primes. The errors in
\eqref{eq:tilt} after normalization and summation are
\(O_m((1+L)^m\log(2z)/\log X)\).
For \eqref{eq:statlevel} choose any exponent strictly between
\(b\) and \(1/2\), since \(Dz^m=X^{b+o(1)}\).
Each error indexed by \(l=\operatorname{lcm}(d,q)\)
occurs at most \(O_m(\tau(l)^2)\) times, where \(\tau\)
counts divisors. This costs \(X^{o(1)}\).
For uniform fields just take \(d=1\) and use \(g(q)=\nu_1(q)\).

By Mertens, for primes up to \(z\) the model mean and variance are both
\(a\log\log z+O(1)=aL+o(\sqrt L)\). After centering and
scaling, the moments are Gaussian in the limit, since every
fixed cumulant of order at least three before scaling is
\(O_m(L)\). The normal law is determined by its moments.
Primes between \(z\) and \(X^{\eta/2}\) contribute
\(O_\eta(1+L^{1/4})\) in expectation by the same single-prime
estimate (use \(DX^{\eta/2}<X^{1/2}\)), and there are at most \(2/\eta\) larger factors.
This proves the limit for \(r\). For any event depending on
the field, twice its short-pair count differs from its full
pair count by at most the overlap and middle errors above. Letting \(\eta\downarrow0\) therefore gives the law
under the full weight \(w_K\).

\emph{From ramification to the Hecke algebra.}
Write \(\rho_K=\dim_{\F_2}\operatorname{Cl}(K)[2]\).
The row bound of Section~\xref{I.1}{sec:selmer} gives
\[
 e(A_K)\le r+2+\rho_K .
\]
Indeed the \(r\) rational level primes supply exactly the
possible simple valuation bits, the everywhere even classes
have dimension \(2+\rho_K\), and dividing by the discriminant
removes one dimension. Adjoining \(T_2\) costs at most one.

Under either sampling rule \(\mathbb E(2^{\rho_K})\ll1\).
Each of the \(2^{\rho_K}-1\) nontrivial class characters
gives a distinct \(S_4\)-quartic of discriminant \(-N\).
Only the field construction in Theorem~\xref{I.1}{th:oct} is used.
At each \(p\mid N\) inertia still maps isomorphically to a
transposition, and the partition argument of the
\hyperref[cor:primetail]{prime tail bound} recovers both
\(K\) and its character. For the unweighted count there are
\(O(X)\) such quartics. Weighted by \(2^{\omega(N)}\) their sum
is \(O(X\log X)\) by \eqref{eq:statprefix} for all \(S_4\)-
and \(A_4\)-quartics with \(n\) the absolute discriminant.
Indeed \cite[Theorem 2.1]{I.3-LOTstats} gives
\(f(p)=1-(1+p^{-1}+2p^{-2}+p^{-3})^{-1}\) and errors
\(O_\epsilon(X^{1-1/240+\epsilon}d^{9/10})\), summable with
a power saving up to \(X^{1/1000}\). This also gives the
unweighted bound at \(d=1\).

Finally project the class quotient of Section~\xref{I.1}{sec:negative}
onto the group ring of \(P/P^2\). There \(c=c^{-1}\),
so the extra variable \(Y-c\) has square zero. By genus theory
the resulting quotient has \(r\) square-zero variables and
no other relations. Hence
\[
       \binom rj\ \le\ h_j(K)\ \le\
       \binom{r+2+\rho_K+j-1}{j}.
\]
The right bound counts all monomials in generators of the
radical. Since \(\rho_K\) is bounded in probability, both ends
differ from \(r^j/j!\) by a quantity bounded in probability
after division by \(L^{j-1}\), for fixed \(j\).
Expansion about \(aL\) gives the claimed joint convergence.
The upper bound at \(j=1\) gives \(2^{h_1-r}\le4\cdot2^{\rho_K}\).
\end{proof}

\paragraph{After dividing out the signs.}
Fix \(H\) generated by all but one of the level primes, and
write \(B_K=A_H\). Let \(s_K\) be the least \(s\) with
\(\m_{B_K}^s=0\). Under either sampling rule we have
\[
  \Pr\big(\log_2\dim B_K>2s_K+t\big)\ll 2^{-t}\qquad(t\ge0).
\]
In particular the normalized lengths are bounded in probability
if and only if these nilpotence indices are.

Indeed let \(v\) be the number of cyclic factors of \(P\) of
order at least four. The chosen signs project in the class
quotient onto generators of \(P[2]\), whose image in \(P/P^2\)
has rank \(r-1-v\). Their shifts thus remove at least that
many tangent directions, giving \(e(B_K)\le 3+\rho_K+v\).
On killing the signs the class quotient still maps onto
the group algebra of \(P/(P[2]P^2)\) with one more
square-zero variable \(Y-c\). This gives \(v+1\) square-zero
variables with nonzero product. Hence \(s_K\ge v+2\) and
\[
  s_K\le\dim B_K\le\binom{s_K-1+e(B_K)}{e(B_K)}
                     \le 2^{2s_K+\rho_K}.
\]
The expectation bound for \(2^{\rho_K}\) proves the tail estimate.

Theorem~\xref{I.1}{th:free} and the Fricke formula
(Theorem~\xref{I.1}{th:frickequot}) give another description,
\[
  \dim B_K=\frac{\dim A_K}{2^{r-1}}
           =2|P^2|+\frac{2\dim((1+W_N)A_K)}{2^{r-1}}
           \ \ge\ \max\{4,2|P^2|+1\}.
\]
Indeed the quotient of length \(2|P|\) in
Section~\xref{I.1}{sec:negative} is a complete intersection
(truncated polynomial variables followed by a monic equation),
whereas \(A_K\) has type at least three. Thus the inequality
with \(2|P^2|\) is strict. Attaining the sign bound forces
\(P\) elementary and \(\m_{B_K}^2=0\), since length four leaves
the entire radical in the socle. The fixed-degree laws do not
control \(s_K\). A limiting distribution for \(\dim B_K\)
remains open here.

\subsection{How often is a Fourier coefficient odd?}\label{sec:fourier}

The depth also has an analytic meaning. In a block of depth \(r\)
one coefficient decides whether a form attains the largest power
of \(\log\log X\). The index of that coefficient can be chosen
from the cubic field. We first give the test, then count the
coefficients of every form in the block.

Keep the hypotheses of Theorem~\xref{I.1}{th:primenormal}. For good
primes \(p\nmid2N\) define two disjoint sets
\[
 \begin{aligned}
 \mathcal U&=\{p:p\text{ is inert in }K\},\\
 \mathcal V&=\{p:p\text{ has type }(1,2)\text{ in }K
       \text{ and }\eta\text{ is nonsquare at the degree-two prime}\}.
 \end{aligned}
\]
Here \(\eta\) is a fundamental unit of norm \(-1\). Write
\(h_K,h_0\) for the class numbers of \(K,k_0=\Q(\sqrt{-N})\),
respectively, and \(R_K=|\log|\eta||\) at the real place. Put
\[
 \begin{aligned}
 B_{\rm sf}&=\frac{1}{\Gamma(1/3)}
  \left(\frac{h_0}{2h_KR_K}\right)^{1/3}
  \prod_{p\in\mathcal U}\frac{1-p^{-2}}{(1-p^{-3})^{1/3}},\\
 B_{\rm all}&=B_{\rm sf}\frac{2N}{N-1}
  \prod_{p\in\mathcal U}(1-p^{-3})^{-1}
  \prod_{\substack{p\nmid 2N\\p\notin\mathcal U}}(1-p^{-2})^{-1}.
 \end{aligned}
\]
All three products converge absolutely. For an \(\F_2\)-valued
cusp form \(f\) in the block, let \(W_{\rm all}(f,X)\) count
positive \(n\le X\) with \(a_n(f)=1\). For \(W_{\rm sf}\)
restrict to squarefree \(n\) coprime to \(2N\).

\Needspace{10\baselineskip}\phantomsection
\begin{corollary*}[The largest Fourier exponent]\label{cor:fourier}
Let \(d\) be a product of any \(r-1\) distinct primes in
\(\mathcal V\). For \(\star={\rm sf},{\rm all}\),
\[
 \lim_{X\to\infty}
 \frac{W_\star(f,X)(\log X)^{2/3}}{X(\log\log X)^{r-1}}
       =\frac{B_\star}{4^{r-1}(r-1)!}\,a_d(f),
\]
reading the bit on the right as an integer. Exactly half the
forms in the block attain this exponent. The
prime-level readings (Corollary~\xref{I.1}{cor:primereadings}) and the
Hilbert symbol at \(5791\) (Corollary~\xref{I.1}{cor:quarticdepth}) give the following tests.
\[
 \begin{array}{c|c|c|r}
 N&r&\text{primes in }\mathcal V&\text{index }d\\\hline
 431&2&13&13\\
 2351&3&13,29&377\\
 5791&4&3,13,17&663\\
 10487&5&5,11,47,83&214555
 \end{array}
\]
\end{corollary*}

The counting input is Bella\"iche--Soundararajan
\cite[Definition 2 and Theorems 6--7]{I.3-BScoeff}. Their Theorem 1
assumes an odd coefficient prime. Their counting theorem is
independent of this restriction. For the level-one precedent in
characteristic two see Bella\"iche--Nicolas \cite[Theorem 3]{I.3-BNcoeff},
where the Hecke nilpotence index enters a different asymptotic.
Here a positive density of good primes acts by units. The main
issue is to identify the ideal generated by the other primes.

\begin{proof}
\emph{The two prime sets and their ideal.}
Trace one means a three-cycle. Thus the unit primes are
\(\mathcal U\), of density \(1/3\). The
\hyperref[cor:inertideal]{inert trace calculation} gives
\(\mathcal V\) density \((1/2)(1/2)=1/4\). It is Frobenian
outside \(2N\) by the same unit extension.
Choose \(y=T_p\) at any prime in \(\mathcal V\).
In the notation of that proof \(I=yC=\mathfrak b\), and
\[
  C/I=k[u]/u^2,\qquad
  T_p\bmod I=[p\in\mathcal U](1+u\xi(p)).
\]
Indeed \(\Phi(u)=\epsilon\) by the ramified row at \(N\).
Thus \(I\) is generated also by all good nonunit primes
together. Among them exactly \(\mathcal V\) generates it
individually, since a completely split prime has zero linear
term by Section~\xref{I.1}{sec:selmer}. We may use \(x=y\) in
Theorem~\xref{I.1}{th:primenormal}.
In particular
\[
 T_d=y^{r-1}\ne0
\]
since \(uy^{r-1}=y^r=0\). By coefficient duality
\(L_f(t)=a_1(tf)\) identifies the block of forms with \(A^\vee\)
and \(a_n(f)=L_f(T_n)\). This proves the assertion about half
the forms. Choosing the first \(r-1\) primes of \(\mathcal V\)
gives the table (\texttt{check\_fourier\_support.py}).

\emph{Which indices contribute?}
Write \(j(n)\) for the number of good primes outside \(\mathcal U\)
occurring to exponent exactly one in \(n\). Multiplicativity puts
\(T_n\) in \(I^{j(n)}A\). Thus \(j(n)>r-1\) gives zero.
For \(j(n)=r-1\) the answer is \(T_d\) precisely if
all these primes are in \(\mathcal V\) and all remaining
prime-power operators are units. Otherwise it is zero, since
\(\m_A T_d=0\). At \(2,N\) every power gives a unit. At good
primes the recurrence \(T_{p^{e+1}}=T_pT_{p^e}+T_{p^{e-1}}\)
starts at \(1,T_p\). Reducing it to the residue field gives
\[
 T_{p^e}\text{ a unit}\quad\Longleftrightarrow\quad
 \begin{cases}
 e\equiv0,1\bmod3&p\in\mathcal U,\\
 e\equiv0\bmod2&p\notin\mathcal U .
 \end{cases}
\]

\emph{Counting.}
In \cite[Theorem 7]{I.3-BScoeff} take the squarefree unit part from
\(\mathcal U\) and the other squarefree part from products of
\(j=r-1\) distinct primes in \(\mathcal V\). The latter set has
multifrobenian density \(4^{-j}/j!\) by their Definition 2.
First take the square-full part to be one. The remaining constant
by their Theorem 6 is
\[
 \frac1{\Gamma(1/3)}\lim_{s\downarrow1}(s-1)^{1/3}
                          \prod_{p\in\mathcal U}(1+p^{-s}).
\]
To evaluate it, compare Euler factors for \(s>1\):
\[
 \frac{\zeta(s)\zeta_{k_0}(s)}{\zeta_K(s)}
   =\prod_{p\in\mathcal U}\frac{1-p^{-3s}}{(1-p^{-s})^3}.
\]
The other local ratios are one, including at the split prime
\(2\) and at \(N\) with two residue degrees one in \(K\).
The analytic class number formula \cite[Theorem 19.12]{I.3-AVS}
gives the residue \(h_0/(2h_KR_K)\). This yields \(B_{\rm sf}\).

For all indices allow the square-full part with the indicated unit
exponents. At \(2,N\) first separate off the product of those
occurring to exponent exactly one, rescaling \(X\) by this fixed
factor in each of four cases. Exponents at least two there can
then occur only at the remaining primes. Theorem 7 weights each
square-full part \(s_0\) by \(1/s_0\), removing the factor
\(1+1/p\) at primes of \(\mathcal U\) dividing \(s_0\).
Thus the unit series at \(p\in\mathcal U\) replaces
\(1+p^{-1}\) by \((1+p^{-1})/(1-p^{-3})\). The other good
primes give \((1-p^{-2})^{-1}\), and \(2,N\) together give
\(2N/(N-1)\). This proves the claimed factor \(B_{\rm all}\).
Finally for each \(j<r-1\) the same theorem with all good
nonunit primes in the second part and arbitrary square-full part
gives \(O(X(\log\log X)^j/(\log X)^{2/3})\). These terms disappear
in the limit.
\end{proof}

\phantomsection\label{par:fourierall}\paragraph{The exponent of every form.}
For \(0\ne f\) put \(h=\max\{j\ge0:L_f(I^j A)\ne0\}\).
Set \(a=L_f(y^h)\), \(b=L_f(uy^h)\). Then
\[
 \lim_{X\to\infty}
 \frac{W_\star(f,X)(\log X)^{2/3}}{X(\log\log X)^h}
 =\frac{B_\star}{4^h h!}
 \begin{cases}
 1/2& b=1,\\
 a& b=0,\ (h>0\ \text{or}\ \star={\rm sf}),\\
 (2a+a')/3& b=0,\ h=0,\ \star={\rm all},
 \end{cases}
 \qquad a'=L_f(T_2).
\]
Indeed, modulo \(I^{h+1}A\), the same \(h\) factors from
\(\mathcal V\) give \(y^h\) times a sign \(1+u\epsilon\).
Any other good nonunit prime power lies in \(I\): modulo \(I\)
the recurrence gives its residual value times
\((1+u\xi(p))^e\), since this sign squares to one.
Modulo \(y\) the remaining good units and \(U_N\) are
signs \(1+u\epsilon\). The extra \(z\) from \(T_2\) is killed
when \(h>0\). As above, fewer than \(h\) good nonunit primes
of exponent one give a lower order term, and more give zero.

If \(b=1\), apply \cite[Theorem 7]{I.3-BScoeff} with the map
\(\xi:\mathcal U\to\F_2\). Both values occur since the only
quadratic subfield of \(\Omega\) is \(k_0\). Partition the
other two parts by their sign bits, and the square-full part
also by the parity of the dyadic exponent. Each nonempty
part selects one of the two equally frequent signs on the
squarefree unit part. Indeed the sign bit of this part is the sum
of \(\xi(p)\) over its primes, and changing it adds \(uy^h\).
If \(b=0\) only the bit \(a\) remains,
except at \(h=0\) where \(T_2^2=1\bmod(I,u)\). The even
and odd dyadic exponents have weights \(2/3,1/3\), giving the
last line. For \(h>0\) the bits \(a,b\) cannot both vanish. At \(h=0\) the full constant is positive since \(1,u,T_2\)
span \(A/I A\). The sole nonzero form with zero squarefree
constant annihilates \(C\) and vanishes on every good index.

Every exponent \(0\le h<r\) occurs by taking the functional dual to \(y^h\) in the monomial basis. The test uses the ideal \(I\). An arbitrary complement \(x\)
in the abstract presentation need not generate it: for even
\(r\), replacing \(y\) by \(y+u\) adds the independent socle
vector \(uy^{r-2}\) to its \((r-1)\)-st power.

\subsection{Which primes detect the multiplication?}\label{sec:primeranks}

How often can a prime take the place of \(7\) in
Theorem~\ref{th:orbit17}? For \(\ell\nmid 2N\) let
\(D_\ell=(T_\ell-\bar a_\ell)^2\), with \(\bar a_\ell\) the
residual trace in the coefficient field. We ask for the rank
\(R_\ell\) of multiplication by \(D_\ell\) from \(J/J^2\) to \(J^2\).
This requires both \(D_\ell J\subset J^2\) and \(D_\ell J^2=0\).
If these conditions fail, write \(R_\ell=\bot\). This last
possibility arises only outside the cyclic case \(P=\langle c\rangle\).

\phantomsection
\begin{corollary*}[The rank-four primes at 354871]\label{cor:rank17}
In the order of Theorem~\ref{th:orbit17}, the first system has
\(R_\ell=0\) for every good odd prime. In the second,
\[
 R_\ell=\begin{cases}
 4 & \bar a_\ell\ne0\ \text{and}\ (\ell/11)=-1,\\
 0 & \text{otherwise}.
 \end{cases}
\]
The rank-four primes have natural density \(4/17\). They constitute
half the primes at each fixed nonzero residual trace that occurs.
The least finite Galois field over \(\Q\) whose Frobenius classes
determine this rank up to finitely many exceptions is
\(\Omega(\sqrt{-11})\), of degree \(68\).
\end{corollary*}

\begin{proof}
First suppose \(P=\langle c\rangle\) in Theorem~\ref{th:oddorder}.
Work over the splitting field. If \(\ell\) is inert then
\(T_\ell\in J\) and \(D_\ell J=0\). Otherwise choose a prime
above \(\ell\) with character value \(a\) and projected class
\(c^e\). Modulo \(J\), the operator is \(ac^e+a^{-1}c^{-e}\).
The coefficient of \(c-1\) is
\[
           b_\ell=(e\bmod2)(a+a^{-1})=(e\bmod2)\bar a_\ell .
\]
It is unchanged by conjugating the prime. Put \(b_\ell=0\) at
inert primes. Since the class image of \(X\) has linear term
\(c-1\), we have \(T_\ell-\bar a_\ell-b_\ell X\in (X^2,J)\).
Squaring and using \(X^4J=J^3=0\) gives the operator identity
\[
             D_\ell|_J=b_\ell^2 X^2|_J .
\]
Thus every good odd prime gives a map between the layers. Its rank is
four exactly when \(\lambda b_\ell\ne0\), by the cyclic
presentation. The class quotient is enough to find the multiplier
\(b_\ell^2\), but the unit calculation is needed for \(X^2|_J\).

For \(n>1\) odd, \(a+a^{-1}\ne0\) exactly when \(a\ne1\).
Over \(k_0\) the character and the parity of \(e\) give the full
product \(\mu_n\times C_2\) by coprimality. Over \(\Q\) conjugation
acts by inversion. Chebotarev gives density
\((n-1)/(4n)\) for \(b_\ell\ne0\), with parity still uniform
after fixing any nonzero trace. At \(354871\), the two factors
\(-11,32261\) of the discriminant are coprime fundamental
discriminants. In their biquadratic compositum each ramified
inertia group has order two and maps onto inertia in \(k_0\).
Thus \(k_0(\sqrt{-11})/k_0\) is unramified and realises the
unique quadratic class quotient. Its bit at split primes is
given by \((-11/\ell)=(\ell/11)\). This proves the test and the
density. The \hyperref[cor:ranklaw]{least-field argument below} applies
with \(B=C_2\), giving degree \(2\cdot17\cdot2=68\).
\end{proof}

For example, \((419+\sqrt{-354871})/2\) has norm \(2^9\cdot7\cdot37\).
The odd primes split and the prime ideals occurring above them
have inverse character values since \(\psi\) kills the dyadic classes.
Thus \(\bar a_7=\bar a_{37}\ne0\) in each system. The opposite
Legendre symbols give \((R_7,R_{37})=(0,0)\) and \((4,0)\), respectively.

\paragraph{A coefficient interpretation.}
Extracting the coefficient of \(c-1\) from the first weight-two
theta copy in Section~\xref{I.1}{sec:negative} gives a cusp form with
prime coefficients \(b_\ell\). The functional descends to \(k\)
by inversion invariance. Compare Charlton, Mauth and Medvedovsky
\cite[(4.2) and Theorem 4.6]{I.3-CMM} on coefficient densities and
Bella\"iche's dihedral basis at level one. Here the support is
the same in both orbits. Yet among all \(952\) class field group
elements, \texttt{check\_354871\_ranks.py} finds \(0\) and \(224\)
maps of rank four in the respective cyclic presentations.

\paragraph{Several class factors.}
We give the general law because a zero map and a square acting
nontrivially on the first layer give different information.
Let \(r_*\) be the rank of \(X^2:J/J^2\to J^2\) in
Theorem~\ref{th:oddorder}. In the group of squares \(P^2\) put
\[
 B=\begin{cases}
 P^2/\langle c^4\rangle & r_*>0,\\
 P^2/\langle c^2\rangle & r_*=0,
 \end{cases}
 \qquad \gamma=\text{image of }c^2\text{ in }B.
\]
Thus \(\gamma\) has order two in the first case and is trivial
in the second. For a split prime write \(a\) for its character
value and \(g\in P\) for its class component. Put \(u=[g^2]\in B\)
and \(v=u\) if \(a\ne1\), \(v=u^2\) if \(a=1\).

\phantomsection
\begin{corollary*}[Squared traces and their least field]\label{cor:ranklaw}
Under Theorem~\ref{th:oddorder}, inert primes give zero. At split primes
\[
 R_\ell=\begin{cases}
 0&v=1,\\
 r_*&v=\gamma\ne1,\\
 \bot&v\notin\langle\gamma\rangle .
 \end{cases}
\]
For \(z\in\langle\gamma\rangle\) the density among all primes
of split primes with \(v=z\) is
\[
        \frac{n-1+\#\{u\in B:u^2=z\}}{2n|B|}.
\]
If \(B\ne1\), let \(E/k_0\) be the class field of the joint
quotient \((\psi,\mathfrak a\mapsto[\mathfrak a]_P^2\bmod B_0)\),
where \(B_0=\ker(P^2\to B)\). Then \(E\) is the least finite
Galois field over \(\Q\) governing \(R_\ell\).
It already determines the entire endomorphism \(D_\ell|_J\).
If \(r_*>0\) the single event \(R_\ell=r_*\) requires this
same field. For \(B=1\) every square acts as zero on \(J\).
\end{corollary*}

\begin{proof}
After scalar extension, use the section of \(C/J^2\to k'[P]\)
from \hyperref[pr:products]{Part IV of the reconstruction proof}.
It exists because \(Y_i^{n_i}=\beta_i^2\in J^2\). The ring
\(C/J^2\) acts on \(J\). Any two sections agree on squares
since their difference takes values in the square-zero ideal
\(J/J^2\). In this action \(c^2-1\) acts as \(X^2\). Indeed
the image of \(X\) is \(c-1\) modulo \((c-1)^2\) in \(k'[\langle c\rangle]\),
so its square is \((c-1)^2\) times a unit congruent to one
modulo \((c-1)^2\). Since \(X^4J=0\), also \((c-1)^4J=0\),
giving equality. The square subgroup therefore acts through \(B\).

For split primes the class trace now gives, on all of \(J\),
\[
 D_\ell=a^2(u-1)+a^{-2}(u^{-1}-1)
 =\begin{cases}
   (u-1)(a^2+a^{-2}u^{-1}) & a\ne1,\\
   u^{-1}(u^2-1)&a=1 .
 \end{cases}
\]
In each case this is \(v-1\) times a unit, by augmentation.
On both layers \(B/\langle\gamma\rangle\) acts through its
inclusion into \(P/\langle c^2\rangle\). Both layers are free
over the latter group algebra, so \(v-1\) kills them precisely
when \(v\in\langle\gamma\rangle\). For \(v=\gamma\ne1\) the
unit preserves the rank of \(X^2\). Inert primes again use \(J^3=0\).

The odd character and the square quotient are independently
surjective and have coprime orders. Thus \(E/\Q\) has rotation
subgroup \(\mu_n\times B\) and a reflection acting by inversion. The displayed endomorphism
is invariant under simultaneous inversion. For \(v=z\) there is
one choice of \(u\) for each \(a\ne1\) and the indicated square
roots for \(a=1\). This proves the density by Chebotarev.

For minimality, when \(r_*>0\) take the set of rotations with
\(v=\gamma\). When \(r_*=0\) and \(B\ne1\) take those with
\(v\ne1\), the event \(R_\ell=\bot\). Both sets are nonempty
in their respective cases, so no reflection preserves them by
translation. At every \(a\ne1\) the fibre is the singleton
\(\{\gamma\}\) or the complement of \(\{1\}\), respectively.
Since \(n\ge3\), a stabilising translation carries at least
one fibre with \(a\ne1\) to a fibre with \(a\ne1\). Its \(B\)-component
is therefore trivial. The fibre at \(1\) differs from those
fibres, as seen by testing \(u=\gamma\) in the first case and
any involution in \(B\) in the second. Thus the translation is
trivial. If a governing field did not contain \(E\), some element of the compositum
Galois group fixing that field would induce a nontrivial translation.
Choose a rotation on which this changes membership. Chebotarev
applied to a lift and its translate gives the same proposed
label and opposite answers infinitely often.
\end{proof}

\subsection{A model for prime depth}\label{par:wordmodel}
The ray count in Section~\xref{I.1}{par:raycounts} gives \(1/2,1/4,1/4\) for the three bins at an
eligible raise. At prime level the field itself varies. To model the
word formula (Corollary~\xref{I.1}{cor:worddepth}), put
\(n_0=e_{12},\ n_1=e_{21},\ n_2=I+n_0+n_1,\ S_i=I+Xn_i\).
Take the closure \(\Gamma\) of even words in the \(S_i\) over
\(\F_2[[X]]\). Write \(c(g)=g_{21}\).
As in the word calculation,
\(Xc(W)=\Tr(Xn_0 W)=\sum a_d X^{d+1}\). The three letter parities,
recoverable modulo \(X^2\) since the \(n_i\) are independent,
are the readings against \(2\) of the conjugate units, with the
residue \(3\bmod4\) first. The sum vanishes since the units multiply to \(-1\). They are \(110\) or \(101\) for \(135\),
\(011\) for \(557\) and \(000\) for \(117\).

\begin{lemma*}[Depth of a random word]\label{lem:wordlaw}
For Haar probability on \(\Gamma\), \(R=1+\operatorname{ord}_X c(g)\)
satisfies \(\Pr(R\ge k)=2^{2-k}\) for \(k\ge2\).
\end{lemma*}
\begin{proof}
Put \(\Gamma_m=\{g\in\Gamma:c(g)\in(X^m)\}\) for \(m\ge1\).
The identities \(c(g^{-1})=c(g)\) and
\(c(gh)=c(g)h_{11}+g_{22}c(h)\) show that \(\Gamma_m\) is a
subgroup. Both diagonal entries reduce to one modulo \(X\).
Thus \([X^m]c\) is additive on \(\Gamma_m\) with kernel
\(\Gamma_{m+1}\). We exhibit every order \(m\). For odd \(m\) construct
\(g_m=I+X^m(I+n_0)+O(X^{m+1})\) and rotate the letters for a nonzero
lower entry. Rotation is conjugation by a constant three-cycle.
Start with \(S_1S_2\) and \((S_0S_1)^2(S_0S_2)^2\) for \(1,3\),
using \((S_iS_j)^2=I+X^2S_iS_j\) for \(i\ne j\).
For \(m\ge3\),
\[
 [g_m,S_1]=I+X^{m+1}I+X^{m+2}(n_1+\lambda I)+O(X^{m+3}).
\]
Indeed multiply \(g_m S_1-S_1 g_m\) by \(g_m^{-1} S_1\).
The leading bracket is \(I\). The next coefficient of \(g_m\) is traceless by determinant
one, so its additive bracket with \(n_1\) is scalar. Multiply by
the cyclic rotation of this commutator to obtain \(g_{m+2}\).
The leading commutator term holds also for \(m=1\).

For order \(2d\) start with \(g_d\) for odd \(d\) and
\([g_{d-1},S_1]\) otherwise. Its degree \(d\) term is upper
triangular and invertible. Cancel the odd bits of \(c\) between
\(d\) and \(2d\) in order by rotations of \(g_j\).
Still \(V=\Tr g=\det(g-I)\) has order \(2d\).
By the matrix trace identity in the proof of Lemma~\xref{I.1}{lem:wordparity},
\(V,U\in\F_2[X^2]\) where \(Xc=V+\Tr(S_0g)=V+(1+X)U\).
The cancelled odd bits give \(U\equiv V\bmod X^{2d+2}\), and the even part of \(c\)
is \(U\). This gives order \(2d\), hence every index is two.
Since \(\Gamma_1=\Gamma\), the event \(R\ge k\) is the subgroup
\(\Gamma_{k-1}\) of index \(2^{k-2}\).
\end{proof}

The first two bits of \(c\) are the sum and product of the last
two parities. Thus \(R\ge4\) selects \(000\). In the
77 matches (\S\xref{I.1}{par:primesample}), \(30\) of \(42\) survivors
stop at three, against half under Haar. Even the two rows at
\(10487,13487\) have the same class groups (trivial cubic,
cyclic quadratic of order \(81\)) and pattern \(117\), yet depths
\(5,4\). We model only the subsequent stopping events.
Counting eligible cubic fields once in order of \(N\), let
\(\pi_s\) denote the limiting pattern frequencies if they exist.
Our heuristic is
\[
 \Pr(r\ge3)=1-\pi_{135},\qquad
 \Pr(r\ge4+a)=\pi_{117}\,2^{-a}\quad(a\ge0).
\]
Only the factor \(2^{-a}\) for \(a>0\) is conjectural given the
frequencies. At \(a=0,1,2,3\) the conditional counts are
\(12,4,2,1\), against \(12,6,3,1.5\). The sample is small.
Equidistribution of these stopping events and unboundedness of
prime depth remain open, as does the tail at fixed base under raising.

\section{Powers of individual Hecke operators}\label{sec:filtered-powers}

At level 4799, \(T_7+T_2+1\) has a nonzero linear term. Its
square vanishes in degree two but survives in degree three. Every
good odd trace misses this square, even if we allow polynomials in
all such traces. One ordinary mark suffices. The primes that work
are specified by two quadratic characters in a cubic field.

The distinction between two questions matters at higher orders.
Does \emph{every} lift of a graded class have a nonzero power? Does
the \emph{particular} lift given by a Hecke operator have one?
At 83591 the primes 3 and 31 give the same linear class but
different fourth powers.

\subsection{The length-twelve test}

Use the hypotheses and coordinates of the
length-twelve comparison~(\xref{I.1}{th:twelve}).
In particular \(K\) has discriminant \(-p\), \(p\equiv7\bmod8\)
prime, complete splitting at two and ordinary 2-class group \(C_2\).
Use the prescribed rows of \(-1,a,\eta\), with \(\eta\) a unit
of norm \(-1\), \((a)=\mathfrak b^2\) in the sense that
\(\mathfrak b\) represents the nonzero class of order two, and
\(\sigma=0,1\) for the respective unit patterns \(117,557\).
Write \(\mathfrak m\) for the radical of the binary block \(A\).
For a prime \(\ell\nmid2p\) put
\[
 D_\ell=T_\ell-\bar a_\ell,\qquad
 t=\alpha-1=T_2-1\quad\text{in }A.
\]
Here \(\bar a_\ell=1\) exactly for inert \(\ell\). The mark equality
uses the ordinary polynomial \(\alpha^2-T_2\alpha+2=0\).

\begin{theorem}[Detecting the cubic square]\label{th:filtered}
No good shift \(D_\ell\) has zero graded square and nonzero actual
square. The shift \(D_\ell+t\) does precisely when

\begin{enumerate}
\item \(\ell\) has type \((1,2)\) in \(K\),
\item the degree-two prime \(\mathfrak l\) has nonzero class modulo
   \(2\operatorname{Cl}(K)\),
\item the nonsquare bit of \(\eta\bmod\mathfrak l\) is \(\sigma\).

\end{enumerate}
Every success gives the same nonzero socle element \(TV^2\).
The natural density is \(1/8\) among primes and \(1/4\) given
type \((1,2)\). The least governing Galois field has degree 96.
For any finite list of such systems at distinct prime levels the
successes are independent in natural density.
\end{theorem}

\subsubsection{Why the ordinary mark is necessary}

In the filtered presentation the degree-one classes satisfy
\(U=u=U_p-1\), \(T=t+\sigma(X+u)\), and \(V,X\) are the
coordinates dual to \(a,\eta\). The relations are
\[
 U^2=UV=UT=XV=XT=0,\quad X^3=V^3,\quad T^2=V^2+TV^2.
\]
The radical has fourth power zero. Thus adding any element of
\(\mathfrak m^2\) to a lift leaves its square unchanged.
The pure mark variation changes no traces. Write
\(D_\ell=iU+bV+cX\bmod\mathfrak m^2\). For \(e=0,1\) the
\emph{exact} identity is
\[
 (D_\ell+et)^2=(c+e\sigma)X^2+(b+e)V^2+eTV^2.                 \tag{F1}
\]
As \(X^2,V^2\) are independent in degree two, the only linear
classes giving the discrepancy are \(T+V\) and \(U+T+V\).
The witness has class \(T+V+\sigma U\). Any radical element of
the algebra generated by good traces and the tame sign has
\(e=0\), including those whose linear term vanishes. In fact the
entire algebra misses \(TV^2\). In the
paired weight-one quotient~(\xref{I.1}{th:pairedforms})
it maps into \(D=\mathbb F_2[v]/v^3\), whereas \(TV^2\)
maps to \(tv^2\) in the free \(D\)-module on \(1,t\). Here
\(V=v\bmod v^2\) on the pair, up to terms of radical degree two,
and \(X,u\) vanish in degree one there.

For clarity, the following are the full tangent distribution and
the corresponding \emph{unadjusted} squares. On a transposition use
\(b,c\) for the two bits in tests 2 and 3. Elsewhere put
\(b=0\) and \(c=i\), with \(i=1\) only for an inert prime
congruent to \(3\bmod4\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
Splitting and bits & Linear class & Actual square & Density\\
\midrule
Split completely & \(0\) & \(0\) & \(1/6\)\\
\((1,2)\), \(00\) & \(0\) & \(0\) & \(1/8\)\\
\((1,2)\), \(01\) & \(X\) & \(X^2\) & \(1/8\)\\
\((1,2)\), \(10\) & \(V\) & \(V^2\) & \(1/8\)\\
\((1,2)\), \(11\) & \(V+X\) & \(V^2+X^2\) & \(1/8\)\\
Inert, \(1\bmod4\) & \(0\) & \(0\) & \(1/6\)\\
Inert, \(3\bmod4\) & \(U+X\) & \(X^2\) & \(1/6\)\\
\bottomrule
\end{tabular}
\end{center}

Indeed the trace row calculation~(\xref{I.1}{ch:3})
identifies the three bits with evaluation on \(-1,a,\eta\).
Conjugation permutes the three nonzero square-zero binary matrices.
Pairing the cocycle with residual Frobenius by trace sums the
coefficients on its moving orbit, hence reads the square class at
the degree-two or degree-three prime. Remove even uniformiser powers
first. At degree two the rational bit vanishes. The extension
\(K(\sqrt a)/K\) is unramified at finite places by the even
valuations and the dyadic \(\varepsilon=000\) row. The real place
splits since the norm is positive. Its class character is nonzero
by the half ideal, so is the unique nonzero ordinary class bit.
In degree three the prime is principal and the residue norm
preserves the nonsquare bit, giving the bit of \(-1\) for
\(\eta\). This proves the rows and the criterion in (F1).

\subsubsection{The field, the count and minimality}

Let \(F\) be the normal closure of \(K\) and put
\[
 M=F(\sqrt{a_i},\sqrt{-\eta_i}:1\le i\le3),\qquad
 W=\{v\in\mathbb F_2^3:\textstyle\sum_i v_i=0\},
\]
where the subscripts denote conjugates. Both norms are squares,
so signs of the roots can be chosen with rational products.
The sign permutations give an embedding
\[
 \operatorname{Gal}(M/\mathbb Q)\ \hookrightarrow\
 (W\oplus W)\rtimes S_3\simeq S_4\times_{S_3}S_4 .
\]
It is onto. Indeed \(F=K(\sqrt{-p})\), and \(-p\) has odd
valuation at the simple prime. Thus restriction to \(F\) preserves
independence of \(a,-\eta\) in square classes. Each orbit spans
a copy of the simple module \(\mathbb F_2^3/\langle111\rangle
\simeq W\), since the three classes sum to zero and the orbit
is nonzero. The two copies cannot coincide. The equivariant
endomorphisms of \(W\) are scalars, as is seen by fixing one
coordinate and its stabiliser. Coincidence would identify the
two classes at that coordinate. Kummer theory now gives degree
16 over \(F\).

Over a fixed transposition the two moving sums equal the two
signs at its fixed coordinate, independently uniform in \(W^2\).
Replacing \(\eta\) by \(-\eta\) does not change the degree-two
bit. Thus exactly \(3\cdot 2\cdot 2=12\) of 96 elements succeed.
The sole quadratic subfield of \(M\) is \(\mathbb Q(\sqrt{-p})\),
since \(W\) has zero coinvariants. Adjoining \(\sqrt{-1}\)
independently gives the two inert rows. Chebotarev gives the table.
Compare \href{https://arxiv.org/pdf/2411.17638\#page=18}{Charlton, Mauth and Medvedovsky, (4.2)}
for prime coefficients and the \hyperref[ch:10]{squared trace ranks}
for a different multiplier. Here one counts a cancellation in
degree two together with survival in degree three.

For any class function on a finite Galois group, the right
translations preserving all its values form a normal subgroup.
Its fixed field is the least Galois field giving the function
on primes, even allowing density-zero exceptions. Indeed pass to
the compositum with a proposed field and apply Chebotarev to
every class. The kernel of restriction to that field must act
by periods. For our indicator a period in \(W^2\) must preserve
the prescribed pair at each of the three possible fixed coordinates,
so is zero. The period subgroup therefore centralises \(W^2\),
by normality and trivial intersection. Faithfulness of the
permutation action leaves only the identity.

Finally the fields \(M\) for distinct levels are jointly linearly
disjoint. Induct on the list. A nontrivial intersection would
give a nontrivial solvable common quotient, hence a common cyclic
quotient of prime order. The abelianisation at the new level is
\(C_2\), and \(-p\) is independent of all the earlier quadratic
classes by valuation at \(p\). This proves the joint assertion
for the indicators. The full row tables retain a shared
\(\mathbb Q(i)\) bit.

\subsubsection{Examples}

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
Level & \(\sigma\) & Least witnessing \(\ell\) & Operator to square\\
\midrule
4799 & 0 & 7 & \(T_7+T_2+1\)\\
5591 & 1 & 19 & \(T_{19}+T_2+1\)\\
6967 & 1 & 3 & \(T_3+T_2+1\)\\
7351 & 1 & 11 & \(T_{11}+T_2+1\)\\
10079 & 1 & 11 & \(T_{11}+T_2+1\)\\
36791 & 1 & 37 & \(T_{37}+T_2+1\)\\
\bottomrule
\end{tabular}
\end{center}

The least prime working simultaneously at the first three levels
is \(4877\). The joint density is \(1/512\).

\subsection{Which higher corrections are intrinsic?}

\begin{proposition}[Successive power tests]\label{th:powers}
Let \(A\) be a commutative local Artin algebra over \(\mathbb F_2\)
with residue field \(\mathbb F_2\). Put \(F_q(y)=y^q\) for
\(q=2^s\), \(s\ge1\). Fix \(d\ge1\). For \(n\ge qd\) let
\(K_n\subseteq\operatorname{gr}_d A\) consist of classes with
some lift \(y\in\mathfrak m^d\) satisfying \(y^q\in\mathfrak m^n\).
There is a canonical injection
\[
 K_n/K_{n+1}\ \longrightarrow\
 \frac{\mathfrak m^n}
 {\mathfrak m^{n+1}+
    \big(F_q(\mathfrak m^{d+1})\cap\mathfrak m^n\big)},
 \qquad [y]\longmapsto[y^q].                                 \tag{F2}
\]
For \(qd<n<q(d+1)\), the target is just
\(\operatorname{gr}_n A\). For a specified operator, even beyond
this range, its power through order \(n\) depends only on the
operator modulo \(\mathfrak m^{\lfloor n/q\rfloor+1}\).
\end{proposition}

Indeed \(F_q\) is additive. Two eligible lifts differ by an
element of \(\mathfrak m^{d+1}\) whose power lies in
\(\mathfrak m^n\). Vanishing in the target means exactly that
such a change kills degree \(n\). This proves (F2), and
\(F_q(\mathfrak m^j)\subseteq\mathfrak m^{qj}\) gives both
precision statements. If the lifts are restricted to a linear
space, use that space intersected with \(\mathfrak m^{d+1}\)
for the allowed changes. Prime traces themselves need not form
a linear space.

For a Hecke trace represented over \(A\), reduce the representation
to the indicated precision. Evaluate the prescribed shift, with
any fixed marks, on each conjugacy class. Count classes \emph{by size}
for which the leading power vanishes and the actual power has
the requested order, then divide by the group order. This gives
the exact natural density by Chebotarev. The period subgroup above
removes superfluous Galois data. This procedure needs the arithmetic
trace to the stated precision. A graded presentation alone does
not supply it.

\subsubsection{Higher orders with the same class character}

\begin{corollary}[Squares in degrees five, seven and nine]\label{th:jumps}
Use the blocks at \(3407\) and \(83591\) of Theorem~\xref{I.2}{th:3407}
with \((h,V)=(5,T_{17}),(9,T_7)\), respectively.
For \(j\ge1,\ 2j+3\le h\), put \(Y_\ell=V^j(t+D_\ell)\).
It has order \(j+1\). Its square has order \(2j+3\) exactly
at primes of type \((1,2)\) with odd class of the degree-two
prime modulo \(2\operatorname{Cl}(K)\). Otherwise the square
has order \(2j+2\). The density of the jump is \(1/4\) and its
least governing field is the single \(S_4\)-extension coming from
the unramified class character.
\end{corollary}

By the multiplication tables in the proof of Theorem~\xref{I.2}{th:3407},
the classes \(V^i,tV^{i-1}\) are independent in degree \(i\)
for \(1\le i\le h\). Indeed the displayed basis, sorted by
total degree, respects the radical filtration since the relations
never lower degree. The row on the unramified class \(a\) gives
the \(V\)-coefficient \(b\) as before. The mixed products
\(XV,uV\) are in \(\mathfrak m^4\), \(u^2=0\) and
\(t^2\equiv(1+t)V^2\bmod\mathfrak m^4\).
Consequently the leading class is \(tV^j+bV^{j+1}\) and
\[
 Y_\ell^2\equiv (1+b)V^{2j+2}+tV^{2j+2}
                        \pmod{\mathfrak m^{2j+4}}.
\]
The term \(V^{2j}X^2\) drops out since it contains \((VX)^2\).
This is the first correction in (F2), unaffected by the lift.
The same sign-permutation proof with just \(a\) gives a group of
order 24 and six successful elements. Its periods are trivial by
testing all three transpositions. Taking \(D_\ell=V\) works at
every allowed \(j\) in each block.

\subsubsection{A higher correction requiring a new Frobenius reading}

\begin{theorem}[A fourth power at 83591]\label{th:fourth}
At 83591 the initial form of \(D_\ell^2\) has square zero
while \(D_\ell^4\ne0\) precisely when \(\ell\) is inert in
\(K\), \(\ell\equiv3\bmod4\) and
\[
               \tau_\ell=\tau_3 ,
\]
where \(\tau\) is the trace of the linear octahedral Artin lift
in the paired weight-one quotient. The least governing Galois
field is the compositum of its linear field and \(\mathbb Q(i)\),
of degree 96. The density is \(1/12\). In particular
\[
 (T_3+1)^4=T_7^8\ne0,\qquad (T_{31}+1)^4=0 .
\]
The two shifts have the same linear class \(u+X\) and square
\(X^2\bmod\mathfrak m^4\). This test uses only good operators.
\end{theorem}

\paragraph{Proof.} Write \(X=T_{37}, V=T_7\). Here
\(\mathfrak m^{10}=0,\ u^2=X^4=0\), since \(X^3=V^9\)
and \(XV\in\mathfrak m^6\). The degree-two basis is
\(uX,X^2,V^2,tV\). In the paired quotient \(V\mapsto v\)
and \(X\mapsto0\) by their transposition rows. Write
\(u\mapsto\kappa v^2\), with \(\kappa\) the bit comparing the
two invariant-line signs at the level prime. Every good trace
lands in \(\mathbb F_2[v]/v^3\). Consequently the \(tV\)
coefficient of \(D_\ell\) in the displayed coordinates is zero
modulo \(\mathfrak m^3\), since \(tv\) is independent of
\(v^2\) in degree two on the pair. If the paired value of the
shift is \(bv+r_\ell v^2\) and its linear class is
\(i_\ell u+bV+cX\), this leaves the \(V^2\)-coefficient
\(r_\ell+i_\ell\kappa\). Raising to the fourth power gives
\[
             D_\ell^4=bV^4+(r_\ell+i_\ell\kappa)V^8.             \tag{F3}
\]
All terms from \(\mathfrak m^3\) die. Both powers of \(V\)
have the indicated exact orders.

For \(b=1\) the fourth power is already visible in degree four.
If the linear class is zero, a nonzero fourth power has order
eight, so \(D_\ell^2\) has order four and its square is visible
in degree eight. For a transposition with \(b=0\) both paired
traces vanish, and \(i_\ell=0\). This leaves only inert primes
\(3\bmod4\) by the same norm calculation as above, now with
norms \(1,-16\). Here \(D_\ell^2\) has order two and
\(i_\ell=1\). The trace pair is \((-1,\tau_\ell)\) with
\(\tau_\ell=\pm1\), hence \(r_\ell=(1+\tau_\ell)/2\bmod2\)
in the joint order with \(v^2=(0,-2)\). Thus the criterion
before calibration is \(r_\ell+\kappa=1\). The matrix calculation
at 3 below fixes the successful sign as \(\tau_3\). The prime
31 gives the other sign.

The projective field has group \(S_4\), and determinant factors
through the projective sign. Thus the scalar kernel has order at
most two. Lifts of distinct nonidentity elements in the normal
four-group have commutator \(-I\). Indeed they commute projectively
but cannot commute linearly, since then they would be simultaneously
diagonal with the same projective involution. This proves that the
linear group has order 48. Its field is unramified at two, so
\(\mathbb Q(i)\) is disjoint. Above each residual three-cycle
the central sign pairs the two traces equally. The density is
therefore \((1/3)(1/2)(1/2)\).

A period must preserve the \(\mathbb Q(i)\) bit and project
trivially to \(S_3\), since the two three-cycles have trivial
right stabiliser as a set. No central minus sign is a period.
Any noncentral element over the four-group would have commutator
\(-I\) with another lift, impossible by normality of the period
subgroup. This proves minimality. In particular the fourth power
detects information lost even on passing to the projective
octahedral field with the congruence bit retained.

\subsection{The multiplication tables}

From the extracted archive run

\begin{verbatim}
python3 replay/check_filtered_squares.py --shared
python3 replay/check_cubic_parity.py
python3 replay/check_cubic_chains.py
\end{verbatim}

The square checker \texttt{check\_filtered\_squares.py}
replays the six field and presentation checks \texttt{check\_minimal\_cubic\_twelve.py}.
PARI/GP certifies the class groups, reads class parity and takes
residue-field squares of the unit. It checks the least witnesses
by enumerating primes through 4877. A separate count enumerates
the abstract sign permutations.

For each of the six levels, the checker starts from relative
Manin symbols over \(\mathbb F_2\). A residual inert trace one
removes the Eisenstein boundary. The primary cuts by the specified
residual values contain the required block and finish with
dimension 24, twice its known length by characteristic-zero
multiplicity one. Twelve independent products then certify faithful
reduction. The code checks the spans of successive radical powers,
the linear rows and both versions of (F1) at every odd prime through
37, also at 4877 on the first three levels with the flag above.
The surviving square has multiplication rank one on the algebra
and matrix rank four on the homology cut in these tests.

For the two longer blocks the last two scripts verify the cubic
inputs and the multiplication tables. The square checker verifies
the named jumps, inertness of 3 and 31 at 83591, their matching
initial data and the two fourth powers on the 48-dimensional cut.
The fourth-power sign at 3 and the longer tables use modular
symbols. The six length-twelve criteria follow from the arithmetic
comparison without that input. These are internal checks with
Python 3.12.3 and PARI/GP 2.15.4. The densities use the field
arguments, independently of any finite sample.

\subsection{What precision recovers a product?}\label{sec:witt}
Above \(67\) a mixed Hecke product survives modulo two.
Adding it to a marked operator nevertheless preserves the regular
characteristic polynomial of \emph{every polynomial} in the marks
modulo eight. Modulo sixteen we can even recover its cubic correction.
The distinction comes from the precision of regular determinants.
Each geometric eigenpacket is counted once.

Let \(O=W(k)\) for a finite field \(k\) of characteristic \(p\).
Let \(T\) be a commutative finite free \(O\)-algebra of rank \(d>0\)
with \'etale generic fibre. Use the big Witt convention
\[
 F_x(Z)=\det(1-Zm_x),\qquad -ZF'_x/F_x=\sum_{n\ge1}\operatorname{Tr}(x^n)Z^n
\]
for the regular action \(m_x\). Write \(\langle a\rangle=1-aZ\).
Witt addition multiplies series and the Witt product satisfies
\(\langle a\rangle\star\langle b\rangle=\langle ab\rangle\).
Thus over a splitting field
\[
 F_x\star F_y=\prod_{i,j}\langle x_i y_j\rangle,\qquad
 F_{xy}=\prod_i\langle x_i y_i\rangle .
\]
The former is a tensor product. Even taking \(y=1\) gives \(F_x^d\).
The latter requires the same eigenpacket on both sides. A Hecke
Euler factor for a two-dimensional Galois representation is yet
another determinant.

The power traces, called ghosts, determine
series over \(O\) by logarithmic differentiation in characteristic
zero. Over \(O/p^h\), the series \((1-Z)^{p^h}\) has every ghost zero
and still reduces to \(1-Z^{p^h}\) modulo \(p\). This is one way
the integral coefficients can retain an extra digit.

Fix a surjection \(O[X_i]\to T\) marking algebra generators, including
the local operators if we want the full order. At precision \(h\ge1\)
the input is \(F_{f(X)}\bmod p^h\) for each common polynomial expression
\(f\). The ghost version gives every power trace at the same precision.
Neither provides a labelling by individual characteristic-zero points.
Matched integral eigenvalues at unlimited precision would give the
order directly by taking the subalgebra they generate.

\subsubsection{Keeping the \(p\)-typical part}
Write \(H_x=P_p\star F_x\) for the projection defined by the
reciprocal Artin--Hasse exponential
\[
 P_p(Z)=\exp\left(-\sum_{r\ge0} Z^{p^r}/p^r\right)
       =\prod_{p\nmid j}(1-Z^j)^{\mu(j)/j}.
\]
Integrality follows from the binomial expansion with \(p\)-adic
integer exponents. This is the \(p\)-typical idempotent in the
\href{https://math.uchicago.edu/~drinfeld/Seminar-2019/Witt_vectors/Hesselholt\%20on\%20Witt\%20vectors.pdf}{Witt decomposition of Hesselholt, Proposition 10}.
We use the convention above for signs.

\begin{proposition}[Powers recover the marked system]\label{prop:witt-projection}
At any precision \(h\) the entire marked determinant system is
equivalent to keeping, for each test \(x\), just
\([Z^{p^r}]H_x\bmod p^h\) for \(p^r\le d\). In fact
\[
 F_x(Z)=\prod_{\substack{1\le j\le d\\p\nmid j}}
                  H_{x^j}(Z^j)^{1/j}\pmod{Z^{d+1}} .
 \tag{W0}
\]
A single projected series without access to the powers can lose
information even over \(O\).
\end{proposition}
\begin{proof}
The ghosts of \(H_x\) are the power traces on powers of \(p\)
and zero elsewhere. In degree \(n=jp^r\), \(p\nmid j\), exactly
the \(j\)-factor on the right contributes to the ghost, giving
\(\operatorname{Tr}((x^j)^{p^r})\). Prove the identity integrally
by ghost injectivity and then reduce. The roots used here have
degrees prime to \(p\), so reduction is well defined.

To reconstruct the intervening coefficients of \(H_x\), factor it
as \(\prod_{r\ge0}P_p(a_r Z^{p^r})\). After removing the earlier
factors the logarithm is still supported on powers of \(p\).
Thus the next possible nonconstant coefficient occurs in degree
\(p^r\), and its negative is \(a_r\), since \(P_p(Z)=1-Z+\cdots\).
This induction uses integral operations on the indicated coefficients
and works after reduction. Conversely the Witt product defining
\(H_x\) is integral and respects truncation. For the loss on one
test take a generator \(g\) in \(O[C_\ell]\), \(\ell>1\) prime
to \(p\). Then \(F_g=1-Z^\ell\) but \(H_g=H_0=1\). The extra test
\(g^\ell=1\) separates the two.
\end{proof}

Thus there are two distinct reductions. Projecting each marked
test loses nothing when powers are available. Reducing the projected
\emph{ghosts} at the same precision can lose information even then.

\subsubsection{The ideal of invisible relations}
Write \(T^\#\) for the lattice dual under the regular trace and put
\[
 G_h=T\cap p^hT^\#,\qquad
 I_h=\{x\in T:F_{xy}=1\bmod p^h\ \text{for all }y\in T\}.
\]
Take \(G_i=T\) for \(i\le0\). Let \(c(T)\) be the largest elementary
divisor exponent of the trace matrix, equivalently the smallest
\(c\ge0\) with \(p^c T^\#\subset T\).

\begin{theorem}[Precision of regular determinants]\label{th:witt-precision}
The relations undetectable by replacing \(z\) by \(z+xy\) for every
\(y,z\in T\) form exactly \(I_h\) for Witt determinants and \(G_h\)
for ghosts. Both are ideals. With
\(L_r=\operatorname{span}_O\{y^{p^r}:y\in T\}\),
\[
 I_h=\{x:\operatorname{Tr}(x^{p^r}L_r)\subset p^{h+r}O
                  \text{ for }0\le r,\ p^r\le d\}.
 \tag{W1}
\]
The same criterion holds with all \(r\). Moreover
\[
 p^hT\subset I_h\subset G_h,\qquad I_1=\sqrt{pT},\qquad
 I_h\cap pT=G_h\cap pT=pG_{h-1}.
 \tag{W2}
\]
The input recovers the marked quotient \(T/I_h\), respectively
\(T/G_h\). Precision \(m+c(T)\) recovers \(T/p^mT\) by reducing that
quotient modulo \(p^m\). It is the least precision with invisible
ideal contained in \(p^mT\) for ghosts for all \(m\ge1\), and for
determinants for all \(m\ge2\).
\end{theorem}
\begin{proof}
The first ghost tests the trace against every \(y\). Conversely
each change of a power is in \(xT\). For determinants factor
\[
 \frac{F_{z+xy}}{F_z}
   =\det m_{1-Zxy/(1-Zz)}.
\]
Every series in \(1+ZxT[[Z]]\) factors into
\(\prod_{j\ge1}(1-a_jZ^j)\) with \(a_j\in xT\), by successively
cancelling the lowest term. Each factor has norm one modulo \(p^h\)
if \(x\in I_h\). Taking \(z=0\) proves the converse. Invariance
under successive translations proves additivity, and multiplication
is absorbed in \(y\). The argument even works after scalar extension.
First make the coordinates of \(y,z\) indeterminates. At each positive
\(Z\)-degree cancel each monomial separately with coefficient in \(xT\),
then specialise. This identifies the ideal modulo \(p^hT\) with the
kernel in \href{https://arxiv.org/pdf/0809.0415\#page=17}{Chenevier, Lemma 1.19}.
On the marked polynomial source the translation tests give its
inverse image, hence exactly the asserted quotient. The determinant
law itself also descends. Equality of ideals alone need not specify
this law.

For any \(w\), the coefficient of \(Z^n\) in \(-\log F_w\) is
\(\operatorname{Tr}(w^n)/n\). Congruence of \(F_w\) to one through
degree \(d\) is equivalent to divisibility of these log coefficients
by \(p^h\) through degree \(d\). Indeed
\(hj-v_p(j),hj-v_p(j!)\ge h\) for \(j\ge1\), so both log and exp
respect this coefficient condition. The polynomial has degree at most
\(d\), hence the condition then holds in every degree. This is the
zero comparison in \href{https://arxiv.org/pdf/2207.07108\#page=8}{Anni, Ghitza and Medvedovsky, Theorem 8}.
For \(n=p^r u\) with \(p\nmid u\) replace \(y\) by \(x^{u-1}y^u\)
in the \(p^r\) test. This proves (W1). The test is finite even by
enumerating \(y\) modulo \(p^{h+r}\).

Cayley--Hamilton over \(k\) gives the radical assertion, since \(m_x\)
is nilpotent precisely when \(x\bmod pT\) is. If \(x\in pT\cap G_h\)
then \((xy)^n\in p^{n-1}xT\), so the deeper trace tests hold as
\(n-1\ge v_p(n)\). This proves (W2). In Smith coordinates with
exponents \(c_i\), \(G_h\) has component ideals
\(p^{\max(0,h-c_i)}O\). This gives sufficiency. At precision
\(m+c(T)-1\), a primitive vector in a largest-exponent direction
times \(p^{m-1}\) is still invisible for ghosts. For \(m\ge2\)
it belongs to \(I_h\) by (W2). This proves sharpness, with the
precision-zero endpoint understood as no data.

\end{proof}

For \(m=1\) take \(T=\mathbb Z_2[\pi]\),
\(\pi^2=2\). The trace matrix is \(\operatorname{diag}(2,4)\).
Modulo four the ghost kernel still contains \(\pi\), whereas
\(I_2=2T\). Indeed for \(x=a+b\pi\) the trace forces \(a\) even
and the norm \(a^2-2b^2\) then forces \(b\) even. The determinant
saves one digit. This example concerns an abstract order.

At a prime where the trace pairing is perfect there is no precision
loss. In a split order of finite index in \(O^d\) the sum of the
\(c_i\) is twice the valuation of that index. The \emph{largest} \(c_i\)
controls uniform recovery. In a ramified algebra the maximal order
itself can already have a nontrivial different.

\subsubsection{Independent scalar twists}

\begin{theorem}[Precision after elementary abelian twists]\label{th:witt-twists}
Let \(A=B[G]\) with \(B\) an order as above and \(G=C_p^t,\ t\ge1\).
Write \(\epsilon:A\to B\) for augmentation. Then
\[
 G_h(A)=G_{h-t}(B)[G],\qquad
 I_h(A)=
 \begin{cases}
 \epsilon^{-1}(I_1(B)),&1\le h\le t,\\
 I_{h-t}(B)\cdot1\ \oplus\
 \displaystyle\bigoplus_{g\ne1}G_{h-t}(B)(g-1),&h>t.
 \end{cases}
 \tag{W3}
\]
For \emph{every} \(m\ge1\) the least precision with invisible ideal
contained in \(p^m A\) is \(m+t+c(B)\) for either test.
\end{theorem}
\begin{proof}
The regular trace of \(w\) is \(p^t\) times the trace in \(B\) of
the identity coefficient of \(w\). Multiplying by \(b g^{-1}\)
tests each coefficient and proves the ghost formula. In the group
ring over the integral polynomial ring on the coefficients of \(w\),
\[
 w^{p^r}-(\epsilon w)^{p^r}\in p^r A
\]
after evaluation. Indeed the assertion modulo \(p\) for \(r=1\)
uses \(g^p=1\), and raising to \(p\) gains one digit. After division
by \(p^r\) the universal difference still has no constant term in
the coefficient variables. For \(x\in G_h(A)\), all coefficients of
\(w=xy\) belong to the ideal \(G_{h-t}(B)\). It follows that
\[
 \operatorname{Tr}_A(w^{p^r})\equiv
 p^t\operatorname{Tr}_B((\epsilon w)^{p^r})\pmod{p^{h+r}}.
\]
Use (W1) with all \(r\). For \(h>t\), the additional condition is
precisely \(\epsilon x\in I_{h-t}(B)\), since \(\epsilon y\)
is arbitrary. For \(h\le t\), membership in \(I_1(A)\) requires
\(\epsilon x\in I_1(B)\) by nilpotence of the augmentation ideal
modulo \(p\). This already suffices by the displayed congruence.
Finally \(c(A)=t+c(B)\). At any smaller precision choose
\(b\in G_{h-t}(B)\setminus p^mB\) and \(g\ne1\). The element
\(b(g-1)\) lies in \(I_h(A)\setminus p^mA\).
\end{proof}

The Witt gain in (W3) is confined to the augmentation. In particular
a better trace test on the old algebra need not improve the precision
for a single new sign.

\begin{corollary}[A cubic coefficient above 67]\label{cor:witt-square}
Apply Theorem~\xref{I.2}{th:transport}
to a full weight-two trivial-character block at odd prime level \(N\)
with absolutely irreducible residual representation. At new unramified
primes \(q\equiv3\bmod4\) of nonzero residual trace take level
\(N\prod q^2\) and residual \(U_q=0\). The full order has (W3) with
\(p=2\), \(t\) the number of added primes and \(B\) the old block.
For the system of Corollary~\xref{I.2}{cor:change67} the minimum precision for the special fibre is \(t+2\) digits.
This loss grows without bound with the residual representation fixed.
\end{corollary}
\begin{proof}
The order in the cited theorem is exactly \(B[C_2^t]\) via
\(g_q=1+v_q\). For the square of Corollary~\xref{I.2}{cor:square67}
take \(O=W(\mathbb F_4)\). The old rank-two order has opposite
\(g_0=U_{67}^0\) signs with \(g_0-1\ne0\bmod 2B\).
Thus \(1,g_0\) are a basis by reduction and Nakayama, so
\(B=O[C_2]\) and \(c(B)=1\). The residual \(A_5\) field is disjoint
from \(\mathbb Q(i)\) by simplicity. Chebotarev gives arbitrarily
many primes with order-three image and \(q\equiv3\bmod4\).
The trace is then one in characteristic two. This uses the Hecke
order statement. The Galois point comparison in the example concerns
the characteristic-zero point quotient.

Specifically take \(7,23\), so the upper level is \(1736707\).
Write \(u=g_0-1,\ v=g_7-1,\ w=g_{23}-1\), using the \emph{diagonal old}
\(U_{67}^0\). The full order \(A=O[C_2^3]\) has
\[
 I_1=I_2=I_3=\mathfrak m_A,\qquad
 G_1=G_2=G_3=A,\qquad I_4=G_4=2A.
\]
Let \(\Delta T_5=T_5^{7,23}-T_5^7-T_5^{23}+T_5^\emptyset\)
after transport to the common order. The square calculation gives
\[
 a=T_5^\emptyset=(1+2r,-3),\quad r^2=r+1,\quad
 \Delta T_5=avw\equiv vw+\alpha uvw\bmod 2A,\quad \alpha=\bar r .
\]
In the regular determinant only the two lines with both new signs
negative contribute. Hence modulo sixteen
\[
 F_{\Delta T_5}=(1-4(1+2r)Z)(1+12Z)\equiv1-8(r-1)Z,\qquad
 F_{vw}=(1-4Z)^2\equiv1-8Z.
\]
The difference of linear coefficients divided by eight reduces to
\(\alpha\). Equivalently \(\operatorname{Tr}_A(g_0\Delta T_5)/8\)
reduces to \(\alpha\), since it extracts the \(g_0\)-coefficient.
The division must precede reduction. This is a regular trace over
eight lines, distinct from the alternating sum over four branches.

\end{proof}

The finite checks in \texttt{check\_hecke\_witt.py} reconstruct the
projected powers in 36 cases and evaluate the eight signs in this
example. The level inputs come from \texttt{check\_sign\_freeness.py}.

\appendix
\section{The field certificate for level 354871}\label{app:certificate}

Use the quadratic generator and order-17 quotient of
Theorem~\ref{th:orbit17}. We verify the field, its class-number
parity and the common indexing used for the unit.
The finite computations are in \texttt{check\_order17\_orbits.py}.

For reproducibility the checker starts from a monic polynomial
\(p\) of degree 17. Its coefficients below the leading one, in
descending order, are
\[
\begin{gathered}
 -1,186,-40,13034,36958,465852,3605872,8543837,\\
 146715163,179092578,1032121936,4481239360,5101669232,\\
 605137056,55397211776,-29138402304,62786469888 .
\end{gathered}
\]
It is irreducible, with field discriminant \(N^8\) and
signature \((1,8)\). Over \(K=\Q[y]/p(y)\) take the quadratic
factor \(f(x,y)\) of \(p(x)\) specified in the checker.
It excludes \(y\) and divides \(f(y,x)\) in \(K[x]\).
This defines an invariant undirected graph of degree two on
the roots. Its cycles all have the same size by transitivity,
so it is a 17-gon. The faithful Galois action is transitive
and contains a reflection by complex conjugation. It is
therefore the full dihedral group of order 34. Both ramified
primes are tame and inertia has order two by the discriminant
exponents. Thus the quadratic subfield is \(k_0\) and the
cyclic extension above it is unramified, necessarily the
one just specified.

\emph{Ordering the places.}
At \(7\) the polynomial is inert and the checker verifies
\(f(y^{49},y)=0\) in the residue field. Thus the square of
Frobenius moves one edge. At two, follow the same adjacency
relation around the seventeen roots, beginning with the first
root in the checker. At \(32261\) reflection folds the polygon
to a path. Begin at the unique unramified vertex and number
the pairs by distance from it. Reversing the cycle exchanges
\(z\) with \(z^{-1}\) and preserves these distances. The four
inert tests use the same path convention.

\emph{Certifying odd class number.}
We give details since a list of candidate units alone would
not suffice. The checker verifies integrality and absolute norm
one for eight units. Together with \(-1\) their dyadic bits
modulo four have rank nine. Thus they generate a subgroup
of odd index \(e\) in the units. Let \(R_*\) be its regulator,
using \(2\log|\sigma(u)|\) at the eight complex places.
We prove \(h_K R_K=R_*=e R_K\).

Take the reduced forms \([a_j,b_j,c_j]\) representing powers
\(0\le j<476\) of \([35,-13,2536]\), checked to be distinct.
Put \(z_j=(-b_j+i\sqrt N)/(2a_j)\) and
\(F_j=\log(\sqrt{\Im z_j}\,|\eta(z_j)|^2)\), with Dedekind's
eta function. Then
\[
 h_K R_K=\prod_{\ell=1}^8
 \left|\sum_{j=0}^{475}F_j\cos(2\pi\ell j/17)\right| .
\]
Indeed the permutation representation gives
\(\zeta_K(s)/\zeta(s)=\prod_{\ell=1}^8 L_{k_0}(s,\psi^\ell)\)
by pairing inverse characters. At a ramified prime the
reflection fixes one vertex and pairs the others, and the
ramified ideal has trivial character. The partial zeta function
of a class is half the Epstein sum for its form, up to inversion
of the class. By the first limit formula
\cite[(15)--(19)]{I.3-DIT} its constant term at one, up to a
common summand, is \(-2\pi F_j/\sqrt N\). In fact the form
is \(\sqrt N/(2\Im z_j)\) times the squared lattice norm.
The common term cancels, and inverse classes have equal sums.
The analytic class number formula \cite[Theorem 19.12]{I.3-AVS}
now gives the display since \(K\) has only two roots of unity.

Arb interval evaluation of the determinant and product at
3072 and 1024 bits respectively gives
\(\left|R_*-h_KR_K\right|<10^{-150}\).
For a simple separation bound put \(M=10^{17}\) and
\(\delta=1/(8M)\). If a nontorsion unit has all eight log
coordinates smaller than \(\delta\) in absolute value, the
omitted real log is smaller than \(8\delta\). Its powers
from zero through \(M\) then have all seventeen real coordinates
in \([-3,3]\), separating real and imaginary parts. Divide
each interval into ten equal bins. Two powers lie in the same
box, so their nonzero integral difference has absolute value
less than one at every place at infinity, impossible by norm.
An open cube of side \(\delta\) therefore embeds in the log
torus. Hence \(R_K\ge\delta^8>10^{-144}\), proving the equality
of the integer multiples. In particular \(h_K\) is odd.

\section{The pencil and the derived operation at 17831}\label{app:pencil}
\small
\subsection{An independent replay at 17831}\label{sec:pencil}

The following check starts with modular symbols. It uses neither the
length in Theorem~\ref{th:oddorder} nor its unit calculation to
isolate the summand. Corollary~\ref{cor:derivedpencil} compares the operation
on forms with the boundary in Theorem~\ref{th:markedD4}.

\begin{proposition}[The pencil at 17831]\label{prop:pencil}
On sign-plus symbols for the order-seven orbit at 17831 let \(t=\bar T_{17}\),
\(Y=T_{17}/t+1,\ B=U_{1621}+1+Y^2,\ B'=U_{11}+1+Y^2\).
The full length over \(k=\F_8\) is 16. The operators
\(a=Y^5,\ b_0=Y^3B\) both have rank two. The pencil
\(a+c b_0\) has rank two for \(c\in k\) except for rank one
at \(c=t^4\). In the Hecke algebra itself
\[
                      Y^3 B=t^6 YBB'+t^5Y^5 .
\]
\end{proposition}

\begin{proof}
Use the order-seven system specified by the field data at \(17831\) in Section~\ref{sec:examples}.
The ideal classes at \(3,17\) have nonzero exponents modulo 7,
so both residual traces satisfy \(Q(T)=T^3+T^2+1=0\).
On the binary reduction of integral sign-plus symbols
\texttt{check\_17831\_symbols.py} uses only \(T_3,T_{17}\)
and \(W_{1621}\) for the pencil. It
checks saturation by evaluation on the path generators.
The ambient rank is 1624 and the evaluations have full column
rank modulo 2. The kernel of \(Q(T_3)^3\) has dimension 48
and is unchanged at the next power. Call it \(V\).
The target residual orbit occurs here by weight-one doubling
and newness as in Section~\xref{I.1}{sec:local}. We have yet to exclude companions.

On \(V\), \(t=T_{17}^{64}\) satisfies \(Q(t)=0\), so gives
a coefficient field. With \(U=W_{1621}+1\) the computation gives
\(Y^6=U^2=0\). For now use \(B=U+Y^2\).
The binary ranks of \([Y\ U]\) and its vertically stacked
counterpart are both 42. The ranks of \(a,b_0\) and of
\(a+t^ib_0\), \(1\le i\le7\), are
\[
                         6,\ 6,\quad 6,6,6,3,6,6,6 .
\]
Both products are killed by \(Y,U\).

Over \(k\) the top and socle for the commuting nilpotents
\(Y,U\) therefore both have dimension two. In any nontrivial
direct sum there would be two summands, each with a line at
the top and a line in the socle. The products factor through
these lines and each has full rank from top to socle. Thus
each summand contributes one nonzero exceptional ratio.
Coincident ratios give rank zero, distinct ones give rank one
twice. Both contradict the pencil. The target idempotent
commutes with these operators by newness at both level primes
on its summand and preservation of the primitive spaces by
the involution. Hence it exhausts \(V\), and \(U=U_{1621}+1\)
there. Integral idempotents, characteristic-zero multiplicity
one and division by the residue degree give \(48/3=16\).
The pencil already proves independence in the algebra.

To infer an equality we also check faithfulness. Adjoin
\(U_{11},T_2\) on the same subspace. The matrix algebra
generated by \(Y,B,B'\) over \(k\) has dimension 12, rising
to 16 on adjoining \(T_2\). The latter equals the full length.
The checker verifies the stated equality of matrices, hence
of operators in the reduced order.
\end{proof}

In particular, no member of the pencil has rank zero. Since
\(Y^3B\) itself has rank two, this proves the independence
predicted in Corollary~\ref{cor:dihedral}.

A polynomial relation can vanish on a quotient and still
act nontrivially on an extension. We compute this action in
two settings. Scalar descent forces one boundary to vanish.
The products at \(17831\) give a nonzero operation, which
we first describe on forms. We then realise it between
successive cohomological degrees and determine which part of
the operation survives on removing the central involution.

\subsection{The scalar twist and its boundary}

Return to the hypotheses of Corollary~\ref{th:position}.
The scalar twist exists as a refined deformation before one
knows that its traces descend. The unramified dyadic matrix
of the projected induction is scalar, with eigenvalues
\(c=c^{-1}\) in the class algebra after extension. Call
the scalar \(v_0\in L\). Take the refinement \(v_0\). The
trace equation holds and both ordered factors are multiples
of \(\delta\). For flatness use the model of Section~\xref{I.2}{sec:icosa}
for the unit \(-1\), one copy per binary basis vector of
\(L^2\), and descend over the unramified quadratic extension
by multiplication by \(v_0\). Binary matrices act on products
of a group killed by 2. At the level primes the twist is
unramified. The relative cocycle is \(\xi I\) on every
subgroup, killed by the projection of Section~\ref{sec:norm}.

The obstruction with prescribed good traces is another
instance of the boundary in Theorem~\ref{th:markedD4}.
Let \(\mathcal P\to C\) be the polynomial presentation on
good odd traces with kernel \(\mathcal I\). Make
\(0\to\delta L\to E\to L\to0\) a sequence of
\(\mathcal P\)-modules by the prescribed twist, without
assuming descent. Then
\[
 \operatorname{Tor}_1^{\mathcal P}(C,L)
  =(\mathcal I/\mathcal I^2)\otimes_C L
   \longrightarrow \delta L,\qquad
             [a]\otimes v\longmapsto \Phi(a)\tilde v .
\]
This follows by the same lift of a relation. On the
automorphic side its reading at \(v=1\) against each
\(\lambda\) vanishes exactly when the corresponding good
coefficients occur in weight two, by the coefficient pairing.
The Fricke argument gives the stronger assertion for every
odd index. The boundary vanishes here, whereas the kernel
extension of Section~\ref{sec:marked} has nonzero boundary. These are
calculations on modules over a polynomial presentation.
We make no comparison of this scalar twist with a derived
deformation ring.

\subsection{The operation on forms at 17831}\label{sec:forms17831}

Use \(Y,B,B',t\) of Proposition~\ref{prop:pencil} over
\(k=\F_8\).

\paragraph{Constructing the operation on forms.}
Take the reduced weight-two cusp block, quotient first by
forms supported on even indices, then by the odd expansions
of the class forms of Section~\xref{I.1}{sec:negative} with the order-seven character.
Call the result \(W_0\). On these expansions take the common
kernel \(W_1\) of \(B,B'\). For \(W=W_0,W_1,W_0/W_1\) use the
two-term complex \([W\to W]\) in degrees zero and one with
differential \(d=Y^2\). It is defined by
the usual Hecke correspondence. Indeed its coefficient at an
odd \(n\) on a form with coefficients \(a_n\) is
\[
 a_n+t^{-2}\bigl(a_{17^2 n}+a_n+
       {\bf1}_{17\mid n}a_n+{\bf1}_{17^2\mid n}a_{n/17^2}\bigr).
\]
Thus all the inputs are automorphic. These operators preserve
the subspaces by the coefficient formulas and the class action.

We claim that the differential vanishes on \(W_1\) and
on \(W_0/W_1\). The degree-zero
to degree-one connecting map for their short exact sequence
of complexes is
\[
                    W_0/W_1\longrightarrow W_1,\qquad
                   [f]\longmapsto df .
\]
It has rank four over \(k\). To check this independently of
the field prediction, the coefficient pairing identifies
the first quotient with \(C^\vee\). The odd Hecke operators
lie in \(C\) and span it by the recursions. Its dimension
is at most twelve by the four independent even class forms
and is attained by the matrices above. Removing the odd class
forms gives \(W_0=J^\vee\). In that algebra \(B,B'\) vanish
on the class quotient and generate an ideal of dimension eight
by the matrix calculation, hence generate \(J\). The square
of this ideal, its image under \(d\), and their sum all have
dimension four. Thus \(dJ=J^2\). To see directly that \(dJ^2=0\),
use the matrix check of \(d^2J=0\).
Consequently \(W_1=(J/J^2)^\vee\), and the connecting map
is the transpose of the relation boundary for \([Y^2]\)
in the construction of Theorem~\ref{th:markedD4}.
Here one may take the polynomial ring on \(Y,B,B'\) and
the ideal \((Y^2,B,B')\), with quotient \(k[Y]/Y^2\).
Since \(Y^2\) and \(X^2\) act identically on \(J\), it also
tests the dyadic relation. At this stage the shift in degree
comes from the two-term complex chosen above.

\paragraph{The coefficient of the pencil.}
The field calculation predicts the displayed identity of
Proposition~\ref{prop:pencil} as well. In the polygon of
Corollary~\ref{cor:dihedral} the square of Frobenius at 17
moves one step, so \(t_1=t^4,t_2=t,t_3=t^2\).
At 11 only the ramified place at distance three has nonsquare
unit. The distance-three factor at the simple 11-adic root
reduces to \((x-8)^2\). Thus the first readings of \(B,B'\)
are \(bj,h+b'j\), with \(b=t^4+t,\ b'=1+t^2\).
Since \(Y\mathfrak n J^2=0\), the cyclic presentation gives
\[
 Y^3B=\lambda YBB'+\lambda(1+b')Y^5/b .
\]
Using \(\lambda=t+t^2\) gives precisely \(t^6,t^5\).

\subsection{The operation in group cohomology}
Use the central restriction theorem (Theorem~\xref{I.2}{th:centralderived})
with \(N=17831\). Thus \(z\) is the degree-one class of the
central involution, and \(V\) is the localised first cohomology
of \(\Gamma_0(N)\). The cohomology in degree \(j+1\) is \(Vz^j\).
At \(17831\) use \(t,Y,B,B'\) of Proposition~\ref{prop:pencil}.
Take odd expansions in the reduced cusp block modulo those of
the order-seven class forms. Denote the quotient by \(W_0\)
and the common kernel of \(B,B'\) by \(W_1\). On the \(T_3\) coset
let \(\theta_3\) be the degree-one label from the lower right entry modulo three.

\begin{corollary}[The degree-one operation at \(17831\)]\label{cor:derivedpencil}
For each coefficient embedding in the order-seven example, the graded cohomology above has
a subquotient \(W_0[z]\) starting in degree one. The operator
\[
           \mathcal D_3=\theta_3\, T_3^{27}
                            (1+t^{-2}T_{17}^2)
\]
kills \(W_1 z^j\) and induces an isomorphism
\[
             (W_0/W_1) z^j \longrightarrow W_1 z^{j+1}
                   \qquad (j\ge0).
\]
Its coefficient is the rank-four boundary of
the complex \([W_0\xrightarrow{Y^2}W_0]\) filtered by \(W_1\).
\end{corollary}

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:derivedpencil}
\begin{proof}[\textbf{\ref{cor:derivedpencil}\quad The degree-one operation at \(17831\)}]
The trace at \(3\) is nonzero and the system is unramified at
\(2\). Write \(V_{\rm bin}\) for the \(48\)-dimensional
binary plus space cut out in Proposition~\ref{prop:pencil}.
The operator \(t=T_{17}^{64}\) makes it a \(16\)-dimensional
space over \(k=\F_8\). After scalar extension from \(\F_2\)
to \(k\) there is one summand \(V_+\) for each embedding of
this coefficient field. Use the embedding specified by \(\chi\).
Then \(V_+\) embeds in \(V\). Indeed integral plus symbols are relative
cohomology classes, with reduction injective by the path
evaluation test there. Forgetting the cusps has kernel from
functions on the cusps. The four cusps at this squarefree
level are distinguished by denominator gcd, which the four
branches of \(T_3\) preserve. Thus \(T_3\) kills that kernel
modulo two. The open curve computes cohomology of
\(\bar\Gamma\), since the factor \(11\) excludes elliptic
stabilisers of both orders, and inflation in degree one is
injective. These identifications respect the ordinary
correspondences.

On this space the ordinary image is \(A\). At the two
level primes the involutions equal minus the corresponding
\(U_p\) by newness. To see that this suffices for all double
cosets, at an Iwahori prime scale an integral representative
to have a unit entry. If the lower left entry is a unit, clear
its row and column by upper triangular operations. Otherwise
use a diagonal unit if available. In the remaining case use
the upper right unit, clearing by lower operations divisible
by \(p\). This gives a monomial representative. Up to central
translations the diagonal cosets are powers of the \(U_p\)
coset or its conjugate by the involution, since the indices
of the successive powers are \(p^j\). The involution normalises
the Iwahori and supplies the antidiagonal cosets. At good
primes elementary divisors and the usual Hecke recursion
suffice, and central translations act trivially.
Thus \(V_+[z]\) is a graded submodule.

We need a quotient of this particular space. Faithfulness
alone would not give one. First work on \(V_{\rm bin}\), with \(A,J\)
viewed over \(\F_2\). Let \(\ell\) be the first binary
coordinate in the basis used by the symbol calculation. Then
\[
       V_{\rm bin}\longrightarrow\operatorname{Hom}_{\F_2}(J,\F_2),
              \qquad v\longmapsto (a\mapsto\ell(av))
\]
is \(A\)-linear for the dual multiplication action. Indeed
\(J\) is an ideal even for \(T_2\) by Theorem~\ref{th:oddorder}.
Its transpose sends \(a\) to the first row of the matrix
of \(a\). These rows have binary rank \(24=\dim_{\F_2}J\)
in \texttt{check\_17831\_symbols.py}, proving surjectivity.
The ranks on \(J^2,Y^2J\) are both \(12\).

Composition with \(\operatorname{Tr}_{k/\F_2}\) identifies
\(\operatorname{Hom}_k(J,k)\) with the binary dual as an \(A\)-module.
Indeed, for a nonzero functional choose \(a\in J\) on which it takes
value one. Its trace there is one since \([k:\F_2]=3\), and the
binary dimensions agree. The first-row map respects the action
of \(t\), even though \(\ell\) itself is only binary linear.
After extending scalars, the three idempotents of
\(k\otimes_{\F_2}k\simeq\prod_{\iota:k\hookrightarrow k}k\)
therefore split the surjection into three surjections.
The summand for the chosen embedding gives
\(V_+\twoheadrightarrow W_0\) of dimensions \(16\) and \(8\) over \(k\). The quotient extends degree by degree with the full
graded action. In particular \(T_2\) acts by duality on \(J\).
Discarding the even coefficients of a form would not define
its \(T_2\)-image.

Finally \(T_3^{28}=1\) on \(V_+\) since \(Q(T_3)^3=0\)
for \(Q(X)=X^3+X^2+1\) dividing \(X^7+1\).
Theorem~\xref{I.2}{th:centralderived} therefore gives
\(\mathcal D_3=zY^2\) there. The coefficient kills \(W_1\)
and carries the quotient onto \(W_1\) by the calculation
on forms. It is independent of the coordinate used to realise
the quotient.
\end{proof}

\paragraph{What survives removal of the centre?}
The cochain action is defined before localisation. The
polynomial description concerns its image on localised
cohomology. It makes no formality assertion about \(\mathcal D\).
The rank-four calculation recovers the transpose of the
relation boundary after identifying consecutive copies by \(z\).
On the effective quotient \(\bar\Gamma\) there is no such
degree-one map. The ordinary coefficient \(Y^2\) carries the
arithmetic information. The positive degree alone supplies no independent
dual Selmer class. The coherent weight-one operation of
Harris and Venkatesh \cite[\S\S2.4, 3.1--3.2]{I.3-HarVen}
uses the Shimura class and assumes coefficient prime at
least five. Patching complexes as in \cite[\S\S2.2, 6.3--6.5]{I.3-KhTh}
also involves different information. Theorem~\xref{I.2}{th:realderived} uses instead complex conjugation on the effective curve
and a derived intersection of its sign lattices.

\normalsize

\section{Reciprocity and the full presentation at 231519}\label{app:231519}
\small

Keep the notation of Section~\ref{sec:norm}.
The first norm gives vanishing modulo \(Y^4\). We distinguish
the lift of that vanishing, the reciprocity tests for linear
constraints and the additional readings for the power relations.

\subsection{Lifting the zero at 231519}\label{sec:lift}

Use \(K=\Q(\xi)\), \(\xi^3-\xi^2+58\xi-96=0\),
\(Y=T_{11}+1\), \(q=Y^2\), and \(S=\F_2[q]/q^4\).
The three places are ordered by \(\xi\equiv46,112,99\bmod256\).
Write \(F_0=\Q(\sqrt{337})\) and \(K'=KF_0\). We will need
one further quadratic extension
\[
  F_1=\Q(z),\qquad z^2=849+48\sqrt{337},\qquad E=KF_1 .
\]

\begin{theorem}[A lift through degree seven]\label{th:lift231519}
At 231519 the map \(X^2\colon J/J^2\to J^2\) vanishes exactly.
Its coefficients of \(Y^4,Y^5,Y^6,Y^7\) are all zero.
The calculation can be made either by projecting the finite
linear system of Corollary~\ref{th:position} or by one more
relative norm and dyadic evaluations. For the latter calculation
any even-valuation first norm solution in Theorem~\ref{th:norm}
may be used after removing its scalar part. The resulting
normalised readings in fixed coordinates are independent of
both norm choices. This determines one action in the length-320
block. Section~\ref{sec:power} computes the other relations.
\end{theorem}

\begin{proof}
\emph{The order-four quotient.}
The norm of \(849+48\sqrt{337}\) is \(-687\cdot9^2\).
Thus the splitting field of \(f=Z^4-1698Z^2-55647\) is
dihedral of order eight, cyclic of order four over
\(k_0=\Q(\sqrt{-231519})\)
\cite[Lemma 5.1(1)]{I.3-Stevenhagen}. Explicitly the other pair
of roots comes from the conjugate radicand and the rotation
interchanges the pairs with a sign change on the return.
The quartic field discriminant is \(-687\cdot337^2\).
There is no other finite ramification, and at the three odd
ramified primes inertia in the splitting field is a reflection.
Indeed the faithful action on the four roots is tame. At 3 and
229 the discriminant exponent one gives a transposition, and
at 337 the exponent two gives two transpositions. The latter
inertia exchanges the two pairs since \(F_0\) ramifies, so it
is not the central half-turn. All reflections act nontrivially
on \(k_0\). Hence the cyclic extension of \(k_0\) is unramified.
All four roots are dyadic, so the cyclic quotient kills \(c\).
It is therefore the quotient of \(\langle d\rangle\) of order
four, up to inversion. Complex conjugation fixes a vertex since
two roots are real.

\emph{Projecting the finite system.}
Remove the scalar summand of the trace-zero matrices by \(\Pi\)
as in Theorem~\ref{th:norm}. On the residual plane \(V_0\)
write \((x,y)\) for the upper and lower off-diagonal entries in
the original basis. Thus
\[
 (v_1,v_2,v_3)\longmapsto(v_1+v_3,v_2+v_3),\qquad
 R_*(x,y)=(x+y,x)
\]
for the quotient by scalars and the action of \(R\).
The projected coefficients on \(h,j\) of the cocycle of
Corollary~\ref{th:position} take values in the plane over \(S\)
with action by the dihedral adjoint. Indeed the cocycle is
invariant for the genus grading. This action preserves the two
summands since the induced matrices permute the two eigenlines
of \(R\).

We identify this binary module with \(V_0\) tensored with the
permutation module on the four vertices. Let \(U\) shift a vertex
forward in the cyclic order. Multiplication by \(q\) becomes
\[
                     Q=1+R_* U+R_*^{-1}U^{-1}.
\]
To see this, work over \(\F_4\), set \(t=d^2\), and orient the
rotation so that \(T_{11}\) maps to \(\zeta d+\zeta^2 d^{-1}\)
with \(\zeta\) the first eigenvalue of \(R\). In the \(R\)-eigenbasis
send the two entries of a vector at vertex \(i\) to
\((v_+t^i,v_-t^{-i})\), placing vertex zero at a fixed point of
complex conjugation. This intertwines the rotations by the ratio
of class factors and the reflection by exchange of the lines.
It is an isomorphism since \(1,t,t^2,t^3\) form a basis, and
descends by simultaneous conjugation and inversion. The identity
\(q=1+\zeta^2t+\zeta t^{-1}\) gives the displayed \(Q\).
In particular \(Q^2=1+U^2\). Constant plane vectors correspond
to vectors supported at vertex zero. This also specifies how
to read two polynomials in \(q\) from a four-tuple of vectors.

\emph{Why four columns suffice.}
Consider projected cocycle classes with the unramified, inertia
square and dyadic unit conditions of Corollary~\ref{th:position}.
The lower left reading on \(\tau\) injects this space into \(S\).
Indeed modulo \(q\) the class is an ordinary residual plane class.
Under Shapiro it lies in the sum-zero part of the cubic square
classes of Section~\xref{I.1}{sec:rows}. Projection kills the rational generators
and leaves only \([-\eta]\), detected by the lower left reading.
If the reading vanishes, subtract a lifted coboundary so the
cocycle vanishes modulo \(q\), then divide by \(q\) and repeat
over the shorter ring. This preserves the conditions since
inertia squares at level primes and the dyadic group act
trivially on the coefficient module. Hence the original class
vanishes. In particular the \(h\) coefficient is zero and
the \(j\) coefficient is the unique class with lower left
reading one.

The permutation description and Shapiro supply classes from
elements of \(E^\times/E^{\times2}\) with even finite valuations.
Indeed the three cubic letters times the four vertices form
the embeddings of \(E\), since the degrees are coprime. Project
off the scalar part in the cubic letters. Away from 2 the
characters are unramified over \(E\). In particular any square
of level inertia fixes every letter and vertex and reads zero
in each Shapiro coordinate. At 2 all twelve completions are
\(\Q_2\), so the unit condition holds. For a unit \(u\) write
\(e(u),f(u)\) for its two four-tuples, obtained by applying
\[
  (b_1,b_2,b_3)\longmapsto(b_1+b_3,b_2+b_3)
\]
to the inertia and Frobenius bits in each triple. Thus the
readings of a projected class in \(S^2\) are
\[
                 e=(a,b),\qquad f=(l,g).
\]
Scalar removal leaves these differences unchanged.

For the cancellation alone one can proceed directly to
Section~\ref{sec:cert} from here.

Here is the finite calculation. Use vertex labels
\(z\equiv129,81,383,431\bmod512\) in that order. Opposite
vertices have opposite roots. There are eight possible orders
with this property. The checker \texttt{check\_lift\_231519.py}
specifies two exact units \(u,v\) in the basis
\(\xi^i z^j\), \(0\le i<3,\ 0\le j<4\), and verifies integrality
and norm. A prime on a unit replaces \(z\) by \(-z\).
The last four columns encode a polynomial \(\sum c_i q^i\)
by the integer \(\sum c_i2^i\).
\[
 \begin{array}{c|cccc|rrrr}
  &129&81&383&431&a&b&l&g\\\hline
 u &551&557&133&733&10&3&4&14\\
 u'&133&733&551&557&2&15&4&6\\
 v &531&511&551&317&12&2&8&4\\
 v'&551&317&531&511&12&10&8&4
 \end{array}
\]
The lower left entries \(3,15,2,10\) are a binary basis of
\(S\). By injectivity this solves the relevant part of the
finite system, without assuming these units generate the full
group of square classes. The solution with \(b=1\) is \(uv\).
Writing \(k=K_1j,\ l_*=L_1j,\ g_*=G_1j\), it gives
\[
       K_1=q+q^2,\qquad L_1=q^2+q^3,\qquad G_1=q+q^3 .
\]
These entries use the displayed order as an auxiliary
coordinate convention. Reversing the cycle replaces \(q\) by
\(q+q^2+q^3\). The vanishing is independent of this choice.
For the individual relations in \(Y=T_{11}+1\) we fix the
orientation by Frobenius at 11 in Section~\ref{sec:power}. The scalar in
the dyadic Frobenius is removed by division by \(V\), as in
Theorem~\ref{th:norm}.

\emph{Where the higher terms cancel.}
Put \(d_*=L_1+K_1G_1\). Eliminating \(E_0\) in the ordered
equations of Corollary~\ref{th:position} gives
\[
 \begin{pmatrix}1+K_1&K_1\\1&1+K_1\end{pmatrix}
 \binom{P_0(h)}{P_0(j)}=d_*\binom{hj}{j^2}.
\]
Thus in the original bases
\[
 [X^2]=\frac{d_*}{1+K_1+K_1^2}
       \begin{pmatrix}1+K_1&1\\K_1&1+K_1\end{pmatrix}.
\]
Here \(L_1=K_1G_1=q^2+q^3\). Both the \(Y^4\) and the \(Y^6\)
terms cancel. Odd degrees cannot occur by the grading.
The checker solves the ordered equations for every choice of
vertex zero and orientation and finds the zero matrix each time.

\emph{The relative norm calculation.}
There is a shorter route to the same decision. For a first
solution \(\delta\) from Theorem~\ref{th:norm}, write
\(\widehat\delta=\delta\,N_{K'/F_0}(\delta)\) in square classes.
This projects off scalars in the cubic letters. Use the one
further equation
\[
             N_{E/K'}\lambda=\widehat\delta,\qquad
             v_{\mathfrak p}(\lambda)\equiv0\bmod2
             \quad\text{at finite places}.
\]
It suffices to solve this in square classes. The analogous
projection on \(E\) multiplies by the norm to \(F_1\) and commutes
with the two relative norms. Even valuations are preserved.

We verify existence for every first solution. The two opposite
pairs of columns of \(u\) give the relative norm triples
\(573,375\), whose product is \(717\). Thus
\(\delta_*=N_{E/K'}u\) is a valid first solution by the cubic
unit test. Any other first solution differs by a class of square
relative norm. By the descent in Theorem~\ref{th:norm} this
comes from \(K\), with odd valuations possible only where
\(K'/K\) ramifies. The only such finite prime is the simple
prime at 337. The rational number 337 removes that parity and
is square upstairs. The remaining possibilities come from
\(-1,\eta\) by odd class number. After projection the difference
is therefore either trivial or \([-\eta]\) pulled back from \(K\).

Both possibilities lift. For the first take the projection
of \(u\). For the second multiply it by the projection of \(v\).
Indeed the norm triples of \(v\) are \(171,717\) with product
\(777\), so its total norm to \(K\) represents \(-1\).
After projection the norm to \(K'\) has trivial norm to \(K\)
and triples \(717,717\). By the same descent it represents
\([-\eta]\). For the particular first solution printed in
Section~\ref{sec:actions}, projection gives \(573,375\), so \(u\) alone
suffices after projection.

\emph{Choice independence and a rule for the next order.}
Take any such lift and read \(e=(a,b), f=(l,g)\) as above.
The augmentation on the vertices, equivalently reduction
modulo \(q\), reads the norm to \(K\), so \(b\equiv1\bmod q\).
Indeed \(Q\) has zero augmentation and a constant vector at
vertex zero has its own augmentation. The class divided by
\(b\) has lower left reading one. Injectivity proves that
\[
           (K_1,L_1,G_1)=(a,l,g)/b
\]
is independent of both choices, without changing generators.
The same reasoning applies to an unprojected representative
before taking the bit differences.

More explicitly the first calculation gives \(K_1\equiv q\),
\(L_1\equiv0\), \(G_1\equiv q\bmod q^2\). Hence
\(f+Qe\) belongs to \(q^2 S^2\). The extra local data required
are its next two vector coefficients and the inertia vector.
Write
\[
   \det(e,f+Qe)=d_2 q^2+d_3 q^3 .
\]
This is \(b^2 d_*=d_*\) since \(b^2\equiv1\bmod q^2\).
The multiplication matrix through degree seven is therefore
\[
 [X^2]=q^2 d_2 \mathsf U+
 q^3\left(d_3 \mathsf U+d_2\begin{pmatrix}0&1\\1&0\end{pmatrix}\right).
\]
In particular the coefficient of \(q^2\) uses only the first
new vector coefficient and \(e\bmod q\). To evaluate the rule
one need not solve for four classes. For \(u\) in the displayed
order the triples directly give
\[
 e=(00,11,10,00),\qquad f=(11,11,10,10),\qquad
 f+Qe=(01,01,01,01)=Q^3e .
\]
Here each pair is a binary vector. Thus both determinant coefficients
vanish. A cyclic shift commutes with \(Q\), and reversing the
order replaces \(Q\) by \(Q+Q^2+Q^3\) since \(U^4=1\).
The dependence of the two vectors over \(S\) is unchanged.
This proves the exact vanishing by the norm route.
\end{proof}

\subsection{Reciprocity at 231519}\label{sec:cert}

The two terms of the determinant can be compared without
evaluating either of them. We use the four vertices of Section~\ref{sec:lift}
and stop there before the unit calculation.

\begin{theorem}[Reciprocity at 231519]\label{th:reciprocity231519}
Put \(q=Y^2\) and \(S=\F_2[q]/q^4\) as above. Write the normalised
inertia and Frobenius readings of the projected \(j\) class as
\[
 e=(a,1)=(K_1,1),\qquad f=(l,g)=(L_1,G_1).
\]
Use subscripts on \(a,l,g\) for coefficients of \(q\).
The first norm, together with Hilbert reciprocity against one
explicit test element, forces
\[
               l_2=1,\qquad l_3=a_2+g_2 .
\]
Thus \(L_1=K_1G_1\) in \(S\) and \(X^2J=0\). This test uses
no solution of the norm equation over \(K'\).
\end{theorem}

\begin{proof}
\emph{The known and unknown coefficients.}
Use the existence of the cocycle in Corollary~\ref{th:position}
and the projection and injectivity argument of Section~\ref{sec:lift}.
The projected class on \(h\) vanishes. The class on \(j\) has lower
inertia reading \(b=1\). In the proof of Theorem~\ref{th:norm}
the bits \((\kappa,\alpha,\beta)=(1,0,1)\) of Section~\ref{sec:actions} give
\[
              (a,l,g)\equiv(q,0,q)\pmod{q^2}.
\]
Consequently the unknown determinant is
\[
          l+ag=(l_2+1)q^2+(l_3+a_2+g_2)q^3 .
\]
Our aim is to obtain its two coefficients as linear functionals
on local readings of global classes.

\emph{Which classes can be tested.}
Embed the plane into the cubic permutation module by
\((x,y)\mapsto(y,x,x+y)\). This inverts the difference map on
the sum-zero plane. Tensor with the four vertices and apply
Shapiro and Kummer theory to the projected class on \(j\).
Call the resulting abstract square class of \(E\) \(\Lambda\).
Its norm to \(F_1\) is square, since summation in the cubic letters
induces corestriction. At a real place of \(F_1\) the cubic
algebra is \(\mathbb R\times\mathbb C\), so \(\Lambda\) is
positive at every real place.

All finite valuations of \(\Lambda\) are even. This follows at
2 from the unit condition and away from \(2N\) from being
unramified. At a level prime \(v\) let \(s_v\) generate tame
inertia. On each orbit of length two the Shapiro character on
inertia is read on \(s_v^2\), where the cocycle is zero. On
a fixed pair of letter and vertex, the vertex is fixed and
the cubic letter is the one fixed by the transposition.
Since the cocycle vanishes on \(s_v^2\), its value on \(s_v\)
is invariant under \(s_v\). At this vertex the two exchanged
entries agree, so the fixed entry is zero by the sum-zero
condition. Wild inertia is trivial. This proves the assertion
also at the fixed pairs. The argument applies unchanged to the
class obtained by multiplying the projected cocycle by \(q\),
since the action is \(S\)-linear and the local conditions used
here are homogeneous. Its readings are \(Qe,Qf\).

\emph{One test element.}
Use the element \(\omega\) found by the two-row search in
Section~\xref{I.1}{sec:tests}. The following data suffice.
The power-basis expression recorded in
\texttt{synthesize\_\allowbreak{}reciprocity\_\allowbreak{}231519.py} is integral of
absolute norm \(2^{29}3^2\), with valuation two at one prime
over 3 and zero at all other odd primes. At 2 write
\(\omega=2^m u\). In the order \(\xi\equiv46,112,99\bmod256\)
the triples are
\[
 \begin{array}{c|cc}
 z\bmod512 &m&u\bmod4\\\hline
 129&400&331\\
 81 &212&311\\
 383&552&311\\
 431&116&113
 \end{array}
\]
The odd valuations above 2 allow us to test Frobenius bits.
They also exclude \(\omega\) itself as an even-valuation lift.

\emph{The two equations.}
Apply the Hilbert product formula over \(E\) to \((\Lambda,\omega)\)
\cite[III, Theorem 4.4 and V, Example 5.4]{I.3-MilneCFT}. Only
dyadic places contribute. For a local unit representative \(t\)
of \(\Lambda\) the exponent of the sign is
\[
             \varepsilon(t)\varepsilon(u)+m\gamma(t)\pmod 2 .
\]
Indeed \(-1,5\) generate the unit square classes, 5 gives the
unramified extension, and the symbols against \(-1,2\) read
the two bits of Section~\xref{I.1}{sec:rows}.

Write \(r(e,f)\) for their sum. Expand
\(e=\sum_{i=0}^3 Q^i((a_i,b_i),0,0,0)\) and similarly for \(f\).
For each vertex insert \((y,x,x+y)\) for a pair \((x,y)\).
For instance the first row of the table contributes \(x+y\)
on inertia and zero on Frobenius. Summing and substituting the
known bits gives
\[
 r(Qe,Qf)=1+l_2,\qquad
 r(e,f)=a_2+l_3+g_2+\delta(1+l_2),
\]
where \(\delta=1\) for initial vertex 129 or 383 and zero for
81 or 431. Either adjacent vertex can come next. These eight
substitutions are checked in the same file. Both expressions
vanish by reciprocity, first giving \(l_2=1\) and then
\(l_3=a_2+g_2\).
This proves the two identities for every labelling. Substituting
\(k=aj,\ l_*=lj,\ g_*=gj\) in the ordered equations of
Corollary~\ref{th:position} gives a system for \(P_0(h),P_0(j)\)
with right hand side \((l+ag)(hj,j^2)^t\) and determinant
\(1+a+a^2\), a unit. Thus \(P_0=0\).
\end{proof}

The first norm alone leaves 64 formal triples \((a,l,g)\).
The two tests leave 16, all with the same zero determinant.
This count makes no assertion of global realisability.
The extra input is a global reciprocity test with locally
verified data. It recovers the action without determining
the individual higher readings.

\paragraph{The global hypothesis at 231519.}
Take \(F=F_1\) and identify \(\F_2^4\) with \(S\) in the basis
\(1,q,q^2,q^3\). Under Shapiro the square norm puts a class
of \(\mathcal H\) in the sum-zero summand on the cubic letters.
Even valuations give the local conditions of Section~\ref{sec:lift}.
This embeds \(\mathcal H\) into the projected cocycle classes
\emph{before} localisation. Their lower left inertia reading is
\(b\circ\operatorname{loc}_2\) on \(\mathcal H\), so the injection
proved there applies. Conversely the fixed-pair argument of
Section~\ref{sec:cert} puts the projected classes and their \(q\)-multiples
in \(\mathcal H\). Hence \(qV_{\rm loc}\subset V_{\rm loc}\).

\medskip
\begingroup
\setlength{\fboxsep}{9pt}
\noindent%
\fcolorbox{ink}{ink!4}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\textbf{\textcolor{ink}{Finding a certificate at 231519.}}
The first norm gives \(p\equiv p_0=(q,1,0,q)\bmod q^2\),
so \(\mathfrak d(p_0)=q^2\).

\smallskip
\textbf{1. Choose the targets.}
On \((a_2,a_3,l_2,l_3,g_2,g_3)\) the corrections to the two
coefficients of \(l+ag\) are
\[
 \lambda_2=(0,0,1,0,0,0),\qquad \lambda_3=(1,0,0,1,1,0).
\]
\textbf{2. Solve for rows.}
For each admissible test restrict \(r\) and \(r\circ Q\) to
these six columns. Solve for both targets in their binary span,
then minimise the number of test elements used.

\smallskip
\textbf{3. Evaluate on the known data.}
In vertex order \(129,81,383,431\) one element gives
\[
 \begin{array}{c|cc}
     &\text{restriction to }U&\text{value on }p_0\\\hline
   r&\lambda_2+\lambda_3&1\\
   r\circ Q&\lambda_2&1
 \end{array}
\]
Since both rows vanish on \(p_0+u\), the corrections are
\((1,1+1)=(1,0)\). They cancel the coefficients of \(q^2,q^3\)
in \(\mathfrak d(p_0)\). Thus \(X^2J=0\) without solving for any of the
six unknowns.
\end{minipage}}
\endgroup

\medskip
The checker of Section~\ref{sec:cert} verifies the search and the
same witness in all eight orders. The theorem guarantees a test in the full group
and gives no height bound for a representative.

\subsection{Proof of the power relations at 231519}\label{sec:power}

A zero determinant is independent of the orientation of the
four vertices. The individual powers require the orientation
attached to \(T_{11}\). We fix it first, then evaluate the
unit \(uv\) of Section~\ref{sec:lift} at both level primes. The computations below
are verified by \texttt{check\_powers\_231519.py}.

\begin{proof}[Proof of Theorem~\ref{th:powers231519}]
\emph{Which cycle reads the named operator?}
In the splitting field label the cubic letters by their dyadic
residues \(46,112,99\) and initially the vertices by
\(129,81,383,431\). The field is \(E(\sqrt{-231519})\)
of degree 24. Indeed adjoining the discriminant splits the
cubic and supplies the other quartic roots using
\(\sqrt{337}=(z^2-849)/48\) and the product
\(9\sqrt{-231519}/\sqrt{337}\) of two adjacent roots.
Choose complex conjugation fixing vertex zero, possible by
conjugacy. Reduction of the labelled roots at 11 gives a
forward cycle on each list, or the simultaneous inverses.

The forward cubic cycle acts by
\((x,y)\mapsto(y,x+y)=R_*^{-1}(x,y)\) on the differences of
Section~\ref{sec:lift}. On the projected plane the operator
\(1+\operatorname{Ad}(\rho_0(\Phi_{11}))+
\operatorname{Ad}(\rho_0(\Phi_{11}))^{-1}\)
acts by \(1+T_{11}^2=q\). Indeed the two ratios of eigenvalues
sum to the squared trace. Therefore to use
\(Q=1+R_* U+R_*^{-1}U^{-1}\) we must shift in the order
\[
                       129,\ 431,\ 383,\ 81 .
\]
In this order the four units of Section~\ref{sec:lift} have lower
inertia readings \(15,3,14,6\) in the same binary convention.
Again \(uv\) is the class with reading one. It gives the three
coefficients in the statement. In particular \(L_1=K_1G_1\).

\emph{Reading the scalar part.}
Work in the square-zero system of Corollary~\ref{th:position}.
Write the cocycle as a scalar character \(\psi I\) plus its
projection to the plane. The scalar projection of a trace-zero
matrix with diagonal \(a\) and other entries \(x,y\) is
\(a+x+y\), by the three-letter formula of Section~\xref{I.1}{sec:rows}.
Hence on dyadic inertia \(\psi(\tau)=h+(1+K_1)j\).

For \(v=337,3\) take a Frobenius lift \(\Phi_v\) in the
quadratic subgroup. Each binary coordinate of \(\psi\) is a
quadratic character unramified outside \(2N\) and a unit class
at 2. Such characters are generated by the positive genus
divisors, the discriminant and \(-1\). The genus characters
vanish on \(\Phi_v\) because the ramified class lies in \(P^2\),
and the discriminant vanishes there too. At \(\tau\) the
positive genus characters vanish, as does the discriminant.
Thus, with \(\sigma_v=[v\equiv3\bmod4]\),
\[
                \psi(\Phi_v)=\sigma_v\bigl(h+(1+K_1)j\bigr).
\]

\emph{Reading the plane.}
The base matrix of \(\Phi_v\) is scalar, with value
\(s_v=1+X^8=1\) at 337 and \(1+Y^4\) at 3 in the coefficient
ring. In particular \(s_v^2=1\). The cocycle on \(\Phi_v\)
commutes with base inertia by the tame relation. Its plane
part is \(jP_v\), since the projected \(h\) class is zero
and a coboundary vanishes on a scalar base matrix.
The centraliser of a transvection is spanned by the identity
and the transvection itself, by using its Jordan basis.
In the eigenbasis of \(R\) the base inertia interchanges the
lines, so \(P_v\) is a multiple of that transvection. Its
coinvariant value therefore has square \(\det P_v\).

To compute \(P_v\), note that \(\Phi_v\) fixes every letter and
vertex. Indeed the splitting field has ramification index two
and residue degree one at each of these primes. Shapiro thus
reads the nonsquare bits of the conjugates of \(uv\) at a
prime of this field. Projection takes the two differences
in each triple. For one choice above each prime the following
table gives the four triples and the resulting plane coordinates
in the basis of powers of \(Q\).
\[
\begin{array}{c|cccc|rr|r}
 v&129&431&383&81&x&y&x^2+xy+y^2\\\hline
 337&010&100&100&001&5&2&15\\
 3&110&010&001&100&7&7&5
\end{array}
\]
The last entry is the determinant, since the plane has
diagonal \(x+y\). It is unchanged by conjugation. The checker
verifies it at all twelve primes over each \(v\).

Since the base Frobenius is scalar, the variation of its
coinvariant value is computed on the base coinvariant line.
In fact the correction to a lifted basis vector cancels on
subtracting \(s_v\) times that vector. Squaring the resulting
first-layer element \(b_v=U_v+s_v\) in the actual kernel gives
\[
 b_v^2=\bigl(\sigma_v(K_1+(1+K_1)^2)+\det P_v\bigr)j^2 .
\]
Here \(s_v^2=1\) on the layers and \(h^2=K_1j^2\).
This gives both powers, since \(15\) encodes
\(1+q+q^2+q^3\) and \(5\) encodes \(1+q^2\).

Finally the same plane determinant gives
\(\Delta_F=(L_1^2+L_1G_1+G_1^2)j^2=L_1j^2\).
Substitution of \(X^2J=0\) in the ordered equations gives
\(E_0(h)=L_1j^2,\ E_0(j)=G_1hj\). Since \(L_1+G_1=K_1\)
this gives the stated \(Z\) action. The spanning bounds of
Corollary~\ref{th:position} are 192 and 320 and equal the
proved lengths.
\end{proof}

\normalsize

\section{An integral obstruction over a split imaginary quadratic field}\label{sec:split-comparison}

At the restriction of the level-431 system to \(\mathbb Q(\sqrt{-7})\)
the proposed integral comparison fails for the effective constant
coefficient complex. The marked equations allow at most 32 dimensions
modulo two. The selected Hecke action attains this bound and even
matches the predicted quadratic products. At precision 256 its kernel
of multiplication by two needs \emph{three generators}. Equality with the
Galois ring would allow at most two. The calculation below proves
this obstruction without assuming a marked representation into the
full derived Hecke image.

Use constant coefficients \(W\). Integral \(H^1\) is torsion-free by
universal coefficients. The extra mod-two classes in degree one
come from \(H^2[2]\), as in
\href{https://arxiv.org/pdf/1005.5179\#page=4}{Şengün, Proposition 3.2(c)}
for torsion-free finite-index groups, here in weight two.
Use a manifold level or check the amplitude and duality hypotheses
separately. At two one cannot just discard stabilisers of even order.

The Hecke algebra acting in the derived category and its image on
integral cohomology may differ. Compare
\href{https://arxiv.org/pdf/1511.04913\#page=3}{Newton--Thorne, Theorem 1.3},
where the representation for small level and a non-Eisenstein system
over a CM field, under their unramifiedness hypotheses, is given modulo a
nilpotent ideal in the stated setting. We do not obtain a marked
representation into the full image from this.
For the stronger theorem at completely split primes and the
descent to our level see Appendix~\ref{sec:bianchi-full}.
\href{https://arxiv.org/pdf/2108.13135v1}{Cai, Theorem 3.32}
gives a graded freeness comparison at an odd prime with residual,
Galois and vanishing hypotheses. Here the local input at each of
two places is the non-Gorenstein ring of Theorem~\xref{I.2}{th:threeclasses}.

\subsection{The Galois calculation}

Let \(F\) be imaginary quadratic with \(2\) split, \(k\) finite of
characteristic two, \(W=W(k)\). Fix an absolutely irreducible
\(\bar\rho:G_F\to\operatorname{SL}_2(k)\), trivial on both dyadic
decomposition groups, with tame transvection inertia at the primes
in a finite set \(\Sigma\) away from two and unramified elsewhere.
Write \(M=\operatorname{ad}^0\bar\rho\). Suppose
\[
  H^0(F,M^\vee(1))\longrightarrow k^\Sigma,\qquad
  [A]\longmapsto (d_{\tau_v})_v,\qquad
  \bar\rho(g)A\bar\rho(g)^{-1}-A=d_g I
\]
is injective. This holds for odd class number of \(F\). Indeed
\(M^\vee(1)=\operatorname{End}(k^2)/kI\) by trace duality and the
trivial residual cyclotomic character. The additive character \(d\)
is then everywhere unramified if these values vanish, hence zero
by class field theory. Absolute irreducibility makes \(A\) scalar.
It also suffices that the residual image has no quotient of order two.

Take the same derived conventions as in
the determinant calculation~(\xref{I.2}{th:detbar}).
Use pointed framed deformations unramified outside \(2\Sigma\).
Take the homotopy fibre of determinant over the cyclotomic character
globally and at each place in the finite set \emph{before} imposing local conditions.
Slice the three global conjugation directions. Use discrete framed
local inputs with a chosen basis at each place by restriction of
the global frame. At \(v\mid2\) take the finite flat ordered
ordinary problem with variable unit of Theorem~\xref{I.2}{th:threeclasses}. In particular use the discrete framed ring
of pairs with \(\det\rho=\chi_{\rm cyc}\) and chosen ordinary
unit \(\alpha\) lifting one. In the notation there the minor
relations are those of the concatenation of \(\rho(\tau)-1\)
and \(\rho(F_v)-\alpha I\), for the reciprocity lifts of
\(-1,2\). At \(v\in\Sigma\)
use the tame transvection problem with variable quotient sign
\(U_v\) satisfying \(U_v^2=1\). There is no condition at a real
place. Denote the resulting derived pullback by \(\mathscr R\).
Assume \(\dim_k R/2R<\infty\) for \(R=\pi_0\mathscr R\).

\begin{theorem}[One excess equation over an imaginary quadratic field]\label{th:excess}
Let \(D_1,D_2\) be the two dyadic input rings. For some \(g\ge0\),
put \(B=(D_1\widehat\otimes_W D_2)[[x_1,\ldots,x_g]]\) and
\(d=8+g\). Then \(\mathscr R\) is a derived zero locus over \(B\)
of \(d+1\) elements \(f\). The ring \(R=B/(f)\) is finite over \(W\) and
\[
 \pi_i\mathscr R=0\quad(i>1),\qquad
 \pi_1\mathscr R=H_1(K_B(f))\text{ is free over }W,\qquad
 \operatorname{rank}_W\pi_1\mathscr R=\operatorname{rank}_W R .
\]
In particular a purely torsion \(R\) gives a discrete derived ring.
In this case \(R\) has socle dimension nine.
\end{theorem}

\paragraph{Proof.} Work relative to the product of the two dyadic inputs.
The unrestricted framed fixed-determinant tangent has degree zero
\(Z^1(M)\) and degrees \(i>0\) given by \(H^{i+1}(M)\). Framing
uses pointed cochains and the trace on matrices is surjective even
in characteristic two. Slicing removes three directions in degree
zero since conjugation is by the full projective group.
Use \href{https://www.jmilne.org/math/Books/ADTnot.pdf}{Milne, Arithmetic Duality Theorems, I.2.8, I.4.10 and I.5.1}.
The global Euler characteristic in dimensions is \(-3\) from
the complex place. Thus \(t^0-t^1\) in dimensions is \(3-(-3)-3=3\)
globally after slicing. Each unrestricted framed dyadic target
contributes \(3-(-3)=6\), and each tame target contributes \(3\).
Each tame input has four variables and one equation by the tame
mark calculation. There is no higher global or local group
cohomology above degree two. Hence the relative tangent Euler
characteristic is \(3+3|\Sigma|-12-3|\Sigma|=-9\).

To rule out a relative tangent in degree two, the dual of the
cokernel of restriction on \(H^2\) is \(H^0(F,M^\vee(1))\) by
Poitou--Tate. The tame inputs detect it. In a basis with inertia
\(1+E_{12}\), vary \(U_v=1+t\) over \(k[t]/t^2\). Lift Frobenius
with diagonal \(U_v^{-1},U_v\) to \(k[t]/t^3\), keeping inertia
and the upper entry fixed. Since the residue norm is odd the
tame relation has error \(1+t^2E_{12}\). Pushing out by
\(\operatorname{Tr}(A\,\cdot)\) gives \(A_{21}=d_{\tau_v}\).
The pushed-out error is independent of the lifts since the
exponent sums \(0,1-\mathrm Nv\) are even. A nonzero value
therefore detects a nonzero central obstruction. This is the
finite-place argument of Theorem~\xref{I.2}{th:realderived}.
The assumed injectivity proves surjectivity in tangent degree one.

Thus the relative tangent dimensions are \(g,g+9\) in degrees
zero and one. Adjoin \(g\) variables dual to a tangent basis.
This gives a surjection on \(\pi_0\) by complete Nakayama.
The remaining relative tangent lies in degree one. By
\href{https://arxiv.org/pdf/1608.07236v3}{Galatius--Venkatesh, Proposition 4.3(ii) and \S{}4.2}
choose \(g+9\) relative paths giving a basis on relative cotangents.
Each consists of an element of \(B\) and a nullhomotopy in
\(\mathscr R\). Attaching the corresponding one-cells gives a
tangent equivalence, hence an equivalence, as in the relative
cell argument of Theorem~\xref{I.2}{th:realderived}. This uses their formal machinery only.
The underlying module is the Koszul complex \(K_B(f)\), with
\(K_i\) in cohomological degree \(-i\).

By the local part of Theorem~\xref{I.2}{th:threeclasses},
\(B\) is finite free of rank sixteen over
\(P=W[[t_1,\ldots,t_d]]\), with parameter fibre
\[
 B/\mathfrak m_P B\simeq
 (k[a,b,c]/(a,b,c)^2)^{\otimes_k 2}.
\]
It is Cohen--Macaulay, with type \(3^2=9\).
Finiteness modulo two and completeness give finiteness of \(R\)
over \(W\). In \(B/2\) the \(d+1\) equations generate a primary
ideal for the maximal ideal. After a faithfully flat local extension
with infinite residue field, take \(d\) independent linear combinations
forming a parameter sequence by successive prime avoidance, and
complete to an invertible change of equations. These \(d\) form
a regular sequence. Thus the reduced Koszul homology occurs only in
degrees zero and one with equal lengths, the cokernel and kernel
of one multiplication on an Artin ring. The assertions descend.
The coefficient sequence for multiplication by two gives
\(H_i(K)=0\) for \(i>1\) by Nakayama, \(H_1(K)[2]=0\), and
\[
 0\longrightarrow H_1(K)/2\longrightarrow H_1(K/2)
     \longrightarrow R[2]\longrightarrow0.
\]
The rank formula follows since
\(\dim_k R/2-\dim_k R[2]=\operatorname{rank}_W R\).
If \(R\) is torsion the \(d+1\) equations already form a parameter
sequence in \(B\), preserving its type. \(\square\)

For a concrete residual input take \(F=\mathbb Q(\sqrt{-7})\)
and restrict the splitting representation of \(y^3-y-8\).
The cubic is irreducible modulo three, has discriminant \(-4\cdot431\)
and has a simple dyadic root. Its discriminant is a square in
\(\mathbb Q_2\), so all three roots are dyadic. The quadratic
resolvent differs from \(F\), retaining \(S_3\) and absolute
irreducibility. The only odd ramification is simple at \(431\).
Both \(2\) and \(431\) split in \(F\), and the quadratic Minkowski
bound \(2\sqrt7/\pi<2\) gives class number one. This checks the
residual inputs. The marked special fibre is bounded below in the next calculation and bounded above in the following section.

There is an unconditional quotient at this input. Put \(k=\mathbb F_2\)
and write \(R_F\) for the classical marked ring without assuming
special-fibre finiteness. Restriction gives
\[
 R_F\twoheadrightarrow R_{\mathbb Q,431}
             \simeq\mathcal T_{\mathbb Q,431}.
\]
Indeed both rational marked primes split, and the two dyadic marks restrict
to the same base mark. The map \(G_F\to G_{\mathbb Q,\{2,431,\infty\}}\)
is onto since the quadratic extension ramifies at seven. Thus two
base lifts strictly conjugate after restriction were already strictly
conjugate before it. This gives injection on tangent spaces, hence
surjection of the complete local rings. The comparison and rank
four on the right are the integral calculation of Section~\xref{I.1}{par:manincert}.
The base computation gives three tangent directions. Over \(F\) one
can vary just the second dyadic mark over the dual numbers, holding
the underlying residual representation fixed. Indeed the new unit
\(1+\varepsilon\) squares to one and the inertia difference vanishes.
The tangent difference of the two marks detects this extra direction
and kills every restriction. Thus
\(\dim_k\mathfrak m_{R_F}/(2,\mathfrak m_{R_F}^2)\ge4\).
Since finiteness is proved below, \(\pi_1\mathscr R_F\) therefore
has rank at least four by the \emph{rank-four quotient}. The tangent
bound alone would not give this conclusion.

\subsection{The marked special fibre at 431}

Write \(o=(1+\sqrt{-7})/2\), \(K=F(r)\) with \(r^3-r-8=0\),
and \(W=\mathbb Z_2\). Use the two variable tame signs and the two
independent dyadic units throughout. In the rest of the note a
suffix \([2]\) on a module denotes the kernel of multiplication by
two, and \(\mu\) counts generators over the indicated local ring.

\begin{theorem}[A finite upper bound and one remaining equation]\label{th:finite431}
The marked ring \(R_F\) has relative cotangent dimension seven and
\(\dim_k R_F/2\le32\). It has a presentation \(S/(f)\) with \(S\)
finite free over \(W\) of rank at most 32. If the upper bound is attained, then
\[
  \mu_{R_F}(R_F[2])\le1,\qquad
  \mu_{R_F/2^n}((R_F/2^n)[2])\le2\quad(n\ge1).
\]
No automorphic length or Galois representation with Hecke coefficients
is used here.
\end{theorem}

\paragraph{Proof.} The trace-zero matrices form the permutation module on
\(E_{12},E_{21},I+E_{12}+E_{21}\), whose sum is \(I\).
Apply Shapiro and Kummer theory to the global cocycle. Conjugation
by a matrix of trace one removes the class of \(-431\) since conjugation
on an order-three residual matrix interchanges it with its inverse
exactly on odd permutations, and the two differ by \(I\).
At each prime above 431 the trace condition on a tame generator
annuls the sum of the two exchanged coefficients. This sum is the
Kummer character on the square of that generator at the ramified
prime of \(K\). Thus valuations are even except at the two simple
primes over 431. At the dyadic places this uses the finite flat unit
test on each entry. Conversely the unit characters give all local
tangents since the six minors in Theorem~\xref{I.2}{th:threeclasses} have no linear terms.
The tame trace test suffices because the residual transvection
gives a basis \(((\rho(\tau)-1)v,v)\) and the tame equation
recovers the quotient sign. The marks at two are free tangents.

The field calculation \texttt{check\_bianchi\_431\_galois.py}
certifies \(\mathrm{Cl}(K)=C_2\) by PARI's bnfcertify.
The roots of unity have order two and the unit rank is two.
The two primes of \(F\) have generators \(\pi=11+10o\) and its
conjugate, each odd at just one simple prime and even at the
ramified primes. Modulo \(-431\), take the five Kummer coordinates
\(a,b,x,y,c\) in order on \(-1,\pi\), the two fundamental units in
the checker, and a generator of the square of a nonprincipal ideal.
Independence and spanning follow from valuations and the exact
sequence from units modulo squares to even-valuation classes to
the class group killed by two.

Here are the dyadic unit residues modulo eight after removing
even valuations by powers of four. Order the three coordinates
by \(2r+1=1,3,7\bmod8\) at each place independently.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
\(2o+1\bmod8\) & \(2r+1\bmod8\) & \(a,b,x,y,c\)\\
\midrule
7 & 1 & 7,1,3,1,1\\
7 & 3 & 7,1,1,5,3\\
7 & 7 & 7,1,5,5,3\\
5 & 1 & 7,7,3,5,1\\
5 & 3 & 7,7,1,3,3\\
5 & 7 & 7,7,5,7,3\\
\bottomrule
\end{tabular}
\end{center}

The bits for reciprocity at \(-1,2\) select residues
\(\{3,7\},\{3,5\}\), respectively. Subtract the ordinary unit
from the second matrix at each place and denote its resulting
diagonal entry by \(z,h\), respectively. The two linearised
concatenations are
\[
 M=\begin{pmatrix}a+c&x+c&z&y+c\\0&a+c&x&z\end{pmatrix},
\qquad
 N=\begin{pmatrix}a+b+y+c&x+y+c&h&y+c\\0&a+b+y+c&x+y&h\end{pmatrix}.
\]
At 431 choose Frobenius with trivial residual image by adjusting
by inertia. The tame relation forces the exchanged coefficients
on it to agree. Their common value gives the quotient diagonal,
read at the ramified prime of \(K\) by the quadratic residue of
the unit part. \emph{Remove powers of \(-431\)}, the square of a local
uniformiser. Dividing by the opposite sign changes a residue bit.
At \(o=42,390\bmod431\) the readings are \(a+b+y,a\).
In particular the second sign square gives \(a^2\) in degree two.

In the polynomial ring in these seven variables the twelve minors
and \(a^2\) give Hilbert function \((1,7,15,9)\) and zero in degree
four. The checker reduces this ideal over \(k\). The other square
adds nothing since \((b+y)^2\) is the sum of the first minors.
The associated graded ring of \(R_F/2\) is a quotient, proving
finiteness. In particular the earlier excess calculation applies
and the derived first homotopy has rank at least four.

To see why \emph{one} equation remains, work in \(B\) of that calculation.
Modulo two it has cotangent dimension \(14+g\) by Theorem~\xref{I.2}{th:threeclasses}.
Select \(7+g\) independent linear parts among the \(9+g\) cuts,
by an invertible change. After these cuts the degree-two relations
from the ambient ring are exactly the span of the twelve minors
above. Indeed, eliminate the linear variables in the ambient power
series ring before imposing the minors, which start in degree two.
The square \(a^2\) is independent of that span by the dimension
15 in degree two. Lift the actual tame sign equation to this
intermediate ring. It belongs to the ideal of the last two cuts,
and some coefficient is a unit since both cuts have zero linear
part modulo two. Use it as the penultimate cut. This gives
\(S/2\) of length at most 32. The \(8+g\) cuts together with two
are a system of parameters in the Cohen--Macaulay ring \(B\), so
\(S\) is finite free over \(W\). For any ideal \(I\subset S\),
multiplication by two gives an injection
\((S/I)[2]\hookrightarrow I/2I\), an isomorphism if \(I\subset2S\).
If \(\dim_k R_F/2=32\), equality of lengths forces \(f\in2S\).
Apply the isomorphism to \((f)\) and \((f,2^n)\). The hypothesis
of equality matters since a submodule of a cyclic module can have
several generators. \(\square\)

\subsection{The integral action at finite precision}

Let \(C\) be a localised perfect cochain complex over \(W\) in
degrees one and two, with \(M_1=H^1(C)\) free and \(N=H^2(C)\).
Set \(E=\operatorname{End}_{D(W)}(C)\) and let \(T\subset E\) be
the commutative image of the specified Hecke operators. Use the same
operators at every precision. Write \(T_n\) for their simultaneous
image on \emph{both} cohomology groups of \(C\otimes_W^{\mathbf L}W/2^n\).
Put \(2^s=\exp(N_{\rm tors})\), taking \(s=0\) for no torsion.
Inside \(E_{\rm fr}=E/E_{\rm tors}\) let \(L\) be the image of \(T\).
Take any \(a\ge0\) killing the saturation quotient in the sense that
\[
  2^a\big((L\otimes_W\operatorname{Frac}W)\cap E_{\rm fr}\big)
  \subset L .
\]
An upper bound can be found from any full-rank set of generators
of the rational image lying in \(L\), using Smith reduction on the
two free cohomology quotients.

\begin{theorem}[A finite precision test with torsion]\label{th:precision}
Suppose a surjection \(R\twoheadrightarrow T\) is given, for any
finite \(W\)-algebra \(R\). For \(n\ge a+s+1\) it is an
isomorphism if and only if
\[
 \operatorname{length}_W(R/2^{s+1}R)
 \le \operatorname{length}_W(T_n/2^{s+1}T_n).
\]
Sufficiency holds for any \(n\ge1\). If the cohomology is purely
torsion and nonzero then \(T_s=T\) and this smaller precision suffices
in both directions.
\end{theorem}

\paragraph{Proof.} Over a DVR the complex is noncanonically the sum of
its shifted cohomology modules. Thus as a \(W\)-module
\[
 E\simeq \operatorname{End}(M_1)\oplus\operatorname{End}(N)
        \oplus\operatorname{Ext}^1_W(N,M_1).
\]
The Ext summand is a square-zero ideal invisible on integral
cohomology. In particular \(2^s E_{\rm tors}=0\).
Here \(E_{\rm fr}\) is the endomorphism space on the two free quotients by the direct sum decomposition over \(W\). The action of \(E/2^nE\) on the two reduced cohomology groups
is faithful. Here are the details that matter at unequal exponents.

\begin{itemize}
\item The coefficient sequence gives \(M_1/2^n\) and \(N[2^n]\)
  as the two successive pieces in degree one, and \(N/2^n\)
  in degree two. These sequences split as modules using the chosen
  decomposition of \(C\).
\item Test a map \(W/2^i\to W/2^j\) between summands of \(N\).
  When \(j\le i\), reduction on cokernels reads its parameter
  modulo \(2^{\min(n,j)}\). When \(j>i\), write its value at one
  as \(2^{j-i}b\). On the source kernel generator
  \(2^{\max(i-n,0)}\) the image vanishes precisely when
  \(2^{\min(n,i)}\mid b\). In each case exactly the multiples of
  \(2^n\) in the Hom group disappear. Maps out of a free summand
  are read on cokernels and maps from torsion to free vanish.
\item A class \(m\in M_1/2^i M_1\) in the Ext term has off-diagonal
  action \(2^{\max(n-i,0)}m\bmod 2^n M_1\) on that generator.
  Indeed in the resolution with differential \(2^i\) reduced
  modulo \(2^n\), the kernel generator is \(t=2^{\max(n-i,0)}\).
  It corresponds under the connecting map to
  \(2^i t/2^n=2^{\max(i-n,0)}\) in \((W/2^i)[2^n]\).
  The cochain representing the Ext class acts on \(t\), so
  exactly the multiples of \(2^n\) in the Ext group disappear.

\end{itemize}
Consequently \(T_n=T/(T\cap 2^n E)\). For \(t\in T\cap 2^nE\),
write \(t=2^n e\). If \(n\ge a+s+1\) there is \(t'\in T\)
agreeing with \(2^a e\) on the free quotient. Thus
\(t=2^{n-a}t'\in2^{s+1}T\). This proves necessity.
For sufficiency let \(I=\ker(R\to T)\). Equality of lengths
in the chain of surjections implies \(I\subset 2^{s+1}R\).
If \(2^{s+1}r\in I\), the image of \(r\) is torsion and is
killed by \(2^s\). Hence \(I=2I=0\).
For purely torsion cohomology \(M_1=0\) and \(2^s E=0\).
\(\square\)

The coefficient checker \texttt{check\_bianchi\_coefficients.py}
tests both maps over \(\mathbb Z_2\) by enumerating the kernel in
the reduced resolution. Run it with Python 3. For \(1\le i,j\le8\)
and \(1\le n\le9\) it checks 13482 cyclic maps and 4590 distinct
off-diagonal cases. These tests use no Bianchi Hecke data.

Both the precision and the action matter. For
\(C=W[-1]\oplus(W/2)[-2]\) the nonzero off-diagonal Ext class
acts trivially on integral cohomology and nontrivially in degree
one modulo two. Also \(W/2^{s+1}\to W/2^s\) for \(s>0\) agrees
modulo \(2^s\) without being an isomorphism.

In the purely torsion case the finite test, when passed for the
marked Galois ring above, identifies two discrete objects.
Indeed \(R\) is then torsion, so \(\mathscr R\) is discrete.
The connective endomorphism algebra of \(C\simeq N[-2]\) is
also discrete since negative Ext vanishes. The comparison with
the Hecke image in those endomorphisms therefore has no positive
homotopy left to check. This says nothing about identifying
independently defined degree-raising derived Hecke operators.

\subsection{Why ordinary graded freeness cannot transfer}

Assume now that \(X=C[2]\) has an action of \(\mathscr R\)
in the derived module sense and that the action of \(R\) in
\(D(W)\) admits a perfect duality
\[
         X\simeq \mathbf R\operatorname{Hom}_W(X,W)[1].
\]
Require compatibility with the \(R\)-action, allowing a local
adjoint involution on \(R\). For a three-manifold one would use
Poincaré--Lefschetz duality after killing the boundary, and must
check adjoints on the entire marked action. Self-duality of the
abstract residual representation by itself is insufficient.

\begin{theorem}[The dual generator obstruction]\label{th:dualgen}
Under these assumptions a nonzero \(X\) cannot be free of finite
positive rank over \(\mathscr R\) on generators in degree zero.
This also excludes freeness of its graded homotopy on such
generators for an action lifted to derived modules.
\end{theorem}

\paragraph{Proof.} Write \(K=K_B(f)\) for the underlying \(B\)-complex.
We claim that \(H^1(\mathbf R\operatorname{Hom}_W(K,W))\)
has nine minimal \(R\)-generators. Let \(\omega=\operatorname{Hom}_P(B,P)\).
For each parameter \(t_i\) choose a monic distinguished polynomial
\(g_i(t_i)\) vanishing in \(R\). For example, lift multiplication
by \(t_i\) on a minimal finite \(W\)-generating set of \(R\) to a
matrix over \(W\) and take its characteristic polynomial. Its
reduction is a power of the variable. Put \(P'=P/(g_1,\ldots,g_d)\).
These polynomials are a regular sequence and \(P'\) is finite free
and self-dual over \(W\) by the pairing extracting the coefficient
of the top monomial in the reduced polynomial basis.

Each \(g_i\) lies in \((f)\), so multiplication by it on \(K\)
is nullhomotopic over \(B\) by exterior multiplication by a
linear combination of Koszul generators. Successive cones give
\[
 K\otimes_P P'\simeq\bigoplus_{i=0}^d K[i]^{\binom di}
 \quad\text{in }D(B).
\]
The dual of \(K\) has cohomology only in degrees zero and one
since \(H^{-1}(K)\) is free. Hence the degree \(d+1\) cohomology
of the \(W\)-dual on the left is precisely the claimed degree-one
module from the last summand. On the other hand the left complex
is finite free over \(W\). Dualising its last Koszul differential
computes that same module as
\[
 \operatorname{Hom}_W(B\otimes_P P',W)/(f)
       \simeq \omega/(g,f)\omega = \omega/(f)\omega .
\]
These are module identifications, using the dual action by
precomposition. Modulo the maximal ideal of \(B\) the dimension
is the socle dimension of the parameter fibre, namely nine.

If \(X\) were the sum of \(b>0\) copies of the regular derived
module, \(H^0(X)\) would need \(b\) generators and its identified
dual would need \(9b\), impossible even up to involution.
For a graded free basis in degree zero, choose representatives
in \(H^0(X)\). The resulting map from the sum of free derived
modules induces an isomorphism on homotopy and is an equivalence.
\(\square\)

The distinction is visible even in a parameter quotient. Take
\(f=(t_1,\ldots,t_d,2)\). The resulting discrete ring is the
sixteen-dimensional parameter fibre above. Its linear dual has
nine generators. The tuple with last entry replaced by zero
gives equal free ranks sixteen in homotopy degrees zero and one.
These are algebra examples, with no Bianchi realisation asserted.

There is also a test requiring no coherent action. If \(R=T\)
is purely torsion and the faithful \(N\) has a perfect symmetric
\(W\)-linking pairing with self-adjoint \(T\)-action, put
\(b=\dim_k N/\mathfrak m_T N\). Each \(t\in\operatorname{soc}T\)
gives the symmetric form \((x,y)\mapsto\langle tx,y\rangle\)
on this quotient with values in \((\operatorname{Frac}W/W)[2]\simeq k\).
The assignment is injective by perfectness and faithfulness.
Thus \(9\le b(b+1)/2\), forcing \(b\ge4\). An alternating
pairing is not assumed.

\subsection{The automorphic calculation at 431}

Use trivial central character, constant weight-two coefficients and the
\emph{effective} group \(\Gamma=\Gamma_0((431))\) in
\(\mathrm{PGL}_2(\mathcal O_F)\). The two dyadic operators are the
hyperspecial \(T_v\), or equivalently their ordinary units, the unique
roots congruent to one of \(X^2-T_vX+2\). The inverse formula is
\(T_v=\alpha_v+2/\alpha_v\). No extra diamond variables or finite-level
Iwahori torsion at two are included. Take the residual system given by
restriction, using the spherical operators and the two normalised
Atkin--Lehner signs at 431. Write \(T\) for the image in \(D(W)\).
For the calculation use its subalgebra \(T^\circ\) generated by the
thirteen spherical operators at the following principal primes in the order shown.
\[
 3,\ o,\ 1-o,\ 1+2o,\ 3-2o,\ 5,\ -1+2o,\ -5+2o,\
 3+2o,\ -3+4o,\ -1+4o,\ -5+4o,\ 1+4o .
\]
This choice makes the obstruction independent of any claim that a
finite list already generates the full image.

\begin{theorem}[The two-degree calculation at the split level]\label{th:twodegree}
The localised complex \(C\) has a perfect duality
\(C\simeq\mathbf R\operatorname{Hom}_W(C,W)[-3]\).
Its integral cohomology is
\[
 H^1=W^4,\qquad
 H^2=W^4\oplus C_2^{18}\oplus C_4^4\oplus C_8^2
                 \oplus C_{16}^2\oplus C_{128}^2 ,
\]
where \(C_d=W/dW\). All other groups vanish. The spherical and
sign operators are self-adjoint. The algebra \(T^\circ/2\) has
Hilbert function \((1,7,15,9)\), and
\[
  \mu_{T^\circ}(T^\circ[2])=2,\qquad
  \mu_{T^\circ/256}((T^\circ/256)[2])=3 .
\]
\end{theorem}

\paragraph{Proof. Boundary and stabilisers.} First localise at the eigenvalue
one modulo two for \(T_{(3)}\). The cubic is irreducible modulo three
and three is inert, so the residual trace of the squared three-cycle
is one. Let \(Y\) be the compact Borel--Serre manifold with boundary
for the determinant-one subgroup in the effective group. That subgroup is
torsion-free at this level. A nonidentity finite-order element in
the projective determinant-one group would have trace \(0,\pm1\)
on a determinant-one lift. Its characteristic polynomial cannot
have an eigenline modulo 431 since \(-1,-3\) are nonsquares.
The quotient acting on \(Y\) is \(G=C_2\), represented by
\(\operatorname{diag}(-1,1)\). Use homotopy invariants of cellular
cochains, including boundary cochains. This retains even stabilisers.

The four cusps are labelled by whether each reduction is infinity.
Indeed upper translations give all finite shifts independently by
the Chinese remainder theorem. At each cusp the correspondence at
three has two pieces, of degrees one and nine on one leg and nine
and one on the other. These are the two translation orbits at
three, since the width is prime to three. Both return to the same
cusp. To see the action in cusp coordinates choose an integral
unimodular frame taking infinity to that cusp. After returning the
image by a level element, the triangular map has diagonal ratio
\(3\) or \(1/3\), up to a unit. The return preserves the two
level flags. On the cohomology of the translation lattice modulo
two both scalings are identity. The unit quotient is unchanged,
and the transfer indices are odd. Thus the sum acts by zero on
the associated graded of the cusp group cohomology
spectral sequence over \(k\). This kills the boundary after
localisation, also integrally by finite generation in each degree.

There is a second check for duality. Every nontrivial point
stabiliser is \(C_2\), represented by a determinant-minus-one
involution with eigenvalues \(1,-1\). Its axis joins rational
cusps. Its centraliser fixing the endpoints acts through units
on both eigenlattices, hence gives just the involution projectively.
An endpoint interchange would fix a point of the axis and enlarge
the finite stabiliser. Thus the fixed locus upstairs consists of
disjoint intervals, with endpoints on the boundary. This also follows
at a cusp from the fixed points of negation on its translation torus.

For either absolute or relative cellular cochains the Tate complex
for \(G\) reduces to the fixed intervals. In fact the kernel of
restriction to the fixed set has a finite filtration by free
cell orbits, with zero Tate complex. In the pullback and transfer
at three only fixed sheets survive. One can see this on an
equivariant subdivision of the covering correspondence, where
nonfixed lifts above a fixed cell are exchanged in pairs. There
are exactly two fixed neighbours, the two eigenlines over
\(\mathbb F_9\). For the stabiliser matrix \(s\) take the projectors
\(e_\pm=(1\pm s)/2\). The maps \(1+2e_\pm\) are integral of
determinant three, preserve the level flags, and represent these
two sheets. They commute with \(s\) and preserve both endpoints.
Thus on fixed intervals both maps return to the same component
with degree one, also relative to endpoints. Their sum vanishes
on Tate cohomology. This argument uses the principal prime
\((3)\), so clearing the projector denominators introduces no
other Hecke correspondence.

Consequently after this localisation the norm from homotopy
coinvariants to homotopy invariants is an equivalence for both
complexes. More explicitly one may split the \(T_{(3)}\)-primary
idempotent on the bounded upstairs complexes in the equivariant
derived category. Their endomorphism modules in degree zero are
finite over \(W\) by the finite-group spectral sequence. Taking
Tate commutes with the splitting. Homotopy invariants are bounded
below and homotopy coinvariants bounded above, hence their common
value is perfect over \(W\). Equivariant Poincaré--Lefschetz duality
on \(Y\), followed by duality between coinvariants and invariants,
gives the claimed duality after boundary elimination. For
correspondences use the subgroup of the determinant-one group
cut out by the additional flag, with the same determinant quotient
on both legs. Equivalently take the equivariant maps up to the
deck identifications on the two covers. Transfer and restriction
are adjoint and the norm is natural. The transpose double coset is
the original one up to a central scalar at spherical primes.
The two normalisers square to central scalars in the level double
coset. Thus each mark and each ordinary root is self-adjoint.
The first localisation kills degree zero since \(T_{(3)}=10\) on
constants. Duality, torsion-freeness in degree one and the relative
coefficient sequence leave just degrees one and two.

\paragraph{Relative symbols.} The
automorphic checker \texttt{check\_bianchi\_431.py}
works first with the entire relative group in degree one.
Put \(S_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\(D=\operatorname{diag}(-1,1)\), and write \(t_b\) for translation.
Use the \href{https://eprints.whiterose.ac.uk/id/eprint/135164/1/kizilaslan\_sengun\_revised.pdf\#page=8}{presentation of K{\i}z{\i}laslan--Şengün, \S{}4.1}
and adjoin \(D\), commuting with \(S_0\) projectively and inverting
translations. By relative Shapiro the coefficient module is functions
on the cosets, indexed by bottom rows in
\(\mathbb P^1(\mathbb F_{431})^2\) using \(o=42,390\).
Normalise a relative cocycle to zero on the stabiliser of infinity
by subtracting its boundary primitive. The remaining value \(v\)
on \(S_0\) determines it uniquely. In right row notation put
\(A=S_0t_1,\ B=S_0t_{1-o},\ L=B S_0t_o\). The relations are
\[
 v(sD)=v(s),\quad v(sS_0)=-v(s),\quad
 \sum_{j=0}^2v(sA^j)=0,\quad
 v(s)+v(sB)+v(sL)+v(sLB)=0 .
\]
In particular a sign conflict imposes \(2v=0\). These equations
present the relative degree-one functor at \emph{every} precision.
For a prime generator \(d\) apply the triangular representatives
\(\operatorname{diag}(d,1)\) and
\(\left(\begin{smallmatrix}1&b\\0&d\end{smallmatrix}\right)\),
\(b\bmod d\), to the unimodular edge from infinity to zero.
Reindex after the coset frame \(g\) by writing \(\alpha g=g'\alpha'\).
Then \(g'\) has bottom row projectively that of \(g\,\mathrm{adj}(\alpha')\)
at the level. Subdivide the edge ending at \(b/d\) by Euclidean
division. The first subdivision matrix is
\(\left(\begin{smallmatrix}d&-b\\0&1\end{smallmatrix}\right)t_q\)
on rows, for the first quotient \(q\). Invert the remainder and
iterate. This is the formula in decom and image. The test on
the norm of every remainder is exact.

After identifying signed columns and removing repeated equations,
the matrix has size \(77774\) by \(46658\) and binary nullity 196.
For clarity, let \(H\) be this matrix and let \(Y_i\) be independent
modulo two with \(HY_i=0\bmod 2^{s_i}\). At height \(j\) reduce
the errors \(HY_i/2^{s_i}\) in the binary cokernel using the same
linear section on the image. Keep the independent errors, in
increasing order of \(s_i\). A dependent column of height \(j\)
lifts by adding the corresponding \(2^{j-s_i}Y_i\) and a binary
correction times \(2^j\). This is Smith elimination by induction.
The scaled columns \(2^{j-s_i}Y_i\) generate the kernel at precision
\(j\), and a combination lifts exactly when its error vanishes in
the cokernel. Retaining earlier independent errors allows every
choice of lower digits. The checker verifies the original equations
at each step through 15.

\paragraph{Localisation and free rank.} For the first four operators project
onto the generalised eigenvalue one modulo two by characteristic
polynomials and the Chinese remainder theorem. Lift the product of
these projectors by raising to 256 at precision eight. Its square
equals itself. The successive dimensions of the reductions to
precision one of symbols lifting through \(j=1,\ldots,8\) are
\[
                 32,\ 14,\ 10,\ 8,\ 6,\ 6,\ 6,\ 4 .
\]
For the lower bound on free rank use cyclic base change of the four
characteristic-zero points at 431. See the \href{https://arxiv.org/pdf/1310.5385\#page=1}{local base change rules of Şengün--Tsaknias, \S{}1}

and the \href{https://www.famaf.unc.edu.ar/~apacetti/papers/curves.pdf\#page=4}{weight-two cohomological identification in Cremona--Pacetti}.
At 431 both places are split and the conductor exponent stays one.
Unramified parameters remain unramified at seven. Neither a self
twist nor an identification by the quadratic twist of \(F\) is
possible since that twist introduces ramification at seven.
Thus the four cuspidal base changes are distinct and all have
the stated residual system. This exhausts the four liftable classes
at precision eight. The coefficient sequence now gives exactly the
displayed elementary divisors. A model over \(W\) consists of four
free terms in each degree and one differential \(2^j\) from degree
one to degree two for each cyclic summand of that order.

There is no further local splitting. On the 32-dimensional binary
space the thirteen residual differences generate a nilpotent ideal
of fourth power zero. Their common kernel has dimension four.
The simultaneous commutant has dimension 39 and restricts to
scalars on that kernel, as checked by solving the commutation
equations. Any nonzero invariant direct summand meets the kernel,
so a commuting idempotent is zero or one. Duality and Nakayama
detect any further Hecke summand in degree one modulo two. The
rank-four base changes identify the residual system on this
unique block. The two dyadic operators differ by a map of rank 18
on that binary space.

\paragraph{The image and the invisible maps.} For these cohomology groups
the ambient Ext ideal of the finite precision theorem is
\[
  C_2^{72}\oplus C_4^{16}\oplus C_8^8\oplus C_{16}^8\oplus C_{128}^8 .
\]
It is essential to retain its off-diagonal action on coefficients.
Here the map from the derived Hecke image to the integral
cohomology image is injective for a separate reason. A pure
Ext endomorphism dualises to a map from the free quotient of
\(H^2\) into its torsion. In the split model this is the isomorphism
\[
 \operatorname{Ext}^1_W(N,M_1)
 \simeq\operatorname{Hom}_W(M_1^\vee,\operatorname{Ext}^1_W(N,W)).
\]
A nonzero such map is visible on the dual cohomology, hence a
self-adjoint pure Ext element is zero. This applies to every
polynomial in the commuting self-adjoint operators. It does not
supply a Hecke-equivariant splitting. Similarly at precision eight
perfect duality over the self-injective ring \(W/256\) makes the
action on degree one alone faithful on the simultaneous image.

In the Smith coordinates the checker computes \(X_{ij}\) from
the image of \(Y_j\) modulo \(m_j=2^{\min(s_j,8)}\), expanding
in the unscaled \(Y_i\) by inverting a unit minor. One has
\(m_j\mid m_i X_{ij}\). Thus the action on the actual generators
\((256/m_j)Y_j\) has entries \(m_iX_{ij}/m_j\bmod m_i\).
Ordinary matrix products with column reductions give composition
in unscaled coordinates. To test equality embed each matrix
additively as \(X\,\mathrm{diag}(256/m_j)\bmod256\).
Left multiplication in this embedding is ordinary matrix
multiplication. The checker verifies the inverse maps onto the
projected summand with the divisibilities in both directions.

The last four projected columns lift through precision 15.
Their reductions at eight span the reduction of \(H^1(C)\),
since \(15-8=7\) kills the torsion in the coefficient sequence.
On these four columns the generated algebra modulo two has
dimension four. In characteristic zero it acts diagonally on
the four base changes. The rank is therefore four and the image
on the free lattice is saturated, by the four independent
reductions. The adjoints give the same saturation on both free
quotients together. Thus \(s=7,a=0\) in the finite precision
theorem and the simultaneous image is exactly \(T^\circ/256\).

Starting at the identity, adjoin products with the thirteen
operators while the additive span grows, using binary Smith
pivots in the embedding above. The resulting image has length
86 and the following cyclic multiplicities.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
exponent \(j\) in \(2^j\) & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8\\
\midrule
multiplicity & 17 & 5 & 2 & 2 & 0 & 1 & 1 & 4\\
\bottomrule
\end{tabular}
\end{center}

The action at precision one has dimension 32, so detects the
entire reduction of this algebra. The dimensions of successive
radical powers are \(32,31,24,9,0\). Choose 32 products independent
at precision one. They generate by Nakayama. For their embedded
matrices take successive inverse images of divisibility by
\(2^j\) through \(j=7\) on the coefficient lattice. Divide the
resulting matrices by 128 and reduce modulo two. Their span
has dimension 32 and left multiplication by all thirteen residual
differences gives a span of dimension 29. This gives
\(32-29=3\) generators for the kernel of two at precision eight.
Restricting to the kernel on the four free columns removes the
four order-256 summands' elements of order two, by saturation.
What remains is exactly \(T^\circ[2]\), since the torsion exponent
divides 128. Its radical layers have cumulative dimensions
\(28,26,19,4,0\), giving \(28-26=2\) generators. \(\square\)

\subsubsection{What does match modulo two}

There is a check stronger than agreement of Hilbert functions with
an upper bound. Let each operator denote its residual difference
in the cotangent space of \(T^\circ/2\). The field calculator reads
the eleven odd traces in list order as
\[
 b,\ a+b+x,\ a+x,\ 0,\ c,\ a+x,\ a+b+x,\ 0,\ 0,\ x,\ x+y .
\]
For a three-cycle the derivative of trace is the sum of all three
coefficients, read on its cube. For a transposition it is the sum
of the exchanged coefficients, read on its square. These are
ordinary quadratic residues at the corresponding primes of \(K\).
The mark at \(1-o\) contributes \(z+x+y+c\), that at \(o\)
contributes \(h+x+c\). The order matters since \(2o+1\equiv7\)
at \(1-o\). The operator calculation in \texttt{traces\_and\_minors} verifies
these linear dependencies and the twelve minors and tame square
modulo the radical cube. The resulting seven variables generate,
and equality of dimensions identifies the \emph{associated graded of
the selected image modulo two} with the displayed homogeneous
upper algebra. This test does not construct a global Galois lift.

\subsection{The integral obstruction}

\begin{theorem}[Failure of the split marked comparison at 431]\label{th:obstruction431}
For the effective complex and local conditions above there is
no integral isomorphism \(R_F\simeq T\). This holds also for any
intermediate Hecke image containing \(T^\circ\) on this same
complex. In particular a derived comparison inducing that
degree-zero identification is impossible.
\end{theorem}

\paragraph{Proof.} Any such image has reduction of dimension at least
32 by its action on degree one modulo two. An isomorphism would
force the Galois bound to be attained. The selected operators
then already span the full reduction, and Nakayama forces the
image to equal \(T^\circ\). But at precision 256 the kernel of
two needs three generators, whereas \(S/(f,256)\) permits at most
two. Equivalently the integral kernels need two and at most one,
respectively. This contradiction requires no generation conjecture
for the full image and no assumed map from the deformation ring.

If a surjection \(R_F\to T\) is constructed, the same equalities
modulo two give \(T=T^\circ\) and \(R_F=S/(f)\) with \(f\in2S\).
The kernel \(J\) of \(S\to T\) lies in \(2S\) and \(J/2J=T[2]\),
so it needs exactly two generators. The length test must fail,
with \(\operatorname{length}(R_F/256)\ge87\) against 86. This
isolates an extra integral relation even in that case. \(\square\)

Run the three calculations from the replay directory with
Sage 10.9, PARI/GP, g++ and M4RI. No precomputed Hecke table is read.

\begin{verbatim}
sage -python check_bianchi_431_galois.py
sage -python check_bianchi_431.py
python3 check_bianchi_coefficients.py
\end{verbatim}

The remaining arithmetic question
is whether the full image carries the specified marked representation
at all, and whether a compatible nonfree action exists \emph{through
a proper quotient}. The obstruction does not rule out such an
action. It concerns this minimal marked problem and effective level,
without any conclusion about other Bianchi levels or modified
deformation conditions.

\section{Counting integral relations over two imaginary quadratic fields}\label{sec:bianchi-relations}

At the restriction of the level-431 representation, the minimal marked integral
comparison fails over both \(\mathbb Q(\sqrt{-7})\) and
\(\mathbb Q(\sqrt{-31})\). A single count detects both failures.
At sufficient precision the selected Hecke algebra needs \emph{one more relation}
than the Galois problem allows. At discriminant \(-31\), four dimensions of
the reduced algebra disappear on cohomology with binary coefficients. The
calculation below keeps them.

Use \(W=\mathbb Z_2,\ k=\mathbb F_2\), the effective projective
\(\Gamma_0((431))\), trivial central character, and the conventions of
\hyperref[th:excess]{the split Bianchi comparison}.
Write \(R\) for the classical marked ring with cyclotomic determinant,
tame transvections with variable quotient signs at both level primes and
the two separate finite flat ordered ordinary units at two. Write \(T\)
for the image in the derived category of the localised integral complex,
including the spherical operators and the normalised signs.
The computations concern a specified subalgebra \(U\subset T\).
In the table \(e\) is the relative embedding dimension,
\(n\) the exponent in the precision \(2^n\), and \(\mu\) counts module
generators over the relevant local algebra. Write \(C_d=\mathbb Z/d\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Invariant & \(-7\) & \(-31\)\\
\midrule
Class numbers of base and relative cubic & 1, 2 & 3, 3\\
\(e(R)=e(U)\) & 7 & 6\\
Upper length of \(R/2\), attained by \(U/2\) & 32 & 18\\
Dimension of the image on \(H^1(C\otimes^{\mathbf L} k)\) & 32 & 14\\
\(n\), length of \(U/2^n\) & 8, 86 & 7, 58\\
\(\mu(U[2]),\ \mu((U/2^n)[2])\) & 2, 3 & 5, 6\\
Minimal relations of \(U/2^n\) over \(W[[X_1,\ldots,X_e]]\) & 16 & 15\\
Upper bound for \(R/2^n\) over the same base & 15 & 14\\
\bottomrule
\end{tabular}
\end{center}

The first column uses the \hyperref[th:twodegree]{earlier field and symbol calculation}
and a new relation count. The second uses its own field and symbol inputs.
Neither column assumes a Galois representation with Hecke coefficients.

\subsection{A test by counting integral relations}

\begin{theorem}[Relation obstruction]\label{th:relationtest}
Suppose the two split dyadic local
rings are as in the three-socle-class theorem~(\xref{I.2}{th:threeclasses})
and the \hyperref[th:excess]{one-excess-equation hypotheses}
hold. For \(n\ge1\), put \(V=U/2^n\), where \(U\) is a finite local
\(W\)-algebra of residue field \(k\) acting in a commutative image \(T\)
of the same kind. Suppose

\begin{itemize}
\item \(U/2\to T/2\) is injective and \(\dim_k U/2\) reaches an upper
  bound for \(\dim_k R/2\).
\item For a minimal set \(v_1,\ldots,v_e\) of relative algebra generators
  in the maximal ideal of \(V\),
  \[
       \dim_k H_1(2,v_1,\ldots,v_e;V)> e+8 .
  \]

\end{itemize}
Then \(R\) is not isomorphic as a \(W\)-algebra to \(T\) or any intermediate
image. For integral \(U\) the analogous threshold is \(e+7\).
\end{theorem}

\paragraph{Proof.} Equality forces the intermediate image to equal \(U\) by
Nakayama. The ambient product of the two framed rings with \(g\) smooth
variables has \(14+g\) variables and twelve minors. The global problem
adds \(9+g\) equations. If its relative embedding dimension is \(e\),
eliminate \(14+g-e\) independent linear parts in the regular ambient ring
by formal substitution. This costs that many equations, leaving at most
\(e+7\). Reduction modulo \(2^n\) adds at most one. For a minimal
presentation \(\Lambda=W[[X_1,\ldots,X_e]]\twoheadrightarrow V\)
with kernel \(I\), Koszul homology on \(2,X_1,\ldots,X_e\) computes
\(\operatorname{Tor}_1^\Lambda(k,V)=I/\mathfrak m_\Lambda I\).
Any two minimal generating tuples are related by substitution invertible
on the relative cotangent space, hence by a formal automorphism.
The same reasoning works integrally. \(\square\)

For computation write \(L=\operatorname{length}_W V\). The first
differential has image of length \(L-1\). If the six or seven
multiplications and multiplication by two are \(M_i\), the second
differential has columns with \(M_j\) in row \(i\) and \(-M_i\) in row
\(j\) for \(i<j\). Thus the test counts \(eL+1-\operatorname{length}(\operatorname{im} d_2)\).
The image lengths are 587 and 334, respectively. All lengths here count
binary digits. In both examples \(U\) has an augmentation to \(W\) by a
rational base change at 431. Centering the variables at that point makes
\(I\subset(X_1,\ldots,X_e)\) in the integral presentation. Then \(2^n\)
adds exactly one minimal relation, by evaluation at zero and cancellation
of \(2^n\) in \(W\). The integral counts are therefore 15 and 14.

\subsection{The arithmetic contribution to the count}

\begin{proposition}[Varying the base]\label{th:varybase}
Let \(F\) be imaginary quadratic of odd class number with 2 and
431 split. For the restriction of the same level-431 representation put
\(K=F(r)\), \(r^3-r-8=0\), and \(\rho_K=\dim_k\mathrm{Cl}(K)[2]\).
With the same marks one has
\[
                        e(R)=6+\rho_K.
\]
If the special fibre is finite the integral relation bound is
\(13+\rho_K\), and at finite precision it is \(14+\rho_K\).
\end{proposition}

\paragraph{Proof.} The quadratic resolvent is ramified at 431, so the residual
image remains \(S_3\). Use the trace-zero permutation basis
\(E_{12},E_{21},I+E_{12}+E_{21}\).
By Shapiro, the allowable square classes have even valuation except at
the simple primes of \(K\) over 431. Indeed the tame trace reads the
inertia square at the exchanged pair. Vanishing of this bit suffices
at first order by the transvection basis. At two the finite flat test
gives unit classes, with no further linear restrictions by the framed
minor presentation.

The kernel of all valuation parities has dimension \(3+\rho_K\) by
the square-class sequence: \(K\) has three complex places, unit rank
two and one root-of-unity direction modulo squares. Both simple-prime
parities are available independently. For each level prime of \(F\)
take a generator of an odd principal power. In \(K\) its valuation
at the ramified prime is even and that at the simple prime is odd.
Conjugation by a trace-one matrix removes one direction, the class of
\(-431\), as in the \hyperref[th:finite431]{split calculation}.
The two ordinary marks each supply one further direction. Thus the
count is \(3+\rho_K+2-1+2\). The odd base class number ensures tame
detection of the dual invariants, giving the asserted bounds by the
relation obstruction. \(\square\)

\subsection{Field calculation at discriminant minus 31}

\begin{proposition}[Six tangent directions]\label{th:sixtangent}
For \(F=\mathbb Q(\sqrt{-31})\)
the relative embedding dimension of \(R\) is six and
\(17\le\dim_k R/2\le18\). If the upper bound holds,
\(\mu_R(R[2])\le5\).
\end{proposition}

\paragraph{Proof.} Put \(o=(1+\sqrt{-31})/2\), \(K=F(r)\) with \(r^3-r-8=0\).
The two roots of \(o^2-o+8=0\) at 431 are 206 and 226.
The element \(\pi=19+2o\) generates the first prime. Two splits, and
the rational cubic has three dyadic embeddings. Its quadratic resolvent
is distinct from \(F\), so the image remains \(S_3\). The certified
class groups of \(F,K\) are both \(C_3\). The odd base class number
gives the needed injectivity on dual invariants. As in the
\hyperref[th:finite431]{rank-four quotient},
ramification at 31 makes restriction injective on the rational marked
functor, giving the rank-four base quotient.

The preceding proposition gives six directions. Use coefficients
\((a+x+y,b,x,y)\) on \(-1,\pi\) and the two fundamental units in the
checker \texttt{check\_bianchi\_31.py}, and keep
both ordinary marks.

In order \(2r+1=1,3,7\bmod8\), the residue triples are

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
\(2o+1\bmod8\) & \(-1\) & \(\pi\) & first unit & second unit\\
\midrule
1 & 777 & 333 & 573 & 753\\
3 & 777 & 555 & 573 & 753\\
\bottomrule
\end{tabular}
\end{center}

Read residues \(3,7\) for reciprocity at \(-1\), and \(3,5\) for
reciprocity at 2. Calling the two diagonals after subtracting the
ordinary mark \(z,h\), this gives
\[
 L=\begin{pmatrix}a+b&x&z&y\\y&a+b&x&z\end{pmatrix},
 \qquad
 M=\begin{pmatrix}a&x&h&y\\y&a&x&h\end{pmatrix}.
\]
The marks have shifts \(z+b+x+y,h+b+x+y\). At the ramified primes of
\(K\) remove powers of \(-431\) before taking quadratic residues.
The sign shifts are \(a+b,a\). The two first minors sum to \(b^2\),
so it suffices to add \(a^2\). The initial algebra from these thirteen
quadrics has Hilbert function \((1,6,9,2)\). This proves finiteness,
hence the one-excess-equation calculation applies.

There are \(8+g\) independent linear cuts. After these, the actual
square equation for the second sign has leading term \(a^2\), independent
of the minors. Its coefficient on the last cut must be a unit, so
it can replace that cut. In the regular six-variable ambient ring
modulo two the thirteen equations now have twelve independent quadrics.
No additional quadratic is possible. Only one independent combination
has order at least three. In degree three this can remove at most one
of the two remaining classes, since all other cubic consequences are
linear multiples of quadrics. This proves the lower bound.

Here is why the cyclic torsion argument at discriminant \(-7\) needs
modification. Retain one linear cut \(f\) until last. Extend the tangent
space by a direction with coordinate \(t=\operatorname{in}(f)\), replacing
the columns of \(L,M\) by
\[
 \begin{gathered}
 ((a+b+t,y),(x,a+b+t),(z,x+t),(y+t,z)),\\[2pt]
 ((a+t,y+t),(x+t,a+t),(h+t,x+t),(y,h+t)).
 \end{gathered}
\]
Such a direction exists in the ambient tangent space since the framed
entries are independent there. It is transverse, for instance the two
upper inertia entries differ by \(t\). Choose the other linear cuts
to vanish on it. Lift the sign shift with zero additional coefficient
of \(t\) by adding a multiple of \(f\). Its square equation still
replaces the nonlinear cut. Let \(S\) be the quotient before imposing \(f\).

The initial minors in these seven variables together with \(a^2\)
give a finite graded algebra \(D\) of length 32. In fact
\(\operatorname{gr}(S/2)=D\). To see this, the tangent cone of each
framed input modulo two has the trace-zero homogeneous minors.
The homogeneous quotient is free over the four linear parameters of
P10.1 on the same four basis elements. Reduction by the four
parameters gives \((1,3)\), hence graded
generation. Independence follows directly by taking initial forms
in the triangular parametrisation in P10.1. With \(s\) in the
coefficient field the parameters map to \(t,u,vs^2,us^2+v\) and
the basis to \(1,us,us^2,vs\). Writing \(w=us^2+v\), the fourth-degree
expression \(vs^2=us^4+ws^2\) gives independence by degrees modulo
four over \(k(t,u,w)\). Thus no extra initial relation occurs.
Taking both factors and the smooth variables gives a Cohen--Macaulay
cone. The \(7+g\) linear cuts and the quadratic sign equation are a
homogeneous parameter sequence on it by the finiteness just checked.
Successive regular initial forms give the claimed equality and the
integral cuts together with two are parameters. Thus \(S\) is finite
free over \(W\).

If the length reaches 18, the associated graded of \((0:f)_{S/2}\)
is \((0:t)_D\) by inclusion and equality of dimensions, both 18.
The latter module has successive radical dimensions \(18,13,7,0\)
by multiplication in \(D\), so five generators suffice after lifting.
The sequence for multiplication by two on \([S\xrightarrow{f} S]\)
surjects \((0:f)_{S/2}\) onto \(R[2]\). This proves the assertion.
In particular the number five on the Hecke side does not by itself
give a contradiction. \(\square\)

\subsection{The integral calculation with three cusp classes}

\begin{proposition}[The effective 431 complex at discriminant minus 31]\label{th:effective31}
The localised complex is perfect and self-dual with shift \(-3\).
Its nonzero integral cohomology and the additive structure of the
selected image are
\[
\begin{aligned}
 H^1 &= W^4,\\
 H^2 &= W^4\oplus C_2^6\oplus C_4^2\oplus C_{16}^2\oplus C_{64}^2,\\
 U &\simeq W^4\oplus C_2^8\oplus C_4^2\oplus C_8\oplus C_{16}
                \oplus C_{32}\oplus C_{64}.
\end{aligned}
\]
Here \(U\) is generated by the spherical operators below. It contains
both level involutions. Its reduction has Hilbert function \((1,6,9,2)\).
The two generator counts in the table are five and six.
\end{proposition}

\paragraph{Proof.} We give details of the change of field, in particular the
integral symbol presentation and the use of nonprincipal ideals. For
the characteristic-zero conventions see
\href{https://arxiv.org/pdf/2502.00141\#page=6}{Cremona--Thalagoda--Yasaki, \S{}\S{}2--3}.
Their odd class number argument recovers the trivial-character
eigensystems on the principal component. Here the class group acts by
central translation, permuting determinant components by the square map.
This is simply transitive, so evaluation on the principal component
identifies invariant cochains with the cochains there, with inverse
given by translation. The central correction is essential for the
two nonprincipal dyadic operators.

\subsubsection{Boundary, stabilisers and duality}

The cubic is irreducible at three and three is inert. Localise first at
\(T_{(3)}=1\bmod2\). The determinant-one projective group at this level
is torsion-free since \(-1,-3\) are nonsquares at 431. Each of the
three cusp classes splits into four cusps by the two level flags.
Indeed write the integral lattice in the cusp frame as a sum of
invertible ideals using the saturated cusp line and its projective
quotient. The translation ideal maps onto both residue coordinates
by the Chinese remainder theorem in that frame. Thus at each prime
there are just the fixed and moving flag orbits. This also supplies
the two translation orbits at three. The correspondence at three
preserves the ideal class and the flags, since the elementary divisor
at three is principal and the level is prime to three. Upon return,
the scalings of the line and quotient ideals are \(3,1\) or \(1,3\)
up to units. Both ratios act identically modulo two on the translation
lattice. With transfer degrees one and nine, the sum is zero on the
associated graded of boundary cohomology, killing it after localisation.

For the determinant quotient of order two the fixed axes again join
cusps. Their endpoint-preserving centralisers act by units on the two
eigenideals, hence projectively by at most the same involution.
An endpoint interchange would enlarge a finite point stabiliser.
For a stabiliser \(s\) the two fixed sheets at three are still given
by \(1+2(1\pm s)/2\), integral of determinant three, preserving the
two flags and fixing the endpoints individually. Thus the fixed interval
Tate argument in \hyperref[th:twodegree]{Boundary and stabilisers}
applies to the absolute and relative complexes. The other sheets cancel
in pairs. After localisation the norm is an equivalence, giving
perfectness and the stated duality. There are no constants, and the
coefficient sequence and duality leave just degrees one and two with
degree one free. The reverse spherical correspondence is obtained by
the adjugate, with the same content and determinant ideal. The central
character is trivial. The two normalisers square to scalars modulo level
elements. These correspondences are therefore self-adjoint. In particular
the pure Ext ideal of the ambient derived endomorphisms has additive
group \((H^2_{\rm tors})^4\). Its intersection with the image is zero
by duality as in \hyperref[th:precision]{the finite precision argument}.
The action on coefficients must still include the maps between free
and torsion coordinates.

\subsubsection{A presentation that retains even stabilisers}

With coefficients \(W/2^j\), relative degree one is equivariant Hom
out of the augmentation kernel on the set of cusps in \(\mathbb P^1(F)\).
This follows by applying derived Hom to the augmentation sequence,
using Shapiro on the cusp orbits and their stabilisers. In particular
one must impose \(2v=0\) when an edge is identified with its reverse.
Induce to the full group and index values by bottom rows in
\(\mathbb P^1(\mathbb F_{431})^2\) at \(o=206,226\).

Here are verification details for the finite presentation. The
\href{https://github.com/JohnCremona/bianchi-progs/blob/437ebc5526c2df3b0b0e1d8a7ee48d0bd550396b/code/geodata/geodata\_31.dat}{discriminant-31 geometry data of bianchi-progs}
suggest the centres. The checker verifies the cells and cycles using
field arithmetic. For a primitive pair \((a,c)\) use the hemisphere
centred at \(a/c\) of squared radius \(1/N(c)\). The cell of infinity
in the highest-cusp decomposition is above these hemispheres. Use
all integral translates of 0 and the positive and negative entries
in this list, numbered \(1,2,\ldots,12\) in pairs:
\[
 (1+o)/3,\quad 3/(o-1),\quad 3/o,\quad (1+2o)/4,
 \quad(1+2o)/(o-4),\quad(2o-3)/(3+o).
\]

For each centre, the region where its height squared dominates is
given by affine inequalities in the horizontal coordinates. Include
the four translates by \(\pm1,\pm o\) for boundedness and every
intersecting projected disk. The centre distance is then at most two,
so the imaginary coefficient differs by less than one and the real
basis coefficient by less than three. All polygon vertices have
nonnegative height squared, so disjoint disks cannot affect the polygon,
by concavity. These polygons cover the plane by taking a maximum.
At positive vertices the squared height is at least \(2/49\). Check
\[
              |cx-a|^2+N(c)\,\mathrm{height}^2\ge1
\]
for primitive pairs with \(N(c)\le24\) by enumerating the lattice
points within one of \(cx\). At zero height \(x\) is a translate of
\(\sigma=o/2\) or \((1-o)/2\). The nonzero numerator \(2(cx-a)\)
lies in the corresponding prime over two and has norm at least four
since that prime is nonprincipal. Equality \(cx=a\) is impossible for
a primitive pair. The displayed test restricted to the face is affine,
so this proves completeness. The decomposition by all principal cusps
is locally finite in the interior since on a compact set only bounded
denominators can rival infinity.

The dual graph has principal cusps for vertices. Its relations are
reversals and the cycles about ridges: connect interior cell points by
paths, and put paths and contracting disks in general position in
hyperbolic space. Crossings of ridges give precisely those cycles.
The code follows each side midpoint through its neighbouring cells,
normalising after each crossing by the determinant-one matrix taking
the next cusp to infinity. For a sphere of centre \(q\) and lower
left entry \(c\), the new horizontal coordinate on it is the image
of infinity minus \(\overline{x-q}\,\bar c/c\). This verifies closure
and the actual endpoints.

Add edges from incident principal cells to the two nonprincipal cusp
orbits. They are represented by \(\sigma\) above since the conjugate
prime classes are inverse and distinct. Require agreement across each
incident side at a zero-height vertex. This suffices: after sending that
cusp to infinity, the incident cells tile a sufficiently high horosphere
by connected polygons with connected adjacency graph. Indeed the height
comparisons there are between weighted squared distances to lattice
points. In a fixed cusp frame the denominator ideal is discrete, and
above a compact translation parallelogram only the minimal nonzero
denominator norm can win at large height. Its translates give the
ordinary nearest-centre polygons. Thus the value of the added cusp
relative to the principal vertices is well-defined. Equivalently these
relations let one integrate every closed edge assignment to a function
on all cusps up to a constant.

Only the edges from infinity to \(0,o/2,(1-o)/2\) need be stored.
Their pointwise stabilisers are generated by negation or by negation
followed by translation by \(2\sigma\). The first edge also has the
inversion reversal. For centres 3 through 12 the zero-height corners
express the edge through a singular cusp, with both expressions required
at 7 and 8. The first pair is expressed through the triangle starting
with centre 11 and its negative counterpart. The functions
\(\mathrm{comb}\) and \(\mathrm{endpoints}\) verify these identities.
The reductions to the three representative edges respect stabilisers
since the pointwise stabiliser of a principal pair at infinity is
trivial unless twice the other endpoint is integral. After reversals,
the two corner choices and selected cycles, the signed matrix has
264380 rows and 233286 columns. Every ridge cycle is checked either
as a translated relation up to reversal or directly on \emph{all} lifted
columns at their individual precisions. This last test suffices at
every precision through 13 by Smith reduction. No assertion about a
smaller integral presentation in arbitrary precision is needed.

\subsubsection{Projection and action}

Binary conjugation exchanges the two level coordinates and the two
singular edges. On invariant variables the folded system has 132871
rows, 116859 columns and nullity 616. For a solution \(v\) first solve
for \(d=v+\bar v\) in the invariant system. Require zero on fixed
coordinates. Subtract the lift with entries \(0,d\) on each pair,
then solve for the invariant remainder. Testing the combined errors
in the second system leaves 42 more kernel vectors. The code checks
the permutation of the binary rows, the rank of the resulting 658
vectors and their original equations. The same procedure gives a
linear section on the image by correcting a particular \(d\) with
invariant kernel vectors. Retain the errors of columns that stop
lifting, as in the \hyperref[th:twodegree]{Smith calculation}.
At heights one through six the numbers lifting to the next height are
\(613,97,73,57,53,49\) before projection.

Use the primes
\[
 (3),\ (2,0),(2,1),(5,2),(5,4),(7,3),(7,5),
 (19,6),(19,14),(31,16),(101,38),
\]
where \((q,u)\) denotes \((q,o-u)\). For a principal generator use
the usual triangular representatives. Otherwise choose content
\(\mathfrak t=(2,v)\) with \(v=o\) or \(1-o\) so
\(\mathfrak t^2\mathfrak q=(4a+bv)\), and start with
\[
                 g=\begin{pmatrix}2&v\\-bv&2(a+2b)\end{pmatrix}.
\]
It has the required content and determinant since \(v^2=v-8\).
These elementary divisors determine the orbit: locally divide out
the content and take the kernel line at \(\mathfrak q\). Equal lines
give left-equivalent matrices by integrality of their ratio at all
places, and the integral determinant-one group is transitive on the
lines by elementary matrices. Translate on the right so the second
column vanishes there after content removal, using \(v/2\bmod\mathfrak q\)
or zero at the dyadic prime where \(v\) has valuation three. Right
inversion and the \(q\) translations then give all lines. In the
coset frame reindex the row by the adjugate of each representative,
as for principal symbols. Subdivide the transformed edge by descending
Ford disks. Every step strictly reduces the norm of the denominator
in a fixed fractional ideal class. The zero-height endpoints are
handled as singular edges.

For the level involution at \(\pi\) use a normaliser with bottom row
\((431,\pi)\) and determinant \(\pi\), possible by coprimality with
\(\bar\pi\). For a row \((1,x)\) at \(\pi\) take the right representative
\(\left(\begin{smallmatrix}1&x\\0&\pi\end{smallmatrix}\right)\);
for \((0,1)\) take \(\operatorname{diag}(\pi,1)\).
Multiplying the normaliser times the coset frame by the inverse of
this representative gives an integral unimodular frame with respective
rows \((0,1),(1,0)\) projectively at \(\pi\). At the other place use
the adjugate. Interchange the primes for the second sign.

The characteristic polynomial at three contains \((X+1)^{16}\)
exactly. Evaluate the complementary factor and raise to \(2^{11}\)
at precision \(128\), checking idempotence, inverse coordinates and
all order divisibilities. This selects the sixteen columns of heights
\[
                  1^6,\quad 2^2,\quad 4^2,\quad 6^2,\quad 13^4
\]
where the superscripts are multiplicities and 13 is the testing cap.
The four rational eigenpoints at 431 give four distinct cuspidal
\href{https://arxiv.org/pdf/1310.5385\#page=1}{cyclic base changes}.
The level primes split and the unramified parameters at 31 stay
unramified. Twisting by the quadratic character of \(F\) ramifies
there, ruling out identifications and self twists. The characteristic-zero
cohomology comparison above gives the lower bound four. This exhausts
the liftable classes at height seven. The coefficient sequence now
gives the claimed integral cohomology. The last four projected columns
come from integral cohomology modulo 128 since they lift through
\(13=7+6\), killing the torsion contribution. Here projection commutes
with reduction by uniqueness of the primary idempotent.

On binary coefficients the differences from the residual eigenvalues
are jointly nilpotent, with common kernel dimension four. Their
commutant has dimension 25 and acts by scalars on this kernel, by
solving the commutation equations. Every nonzero summand meets the
kernel. Thus no further commuting idempotent splits the block, by
duality and Nakayama. The two dyadic operators differ by a map of rank
six there. Both are ordinary, so \(T_v=\alpha_v+2/\alpha_v\)
determines the marked unit by Hensel lifting.

\subsubsection{The two reductions of the image}

Put \(m_i=2^{\min(s_i,7)}\) for the heights above. On the unscaled
columns use matrices \(X\) reduced by column modulo \(m_j\); on the
actual generators they are \(X'= \operatorname{diag}(m_i) X
\operatorname{diag}(m_j)^{-1}\), reduced by row. Embed the additive
image by
\[
                    H=X\operatorname{diag}(128/m_j)\pmod {128}.
\]
The action on the four free columns has binary dimension four, equal
to the maximum generic rank by the four base changes. It is saturated
on the free part, including the dual by adjointness. The
\hyperref[th:precision]{finite precision theorem}
therefore identifies the matrix image with \(U/128\). Self-adjointness
and duality over \(W/128\) allow the use of degree one alone.

Start with the identity and close the additive span under the eleven
spherical matrices. The two involutions lie in the resulting span.
This is true integrally as well: adding them keeps the same saturated
free image, so equality at precision 128 implies equality by Nakayama.
Smith elimination gives multiplicities \(8,2,1,1,1,1,4\) for exponents
one through seven and length 58. Only the four free directions attain
seven. In this Smith basis the regular representation modulo two has
radical dimensions \(18,17,11,2,0\). The linear shifts in the stated
operator order are
\[
 b,\ z+b+x+y,\ h+b+x+y,\ b,\ b,\ 0,\ 0,\
 a+x+y+b,\ a+x+y,\ x,\ y .
\]
On the field side these use the sum on a three-cycle and the reading
on the exchanged pair on the square of a transposition. On the
matrix side the checker verifies the dependencies, the two sign shifts
and all the quadratic initial relations modulo the radical cube.

For the kernel of two multiply each Smith basis vector of order
\(2^j\) by \(2^{j-1}\) and divide its embedded entries by 64 to
obtain binary matrices. Left multiplication is by \(X\bmod 2\).
The resulting module has radical dimensions \(18,12,3,0\).
Its kernel on the free columns has dimensions \(14,9,3,0\).
Indeed the latter removes precisely the four free contributions
since the free image is saturated and the torsion exponent divides
64. These are the two claimed generator counts. \(\square\)

\subsection{Why the full comparison fails}

\begin{theorem}[Persistence at the split level]\label{th:persist431}
For both fields the
minimal marked comparison \(R\simeq T\) fails. This holds for every
commuting intermediate image containing the specified \(U\).
\end{theorem}

\paragraph{Proof.} For discriminant \(-7\) take the thirteen operators in
\hyperref[th:obstruction431]{the original calculation}.
The binary action already detects \(U/2\), so its inclusion into \(T/2\)
is injective. For \(-31\) the binary action loses four dimensions.
We check that none of them is divisible by two even in the commuting
image at precision 128.

Indeed, take the four rows \(H_i\) representing a basis of the kernel
of \(U/2\) on binary coefficients, in the additive embedding above.
If \(2Z=\sum c_iH_i\) in the embedding, allowing arbitrary lifts of
these classes only changes \(Z\) by an element of \(U/128\).
Each \(H_i\) can be divided entrywise by two, and any solution is
\(\sum c_i H_i/2+64D\) with \(D\) binary. Ignore any order
restrictions on \(D\). Commutation with an operator requires
\[
        XD-DX'=-\sum_i c_i(XH_i-H_i X')/128\pmod2.
\]
Use the actual integral representatives before dividing, with the
input matrices on opposite sides in their respective conventions.
On the left
the simultaneous linear map has rank 230. Adjoining the four right
sides raises it to 234. This excludes every nonzero combination.
In particular \(U/2\hookrightarrow T/2\), without assuming generation
by the selected operators. Applying the relation obstruction to the
two columns proves the result. \(\square\)

One can see when the count first detects the obstruction. For \(i=1,\ldots,n\)
truncate each cyclic order \(2^j\) in \(U/2^n\) to \(2^{\min(i,j)}\)
and use the same multiplication matrices on the quotient. The counts
for \(U/2^i\), in order, are
\[
  \begin{array}{c|rrrrrrrr}
  -7 &14&15&15&15&16&16&16&16\\
  -31&13&14&14&14&14&15&15&
  \end{array}.
\]
Thus any surjection \(R\to T\) would force \(T=U\) and a nonzero
kernel already after reduction modulo 32 and 64 respectively.
This follows by the same dimension argument and the strict relation
inequality at those precisions. Earlier counts alone cannot decide
equality. These are quotients of the integral image. An action
computed only on cohomology at a smaller precision can lose classes.

The argument distinguishes three inputs. Class groups and local
square classes determine the tangent dimension and the initial
length bound. The split dyadic presentations and global equation
count bound the number of integral relations relative to that
dimension. Torsion in degree two and the integral action determine
whether the image violates this bound. The change of cubic class
number eliminates the earlier cyclicity test but preserves the excess
of one relation. This is a sufficient obstruction. Passing the test
does not construct a comparison. The computations give exact counts
for \(U\). Appendix~\ref{sec:bianchi-full} proves \(T=U\)
independently of the marked conditions. A marked map
through a proper quotient, or a derived action through such a map,
remains a separate question.

\subsection{Replay and scope}

From the extracted archive
use Sage 10.9 with PARI/GP, g++ and M4RI.

\begin{verbatim}
OPENBLAS_NUM_THREADS=3 sage -python replay/check_bianchi_31.py --both
sage -python replay/check_bianchi_431_galois.py
\end{verbatim}

Omitting the flag runs only discriminant \(-31\). The flag recomputes
the other field's symbol matrices with its existing solver and applies
the same relation count. The new computation uses that solver's PLUQ
wrapper with eight entries per row. The largest floating-point products
are exact integer sums bounded by \(658(27\cdot128)^2<2^{53}\).
No analytic class-number assumption or precomputed Hecke table enters.
These are internal proofs and calculations. The most useful checks for
a second reader are the nonprincipal cusp incidences, the use of
fixed sheets at three and the two different matrix conventions in the
division test.

\section{Two ordinary units over a common Bianchi trace algebra}\label{sec:bianchi-marks}

The \hyperref[th:persist431]{relation obstruction}
rules out integral equality at both split examples. Two questions remain
distinct. Can the two ordinary units be adjoined independently over
the same Hecke traces? Can one realise those traces by a single
global representation? We answer the first for the computed rings,
and reduce the second to a problem on the trace algebra. We also obtain
an integral comparison with torsion on the locus of rational underlying
representations, and a full special-fibre presentation of the Galois
ring at discriminant \(-31\).

\hyperref[th:alloperators]{Each operator in the original lists}
matches on explicit binary quotients of dimensions 24 and 17.
At minus thirty-one this last check loses only one line.

The \hyperref[th:missing31]{conditional kernel theorem}
is sharper there. Any marked surjection to the full image would
kill exactly one binary socle class. The map of rings first
fails to be injective modulo \(64\).
At \hyperref[th:markseven]{minus seven} the same method
separates two possible sizes. Neither conclusion assumes an
integral comparison in the proof of the unconditional results.

\subsection{The four rings}

Take \(F=\mathbb Q(\sqrt{-d})\), \(d=7,31\), and the restriction
of the binary level-431 representation. Work with the effective
constant-coefficient complex of the \hyperref[th:persist431]{two calculations}.
Write \(W=\mathbb Z_2\), \(k=\mathbb F_2\).

\begin{itemize}
\item \(R\) is the minimal marked deformation ring, with determinant
  cyclotomic, variable tame signs and separate finite flat ordered
  ordinary units \(\alpha_1,\alpha_2\). Its trace algebra is \(C_R\).
\item \(T\) is the full commuting Hecke image in the derived category.
  \(U\subseteq T\) is generated by the specified spherical list
  at \hyperref[th:twodegree]{minus seven}
  or \hyperref[th:effective31]{minus thirty-one}.
  The latter includes both signs in its span. At minus seven the
  list has no level involutions. Write \(C\subseteq U\) for the
  algebra generated by the \emph{odd spherical} entries of the list.
  Use \(\beta_i\) for the unit root of \(X^2-T_{v_i}X+2\).
\item \(B\) is the full integral rational block at 431, with trace
  algebra \(A\). By the rational comparison~(\xref{I.1}{th:primenormal})
  the corresponding rational marked ring is \(B\), free of rank
  four. Its reduction has square-zero radical of dimension three.

\end{itemize}
The rational quotient of each Bianchi problem keeps the two
places \emph{separate} until the very last operation. Define
\[
             P=B\otimes_A B,\qquad
             U_i=C[\beta_i],\qquad K_i=(C:\beta_i)
             =\{c\in C:c\beta_i\in C\}.
\]
All tensor products of these finite algebras are already complete.

\begin{theorem}[Comparison on rational traces]\label{th:marktrace}
Restriction and base change give surjections \(C_R\to A\)
and \(C\to A\). There are canonical isomorphisms
\[
 \boxed{ R\otimes_{C_R} A\ \simeq\ P\
            \simeq\ U\otimes_C A },\qquad
                 U_1\otimes_C U_2\xrightarrow{\sim} U .       \tag{BM1}
\]
The two marks on the middle ring are the two copies of the
rational ordinary unit \(\alpha\). If \(e=1\otimes\alpha-\alpha\otimes1\),
then
\[
       P=B[e]/(\mathfrak m_A e,e^2)
       \simeq B\oplus (B/\mathfrak m_A B)e,\qquad
       B/\mathfrak m_A B=k[\varepsilon]/(\varepsilon^2).
                                                               \tag{BM2}
\]
Thus the comparison retains a length-two binary ideal killed
by two, including a nonzero product of the old unit shift with the
difference of the marks. Equating the marks recovers the free
quotient \(B\). There is a genuine marked representation over
\(P\). Its away traces are restricted rational traces. Appendix~\ref{sec:bianchi-full}
extends this assertion to \(T\) by proving \(U=T\).
\end{theorem}

\subsubsection{Separating marks}

We give the general argument also for more than two marked
places with the same local equations. Use absolute irreducibility
and a fixed global slice as in the
framed calculation P10.1~(\xref{I.2}{th:threeclasses}).
The underlying representation can be taken over the trace algebra.
Indeed choose four residual group matrices forming a basis and
invert the Gram matrix of their trace pairing. The resulting span
over the traces is closed under multiplication and contains every
group matrix. Lift a rank-one idempotent and split the resulting
matrix algebra by its two-dimensional column module. The tame
transvection recovers each level sign there. Finite flatness
descends to the smaller coefficients. At finite precision take
the stable submodule and its quotients, using closure and quotient
of finite flat group schemes. For a finite local subring one
can first reduce the larger ring far enough to retain any given
finite quotient of the subring, by the induced adic topology.
Changing coefficient rings in the other direction uses quotients
of finite direct sums. These are the descent arguments in P10.1.

At a dyadic place write \(H=\rho(\tau)-1\), \(G=\rho(F_v)\)
for the reciprocity lifts of \(-1,2\). The conditions of P10.1 give
\[
  \operatorname{tr}H=-2,\quad
  \operatorname{adj}(H)(G-\alpha_v I)=0,\quad
  \alpha_v^2-\operatorname{tr}(G)\alpha_v+1=0.                 \tag{BM3}
\]
In particular the ideal \(J_v\) of the entries of \(H\) contains
2, and \(J_v\alpha_v\) lies in the underlying trace ring. The
entries of the adjugate are the same entries up to permutation
and signs. For modules over the trace ring, adjoining this mark
therefore adds at most a quotient of \(C_R/J_v\).

Globally \(R\) is generated by the traces and marks. In fact
\[
              \bigotimes_{C_R,v} C_R[\alpha_v]\simeq R.        \tag{BM4}
\]
To see injectivity take maps from the individual algebras to a
common local Artin algebra agreeing on \(C_R\). They give the
same underlying representation in the chosen frame. Each pair
satisfies its own ordered equations by restriction from \(R\).
The global unramified and tame conditions are unchanged and
finite flatness descends as above. Thus the representation with
all these marks solves the simultaneous problem. The resulting
map out of \(R\) induces the original maps by generation.
This proves the claim on Artin tests. This argument requires
that the mark at one place does not enter the conditions at another.

For the rational ring the unmarked relative tangent has dimension
two. Indeed the unit classes are generated modulo the scalar
coboundary by \(-1\) and the cubic unit, and the two inertia
readings are independent at 431, as in the rational prime-level calculation linked above.
More explicitly, a tangent on the trace subring gives a finite flat
unmarked lift by descent, detected up to equivalence by its traces.
Conversely the unmarked image of the marked tangents already has
dimension two. The inertia entries span
\(\mathfrak m_A/(2,\mathfrak m_A^2)\), and their trace supplies 2,
so \(J_2=\mathfrak m_A\). The mark is independent at first order.
Hence \(B/A=k\), since \(B=A+A\alpha\) by (BM3). The fibre over
\(k\) is exactly the dual numbers. Tensor with \(B\) using the
first factor. Multiplication splits off \(B\), and the quotient
by this copy is \(B\otimes_A(B/A)\) by right exactness. This proves
the additive assertion of (BM2). The equation for the difference
of the two roots gives \(e^2=(\operatorname{tr}G-2\alpha)e=0\)
since \(\operatorname{tr}G\in\mathfrak m_A\) and \(2\in\mathfrak m_A\).

Restriction is onto \(B\) on rings by the
\hyperref[th:finite431]{rank-four quotient}.
In particular \(C_R\to A\) is onto because the restricted Galois
group surjects onto the rational group unramified outside
\(2,431,\infty\). After fixing this trace map, the underlying
representation is the restricted one by the matrix argument.
Over every Artin test ring the two dyadic restrictions are the
rational restriction, up to conjugacy. Thus one may choose the
two rational marks independently, giving exactly the left
isomorphism of (BM1). Equivalently, (BM3) bounds each single-mark
base change by \(A\) and one additional residual generator,
and it already maps onto \(B\).

\subsubsection{Integral presentation of the selected images}

Use \(n=8\) at minus seven and \(n=7\) at minus thirty-one. Write
\(V=U/2^nU\) and \(C_n\) for the image of \(C\) in \(V\).
In particular \(C_n\) is not defined by taking \(C/2^nC\).
We use the integral action including the torsion columns in
\hyperref[th:precision]{the finite precision test}.
The action of \(U\) on the free part identifies its image with
\(B\). Indeed all eigenvalue lists there come from the four
rational base changes, so the generated order is inside \(B\).
Its reduction on the free columns has dimension four, forcing
equality by Nakayama. It is saturated in the free endomorphisms.
Any further commuting Hecke operators in \(T\) have the same
free image by the same four eigenlines and saturation. This also
gives \(T/T_{\rm tors}=B\).

On odd traces the free image of \(C\) is \(A\). All selected traces
land there. The field readings in the two calculations span the
unmarked tangent dual over the larger field, hence detect its
rational subspace by surjective restriction on groups. Thus the
induced relative cotangent vectors span that of \(A\). Nakayama
gives the assertion. This argument uses the unmarked tangent test
by unit entries, with \emph{no} Hecke-valued representation over \(U\).

Here is a finite presentation including all integral torsion.
Compute the Smith generators \(b_i\) of \(V\), orders \(2^{s_i}\),
unit coordinates \(u_i\) and multiplication coordinates \(c_{ijr}\)
by the matrix algorithm \texttt{check\_bianchi\_marks.py}.
Then
\[
 V=(W/2^n)[b_i]/(2^{s_i}b_i,\ 1-\textstyle\sum u_i b_i,\
                  b_i b_j-\textstyle\sum_r c_{ijr}b_r),\qquad
              U=B\times_{B/2^nB}V .                          \tag{BM5}
\]
The free projection in the finite formula is restriction to
the last four columns on the free block, using the same basis
as the original symbol computation. Products reduce to linear
combinations and the Smith orders certify independence.
For the pullback, lift the finite component first and correct its
free image by \(2^n\) times a lift in \(U\). The kernel is zero since
\(2^nU\) meets torsion trivially. The formula works with \(T\) in
place of \(U\) if its own finite image is used. No identification
of these two finite images is assumed.

Write \(\ell=\operatorname{length}_W\). The following table uses
the odd positions \(1,5,7,12,13\) in the minus-seven list, and
\(1,9,10,11\) in the minus-thirty-one list, numbered from one
\emph{including} the dyadic positions. The indicated generators give
the entire selected odd algebra.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Computation & \(-7\) & \(-31\)\\
\midrule
\(\ell(C_n),\ \dim C_n/2\) & 71, 25 & 53, 14\\
\(\ell(V)\) & 86 & 58\\
\(\ell(U_i/C)\), either \(i\) & 7 & 2\\
Minimal generators of \(K_i/(2)\) over \(C/2\) & 2 & 3\\
Length of the balanced tensor over \(C_n\) & 86 & 58\\
\bottomrule
\end{tabular}
\end{center}

Here are the precision and linear algebra details. In either
finite image the checker finds \(4V\subseteq C_n\), already for
the shorter odd list. Thus \(4U\subset C\) by Nakayama on the
image of \(4U\) in the quotient by that list. In particular
\(I=2^nU\subseteq 2C\), so all tests for membership in \(C\)
are exact at this precision, and \(C_n/2=C/2\).
The checker finds \(2\beta_i\in C\), and
\(C_n+(\beta_i-1)C_n\) is the whole single-mark image
by the quadratic relation: \(\beta_i+\beta_i^{-1}\in C\)
is checked by membership. No Galois representation is used
for this test.

For clarity, the single-mark quotient is read by multiplying
\(C/2\) by \(\beta_i-1\) modulo \(C\). Its kernel is \(K_i/(2)\).
The multiplication matrices show that the intersection of this
kernel with the radical square equals its product with the radical.
In the notation of the two field calculations its cotangent image
is exactly the span of the following forms in the order of the
dyadic operators.
\[
 \begin{array}{c|cc}
     &1&2\\ \hline
 -7  &(a+b+y+c,x+y+c)&(a+c,x+c)\\
 -31 &(a+b,x,y)&(a,x,y)
 \end{array}                                                 \tag{BM6}
\]
These are precisely the two inertia images. In particular the
table tests the \emph{whole} ideal modulo radical multiples, rather
than just its linear projections. In (BM6) the odd coordinates
are the field readings on the shorter lists, which are bases
of the relative cotangent by generation and the earlier
independence on \(U/2\).

For the tensor calculation start with Smith bases for the two
single-mark images in \(V\). On a basis pair the order is bounded
by the smaller of the two orders. Impose those additive relations
and the balancing rows \(cx\otimes y-x\otimes cy\) for every
generator \(c\) of \(C_n\). Smith reduction gives the last row
of the table. The product map is onto \(V\), so it is an
isomorphism at that precision. To lift this conclusion, note
that \(I\) is a common ideal of \(C,U_1,U_2,U\). In the integral
tensor product a coefficient in \(I\) times a pure tensor can
be moved successively across both factors, remaining in \(I\).
Consequently the ideal generated by \(I\) is exactly the copy
of \(I\) in the coefficient ring, on which multiplication is
injective. Reduction by this ideal gives precisely the balanced
tensor just tested. This proves the integral tensor assertion.

Finally the image of \(K_i\) in \(A\) contains 2 and its cotangent
image spans that of \(A\), by restricting (BM6) to rational
inertia. It is therefore \(\mathfrak m_A\). Each \(U_i\otimes_C A\)
is generated additively by the image of \(A\) and the mark,
whose class modulo the image is killed by \(\mathfrak m_A\).
It surjects onto \(B\) by free projection, hence is \(B\).
This proves (BM1).

\subsection{What is killed by restriction}

\begin{proposition}[Trace kernel and annihilator]\label{th:markkernel}
Put \(J=\ker(U\to P)\), \(C_{\rm tor}=\ker(C\to A)\).
Then \(J=UC_{\rm tor}\). In the following table the lists in the
first two rows start at \(i=1\) and stop just before the zero tail.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Invariant & \(-7\) & \(-31\)\\
\midrule
\(\ell(J^i)\) & 52, 37, 18, 9, 5, 3, 1 & 28, 15, 6, 2\\
Multiplicity of \(\mathbb Z/2^i\) in \(J\) & 17, 7, 0, 2, 0, 1, 1 & 6, 2, 1, 1, 1, 1\\
First vanishing power & 8 & 5\\
\(\ell(U/\operatorname{Ann}_U J)\) & 50 & 27\\
\(\mu_U(J)\) & 3 & 2\\
Image dimension in the relative cotangent space of \(U\) & 3 & 2\\
\bottomrule
\end{tabular}
\end{center}

\end{proposition}
\paragraph{Proof.} The ideal description follows from (BM1). In (BM5) let \(D\)
be the map on the free block and put \(J_n=V\ker(D|_{C_n})\).
The exact ideals in pullback coordinates are
\[
 J=0\times J_n,\qquad
 \operatorname{Ann}_U J=B\times_{B/2^nB}
          \ker\big(V\longrightarrow\operatorname{Hom}_W(J_n,V)\big),
                                                               \tag{BM7}
\]
where the displayed map is multiplication. Indeed an element
of \(C_n\) killing the free block lifts to a torsion element of
\(C\) after subtracting an element of \(2^n U\subset C\). The
torsion representative is unique. This proves both formulas.

For explicit generators, the presentation files record rows for
\(J_n\) and for the second kernel in (BM7). Form the latter by
stacking the products of each basis element with all rows of
\(J_n\), flattened in the additive matrix embedding. To solve
for a vanishing linear combination use a pivot of least valuation
\(s\), clear its column, then replace the pivot row by \(2^{n-s}\)
times itself. Track the same operations on the identity. After
clearing, the pivot coefficient must be divisible by \(2^{n-s}\),
so this keeps the entire solution space. Smith reduction of the
images gives the colength. Multiply the rows of \(J_n\) successively
by the original rows for the power lengths. The last two tests
use reduction by \(\mathfrak m_V J_n\) and projection modulo
\((2,\mathfrak m_V^2)\), respectively. These compute the integral
invariants by (BM7) and \(n>1\). As a check the total torsion lengths
of \(U\) are 54 and 30, exactly two more than the kernel lengths.

For the next map \(P\to B\), (BM2) gives kernel \((e)\), with
annihilator \(\mathfrak m_A B\oplus(e)\), square zero and one
cotangent direction. On the other side of (BM1) the kernel of
\(R\to P\) is \(R\ker(C_R\to A)\). Its image in the relative
cotangent space has dimension \(7-4=3\) or \(6-4=2\), respectively.
The power lengths in the table are \emph{only} for \(U\to P\).
\(\square\)

\subsection{Removing a possible cubic relation at minus thirty-one}

\begin{theorem}[Normalised special fibre]\label{th:fibre31}
At \(d=31\), take the following four shifted traces, using the
prime convention of the \hyperref[th:effective31]{field calculation}.
Use Frobenius traces on \(R/2\) and the corresponding operators
on \(U/2\):
\[
 b=T_{(3)}-1,\qquad f=T_{(19,14)}-1,\qquad
 X=T_{(31,16)},\qquad Y=T_{(101,38)}.
\]
Write \(\gamma_i\) for the corresponding ordinary unit. Set
\[
  1+a=\frac{(1+f)(1+Y)}{1+(1+f)X},\quad
  x=(1+a)X,\quad y=Y,\qquad
  z_i=(1+b)\gamma_i+1+x+y .
\]
In both rings these are coordinates for the same presentation.
Set \(A_1=a+b+ab,\ A_2=a\), and let \(I_2\) mean all two-row minors.
Then
\[
 \boxed{
 k[a,b,x,y,z_1,z_2]\ \bigg/\!
 \left(a^2,\ I_2
 \begin{pmatrix} A_i&x&z_i&y\\ y&A_i&x&z_i\end{pmatrix}
                 \ (i=1,2)\right).}                          \tag{BM8}
\]
Both lengths are 18. The isomorphism matches the four traces
and two marks. It is not asserted here to match all Frobenius
traces, even in characteristic two.
\end{theorem}

\paragraph{Proof.} Work first on the Galois side. We use only the initial
bound and the replacement by the tame square in
\hyperref[th:sixtangent]{Six tangent directions}.
The four cotangent readings are \(b,a+x+y,x,y\). Our substitution
is invertible on cotangents and satisfies \(1+f=(1+a)(1+x+y)\).
In the six-variable power series ring over \(k\) write
\(\mathfrak n\) for the maximal ideal and \(\mathcal I\) for
the actual defining ideal. It is generated by the twelve local
minors and the square of the second tame sign shift. Let \(L\)
be their homogeneous quadratic ideal, obtained by deleting the
\(ab\) in (BM8). Direct reduction gives
\[
 \operatorname{Hilb}(k[a,b,x,y,z_1,z_2]/L)=(1,6,9,2),\quad
 a^2,b^2\in L,\qquad \mathfrak n(x,y)^2+\mathfrak n^4
                    \subseteq\mathfrak n L.                 \tag{BM9}
\]
In \(R/2\) the fourth radical power vanishes and \emph{both}
\(a^2,b^2\) vanish exactly. Indeed the sign shifts have linear
parts \(a,a+b\) and their squares are zero. Changing a shift by
a term of order two does not change its square.

It suffices to find the dyadic entries to second order modulo
\((x,y)^2\). Put \(D=(R/2)/(\mathfrak m^3+(x,y)^2)\), where
\(\mathfrak m\) denotes the radical of \(R/2\). Let \(\kappa_x,\kappa_y\)
represent the two nonscalar parameters of the Kummer basis of the
field calculation, including its scalar adjustment by \(x+y\).
Write \(\chi_s\) for the binary quadratic character of \(s\) and
\(\pi=19+2o\). Compare the underlying representation over \(D\)
with
\[
 (1+a)^{\chi_{-1}}(1+b)^{\chi_\pi}
                 (I+x\kappa_x+y\kappa_y)\bar\rho .           \tag{BM10}
\]
This is a representation with the required determinant because
the scalar factors square to one and \((x,y)^2=0\). Its tame inertia
traces vanish, and it has the required ramification support.
We do not impose the ordered equations on (BM10) in this comparison.

At these primes the sign pairs for
\((-1,\pi)\) are \((+,-),(-,+),(-,+),(+,+)\). At the inert prime
3 use the norm 431. At the others take residues at the stated
root of \(o\). The untwisted traces are \(1,1+x+y,x,y\), by their
first-order readings and the square-zero condition. Thus (BM10)
has \emph{exactly} the four prescribed traces in \(D\).

After aligning the first-order lifts by strict conjugation, the
difference is a trace-zero cocycle with coefficients in the
square-zero radical square of \(D\). It satisfies the linear tame
trace conditions. At either dyadic place both images are elementary
abelian. Indeed the linear matrices consist of scalars and terms
in \((x,y)\), so they commute and each difference from the identity
squares to zero in \(D\). Quadratic terms make no contribution to
these products. Every binary character on the actual local image
is a unit character by the
finite flat test~(\xref{I.1}{lem:flattest}).
On (BM10) this follows directly from its construction. A binary
character on the joint image extends to their direct product
by linear algebra. The difference therefore has unit entries
at both places. The four traces separate the \emph{unmarked}
first-order classes with these conditions, by the square-class
calculation. Thus the difference is a coboundary, even coefficient
by coefficient. A second strict conjugation identifies the two
representations over \(D\).

Evaluating (BM10) by the two residue triples gives
\[
 H_i=(1+A_i)\begin{pmatrix}A_i&x\\y&A_i\end{pmatrix},\qquad
 G_i=(1+b)\begin{pmatrix}1+x+y&y\\ x&1+x+y\end{pmatrix}.
\]
For the first equality use \(A_i^2=0\). After subtracting the
ordinary unit from \(G_i\) the resulting block has diagonal
\((1+b)z_i\). These identities are only needed over \(D\).

Here it matters that the minors \emph{generate} together with the
sign square. Lift the conjugations to the regular ambient ring,
which preserves the ideal of minors, and divide out the two unit
factors. The entry errors lie in
\(\mathfrak n^3+(x,y)^2+\mathcal I\). Each error in a minor is
therefore in \(\mathfrak n L\) by (BM9) and
\(\mathcal I\subset L+\mathfrak n^3\). The error in the sign
square is in \(\mathfrak n^4\). Since the initial quadrics span
\(L_2\), we have \(\mathfrak n L=\mathfrak n\mathcal I\):
indeed \(\mathfrak n^4\subset\mathfrak n\mathcal I+\mathfrak n^5\)
by (BM9), so Nakayama gives \(\mathfrak n^4\subset\mathfrak n\mathcal I\).
The proposed equations agree with the generators modulo
\(\mathfrak n\mathcal I\), proving equality of ideals. Substituting
\(b\mapsto(1+a)b\) identifies the presentation with the homogeneous
one.

On the Hecke side the checker evaluates the six coordinates in the
regular representation of \(U/2\), verifies every equation and
obtains rank 18 from monomials through degree three. Reduction
of \(\beta_i\) equals reduction of \(T_{v_i}\). This proves (BM8)
independently on this side. In particular transporting the universal
special-fibre representation gives a marked representation over
\(U/2\) realising these six values. The test did not specify the
remaining Hecke eigenvalues. \(\square\)

\subsection{Matching all the computed operators}

\begin{theorem}[Keeping the linear nonscalar directions]\label{th:alloperators}
In characteristic two write \(\mathfrak b\) for the ideal of
the following trace coordinates in each ring.

\begin{itemize}
\item At minus thirty-one take \((x,y)\) of (BM8).
\item At minus seven take the shifted good traces in their original
  order, omitting the two dyadic operators, and write \(D_j\)
  for position \(j\) in this eleven-term list, starting at one.
  Set
  \[
    b=D_1,\quad x=(1+b)D_{10},\quad
    1+a=(1+D_3)(1+x),\quad y=x+D_{11},\quad c=(1+a)D_5 .
  \]
  Take \(\mathfrak b=(x,y,c)\).

\end{itemize}
There are marked isomorphisms
\[
            (R/2)/\mathfrak b^2 \simeq (U/2)/\mathfrak b^2
\]
of dimensions 17 and 24, respectively, matching \emph{every}
operator in the two computed lists. This includes the two level
signs at minus thirty-one. At minus seven only the spherical list
is used. In particular \(24\le\dim_k R/2\le32\) at minus seven.
At minus thirty-one only the line \(k x^2\) was discarded.
\end{theorem}

\paragraph{Proof.} The point is to build the representation directly
on the Hecke quotient. Use the same scalar twist as in (BM10),
with \(\pi=11+10o\) at minus seven, and there replace the
nonscalar factor by \(I+x\kappa_x+y\kappa_y+c\kappa_c\) in the
original Kummer basis of that field. In both quotients the
matrix test gives \(a^2=b^2=0\). The representation exists
globally by the cocycle identity, since products of nonscalar
parameters have been killed. It has cyclotomic determinant
modulo two and trace zero on the tame inertia generators.

For reproducibility, the test in
\texttt{compare\_lists} \texttt{check\_bianchi\_marks.py}
uses regular matrices for the \emph{algebra} modulo two. The row
space spanned by the products of two nonscalar parameters and
their multiples by the shifted operators has dimension \(1\) at
\(-31\) and \(8\) at \(-7\). These span the ideal since the
fourth radical powers vanish.
A zero test below means membership in that row space. For each
odd prime \(\mathfrak q\) on the list the trace tested is
\[
 (1+a)^{\chi_{-1}(\mathfrak q)}
 (1+b)^{\chi_\pi(\mathfrak q)}
                   (\bar a_{\mathfrak q}+\ell_{\mathfrak q}).
\]
Here \(\ell_{\mathfrak q}\) is the Kummer reading with \(a=b=0\),
in the two lists respectively
\[
 (0,0,0,0,0,x+y,x+y,x,y),\qquad
 (0,x,x,0,c,x,x,0,0,x,x+y).
\]
These are the first-order readings of the field calculations
and are exact in the untwisted square-zero ideal. The character
bits use quadratic residues or the norm at inert primes. Each
difference from the actual operator tests zero.

For the dyadic conditions use \(u,v\) for the two unit shifts
in the list order. At minus thirty-one test the two blocks
of (BM8). At minus seven put \(A_1=a+b+ab\). After removing
the scalar unit from inertia the two concatenations are
\[
 \begin{pmatrix}
 A_1+y+c&x+y+c&u+x+c&y+c\\
 0&A_1+y+c&x+y&u+x+c
 \end{pmatrix},
\]
\[
 \begin{pmatrix}
 a+c&x+c&v+x+y+c&y+c\\
 0&a+c&x&v+x+y+c
 \end{pmatrix}.
\]
These follow by multiplying the Kummer matrices by the two
scalar values at reciprocity lifts of \(-1,2\). The scalar
value at 2 is 1 at both minus-seven places. All twelve minors
test zero in each example. Locally the representation factors
through the elementary abelian group of unit characters.
Its inertia image is generated by the value at \(-1\), an
involution. Inertia differences therefore have zero pairwise
products, and their entries on inertia are unit readings.
The finite flat test applies. For the ordered identities, the
two local generators suffice here: the image is abelian, inertia
differences square to zero and the mixed product with the
Frobenius difference from its mark is zero. The determinant
and trace give the required unit-root polynomial.

There is one extra term when testing a sign. At minus thirty-one
choose a tame Frobenius with residual image one at each of
the two level primes. For \(o=206,226\bmod431\) the four
Kummer bits on that Frobenius at the simple and ramified primes
are respectively
\[
          (1,[o=206],0,0),\qquad(1,[o=206],1,1).
\]
The replay removes powers of \(-431\) before reading the residues.
This is the choice with trivial residual Frobenius, since the
quadratic inertia extension is obtained by adjoining its square
root. Thus in a basis with residual inertia \(1+E_{12}\) the
nonscalar Frobenius difference is \((x+y)E_{12}\). Indeed the
two exchanged coefficients agree, the fixed coefficient gives
the simple-prime bit and the adjustment by \(x+y\) cancels
the diagonal. At the first prime, modulo \(\mathfrak b\) the
left coinvariant row is \((b,1)\), since scalar inertia is
\(1+b\). At the other it is \((0,1)\). Corrections to the rows
are killed by \(x+y\). The two quotient signs are therefore
\[
             (1+a)(1+b)(1+b(x+y)),\qquad 1+a .
\]
The extra factor in the first sign is necessary. Both identities
are checked on the actual involutions.

We obtain a surjection from the Galois quotient by generation.
At minus thirty-one (BM8) gives the matching upper bound, since
\(xy=0,\ x^2=y^2\) and (BM9) kills radical multiples. At minus
seven the initial minors and tame square of the field calculation,
together with the six quadratic products in \(x,y,c\), give
length 24 by homogeneous reduction. These are the correct initial
coordinates by the eleven linear readings. This proves equality
without assuming a full Hecke-valued representation. \(\square\)

\subsection{Where an integral comparison could still fail}

\begin{proposition}[Trace criterion for a marked quotient]\label{th:tracecriterion}
Suppose there is a marked representation over the full \(T\)
with all the prescribed good traces, tame signs and ordinary units.
For both examples \(T=U\). Write \(K=\ker(R\to T)\). Then
\[
 \operatorname{im}(C_R\to T)=C,\qquad
       K=R\ker(C_R\to C),\qquad
       0\ne K\subseteq 2R .                                   \tag{BM10a}
\]
The kernel has zero image on relative cotangents. It is principal
at minus thirty-one and needs one or two generators at minus seven.
Thus the mismatch would be an integral relation on underlying
traces, with no further mixed relation between the two units.
\end{proposition}

\paragraph{Proof.} The putative map is surjective by generation, since
\(T_{v_i}=\beta_i+2/\beta_i\) and a transvection recovers its
quotient sign. The \hyperref[th:persist431]{injection into the binary reduction}
and the length upper bounds force \(U=T\) and an isomorphism modulo
two. The integral relation count excludes zero kernel.

The chosen odd traces generate \(C_R\) over \(W\). Indeed any
tangent of \(C_R\) is detected by the underlying representation by
trace descent. It is unramified off the allowed primes, with the
linear tame trace condition and dyadic unit readings. The short
odd lists separate these tangents by the two Kummer calculations.
Nakayama proves generation, so their images generate precisely \(C\).
The image of \(J_v\) from (BM3) lies in \(K_i\) for the corresponding
place. It contains 2, and the inertia entries span (BM6) on relative
cotangents. Since the intersection with the radical square equals
the product with the radical modulo two, Nakayama now gives equality
of these \emph{ideals}. By (BM3) the single-mark base change to \(C\)
adds at most \(C/K_i\) modulo the image of \(C\). It surjects
onto \(U_i\), which contains \(C\) and adds exactly \(C/K_i\).
Thus the single-mark map is an isomorphism. Tensor the two
isomorphisms using (BM4) and (BM1) to obtain (BM10a).

For the generator count present both rings by the same minimal
regular ambient \(\Lambda=W[[X_1,\ldots,X_e]]\), with ideals
\(I_R\subset I_U\) and maximal ideal \(\mathfrak l\) of \(\Lambda\).
These ideals are in \(\mathfrak l^2\), by the tangent count and a
\(W\)-point. The number of generators of \(K\) is
\(\dim_k I_U/(I_R+\mathfrak l I_U)\). The integral counts for
\(I_U\) are 15 and 14. At minus seven the thirteen independent
quadrics modulo two give at least thirteen classes of \(I_R\)
in \(I_U/\mathfrak l I_U\). At minus thirty-one there are twelve
such quadrics, and one further independent \emph{absolute} quadratic.
Indeed add over the two places the relations
\[
  \operatorname{tr}(\operatorname{adj}(H_i)(G_i-\alpha_i I))
       =\operatorname{tr}(\operatorname{adj}(H_i)G_i)+2\alpha_i=0.
\]
At either place the initial form modulo two is \(x^2+y^2\),
so they cancel. In absolute degree two the sum contains
\(\operatorname{in}(2)(z_1+z_2)\) with coefficient one.
The entries of \(H_i,G_i\) can be lifted using only trace variables
by descent, so cannot cancel this term. This gives a thirteenth
independent class since \(\mathfrak l I_U\subseteq\mathfrak l^3\).
Subtracting gives the asserted bounds. \(\square\)

\subsection{One missing binary class, conditional on existence}

\begin{theorem}[The missing relation at minus thirty-one]\label{th:missing31}
Assume the marked representation of the preceding proposition
exists for \(d=31\). Define \(Y_0\) by subtracting from
\(T_{(101,38)}\) the unique \(W\)-linear combination of
\[
           1,\quad T_{(3)},\quad T_{(19,14)},\quad T_{(31,16)}
\]
with the same value in the rational trace order \(A\). Use
the same formula in universal Frobenius traces for \(\widetilde Y_0\).
Then
\[
 \boxed{ K=(32\widetilde Y_0^{\,2})\simeq k,\qquad
 \operatorname{Ann}_R K=\mathfrak m_R,\qquad K^2=0. }         \tag{BM11}
\]
The relative cotangent contribution vanishes. The comparison
is an isomorphism through modulus 32 and first fails at modulus
64. Additively, \(R\) is obtained from \(U\) by replacing its
one order-32 summand by an order-64 summand. In particular its
free rank is four and the first derived homotopy of the marked
problem is free of rank four over \(W\), by the excess equation
theorem. The statement does not require the Hecke image to be
torsion-free or Gorenstein.
\end{theorem}

\paragraph{Proof.} First locate the relation. At modulus 32 the Hecke
presentation needs fourteen relations. The thirteen absolute
quadratic classes from the preceding proof remain independent.
The class of 32 adds one more, by evaluation at a rational point
of \(U\). In detail \(I_R,I_U\) both vanish there, so the image
of \(\mathfrak l(I_U,32)\) is contained in \(64W\). The image of
\((I_R,32)\) therefore spans the relation space of \((I_U,32)\).
Nakayama gives equality. At modulus 64 the Galois upper bound
is fourteen whereas the Hecke count is fifteen. Consequently
\[
                K\subseteq 32R,\qquad K\not\subseteq64R .    \tag{BM12}
\]

Here is the integral torsion calculation on \(U\), independent
of a comparison. Order the Smith coordinates at precision 128
by the exported basis, with the four free coordinates first,
then exponents \(6,5,4,3,2,2,1^8\). The four rows defining the
rational trace basis have free projection
\[
 \begin{pmatrix}
 1&0&0&0\\123&34&92&24\\71&87&37&0\\116&11&107&125
 \end{pmatrix}.
\]
Its determinant has valuation one. These elements of \(A\)
therefore span it since \(B/A=k\). Form the word
\[
 w=14-10T_{(3)}-4T_{(19,14)}-36T_{(31,16)}-5T_{(101,38)} .
\]
The first six coordinates of \(w,w^2\) are
\((0,0,0,0,35,2)\) and \((0,0,0,0,56,3)\), respectively.
The free projection of \(w\) lies in \(128B\subset64A\). Hence
\(w\equiv-5Y_0\pmod{64U}\). In these coordinates the torsion of
\(U\) identifies with the entire subgroup on the last fourteen
coordinates, killed by 64. Thus \(Y_0\) has order 64, its square
has order 32, and these two elements generate the first two
cyclic factors modulo the subgroup killed by 16. More precisely
the square generates \(U[32]/(U[16]+2U[64])\). Multiplying
\(16w^2\) by every shifted operator gives zero. This last test
is exact for \(16Y_0^2\) since the difference after rescaling
is in \(128U\), and torsion injects at this precision.

We spell out the algebra, as it applies to other split fields.
Suppose \(R\to U\) has principal kernel \(K\), (BM12) holds
with \(32\) replaced by \(2^s\), \(64\) by \(2^{s+1}\), and
\[
 U[2^s]/(U[2^{s-1}]+2U[2^{s+1}])
         = k\cdot [Y_0^2],\qquad
             2^{s-1}Y_0^2\in\operatorname{soc}(U),\quad
             2^{s+1}Y_0=0 .
\]
Here \(s\ge1\) and the displayed quotient has dimension one.
Multiplying lifts by \(2^s\) surjects from \(U[2^s]\) to
\(K/(K\cap2^{s+1}R)\). Indeed every kernel element has this
divisibility and the ambiguity lies in \(2^sK\). Lifts of the
lower torsion contribute only \(2K\), and doubled lifts
contribute only \(2^{s+1}R\). Thus \(g=2^s\widetilde Y_0^2\)
is outside \(2^{s+1}R\), hence generates the principal ideal \(K\):
otherwise \(g\in\mathfrak m_R K\), whose image in this
one-dimensional quotient is zero.

Now \(2^{s-1}\widetilde Y_0^2\) times the maximal ideal lands in
\(K\), by the socle test. Thus \(\mathfrak m_R K=2K\).
In particular \(K\) is cyclic over \(W\), and
\(K\cap2^{s+1}R=2K\). Since \(2^{s+1}\widetilde Y_0\) belongs
to this intersection,
\[
                 2g=\widetilde Y_0(2^{s+1}\widetilde Y_0)
                         \in\mathfrak m_R\,2K=4K.
\]
Nakayama forces \(2K=0\). This proves (BM11). The additive
assertion follows by counting the lengths modulo each power
of two. They agree through modulus 32 and differ by exactly
one from modulus 64 onwards. \(\square\)

\subsection{A dichotomy at minus seven}

\begin{proposition}[Small or large integral kernel]\label{th:markseven}
At \(d=7\) assume again the marked map exists. Then either
\(K\) is additively cyclic and \(K\subseteq16R,\ K\not\subseteq32R\),
or
\[
                        \dim_k K/2K\ge16 .
\]
This statement concerns additive generators. In both alternatives
at most two ideal generators suffice.
\end{proposition}

\paragraph{Proof.} Let \(D=U[2]\). In the Smith coordinates of (BM5), indexed
from zero, write \(d_i\) for the element of order two at position
\(i\ge4\) of exponent \(s_i\). All those positions are torsion by
the free projection test. One has
\[
 D=U d_{15}\oplus k d_{27},\quad
 \dim_k U d_{15}=27,\quad
 d_6\equiv d_{27}\pmod{\mathfrak m_U D},\quad s_6=4 .
\]
Indeed the consecutive radical dimensions are \(28,26,19,4,0\).
The checker multiplies the indicated rows by the Smith basis
and the shifted operators. It finds rank 27 on the first generator,
zero radical action on the second and independence modulo the
radical, together with the displayed congruence.

As \(K\subseteq2R\), multiplication by two gives
\[
                  R[2]\longrightarrow D\longrightarrow K/2K
                              \longrightarrow0 .
\]
The image \(N\) on the left is cyclic by the
\hyperref[th:finite431]{one remaining equation},
as equality of binary lengths now holds. If a generator projects
onto a generator of \(Ud_{15}\), then \(N\) is the graph of a map
from the length-27 summand to the line. In fact a multiplier
killing the generator of the first factor lies in the maximal
ideal and kills the line. In this case \(d_6\) generates the
cokernel. Its connecting image is represented by 16 times a
lift of the order-16 basis element. Nakayama gives the claim
of cyclicity and divisibility. Failure modulo 32 follows from
the relation count.

Otherwise \(N\subseteq\mathfrak m_U D+k d_{27}\), so
\(\mathfrak m_U^2N\subseteq\mathfrak m_U^3D\) has dimension
at most four. The first two layers of \(N\) have dimensions
at most one and seven by cyclicity and the relative embedding
dimension. This leaves at least \(28-12=16\) dimensions.
This proves the dichotomy. \(\square\)

\subsection{A finite precision test and its limits}

For \emph{the specified generators} an integral marked map to \(U\)
exists if and only if a marked solution realising them exists over
\(V\) of (BM5). Indeed compare this finite solution with the rational
base change over \(B\). The short trace lists and the two marks
generate \(R\) by the tangent calculation. Hence the two maps from
\(R\) agree over \(B/2^nB\), and (BM5) glues them uniquely. This
also gives a finite search in principle. A candidate representation
into \(\mathrm{GL}_2(V)\) factors through an extension of bounded
degree unramified outside \(2,431\) over \(F\). For each degree
the local different bound gives a discriminant bound, so Hermite
enumeration suffices. For the dyadic conditions use the actual
ordered equations and finite flatness, not just the two characteristic
polynomials. One can test finite flatness at finite length by
enumerating Hopf orders between the integral multiples of the
generic order supplied by duality and the maximal order. More
explicitly the generic coordinate algebra and its Cartier dual
are finite étale in characteristic zero. The dual lattice of the
maximal order of the latter is contained in every candidate Hopf
order, and each candidate lies in the maximal order of the former.
Test the structure maps and the prescribed coefficient actions.

The original lists generate the algebra, but agreement on
algebra generators alone need not force agreement on every
Frobenius. Appendix~\ref{sec:bianchi-full} gives lists detecting
all lifts even with relaxed ramification.

The procedure extends to other split imaginary quadratic fields
under explicit tests. Use the same local functors, absolute
irreducibility and trace generation. For the rational restriction
require surjectivity on trace rings and two copies of the same
local rational problem. On the automorphic side require the
identified free image, saturation and a precision killing the
torsion with \(2^nU\subseteq2C\). Test the two colons and the
balanced tensor as above. Under these assumptions the mark
factorisation and rational comparison apply unchanged when
\(J_2=\mathfrak m_A\) on the rational side and both colon images
are \(\mathfrak m_A\). For a supplied full marked map with
\(U=T\), equality of the inertia and colon ideals and the tensor
test reduce the need for a correction \emph{exactly} to injectivity
of \(C_R\to C\). A strict discrepancy of relation counts forces
a correction, but equality of counts alone is inconclusive.

There are two different equation counts here. In the
\hyperref[th:excess]{Poitou--Tate calculation}
the global contribution after slicing is 3 against two framed
dyadic contributions of 6 each. Tame detection of the dual invariants
removes the relative degree-two obstruction. The resulting nine
cuts beyond smooth variables give one more equation than a
parameter sequence. That calculation controls the Galois side.
The \emph{further} relation on the Hecke side is detected in the
integral torsion action, including the classes lost by binary
cohomology. A pure Ext map cannot account for it by
\hyperref[th:twodegree]{self-adjointness}.
At minus thirty-one (BM11) locates the possible discrepancy on
the square of an odd trace difference. Neither the global count
nor the mark factorisation explains why automorphic torsion
would kill that class. A classification by discriminant, the
local compatibility at the exceptional places, and a comparison of
derived actions remain open.

\subsection{Presentations and replay}

The files minus seven \texttt{minus7.json}
and minus thirty-one \texttt{minus31.json}
are the coefficient tables for (BM5) and (BM7). With zero-based indices,
the entries under \texttt{exponents} are \(s_i\), and row \(i,j\) of
\texttt{products} is the vector \(c_{ijr}\) in increasing \(r\).
The unit and unshifted operators are given in that basis in
the order of the respective symbol calculations, with the two
signs appended at minus thirty-one. The last four free rows and
columns give \texttt{free\_action} on each basis element, which specifies
the finite projection in (BM5). Rows of \texttt{trace\_kernel} and
\texttt{annihilator} give additive generators in (BM7). The latter must
be pulled back, not lifted as torsion.

From the extracted archive use the prerequisites of
Appendix~\ref{sec:bianchi-relations}. Write the computed tables
to a fresh directory, then compare them with the supplied data.

\begin{verbatim}
sage -python replay/check_bianchi_431_galois.py
export OPENBLAS_NUM_THREADS=3
sage -python replay/check_bianchi_marks.py --export tables
cmp tables/minus7.json data/bianchi-marks/minus7.json
cmp tables/minus31.json data/bianchi-marks/minus31.json
\end{verbatim}

The checker starts from the field and symbol algorithms and uses
neither table as input. The written arguments supply the deformation
and lifting implications. The calculation does not construct a
marked integral Galois representation over either full image.

\section{Which coefficient rings see the missing Bianchi relation?}\label{sec:detectors}

At discriminant \(-31\) the conditional comparison first fails \emph{as a
map of rings} modulo 64. Yet no point over any truncated valuation
ring sees the failure, even allowing arbitrary ramification. The
shortest local Artin test has length \emph{32} and needs all six relative
tangent directions. At \(-7\) a failed mod-eight lift forces the cyclic
kernel alternative, and again every valuation test misses it.

Use the \hyperref[sec:bianchi-marks]{two marked problems at 431}.
Each assertion about \(R\to T\) assumes a representation over the full
derived Hecke image with the prescribed traces, signs and two ordinary
units for that field. Under this hypothesis \(T=U\) and the ring map
is surjective. Constructing that representation remains open. The
coefficient rings are commutative, the maps local and continuous, and
the residue extension may be any finite extension.

\subsection{What valuation rings measure}

\begin{theorem}[Truncated valuation tests]\label{th:bianchi-valuation-test}
Let \(W\) be the ring of integers in a finite extension of \(\mathbb Q_p\),
\(\Lambda=W[[X_1,\ldots,X_r]]\), and \(I\subseteq J\) proper ideals.
The quotient \(\Lambda/I\to\Lambda/J\) induces bijections on points over
every \(\mathcal O/\pi^h\), with \(\mathcal O\) the ring of integers
of any finite extension of \(\operatorname{Frac}W\), if and only if
\[
                         J\subseteq\overline I
\]
where the bar denotes integral closure \emph{of the ideal in the ambient
ring}. Equivalently the two defining ideals have the same integral
closure. For characteristic-zero points over \(\mathcal O\) alone
one cannot make this deduction.
\end{theorem}

\paragraph{Proof.} This is a centred mixed-characteristic version of the
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHunekeCUP06.pdf\#page=148}{valuative criterion of Huneke and Swanson, \S{}6.8, Proposition 6.8.2 and Theorem 6.8.3}.
We include the restriction to finite extensions. A substitution
modulo \(\pi^h\) lifts on the variables to \(\mathcal O\). An integral
equation for \(f\) with coefficient of degree \(i\) in \(I^i\) forces
\(v(f)\ge v(I)\) there by the unique least term test. Thus every point
descends uniquely.

Conversely, take \(f\in J\setminus\overline I\). In the domain
\(D=\Lambda[I/f]\) the ideal generated by \(I/f\) is proper, since
clearing denominators in a representation of 1 gives an integral
equation. The quotient is an image of \(\Lambda\). Localise at
\((\mathfrak m_\Lambda,I/f)\) and complete. This is Noetherian with
finite residue field and \(pf\) is still regular by flatness.
Pass to a top-dimensional minimal component. In the resulting complete
local domain of dimension \(d\ge1\), extend \(pf\) to a system of
parameters. Kill the other \(d-1\) parameters and take a minimal prime
avoiding \(pf\). Such a prime exists by the height theorem, and the
quotient has dimension one since \(pf\) cuts out the closed point.
It is finite over \(W\) by completeness and finite length modulo \(p\)
(lift generators and expand successively). Its fraction field is
therefore a finite extension. Its integral closure is the ring of
integers there, dominating the local domain. In this ring \(v(I)>v(f)\)
because \(I/f\) maps to the maximal ideal. Reduction at \(v(f)+1\)
separates the two problems. For the last assertion take \(I=(X^2)\),
\(J=(X)\). \(\square\)

The word ``valuation'' matters. If arbitrary finite \emph{orders} are allowed,
the test includes every finite local Artin \(W\)-algebra with the same
residue field. Indeed let \(x_i\) generate its radical together with
a uniformiser, let the radical have \(D\)-th power zero, and let \(p^M\)
kill the ring. Choose an integral generator \(t\) of an unramified
extension of degree exceeding all exponents of \(t\) in monomials of
degree \(<D\) in \(t^{(D+1)^i}\). Increase the degree, if necessary, and
start at \(i=0\). The order generated by \(p^M t^{(D+1)^i}\) is finite
and local (its reduction in the residue field is the ground field).
Send these generators to \(x_i\). In any relation the terms of degree
at least \(D\) have power-basis coefficients divisible by \(p^{MD}\).
The smaller monomials have distinct exponents, so their original
coefficients are divisible by \(p^M\). This gives the desired quotient.

\subsection{The two split fields}

\begin{corollary}[A socle line invisible at every precision]\label{cor:bianchi-points-31}
At \(-31\) the conditional map gives bijections
\[
 T(\mathcal O/\pi^h)\longrightarrow R(\mathcal O/\pi^h)
 \qquad(h\ge1)
\]
where \(A(S)\) denotes the set of maps \(A\to S\). The same holds for
\(\mathcal O\). Here \(\mathcal O\) ranges over rings of integers as
above with \(W=\mathbb Z_2\).
\end{corollary}

\paragraph{Proof.} Let \(y\) be the universal lift of the trace difference
\(Y_0\) at \((101,38)\) from the
\hyperref[sec:bianchi-marks]{conditional kernel theorem}.
It gives \(K=k g\), \(g=32y^2\ne0\), \(K\cap64R=0\) and
\(\mathfrak m_R K=0\). Since \(64Y_0=0\), one has \(64y=0\).
The socle assertion \emph{downstairs} is \(16Y_0^2\mathfrak m_U=0\).
Upstairs it gives exactly the alternative
\[
                  16y^2(y-2\epsilon)=0,\qquad \epsilon\in\{0,1\}.
\]
Do not assume the cubic itself vanishes. If \(g\) survives, put
\(e=v(2)\), \(a=v(y)\) using any lift. Then
\[
                    5e+2a<h\le 6e+a .
\]
Thus \(a<e\), so \(v(y-2\epsilon)=a\) for either bit. The last relation
would have valuation \(4e+3a<5e+2a<h\), a contradiction. The argument
also excludes any finite chain ring, using powers of its maximal ideal
and the fact that nonzero products have additive orders. For the full
valuation ring use all truncations. \(\square\)

The same proof works with \(p^s y^d\), \(s\ge1,\ d\ge2\), whenever
\(p^{s+1}y^{d-1}=p^{s-1}y^d(y-pc)=0\) for integral \(c\).
Unlike a relation count this gives an immediate test in a new field.

\subsubsection{The global obstruction at minus seven}

\begin{lemma}[A marked point modulo four that cannot lift]\label{lem:bianchi-twist-7}
Over \(F=\mathbb Q(\sqrt{-7})\) the scalar twist of the first
431 curve by \(11+10o\) modulo four with its original dyadic
marks is locally liftable modulo eight at both dyadic places.
There is no global marked lift modulo eight.
\end{lemma}

\paragraph{Proof.} Write \(o=(1+\sqrt{-7})/2\), \(\lambda=11+10o\) of norm 431,
and \(\chi_t\) for the quadratic sign character of \(t\), with
\(\kappa_t=(1-\chi_t)/2\bmod2\). Restrict the Tate representation
of \(E=[1,0,0,0,-1]\) at 431 to \(F=\mathbb Q(\sqrt{-7})\).
Use the following global reference modulo eight.
\[
             \rho_*=\chi_\lambda(1+4\kappa_o)\rho_E .
\]
The determinant is unchanged, and the only possible ramification
is at the two dyadic and two level primes. We verify separately
that it is marked at two and that it fails at exactly one level
prime. Its reduction modulo four is a point of the marked problem.

First \(E[4]\) splits into its ordinary characters locally at 2.
Indeed the three division roots after completing the square are
\(a_i=(r_i^2-1)/4\) with \(r_i^3-r_i-8=0\). The roots \(r_i\)
are \(248,205,59\bmod256\) in the order used here. The three
differences \(a_i-a_j,\ i<j\) have valuations \(-2,-2,2\)
and odd parts \(7,7,1\bmod8\). Thus all the square roots of root
differences lie in \(\mathbb Q_2(i)\). They give halves of the
two-torsion points. In coordinates centred at \(a_i\), if
\(u^2=a_i-a_j,\ v^2=a_i-a_k\), the point
\((uv,uv(u+v))\) doubles to the two-torsion point \((0,0)\)
by the tangent formula. Thus the local mod-four action
factors through this quadratic extension. In an ordinary basis
the diagonal characters are \(\chi_{\rm cyc}\psi^{-1},\psi\)
with \(\psi\) the unramified quotient. Its Frobenius value
modulo four is 1 since \(a_2=-1\) and
\(\alpha+2/\alpha=-1\). On the nontrivial automorphism the
diagonals differ by 2 modulo four, so an upper shear removes
the even off-diagonal entry. Lift this basis integrally.

In this basis modulo eight the ordinary matrix differs from the
split one by \(4\eta E_{12}\), with \(\eta\) a unit Kummer
character. Indeed the two framed marked points coincide modulo
four, so their difference divided by four is a tangent (expand
the equations at the residue point). At trivial residual image
the matrix tangents are exactly the trace-zero unit characters,
by Theorem~\xref{I.2}{th:threeclasses}
and the dyadic tangent calculation in the proof of Theorem~\ref{th:finite431}.
Conversely adding four times any such tangent with mark shift
zero to a marked point modulo eight preserves the equations,
by the same expansion. This checks finite flatness as well
as both ordinary identities.

At the odd dyadic value of \(o\) one has \(\lambda=1\bmod8\),
so the extra factor is a unit tangent. At the even value
\(\lambda=7\bmod8\) and \(v_2(o)=1\). Since
\(\chi_{\rm cyc}=\chi_{-1}(1+4\kappa_2)\bmod8\) by the
action on eighth roots of unity, the twist here is
\(\chi_{\rm cyc}(1+4\kappa_{o/2})\).
Multiplication by the cyclotomic character swaps the two split
diagonals modulo eight, since every odd square is one there.
The swapped split point is obtained by conjugation. The remaining
differences are four times unit tangents, including the off-diagonal
term. Thus the reference is admissible at both dyadic places with
the old marks.

At the prime \((\lambda)\) the trace on a tame inertia generator
is \(-2\), and at the other prime it is 2. Modulo four both
are 2, which suffices by the transvection condition. Suppose
a marked lift modulo eight existed. After aligning its reduction
it would have the form \((1+4\theta)\rho_*\) with
\(\theta\) a trace-zero adjoint cocycle. By the same difference
test its dyadic components are unit classes. Apply Shapiro
to the permutation basis
\(E_{12},E_{21},I+E_{12}+E_{21}\), obtaining a squareclass
of \(K_0=F(r)\) with \(r^3-r-8=0\). This class has even
valuation away from 431.

At either level prime write the residual transvection as
\(I+E_{12}\). To correct the trace requires
\(\theta(\tau)_{21}=1\) at \((\lambda)\) and zero at its
conjugate. This entry is the sum of the two exchanged coefficients,
hence the reading on \(\tau^2\) at the ramified prime of \(K_0\).
It is the valuation parity there. The simple primes have unrestricted
parity. But \(\mathrm{Cl}(K_0)=C_2\), both simple primes are principal
and both ramified ones nonprincipal. The checker uses PARI's
bnfcertify and ideal classes in the degree-six compositum.
The required valuation divisor is nonzero modulo twice the class
group, a contradiction. This obstruction uses no Hecke-valued
representation. \(\square\)

\begin{proposition}[Product test and the other split field]\label{prop:bianchi-points-7}
Let \(R\to U\) be a local surjection with kernel \(K\). Suppose
\(x\in\mathfrak m_U\), \(p^s x=0\) and
\[
 p^{s-1}x\ \in\
     \sum_{a+b\le s+1} U[p^a]\,U[p^b],\qquad a,b\ge1 .
\]
Then \(p^s\tilde x\) cannot be a first nonzero kernel value on any
truncated valuation test. In particular if such classes generate \(K\)
there is bijectivity. At \(-7\) the conditional kernel is additively
cyclic, generated by \(16\tilde e_6\), and the comparison is bijective
on all truncated valuation tests. Here the indices start at zero in
the \hyperref[sec:bianchi-marks]{integral Smith basis}.
\end{proposition}

\paragraph{Proof.} If the kernel is detected, truncate further so its first
nonzero image is in \((\pi^l)/(\pi^{l+1})\). If the specified class
has valuation \(l\), then \(l>se\), where \(e=v(p)\). A lift of an
element of \(U[p^a]\) has valuation at least \(l-ae\). After multiplying
the displayed identity by \(p\), each product has valuation at least
\(2l-se>l\), and the lift error dies as well.

At \(-7\) the following identity holds in \(U\), by the stored products
modulo 256 and injectivity on torsion. We obtain
\[
 8e_6=(8e_6+2e_{10})e_6+(e_{12}+2e_{11})e_8+
              e_{15}(e_{12}+e_{14}+e_{15}+e_{16}+e_{22}) .
\]
The three weight pairs are bounded by \((1,4),(2,3),(1,2)\).
This excludes \(16\tilde e_6\) as a first value. It remains to
force the cyclic side of the \hyperref[sec:bianchi-marks]{kernel dichotomy}.

\subsubsection{Why the failed lift selects the kernel}

Now impose the comparison hypothesis. By the
\hyperref[sec:bianchi-relations]{one remaining equation calculation},
\(R=S/(f)\), with \(S\) finite free over \(W\). After eliminating
the independent linear cuts, \(S\) has seven variables, the two
sets of six dyadic minors and one tame sign square minus one.
Since \(R/2=U/2\) has length 32, \(f=2s\). The mod-four point
above always lifts to \emph{\(S\)} modulo eight. Lift its parameter
values arbitrarily. All entries in the two dyadic concatenations
are even, so their minors modulo eight depend only on the entries
modulo four. Those entries agree with the locally admissible
reference, and the tame square holds for every odd value.
Thus \(2s\) must evaluate to 4 modulo eight. At the original
integral point of \(E\), \(s\) vanishes. It follows that \(s\)
is nonzero on relative cotangents. Indeed if \(s\in(2,\mathfrak m_S^2)\),
the integral point forces the coefficient of 2 even and then
\(s\) vanishes modulo four on every local point.

The class of \(s\) in \(R\) is killed by two, and its relative
cotangent image remains nonzero in \(U\) by equality modulo two.
The large alternative in the dichotomy would put the entire
image of \(R[2]\) in
\(\mathfrak m_U U[2]+k e_{27}\), which has zero relative
cotangent image. For the last summand the checker reduces
\(e_{27}\) by products modulo two. Hence the cyclic alternative
holds and the product test applies. \(\square\)

\subsection{The shortest detecting ring}

\begin{theorem}[Minimum Artin detector at minus thirty-one]\label{th:bianchi-minimum-detector}
Assume the marked map exists at \(-31\). Every finite local Artin
coefficient ring admitting a point of \(R\) with \(g\ne0\) has
composition length at least \emph{32}. This is attained over \(\mathbb F_2\)
as residue field, so the minimum cardinality is \(2^{32}\).
Every detecting quotient, even after finite unramified coefficient
extension, has absolute embedding dimension \emph{7} and relative embedding
dimension \emph{6}. These numbers apply to every detector of minimum
length. Here relative means modulo 2 as well as the radical square.
\end{theorem}

Here is a construction in \(R/128R\). Lift the Smith basis of the
minus-thirty-one table
to \(e_0=1,e_1,\ldots,e_{17}\) there. Write
\(2^{s_i}e_i=d_i g\) for \(i\ge4\), \(d_i\in\{0,1\}\).
Use the additive functional \(\phi\) with values in
\(\mathbb Q_2/\mathbb Z_2\) given by
\[
 (\phi(e_i))_{i<4}=-(0,23,15,2)/128,\qquad
 \phi(e_i)=\frac{d_i}{2^{s_i+1}}+
              \frac{[i=7]}{2^{s_i}}\quad(i\ge4).
\]
Take the quotient
\[
       D_\phi= (R/128R)/\{x:\phi(xe_i)=0\text{ for every }i\}.
\]
It is local Gorenstein, with \(\phi(g)=1/2\). The construction works
for any lifts. It specifies a quotient of the marked ring, without
choosing the still unknown multiplication constants of its central
extension by guessing a Galois representation.

\paragraph{Proof.} There are three steps. First pass from arbitrary targets to
additive functionals. Next remove the part of the multiplication pairing
forced by torsion. Finally show that no functional on the free order
can cancel the remaining two dimensions.

\subsubsection{Additive duality and the extension bits}

Let \(O\) be the unramified integer ring for the residue field of a
detector, \(L=\operatorname{Frac}O\). It maps into the detector by
Hensel lifting a residue generator. Replace the detector by the image
of \(R_O=R\otimes O\), strictly decreasing composition length if the
image was proper. Indeed lengths equal log cardinality to the common
residue-field base. On the image choose an \(O\)-linear functional
to \(L/O\) nonzero on \(g\), possible by elementary divisors.
Pull it back to \(R_O\) and denote it by \(\phi\). The image length
of the matrix \((\phi(e_i e_j))\) is the colength of the ideal
\(\{x:\phi(xR_O)=0\}\), hence a lower bound. Conversely quotienting
by this ideal attains the matrix length and retains \(g\).
The resulting pairing is perfect by finite duality, so its socle is
dual to the residue field. We use ``length of a pairing'' in this sense,
allowing an initial radical.

In the table the first four indices lift a basis of the free order
\(B\). Choose actual torsion lifts in \(U\) at the remaining indices,
whose exponents are
\[
            (s_4,\ldots,s_{17})=(6,5,4,3,2,2,1^8).
\]
Use any lifts in \(R\). All \(e_i\) for \(i>0\)
are in the radical, as products on the free quotient reduce to zero
for \(i,j>0\). One has \(64e_4=0\) by \(K\cap64R=0\).
The coordinates of \(Y_0^2\) have even fourth and odd fifth entry
(counting from zero), so \(g=32e_5\). For clarity on the shorter
summands, multiplying \(e_i\) of exponent \(s_i<5\) downstairs by
32 upstairs kills it since \(2K=0\).
The additive relations with the bits \(d_i\) above and \(g=32e_5\)
of order two are complete by projection to \(U\).

Let \(c_{ijr}\) be the table coordinates, with exact free entries
lifted from \(B\) if necessary. Write
\(e_i e_j=\sum c_{ijr}e_r+f_{ij}g\) for symmetric binary \(f\)
with zero unit row. For coordinate vectors \(v\) mapping to zero
in \(U\) put \(c(v)=\sum_{r\ge4}(v_r/2^{s_r})d_r\bmod2\).
Use the rows
\[
 \begin{split}
 d_4=0,\quad d_5=1,\quad c(2^{s_i}c_{ij})&=0\quad(i\ge4,\ j>0),\\
 c\left(\sum_l(c_{ijl}c_{lk}-c_{jkl}c_{li})\right)
 &=\sum_l(c_{ijl}f_{lk}+c_{jkl}f_{li})\pmod2\quad(i,j,k>0).
 \end{split}
\]
These are necessary by the additive orders and associativity.
Free entries modulo 128 suffice here, since an error of 128 in
a torsion coordinate contributes an even carry. Binary elimination
gives an affine space of dimension 24 with
\[
              d_i=1\ (i=5,7,8,11,15),\quad d_{10}\text{ variable},
\]
all other bits zero. We only need necessity.

Normalise \(\phi(e_5)=1/64,\ \phi(e_4)=0\) by replacing \(\phi(x)\)
with \(\phi((u+v e_4)x)\). Indeed after multiplication of the
values by 64 to read numerators modulo 64, the original \(e_5\)
value is odd. The \(e_4e_5\) value is even and \(e_4^2\) has odd
value by the table. The two equations are invertible with \(u\)
a unit, preserving the pairing length. Consequently
\[
 \phi(e_i)=d_i/2^{s_i+1}+v_i/2^{s_i}\quad(i\ge6),\qquad v_i\in O.
\]
Write \(\psi\) for the arbitrary functional on the free coordinates.

\subsubsection{Removing the torsion rows}

For any isotropic submodule of the perfect quotient, its orthogonal
has index length equal to the submodule length, by duality. Hence
the original length is twice this index length plus the length of
the pairing restricted to the orthogonal. All orthogonals below are
pulled back before computing the index.

Take the elements
\[
 16e_5,\quad t_i=2^{s_i-1}e_i-d_i16e_5\ (i=4,8,9,14),\quad e_{12},e_{13}.
\]
The four \(t_i\) are killed by two. Multiplication by them on the
nonunit basis gives \(g\) on the following supports and zero elsewhere,
respectively:
\[
                \{1,3,4\},\quad\{2,3\},\quad\{1,3\},\quad\{1\}.
\]
Also \(16e_5 e_j\) is in \(K\) for \(j>0\), zero for \(j\ge5\).
For \(j\ge5\) the supports of \(e_{12},e_{13}\) are \(\{10\},\{5,6\}\)
with value \(g\). These identities follow from the rows above and
are checked on an affine basis. Orthogonality to \(g=2(16e_5)\)
first forces the constant coefficient even, then the four supports
force coefficients 1 through 4 even. The quarter value on \(16e_5\)
forces the constant divisible by four. The last two tests give the
following orthogonal, of index length eight:
\[
 Y=(4e_0,2e_1,2e_2,2e_3,2e_4,e_5+e_6,2e_6,e_7,e_8,e_9,2e_{10},e_{11},\ldots,e_{17}).
\]
It contains all the testing elements. This contributes 16 to the
length. It also proves the tangent assertion. Every detecting kernel
lies in this span, contained in the radical square. Indeed the table
products of nonunits modulo 2 have rank 11 and contain every row
of \(Y\bmod2\), and their constant coordinates are divisible by four.
Thus the indicated rows lift into the absolute radical square, and
the absolute dimension is \(1+(17-11)=7\).

On \(Y\) the torsion contribution to the Gram matrix has denominator
16 and is supported on indices 0 through 9. It depends only on
\(a=v_6,b=v_7\). Explicitly before restricting to \(Y\), its numerator
at denominator 64 is
\[
        \sum_{l\ge5} c_{ijl}(32d_l+64v_l)/2^{s_l}+32 f_{ij},
        \qquad v_5=0.
\]
The independence on restriction is affine in the extension bits,
since only \(d_{10}\) can vary. The free contribution is confined
to the first four rows and columns.

Number the rows from zero. At denominator \(16\), split off row \(4\).
Its diagonal is a unit, so this summand contributes length four. In the new basis \(r_i\) take the isotropic rows
\(4r_5,r_8,r_9-2r_5\). They pair only with the first four rows.
The first pairing row is minus twice the third. Divide the second
row by \(8\) and the third by \(2\). The two resulting rows are
independent modulo \(2\).
Their orthogonal has index length four and is obtained by replacing
the first four rows by the combinations
\[
 H=\begin{pmatrix}
 2&0&0&2\\0&1&0&6\\0&0&1&5\\0&0&0&8
 \end{pmatrix}.
\]
Indeed these combinations kill the rows and the determinant is 16.
This contributes eight. Now split off row 5 with diagonal
\(4(1+2a+2b)\) and all entries divisible by four, contributing two.
Add row 7 to rows 1 and 2. Apart from zeros the remaining pairing
is the orthogonal sum
\[
 \frac12\begin{pmatrix}a&1+b\\1+b&1+b\end{pmatrix},
 \qquad
 \frac{M}{16}+\big(\psi(4F_i F_j)\big)_{i,j=0}^3,\qquad
 F=H\operatorname{diag}(2,1,1,1),
\]
where \(F_i\) denotes an element of \(B\) in the free basis and
\[
 M=\begin{pmatrix}
 0&6+8a&2+8a&0\\6+8a&1+4a+8b&2+8a&0\\
 2+8a&2+8a&-4&0\\0&0&0&0
 \end{pmatrix}.
\]
The checker performs these congruences in \((\mathbb Z/16)[a,b]\),
using a geometric sum for each odd pivot after removing its power
of two. This avoids inferring polynomial identities from binary
specialisations. So far the forced length is \(16+4+8+2=30\).

\subsubsection{The final two dimensions}

The values of \(\psi\) need not have bounded denominator in advance.
Let \(D_j\) be column \(j\) in the table of \emph{integral} products
\(F_iF_l\), with rows in upper triangle order \(00,01,\ldots,33\).
The span of the four columns over \(\mathbb Q_2\) has the following
integral basis after saturation:
\[
 \begin{gathered}V_1=D_2/2,\qquad V_2=(D_1+10D_2)/4,\\
 V_3=(10D_1+13D_2+D_3)/8,\quad
 V_4=(\chi(F_i)\chi(F_l)/256)_{i\le l}.\end{gathered}
\]
The first three divisions use only the table modulo 128.
For the fourth use the order spanned by \(1,e_1/2,e_2/2,e_3/2\)
in the rational algebra of \(B\). The free multiplication table
shows closure and gives characteristic polynomial \(X^3(X+1)\)
modulo 2 on multiplication by \(e_2/2\). The simple unit factor
lifts by Hensel to a free rank-one summand preserved by the order,
giving a character \(\chi\) with \(\chi(e_2)=2\bmod4\).
The multiplicative row equations modulo 128 force
\[
  \chi(e_0,e_1,e_2,e_3)\equiv(1,28,18,6)\pmod{32},\qquad
  \chi(F)/16\equiv(1,0,1,1)\pmod2.
\]
To check the first congruence it suffices to enumerate the last
three values modulo 64, all even, since changing one by 64 preserves
the equations for products of nonunits. The four columns modulo
two are independent. In symmetric matrix notation their span is
\[
 \begin{pmatrix}
 z&y&z&w\\y&x&y&0\\z&y&z&w\\w&0&w&w
 \end{pmatrix}.
\]
Thus a unit minor proves saturation, also over \(O\).

Let \(E_{12}^+\) denote the symmetric pair of ones at \(12,21\).
The coefficient of \(a\) in \(M\) equals \(12V_1+8V_2\) modulo
16 and that of \(b\) equals \(8V_1\). Direct multiplication gives
\[
 M(0,1)-\tfrac12(23D_1+15D_2+2D_3)\equiv8E_{12}^+\pmod {16}.
\]
Therefore the last pairing differs from \(E_{12}^+/2\) by a member
of the column space modulo integral entries. If its length were
at most one, all entries would be killed by two. By saturation
the residue matrix at denominator two would belong to the displayed
span translated by \(E_{12}^+\). Every such translate has rank at
least two. The sum of rows 0 and 2 is the unit vector in position 1,
and row 1 has entries \(y,1+y\) in positions 0 and 2. This is the
required contradiction over every residue field.

For the specified \(\phi\), \(a=0,b=1\). The small block vanishes
and the last block is exactly \(E_{12}^+/2\). This proves sharpness.
\(\square\)

\subsection{Reproduction and limits}

With Sage and NumPy, run the following command from the computation archive.

\begin{center}\small\texttt{sage -python replay/check\_bianchi\_points.py}\end{center}

The checker (\texttt{check\_bianchi\_points.py})
uses PARI/GP with class-group certification and the two Smith exports for
minus seven
and minus thirty-one.
It checks the tame class obstruction, the product identity, the 24-dimensional affine calculation,
the reductions, the rank-four saturation and the witness directly by
modular pivots. It does not recompute the symbol complexes or identify
which extension bits occur arithmetically.

An embedding dimension bound for a detecting \emph{image} need not
pass to a larger ambient target under a nonsurjective map. The
absolute minimum for arbitrary longer targets is bounded below by
two by the chain-ring test. The sharp value seven above concerns
quotients and all minimum-length targets.

\section{From good traces to three local tests}\label{sec:bianchi-full}

There is a global representation to test. We first construct it
without imposing any local equations at the exceptional places.
The key is to descend an away Hecke algebra from a smaller level
using degree one at \emph{all} finite precisions. Integral degree
one alone would lose the torsion calculation.

Keep the notation \(R,T,U,C,B,P\) of Appendix~\ref{sec:bianchi-marks}.
Let \(S=\{2,431,d\}\) for \(F=\Q(\sqrt{-d})\), \(d=7,31\), and
write \(T^S\subset T\) for the algebra generated over \(W=\mathbb Z_2\)
by the spherical operators away from \(S\). In particular we omit
the prime \(\mathfrak d\) above the discriminant, even though its
Hecke operator is spherical.

\begin{theorem}[The full image and its underlying representation]\label{th:bianchi-full}
At both fields
\[
             T^S=C,\qquad T=U=C[\beta_1,\beta_2].
\]
There is a continuous representation
\(\rho^S:G_{F,S}\longrightarrow\mathrm{GL}_2(C)\) lifting the
restricted level-431 representation with cyclotomic determinant
and arithmetic Frobenius traces \(T_w\) for all \(w\nmid 2\cdot431d\).
It is unique up to strict equivalence in a fixed residual frame.
Even after extension to \(T\), any solution of the marked problem
with these traces must have this underlying representation.
\end{theorem}

\paragraph{Descent from principal level.}
We use \href{https://arxiv.org/pdf/1804.00136\#page=49}{Caraiani, Gulotta,
Hsu, Johansson, Mocz, Reinecke and Shih, Theorem 6.1.4}
and the construction on \(G_{F,S}\) in \S\S{}6.5--6.7.
It gives a representation into the localised \emph{derived}
spherical image itself at small level for a non-Eisenstein system
when the coefficient prime splits completely in the CM field.
Take \(\mathrm{GL}_2/F\), weight zero coefficients, and principal
level \(K'\) modulo \((431)\) at both primes, maximal elsewhere.
This meets the smallness condition of \S6.1 at the odd prime 431.
Two splits, and \(S\) includes all required primes.

We explain why that image maps onto \(T^S\).
With constant coefficients \(W/2^j\), absolute cohomology in
degree one on each component is the character group of the
arithmetic group with these additive values. At the original
level use group cohomology, retaining stabilisers. Start on the
effective principal component. Inflate across the scalar kernel
and extend by central translation to the adelic level \(K_0((431))\).
Inflation is injective on characters. Translation works because
the class group has order one or three and acts on determinant
components by squaring, simply transitively. Now restrict to
\(K'\), where ordinary cohomology of the locally symmetric
space computes group cohomology.

These maps intertwine the Hecke correspondences away from \(S\).
For inflation, the central kernel belongs to both correspondence
subgroups, so the coset sums in transfer are unchanged. Central
translation commutes with the correspondences. For restriction
the map from the flag correspondence to the base is pulled back
under the level change, on both legs. Indeed the cosets for the
flag are local at \(w\), and passage to \(K'\) changes only the
431-components. This is the restriction--transfer formula on
the disjoint union of the component groups. It uses no division
by the degree. The central double cosets act as one on the
translated classes.

If a character dies on restriction, it vanishes in particular on
the principal congruence subgroup of the original component.
It factors through the image modulo 431 in the two Borels.
The kernel of diagonal projection has odd order, so only the
diagonals matter. On the subgroup for \(T_{(3)}\), conjugation
by \(\operatorname{diag}(3,1)\) preserves both diagonals.
Transfer after restriction therefore acts on this character by
\(1+9=10\). On our localisation \(T_{(3)}\) is a unit. Thus
restriction is injective there at every \(j\).

Any relation in the small-level derived action is consequently
zero on the localised finite-coefficient degree one for every
\(j\). By Theorem~\ref{th:twodegree} and
Proposition~\ref{th:effective31} it is zero in degree two as well,
by adjointness and perfect duality over the self-injective ring
\(W/2^j\). By the proof of Theorem~\ref{th:precision} it lies in
\(2^j\operatorname{End}_{D(W)}\) for every \(j\), hence is zero.
This proves the claimed quotient even on the extension term.
Localise the small-level algebra at the inverse image of the
maximal ideal. The residual polynomials are those of the
absolutely irreducible restriction, so the ideal is non-Eisenstein.
Pass the cited representation to \(T^S\), using the dual if
converting geometric to arithmetic Frobenius. The polynomial is
\(X^2-T_wX+Nw\), and Chebotarev gives the determinant everywhere.

\paragraph{Fourteen traces.}
There is a useful safeguard against circularity here. Use the
tangent space allowing \emph{all} ramification at \(S\) with
fixed determinant. Write \(K=F(r)\), \(r^3-r-8=0\). The space
of strict classes is
\[
  H^1(G_{F,S},\operatorname{ad}^0\bar\rho)/
         \langle\chi_{-431} I\rangle
   \simeq K(S_K,2)/\langle-431\rangle ,
\]
where the squareclasses have even valuations away from \(S_K\).
Indeed the three matrices \(E_{12},E_{21},I+E_{12}+E_{21}\)
form a permutation basis. Conjugation by an infinitesimal
change of frame of trace one quotients by the displayed class,
as one sees using an order-three residual matrix for that
change. Shapiro and Kummer theory give the identification.

For a three-cycle the derivative of trace sums the three
coefficients of the cocycle. For a transposition it sums the
two exchanged ones, by multiplying the basis matrices by a
representative of each cycle type and taking traces. The sum
around the orbit is the Kummer bit on the corresponding power
of Frobenius, hence the reading at the unique relative degree
three or two prime of \(K\), respectively.
Put \(o=(1+\sqrt{-d})/2\) and denote \((p,o-a)\) by \(p_a\).
Use the following lists \(\mathcal L_d\), with parentheses for
inert primes.
\[
\begin{array}{c|l}
7 &(3),(5),11_5,11_7,23_{10},37_9,37_{29},43_{19},43_{25},\\
  &67_{12},67_{56},71_{32},71_{40},79_{13}\\
31&(3),5_2,5_4,7_3,7_5,19_6,19_{14},47_{22},47_{26},\\
  &67_{31},67_{37},71_{27},101_{38},101_{64}
\end{array}
\]

Here and below the replay is \texttt{check\_bianchi\_full.py}.
The certified class numbers are two and three, respectively,
and both \(S_K\)-class groups are trivial. The twelve places in
\(S_K\), two fundamental units and \(-1\) give fifteen independent
bits before quotienting. The script uses \texttt{bnfcertify}
and \texttt{bnfsunit}, checks the residue degrees, and raises
the fifteen representatives to half the order of each residue
multiplicative group. The resulting binary matrices both have
rank fourteen. Replacing the embedding of \(F\) by its conjugate
permutes the squareclasses by an automorphism and preserves rank.

Consequently two lifts to any complete Noetherian local
\(W\)-algebra with residue field \(k\), unramified outside \(S\)
with this determinant, are strictly equivalent if they agree
on these fourteen traces. Induct on the powers of the maximal
ideal. Once aligned at the preceding power, their difference
has components in the tangent space just computed, and all
fourteen derivatives vanish. Correct the frame at this power
and pass to the limit. In particular these traces generate
\(T^S\). A relative tangent functional killing them would
induce the constant representation up to conjugacy, hence kill
every away trace. Those generate \(T^S\) by definition, so
Nakayama applies.

\paragraph{Recovering the full integral algebra.}
Let \(s=7,6\), respectively, so \(2^s\) kills the torsion of
the derived endomorphism space. The saturation on the four free
columns in Appendix~\ref{sec:bianchi-marks} shows that every
intermediate algebra \(U\subseteq T'\subseteq T\) has free
image \(B\). For \(j\ge s\) its image at precision \(2^j\)
is \(T'/2^jT'\). Indeed, if \(2^je\in T'\) for a derived
endomorphism \(e\), its free part before multiplication lies
in the saturated image. Subtract a lift in \(U\) from \(e\).
The torsion remainder dies under \(2^j\).

At \(j=s+1\) the following entries are additive lengths of
the unital algebras generated by the indicated operators on
degree one. Write \(L\) for the fourteen and \(W_*\) for the
two involutions.
\[
\begin{array}{c|rrrrr}
 d & C & L & C,L,W_* & U & U,L,W_*\\ \hline
 7 &71&71&71&86&86\\
31 &53&53&53&58&58
\end{array}
\]
The replay applies the additional correspondences to the
projected symbol columns of Appendices~\ref{sec:split-comparison}
and~\ref{sec:bianchi-relations}, then closes under multiplication
by Smith reduction with the column moduli. For \(d=7\) the
normaliser rule of Appendix~\ref{sec:bianchi-relations} applies
with \(\pi=11+10o\) and its conjugate. For a finite row \((1,x)\)
subdivide the edge from infinity to \(x/\pi\) after reindexing
the frame. For the infinite row the endpoint is zero.

By the last two columns, each added operator differs from an
element of \(U\) by an element of \(2^jT=2^jU\), the equality
following from the common free image. This proves \(T=U\),
since the prime over \(d\) and both dyadic operators were in
the original list. The first three columns and
\(2^jU\subseteq 2C\) from Appendix~\ref{sec:bianchi-marks}
now give \(T^S=C\) by Nakayama and put both signs in \(C\).
This proves the theorem. \(\square\)

\begin{corollary}[The remaining obstruction]\label{th:bianchi-local}
Put \(V_s=T/2^sT\) and let \(C_s\) be the image of \(C\)
in \(V_s\). In order \(d=7,31\) the lengths of \(V_s\) are
\(82,54\), and those of \(C_s\) are \(67,49\).
Take the unique strict class over \(C_s\) with cyclotomic
determinant, unramified outside \(S\), matching just
\(\mathcal L_d\). Over \(V_s\) perform the following three
tests on that class.
\begin{enumerate}
\item At \(\mathfrak d\) require trivial inertia and trace
\(T_{\mathfrak d}\) on Frobenius.
\item At one prime over 431 require tame inertia trace two
and the prescribed Frobenius sign on coinvariants.
\item At one prime over two require the finite flat ordered
problem with the specified unit \(\beta_i\).
\end{enumerate}
A marked representation over \(T\) with all the prescribed
operators exists if and only if all three tests pass.
Equivalently it suffices to find a marked lift over \(V_s\)
matching the fourteen traces, \(T_{\mathfrak d}\), both
signs and both ordinary units.
\end{corollary}

\paragraph{Proof.}
Existence and uniqueness before the tests follow from
Theorem~\ref{th:bianchi-full} and its fourteen-trace argument.
The drop in each length from \(s+1\) to \(s\) is four since
\(2^sT\subset C\) is free of rank four. Conjugation of the
base field acts on the complex and its image, preserving
the localisation by rational restriction. It exchanges the
two signs and the two units. Applying it on coefficients or
conjugating the Galois argument gives equivalent lifts after
identifying the residual frames, by the away traces and
absolute irreducibility. Thus one test in each split pair
suffices for vanishing on the whole ring.

On the free image \(B\) the representation is rational base
change by the good traces. All tests pass there, with signs
normalised as the coinvariant Frobenius values. Now use
\[
             T=B\times_{B/2^sB}V_s ,
\]
as in (BM5) with \(2^sT\) meeting torsion trivially. The
local conditions are closed equations. At 431 wild inertia
and the odd tame factors die in the pro-two congruence kernel,
since their residual action is trivial.
For a tame generator \(\tau\) write \(N=\rho^S(\tau)-I\).
Trace two gives \(N^2=0\). In the basis \((Ny,y)\) of
Lemma~\xref{I.1}{lem:tamemark}, test the lower right Frobenius entry.
At two one must test factorisation of the \emph{actual framed
restriction with its unit} through Theorem~\xref{I.2}{th:threeclasses}.
In particular testing only the two matrices in (BM3) would
omit a check. One may use the finite flat test by Hopf orders
at the end of Appendix~\ref{sec:bianchi-marks}, together with
both ordinary identities. Thus vanishing on the two projections
suffices. For the last formulation any proposed finite solution
is already equivalent to the reduction of \(\rho^S\) by the
fourteen traces. This removes the infinite list of matching
conditions. \(\square\)

\paragraph{What to evaluate at two.}
The residual restriction is trivial, so the local map factors
through the maximal pro-two quotient. Choose a third reciprocity
lift over \(5\) in addition to \(\tau,F_v\) over \(-1,2\).
They generate by local class field theory and the Frattini
criterion. First test the traces and minors of the two matrices
in Theorem~\xref{I.2}{th:threeclasses}. If these pass, their entries
and \(\beta_i\) specify a unique point of that framed ring.
The remaining matrix, on the lift over \(5\), must equal the
value of the universal representation at this point. Equality
suffices because it makes the two representations agree on
generators. This last value is part of the local test.

\paragraph{The largest marked quotient.}
More generally, for a quotient of \(T\) keep \emph{both} places
in each split pair. Let \(\mathfrak o\subset T\) be generated by
the inertia differences and Frobenius trace discrepancy at
\(\mathfrak d\), the tame trace and sign discrepancies, and the
images of the two defining ideals in the unrestricted framed
dyadic rings with their unit variables. Use the representation
of Theorem~\ref{th:bianchi-full} and the given operators throughout.
Then a quotient \(T/I\) admits the marked representation if and
only if \(\mathfrak o\subseteq I\). Indeed the underlying lift
is forced even over \(T/I\), and the tests are equations in
that lift invariant under change of frame. This also proves
independence of the choices in defining the ideal.

By (BM1) the rational-trace projection is now defined on all
of \(T\). The representation there is the rational one with
two independent units. Indeed all underlying traces and both
signs belong to \(C\) and project to \(A\), where they agree
by base change. Hence
\[
  \mathfrak o\subseteq\ker(T\to P)\subseteq T_{\rm tors},
  \qquad
  \mathfrak o\ \hookrightarrow\ V_s .
\]
Thus the obstruction itself survives at the stated precision.
The remaining problem is to evaluate these local restrictions
of a specified representation. Neither the Smith calculations
nor the existence theorem away from \(S\) proves
\(\mathfrak o=0\). The conditional kernels of Appendices
\ref{sec:bianchi-marks} and~\ref{sec:detectors} concern
\(R\to T\) if this ideal vanishes. A compatible action of
the derived deformation ring would require a further argument.

\supplements
\setcounter{section}{8}
\section{Minimal dihedral comparison at any odd inducing order}\label{sup:mindih}\label{group:p9}
Use Section~\xref{I.1}{sec:negative}. Thus \(N>4\) is squarefree,
\(N\equiv7\bmod8\), and \(\psi\) is an unramified character of
\(k_0=\Q(\sqrt{-N})\) of odd order \(n>1\), trivial above two.
Write \(\Omega\) for its field, \(K\) for a reflection field,
\(k\) for the residual trace field and
\(\bar\rho=\operatorname{Ind}_{k_0}^{\Q}\bar\psi\).
In particular \(\bar\rho|_{G_2}=1\). Put
\[
 V=\operatorname{ad}^0\bar\rho/kI,\qquad
 S_0(V)=\{a\in H^1(\Q,V): a|_{I_v}=0\ (v<\infty),
                                    \ a|_{G_{\mathbf R}}=0\}.
\]
After splitting the rotations, \(V\) is the off-diagonal plane.
The two tests below concern different class groups.

\begin{theorem}[Minimal dihedral comparison]\label{th:mindih}
Suppose \(P=\operatorname{Cl}(k_0)[2^\infty]\) has exponent
dividing two and \(S_0(V)=0\). Odd class number of \(K\)
suffices for the second test. Over \(W(k)\) take the problem of
Section~\xref{I.1}{sec:deform} for \(\bar\rho\), with cyclotomic
determinant, ramification confined to \(2N\infty\), trace two
on level inertia, finite flatness at two and both ordered ordinary
and trace equations with variable unramified unit \(\alpha\).
Then \(\mathcal R\xrightarrow{\sim}\mathcal T\) for the full integral
weight-two block at \(\Gamma_0(N)\).
Write \(A=\mathcal T/2\), let \(C\) be its good odd trace algebra,
\(U(I)=\prod_{p\mid I}U_p\), \(u=1+U(N)\), and put
\(r=\dim_k C/(1+U_p:p\mid N)\). Then
\[
  \dim_k A=2r|P|,\qquad \dim_k uA=(r-1)|P|,\qquad
  t(A)=3,\qquad M=2,\qquad r\ge2 .
\]
More precisely, there is a simultaneous splitting
\[
 \begin{gathered}
 (A,C)\simeq k[P]\otimes_k (B,B_{\rm tr}),\qquad
 B=B_{\rm tr}\oplus kz,\quad z\mathfrak m_B=0,\\
 B_{\rm tr}=k[u_0,x]/(u_0^2,u_0x^{r-1},x^r-u_0f(x)),
 \qquad f\in(x^2)\bmod x^{r-1}.
 \end{gathered}
\]
Here \(u_0\) is the image of \(u\) on killing the chosen genus
shifts. If the rotations are nonsplit over \(k\), then \(f=0\).
\end{theorem}

This includes \(n=3,5\) in the nonsplit case. The proof gives
parameters passing the three-class test of P10.1.

\subsection*{Proofs}

A comparison need not wait for a formula for the depth. We will
count the two trace chains on the Hecke side and use one of them
to stop both chains in the universal ring. The main difficulty
at composite level is that the total Fricke operator need not
belong to the factor left after the other signs are removed.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:mindih}
\noindent\textbf{\ref{th:mindih}\quad Minimal dihedral comparison.}\par\nobreak

\begin{proof}[Proof of Theorem~\ref{th:mindih}]
\emph{The two tangent bounds.}
The rotation subgroup has odd order and acts on \(V\)
with characters \(\bar\psi^{\pm2}\), neither trivial. Thus
\(H^i(\operatorname{Gal}(\Omega/\Q),V)=0\) for all \(i\).
Restriction and class field theory identify \(S_0(V)\) with
\[
 \operatorname{Hom}_{\F_2[\operatorname{Gal}(\Omega/\Q)]}
                  (\operatorname{Cl}(\Omega)/2,V).
\]
Indeed the only inertia still to check on descending a class
is generated in the quotient by a reflection. Its \(H^1\)
on \(V\) vanishes since it exchanges the two Fourier lines.
The same applies at infinity. Alternatively \(V\) is a direct
summand of the permutation representation on the embeddings of
\(K\), by the two Fourier lines in Section~\ref{sec:dihedral}:
in the rotation basis project the permutation basis to the
conjugate reflection matrices \(S_i\). The two characters
occur once and \(n\) is odd, so Fourier inversion splits
this projection equivariantly.
Shapiro embeds \(S_0(V)\), after extending scalars if necessary,
in the unramified quadratic characters of \(K\) split at real
places. This proves the sufficient test.

The construction in Theorem~\xref{I.1}{th:comparison} gives the
surjection over \(W(k)\) for the same reasons.
Section~\xref{I.1}{sec:negative} supplies the unique refinement,
and restriction of scalars in the integral lattice argument
just takes more copies over \(\Z_2\). In every finite quotient
\(S\) of \(\mathcal R/2\), including \(A\), the
trace basis (Lemma~\xref{I.1}{lem:fourmat}) defines \(\rho\) over
the trace ring \(C_S\), and \(S=C_S[\alpha]\). The
tame marks (Lemma~\xref{I.1}{lem:tamemark}) lie there in \(C_S\)
and square to one. Use \(\tau,\sigma\) over two lifting local
reciprocity of \(-1,2\), with \(\sigma\) arithmetic Frobenius,
and write \(H=\rho(\tau)-I,\ F=\rho(\sigma)\).

Project a trace tangent to \(H^1(\Q,V)\). At an odd level
prime a lifted inertia generator squares to one in
characteristic two, so the restriction again factors through
a reflection and is zero in cohomology. Elsewhere away from
two the class is unramified, and at infinity it vanishes.
At two the finite flat test (Lemma~\xref{I.1}{lem:flattest}) on the
submodule \(C_S^2\) gives unit characters, generated by
\(-1,5\) with \(5\) unramified. Evaluation on \(\tau\)
therefore injects the allowed plane classes into \(V\) by
\(S_0(V)=0\).

Their image is isotropic. Cup two such classes using the
invariant alternating form on the plane (the trace of the
matrix product). All odd local invariants vanish by
unramifiedness. At two the terms involving \(5\) vanish
and \((-1,-1)_2=-1\), so the invariant is precisely the
pairing of the two evaluations, in additive bits. Global
reciprocity makes it zero, coordinate by coordinate over
\(\F_2\) \cite[I, Theorem 4.10(b)]{I.3-MilneADT}. This bounds
the plane contribution by one.

The scalar kernel is represented by combinations of
rational quadratic characters
unramified outside \(2N\infty\) with even valuation at two,
modulo the character of \(k_0\). Indeed in a rotation basis
the extra coboundary from a diagonal matrix unit gives just
that character. Trace tangents inject into cocycles modulo
full matrix coboundaries since the traces generate.
Thus the scalar kernel lies in the span of the \(d=\omega(N)-1\)
even genus characters and the character \(\xi\) of \(\Q(i)\).
Only \(\xi\) among these reads one at \(\tau\).

\emph{Removing the genus directions.}
Choose a basis \(I_1,\ldots,I_d\) of the level divisors congruent
to one modulo four, modulo squares. They complement \(N\), so their
ramified classes form a basis of the elementary group \(P\).
For \(y_i=1+U(I_i)\), Theorem~\xref{I.1}{th:twist-grading} gives
\[
 E=k[y_1,\ldots,y_d]/(y_i^2)\simeq k[P],\quad
 A=E\otimes B,\quad C=E\otimes B_{\rm tr},\quad
 J=\ker(C\to k[P])=E\otimes\mathfrak n
\]
where \(B,B_{\rm tr}\) are obtained by killing the shifts and
\(\mathfrak n=\mathfrak m_{B_{\rm tr}}\), since \(k[P]_0=k\).

The genus twists are detected by the \(y_i\) even on the
universal trace side. To see the readings also at a ramified
prime \(p\), represent a genus character by the product of
prime discriminants omitting \(p\), changing it by \(-N\)
if necessary. It is then unramified at \(p\) and its value
on the coinvariant line is its value on the ramified class.
The change by \(-N\) is a coboundary. Thus the matrix of
readings is invertible by genus theory. The character \(\xi\)
kills these shifts and reads one on \(u\).

Consequently a tangent killing \(H\) comes from genus
characters, and killing the \(y_i\) as well makes it zero.
The \(y_i\) and the entries of \(H\) generate the trace
ring by the two tangent bounds. The latter entries vanish
under the unramified class projection, so they generate
\(J\) as an ideal of \(C\). In particular \(u\in J\).
The ordered equation \(HF=T_2H\) gives \(T_2J\subset J\).
Since \(T_2\) satisfies a monic quadratic and the doubled
class quotient has basis \(1,Y\) over \(E\), we have
\(A=C\oplus E T_2\) as vector spaces.

Now \(e(B_{\rm tr})\le2\). If it were at most one, \(B\)
would be generated by two elements as a module over a truncated
polynomial ring, so its socle would have dimension at most two.
But \(t(B)=t(A)=2M-1\ge3\) by Section~\xref{I.1}{sec:negative}
and the one-dimensional socle of \(E\).
Thus the scalar tangent \(\xi\) and one nonscalar tangent
both occur after killing the shifts. In particular \(u_0\)
is primitive and \(B_{\rm tr}/u_0=k[x]/x^r\) with \(r\ge2\).
Both this quotient and \(u_0B_{\rm tr}\) are cyclic over
\(k[x]\). Their \(x\)-kernels bound \(t(B_{\rm tr})\) by two.
Since \(B/B_{\rm tr}\) is one-dimensional, equality holds,
\(t(B)=3\), and there is a socle lift \(z\) of the extra
class. Hence \(u_0 B=u_0 B_{\rm tr}\).

\emph{The length after descent.}
Write \(\widehat H(A,u)=\ker(u)/uA\).
By Theorem~\xref{I.1}{th:frickequot} this is free of rank two
over \(E\) via the class projection. We must justify passing
this calculation through the shifts. Remove one at a time,
writing \(A=A_0[y]/y^2,\ u=u_0'+yv\). Here \(v\) is
nilpotent since \(u\in E\otimes\mathfrak n\).
Put \(H_0=\widehat H(A_0,u_0')\). The sequence for
\(yA\subset A\), with differential multiplication by \(u\),
gives
\[
 0\longrightarrow H_0/vH_0\longrightarrow\widehat H(A,u)
   \longrightarrow H_0[v]\longrightarrow0 .
\]
Indeed a lift of a cycle \(a\) has differential \(yva\).
Multiplication by \(y\) induces the natural map
\(H_0[v]\to H_0/vH_0\). Since the end terms have equal
dimension, freeness over \(k[y]/y^2\) makes that map an
isomorphism. A nilpotent operator with this property is
zero, as any longer Jordan block would give a kernel
vector in the image. Reduction modulo \(y\) therefore gives
\(H_0\), free over the remaining shifts. Iterating gives
\(\dim\widehat H(B,u_0)=2\). For \(s_0=\dim u_0B\) we get
\[
                 r+s_0+1=\dim B=2+2s_0 .
\]
This proves the length formulas, including the original
Fricke rank by Theorem~\xref{I.1}{th:frickequot}.

\emph{One coefficient that must survive.}
Work in \(B_{\rm tr}/u_0\subset B/u_0B\).
Its tangent is nonscalar, hence its inertia coefficient is
nonscalar by injectivity on the plane. In a suitable basis
\(w=H_{12}\) is a parameter. A lower shear with entry
\(H_{11}/w\) gives
\[
 H=\begin{pmatrix}0&w\\ \kappa&0\end{pmatrix},\qquad
 F=\begin{pmatrix}a&wb\\ \ell&a+s\end{pmatrix},\qquad
 w\kappa=0,\qquad wL=0,\quad L=\ell+b\kappa .
\]
Here \(H^2=0\) and \(\Tr(HF)=0\) by the local identities.
The choice of \(b\) does not affect \(L\) since
\(\kappa\in(w)\). We claim \(L\ne0\) in every such basis.

Project the integral order to its image on \(W_N=-1\)
and reduce that image modulo two. In this reduction \(u=0\).
Put \(\Theta=\prod_i(1+U(I_i))\) integrally. Then
\(\Theta T_2\) still lies outside the reduced trace image.
Indeed both class copies in Section~\xref{I.1}{sec:negative}
have integral lifts with this sign. In \(g\Theta_0\) and
the square of the inverse coefficient-Frobenius lift, the
common Fricke factor of the binary theta series squares
to give sign \(-1\), as in Theorem~\xref{I.1}{th:frickecancel}.
Apply the local projector on the saturated integral
expansion lattice of this sign. Their reductions already
belong to our summand, so the doubled class action factors
through the reduced image. There \(\Theta\) acts by the
nonzero norm element \(\prod y_i\) in \(E\), and
\((\prod y_i)Y\notin E\).

If \(L=0\), then \(F=aI+bH+s e_{22}\) modulo the shifts
and \(u\). Lift the basis and the three coefficients from
the integral trace ring. Put \(P_\tau=\rho(\tau)+I\).
In the integral sign image we have
\[
 \Theta\big(F-\tilde aI-\tilde b(\rho(\tau)-I)
                  -\tilde s e_{22}\big)=2Q,\qquad
 \Theta(P_\tau)_{22}=2q .
\]
Indeed multiplication by \(\Theta\) kills each shift modulo
two and the sheared diagonal of \(H\) is zero in the quotient.
As \(\chi_{\rm cyc}(\tau)=-1\), the integral equations give
\(\Tr P_\tau=2,\ P_\tau F=\alpha P_\tau\) and
\(P_\tau(\rho(\tau)-I)=0\). Multiply by \(P_\tau\), take
traces and cancel two in the torsion-free image to obtain
\[
       \Theta\alpha=\Theta\tilde a+\tilde s q+\Tr(P_\tau Q).
\]
The entries of \(P_\tau\) and \(\tilde s\) reduce into the
image of \(J\), the latter because the class Frobenius has
trace \(c+c^{-1}=0\). Since \(J\) is an ideal even in \(A\),
the right side reduces into the trace image. This contradicts
\(\alpha\bmod2=T_2\). Thus \(L\) is a unit times \(w^{r-1}\).

\emph{When the correction vanishes.}
In \(B_{\rm tr}/u_0=k[w]/w^r\) we claim
\(\Tr F\in(w^{r-1})\) when the rotations are nonsplit.
Extend scalars to split them. Lift a generating rotation to one
of order \(n\) in the image by powering, and diagonalise it.
Its eigenvalues are constant by odd order. In this basis write
\(H=\left(\begin{smallmatrix}a_0&b_0\\c_0&a_0\end{smallmatrix}\right)\).
The inertia tangent is nonzero on the plane. Its two off-diagonal
components are exchanged, up to scale, by coefficient conjugation
since the residual eigenlines are exchanged. Both are therefore
nonzero. As \(a_0^2=b_0c_0\), \(a_0\) has order one if \(r\ge3\).
For \(r=2\) the claim is immediate.

Use \(t=b_0/(1+a_0)\) as parameter. For each global \(g\)
divide \(\rho(g)\bar\rho(g)^{-1}\) by its upper left entry.
In the resulting matrix the diagonal entries are even series
in \(t\), and the off-diagonal entries odd. Here is the induction.
The second diagonal entry is the inverse square of the dividing
unit plus the product of the off-diagonal entries. This proves
each odd-degree assertion given the preceding degrees. At an
even degree \(i>0\), the two off-diagonal coefficients form a
cocycle in \(V\). Indeed in multiplying the normalised matrices
the second is first conjugated by the residual monomial matrix.
All lower terms respect parity, including division by the new
upper left entry, so the first possible errors add under the
residual action.

This cocycle factors through the image of the lift. As for the
tangent, reflection inertia and real conjugation give zero local
classes. At two the residual action is trivial, hence its restriction
is additive. Over an unramified extension reducing the local image
to inertia, its binary components are sums of inertia entries,
since inertia differences multiply to zero. The finite flat test
therefore gives unit classes, also downstairs by valuation parity.
The plane bound above applies after scalar extension. The cocycle
is proportional in cohomology to the linear one, but its upper
component on \(\tau\) vanishes by the choice of \(t\), while the
linear one is one. The resulting coboundary vanishes on the
chosen rotation, which has no fixed vector on \(V\). Thus the
cocycle itself vanishes, completing the induction.

Now divide \(\Tr(HF)=0\) by \((1+a_0)F_{11}\).
The two cross terms are even. The remaining term is
\[
           \frac{a_0}{1+a_0}\,\frac{\Tr F}{F_{11}} .
\]
The second factor is even and the odd part of the first has
order one. Hence \(\Tr F\in(t^{r-1})\), as claimed.

\emph{Four equations in the Galois kernel.}
Take \(S=(\mathcal R/2)/(y_i)\), with its map to \(B\).
Use closed trace rings, or take limits of their images in
the radical quotients. The same tangent bound and the map
to \(B_{\rm tr}\) give \(e(C_S)=2\).

Write \(u\) also for the total shift in \(S\).
Twist by \(1+u\xi\) as in Lemma~\xref{I.1}{lem:signtrace}, obtaining
\(\rho'\) with trace ring \(C'\). Then \(C_S=C'[u]\)
and \(\rho'\) is defined over \(C'\) up to conjugation.
All its tame marks are one since \(\xi(I_i)=0,\ \xi(N)=1\)
and \((1+u)^2=1\). The tangent bound still applies.
Indeed over an unramified extension killing a Frobenius power
for \((\rho,\xi)\), the inertia image of this pair embeds
additively by the inertia differences and \(\xi\).
Every binary character of it is a sum of unit readings by
the finite flat test (Lemma~\xref{I.1}{lem:flattest}) before twisting.
Restriction to this extension detects odd valuation.
Thus the tangents of the twisted trace ring still give unit
classes at two. The tame readings remove the whole scalar
kernel, so \(e(C')\le1\). Reduction to \(B_{\rm tr}/u_0\)
gives equality.

Choose the sheared form over \(C'\) as above, with parameter
\(w=H'_{12}\). Write \(H',F'\) for the twisted matrices,
retaining \(a,b,\ell,\kappa,s,L\). As \(w\kappa=0\) in
\(S\), reduction to \(B_{\rm tr}/u_0\) gives
\(\kappa\in(w^{r-1})\) and \(L=w^{r-1}\theta\) with
\(\theta\) a unit. Also \(s\in(w^2)\) by the determinant.
Choose power series representatives in \(w\).
The lift of Frobenius with reciprocity argument two has
\(\xi(\sigma)=0\), so \(F=F'\) and \(H=(1+u)(H'+uI)\).

Lift this frame to the universal special fibre. By the tangent
calculation the framed dyadic ring modulo two with the \(d\)
variables \(y_i\) adjoined surjects onto it. Use coordinates
\[
 h=H_{11}/(1+H_{11}),\quad w=H_{12}/(1+H_{11}),\quad v=J_{11},
 \qquad J=F-\alpha I .
\]
Here \(h=u\) in \(S\). Take the \(d\) relations \(y_i^2\) and
the following four modulo the shifts:
\[
 H_{21}/(1+H_{11})=\kappa(w),\qquad J_{12}=wb(w),\quad
 J_{21}=\ell(w),\quad v=a(w)+\alpha .
\]
They hold in \(S\), so after subtracting multiples of the
\(y_i\) they lift to the Galois kernel.

\emph{Why these equations suffice.}
After setting the shifts to zero and eliminating, only the
minors of \([H\ J]\) remain in \(\Lambda=k[[h,w,v]]\).
Let \(I=\ker(\Lambda\to B)\), \(\mathfrak t=(h,w,v)\).
Write \(J_2\subset I\) for the ideal of the minors. We work
in \(\Lambda/(J_2+\mathfrak t I)\). If its length is at most
\(\dim_k B\), the surjection onto \(B\) is an isomorphism,
so \(I/J_2=\mathfrak t(I/J_2)\). Nakayama then gives \(I=J_2\).
This precaution matters since \(h^2=0\) has yet to be proved
in this quotient. Here \(\alpha+\alpha^{-1}\) can be replaced
by \(s\) in products with the radical since they agree in \(B\).
The minors give \(h^2=w\kappa,\ v(v+s)=wb\ell\) and
\[
 \begin{pmatrix}
 hv+w\ell&hwb+w(v+s)\\
 \kappa v+h\ell&\kappa wb+h(v+s)
 \end{pmatrix}=0 .
\]
Multiply the upper right by \(\kappa/w\) and add the lower left.
As \(w\kappa\in I\) and \(s\in(w^2)\), this gives \(hL=0\).
Adding the diagonal entries gives \(wL=hs\). Thus
\[
        hw^{r-1}=0,\qquad w^r=h f(w),\qquad f=s/\theta .
\]
For nonsplit rotations the preceding parity argument gives
\(s\in(w^{r-1})\) on reduction modulo \(w^r\), so \(hf=0\).
Write \(\kappa=cL\) in \(k[[w]]\). Then \(h^2=hcs\).
In \(B\), \(h^2=0\) and \(hB_{\rm tr}\) is cyclic over
\(k[[w]]\) of length \(r-1\), generated by \(h\).
Hence \(cs\in(w^{r-1})\), so \(h^2=0\) already here.
The remaining equations eliminate \(hv,wv,v^2\) in favour of
\(h,w\), using \(s\in(w^2)\). A spanning list is therefore
\[
  1,w,\ldots,w^{r-1},\qquad h,hw,\ldots,hw^{r-2},\qquad v .
\]
These \(2r\) elements already map onto \(B\) of dimension \(2r\).

Restoring the square-zero shifts costs at most \(2^d\), by
filtering by each principal ideal. The resulting bound is
\(\dim A\), proving equality throughout and the presentation
with \(x=w\). In particular these \(d+4\) equations form a
system of parameters in the Cohen--Macaulay source of
Theorem~\xref{I.2}{th:threeclasses}. Its parameter quotient is \(A\)
itself, so the Koszul map identifies all three socle classes.
The integral comparison lemma (Lemma~\xref{I.1}{lem:integral})
gives the integral assertion.
\end{proof}

\paragraph{Scope.}
The comparison includes infinitesimal lifts and the ordinary
unit. The nonsolvable hypothesis of \cite[Theorem 4.1(1)]{I.3-KhW}
and the nonsplitting hypothesis of \cite[Theorem 5.2.1(5)]{I.3-Allen5}
each exclude these systems. Allen's integral comparison
\cite[\S4, Theorem 4.3]{I.3-AllenWatkins} assumes a
tr\`es ramifi\'ee local image of order two. Here the local
residual image is trivial. The argument leaves open the case
where further unramified plane classes survive, or where
ramified classes fail to generate \(P\).

\subsection{Recognising depth two}\label{sec:mindihdepth}
After setting all \(U_p=1\), the largest \(a\) for which a
trace parameter can map to \(t\) in a marked lift over
\(k[t]/t^a\) is \(r\). Indeed the quotient just proved is
\(k[x,z]/(x^r,xz,z^2)\). The first decision requires only
two local evaluations.

In the notation of Section~\ref{sec:unitcoeff} choose a unit
of \(K\) with \(\mathsf D_\eta\ne0\). Then
\[
             r=2\quad\Longleftrightarrow\quad
                       \Tr(\mathsf D_\eta G)\ne0 .
\]
To see this, project its Kummer class by Shapiro and
\((v_i)\mapsto\sum_i v_i S_i\). It is unramified at odd
places since it is unramified over \(\Omega\) there and
the reflection has zero \(H^1\). The same reflection
argument applies at infinity. At two the evaluations on
\(\tau,\sigma\) are the two displayed unit readings of
Section~\ref{sec:unitcoeff}. Thus it spans the plane
direction by the isotropy argument. Write \(H_1,F_1\) for
the coefficients of \(w\) in \(H,F\) after killing the
signs. Scalar changes do not affect \(\Tr(H_1 F_1)\)
since both matrices have trace zero. Changing the tangent
generator multiplies it by a nonzero square. In the sheared
basis this trace is the coefficient of \(w\) in
\(\ell+b\kappa\), which is nonzero precisely for \(r=2\).

\paragraph{Four minimal levels.}\label{par:mindihcases}
Write \(\epsilon_i,\gamma_i\) for the two bits of the unit
at vertex \(i\) of the reflection polygon. The coefficient
of \(t_h\) in the expansion of the test is
\(\sum_i\epsilon_i(\gamma_{i+h}+\gamma_{i-h})\) for
\(1\le h\le(n-1)/2\). The units below have nonconstant
inertia bits, enough for \(\mathsf D_\eta\ne0\) since
\(\Phi_3,\Phi_5\) are irreducible modulo two. For order five
\(t_1,t_2\) are a binary basis. At order three \(t_1=1\).
\[
\begin{array}{r|rcr|cc|rr|rr}
 N&n&|P|&\eta\bmod8&\text{bits}&r\text{ from units}
       &q&d_q&r&\dim_k A\\ \hline
 1319&5&1&71357&01&2&3&8&2&4\\
 2039&5&1&57175&00&\ge3&3&12&3&6\\
 7279&5&2&11537&01&2&5&16&2&8\\
 4119&3&2&575&0&\ge3&5&12&3&12
\end{array}
\]
The reflection polynomials in order are
\[
\begin{array}{ll}
 X^5-X^4+5X^3+X^2-6X-32,&X^5-2X^4-X^3-6X^2+48X-32,\\
 X^5-X^3-44X^2-4X-96,&X^3-X^2-2X-24 .
\end{array}
\]
The companion checker \texttt{check\_minimal\_dihedral.py}
certifies class number one in all four fields, complete
splitting at two, the specified units and polygon edges.
The Galois groups have order \(2n\), signature of \(K\)
is \((1,(n-1)/2)\), and field discriminants are
\((-N)^{(n-1)/2}\). At each ramified prime the orbit
deficit of a reflection already exhausts the discriminant
exponent. Rotation inertia would give at least \(n-1\).
Hence all inertia is generated by reflections, the quadratic
field is \(k_0\) and \(\Omega/k_0\) is unramified.

For a separate upper bound, \(q\) is inert in \(K\), giving
a generating rotation. In the reduced characteristic polynomial
of \(T_q\) on rational plus modular symbols let \(d_q\) be
the multiplicity of \(X^2+X+1\) for \(n=5\) or \(X+1\)
for \(n=3\), multiplied by its degree. Rational plus homology
is free of rank one over the rational cuspidal order
\cite[proof of Lemma 1.37]{I.3-DDT}. Passing to the dual preserves
the polynomial. The full symbol space can also count boundary
classes and incidental matches.
Thus \([k:\F_2]\,2r|P|\le d_q\). The checker uses stable
kernels of the factor on an integral matrix to read this
number. The bound fixes the two depths left open by the
unit test. No
symbol dimension enters the integral comparison.

As a check of Theorem D (Paper 2) at composite
base level, the same checker splits the rational symbols
by both prime involutions before taking the primary part.
At \(4119\) and \(7279\) the respective dimensions over \(k\)
in order \(++,+-,-+,--\) are \(2,4,4,2\) and \(1,3,3,1\).
The second row divides the binary counts by two.
These dimensions test the sign ranks, leaving the integral
splitting to the proof.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\clearpage
\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading{II}
\title{Integral Geometry and Modular Quotients}
\runningtitle{II. Integral Geometry and Modular Quotients}
\author{Roy van Rijn}
\date{}
\bookstart{II}{0}{II. Integral Geometry and Modular Quotients}
\maketitle
\begin{abstract}
At level \(431\cdot41\cdot61\) the embedded modular dual, the
Shimura Jacobian and the optimal modular quotient have residual
multiplicities \(2,8,18\), respectively, in the same rational
Jacquet--Langlands packet. We compute component groups, polarisation
kernels and, in each direction, the minimum contribution of the
chosen maximal ideal to \(v_2(\deg f)\) for a rational Hecke-equivariant
isogeny \(f\). Two minimisers in the same direction can have
nonisomorphic local kernels. We also give a four-torsion criterion
for the Manin index. At \(431\) the missing differential is detected
by \(a_2-a_1\) modulo two.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
Papers 1 and 2 of Volume I supply the local equations, the sign lattices and the scalar raising theorem.
A prefix I.\(j\) indicates paper \(j\) of Volume I. Other Roman
prefixes indicate volumes. The P numbers identify supplementary proofs.
\end{readingguide}

\section*{Introduction}\label{intro:V}
\paragraph{Which differential is missing?}
Return to the pair of elliptic curves at \(431\). On each curve
mark the three nonzero points of order two by the roots of
\(y^3-y-8\), as in Section~\ref{sec:connected}. The first point on
one curve and the second on the other reduce to the identity.
The third point \(P_3\) lies on neither connected line.

Map the two copies of \(P_3\) into \(J_0(431)\) by the duals of
the optimal elliptic quotients and add them. The sum lies in the kernel of
the quotient of dimension \(24\). It has a half in the Jacobian
on which dyadic inertia acts through the cyclotomic character.
No such half lies in the kernel. We will see the same discrepancy
in a Fourier expansion, where a single parity test
\(a_2(h)\equiv a_1(h)\pmod2\) determines which differentials
come from the quotient.

\paragraph{An integral question about a quotient.}
Let \(\pi:J_0(M)\to A_g\) be the optimal quotient for a weight-two
newform of trivial character. Its kernel \(B\) is connected. The
pullbacks of invariant differentials on the N\'eron model of \(A_g\)
lie in the lattice of forms in the rational orbit of \(g\) with
integral Fourier coefficients at infinity. The Manin index \(I(g)\)
measures the index of the first lattice in the second.

At \(431\) the local block contains the two elliptic curves and
two conjugate eigenforms from a rational orbit of degree \(24\).
Let \(e\) project onto that orbit. There are two ways to put a
lattice on its rational summand. We can project the whole lattice
or intersect it with the summand. How much larger is the first
lattice, and how does the answer depend on the lattice we start with?

\paragraph{The discrepancy at 431.}
\v{C}esnavi\v{c}ius \cite[Theorem 5.10]{II-CesManin} proved the failure of
the higher-dimensional Manin conjecture at \(431\) and \(2089\).
Here we identify the missing coefficient condition and follow it under
twisting.

Take first the local Hecke order \(T\), then the corresponding
integral cohomology \(H\). Measure the difference between
projection and intersection by
\[
 c_e(L)=\operatorname{length}_{\Z_2}
      \frac{eL}{L\cap e(L[1/2])}.
\]
At \(431\) we find \(c_e(T)=3\) and \(c_e(H)=8\).
Section~\ref{ch:20} compares half the cohomological length with
the length for the order. The local contribution to the valuation
of the Manin index is therefore \(8/2-3=1\).
Which Fourier coefficient detects this last binary dimension?

\subsection*{The missing coefficient condition}\label{intro:coefficient}
Write \(O=eT\) on the affected summand at \(431\). The integral
calculation in Theorem~\ref{th:manintwists} identifies
\[
 O/2O \simeq \F_2[\alpha]/((\alpha-1)^2),\qquad
 T_2\equiv\alpha\pmod{2O}.
\]
The Jacobian Lie lattice has image \(O\) in the rational quotient.
The target Lie lattice contains it with index two. Its image in
\(\tfrac12O/O\simeq O/2O\) must be a one-dimensional \(O\)-submodule.
In the ring of dual numbers just displayed the only such submodule
is the line of \(\alpha-1\). Consequently the larger lattice is
\[
                        O+\Z_2\,\frac{T_2-1}{2}.
\]
An integral functional on \(O\) extends integrally across this lattice
if and only if it takes an integral value on the extra generator.
Under the coefficient pairing \(t,h\mapsto a_1(th)\), that value is
\[
                  \frac{a_2(h)-a_1(h)}2.
\]
This proves the coefficient condition once the lattice comparison
has been made. Every other summand is saturated. The global index at
this squarefree level is therefore two.

In the full block \(T_2-1\) supplied a direction beyond
the good odd traces. After projection onto the degree-24 orbit, the
same operator, divided by two, tests a differential. The projection
and the division are both essential.

\paragraph{Persistence under twisting.}
Let \(Q\) be a finite set of primes \(q\ne431\) congruent to
\(3\bmod4\) and inert in the cubic field of \(y^3-y-8\).
Twisting by the product of their Legendre characters changes the level
to \(431\prod_{q\in Q}q^2\). The local congruence and modular-degree
valuations become \(3+2|Q|\) and \(4+2|Q|\). The binary contribution
stays one on the transported block.

\subsection*{Testing a half on four-torsion}\label{intro:torsion}
Let \(I_2\) be inertia at two and let \(\chi_4\) be the cyclotomic
character modulo four. For an abelian variety \(Y/\Q_2\) put
\[
 D(Y)=2\{P\in Y[4](\overline{\Q}_2):
       \sigma P=\chi_4(\sigma)P\text{ for every }\sigma\in I_2\}.
\]
This retains a two-torsion point precisely when it has a half on
which inertia acts by the specified sign. Theorem~\ref{th:maninfour} gives,
for \(4\nmid M\) and \(J=J_0(M)\),
\[
 v_2 I(g)=\dim_{\F_2}\frac{D(A_g)}{\pi D(J)}
         =\dim_{\F_2}\frac{B[2]\cap D(J)}{D(B)}.
\]
At \(431\) the sum in the opening paragraph generates the
rightmost quotient. The \hyperref[par:half431]{pairing calculation in P4}
uses both optimal elliptic maps and recovers this generator
without computing either projection length.

\paragraph{Two binary dimensions at 1319.}
At prime level \(1319\), let \(e\) project to the unique degree-69
orbit, and restrict to the \(T_3^2+T_3+1\) primary summand. The
projected order has rank four. The calculation of P4 gives
\[
\begin{array}{l|rr}
 &\text{summand rank}&\operatorname{rank}_{\F_2}(2e\bmod2)\\ \hline
 \text{order}&8&2\\
 \text{cohomology}&16&8
\end{array}
\]
The latter binary rank is twice the projected rank, as required by
the connected-lattice criterion. The contribution is \(4-2=2\).
The remaining summands are saturated. The two missing conditions are
\(a_2=a_1\) and \(a_6=a_3\) modulo two on this summand. Hence
the quotient of differentials is \((\Z/2)^2\) and \(I(g)=4\).

Varying the bad primes in the separate family of Theorem~\ref{th:semimanin} gives
infinitely many geometrically nonisogenous, absolutely simple
semistable optimal quotients of even index at levels \(8623q\).
The specified block contributes one to the valuation. Unbounded
valuation remains open.

\subsection*{What can the other orbits contribute?}
For an odd squarefree level, keep the full rational space of the
Atkin--Lehner signs of \(g\). Write it as \(E\oplus L\), with
\(E\) the orbit of \(g\). Include oldforms in \(L\). If \(m(U)\)
is the multiplicity of \(X+1\) in the characteristic polynomial
of \(T_2\) on \(U\) modulo two, Theorem~\ref{th:signbound} gives
\[
                    v_2 I(g)\le\min\{m(E),m(L)\}.
\]
The bound makes a search for a quotient of index divisible by
eight particularly selective. Proposition~\ref{th:signsurvey}
gives maximum index four at prime levels through \(4751\) and
an upper bound of four at odd squarefree levels through \(1000\).
The examples of degrees \(17,19,39\) at \(799,943,1727\)
have index two.

\paragraph{Three lattices at the same level.}\label{par:packet}
How far can an optimal quotient be from its embedded dual?
Add \(41\) and \(61\) successively to \(431\), imposing newness at
each prime. By Theorem~\xref{I.2}{th:scalar} the quotient multiplicity
goes from \(2\) to \(6\) to \(18\). On the dual it stays at \(2\).
The polarisation kernel on the final block has binary dimension
\(192\) and length \(622\) (Section~\ref{sec:polarisation}).

At \(431\cdot41\cdot61\) the same rational constituents occur
in an optimal modular quotient \(O\), its embedded dual \(D\)
and a Shimura Jacobian \(H\) of discriminant \(41\cdot61\).
The common local order has rank \(288\). Counting copies of the
residual representation in the maximal-ideal torsion gives
\[
  \begin{array}{c|ccc}
                  &D&H&O\\ \hline
    \text{multiplicity}&2&8&18
  \end{array}
\]
The transfer in Section~\ref{sec:jl-transfer} keeps the order
and changes the Tate lattice. The component groups in
Section~\ref{sec:components} measure the change in polarisation.
For a rational Hecke-equivariant isogeny, minimise the contribution
of this maximal ideal to the two-adic valuation of the degree.
The minimum is \(302\) from \(O\) to \(H\) and \(798\) in the reverse
direction (Theorem~\ref{th:minima}). The other maximal ideals
make separate contributions.

\paragraph{Where to find the proofs.}
Theorem~\ref{th:manintwists} treats twists at \(431\prod_{q\in Q}q^2\).
Theorem~\ref{th:semimanin} instead varies the bad primes in a
semistable family. The projection in Section~\ref{sec:manintwists}
uses the full integral Hecke order. Its computation at \(431\)
is reproduced in Appendix~\xref{I.1}{par:manincert}. Section~\ref{sup:manin}
proves the lattice formula and the four-torsion criterion.
The connected line in these arguments is the local line studied in
Section~\ref{sec:connected}.

\section{Connected lines and four-torsion}\label{sec:connected}

The generic two-torsion of an ordinary abelian variety can be
constant at two. Which of its lines extends to the connected
part of the integral model? We first identify the line in the
local Kummer image. We then read it on halves of the nonzero
two-torsion points at level \(431\).
\paragraph{The family.}

Let the elliptic curve \(E/\Q\) have odd squarefree conductor \(N\) and negative
discriminant. Suppose \(V=E[2]\) has image \(S_3\), Serre
conductor \(N\) and trivial restriction at \(2\). Thus \(E\)
is ordinary at \(2\) and the quadratic subfield of \(\Q(V)\)
splits there. These are the odd squarefree hypotheses of
\cite[Assumption 2.1]{II-LHL} with (4) reversed.
Take a finite set \(Q\) of transvection primes away from \(2N\).
Consider weight-two newforms of trivial character and level
\(N\prod_{q\in Q}q\) in the residual block of \(E\), with
\(U_q=+1\) at every added prime. Such forms exist by
Theorem C (Volume I, paper~2), since the conductor forces
newness also at \(N\).

Use \(A\) here for the associated abelian variety with action
by the full ring of integers of the Hecke field, as in
\cite[Definitions 2.11 and 6.3]{II-LHL}. At the chosen prime
\(\lambda\mid2\) write \(\cO\) for the completed integers,
\(\pi\) for a uniformizer, \(k\) for the residue field and
\(V_k=V\otimes_{\F_2}k\). Fix \(A[\lambda]\simeq V_k\),
unique up to scalar. Denote by \(W_A\subset V_k\) the generic
line of the connected part at \(2\).

Define two binary Selmer groups \(S^-(Q)\subset S^+(Q)\)
for \(V\). Use unramified conditions at odd primes outside \(Q\)
and at \(q\in Q\) take the image of
\(H^1(\Q_q,V^{\operatorname{Frob}_q})\) in \(H^1(\Q_q,V)\).
At infinity the local group is zero. At \(2\) use the respective
conditions
\[
 U=[5]V,\qquad U^+=[5]V+[-1]V
 \quad\text{in}\quad
 H^1(\Q_2,V)=(\Q_2^\times/\Q_2^{\times2})\otimes_{\F_2}V .
\]
Put \(b_Q=\dim_{\F_2}S^-(Q)\) and let \(D_Q\subset V\) be the
image of \(S^+(Q)\) under the coefficient of \([-1]\) at \(2\).

Here \([a]\) denotes the square class of \(a\). The three classes
\([2],[-1],[5]\) form a basis, with \([5]\) giving the unramified
quadratic extension. Both bounds exclude the valuation coordinate
\([2]\). Passing from the smaller bound to the larger one frees
just the coefficient of \([-1]\). In particular there is an exact
sequence
\[
  0\longrightarrow S^-(Q)\longrightarrow S^+(Q)
   \xrightarrow{\ \operatorname{loc}_{2,[-1]}\ }D_Q\longrightarrow0 .
\]
The two lines come from different sources. The global
group supplies \(D_Q\). The integral model of \(A\) supplies \(W_A\), which tells
us which coefficients come from local points.

\Needspace{7\baselineskip}\phantomsection
\begin{lemma*}[Kummer conditions with trivial residual action at two]\label{lem:localmodel}
With the above hypotheses, the local images away from two are
the stated common conditions extended to \(k\). At two the image
is \([5]V_k+[-1]W_A\). In particular only the coefficient of
\([-1]\) requires the connected line.
\end{lemma*}
\begin{proof}

\emph{The line at two.}
The ordinary connected--\'etale sequence on \(A[\lambda]\)
over \(\Z_2\) has multiplicative and \'etale terms
\(\mu_2\otimes k\) and the constant group \(k\).
Indeed the ordinary \(\lambda\)-divisible group has rank one
over \(\cO\) on each side on Tate modules, and the residual
unramified characters are trivial. We use only the ordinary
filtration in \cite[proof of Lemma 6.6(4)]{II-LHL}.
Here the generic sequence splits and the residual action singles
out no line. We split this particular model directly. A lift of a
basis of its quotient extends to a section by properness.
Taking its \(k\)-multiples splits the sequence over \(\Z_2\).

The Kummer image is the image of flat cohomology. To see this,
use an endomorphism of valuation one at \(\lambda\) and valuation
zero at the other primes over \(2\). Apply the flat Kummer sequence
on the good abelian scheme and take the \(\lambda\)-part.
All torsors under the abelian scheme have a point by Lang's
theorem on the special fibre and smooth lifting. Properness
identifies integral and rational local points. Thus the connected
line contributes the two unit classes \([-1],[5]\), while
a complement contributes only the unramified class \([5]\).
This proves the local formula independently of the splitting.

\emph{The other places.}

Le Hung and Li \cite[Remark 2.5]{II-LHL} use Assumption 2.1(4)
only for the condition at \(2\) and for level raising. We have
treated \(2\) above and used Theorem C (Volume I, paper~2)
to raise the level. Here is why the proof of their Lemma 6.6(1--3)
still identifies our conditions, after extension to \(k\), with
the Kummer images elsewhere.

At \(v\mid N\), the torus in the special fibre supplies the
entire one-dimensional space of inertia invariants in
\(A[\lambda]\), by minimality of the conductor. Thus the
component group has no \(\lambda\)-torsion. This also holds at
good primes, so the odd-prime condition outside \(Q\) is
unramified \cite[Lemmas 3, 4 and 6]{II-GPdiv}. At infinity complex
conjugation \(c\) is a transvection, so \(V^c=(1+c)V\).
At \(q\in Q\), split toric uniformisation gives a torus with
\(\lambda\)-torsion \(V_k^{\operatorname{Frob}_q}\) and a trivial
Galois action on the period lattice. The latter has zero
\(H^1\), so local points lift to the torus. Hilbert 90 now
identifies the Kummer image with the stated image from the
fixed line. It is a line since \(\operatorname{Frob}_q-1\)
maps onto the fixed line, killing just the unramified class
under inclusion. Both the unramified conditions and this
isotropic line are self-dual by local duality and the local
Euler characteristic formula.

\end{proof}

\subsection{Reading the line on halves}
At \(431\) write \(E_0,E_1\) for the curves
\([1,0,0,0,-1]\) and \([1,-1,1,-9,-8]\), respectively.
For \(y^3-y-8=0\) the corresponding division roots are
\((y^2-1)/4\) and \((3y^2+7y)/8\).
Order the embeddings by \(y\equiv24,13,27\bmod32\).
On either curve let \(P_i\) be the point above the \(i\)-th root.
Identify it with the even-sum vector zero at position \(i\).

The unique nonzero point reducing to the origin has
\(x\)-valuation \(-2\). The division roots above give the
indices \(1,2\), respectively.
We can read the same lines on halves. Let \(\tau\) lift the
reciprocity image of \(-1\) on the first congruence quotient.
For \(P\in E_j[2]\) put
\[
 h_j(P)=(\tau-1)B,\qquad 2B=P .
\]
This is independent of the half since inertia fixes \(E_j[2]\).
It is the reduction of \((\rho_j(\tau)-1)/2\) on the Tate module.
Its image is connected since the \'etale quotient is unramified.
On the connected line it is the identity since \(\tau\) acts
cyclotomically there and \((-1-1)/2=-1\).

After completing the square write \(Y^2=\prod_i(X-a_i)\).
For \(2B=P_i\), the \(j\)-th coordinate of \((\tau-1)B\)
for \(j\ne i\) is the quadratic character of \(a_i-a_j\)
evaluated at \(-1\) by reciprocity. Indeed the duplication
formula gives a square root of \(X(2B)-a_j\) at \(B\),
\[
 \frac{(X(B)-a_j)^2-\prod_{t\ne j}(a_j-a_t)}{2Y(B)} .
\]
Translation by \(P_j\) fixes this function by substitution.
The other two nonzero translations negate it, since invariance
under all translations by the two-torsion would make \(X-a_j\)
a square on the elliptic curve, contrary to its divisor.
Thus the character reads precisely the coordinate with
kernel \(\langle P_j\rangle\). It is one in additive notation
when the odd part of the difference is \(3\bmod4\). Fill the diagonal by the even-sum rule.
The columns, in the order \(P_1,P_2,P_3\), are
\[
 h_0=(P_1,0,P_1),\qquad h_1=(0,P_2,P_2).
\]
In particular \(P_3\) lies on neither connected line. We will
use both copies of this point in \hyperref[par:half431]{the test
at \(431\)}.

\subsection{Geometric simplicity at squarefree level}
The next lemma lets us distinguish the simple factors before
comparing their integral lattices.
\begin{lemma}[Squarefree newform quotients]\label{lem:squarefreevarieties}
The simple newform quotient attached to a weight-two newform of
trivial character and squarefree level is semistable and absolutely
simple. Two such quotients of different levels are geometrically
nonisogenous.
\end{lemma}
\begin{proof}
The newform quotient is simple over \(\Q\) and its
Tate representations have unipotent inertia at the primes of
the squarefree level, nontrivial at each, using auxiliary
characteristic distinct from the prime tested
\cite[Proposition 1.49 and Theorem 3.1]{II-DDT}.
Intersecting the invariant subspace with the Tate lattice gives
trivial inertia there and on the quotient. Thus the variety is
semistable by \cite[IX, Proposition 3.5]{II-SGAsemi}.
On the geometric endomorphisms of a
product of any two such quotients inertia acts through a finite
group and unipotently by conjugation on Tate modules. Hence
it acts trivially. The field of definition is unramified at
all finite primes and so is \(\Q\) by Minkowski. This proves
absolute simplicity and also geometric nonisogeny for distinct levels, since the ramification sets differ.
\end{proof}

\section{The Manin index}\label{ch:20}

Agashe, Ribet and Stein formulated the higher-dimensional
Manin conjecture \cite[Conjecture 3.12]{II-ARSManin}.
\v{C}esnavi\v{c}ius restated it and gave counterexamples at
\(431\) and \(2089\) \cite[Conjecture 5.2 and Theorem 5.10]{II-CesManin}.
We compute the index in a twist family, vary the bad primes to
obtain geometrically distinct semistable quotients and end with
a four-torsion test at every level \(M\) with \(4\nmid M\).

\subsection{The Manin index at 431 and its quadratic twists}\label{sec:manintwists}

The two rational newforms at \(431\) detect a missing differential
on a third factor. This is the simple quotient of dimension \(24\)
in \v{C}esnavi\v{c}ius \cite[Theorem 5.10]{II-CesManin}.
Joyce's example concerns the product of the two elliptic curves
\cite[\S3.4]{II-ARSManin}. We compute the discrepancy on the simple
quotient locally, then show that it survives twisting. The key is
to compare the same projectors on the order and on cohomology.
The Wiles defect concerns a single eigenpoint and does not by
itself make this comparison.

For a newform \(g\) of level \(M\) and trivial character,
write \(\pi_g:J_0(M)\to A_g\) for the optimal quotient and
\(e\) for the projector onto its full rational orbit. Its Manin
index \(I(g)\) is the index of the pulled-back invariant
differentials of the N\'eron model in the lattice of forms in
this orbit space with integral Fourier coefficients at infinity
\cite[Conjecture 5.2]{II-CesManin}.

\begin{theorem}[A missing differential in every twist]\label{th:manintwists}
Let \(f\) be in the unique degree-\(24\) orbit at \(431\).
Take any finite set \(Q\) of primes \(q\ne431\) with
\(q\equiv3\bmod4\) inert in the cubic field of \(y^3-y-8\).
Put
\[
 t=|Q|,\qquad M=431\prod_{q\in Q}q^2,\qquad
 f_Q=f\otimes\prod_{q\in Q}(\,\cdot\,/q).
\]
Then \(A_{f_Q}\) has dimension \(24\) and \(v_2 I(f_Q)=1\).
In the binary block transported from the cubic system at \(431\),
the local congruence number and modular degree have respective
\(2\)-adic valuations \(3+2t\) and \(4+2t\). On this summand of
the integral orbit lattice over \(\Z_2\), the pullback consists
exactly of the forms \(h\) satisfying
\[
                         a_2(h)\equiv a_1(h)\pmod2 .
\]
All other summands at \(2\) are saturated. The eligible primes
have density \(1/6\).
In particular \(I(f)=2\) and \(v_2 I(f_{\{3\}})=1\)
at level \(3879\).
\end{theorem}

\paragraph{The two lattices.}
Here \(M\) is odd. Use the Albanese action of \cite[\S2.1]{II-CesManin}.
Let \(T\) be a completed local factor at \(2\) of the full
Hecke order and \(H\) the corresponding summand of
\(H^1_{\rm et}(J_0(M)_{\overline\Q},\Z_2)\).
For a rational idempotent \(a\) and lattice \(L\) put
\(L^0=L\otimes\Q_2\) and
\[
 c_a(L)=\ell_{\Z_2}\frac{aL}{L\cap aL^0}
       =\ell_{\Z_2}\frac{L}{(L\cap aL^0)+(L\cap(1-a)L^0)} .
\]
The second expression follows by projection and gives symmetry
in \(a,1-a\). By \cite[Definition 5.6, (5.7.1) and Proposition
5.8]{II-CesManin} the contribution of this summand to \(v_2 I(g)\) is
\[
 i_T(g)=\tfrac12 c_e(H)-c_e(T)
       =\ell_{\Z_2}\operatorname{coker}
       \big((\operatorname{Lie}J)_T\longrightarrow
                   (\operatorname{Lie} A_g)_T\big)\ge0,
\]
where Lie algebras refer to N\'eron models. Indeed the first two
terms are the valuations of the local modular degree and
congruence number. Dualising the Lie map in Smith bases gives
the same length for the index in the saturated differential
space, which is the Fourier lattice by \cite[Lemma 5.4]{II-CesManin}.
Only good reduction at \(2\) is needed here.

\paragraph{Projecting both lattices.}\label{par:maninprojection}
We isolate the step common to twisting and raising the level.
Let \(P\in T^0\) be an idempotent supported on newforms.
Suppose the ideal supported on \(P\) is principal,
\[
                 T\cap PT^0=aT .
\]
Thus \(a\) is invertible on \(PT^0\). Put \(B=PT,\ D=PH\).
For \(eP=e\) the discrepancy can be computed after projection,
\[
 \boxed{\quad i_T(g)=\tfrac12 c_e(D)-c_e(B).\quad}
\]
Moreover \(D\) admits a perfect pairing making \(B\) self-adjoint,
and \(D/2D\) is faithful over \(B/2B\).

To see why the order alone suffices to check saturation, put
\(b=\dim_{\Q_2}PT^0\). Multiplication by \(a\) has rank \(b\)
on \(T/2T\), hence rank \(2b\) on the reduction of the de Rham
lattice \(T^\vee\oplus T\), by transposition
\cite[(3.16.2)]{II-CesManin}. Apply \cite[Proposition 3.15]{II-CesManin}
to the preimage in the global order of \((2,a)\) on this block
and the unit ideal elsewhere. Writing \(h=\operatorname{rank}_{\Z_2}H\),
the quotient inequality gives
\[
 h-\operatorname{rank}_{\F_2}(a\mid H/2H)
 =\ell_{\Z_2}H/(2,a)H\le h-2b.
\]
Thus the rank modulo two is at least \(2b\), its rational rank. On \(P\) each new
eigenline contributes twice by Hodge decomposition and the
coefficient pairing. No condition on the old eigenvalues is needed.
Hence \(aH=H\cap PH^0\).

For \(L=T,H\) we now have \(L\cap eL^0=a(PL\cap eL^0)\),
by inverting \(a\) on \(P\). Consequently
\[
 c_e(L)=c_e(PL)+v_2\det(a\mid eL^0).
\]
Each determinant on the order occurs twice on cohomology.
It therefore cancels in \(\tfrac12 c_e(H)-c_e(T)\).

For the perfect Weil pairing modified by Fricke, \(T\) acts
self-adjointly and the blocks are orthogonal
\cite[proof of Corollary 3.16]{II-CesManin}. For \(x\in PH^0\) we have
\(\langle x,Ph\rangle=\langle x,h\rangle\). Hence the dual of
\(D=PH\) inside \(PH^0\) is \(H\cap PH^0=aD\). Thus
\(\langle ax,y\rangle\) is perfect on \(D\), with the same
self-adjointness and Galois equivariance up to twist.

Finally \(H/2H\) is faithful over \(T/2T\). Extend a kernel
element by zero on the other blocks and lift modulo two to
an integral Hecke endomorphism. It kills \(J_0(M)[2]\) by
duality, so factors through multiplication by two over \(\Q\).
Extending to N\'eron models, it acts by a multiple of two
on the Lie algebra, locally free of rank one over the order
by \cite[Proposition 2.2(i)]{II-CesManin}. This proves faithfulness.
If \(x\in B\) sends \(D\) into \(2D\), then \(axH\subseteq2H\).
Thus \(ax\in2T\cap PT^0=2aT\), giving \(x\in2B\).

\paragraph{A criterion using two rational lines.}
Assume \(B\) has residue field \(\F_2\) and identify its unit
with \(P\). Suppose \(e\) restricts to \(e_0=1-e_1-e_2\ne0\)
in \(B^0\), where the \(e_i\) are distinct primitive idempotents
with \(e_iB^0=\Q_2\). Assume \(e_iD^0\) carry the same absolutely
irreducible two-dimensional binary residual representation. Set
\[
 b_i=\min\{b\ge0:2^be_i\in B\},\quad
 \tau_i=2^{b_i}e_i,\quad
 d=\ell_{\Z_2}(\Z_2^2/\pi_{12} B),
\]
with \(\pi_{12}\) projection to these lines. If the \(\tau_i\)
are independent modulo \(2B\), then \(i_T(g)=d\).

In both applications \(b_1=1\). This gives \(d=1\) by locality
and the presence of the diagonal and \((2,0)\). Independence is
automatic. Both reductions are nonzero by minimality, and equality
would put \(e_1+2^{b_2-1}e_2\) in \(B\), with residues one on the
first line and zero on \(e_0\), impossible in a local order.

\emph{Comparing the projections.}
In \(B\) the two independent reductions imply that the span of
the \(\tau_i\) is saturated. It is the entire intersection with
the two rational lines. By symmetry of \(c\),
\[
 c_{e_0}(B)=b_1+b_2-d .
\]
On \(D/2D\) each \(\tau_i\) has nonzero image by faithfulness.
It factors through \(e_iD/2e_iD\), so its image is simple of
dimension two. If the images met nontrivially they would
coincide. Their kernels would then agree too, being orthogonal
complements by self-adjointness. The two induced isomorphisms
from the common quotient to the common image would agree by
absolute irreducibility over \(\F_2\). This contradicts
independence and faithfulness.

Thus the sum \(2^{b_1}e_1D\oplus2^{b_2}e_2D\) has rank four
even after mapping into \(D/2D\). It is saturated in \(D\).
Also the two kernels have intersection of codimension four,
the orthogonal complement of the sum of the images. Hence
\(D\to e_1D\oplus e_2D\) is onto modulo \(2\) and therefore
onto integrally. It follows that
\[
 c_{e_0}(D)=2(b_1+b_2).
\]
Thus the two projections together are surjective on cohomology,
whereas on the order their image has colength \(d\).
This proves the criterion.

\begin{proof}[Proof of Theorem~\ref{th:manintwists}]
\emph{The lower order.}
In the full space at \(431\), \(T_3\) has simple spectrum with
irreducible factor degrees \(1,1,3,3,4,24\). All roots are
\(2\)-adic units. The root \(1\) modulo \(2\) has multiplicity
four, two from the last factor and one from each rational
line. The cubic system has trace one at \(3\) by inertness.
Its block \(B\) has rank four by Theorem~\xref{I.1}{th:primenormal}
and Corollary~\xref{I.1}{cor:primereadings}, exhausting this primary
part. Write \(e_1,e_2\) for the rational lines. The integral
data are
\[
\begin{array}{c|rrr}
       &T_3& U_{431}&b_i\\ \hline
 e_1&1&-1&1\\
 e_2&3& 1&3
\end{array}
\]
In particular \(2e_1=1-U_{431}\) also follows from the rank-one
positive Fricke sign of Theorem~\xref{I.1}{th:wiles}. The defect there
is two. The criterion needs only \(b_1=1\) for the index.

\emph{Twisting.}
The good primes in the statement have nonzero residual trace,
as a three-cycle has trace one. By Theorem~\xref{I.2}{th:transport}
the block with all \(U_q=0\) is \(B[G]\). The branch with
\(\nu(\delta_q)=-1\) for every \(q\) consists of the full
twists, primitive of level \(M\) by the conductor calculation
there. Twisting commutes with coefficient conjugation and is
injective on lower eigenforms by untwisting away from \(Q\)
and multiplicity one. Thus the orbit still has size \(24\)
and its local projector is \(Pe_0\), where \(P\) is the
\(\nu\)-idempotent. In the group basis the integral sign line
is generated by \(a=2^tP=\sum_{s\in G}\nu(s)s\). Thus
\(T\cap PT^0=aT\) and \(PT\simeq B\), as required by the
\hyperref[par:maninprojection]{projection argument}.
In fact \(H\) is free over \(\Z_2[G]\). Modulo two, \(a\) spans
the socle of the group ring. Lift a basis of \(a(H/2H)\) to
\(2\operatorname{rank} B\) vectors in \(H\) mapping to it under
\(a\). The resulting free-module map is injective modulo two
on the socle, hence everywhere since any nonzero kernel meets
the socle. Equal ranks give the assertion.

The two rational lines give the twisted elliptic systems, with the same absolutely
irreducible residual representation. Indeed the twists reduce
to one, and the good traces identify the semisimplifications
on any stable lattice. The dual convention makes no difference
at \(2\) for these determinant-one residual systems.
Since \(e_0 B^0\) has dimension two, the formulas above give
\(c_e(T)=3+2t\) and \(c_e(H)=8+4t\).

Putting the projections together gives a more precise check.
At the base, the quotient measuring \(c_{e_0}(D)\) has
elementary divisor exponents \(1,1,3,3\) by the simultaneous
surjection. For \(B\) the image consists of the pairs equal
modulo \(2\), and quotienting by \((2,0),(0,8)\) gives a
cyclic group of order eight. On the projected lattices of
ranks four and two, twisting multiplies the intersection
lattices by \(2^t\). Thus the exponents measuring \(c_e(H)\)
and \(c_e(T)\), allowing zero exponents, are respectively
\[
             (t+1,t+1,t+3,t+3),\qquad (t,t+3).
\]

\emph{The actual differential.}
Let \(O=eT\), the local coefficient order with identity \(e\),
and write \(\alpha\) for the lower \(T_3\) projected to this
factor. Under sign evaluation the finite calculation below gives
\[
 O=\Z_2[\alpha],\qquad O/2O=\F_2[\alpha]/((\alpha-1)^2),
 \qquad T_2\equiv\alpha\pmod{2O}.
\]
The possible sign on \(T_2\) disappears here, even when \(3\in Q\).
Identify the Lie lattice of the Jacobian with \(T\) via the
coefficient pairing \(t,h\mapsto a_1(th)\), using
\cite[Lemma 5.4]{II-CesManin}. Its image in the rational quotient
then identifies with \(O\). The target Lie lattice contains
\(O\) with index two. Its image in
\(\tfrac12O/O\simeq O/2O\) must be the unique \(O\)-stable line,
generated by the class of \(T_2-1\) under this identification.
The target lattice is therefore \(O+\Z_2(T_2-1)/2\).
Testing a functional on that extra generator requires
\((a_2(h)-a_1(h))/2\in\Z_2\), as claimed.

\emph{Why there is no second contribution.}
Distinguish the coefficient order of the single orbit from the
whole Hecke block. Write \(\cO_f\) for the order generated by
the coefficients of \(f\). The index of \(\cO_f\otimes\Z_2\)
in its normalisation is four. The local factor \(O\) already
accounts for this entire index. We verify both indices below
(compare \cite[Remark 5.14]{II-CesManin}). Every other local
factor of the coefficient order at \(2\) is therefore a DVR.

In the common coefficient field we have, for every twist here,
\[
                 \cO_{f_Q}\otimes\Z_2=\cO_f\otimes\Z_2 .
\]
Indeed the left side contains the coefficients of \(f\) away
from \(Q\), since the twisting factors there are signs.
For \(q\in Q\), approximate a Frobenius at \(q\) simultaneously
in the \(2\)-adic representations of all conjugates of \(f\).
They are unramified at \(q\). In their joint finite reductions
modulo \(2^j\), Chebotarev gives primes outside \(2M\) with the
same Frobenius conjugacy class. Their traces tend to \(a_q(f)\)
in the product over all embeddings above \(2\). The left side
is closed there by compactness, so contains \(a_q(f)\) too.
These prime coefficients generate by the Hecke relations.
The reverse inclusion follows from the twist formula.
Consequently \cite[Theorem 5.15]{II-CesManin} gives zero contribution
at every other maximal ideal, without assumptions on \(T_q\)
on the other blocks.
For \(Q=\varnothing\) all odd parts vanish too by
\cite[Theorem 5.19]{II-CesManin}, since \(431\) is squarefree.

The normal closure of the cubic has quadratic subfield
\(\Q(\sqrt{-431})\), hence is disjoint from \(\Q(i)\).
Chebotarev gives density \((2/6)(1/2)=1/6\), and \(3\) is
eligible since the cubic has no root modulo \(3\).
For comparison, the global valuations \(10,11\) at \(431\)
in \cite[proof of Theorem 5.10]{II-CesManin} include the other
blocks. Neither value enters our computation.
\end{proof}

The integral data at \(431\)
are collected in Appendix~\xref{I.1}{par:manincert}.

\Needspace{26\baselineskip}
\paragraph{A check on integral modular symbols.}
The option \texttt{-{}-symbols} computes the four exponents on
cohomology separately. Use the full relative symbols in weight
two, of ranks \(73,865\) at \(431,3879\). The path evaluations
of the PARI basis are integral of full rank modulo \(2\) on
the generators, hence give the integral lattice at \(2\).
There are no elliptic stabilisers in the effective group at
either level. For a cusp of denominator \(d\), the numerator
is read modulo \(\gcd(d,M/d)\), which divides \(3\). On cusp
divisors the \(T_5\) correspondence sends the numerator to
\(5\) times itself once and to \(5^{-1}\) times itself five
times (or the transpose action). These agree, so the boundary
action vanishes modulo \(2\). Thus the \(T_5=1\) primary
part modulo \(2\) computes compact-curve cohomology. Use
integral comparison with \'etale cohomology.

At the upper level take the kernel of \(U_3\) first. It has
rank \(576\) and the same nullity modulo \(2\) even for \(U_3^2\).
On the retained spaces the kernel and image of \((T_5-1)^2\)
split modulo \(2\), with kernel ranks \(8,16\).
These ranks are exhausted by the lower binary block and,
upstairs, its depleted and twisted copies. Lift the kernel
one digit at a time, correcting its basis in the image where
\((T_5-1)^2\) is invertible. The script checks \(T_5\)-stability
at the final precision.

Let \(p\) be the lower characteristic polynomial of \(T_5\)
on cusp forms. The polynomials \(p(X)\) and \(p(-X)\) are
coprime and squarefree. Project onto the degree-\(24\) factor
of \(p(X)\) downstairs and of \(p(-X)\) upstairs, using both
polynomials upstairs since \((5/3)=-1\). Clearing the projector
polynomial takes \(2^a\) with \(a=8,12\) respectively.
The image of \(2^ae\) modulo \(2^aH\) is isomorphic to
\(eH/(H\cap eH^0)\) by scaling. Its Smith exponents are
\((1,1,3,3)\) and \((2,2,4,4)\), as predicted. Their sums
\(8,12\) measure \(c_e(H)\). Subtracting the order contribution
from half these sums gives \(4-3=6-5=1\) for the Manin index
valuation.

For nonempty \(Q\) the ramified quadratic inertia at each new
prime precludes semistability. All the twists belong to one geometric isogeny class.
Section~\ref{sec:semimanin} uses a different projector to obtain
infinitely many such classes at squarefree levels.

\subsection{Semistable quotients with even Manin index}\label{sec:semimanin}

The twists in Section~\ref{sec:manintwists} become isogenous over
\(\overline\Q\). Here we vary the bad reduction set. We will need
one elliptic curve in a three-dimensional local sign space and
a proof that the other two embeddings belong to one rational orbit.

\paragraph{Passing the discrepancy through the new projector.}
Use \(T,H,c_e,i_T\) as in Section~\ref{sec:manintwists}, now
for any \(p,q\) of Theorem~\xref{I.1}{th:raised431} with \(j=2\).
Fix a sign \(U_q=\sigma\) on the newspace. Let \(P\) project to
this part and kill the oldspace. Put \(B=PT,\ D=PH\). The
sign table (Corollary~\xref{I.2}{cor:localpairs}) gives ranks one and three
in \(B\) for \(U_p=1,-1\), respectively. Suppose a full rational
newform orbit has projector \(e\) restricting on this block to
the rank-two complement in \(P\) of the first line and a second
\(\Q_2\)-line in the rank-three part. We claim \(i_T(g)=1\).

In the twist family a scalar multiple of \(P\) generated the
supported ideal. Here the signed new row
(Corollary~\xref{I.2}{cor:signedcuts}) gives
\(T\cap PT^0=b_q(1+\sigma U_q)T\). The inertia factor \(b_q\)
is essential. The \hyperref[par:maninprojection]{projection argument}
only needs a generator. In \(B\) the first line has \(2e_1=1+U_p\), so the
two-line criterion gives the claim.
It remains essential to identify the complementary pair with
the restriction of a single rational orbit.

\Needspace{10\baselineskip}
\begin{proposition}[A quotient of dimension 106]\label{prop:manin5603}
At \(5603=431\cdot13\) the degree-\(106\) newform orbit with
\(W_{431}=W_{13}=1\) has even Manin index.
\end{proposition}
\begin{proof}
Here \(j=2\). On this simultaneous new sign space the rational
characteristic polynomial of \(T_3\) has simple factors of degrees
\(1,106\), the first \(X+1\). Their multiplicities at \(X=1\)
modulo two are \(1,2\). The cubic at \(431\) is inert at three,
so the rank-three part of our block exhausts this primary space.
The sign \(U_{13}=-1\) fixes \(P\). The \(U_{431}=1\) sign
contributes the first line, and \(X+1\) the second. Apply the
claim and nonnegativity at all remaining maximal ideals.
\end{proof}

\Needspace{8\baselineskip}
\begin{theorem}[Semistable quotients with even Manin index]\label{th:semimanin}
Put \(p=8623\), \(m=2^{24}p\). For every prime
\[
 q=71l^3+8084l^2z+306432lz^2+3866624z^3,\qquad
             (l,z)\equiv(1,0)\pmod m,
\]
there is a weight-two newform \(g\) of trivial character and level
\(pq\) whose optimal quotient \(A_g\) has even Manin index.
In the binary block specified below the contribution to \(v_2 I(g)\)
is exactly one. The image of the coefficient order there is
\(\Z_2+2W(\F_4)\) in the unramified quadratic extension of \(\Q_2\).
There are infinitely many such \(q\). The quotients are semistable,
absolutely simple and pairwise nonisogenous over \(\overline\Q\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:semimanin}]
\emph{A prime and an elliptic curve together.}
Take \(K=\Q(y)\), \(y^3-5y-36=0\), and set
\[
 a=(y^2+5y-4)/8,\qquad v=7l+256z,\qquad
 \gamma=-(l+va)/4,\qquad h=-((l-v/4)a-va^2)/4 .
\]
The minimal polynomial of \(a\) is
\(F=X^3+X^2/4-21X/2-59/4\). Our binary cubic is
\[
 -\operatorname{Nm}\gamma
       =(4l^3-l^2v-42lv^2+59v^3)/256.
\]
It is irreducible over \(\Q\) by the degree of \(a\) and the
invertible linear substitution. It is primitive, since \(71\)
does not divide \(3866624\). The progression has no fixed prime
divisor. The value at \((1,0)\) leaves only \(71\) to check, and
\((0,1)\bmod71\) is compatible with the progression and excludes
it. Thus the translated polynomial is also primitive.
Heath-Brown and Moroz \cite[Theorem 1]{II-HBMcubic} give infinitely
many prime values, including \(71\) by the initial pair.
All are \(71\bmod m\), so \(({-p}/q)=(q/p)=-1\).

Write subscripts for the three conjugates. Since
\[
             h_j-h_k=(a_j-a_k)\gamma_i
             \qquad(\{i,j,k\}=\{1,2,3\}),
\]
the curve \(E:Y^2=\prod_j(X-h_j)\) has discriminant \(-pq^2\)
and two-torsion labelled by the roots of \(F\). Indeed
\(16\operatorname{disc} F=-p\). This equation is integral away
from two. At \(q\) the cubic algebra is unramified of type
\((1,2)\), and \(\gamma\) has valuation one at the linear prime
and zero at the other. Exactly one pair of roots coalesces,
giving multiplicative reduction. At \(p\) the reduction is fixed
by the progression. At the seed \((1,0)\) the change
\(X=X'+203/16,\ Y=Y'+X'/2\) gives
\[
                  [1,1,0,-105,-568],\qquad a_p=-1.
\]
The same change gives integral coefficients at two throughout
the progression. Indeed \(a_i\in2^{-2}\Z_2\), so
\(h_i-203/16\in2^{-6}\Z_2\) and each varies by an element of
\(2^{18}\Z_2\). Even their triple product changes by a multiple
of \(2^6\). The discriminant is odd. Thus \(E\) is semistable of
conductor \(pq\). By \cite[Theorem 0.4]{II-WilesMod} it supplies a
rational newform with \(U_p=-1\). Take \(\sigma=a_q(E)\).

\emph{Which raised block?}
The field has discriminant \(-8623\), class number one and
dyadic roots \(y\equiv165,111,236\bmod512\), in this order.
For the norm-\(-1\) fundamental unit
\(\eta=2436709379y^2+5118968891y-54717071719\)
the local data are
\[
\begin{array}{c|ccc}
 &1&2&3\\ \hline
 \eta\bmod8&3&1&5\\
 v_2(\gamma)&-4&4&0\\
 \text{odd part of }\gamma\bmod8&3&5&7
\end{array}
\]
Both \(\eta,\gamma\) are square at the ramified prime over \(p\).
These seed readings persist by the progression. In particular
the dyadic valuations can be removed by a principal fractional
ideal square. The normalised generator \(x\) of the degree-one
prime over \(q\) has square class \(\eta\gamma\) and residues
\(1,5,3\). The reciprocity identity in Theorem~\xref{I.1}{th:raised431}
gives \(\nu_{\mathfrak l}(\eta)=\varepsilon_2(x)+\varepsilon_3(x)=1\).
Thus \(q\) is eligible, \(j=2\) and \(i=3\). The two-torsion
identifies the residual representation with this cubic system.
At two \(a_2(E)=1\) by the seed model modulo two, and both
tame eigenvalues reduce to one. This fixes the full block.

\emph{Forcing a quadratic factor.}
Let \(\Gamma\) be the integral image on the rank-three part
\(U_p=-1,\ U_q=\sigma\) in this block. It has an augmentation
\(\lambda\) given by \(E\). Theorem~\xref{I.1}{th:raised431} surjects
its fixed-mark special fibre of length three onto \(\Gamma/2\),
so this is an isomorphism. Its radical squares to zero. Hence
\(\m_\Gamma^2\subseteq2\Gamma\), and applying \(\lambda\) gives
\(\m_\Gamma^2\subseteq2\m_\Gamma\). It follows that
\[
       C=\tfrac12\m_\Gamma\ \text{is an order},\qquad
       \Gamma=\Z_2+2C .
\]

Use the inertia parameter \(c\) (\S\xref{I.2}{par:unitpivot})
with \(D_q=F_q-\sigma I\) and the ordinary unit \(\alpha\)
at two. In \(C/2C\) put

\[
       y_0=(c-\lambda(c))/2,\qquad t=(\alpha-1)/2.
\]
Then \(1,y_0,t\) span \(C/2C\) over \(\F_2\). Indeed \(c,\alpha-1\) generate the radical
modulo two by the fixed-mark calculation (the pure ordinary
tangent changes only \(\alpha\)). Divide the generators of
\(\m_\Gamma\) by two and use \(\m_\Gamma^2\subseteq2\m_\Gamma\).

Write \(H=\rho(\tau)-I,\ M=\rho(\sigma_2)-I\) for the dyadic
differences at \(-1,2\) as in Section~\xref{I.1}{sec:rows}. Use the
basis \(P_1,P_3\) of the labelled two-torsion. On \(E\), the
odd parts of \(h_i-h_j\) with row \(j\), column \(i\), give
\[
 \begin{pmatrix} -&3&1\\5&-&5\\7&3&-\end{pmatrix}\pmod8,
 \qquad
 \lambda(H)/2=\begin{pmatrix}1&0\\1&0\end{pmatrix},\qquad
 \lambda(M)/2=\begin{pmatrix}0&1\\1&0\end{pmatrix}\pmod2 .
\]
The differences at the seed have valuations \(-2,-2,2\)
in some order, so the progression preserves these bits.
For the matrices use the duplication formula of
Section~\ref{sec:connected} on the halves of \(P_i\). Mark
\(3,7\) for \(-1\) and \(3,5\) for \(2\), filling each diagonal
by the even-sum rule.

Subtract the elliptic augmentation before dividing by two.
Modulo \(2\m_\Gamma\) these differences depend only on the
tangent rows, since \(\m_\Gamma^2\subseteq2\m_\Gamma\).
More explicitly, on the augmentation ideal the two coordinate
vectors are \(c-\lambda(c),\alpha-\lambda(\alpha)\) modulo
\(2\m_\Gamma\), by reduction modulo \(2\Gamma\) and the split
augmentation. The second row contributes zero to the matrices.
The \(c\)-direction contributes \(n_3\) to \(H\) and
\(n_2+n_3=I+n_1\) to \(M\), by the ordered product calculation
in Theorem~\xref{I.1}{th:raised431} with \(u=v=s=0\) in its notation.
These rows are independent of a lifting basis since the residual
matrices at two are scalar. Thus in \(C/2C\), with \(\beta=1+y_0\),
\[
 H/2=\begin{pmatrix}1&0\\\beta&0\end{pmatrix},\qquad
 M/2=\begin{pmatrix}y_0&\beta\\1&y_0\end{pmatrix}.
\]
Divide the ordered identity
\((\rho(\sigma_2)-\alpha^{-1}I)H=0\) by four in the torsion-free
order \(C\). The first column gives
\[
           t=y_0+\beta^2,\qquad 1=\beta(t+y_0)=\beta^3 .
\]
Thus \(\F_2[X]/(X^3+1)\to C/2C,\ X\mapsto\beta\), is onto
and both dimensions are three. The factorisation
\((X+1)(X^2+X+1)\) lifts by Hensel to give
\(C\simeq\Z_2\times W(\F_4)\). Indeed the element \(\beta\) is a simple root modulo two and lifts in \(C\) and the resulting map of free orders is an isomorphism
modulo two. The augmentation is the first factor.

The quadratic factor therefore comprises two embeddings of
one rational orbit, with the asserted image of \(\Gamma\).
Neither of the removed lines can belong to that orbit. One
has the opposite \(p\)-sign and the other is a rational newform.
The \(q\)-sign is rational throughout the orbit and the form
is new. The projection calculation now gives \(i_T(g)=1\).
Other blocks contribute nonnegatively. We do not bound their
combined contribution.

Lemma~\ref{lem:squarefreevarieties} gives semistability and
absolute simplicity. As \(q\) varies the levels are distinct, so the
same lemma gives geometric nonisogeny.
\end{proof}

The option \texttt{-{}-semistable} of \texttt{check\_\allowbreak{}manin\_\allowbreak{}431.py}
checks the field, dyadic differences, elliptic seed and the
separate \(T_3\) calculation on the newspace at \(5603\).

\paragraph{Which quotients lose a differential?}
For an abelian variety \(Y/\Q_2\), let \(I_2\) be inertia and
\(\chi_4\) the cyclotomic character modulo four. On geometric torsion set
\[
  D(Y)=2\{P\in Y[4]:\sigma P=\chi_4(\sigma)P
                         \ \text{for all }\sigma\in I_2\}\subset Y[2].
\]
Thus we keep a two-torsion point if it has a half with the indicated sign.

\begin{theorem}[Four-torsion criterion for the Manin index]\label{th:maninfour}
Let \(g\) be a weight-two newform of trivial character and level \(M\)
with \(4\nmid M\). Put \(J=J_0(M)\), \(B=\ker(\pi_g:J\to A_g)\).
Then
\[
 \boxed{\quad v_2 I(g)
    =\dim_{\F_2}\frac{D(A_g)}{\pi_g D(J)}
    =\dim_{\F_2}\frac{B[2]\cap D(J)}{D(B)} .\quad}
\]
Equivalently, let \(Y=A_g^\vee\) and let
\(\beta:Y[2]^{I_2}\to H^1(I_2,Y[2])\) be the connecting map for
\(0\to Y[2]\to Y[4](-1)\xrightarrow{2}Y[2]\to0\). Then
\[
 v_2 I(g)=\dim_{\F_2}\ker\bigl(\operatorname{im}\beta
                        \longrightarrow H^1(I_2,J^\vee[2])\bigr),
\]
using the dual inclusion. For squarefree \(M\) the full index is two to this power.
\end{theorem}

The two formulas are proved together in P4.a. At \(431\)
the point \hyperref[par:half431]{exhibited in P4.b} accounts for
one missing binary dimension. The next example loses a line over
a larger residue field.

\begin{theorem}[Manin index four at \(1319\)]\label{th:manin1319}
The unique degree-\(69\) newform orbit at level \(1319\) with
trivial character gives a semistable, absolutely simple optimal
quotient with Manin index \(4\). The differential quotient is
\((\Z/2)^2\). On the \(T_3^2+T_3+1\) primary summand at two
the pullback inside the saturated orbit lattice consists of the
forms \(h\) with \(a_2(h)\equiv a_1(h)\) and
\(a_6(h)\equiv a_3(h)\bmod2\). All other summands are saturated.
\end{theorem}
Unboundedness of \(v_2 I(g)\) remains open here.

\subsection{A bound from other forms with the same signs}\label{sec:sign-bound}
Fixing every Atkin--Lehner sign first gives a smooth quotient at two.
The remaining defect can then be bounded inside this smaller space.

\begin{theorem}[The full sign quotient and the Manin index]\label{th:signbound}
Let \(N\) be odd and squarefree. Work in weight two with trivial
character. Let \(g\) be new at \(N\), with rational orbit \(E\) and
Atkin--Lehner sign character \(\sigma\). Write
\[
 S_2(\Gamma_0(N),\mathbb Q)^\sigma=E\oplus L.
\]
Use the \emph{full} sign space. Thus \(L\) contains the matching old
directions as well as the other newform orbits. Take the complement
stable under all good Hecke operators. Put
\[
 m(U)=\operatorname{ord}_{X+1}
 \big(\det(X-T_2\mid U)\bmod 2\big).
\]
The optimal quotient for the full sign space is smooth on Néron
models at two. For the optimal simple quotient attached to \(g\),
\[
             v_2 I(g)\ \le\ \min\{m(E),m(L)\}.
\]
One may first decompose both spaces at two for any common finite
list of good Hecke operators including \(T_2\), and sum the minima
over matching residual systems. An unmatched system contributes zero.
There is no residual irreducibility or multiplicity assumption.
\end{theorem}

\paragraph{Proof.} Write \(J=J_0(N)\). First consider a subgroup \(H\) of
the Atkin--Lehner group on \(X=X_0(N)\). The smooth proper model
at two has distinct cusps indexed by divisors of \(N\), permuted
simply transitively by the sign group. In particular its action
remains faithful. The quotient \(Y=X/H\) is smooth and reduction
commutes with this quotient, even at wild fixed points. Indeed, over
a complete strictly unramified base with ring \(R\), take a parameter
\(t\) at a geometric special point with stabiliser \(H_x\). The norm
\(s=\prod_{\gamma\in H_x}\gamma t\) reduces to a series of order
\(|H_x|\). Weierstrass division makes \(R[[t]]\) free of that
rank over \(R[[s]]\). The stabiliser acts faithfully also on the
completed special fibre. The fixed-field degree and integral
closedness give precisely \(R[[s]]\) as invariants and the same
argument after reduction gives the asserted base change. These are
the local rings of the quotient after completion, since completion
is flat and the factors over a point are permuted transitively.

The norm \(J\to J_Y\) is onto on Lie algebras. Its cotangent map
is pullback of differentials, injective on the special fibre by
separability. Consequently the optimal quotient for the invariant
space is also onto on Lie algebras, since the norm factors through it.
For trivial \(\sigma\) this suffices. Otherwise take \(H=\ker\sigma\)
and let \(w\) be the remaining involution on \(Y\). Put
\(B=(1+w)J_Y\) in characteristic zero. In the dual of
\[
                0\longrightarrow B\longrightarrow J_Y
                    \longrightarrow J_Y/B\longrightarrow 0
\]
the map to \(B^\vee\) is the optimal plus quotient under the
principal polarisation. Indeed \(w\) is self-adjoint and the dual
surjection has connected kernel. It is onto on Lie algebras by
the norm argument for \(Y\to Y/w\).
The two Lie cokernels have equal length by
\cite[Corollary 3.12]{II-CesManin}. Thus \(J_Y\to J_Y/B\) is also
onto on Lie algebras.
The composite from \(J\) has exactly the desired rational sign
space and factors through its optimal quotient \(P\). This proves
smoothness for \(J\to P\). The use of the dual sequence avoids
dividing a sign projector by two on an integral lattice.

Write \(0\to K\to P\to A_g\to0\) for the resulting optimal
sequence. The kernel is connected because the original map from
\(J\) has connected kernel. Good Hecke operators act on this sequence
since they commute with the involutions and preserve the rational
orbit decomposition. Since \(\operatorname{Lie}J\to\operatorname{Lie}P\) is onto,
\(P\to A_g\) accounts for the entire Lie loss. Apply the local
argument in the proof of the
\hyperref[th:maninfour]{four-torsion criterion} to this sequence.
The loss is the dimension of
\[
             U=(D(P)\cap K[2])/D(K).
\]
Here \(D\) is multiplicative two-torsion. The inclusion into the
étale quotient of \(K[2]\) is injective on \(U\). Indeed a point
of the intersection lying in the connected part of \(K[2]\) is
inertia-fixed. Over a finite unramified extension it defines a
generic map from \(\mu_2\) into that connected group. By full
faithfulness on connected groups \cite[Appendix A, p.~280]{II-AUManin}
it belongs to \(D(K)\).

On étale two-torsion \(T_2\) acts by arithmetic Frobenius \(F\).
On \(D(P)\) it acts by \(F^{-1}\), by Cartier duality applied to
the étale quotient of the dual, since \(\mu_2\) has trivial Galois
action on geometric points. Both actions follow from the
Eichler--Shimura relation \cite[Theorem 1.29]{II-DDT}.
The relation descends to these factors on the special fibre by
isogeny and torsion-freeness of homomorphisms. On the étale part
Verschiebung is twice inverse Frobenius. On \(U\) both descriptions
apply, so \(F=T_2=F^{-1}\). In characteristic two this gives
\((T_2-1)^2 U=0\).

Finally the étale and multiplicative Tate lattices of \(K\)
each have characteristic polynomial for \(T_2\) dividing that
on \(L\), and the corresponding assertion holds for \(A_g,E\).
Indeed the full rational Tate polynomial is the square of the
form polynomial by comparison and Hodge decomposition. The two
parts have the same polynomial by the polarisation up to isogeny
with \(T_2\) self-adjoint, and the remaining part has a polynomial
of its own. This argument works on each simultaneous primary part
using the good self-adjoint operators. Hence the injection bounds
the length by \(m(L)\). The multiplicative Tate ranks in the
sequence add on every primary part by rational splitting. The
kernel and cokernel after reduction on these parts therefore have
equal dimensions, giving the other bound \(m(E)\) and the stated
sum of minima. The two mod-two spaces need not be identified as
modules.

\paragraph{Consequences for a construction.} A residual field of degree
\(f\) can supply \(f\) binary dimensions at once only if there is
room on both sides in that same system. Losses in different systems
add for one fixed orbit. They cannot be combined across optimal
quotients. For a principal new projection \(P'\) containing the local
part \(e\) of the orbit, the
\hyperref[th:manintwists]{projection formula}
also gives \(i(e)=i(P'-e)\) by symmetry on \(P'T,P'V\). On an
ordinary block the connected lattice formula bounds this by the
rank of \((P'-e)T\). Thus a signed raise giving only the chosen
orbit in such a projection contributes zero, however large the
old component is. The principal-ideal hypothesis must be checked
for this refinement.

At prime level unbounded valuation would require unbounded total
degree both in the chosen orbit and in the remaining orbits of
its sign. Cowan and Martin
\href{https://kimballmartin.github.io/papers/mfbyrat.pdf\#page=15}{(Question 4.4)}
ask whether any prime above \(4751\) has two orbits of degree at
least seven in one sign. If the answer is no, unbounded valuation
would require unboundedly many orbits of degree at most six in
a single sign. At
composite level old contributions must be retained unless separately
removed. The growing multiplier models above supply no such global
companions.

\begin{proposition}[Prime levels through 4751 and odd squarefree levels through 1000]\label{th:signsurvey}
Among optimal simple
weight-two newform quotients of trivial character and prime level at
most 4751 the maximum Manin index is four. At odd squarefree
levels at most 1000 the index is also at most four. The optimal
simple quotients of degrees 17, 19 and 39 at levels 799, 943 and
1727 respectively have index exactly two.
\end{proposition}

\paragraph{Proof.} Levels below 11 have genus zero. For the other 636 primes
compute the two rational sign polynomials of \(T_2\) by modular
symbols of positive complex-conjugation sign. Remove the relative
boundary line, with \(W_p=-1,T_2=3\). A necessary condition for
valuation at least three is a splitting of a sign polynomial over
\(\mathbb Q\) into two factors each with \(X+1\) multiplicity at
least three after reduction. Allow every copy of a repeated
irreducible factor to go to either side. No assumption that \(T_2\)
separates the orbits enters this step.

The table gives all surviving \emph{prime-level} signs. The last column
lists the orbit degrees at least three at that level, including the
other sign as a check. On these orbits the exact splitting lengths
give index one except for the degree-91 orbit at 2089, with index
two.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rcp{.69\linewidth}@{}}
\toprule
Prime & Sign & Degrees tested\\
\midrule
433 & - & 3, 15, 16\\
563 & + & 3, 3, 9, 31\\
1321 & - & 3, 49, 56\\
1433 & - & 51, 65\\
2089 & - & 6, 67, 91\\
2341 & + and - & 3, 86, 100\\
2393 & - & 3, 85, 110\\
2593 & - & 4, 102, 109\\
2843 & - & 3, 104, 129\\
\bottomrule
\end{tabular}
\end{center}

For the 236 odd composite squarefree levels through 1000, take
simultaneous sign kernels and remove the boundary in each by
intersection with the Eisenstein subspace. All cusps are rational,
so the removed factor is a power of \(X-3\). Keep every oldform
in the polynomial test. Of these levels 68 survive. In the exact
calculation on their 303 new orbits of degree at least three, the
only positive valuation is one on the degree-19 orbit at 943.
The two additional checks at 799 and 1727 target individual
orbits. The sieve excludes a loss of three dimensions at 799.
The degree-17 quotient there loses one.

Here is how the checker \texttt{check\_\allowbreak{}manin\_\allowbreak{}sign\_\allowbreak{}bound.py}
certifies those assertions. Use a combination \(U\) of prime
operators with simple cuspidal polynomial, disjoint from the
boundary spectrum. At composite levels include the bad operators
to separate old translates. Restrict \(U\) also to the new subspace
and retain precisely the rational factors there. Its simple
spectrum and multiplicity one identify those factors with rational
newform orbits. Check the new dimension independently against the
dimension formula. For each tested factor compute its rational
polynomial projector \(e\) on the full cuspidal space.

\begin{itemize}
\item On the positive relative space take \(w=(T_2-3)(1,2,\ldots)^t\).
  The full set of \(T_nw\) through \(\lfloor\prod_{p\mid N}(p+1)/6\rfloor\) has
  rank the genus. At a bad prime use powers of the bad operator
  in the recurrence. The map from the order is therefore injective over
  \(\mathbb Q\). By \cite[Theorem 9.23]{II-Stein}
  the column lattice is the regular order after a common scaling.
  Take its Hermite basis without enlarging this lattice.
\item For cohomology use \emph{both} complex-conjugation signs together
  from the start. The full relative symbol basis has integral path
  evaluations of full column rank modulo two. Hence it is saturated
  at two, since integral symbols evaluate integrally and those
  generating paths test integrality. On the dual take the saturated
  annihilator of the boundary, checked again for full rank modulo
  two. This gives absolute homology by the exact sequence of the
  curve relative to its cusps. Duality preserves splitting lengths.
\item For either lattice \(L_0\), take \(t\ge0\) clearing the dyadic
  denominators of the projector polynomial. The image of \(2^te\)
  on \(L_0/2^t L_0\) has binary logarithmic size \(c_e(L_0)\),
  since division by \(2^t\) identifies it with
  \(eL_0/(L_0\cap eL_0^0)\). This calculation uses Hermite form
  after adjoining the columns of \(2^t I\). By the
  \hyperref[th:manintwists]{optimal quotient comparison}
  the exact global valuation is \(c_e(H)/2-c_e(T)\).
  The orbit idempotent is used only rationally. The saturated
  intersections implement the connected-kernel quotient.

\end{itemize}
For degrees 24 at 431, 69 at 1319 and 91 at 2089 the pairs
\((c_e(T),c_e(H))\) are respectively \((10,22),(33,70),(79,160)\).
At 799, 943 and 1727 the pairs for the three stated degrees are
\((30,62),(34,70),(65,132)\). These are separate optimal
quotients. No sum of the three losses is obtained on one orbit.
Thus \hyperref[th:manin1319]{1319} attains the upper
bound. The other primes eliminated by the sieve need no individual
index calculation. The composite-level bound stops at 1000 and excludes even levels
from its scope.

\begin{verbatim}
python3 replay/check_manin_sign_bound.py --jobs 4
\end{verbatim}

Python 3 and PARI/GP 2.15.4 suffice. The second stage alone is
available with the flag \texttt{-{}-exact-only}. The checker prints the two
lengths for each orbit it tests. Its checksum on the 303 triples of
degree and lengths also includes their levels.

\paragraph{Open question.}
Is there a squarefree level with a single
optimal simple newform quotient of index divisible by eight?
Can its valuation at two be arbitrarily large? For an odd level
the first test is to find three matching binary dimensions on
both sides of one rational orbit within its full sign space.
At even level the good-reduction argument at two needs replacing.

\section{Optimal quotients and their embedded duals}\label{sec:polarisation}
At \(431\cdot41\cdot61\) the type on the simultaneous new quotient
is \(27\). Its optimal multiplicity is \(18\), whereas the multiplicity
in the embedded dual is two. We explain this asymmetry before
computing the elementary divisors of the induced polarisation.

\subsection{Multiplicity in the optimal quotient and its dual}
Use the full marked comparison and parameter presentation at the
base of Section~\xref{I.2}{sec:scalar-primes}. In particular \(N\) is odd
and squarefree, with absolutely irreducible residual representation
trivial at two and transvection inertia at its conductor primes.
Write \(Q\) for the added primes with trace zero modulo two and
\(s(J)\) for the number of scalar primes in \(J\subseteq Q\).
We use the notation and equations (S1)--(S6) of that section.
Take \(W=W(k)\) for the residual trace field \(k\).

Write \(M=N\prod_{q\in Q}q\),
\(T=T_Q\) and \(\mathfrak m\) for its maximal ideal. All lattices are
localised at this system, over \(W\) at the chosen residue embedding.
Use covariant Tate modules and the Albanese action, which pulls back
on differentials to the classical action. A bar denotes reduction
modulo two. For a Hecke-stable abelian variety \(Y\) we measure
multiplicity in \(Y[\mathfrak m](\overline{\mathbb Q})\), the common
eigenspace. The whole generalised eigenspace can be much larger.

Let \(B_J\) be the optimal quotient of \(J_0(M)\) by the sum of the
old abelian subvarieties at \(q\in J\subseteq Q\). Thus the kernel
is connected. Write \(\widehat B_J\) for its dual embedded by the
canonical principal polarisation of the Jacobian. Both signs are
retained at every new prime. Write \(s=s(J)\).

\begin{theorem}[Multiplicity in simultaneous-new optimal quotients]\label{th:opteigenspace}
As residual Galois modules,
\[
 B_J[\mathfrak m]\simeq\bar\rho^{\oplus\,2\cdot3^s},
 \qquad
 \widehat B_J[\mathfrak m]\simeq\bar\rho^{\oplus\,2}.
 \tag{S7}
\]
For \(J\ne\varnothing\) the induced polarisation
\(\widehat B_J\hookrightarrow J_0(M)\twoheadrightarrow B_J\)
kills the whole indicated eigenspace of the embedded dual.
In particular the multiplicities of optimal quotients are unbounded
at the fixed system of 431 by choosing arbitrarily many completely
split primes. The ambient Jacobians still have multiplicity two.
\end{theorem}

The distinction comes from a two-generator module at the dyadic
place. The type of the ring starts at three, whereas the socle of
this module starts at two. Each new scalar condition multiplies
\emph{both} numbers by three. The identity \(t=2m-1\) for the full
Jacobian uses a self-duality that projection to the quotient loses.
For comparison, \href{https://arxiv.org/pdf/1902.06878\#page=2}{Manning, Theorem 1.1}
computes a factor of two per specified scalar place for minimal
Shimura-curve cohomology under hypotheses including \(\ell>2\).
Here the lattice is specified by the optimal map from the modular
Jacobian. Isogeny alone would not fix this lattice.

\subsubsection{The module before imposing newness}

Let \(V\) be the full Tate lattice and \(C_{\rm mult}\) its
multiplicative sublattice at two. The input from
\hyperref[th:maninconnected]{the connected lattice calculation}
is
\[
 0\longrightarrow C_{\rm mult}=Tv
 \longrightarrow V\longrightarrow
 \operatorname{Hom}_W(T,W)(1)\longrightarrow0
 \tag{S8}
\]
as Hecke modules, with \(C_{\rm mult}\) free of rank one. Indeed
Česnavičius, Proposition 2.2(i) and the proof of Corollary 3.16~\cite{II-CesManin}
give Lie freeness at odd level and a perfect pairing with
self-adjoint Hecke action after modification by Fricke. On the
ordinary part use \href{https://arxiv.org/pdf/math/0612318}{Wiese, Situation 1.1(II) and Theorem 2.1(a)}
as in P4.1. His statement concerns \(J_1(M)\). Pullback from
\(J_0(M)\) has finite kernel since pushforward composed with it
is multiplication by the degree. It commutes with the good Hecke
operators, including \(T_2\), and its image has trivial diamond
action. Absolute irreducibility and ordinarity therefore put
this image in ordinary summands. This suffices for the slopes
by isogeny invariance. We take the integral connected--étale
sequence on \(J_0(M)\) itself, where the connected part is
multiplicative. Over the completed unramified base the
multiplicative Tate and Lie lattices have
the same Hecke matrices. Descend a generator by Nakayama.
The multiplicative part is saturated, isotropic by the cyclotomic
action and of half rank, giving (S8). This argument takes place on
the full block, including all old translates.

By the four-matrix argument, \(V=L\oplus L\) with Galois action
through the two-by-two representation over \(T\). Indeed the
matrix-unit identities from the traces hold on each rational
constituent with all its translates, hence on the lattice. They
give the decomposition by the diagonal idempotents and identify
the two summands by the off-diagonal units. In particular
\(\operatorname{rank}_W L=\operatorname{rank}_W T\).
For the top of a lattice use its quotient by \(\mathfrak m\).
The right term in (S8) needs three generators by (S1) and duality.
The top of \(V\) has even dimension between three and four,
hence four. By self-duality the socle of \(\bar V\) also has
dimension four. Thus \(L\) has top and reduced socle of dimension
two each.

Write \(v=(v_1,v_2)^t\). Its entries generate \(L\). Otherwise
change basis so that \(v_2\in\mathfrak m L\). The injection
\(\bar T\hookrightarrow\bar V\) in (S8) would embed the
three-dimensional ring socle into just one two-dimensional
module socle. This is the generator argument of P4.2, made
before projection.

Use the dyadic ring \(D_2\) of Theorem~\xref{I.2}{th:threeclasses} with the same frame as in
(S5). Write \(H=\rho(\tau)-1,\ J_2=\rho(F)-\alpha I\) for
reciprocity arguments \(-1,2\), respectively. Define the module
\[
 \mathcal L=(D_2 e_1\oplus D_2 e_2)/
    (s' e_1-r'e_2:\ (r',s')^t\text{ a column of }[H\ J_2]).
 \tag{S9}
\]
Both adjugates kill \(v\), since \(H,J_2\) act on the
multiplicative line by their traces \(-2,\alpha^{-1}-\alpha\).
This gives a surjection \(\mathcal L\otimes_{D_2}T\to L\).

Here is the size and socle calculation for (S9). Take the four
parameters \(\alpha-1,H_{12},(J_2)_{21},H_{21}-(J_2)_{12}\)
and reduce also by two. The dyadic ring becomes
\(D'=k[a,b,c]/(a,b,c)^2\) and the two matrices become
\[
          \begin{pmatrix}a&0\\c&a\end{pmatrix},\qquad
          \begin{pmatrix}b&c\\0&b\end{pmatrix}.
\]
Thus \(ae_1=be_2=0,\ ce_1=ae_2,\ ce_2=be_1\).
The module has basis \(e_1,e_2,ce_1,ce_2\), with just the last
two spanning the socle. Over the power series ring in the four
parameters over \(W\), these four elements lift to generators.
After inverting two, \(H/(-2)\) is a rank-one idempotent and all
columns lie in its image by the minors. Hence (S9) is locally
free of rank one there. Since \(D_2\) is free of rank four over
the parameter ring by Theorem~\xref{I.2}{th:threeclasses}, the four generators are independent.
This proves maximal Cohen--Macaulayness, including at the closed point.

\subsubsection{Saturation for all the cuts}

Let \(E=T_{O,J}\) be any mixed image from (S1), including \(T\)
itself. Write \(\mathcal L_E=\mathcal L\otimes_{D_2} E\).
Before cutting by the lifted equations of (S5), extend (S9) to
the product of the dyadic, smooth and indicated local factors.
It is free over the product of their parameter rings with the
same rank as the product algebra over that base. Thus the lifted
equations and two are a regular sequence also on this module,
since their quotient is finite length. In particular
\(\mathcal L_E\) is \(W\)-free. Its rank is that of \(E\) by the
idempotent calculation. For \(E=T\) this proves the surjection
onto \(L\) is an isomorphism.

In particular for \(K_E=\ker(T\to E)\),
\[
 V/K_EV\simeq \mathcal L_E^{\oplus2}.
 \tag{S10}
\]
It is already torsion-free. On inverting two, \(K_E V\) cuts
away exactly the unwanted constituents by the old and new support
calculation in (S1). Thus (S10) is the projected lattice with \emph{no
additional saturation index}. This is the step needed in passing
from a Hecke order computation to a quotient of a Jacobian.
For \(O=\varnothing\) the quotient map onto \(B_J\) is surjective
on Tate modules by connectedness of its kernel, and its rational
kernel is precisely that unwanted space. Hence its target lattice
is (S10), with \(K_E=(\delta_q:q\in J)\).

The socle dimension of a maximal Cohen--Macaulay module reduced by
parameters is independent of the parameter sequence. It is the
dimension of the top-degree Ext from the residue field, by successive
regular-element changes of rings. We may therefore compute with the
separate local parameters. Over \(k\) the socle of the tensor product
is the tensor product of the socles, by taking the simultaneous
kernels for each factor in turn. Formula (S9) contributes two, every
new scalar prime contributes three and every other local factor
contributes one. Consequently
\[
 \dim_k\operatorname{soc}\overline{\mathcal L_E}=2\cdot3^{s(J)},
 \qquad
 \dim_k\mathcal L_E/\mathfrak m\mathcal L_E=2 .
 \tag{S11}
\]
The top is unchanged since \(E\) is a nonzero local quotient.
On the socle of the two copies the matrices of the representation
reduce to \(\bar\rho\). This proves the first assertion of (S7).

The lattice of the embedded dual is the saturated intersection
with the same rational subspace. By the perfect pairing it is the
\(W\)-dual of (S10) with Tate twist. Fricke preserves the local summand. Indeed
it commutes with the good operators including \(T_2\), and the
residual system away from the level forces the omitted marks.
At the conductor primes the system is new, and at each added
prime the two old roots and either new sign all reduce to one.
The actual adjoint action is
intertwined with the full Hecke action by Fricke, which preserves
the old and new supports. Equivalently, on the full lattice this
intersection is \(\bigcap_{q\in J}\ker\delta_q\), dual to the
quotient by \(\sum_{q\in J}\delta_q V\). Saturation permits taking
this description modulo two by dualising the split sequence of
\(W\)-modules. Its residual eigenspace is dual to the top of (S10),
with \(\bar\rho^\vee(1)\simeq\bar\rho\). This proves the second
assertion.

For any \(q\in J\) multiplication by \(\delta_q\) identifies the
projected old lattice \(V/I_qV\) with \(\delta_q V\), since it
does so rationally and the source is torsion-free by (S10).
This image is saturated by the new case of (S10). Its reduction
has socle of dimension four by the old case of (S11), so contains
the entire socle of \(\bar V\). The embedded dual has this same
eigenspace, and projection to \(B_J\) kills it. This proves the
polarisation assertion. In particular using the induced polarisation
to identify the two integral lattices would lose the effect being
measured.

The same argument extends the resolution calculation of
Section~\xref{I.2}{sup:cohomology}
to these mixed cuts with scalar primes. A minimal free resolution
of (S9) over \(D_2\) extends to the completed product by flatness
and stays a resolution after each regular parameter cut above,
both for \(T\) and for \(E\). All differentials remain minimal.
Thus \(\operatorname{Tor}_i^T(V,E)=0\) for \(i>0\). Reducing the
dyadic resolution by two and the four local parameters instead,
the first syzygy over \(D'\) has dimension four and is killed by
the radical. Each further syzygy triples. For (S10) the Betti
series over \(E\) is therefore \(4+8z/(1-3z)\), independent of
the growing socle.

\subsection{The polarisation on the 431 system}

\begin{proposition}[The three local polarisation kernels]\label{th:polarisation}
Let \(\lambda_J:\widehat B_J\to B_J\) be the polarisation
induced by the canonical one on the Jacobian. In each row impose
newness at all added primes. On the specified 431 summand,
the results are as follows. The last two columns concern the
local two-primary kernel, with length over \(\mathbb Z_2\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Primes & Level & Type & $m(B_J)$ & $m(\widehat B_J)$ & $\dim\ker\lambda_J[2]$ & Length\\
\midrule
41 & 17671 & 9 & 6 & 2 & 16 & 42\\
61 & 26291 & 9 & 6 & 2 & 16 & 54\\
41 and 61 & 1077931 & 27 & 18 & 2 & 192 & 622\\
\bottomrule
\end{tabular}
\end{center}

Here \(m\) denotes residual multiplicity, and the binary kernel dimension is \(\dim_{\mathbb F_2}\ker\lambda_J[2]\)
on the entire local block. The part killed by the full maximal
ideal has dimension \emph{four} in every row by (S7). The multiplicities
\(5,5,14\) obtained from \((3^{1+s}+1)/2\) fail in all three rows.

For the elementary divisors write \(a:b\) for \(b\) copies of
\(\mathbb Z/2^a\). The three lists in order are
\[
\begin{aligned}
 &1:8,\ 2:4,\ 5:2,\ 8:2,\\
 &1:8,\ 2:2,\ 4:2,\ 7:2,\ 10:2,\\
 &1:60,\ 2:32,\ 3:56,\ 4:2,\ 5:4,\ 6:18,\ 7:4,\
    8:4,\ 9:4,\ 10:4,\ 13:2,\ 16:2 .
\end{aligned}
\]
The two-prime multiplicity follows from (S7). We compute the kernel
at that level entirely on the lower levels as follows.
\end{proposition}

\subsubsection{Computing the intersection on smaller lattices}

Use \(V_R\) for the full selected Tate lattice at \(431\prod_{q\in R}q\).
For \(q\in R\) write
\[
 P_q:V_R\longrightarrow V_{R-\{q\}}^{\oplus2}
\]
for the ordered pair of pushforwards, forgetting the subgroup and
quotienting by it. This map is onto. Indeed the dual degeneracy
pullbacks have only the antidiagonal Shimura kernel, killed on
localising by \href{https://math.berkeley.edu/~ribet/Articles/dpp.pdf}{Ribet, \S{}2, Propositions 1 and 2}.
Here \(T_3-4\) is a unit. Thus the pullback is injective modulo
two and its dual is onto integrally. The Fricke modification of
the pairing exchanges the two degeneracy maps since
\(z\mapsto -1/(Mz)\) interchanges forgetting and quotienting
after lower Fricke. It preserves their joint image on the
chosen summands. All other marks commute with the pushforwards,
and the two old roots at \(q\) have the same residual value one.
On the pushforward pair \(U_q\) acts by
\[
 R_q=\begin{pmatrix}T_q&-1\\q&0\end{pmatrix}.
\]
This is the transpose of Ribet's pullback formula (S3), also seen
on the two forms \(f(z),q f(qz)\).

Write \(j_q P_q=\delta_q\), defining \(j_q\) by applying
\(\delta_q\) to any lift. This is well-defined since \(\ker P_q\)
is rationally new and the lattice torsion-free. Then
\(P_qj_q=R_q^2-I\). By (S10), \(j_q\) identifies the lower pair
with the entire saturated old sublattice.

Stack the \(P_q\) as a column \(P\) and the \(j_q\) as a row \(j\).
The image of \(j\) is the saturated sum of old lattices by (S10).
The adjoint of \(P\) has this same image, since each degeneracy
pullback fills the corresponding old lattice. Thus \(P\) has
saturated image too. The embedded dual has lattice \(\ker P\),
and the optimal quotient has lattice \(V_R/j(\bigoplus_q
V_{R-\{q\}}^{\oplus2})\). The polarisation is inclusion followed
by projection. Consequently on this block
\[
 \ker\lambda_J[2^\infty]\simeq V_R/(\ker P+\operatorname{im}j)
             \simeq \operatorname{tors}\operatorname{coker}(Pj).
 \tag{S12}
\]
The first identification uses the Tate cokernel of an isogeny.
For the last use the saturated image of \(P\). The actual
polarisation uses the canonical identification of the Jacobian
with its dual. Fricke is used to establish the lattice dualities.

For two primes the diagonal blocks of \(Pj\) are the indicated
\(R_q^2-I\). Its block from the pair at level \(431q\) to that
at \(431r\), with \(q\ne r\), is
\[
              P_q j_r=(1_2\otimes j_r^0)\,
                     \mathrm{swap}\,(1_2\otimes P_q^0)
 \tag{S13}
\]
where the superscript \(0\) refers to the maps between a
single raise and 431. To verify (S13), precompose with the
surjection \(P_r\). Then \(P_q\delta_r=\delta_r P_q\)
at the appropriate levels. The two successive pairs of
pushforwards to 431 commute after swapping their indices.

The source of \(Pj\) has rank \(2(104+112)=432\). Its rational
rank is 400 since the old spaces intersect in four copies of
the rank-eight base and the old sum is complementary to the
joint new space. Thus the cokernel of \(Pj\) has free rank 32. For a single
prime the matrix has rank 16 and no free part. These ranks
supply the stopping test for finite precision.

\subsubsection{Exact replay}

Run from the extracted archive with Python 3.12.3, NumPy 1.26.4 and assertions
enabled. The polarisation checker \texttt{check\_\allowbreak{}scalar\_\allowbreak{}polarisation.py}
uses signed relative symbols at just 431, 17671 and 26291.

\begin{verbatim}
python3 replay/check_scalar_polarisation.py
\end{verbatim}

\begin{itemize}
\item \emph{Paths.} Use the bottom-row charts and free edges of the binary
  symbol checks in Section~\xref{I.2}{sec:scalar-primes}. The factor 431 excludes elliptic stabilisers.
  Reversing an edge negates the value and each oriented triangle
  sums to zero. The checker recovers the remaining values by
  eliminating a tree and tests both relations and the original
  free paths. Continued fractions evaluate paths from infinity.
  The two pushforwards act on endpoints by \(z\mapsto z,qz\).
  The boundary disappears since \(T_3\) acts by four on the
  squarefree rational cusps. The residual \(T_3\) is one.
\item \emph{Integral lifts.} Lift the dual primary space for \(T_3-1\), then for \(T_5-1\)
  at the two raised levels. The ranks are those of the preceding
  binary computation. At 431 the first cut alone has rank eight,
  exhausted by the base block.

  If \(DB-BH=2^i Z\), replace \(B\) by \(B+2^iX\).
  In the quotient by the binary primary space the correction must
  satisfy \(DX-XH=Z\bmod2\). Solve one column at a time. Since
  \(H\bmod2\) is strictly upper triangular, the current column of
  \(XH\) uses only earlier columns of \(X\). On the quotient \(D\)
  is invertible. Stability and a unit basis minor are checked
  at final precision. Such a summand is the primary one by
  nilpotence on it and invertibility on the quotient.
  Transpose the resulting maps for homology.
\item \emph{Generators.} In the single raises the shifts at \(2,3,5,7,13,17,23,q\)
  generate the full reduced algebra by the half-dimension
  saturation test. The common kernels and the quotients by the
  sums of the images have dimensions respectively \((4,4)\)
  on the full module, \((4,12)\) on \(\ker\bar\delta_q\),
  and \((12,4)\) on the quotient by \(\bar\delta_q\).
  The full common kernel dies on projection. These tests of
  (S7) use no symbol calculation at \(1077931\).
\item Compute the two \(P_q^0\) and recover \(j_q^0\) using right
  inverses. Check both composites, the \(U_q\) matrix and
  primitivity. Compute the other prime's good trace operator
  at each lower level for the diagonal blocks of (S13).
  Eliminate a pivot of least valuation at each step modulo
  \(2^{32}\). Signed 64-bit matrix operations preserve the
  low 32 bits. The two-prime matrix has 208 unit pivots and
  192 nonunit pivots of valuation below 32. This exhausts its
  rational rank, so the 32 remaining zero entries represent the
  free part. All positive elementary divisors are determined.
\end{itemize}

\section{Integral Jacquet--Langlands correspondence}\label{sec:jl-transfer}

For the binary system of \(X^3-X-8\), the Shimura Jacobian of
discriminant \(41\cdot61=2501\) and Eichler level \(431\) has the
same integral Hecke order as the simultaneous-new modular quotient
at \(1077931\). Compare the \hyperref[par:packet]{three lattices}
with the full Jacobian before imposing newness.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}
\toprule
Object & Rank & Type & Tate rank & Top & Multiplicity\\
\midrule
Full modular Jacobian & 488 & 3 & 976 & 4 & 2\\
Embedded modular dual & 288 & 27 & 576 & 36 & 2\\
Shimura Jacobian & 288 & 27 & 576 & 16 & 8\\
Simultaneous-new optimal quotient & 288 & 27 & 576 & 4 & 18\\
\bottomrule
\end{tabular}
\end{center}

Ranks are over \(\mathbb Z_2\). Type means socle dimension of the
order modulo two. Tate top means dimension modulo the maximal ideal.
Multiplicity counts copies of the \emph{two-dimensional} residual
representation in the maximal-ideal torsion. The factor of two
between Tate top and multiplicity in the Shimura row comes from
self-duality. One cannot read that row from the type by the full
modular Jacobian formula.

\subsection{Transfer with one ramified prime held fixed}

Take a prime \(a\ge5\) satisfying the minimal hypotheses and \emph{both}
base inputs of Type under scalar level raising~(\xref{I.2}{th:scalar})
at \(N=a\). In particular the conductor forces nontrivial transvection
inertia at \(a\). Write \(k\) for the residual trace field and
\(W=W(k)\). At 431 these inputs are supplied by the
base calculation~(\xref{I.2}{th:scalar}).
Let \(Q\) be distinct primes \(\ge5\) away from \(a\) of residual
trace zero, with the marks \(U_q\equiv1\). Each residual Frobenius
is scalar or a transvection. Write \(d_S=\prod_{q\in S}q\),
\(s=s(S)\) for the number of scalar primes in \(S\subseteq Q\), and
\[
 T=T_Q,\qquad E_S=T/(U_q^2-1:q\in S),\qquad
 D_S=\begin{cases}d_S& |S|\text{ even},\\ a d_S& |S|\text{ odd}.\end{cases}
\]
Use the full local order including \(T_2\). Let \(J_S\) be the Jacobian
of discriminant \(D_S\), Eichler level \(a d_Q/D_S\), with \(D=1\)
meaning the modular curve. Thus \(J_\varnothing\) is at the \emph{full}
level. Denote the localised covariant Tate lattice by \(V_S\).

\begin{theorem}[Integral transfer at two]\label{th:jltransfer}
The Hecke image on \(J_S\)
is \(E_S\), of type \(3^{1+s}\). Let \(\rho_S\) be the marked
two-dimensional representation over this order. With the local
modules below, all extended to \(E_S\), there is an isomorphism
of Hecke and Galois modules
\[
 V_S\simeq \rho_S\otimes_{E_S} N_S,\qquad
 N_S=\mathcal L_2\otimes_{E_S}\bigotimes_{q\in S} C_q,\qquad
 C_q=\operatorname{coker}[\,P_q\ M_q\,].
 \tag{JL1}
\]
Here \(P_q=\rho_S(\tau_q)-1\), \(M_q=U_q^{-1}\rho_S(F_q)-1\)
for a tame generator and arithmetic Frobenius. The cokernel uses
\emph{all four columns} in the two-row matrix. The dyadic factor
\(\mathcal L_2\) is (JL9) of the
\hyperref[th:opteigenspace]{modular lattice calculation}.
At a transvection prime \(C_q\) is free of rank one. At a scalar
prime it contributes a factor two to both top and reduced socle.
In particular
\[
 \dim_k N_S/\mathfrak m N_S
 =\dim_k\operatorname{soc}(N_S/2)=2^{1+s},\qquad
 J_S[\mathfrak m]\simeq\bar\rho^{\oplus 2^{1+s}} .
 \tag{JL2}
\]
For the same rational constituents the modular optimal quotient
uses only \(\mathcal L_2\) over \(E_S\). Its embedded dual uses the
dual coefficient lattice, with adjoints identified by Fricke.
Their multiplicities are \(2\cdot3^s\) and \(2\).

In particular, take \emph{any even number} \(s\) of completely split
primes for the 431 field, and put all of them in the discriminant.
Multiplicities on these Shimura curves are unbounded at a fixed
residual representation. The primes are available by Chebotarev
in the fixed \(S_3\) splitting field. Neither 2 nor 3 is needed
as a discriminant prime.
\end{theorem}

\paragraph{Proof. Orders and character groups}

The \href{https://publications.ias.edu/sites/default/files/automorphic-forms-on-gl2\_rpl\_9.pdf}{classical correspondence}
and the Jacobian isogeny identify the characteristic-zero representations
on the two sides. See \href{https://arxiv.org/abs/2607.23244v1}{Hamidi, \S{}2}
and \href{https://arxiv.org/abs/1705.09251}{Pastén, \S{}4}.
All constituents are new at \(a\) by inertia. At a transferred
prime use the operator normalised to match the modular Steinberg
root \(U_q\). At a retained split place the same local representation
on Iwahori invariants gives the same operator, including on both
old translates. This identifies the \emph{generated} integral orders
by identifying generators inside the rational endomorphism algebra.
No integral isogeny is being assumed. The mixed image theorem
(S1) for scalar raises~(\xref{I.2}{th:scalar}) now gives
the stated order and type.

On this rational representation Galois acts by the matrices of
\(\rho_S\) on the first factor, identically on translates. Four
Galois elements forming a residual matrix basis still form an
\(E_S\)-basis of the matrix algebra since the determinant is a unit.
Thus the matrix units preserve \(V_S\). Splitting by them gives
\(V_S=\rho_S\otimes N\) integrally with \(N\) a \(W\)-lattice,
generically free of rank one. For the latter assertion each two-copy
old space is cyclic for its companion matrix, even in the event of a
repeated root. Products of such spaces are cyclic for the several
commuting marks.

For semistable reduction at \(v\ne2\) write \(X_v(J)\) for the
characters of the torus of the \emph{dual} Jacobian, completed and
localised, covariant in \(J\). Then
\[
 X_v(J)=V/V^{I_v}.
 \tag{JL3}
\]
Indeed the toric Tate module of the dual is saturated and is
the orthogonal complement of the invariants by
\href{https://grothendiecksga.com/read/sga7/fr/9-2.html}{SGA 7 I, IX, \S{}2}
and \href{https://grothendiecksga.com/read/sga7/en/9-9.html}{\S{}9.2}.
Dualising its inclusion using the perfect Weil pairing gives (JL3).
Invariants are saturated. Replacing them by the image of a tame
difference without checking its index would be wrong at a scalar prime.
At \(a\), however, \(P_a^2=0\) and \((P_a e,e)\) is a basis for a
suitable \(e\) by residual ramification. So \(X_a(J_S)=N\) whether
\(a\) divides the discriminant or the level.

\subsubsection{The local quotient and saturation}

Over the new scalar ring \(S_q\) of
(S2) in the local calculation~(\xref{I.2}{th:scalar}),
the matrix pair has all two-row minors zero. Apart from the sign
ring \(W[U_q]/(U_q^2-1)\) the ring is free of rank four over
\(W[[b,z,c-y]]\), in the coordinates there. Reducing the parameters,
two and \(U_q-1\) leaves \(k[A,C,X]/(A,C,X)^2\) and
\[
 P=\begin{pmatrix}A&0\\ C&A\end{pmatrix},\qquad
 M=\begin{pmatrix}X&C\\0&X\end{pmatrix}.
\]
The cokernel has basis \(e_1,e_2,Ce_1,Ce_2\) since
\(Ae_1=Ce_2,\ Ae_2=Xe_1=0,\ Xe_2=Ce_1\).
The last two form its socle and the ring acts faithfully.
The same four generators lift over the parameters \emph{with} the sign
ring. On inverting two, \(M/(q-1)\) is a rank-one idempotent and all
columns lie in its image. Hence the surjection from the free module
on these four generators is an isomorphism after inverting two
and therefore integrally. For a socle computation with parameters
alone the extra sign factor reduces to \(k[v]/v^2\), with socle
dimension one. At a transvection prime \(M\) has a unit entry,
so the minors already give a free line as cokernel.

For \(\mathcal L_2\) the local test in (JL9) gives the same module
up to a rotation of the two coordinates. In particular it too is
faithful on its separate parameter reduction. Take completed tensor
products over \(W\) in the independent local variables, with the
smooth variables of the raised presentation. All modules just used
are free over the product of the parameter rings, so are maximal
Cohen--Macaulay. The lifted global equations and two are parameters
for every mixture of full and new rings by
Changing several conditions~(\xref{I.2}{th:scalar}).
Consequently all the tensor products cut by these equations are
\(W\)-free. This argument also applies if a further prime is made
new in the \emph{ring} before its module \(C_q\) is inserted.

Suppose (JL1) holds at \(S'\) and \(q\notin S'\). First project its
coefficient lattice to \(E_{S'\cup\{q\}}\). Then quotient the two
copies by the four displayed columns acting on that projection.
The result is
\[
 X_q(J_{S'})\simeq
 (N_{S'}\otimes_{E_{S'}}E_{S'\cup\{q\}})\otimes C_q .
 \tag{JL4}
\]
Indeed the map from the Tate lattice to the right is onto.
Rationally the projection kills the unramified translates and on
every Steinberg constituent the columns span the inertia-fixed
line since \(P_q\ne0\). The target is torsion-free by the preceding
paragraph. The kernel is therefore exactly the saturation in (JL3).
This also removes dependence on the choice of lift of Frobenius
or generator of tame inertia.

\subsubsection{Changing the discriminant}

Start at \(S=\varnothing\) with the modular lattice (10) in the
scalar-raise proof~(\xref{I.2}{th:scalar}).
For \(q\in S\) put \(S'=S-\{q\}\) and \(m=d_{Q-S}\).
There are two different steps.

\begin{itemize}
\item If \(|S|\) is odd, put \(D=d_{S'}\). The character sequence is
  \[
  0\longrightarrow X_a(J_0^{Daq}(m))
   \longrightarrow X_q(J_0^D(maq))
   \longrightarrow X_q(J_0^D(mq))^{\oplus2}\longrightarrow0.
  \]
  The right term vanishes locally. Every characteristic-zero
  representation there is unramified at \(a\), impossible for
  our residual system, and the lattice is torsion-free.
  See \href{https://arxiv.org/pdf/math/0401265}{Helm, Theorem 5.4 and \S{}10}
  and \href{https://www.i2m.univ-amu.fr/perso/david.kohel/pub/hecke.pdf}{Kohel, Theorem 4.2}.
\item If \(|S|\) is even, the two groups
  \[
      X_a(J_0^{d_S}(ma)),\qquad X_q(J_0^{a d_{S'}}(mq))
  \]
  are both the degree-zero divisor lattice of the definite
  quaternion algebra of discriminant \(a d_S\) with Eichler
  level \(m\). Use \href{https://www.i2m.univ-amu.fr/perso/david.kohel/pub/hecke.pdf}{Kohel, \S{}3 and Theorem 4.3}
  and \href{https://www.ma.imperial.ac.uk/~buzzard/maths/research/papers/shimura.pdf}{Buzzard, Theorems 4.7 and 4.10}
  with the coarse-model discussion in Helm.

\end{itemize}
Here is the operator detail needed for iteration. Kohel states
compatibility away from the level. On the common definite set keep
the same Iwahori flags at each \(\ell\mid m\). At either reduction
prime the two degeneracies at \(\ell\) forget the oriented edge
or take its other endpoint. This follows directly by transporting
the prime-to-reduction subgroup on the supersingular object through
the isogeny. Hence the correspondence for \(U_\ell\) sums the
continuations other than the reverse edge on \emph{both} sets.
On degree-zero graph cycles the forward map for forgetting sends
an edge to its image. The transpose for the weighted monodromy
pairing counts each lift with weight the ratio of the stabiliser
orders downstairs and upstairs, precisely the number of lines
in its orbit. Equivalently one can count the lifts on a fine
cover first. Reversing the convention for characters transposes
the action by the pairing and is intertwined by reversing the
\(\ell\)-edge on both sides. This proves the needed compatibility
also at the remaining old places, without dividing a lattice by a
stabiliser order. On the common support the new marks are already
determined rationally by the good eigenvalues and multiplicity one.
Equality of maps of free lattices can be checked rationally.
Localisation away from the level selects the desired marks since
all allowed roots reduce to one.

Both steps identify \(X_a(J_S)\) with \(X_q(J_{S'})\). Applying
(JL4) proves (JL1). Top dimensions multiply before cutting and are
unchanged by the local quotient. Reduced socle dimensions can be
computed with any parameters on a maximal Cohen--Macaulay module
by regular-element change of rings for Ext from \(k\). Compute
with the separate local cuts and take simultaneous kernels in
each factor. This gives (JL2). The modular comparison is
\hyperref[th:opteigenspace]{(S7) for optimal quotients}.
This proof uses the integral character sequence at two, independently
of the odd-prime multiplicity theorem of
\href{https://arxiv.org/pdf/1902.06878\#page=2}{Manning, Theorem 1.1}.

\subsection{Projectors, degrees and signs}

\begin{theorem}[Transfer of congruence exponents]\label{th:jldepth}
For \(S=Q\) let
\(E=E_Q\). For any rational projector in the new Hecke algebra,
the least power of two clearing it on the Shimura lattice, the
modular optimal lattice and the embedded dual is the same as in
\(E\). On the full modular lattice use \(T\) instead. These statements
hold also after extending \(W\) to a splitting DVR \(\mathcal O\),
using its uniformiser \(\pi\).

In particular, at one new eigenpoint \(\lambda\), write \(e_\lambda\)
for its primitive projector and \(c_R(\lambda)\) for the least \(i\)
with \(\pi^i e_\lambda\in R\otimes_W\mathcal O\), extending by zero on
the old space for \(R=T\). Then
\[
 c_T(\lambda)-c_E(\lambda)
   =\sum_{q\in Q} \min_{i,j} v_\pi\bigl(\lambda(P_{q,ij})\bigr).
 \tag{JL5}
\]
The right side measures precisely the depths of trivial inertia,
with zero allowed. The sum concerns a \emph{single eigenpoint}.
\end{theorem}

\paragraph{Proof. Faithfulness through the cut}

For each of the coefficient modules in (JL1) and the optimal quotient,
the ring acts faithfully \emph{modulo two}. Here are the details that
allow a change of parameters in this assertion. Before the global cut
map the product algebra to several copies of the product module by
evaluating on generators. Modulo the separate parameters and two
this map is injective by the explicit two-generator calculations
above, tensoring the faithful representations over \(k\). A regular
module at a remaining factor is harmless. Source and target are finite
free over the regular parameter ring, so a maximal minor is a unit.
The cokernel is free over that parameter ring and therefore maximal
Cohen--Macaulay if nonzero. The injection survives the global equations
and two. The dual case follows by transposition.

Thus the multiplier order of each lattice is exactly its Hecke order.
Indeed if a rational multiplier stabilises the lattice, clear a minimal
power of two to put it in the ring. A positive power would give a
nonzero residue acting as zero. The same proof works after extension
using \(\pi\). This proves the projector assertion.

For (JL5) let \(I_q=(P_{q,ij})\) in the full local ring \(L_q\).
The old ring is \(O_q=L_q/I_q\). The identity
\(I_q=\operatorname{ann}_{L_q}(\delta_q)\) follows since
\(\delta_q=U_q^2-1\) is regular on \(O_q\) and kills \(I_q\).
The module \(I_q\) is maximal Cohen--Macaulay by the sequence with
quotient \(O_q\), and is canonical over \(S_q\) by this annihilator
description and Gorensteinness of \(L_q\). In detail, reduce by
common parameters and two. The inclusion of \(I_q\) survives since
\(O_q\) has full depth. Its reduced image in the Artin Gorenstein
ring is the whole annihilator of \(\delta_q\) by length, using
\(0\to O_q\xrightarrow{\delta_q}L_q\to S_q\to0\)
and \(0\to I_q\to L_q\to O_q\to0\).
Thus the reduction is the dual of the reduced \(S_q\), in particular
faithful.

Tensor the inclusions \(I_q\subset L_q\) before the global cut.
The cokernel is filtered by products with one \(O_q\) and remaining
factors \(I_r\) or \(L_r\), by changing one factor at a time.
All have full depth. The product inclusion therefore stays saturated
over \(W\) after cutting. Its image \(J=\prod I_q T\) is exactly
the lattice of elements of \(T\) supported on the simultaneous-new
space, since every new inertia is nontrivial in characteristic zero.
Viewed in \(E\), \(J\) has multiplier order \(E\) by the same
faithfulness argument with the canonical factors. These statements
persist over \(\mathcal O\).

On the \(\lambda\)-coordinate the projection of \(J\) is
\(\pi^b\mathcal O\) for \(b\) the sum in (JL5), whereas its intersection
with that coordinate is \(\pi^{c_T(\lambda)}\mathcal O\). The least
\(i\) with \(\pi^i e_\lambda J\subset J\) is consequently
\(c_T(\lambda)-b\). By the multiplier assertion it equals
\(c_E(\lambda)\), proving (JL5).

For any of these lattices \(V\), the congruence group for a projector
\(e\) is
\[
 V/\big((V\cap eV[1/2])+(V\cap(1-e)V[1/2])\big)
       \simeq eV/(V\cap eV[1/2]).
\]
Its exponent is precisely the denominator on \(V\). For a self-adjoint
orbit projector on a principally polarised Jacobian this is the local
kernel of the polarisation restricted to the embedded factor. Indeed
the orthogonal projection of a unimodular lattice is dual to its
saturated intersection, since integral functionals on that intersection
extend. For an optimal elliptic factor the restricted polarisation is
multiplication by the parametrisation degree. Thus for an elliptic
newform in this setting the drop from the classical modular degree
to the Shimura degree in two-adic valuation is (JL5) over \(\mathbb Z_2\).
Use the standard optimal degrees with compatible degree-one divisor
normalisation, or intrinsically the polarisation integers. This is
a conditional application to such eigenforms, not an assertion that
a given block contains an elliptic factor. For higher-dimensional
orbits the projector determines the \emph{exponent} locally. To get
the order one needs all the elementary divisors. Compare
\href{https://arxiv.org/abs/2607.23244v1}{Hamidi, Theorems A and B},
whose Theorem B treats odd residue characteristic.

\subsubsection{Simultaneous signs}

For \(G=C_2^{|Q|}\) acting by the new marks, \(E\) and the three
coefficient lattices are free over \(W[G]\). Indeed before the global
cut the separate new factors and modules are free over the independent
sign rings, by the calculation above and the transvection presentation.
They are flat over \(W[G]\), being finite free over power series in
the separate parameters over this ring. Resolve the global cut by
its Koszul complex. After sign augmentation and reduction modulo two
the equations are still parameters on the remaining Cohen--Macaulay
products, since the quotient is finite length and removing the signs
modulo two removes only nilpotents. Thus first Tor with \(k\) vanishes,
which implies freeness for finite modules over the local sign ring.
Duality preserves regular summands. Replacing \(U_q\) by \(-U_q\)
only relabels the characters.

If a lattice has regular rank \(b\), its quotient by the sum of all
simultaneous sign eigensublattices is
\[
 \bigoplus_{i=1}^{|Q|}(W/2^i)^{b\binom{|Q|}{i}}.
 \tag{JL6}
\]
Indeed the inclusion matrix per regular summand is the tensor power
of the two-sign character table, with Smith factors 1 and 2 at each
step. These exponents grow even with the residual representation
fixed. They concern sign lattices as a whole.

\section{Component groups and polarisations}\label{sec:components}

Take \(S=Q\) and for \(q\in Q\) write \(E^{-q}\) and \(N^{-q}\)
for the order and Shimura coefficient lattice with that prime \emph{omitted
from the level}, still new at the other primes. The parity convention
for \(D_S\) still applies. Let \(\Phi_q\) be the geometric component
group of \(J_Q\) at \(q\), localised at the specified system and
completed at two. Put \(K_{\rm mod}\) equal to the local kernel of
the polarisation from the embedded modular dual to the optimal quotient.
For \(Q=\{41,61\}\) this is the map from \(D\) to \(O\) in the
\hyperref[par:packet]{opening comparison}.

\begin{theorem}[Component groups and the total congruence length]\label{th:jlcomponent}
There are presentations as \(W\)-modules
\[
 \Phi_q\simeq\operatorname{coker}\left(
   \begin{pmatrix}q+1&T_q\\ T_q&q+1\end{pmatrix}:
    (N^{-q})^2\longrightarrow (N^{-q})^2\right),
 \tag{JL7}
\]
where \(T_q\) is the good operator at the lower level. Moreover
\[
 \operatorname{length}_W K_{\rm mod}
     =2\sum_{q\in Q}\operatorname{length}_W\Phi_q .
 \tag{JL8}
\]
Here the component groups are those of the \emph{whole localised
Shimura Jacobian}, and the left side measures the whole simultaneous
new subspace in the classical Jacobian. Compare the elliptic
parametrisation formula discussed in \href{https://arxiv.org/abs/1705.09251}{Pastén, \S{}6.2}.
No individual isogeny or ordering of the transferred primes occurs
in (JL8).
\end{theorem}

\paragraph{Proof. The primitive invariant line}

Set \(M=\mathcal L_2\otimes\bigotimes_{r\ne q} C_r\) over \(E\).
Thus \(N_Q=M\otimes C_q\). Write \(e_1,e_2\) for the classes of the
standard generators of \(C_q\). In the \(q\)-frame put
\[
 \iota:M\longrightarrow (M\otimes C_q)^2,\qquad
 m\longmapsto(-m\otimes e_2,m\otimes e_1).
\]
This injection is saturated. On the separate parameter reduction
it is the tensor of the identity on the other modules with evaluation
on both generators of the faithful \(C_q\). The free-cokernel
argument used for the multiplier order applies before cutting.

Write \(P_q=\left(\begin{smallmatrix}a'&b\\ c&-a'\end{smallmatrix}\right)\).
The relations \(a'e_1+ce_2=be_1-a'e_2=0\) give \(P_q\iota=0\).
Applying \(P_q\) to the four generators of \(C_q^2\) gives the
multiples \(c,-a',-a',-b\) of \((-e_2,e_1)\), in order by copy
and then generator. Therefore the invariants are exactly \(\iota(M)\)
by rational rank and saturation, and the tame image is
\(\iota(I_q M)\). The local representation is entirely Steinberg
at \(q\), so the invariant lattice is toric. The monodromy cokernel
sequence \href{https://www.i2m.univ-amu.fr/perso/david.kohel/pub/hecke.pdf}{Kohel, Theorem 4.1}
and SGA 7 IX, \S{}9.2 give
\[
                     \Phi_q\simeq M/I_q M .
\]
This uses a generator with unit tame character. Replacing the tame
image by its saturation here would erase the component group.

Passing through the \emph{old} image at \(q\) and retaining all other
new conditions gives
\[
 E/I_q E
   = E^{-q}[U]/(U^2-1,\ T_q-(q+1)U).
 \tag{JL9}
\]
Indeed the old image with its two translates first adjoins a root of
\(U^2-T_q U+q\) by the companion action. Impose \(U^2=1\) and multiply
by the unit \(U\). All these are ordinary ring quotients of \(T\),
even when the last one has torsion. The other inertia and dyadic
matrices on this quotient are obtained by base change from the lower
level. This follows already over the flat old image by trace descent
and uniqueness up to change of basis at an absolutely irreducible
system. The cokernels are invariant under these basis changes.
Presenting the resulting module using \(1,U\) and interchanging
rows and signs gives (JL7).

\paragraph{Proof. Filter the saturated intersection}

In the full modular coefficient lattice retain just the part supported
on the new rational subspace. This intersection equals the image of
the external product of the \(I_q\)'s with the dyadic module after
the full cut. Indeed the proof for \(J\) in (JL5) applies with
\(\mathcal L_2\) in the dyadic slot, so the image is saturated and
has the required generic support. Project it into the optimal lattice
\(M_0=\mathcal L_2(E)\). Its image there is \((\prod I_q)M_0\).
It follows by the two matrix-unit summands that
\[
 \operatorname{length}_W K_{\rm mod}
   =2\operatorname{length}_W\big(M_0/(\prod I_q)M_0\big).
\]

Order the primes arbitrarily. After the primes in an initial segment
\(B\) have been used the lattice is \(M_B=(\prod_{r\in B}I_r)M_0\).
It is the cut of the external product using the canonical modules
\(I_r\) of the \emph{local} new rings in these slots and regular new
rings in the other slots. Indeed that product maps onto \(M_B\),
is \(W\)-free by full depth and is generically an isomorphism by
nonzero Steinberg inertia. In particular this description commutes
with the next quotient by \(I_q\). Here one tensors the
local ideal of entries in \(L_r\) over \(S_r\) via the marked local
representation, before taking its image in the global ring.
Changes of frame give
isomorphic modules by conjugating the pair of matrices and the
entry ideal. One can first adjoin formal entries for a strict
change of basis, conjugate over this flat power series extension
and then specialise the entries. A residual change of basis is
handled first with a fixed lift.

By (JL9) the quotient \(M_B/I_q M_B\) thus has the same presentation
as (JL7) with the analogous lower-level lattice using \(I_r\) at
\(r\in B\) and regular modules elsewhere, always with the dyadic
factor. It is a full lattice in the same generic rank-one
\(E^{-q}[1/2]\)-module as \(N^{-q}\). The determinant of the
displayed operator is independent of this lattice and nonzero by
the Weil bound. Thus its cokernel length equals the length in (JL7).
Adding the lengths proves (JL8). This determinant argument gives
equality of lengths, without identifying all Smith factors of the
successive quotients or splitting their extensions.

\subsection{Numerical certificate and polarisation}

\begin{proposition}[The packet at discriminant 2501]\label{th:jlpacket}
The ranks in the
opening table hold. The coefficient lattice on the Shimura side is
the localised degree-zero definite divisor lattice of discriminant
1077931 with the dot product. It is even unimodular of rank 288.
The Tate polarisation has 288 unit symplectic pairs. Each of the
four new sign spaces has order rank 72 and Tate rank 144. The
simultaneous sign congruence groups are
\(C_2^{144}\oplus C_4^{72}\) on the order and
\(C_2^{288}\oplus C_4^{144}\) on each of the three Tate lattices.
\end{proposition}

\subsubsection{The rank calculation}

Run from the extracted archive
with assertions enabled, Sage 10.9, GCC with M4RI, then Python
with NumPy.

\begin{verbatim}
sage -python replay/check_integral_jl.py
python3 replay/check_scalar_polarisation.py
\end{verbatim}

The rank checker \texttt{check\_\allowbreak{}integral\_\allowbreak{}jl.py}
works at \emph{definite discriminant 431 with two flags}. This computes
the full order and its new quotient. The proof of (JL1) changes the
lattice. It would be circular to call the quotient of the flag
calculation the Shimura lattice at 2501.

\begin{itemize}
\item In the algebra \((-1,-431)\) use the maximal order and right-ideal
  Hom lattices from the one-flag calculation \texttt{check\_\allowbreak{}raised\_\allowbreak{}brandt.py}.
  The norm-one test separates 37 ideal classes and their masses sum
  to \(430/12\) with units taken modulo sign. The two projective
  lines of sizes 42 and 62 modulo the simultaneous unit actions
  give 93312 classes. Good operators sum the norm shells modulo
  target units. At a flag prime follow its isogeny and take every
  line except the reverse. Functions use the transpose convention.
\item The binary elimination \texttt{integral\_\allowbreak{}jl.cpp}
  peels equations with one active column, then factors the remaining
  square matrix of size 21890 by PLUQ. Repeated inverse images of
  zero for \(T_3+1\) have dimensions
  \(192,340,420,480,512,536,552,552\). Each step checks independence
  and substitution. The Eisenstein line is excluded since \(3+1\)
  is even. The \(T_5+1\) cut leaves 488. All the remaining named
  shifts are nilpotent there. Good trace bits away from two are
  one exactly for irreducible reduction of \(X^3-X-8\).
\item Evaluating monomials through \(T_{43}\), including \(T_2,U_{41},U_{61}\),
  on two top generators gives 488 independent operators. To see
  why this suffices, the selected primary summand lifts by idempotents.
  Its full integral image has rank at most 488 by characteristic-zero
  multiplicity one with cyclic old translates. The computed operators
  therefore span that order modulo two and generate by Nakayama.
  Commuting nilpotent shifts generate a nilpotent ideal, so this is a
  single local block. The old translates from 431 identify the system.
\item The two operators \(U_{41}^2-1,U_{61}^2-1\) have ranks 112 and 104
  and joint image dimension 200. This is also the rational old
  dimension \(2\cdot56+2\cdot52-4\cdot4\) by the
  \hyperref[th:polarisation]{lower-level counts}.
  Thus the quotient has dimension 288. The checker also finds 288
  independent operators on its dual, with top 18 and socle two.
  These last dimensions refer to a \emph{coefficient} module.

\end{itemize}
For a check on the local types, take the evaluation vectors of the
independent monomials as columns. Multiplying the columns by every
shift and solving in this basis recovers the regular action. The
checker verifies the equalities on all rows, takes the common kernel
and iterates radical images. In full and simultaneous-new order the
two Hilbert functions are respectively
\[
 (1,11,48,106,126,82,45,38,22,7,2),\qquad
 (1,11,46,90,81,28,16,15).
\]
The common kernels have dimensions 3 and 27. In the new order the
product of the two sign differences has rank 72, agreeing with (JL6).

\subsubsection{The two pairings}

At 431 formula (JL3) and the transvection basis identify the coefficient
lattice on the Shimura side with the definite lattice in the even
step. The monodromy form is the diagonal weight
\(|\operatorname{Aut}|/2\) by Kohel. All weights are one since 61
splits in both \(\mathbb Q(i)\) and \(\mathbb Q(\sqrt{-3})\), precluding
either extra unit field in the definite algebra. The dot product
on degree-zero divisors is even. For unimodularity, all operators on
the final packet are self-adjoint for the principal polarisation.
The good operators are self-adjoint and the new marks are scalar
signs on their orthogonal constituents. The local summand therefore
inherits a perfect pairing. In coordinates \((P_a e,e)\) its
alternating form is the determinant form times a symmetric form on
\(N_Q\), by rational Galois equivariance and multiplicity one.
Evaluating on \(((\tau_a-1)v,w)\) gives the monodromy form with
the tame character normalised to one by SGA 7 IX, \S{}9.2, up to the
convention for sign. Since \(P_a\) takes the second copy isomorphically
onto the first, the symmetric form is perfect. This proves the
polarisation assertion and (JL6) gives the sign groups.

In contrast the map from the embedded modular dual to the optimal
quotient has local kernel of binary dimension \emph{192}, length \emph{622}
and exponent \emph{\(2^{16}\)}. Its nonunit elementary divisors, written
as exponent followed by multiplicity, are
\[
 1:60,\ 2:32,\ 3:56,\ 4:2,\ 5:4,\ 6:18,\ 7:4,\
 8:4,\ 9:4,\ 10:4,\ 13:2,\ 16:2 .
\]
This is the \hyperref[th:polarisation]{lower-level polarisation computation}
by \texttt{check\_\allowbreak{}scalar\_\allowbreak{}polarisation.py}.
In particular \(2^{16}\) is also the denominator in the \emph{full}
order of the simultaneous-new projector, by faithfulness above.
It is different from the exponent four for separating signs inside
the new order. Neither number specifies the degree of an arbitrary
choice of Jacquet--Langlands isogeny.

\subsubsection{Two more finite checks}

Run the component checker \texttt{check\_\allowbreak{}jl\_\allowbreak{}components.py}
with Sage from the extracted archive.

\begin{verbatim}
sage -python replay/check_jl_components.py
\end{verbatim}

For \(q=41,61\) let \(r\) be the other prime. The odd step identifies
\(N^{-q}\) with \(X_r(J_0(431r))\), computed on definite discriminant
\(r\) with one 431 flag. The respective flag sets for \(r=41,61\)
have 1440 and 2160 elements. The \(T_3+1,T_5+1\) primary cuts give
\(60,44\) and \(64,48\). These final ranks already equal the
independently known lower new ranks. The checker uses functions,
so it sees the dual lattice. Both measured tops and socles for the
tested shifts are four. Transposition preserves the Smith factors
in (JL7). The primary lifting and Smith routines \texttt{check\_\allowbreak{}scalar\_\allowbreak{}polarisation.py}
use 32 bits. All pivots are visible, with largest valuation 12.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lp{.57\linewidth}cc@{}}
\toprule
Prime & Nonunit Smith factors (exponent and multiplicity) & Dimension & Length\\
\midrule
41 & 1:16, 2:12, 4:8, 5:5, 6:2, 7:1, 8:1, 9:1, 11:1, 12:1 & 48 & 156\\
61 & 1:16, 2:10, 3:2, 4:10, 5:3, 6:3, 8:1, 10:1, 11:2 & 48 & 155\\
\bottomrule
\end{tabular}
\end{center}

Thus (JL8) gives \(2(156+155)=622\) from quaternionic calculations
at two smaller discriminants. The modular calculation above uses
degeneracies on modular symbols. It gives the same length and the
additional extension data visible in exponent 16.

The finite calculations give the ranks, the component presentations
and the modular kernel. The transfer argument also needs compatibility
at the remaining Iwahori places and saturation in (JL4). The
numerical agreement at length \(622\) does not establish either step.

\section{Minimal isogenies and their kernels}\label{sec:isogenies}

The polarisation inherited from the modular Jacobian has degree valuation
\(622\) on the \hyperref[par:packet]{packet at \(431\cdot41\cdot61\)}. The minimum in the same direction is
\emph{578}. Even the elementary divisors can change between two isogenies
of minimum valuation.

\subsection{The six directions}

Use the \hyperref[th:jltransfer]{integral transfer theorem}
and its notation for the binary system of \(X^3-X-8\). Write \(O\) for the
simultaneous-new optimal quotient of \(J_0(1077931)\) at 41 and 61,
\(D=O^\vee\) for its dual embedded in the modular Jacobian and \(H\)
for the Shimura Jacobian of discriminant 2501 and level 431. Use the
Steinberg normalisation of the two new marks. Throughout,
\(\mu(X,Y)\) minimises the \emph{contribution of this maximal ideal}
to \(v_2(\deg f)\) over rational Hecke-equivariant isogenies
\(f:X\to Y\). This is an integral lattice question. There need not be
a rational abelian subvariety cut out by this binary idempotent.

\begin{theorem}[Minimum local degree valuations on the 431 packet]\label{th:minima}
The directed minima, with source down the left, are
\[
\begin{array}{c|rrr}
 &O&D&H\\\hline
 O&0&544&302\\
 D&578&0&798\\
 H&798&302&0
\end{array}
\]
For each arrow the table gives the elementary divisors of the
local component of the kernel of \emph{one} minimiser. Entry \(a_i\) in the list, starting at \(i=1\), means
\(2a_i\) copies of \(\mathbb Z/2^i\) in the geometric kernel. The last
two columns count copies of the residual two-dimensional representation
in the Hecke top and the maximal-ideal torsion of that kernel.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
Map & Coefficient multiplicities \(a_i\) & Top & Torsion\\
\midrule
\(O\to H\) & 10, 12, 8, 8, 5, 1, 3, 0, 1 & 6 & 10\\
\(H\to D\) & 10, 12, 8, 8, 5, 1, 3, 0, 1 & 10 & 6\\
\(O\to D\) & 30, 4, 42, 2, 10, 6, 2 & 16 & 16\\
\(H\to O\) & 14, 38, 24, 27, 12, 2, 3, 2, 1, 0, 1 & 2 & 8\\
\(D\to H\) & 14, 38, 24, 27, 12, 2, 3, 2, 1, 0, 1 & 8 & 2\\
\(D\to O\) & 22, 20, 28, 1, 2, 13, 1, 4, 0, 0, 0, 1 & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}

A second minimum \(O\to H\) has list \(10,12,8,9,3,2,3,0,1\).
The entries at \(i=4,5,6\) change by \(1,-2,1\), respectively.
The weighted sum \(\sum i a_i\) stays \(151\), giving
\(2\cdot151=302\) in each case. The elementary divisors distinguish
the two groups even after forgetting the action.
None of the six off-diagonal minima is a scalar similitude for the
natural polarisations.

Here is a finite presentation including extensions of Hecke and Galois
modules. Let \(E\) be the rank-288 new order and \(\rho\) its two-dimensional
marked Galois representation. For an arrow \(XY\) take the corresponding
matrices \(F,T_l^Y\) from the extracted archive.
On columns put
\[
 C_{XY}=(\mathbb Z/2^{17})^{288}/\operatorname{im} F,\qquad
 T_l[v]=[T_l^Yv],\qquad
 K_{XY}=\rho\otimes_E C_{XY}.                                      \tag{MI1}
\]
Thus a Galois matrix acts on two copies of the displayed finite quotient
by its four entries in \(E\). This also specifies the action without
a choice of frame. For example, at a good odd prime its trace acts by
the Hecke operator and its determinant by the cyclotomic character.
The listed operators generate \(E\). In (MI1) the representation is the
one from integral transfer, not an arbitrary extension of the residual
constituents. Dual arrows \(Y^\vee\to X^\vee\) can be taken to have
Cartier dual kernels.
\end{theorem}

\subsubsection{Reduction to one determinant}

We give the general argument first. Allow any even number \(s\) of
split scalar primes in place of 41 and 61, all transferred, with the
base hypotheses of integral transfer. Write \(W=W(k)\), \(f_0=[k:\mathbb F_2]\),
\(B=E[1/2]\) and \(n=\operatorname{rank}_W E\). All constituents in this
packet are new also at the fixed prime by inertia. Thus \(B\) is a product
of fields. The three covariant Tate lattices are \(\rho\otimes_E M_X\).
Each \(M_X\) becomes free of rank one over \(B\). Integral matrix units
from the residual basis of four Galois elements identify the full
Hecke and Galois map space with
\[
 \operatorname{Hom}_E(M_X,M_Y)=(M_Y:M_X)
       =\{a\in B:aM_X\subset M_Y\}=:L.
\]
We have chosen generic trivialisations here. The kernel on geometric
two-power torsion is the Tate cokernel, by applying the rational
inverse to the target lattice. Therefore the minimum is
\[
 \mu(X,Y)=2f_0\min_{a\in L\cap B^\times}\ell_W(M_Y/aM_X).             \tag{MI2}
\]
The factor two comes from the two matrix units. The finite calculation
below proves the numbers in the theorem. The following argument explains
why the minimum has the stated rational meaning.

\subsubsection{Rational realisation}

Fix a rational Hecke-equivariant isogeny between the two varieties
up to a denominator, using the \hyperref[th:jltransfer]{rational correspondence and the old translates}.

For the dual one can use the restriction of the modular polarisation
and its rational inverse. Away from the transferred primes, identify
adjoint actions using Fricke where necessary. On the chosen summand the
ratio of any requested local map to this reference is a scalar in
\(B^\times\). On every other two-adic summand prescribe the ratio one,
first choosing the reference integral. The global rational Hecke
algebra is dense in its scalar extension to \(\mathbb Q_2\), by
approximating coordinates in a rational basis. The simultaneous
approximant can be taken invertible, and its composite integral on
the full Tate lattice.

If two maps \(F,F'\) differ by a map into \(2^{a+1}M_Y\), where
\(2^a\) kills the cokernel of \(F\), then
\(F'=F(1+2U)\) with \(U\) integral. Their images coincide. Thus the
approximation preserves the entire local cokernel. It also preserves
the kernel subgroup on torsion, by writing \(F'=(1+2V)F\) instead.
To clear denominators of the rational morphism, write it as
\(g/(2^b m)\) with \(m\) odd. Integrality means \(g\) kills all
\(2^b\)-torsion. In characteristic zero this holds on the finite
group scheme, so \(g\) factors over \(\mathbb Q\) through
\([2^b]\) on the source. Multiplication by \(m\) now gives a genuine
isogeny without changing the two-primary kernel. Arbitrarily accurate
approximation and exact kernel realisation are what is needed here.
An arbitrary exact two-adic scalar need not itself be rational.

More generally, on the full varieties the global minimum is the sum
of the local minima taken \emph{in the completed rational Hecke-equivariant
Hom space}. This space decomposes by the Hecke idempotents. Simultaneous
approximation in a rational basis and the same division argument apply.
On the 431 summand the scalar argument above already exhausts the
integral Galois maps. No other maximal ideals have been included in
the numerical table. For example one can attain 578 on the indicated
packet while preserving the original polarisation kernel at every
other maximal ideal. The total degree valuation then drops by 44.

\subsubsection{Polarisation test}

The \hyperref[th:jlpacket]{polarisation calculation}
gives \(p_D=622\), the local valuation of the restricted polarisation
\(D\to O\). Use its inverse times an integer clearing it for the dual
polarisation on \(O\), and the principal one on \(H\). Thus
\(p_O\equiv-622\bmod576\), \(p_H=0\). The rank here is the \emph{Tate}
rank. A scalar similitude must satisfy
\[
  2\mu(X,Y)+p_Y-p_X\equiv0\pmod{576}.
\]
The left sides for \(OH,OD,HO,DO\) are respectively \(74,28,398,488\)
modulo 576. Duality gives the other two. This obstruction also holds
for rational scalar multipliers. It does not exclude Hecke-valued
pullbacks. For the actual adjoints, identify \(M_D=M_O^\vee\) with
the evaluation pairing and use the unimodular monodromy Gram matrix
\(G_H\) on \(M_H\). The dual matrices of \(OH\) and \(HO\) are
\(F^tG_H\) and \(G_H^{-1}F^t\) respectively, up to the common sign
convention on the alternating pairing. Pullback from \(H\) is given
by \(F^tG_HF\) on coefficients. These assertions follow by factoring
off the determinant pairing of \(\rho\).

\subsection{The degree for any number of scalar primes}

\begin{theorem}[Valuation formula and growth]\label{th:isoval}
Keep the hypotheses of (MI2). Let \(\widetilde E=\prod_i R_i\) be the
normalisation with ramification indices \(e_i\), residue degrees
\(f_i\) over \(W\) and uniformiser valuations \(v_i\). Put
\(d_i=\min_{a\in L}v_i(a_i)\), and let \(c_X\) be the valuation of
the determinant of a basis of \(M_X\) in a common rational basis.
Set
\[
 b=c_X-c_Y+\sum_i f_i d_i,\qquad
 g_t=\min_{a\in L/2^t L}\sum_i f_i
        \min\{v_i(a_i)-d_i,t e_i\}.
\]
Use any lift and take \(v_i(0)=\infty\). Then \(b\ge0\), and for
each integer \(t\ge1\)
\[
 b+g_t\ \le\ \frac{\mu(X,Y)}{2 f_0}\
       \le\ b+g_t+\min\{n,g_t/t\}.                                 \tag{MI3}
\]
In particular \(t=s\) gives a finite arithmetic asymptotic with
relative error at most \(1/s\) for \(s>0\). A strict upper error
below one gives the exact answer by integrality. The simpler
bounds \(b\le\mu/(2f_0)\le b+n\) need no enumeration.

For the 431 family let
\(t_O=2,\ t_H=2^{s+1},\ t_D=2\cdot3^s\). For all distinct objects,
\[
 \frac{\mu(X,Y)}{2}\ \ge\ 2^s
 \max\left\{t_Y-t_X,\ \left\lceil
            \frac{t_X-t_Y}{3+3s}\right\rceil\right\}.               \tag{MI4}
\]
Thus the degree valuation grows at least as fast as \(4^s/s\)
in both directions between \(O,H\), and \(6^s/s\) in all directions
involving \(D\). The denominators \(s\) can be removed in the
directions of increasing top. These bounds concern the valuation,
so the resulting bounds on the degree itself are doubly exponential.
They hold for every choice of the split primes. The arithmetic
quantity in (MI3) can depend on the primes. We have no matching upper
bound in terms of \(s\) alone.
\end{theorem}

\subsubsection{Proof of the valuation formula}

The determinant of multiplication by \(a\) on \(B\) is its norm,
so the length in (MI2) is \(c_X-c_Y+\sum f_i v_i(a_i)\).
The simultaneous sum of the separate minima need not be attainable
over the residue field. To see \(b\ge0\), write the integral matrix
of the map in variables for a \(W\)-basis of \(L\). Divide each
coordinate linear form in \(R_i\) by a uniformiser to power \(d_i\).
Its norm polynomial is primitive. Indeed over a sufficiently large
unramified extension of \(W\) the reductions of all conjugates of
this linear form can simultaneously be made nonzero by avoiding
finitely many proper hyperplanes. The determinant polynomial is a
unit times \(2^b\) times the product of those primitive polynomials,
and is integral. This proves the assertion.

Take a representative of a minimising residue class for \(g_t\)
and add \(2^t\) times a Haar random vector in \(L\). Only branches
at their cap can change the sum. In any one branch condition on
all coefficients except one with valuation \(d_i\). The probability
of at least \(j\) extra uniformiser powers is at most
\(|k|^{-\lceil j/e_i\rceil}\), by the one remaining scalar congruence
over \(W\). The expected excess on that branch is at most
\(f_i e_i/(|k|-1)\), including its weight. These bounds add without
independence. The sum of \(f_i e_i\) on the capped branches is
at most both \(n\) and \(g_t/t\). A generic lift avoids all zero
coordinates with probability one. This proves (MI3). Taking a random
element of all of \(L\) gives the simpler bound.

\subsubsection{Proof of the uniform lower bound}

By \hyperref[th:jltransfer]{sign freeness} both
coefficient lattices are free over \(W[C_2^s]\). A matrix over this
group ring has determinant valuation over \(W\) equal to the sum
of the determinant valuations at the \(2^s\) signs, by rational
diagonalisation. The sign specialisations are integral and keep
exactly the same tops since all signs coincide in the residue field.
On each sign let \(R\) denote the specialised order. Its maximal
ideal has at most \(1+3+3s\) generators. Indeed the all-old quotient~(\xref{I.2}{th:scalar})
 is generated
over the base by the marks, which are now fixed. Its image after
specialisation is a quotient of the base of embedding dimension
three modulo two. To lift back add the three entries of each
traceless inertia difference, and include 2.

For an inclusion of length \(l\) the target top exceeds the source
top by at most \(l\). In the other direction filter the cokernel
by simple factors. A submodule of colength one in a module with
\(t\) generators needs at most \(t-1+\dim_k\mathfrak m_R/\mathfrak m_R^2\)
generators, by adapting one generator to the residue quotient.
Hence the source top exceeds the target top by at most \((3+3s)l\).
Apply both inequalities at every sign. This proves (MI4). Infinitely
many choices for each even \(s\) are supplied by complete splitting
in the fixed residual field.

\subsubsection{A check using inertia}

For the forward directions the constant term in (MI3) also has a
description without normalising a Hom lattice. Let \(J=\prod I_q\)
be the product of the inertia entry ideals, viewed on the new order.
In the coordinates of the restricted polarisation \(M_D=JM_O\).
For \(O\to D\), the projection of the Hom lattice to \(R_i\) generates
exactly \(JR_i\). Multiplication by \(J\) supplies one inclusion
and extending the lattice containment to \(R_i\) gives the other.
Consequently
\[
 b_{OD}=\sum_i f_i v_i(J)-\sum_q\ell_W\Phi_q,\qquad
 b_{OD}=2 b_{OH}.
\]
Here the first formula uses the \hyperref[th:jlcomponent]{component length identity}.

For the second, the minimum valuation on each branch adds under
composition \(O\to H\to D\). To see equality, any two vectors of
\(C_q=\operatorname{coker}[P_q\ M_q]\) pair into \(I_q\) by the
symmetric matrix \(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)P_q\).
The pair kills the defining columns since \(P_q^2=P_q M_q=0\).
Its entries generate \(I_q\). Tensor these pairings over the primes.
Insertion of a tensor gives a map \(M_O\to M_H\), and pairing with
a tensor gives \(M_H\to JM_O\). The composites generate the
branch minimum ideal, proving additivity. The two summands have
equal \(b\) by duality, since the determinant polynomials are
identified by transposition and invertible basis changes. Numerically
\(b_{OD}=264\) and the component sum is 311, so the weighted inertia
sum is 575. The actual forward minima have \(544<302+302\).
A factorisation through \(H\) costs extra even though the separate
branch bounds add.

\subsection{Proof of the numerical minima}\label{sec:isocert}

\subsubsection{Two integral inputs}

We compute the two coefficient lattices independently at the level
of definite divisors. Their identification with Tate modules uses
\hyperref[th:jltransfer]{the character quotient at 431}.
For \(O\) take functions on the 93312 classes with two flags in
definite discriminant 431. Functions give the transpose of the
divisor action. Duality and Fricke identify this with the full
coefficient lattice before taking the quotient. More explicitly,
the dual of the degree-zero group is functions modulo constants,
constants disappear upon localisation, and the full polarisation
identifies the adjoint action with the original after Fricke.
Use the quotient by the \emph{images} of both \(U_q^2-1\).
The \hyperref[th:jlpacket]{rank calculation}
gives the saturated joint image rank 200 in the rank-488 block.
Take transposes for \(D\).

For \(H\) use the definite algebra of discriminant \(d=1077931\)
and maximal level. Write \(i^2=-11,\ j^2=-d,\ ij=-ji\).
The symbol is ramified at all three odd divisors of \(d\) since
their residues modulo 11 are \(8,6,2\), all nonsquares. At 2 the
odd unit symbol is split, and reciprocity gives splitting at 11.
In the basis
\[
 1,\quad R=(1+i)/2,\quad j,\quad U=(11+5i+11j+ij)/22
\]
direct multiplication gives an order with trace Gram determinant
of absolute value \(d^2\), hence maximal. The mass
\(40\cdot60\cdot430/12=86000\) counts classes since all weights are
one, as in \hyperref[th:jlpacket]{the two pairings}.
We find that many distinct classes by closing under 3-neighbours.
Thus completeness does not require an assumed mixing time.

Here are details of the class test in the
definite enumerator \texttt{jl\_\allowbreak{}definite.cpp}.
Store the Gram matrix of twice the norm divided by the ideal norm,
and right actions of \(R,j\). Floating point operations only choose
unimodular changes of basis. For every shortest vector \(x\) of an
ideal \(I\) form the integral right ideal
\(\bar x I/\operatorname{nrd}(I)\). Left scaling of \(I,x\)
cancels, and equality of any such ideals implies equivalence.
The least row Hermite form therefore determines the class. The
coordinate search is exhaustive by
\(x_i^2\le G_{00}(G^{-1})_{ii}\) and \(\det G=d^2\).
Inner products of \(x,xi,xj,xij\) with the basis recover the
four coordinates by orthogonality.

At an unramified prime \(l\) the module \(I/lI\) is the regular
matrix module. Find a rank-two right multiplication image, a plane
of matrices with a common row space of dimension one. Each line in
this plane generates a distinct minimal right ideal, since its column
space determines that ideal. Use \(1,R,j,Rj\) as algebra basis
except at 11 where \(1,R,U,RU\) works. At the two discriminant
primes take the image of right multiplication by \(j\), the radical,
giving the unique neighbour. This is the ramified uniformiser
operator with the Steinberg root convention. For a lifted basis
change \(A\) divide the transformed Gram matrix by \(l\) and
conjugate the two action matrices. The resulting matrices use the
same function convention as on the modular side. On this set the
dot product identifies functions and divisors.

On functions the successive binary nullities of \(T_3+1\) are
\[
 192,340,420,480,512,536,552,552\qquad\text{and}\qquad
 96,192,236,272,280,288,288.
\]
The second summand already has the required rank by rational
transfer. For the first take the \(T_5+1\) primary part as well.
The complementary image is obtained by powering \(T_5-1\) to
\(2^{15}\), enough to kill its nilpotent part modulo \(2^{30}\)
since \(552\cdot30<2^{15}\).
The lifting code \texttt{jl\_\allowbreak{}lift.cpp}
solves \(AX=XH_0\) for \(A=T_3+1\) with fixed pivot rows of \(X\).
The linearisation on each successive bit is triangular in columns
after adapting to the binary kernel filtration. The induced \(A\)
is invertible on the complement, so the solution is unique.
The checker verifies the final restrictions on \emph{every row} at
30 bits for the primes
\[
 3,5,2,7,41,61,13,17,23,11,19,29,31,37,43.
\]
The independent monomials evaluated on the two generators of
\(M_O\) give a \(W\)-basis of \(E\) by the unit minor and rank
288. Thus linear combinations and their multiplication are
available without computing the large coefficient fields.

\subsubsection{Computing all maps}

For a coefficient lattice \(M\) put \(B_M(v)=(a_j v)_j\) in
columns for that monomial basis. Use a vector \(v\) cyclic over
the fraction field. The binary Smith algorithm verifies the
following values for the fixed test vectors of the checker.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
\(M\) & \(v_2\det B_M(v)\) & largest Smith exponent \(k_M\)\\
\midrule
\(O\) & 75 & 6\\
\(H\) & 219 & 8\\
\(D\) & 380 & 13\\
\bottomrule
\end{tabular}
\end{center}

In the direction \(M\to N\), a map is determined by \(w=Fv\)
and satisfies \(FB_M(v)=B_N(w)\). Let \(P=2^{k_M} B_M(v)^{-1}\).
For each top generator \(m_i\), use \(Pm_i\) as coefficients in
the monomial basis, acting on \(N\) by a matrix \(Z_i\).
The map is integral exactly when
\[
              Z_i w\equiv0\pmod{2^{k_M}} \quad\text{for all }i.
\]
Indeed the generic map is automatically \(E\)-linear and these
vectors generate the source by Nakayama. The routine \emph{colon}
solves this full system one binary layer at a time, returning a
basis \(K\) of the allowed values of \(w\). At each step lift a
basis of the binary kernel and double the complementary columns.
This is the whole inverse image. Write \(w=Ky\). The Smith
inverse is checked by \(PB_M(v)=2^{k_M}I\bmod 2^{30}\), hence
is known to at least \(30-k_M\) bits, enough for the entire
congruence system. For the proposed minimisers the direct test
\(FB_M(v)=B_N(Ky)\bmod 2^{30}\) gives the actual map to at
least 17 bits. All nontrivial exponents are at most 12.
The output target and map at 17 bits therefore suffice for (MI1).

\subsubsection{Excluding smaller determinants}

In (MI2) choose the above vectors to trivialise source and target.
If \(c_M=v_2\det B_M(v)\) and similarly for \(N\), the length is
\[
 c_N-c_M+\sum f_i v_i\big((B_N(v_N)^{-1}Ky)_i\big).                 \tag{MI5}
\]
To evaluate the minima in (MI5) we compute the normalisation by
the radical idealiser chain. For context see \href{https://arxiv.org/pdf/math/0310191}{Nebe, \S{}2}.
No symmetry hypothesis on the order is needed here. If \(S\)
is the current order with radical \(J_S\), replace it by
\((J_S:J_S)\). This lies in \(\tfrac12 J_S\) since \(2\in J_S\).
If \(S\) is not normal, take the least \(a>0\) such that
\(J_S^a\widetilde E\subset S\). It exists since a power of \(J_S\)
lies in \(2S\). The inclusion is then into \(J_S\) by contraction
of the radical under an integral extension. So
\(J_S^{a-1}\widetilde E\) supplies a new multiplier. This proves
the stopping test.

Modulo two the radical is the kernel of a sufficiently high Frobenius
power. In coordinates adapted to this kernel, a candidate \(b/2\)
with \(b\in J_S\) must send the radical basis into \(J_S\).
Test the products of \(b\) with that basis modulo two in the
radical coordinates and modulo four in the complementary ones.
The doubled complementary generators of \(J_S\) impose no
further condition. The successive index logarithms are
\[
 27,108,198,244,255,23,30,22,10,11,14.
\]
Each step loses at most two bits of the multiplication table, leaving
eight. The coordinate map from \(E\) into the normalisation uses
only integral operations. The Frobenius-fixed subspace modulo two
splits the algebra into 60 factors. Lift its primitive idempotents
by three applications of \(x\mapsto3x^2-2x^3\). On each factor the
successive radical powers modulo two give \(e_i\) layers of
dimension \(f_i\). A radical element of multiplication rank
\((e_i-1)f_i\) is a uniformiser when \(e_i>1\).
Choose coordinates adapted to its successive images. After each
\(e_i\) digits one divides by two, so no high-precision approximation
to a uniformiser is required. After clearing and cancelling common
powers of two in \(B_N(v_N)^{-1}K\) the code verifies that at least
eight bits are available and that each digit requested lies within
them.

On each branch take the first nonzero residue map on \emph{all}
columns of \(y\). Each branch which vanishes for a particular
\(y\) costs at least its residue degree above the separate minima.
Enumerate just the joint binary image of these first maps. If a
profile could still improve on the witness, write its exact inverse
image as \(y_0+J'\mathbb Z_2^{288}\) by lifting the binary kernel
and doubling complementary columns. The next digits on the
vanishing branches are now affine binary maps in the free
parameters. Enumerate their joint image too. The table gives
the entire lower-bound calculation in coefficient lengths.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\noindent
The columns record the separate minimum \(b\), the first rank,
the least first excess, the number of profiles still below the witness,
their next ranks and the least further excess.\par\medskip
\begin{tabular}{@{}lccccccc@{}}
\toprule
Map & \(b\) & Rank & Excess & Profiles & Next ranks & Extra & Witness\\
\midrule
\(OH\) & 132 & 4 & 18 & 1 & 11 & 1 & 151\\
\(OD\) & 264 & 9 & 6 & 2 & 1, 2 & 2 & 272\\
\(HO\) & 396 & 16 & 2 & 4 & 0, 0, 0, 0 & 2 & 399\\
\(DO\) & 288 & 8 & 1 & 0 & --- & --- & 289\\
\bottomrule
\end{tabular}
\end{center}

In the third row the four cheapest profiles all cost at least
\(396+2+2=400\). The optimum instead uses a first excess of
three. Duality supplies the other arrows. To obtain the last two
columns of the kernel table, take the target modulo the image and
all shifted operators, and intersect the binary kernel of the map
with the common kernel of the source shifts. For the second
calculation use \(C_{XY}[2]\simeq\ker(F\bmod 2)\).
This completes the proof.

\subsection{Replay}

From the extracted archive run

\begin{verbatim}
python3 replay/check_jl_minima.py
\end{verbatim}

An optional empty directory argument retains the matrices. For
example, OH.npz contains the column map, the operator indices, the
target operators in that order and the full coefficient Smith list
including units. OH2.npz is the alternative adding coordinate 244
to the first witness. The sparse supports are in the checker.
The preparation step \texttt{jl\_\allowbreak{}prepare.py}
reuses the flag construction \texttt{check\_\allowbreak{}integral\_\allowbreak{}jl.py}
and binary elimination \texttt{integral\_\allowbreak{}jl.cpp}.
The matrix product \texttt{jl\_\allowbreak{}mul.cpp} uses
unsigned arithmetic modulo \(2^{32}\). The main checker \texttt{check\_\allowbreak{}jl\_\allowbreak{}minima.py}
does the precision checks, normalisation, simultaneous minimum test
and kernel computation. Internal replay used little-endian Linux,
Sage 10.9, GCC 13.3 with M4RI and OpenMP, Python 3 and NumPy 1.26.4.
It does not independently verify integral transfer or compute the
other residual packets.

\supplements

\setcounter{section}{3}
\section{The connected lattice and the Manin index}\label{sup:manin}\label{group:p4}
Use the full local order \(T\) of Section~\ref{ch:20} at odd level
with trivial character, residue field \(k\) of characteristic two
and ordinary localised \(2\)-divisible group. Let \(V\) be its
covariant Tate lattice and \(C\) the Tate lattice of its multiplicative
connected part. The quotient is \'etale. Write \(L^0=L[1/2]\).
For any idempotent \(X\in T^0\) put
\[
 O_X=XT,\quad S_X=XV\cap XC^0,\quad
 c_X(L)=\ell_{\Z_2}\big(XL/(L\cap XL^0)\big),\quad
 i(X)=\tfrac12 c_X(V)-c_X(T).
\]
For a newform orbit projector \(e\), \(i(e)=i_T(g)\) by the
\hyperref[par:maninprojection]{lattice comparison in Section~\ref{ch:20}}.

\begin{theorem}[The connected lattice formula]\label{th:maninconnected}
The lattice \(C\) is free of rank one over \(T\). Choose a generator \(v\) of \(C\). Then
\[
 i(X)=\ell_{\Z_2}(S_X/XC)
     =\dim_{\F_2}\ker\bigl(O_X/2O_X\longrightarrow XV/2XV,\
                                      t\longmapsto tv\bigr).
\]
In fact \(2S_X\subset XC\). If \(X=e\), the local differential
index group itself is killed by two.
\end{theorem}

Now assume absolute residual irreducibility. Use the integral
matrix representation \(\rho:G_\Q\to{\rm GL}_2(T)\) of Theorem C
and put \(2M=\dim_k(V/2V)[\m_T]\). For \(X\ne0\) supported on newforms
write \(O=O_X,\ K=O[1/2]\). Choose dyadic inertia \(\tau\) of
cyclotomic value \(-1\). Take a generator \(w=(w_1,w_2)^t\)
of the image of \(X(\rho(\tau)-I)\) over the product of fields \(K\).
Put \(J=Ow_1+Ow_2\) and \((J:J)=\{z\in K:zJ\subseteq J\}\).
Rescaling \(w\) or changing the integral basis preserves this ring.

\begin{theorem}[The dyadic multiplier ring]\label{th:maninmult}
One has
\[
 2(J:J)\subset O,\qquad
 i(X)\ge\ell_{\Z_2}((J:J)/O).
\]
If \(M\le2\), equality holds. In this case the same number
is the binary dimension of the annihilator of \(XV/2XV\) in
\(O/2O\).
\end{theorem}

\begin{corollary}[Endomorphisms of the optimal quotient]\label{cor:maninend}
Let \(X=e\) come from one rational newform orbit. Write
\(\mathcal E\) for the corresponding completion of
\(\operatorname{End}_{\Q}(A_g)\) over the coefficient order \(O_g\),
so \(O=eT\) is the corresponding completion of \(O_g\).
Then
\[
 2\mathcal E\subset O,\qquad
 \ell_{\Z_2}(\mathcal E/O)\le i_T(g).
\]
For \(M\le2\) one has
\[
             \mathcal E=(J:J),\qquad
             i_T(g)=\ell_{\Z_2}(\mathcal E/O).
\]
\end{corollary}

\paragraph{Several rational lines.}
For \(k=\F_2\) take the principal projection of
Section~\ref{ch:20}, \(B=PT,\ D=PV\), with \(X=P-e=\sum_{i=1}^n e_i\)
a sum of \(n\ge1\) distinct \(\Q_2\)-lines with the same absolutely
irreducible residual representation. Let \(R=\Z_2^n,\ F=XT\),
\(d=\ell_{\Z_2}(R/F)\) and let \(\tau_i\) be the least power
of two times \(e_i\) belonging to \(B\).

\begin{proposition}[The cost of joint projection]\label{prop:maninlines}
One has \(i_T(g)\le n-1\). Equality \(i_T(g)=d\) holds exactly
when \(D\to\bigoplus_i e_iD\) is onto, which requires \(n\le M\).
In that case \(2R\subset F\) and \(d=n-1\).

If the \(\tau_i\) are independent modulo \(2B\), then
\[
 i_T(g)=d-\ell_{\Z_2}\left(\bigoplus_i e_iD\,/\,XD\right).
\]
For \(M=2\) under this independence hypothesis there are at most
three lines. Two give \(d=i_T(g)=1\). Three give \(d=2\) or
\(3\) and \(i_T(g)=d-2\).
\end{proposition}

\begin{corollary}[Quadratic coefficient orders]\label{cor:maninbase}
In Theorem~\ref{th:maninmult} let \(R_0\subset O_X\) be a
finite flat local \(\Z_2\)-order. Suppose \(K\) has an order
\(S=R_0\oplus R_0\theta\) containing \(O_X\), and the connected
line has a generator \(w=(1,a+b\theta)^t\), with \(a,b\in R_0\),
in an integral basis. Write \(O_X=R_0+I\theta\), where \(I\)
is an ideal of finite colength in \(R_0\). Then
\[
  2b\in I,\qquad
  i(X)\ge\ell_{\Z_2}\big((I+bR_0)/I\big),
\]
with equality for \(M\le2\). In particular if \(I=2R_0\)
and \(b\) is a unit the lower bound is
\(\operatorname{rank}_{\Z_2} R_0\).
\end{corollary}

The next construction is local. It does not realise a modular quotient.

\begin{lemma}[Local data with growing multiplier quotient]\label{lem:maninmodel}
For \(h=2^{s-2}\), \(s\ge3\), there is a totally real field
of degree \(2h\) with one place above two, and an order there
with binary residue field, admitting the following local data.
The representation at two is ordinary with cyclotomic determinant,
trivial residual action and finite flat reductions. Its multiplier
quotient has binary dimension \(h\). The weight-two coefficient
at two and two unramified traces at \(3,5\) generate the order.
All three coefficients satisfy the weight-two archimedean bounds.
\end{lemma}

\subsection*{Proofs}

\subsection{Recognising the multiplicative part on four-torsion}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:maninfour}
\begin{proof}[\textbf{Theorem~\ref{th:maninfour}\quad Four-torsion criterion for the Manin index}]
We prove the local formula for any exact sequence of abelian
varieties \(0\to B\to J\xrightarrow{\pi} A\to0\) over \(\Q_2\)
with \(J\) semistable. Only the last step uses modularity.
Raynaud already gives the smoothness test in terms of the
multiplicative subgroups of the N\'eron models
\cite[Appendix A, Corollary A.1(4)--(5)]{II-AUManin}.
We explain why the finite Galois modules in the statement recover
these subgroups on two-torsion, and why the test counts the entire loss.

\emph{The local calculation.}
All three varieties are semistable. For each \(Y\) write
\(G_Y^c\) and \(G_Y^\mu\) for the connected and multiplicative
\(2\)-divisible groups of its N\'eron model, formed from the
finite parts as in \cite[pp.~280--282]{II-AUManin}. They sit in
\(Y[2^\infty]\) on the generic fibre. We claim, on geometric points,
\[
                     D(Y)=G_Y^\mu[2](\overline\Q_2).
\]
Indeed the multiplicative group splits over the strict henselisation
at each finite stage by Cartier duality. Its two-torsion points
have halves in \(G_Y^\mu[4]\) on which inertia acts by \(\chi_4\).

Conversely, suppose \(P\) is such a signed point in \(Y[4]\).
The quotient of \(Y[2^\infty]\) by the generic fibre of \(G_Y^c\)
is unramified by \cite[Appendix A, Lemma A.1]{II-AUManin}.
An inertia element acting by inversion on \(\mu_4\) exists since
\(\Q_2(i)/\Q_2\) is totally ramified. Its action on the image
of \(P\) gives \(2P\in G_Y^c[2]\). Inertia fixes \(2P\),
so this point is defined over a finite unramified extension.
Over that extension it defines a generic morphism
\(\mu_2\to G_Y^c[2]\) by sending \(-1\) to \(2P\).
Both models are connected. At absolute ramification \(1=2-1\)
full faithfulness on connected finite flat groups
\cite[p.~280]{II-AUManin} extends the morphism. It factors through
the maximal multiplicative subgroup, proving the claim.
Merely requiring inertia to fix the original two-torsion point
would miss the step putting it in the connected group.

\emph{Counting the loss.}
Work over the completed maximal unramified extension, with integers
\(R\). Put \(m_Y=\operatorname{ht}G_Y^\mu\). The maps on the
split multiplicative groups are matrices over \(\Z_2\).
By \cite[Appendix A, Lemmas A.2--A.3 and (10)--(11)]{II-AUManin},
the biconnected Lie sequence is exact and the cokernel on Lie
algebras of the N\'eron models is the cokernel on the multiplicative
parts. Indeed the connected parts have the full Lie algebras and
the quotient by each multiplicative part is biconnected.
The snake lemma gives the identification. This cokernel is
killed by two by Raynaud's Theorem A.1 there. Hence its length
equals the dimension of the cokernel modulo two. The same matrix
acts on the generic multiplicative Tate lattices, since raising
to a \(2\)-adic power acts by that scalar on both. Reduction
modulo two gives exactly \(D(J)\to D(A)\), so
\[
 \ell_{\Z_2}\operatorname{coker}(\operatorname{Lie}\mathcal J
           \to\operatorname{Lie}\mathcal A)
       =m_A-\dim_{\F_2}\pi D(J).
\]
Here \(\mathcal J,\mathcal A\) denote the N\'eron models before
base change. Unramified base change preserves length.
Since \(J\) is isogenous to \(B\times A\), functoriality and
an inverse up to multiplication give \(m_J=m_B+m_A\).
Rank-nullity now gives the second expression.

\emph{A smaller input on the middle variety.}
Use the dual sequence \(0\to Y=A^\vee\to J^\vee\to B^\vee\to0\).
Its Lie cokernel has the same length by
\cite[Corollary 3.12]{II-CesManin}. For any \(Z\) in this sequence
the connecting homomorphism
\[
 \beta_Z: Z[2]^{I_2}\longrightarrow H^1(I_2,Z[2]),\qquad
 b\longmapsto[\,\sigma\mapsto\sigma\widetilde b
                          -\chi_4(\sigma)\widetilde b\,],
 \quad 2\widetilde b=b,
\]
is the Bockstein for \(Z[4](-1)\), since the mod-two twist is
trivial and \(\chi_4^{-1}=\chi_4\). In the twisted sequence the
cocycle is initially \(\chi_4(\sigma)^{-1}\sigma\widetilde b-\widetilde b\).
Multiplication by \(\chi_4(\sigma)\) fixes this two-torsion value,
giving the displayed formula. Changing the half adds a coboundary,
and \(\ker\beta_Z=D(Z)\). The kernel expression
already proved for the dual sequence is therefore the dimension of
\[
 \operatorname{im}\beta_Y\ \cap\
 \ker\bigl(H^1(I_2,Y[2])\to H^1(I_2,J^\vee[2])\bigr).
\]
Indeed a class \(\beta_Y(b)\) dies precisely when the image of
\(b\) lies in \(D(J^\vee)\), by naturality. The second space
in the intersection is itself the image of the connecting map
from \(B^\vee[2]^{I_2}\), since the dual sequence is exact on
geometric two-torsion. In particular any inertia-equivariant
retraction on two-torsion forces the Lie cokernel to vanish.

\emph{The modular step.}
The Jacobian is semistable at two when \(4\nmid M\)
\cite[\S2.1]{II-CesManin}, and optimality makes \(B\) connected.
For \(2\nmid M\), \cite[Lemma 5.4]{II-CesManin} identifies the full
lattice of integral Fourier expansions with the N\'eron lattice.
For \(2\parallel M\) we use its second assertion, on the newform
orbit alone. In both cases the orbit lattice is the saturation
of the pulled-back differentials. Transposing the Lie map in Smith bases
therefore gives \(v_2 I(g)\). At squarefree level every odd part
vanishes by \cite[Theorem 5.19]{II-CesManin}.
All statements concern the full newform orbit. No multiplicity or
residual irreducibility condition enters.
\end{proof}

\paragraph{One binary calculation.}
Take generators \(\Sigma\) of the joint finite inertia image
on \(Y[4],J^\vee[2],\mu_4\). Set \(U=Y[2]\subset V=J^\vee[2]\).
For a basis of \(U^{I_2}\) choose arbitrary halves in \(Y[4]\).
Let \(W\subset\prod_{\sigma\in\Sigma} U\) be the span of the resulting columns
of cocycle values, and for \(L=U,V\) put
\(R_L=\{((\sigma-1)x)_{\sigma\in\Sigma}:x\in L\}\).
Then the answer is
\[
             \dim_{\F_2}\big((W+R_U)\cap R_V\big)-\dim_{\F_2} R_U .
\]
Equality to a coboundary on generators suffices on the entire
group, since these cocycles factor through the chosen image.
Adding elements of \(R_U\) to the columns changes nothing.
Thus we need the actual inclusion \(U\subset V\), but never a
four-division field of the whole Jacobian.

For the binary block at \(431\) we can instead use the kernel
in the original sequence. We identify a point explicitly
\hyperref[par:half431]{below}.

\paragraph{Why go to four?}
Even the isomorphism class of the exact sequence on geometric
two-torsion with Galois action does not suffice in the local theorem.
Take the Tate curve \(E/\Q_2\) of period \(16\).
In the basis given by \(i,2\) on \(E[4]\) the action is
\(\operatorname{diag}(\chi_4,1)\) by \cite[Theorem 1]{II-TateManin}.
On \(E[2]\) use the doubled basis \(e_1,e_2\). Write
\(\eta=(\chi_4-1)/2\bmod2\), nonzero on inertia.
Then \(\operatorname{im}\beta_E=\langle\eta e_2\rangle\).

For \(\phi=1+E_{12}\) or \(1+E_{21}\), using matrix units, set
\(L_\phi=(E\times E)/\{(\phi t,t):t\in E[2]\}\).
This is semistable by isogeny. Use as the dual sequence
\[
  0\longrightarrow E\xrightarrow{x\mapsto[x,0]}L_\phi
           \xrightarrow{[x,y]\mapsto2y}E\longrightarrow0 .
\]
On two-torsion lift \(b\in E[2]\) by \([x,y]\) with
\(2x=\phi b,\ 2y=b\), first for basis vectors. Their classes
have order two, so extend the resulting section linearly.
For \(P=\operatorname{diag}(1,0)\), the Galois difference is
represented by \((\eta P\phi b,\eta P b)\). Subtracting the graph
gives the connecting class \(\eta(P\phi+\phi P)b\).
Thus in this section the two off-diagonal blocks are \(\eta E_{12}\) and
\(\eta E_{21}\), conjugate by swapping the basis on both ends.
The images of the connecting maps meet \(\langle\eta e_2\rangle\) in dimensions zero
and one. These are the Lie losses for the dualised sequences.
The swap does not preserve the line selected by four-torsion.
This example concerns semistable varieties over \(\Q_2\) alone.

\subsection{Saturation of the connected part}

Return to the notation at the start of this supplement.
Assume the localised \(2\)-divisible group is ordinary, with
multiplicative connected part and \'etale quotient. This is
the ordinary filtration used in Section~\xref{I.1}{sec:local}
\cite[Theorem 2.1(a), Situation 1.1(II)]{II-Wmult}. At level
\(\Gamma_0\) one can also see ordinarity from the ordinary
\(\Gamma_1\) part by pullback up to isogeny. Indeed
pushforward after pullback is multiplication by the degree,
diamonds act trivially on the image and the good operators
including \(T_2\) commute with pullback. This argument applies under the absolute irreducibility
hypothesis of that theorem.

Use the Fricke-modified Weil pairing as in
\hyperref[par:maninprojection]{the projection argument of Section~\ref{ch:20}}.
This identifies \(V\) with the cohomology lattice there up to
twist, with self-adjoint Hecke action. For the projector
\(e\) of a single rational newform orbit, \(i(e)=i_T(g)\)
by \cite[(5.7.1) and Proposition 5.8]{II-CesManin}.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:maninconnected}
\begin{proof}[\textbf{\ref{th:maninconnected}\quad The connected lattice formula}]
By the ordinary lattice lemma in Section~\xref{I.1}{sec:local},
\(C\) is free of rank one over \(T\) and \(V/C=C^\vee(1)\).

Suppress the Tate twist. In the space \(XV^0\), the lattice
dual to \(XV\) is \(V\cap XV^0\). The map to \(X((C^0)^\vee)\)
induced by pairing has image \(X(C^\vee)\) on \(XV\).
On its dual lattice the image is \(S_X^\vee\), since a
functional on the saturated sublattice \(S_X\subset XV\)
extends to \(XV\). The respective kernels are \(S_X\)
and \(C\cap XC^0\). As \(X(C^\vee)\) is itself dual to
\(C\cap XC^0\), the two indices in this comparison agree.
Consequently
\[
 c_X(V)=2\ell_{\Z_2}\bigl(S_X/(C\cap XC^0)\bigr).
\]
Subtract \(2c_X(C)=2c_X(T)\). Now \(\tau-1\) for the chosen
inertia element carries \(V\) into \(C\) and acts on \(C\)
by \(-2\). Applying it to \(S_X\) proves the inclusion.
Explicitly, write \(2s=tv\) with \(t\in O_X\). Sending \(s\)
to \(t\bmod 2O_X\) identifies \(S_X/XC\) with the displayed
kernel. Indeed \(tv\in 2XV\) is precisely the condition that
\(tv/2\) belong to \(S_X\).

For the last assertion the optimal map is onto on Tate modules
by connectedness of its kernel. Thus its target lattice on this
summand identifies with \(eV\). The target has good reduction
and its ordinary summand has connected lattice \(S_e\), by
saturation and the rational inertia action. Trivialising both
multiplicative groups as above identifies the Lie map after
unramified base change with the map \(C\to S_e\). Faithful
flatness and transposition in Smith bases give the assertion
for differentials.
\end{proof}

By symmetry \(i(X)=i(1-X)\). More generally if \(P\) is the
principal projection of Section~\ref{ch:20} and \(eP=e\),
then \(i(e)=i(P-e)\). Indeed the determinant corrections cancel
for both idempotents and the two indices on \(PT,PV\) are
symmetric. This allows either side of a sign space to be used.

\paragraph{A point with a half in the Jacobian.}\label{par:half431}
Take the optimal quotient of \(J=J_0(431)\) for the degree-\(24\)
orbit, with kernel \(B\). Work on the ordinary binary block throughout.
Write \(\pi_j:J\to E_j\) for the two optimal elliptic quotients
and \(\iota_j\) for their dual inclusions under the principal
polarisations. We use the labels \(P_i^{(j)}\) of
Section~\ref{sec:connected}. They transfer to the optimal curves
by odd-degree isogenies. Indeed a rational isogeny of even degree
must kill the whole irreducible two-torsion, so we may divide it
by multiplication by two until its degree is odd.

We claim that the missing dimension is represented by
\[
             b=\iota_0 P_3^{(0)}+\iota_1 P_3^{(1)} .
\]
Here is a test that uses neither a congruence number nor a modular
degree. Put \(L=D(J)=C/2C\). In the eight-dimensional block
\(J[2]\), \(L\) is its own orthogonal complement for the Weil
pairing. Indeed the connected lattice above is saturated and
isotropic of rank four. The usual pairing suffices at this prime
level. The good operators
are self-adjoint and \(U_{431}=-W_{431}\) is self-adjoint too.

Both maps \(\pi_j:L\to D(E_j)\) are onto. This follows from
the local calculation in the four-torsion criterion and the
surjectivity on Lie algebras for elliptic optimal quotients
\cite[Lemma 2.10 and proof of Theorem 2.11]{II-CesManin}.
Each target is a line over the common residue field \(\F_2\).
Since \(L\) is free of rank one over \(T/2T\), both kernels
are \(\mathfrak m_T L\). Write the Weil pairings additively.
For \(P\in E_j[2]\) and \(x\in L\), duality gives
\[
             \langle\iota_j P,x\rangle_J
                        =\langle P,\pi_j x\rangle_{E_j}.
\]
As a functional of \(x\), this vanishes precisely for \(P\in D(E_j)\).
For \(P=P_3^{(j)}\) it is the unique nonzero binary functional
on \(L/\mathfrak m_T L\). The two functionals cancel, so
\(b\in L^\perp=L\).

Both elliptic images lie in \(B\) since their newforms
belong to other orbits. Their two-torsion images meet trivially.
Otherwise irreducibility would identify them. The
unique Galois identification preserves the root labels, whereas
intersection with \(L\) selects \(P_1^{(0)}\) on one and
\(P_2^{(1)}\) on the other. The two images therefore exhaust
\(B[2]\), of dimension four on this block. Addition from the
elliptic factors is then an isomorphism on the corresponding
Tate lattices by reduction modulo two. Hence \(D(B)\) is the
sum of the two elliptic lines. The pairing calculation gives
\[
             B[2]\cap D(J)=D(B)\oplus\F_2 b .
\]
Thus \(b\) has a cyclotomic half in \(J\) and none in \(B\).
The map from \(D(J)\) to the two-dimensional \(D(A_g)\)
has rank one.

\paragraph{A restriction on the dyadic coefficient.}
For \(X\) supported on newforms there is a second annihilator.
Write \(T_2\) for its image in \(O_X\). Then
\[
           i(X)\le\dim_{\F_2} O_X/(2,T_2^2-1).
\]
Work first on the full block. Let \(\alpha\in T^\times\)
be the unit root of \(Z^2-T_2Z+2\), and take a Frobenius
lift \(F\) at two with cyclotomic character one. On \(V/C\)
it acts by \(\alpha\) and on \(C\) by \(\alpha^{-1}\), by the
ordinary filtration and determinant as in Section~\xref{I.1}{sec:local}.
These identities hold rationally on every constituent including
all old translates, hence on the lattices. Thus
\((F-\alpha)V\subset C\). Projection gives
\((F-\alpha)XV\subset XC\), and
\((\alpha^{-1}-\alpha)S_X\subset XC\). Since \(\alpha\equiv
T_2\bmod2\), the displayed kernel in Theorem~\ref{th:maninconnected}
is killed by \(T_2^2-1\). Apply rank-nullity on \(O_X/2O_X\).
In particular, if \(T_2\) alone generates \(O_X\) over \(\Z_2\),
then \(i(X)\le2\).

\subsection{A calculation in the coefficient order}

Assume now absolute residual irreducibility. Use the integral
matrix action on \(V\) of the proof of Theorem C in Volume I, paper~2, so that
\(V=L\oplus L\) by matrix units, with Galois action through
\(\rho:G_\Q\to{\rm GL}_2(T)\). To recall the input, good
traces determine the matrices by
four-matrix trace descent (Lemma~\xref{I.1}{lem:fourmat}). Their
multiplication rules hold on the rational Tate space with its
oldform multiplicities and hence on the lattice. The four
residual basis matrices span the full matrix algebra over \(T\)
by Nakayama. Write \(M\) for the multiplicity, so that
\(\dim_k (V/2V)[\mathfrak m_T]=2M\).

For \(X\ne0\) supported on newforms write \(O=O_X,\ K=O[1/2]\).
Here \(K\) is a product of fields. Take a column \(w=(w_1,w_2)^t\)
generating over \(K\) the image of
\[
                       X(\rho(\tau)-1)
\]
for the same \(\tau\) as above. This image has rank one on
each factor by ordinarity. One may combine columns separately
on different factors. Form the fractional \(O\)-module
\(J=Ow_1+Ow_2\) in \(K\), and its multiplier ring
\((J:J)=\{z\in K:zJ\subseteq J\}\).
Rescaling on each factor or changing basis over \(O\) leaves
this ring unchanged.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:maninmult}
\begin{proof}[\textbf{\ref{th:maninmult}\quad The dyadic multiplier ring}]
The lattice \(XL\) has generic rank one over \(K\) by
newform multiplicity one. Embed it as a lattice \(L_X\) in
\(K\). The two coordinates of \(Xv\) generate the connected
line over \(K\), so use \(Xv\) as \(w\). Then \(J\subseteq L_X\).
In the coordinate \(w\), the inclusion of Theorem~\ref{th:maninconnected}
reads
\[
             O\ \subseteq\ (J:J)\ \subseteq\
             (L_X:J)=S_X\ \subseteq\ \tfrac12 O .
\]

It remains to show that the two entries of \(v\) generate
\(L\) when \(M\le2\). The perfect pairing gives
\(\dim_k V/\mathfrak m_T V=2M\). From \(V/C=C^\vee(1)\)
we deduce
\(\dim_k\soc(T/2T)\ge2M-1\) by reduction modulo
\(\mathfrak m_T\) and duality. If the two entries of \(v\)
span only \(r<M\) dimensions in \(L/\mathfrak m_TL\),
a basis change puts all but \(r\) entries in \(\mathfrak m_TL\).
The injection \(T/2T\to V/2V\) given by \(v\) would send its
socle into \(r\) copies of \((L/2L)[\mathfrak m_T]\). Each copy has dimension \(M\), so
\(2M-1\le rM\). For \(M=1\) this would give \(1\le0\),
and for \(M=2\) it would give \(3\le2\).
Thus \(J=L_X\), giving equality. Killing \(Xv\)
modulo two is now equivalent to killing both copies of \(L_X/2L_X\).
\end{proof}

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:maninend}
\begin{proof}[\textbf{\ref{cor:maninend}\quad Endomorphisms of the optimal quotient}]
We verify the integral identification
\(\mathcal E=(L_e:L_e)\).
Every rationally defined endomorphism commutes with the
coefficient field on the rational Tate module. Indeed at good
primes \(l\) the operator \(T_l\) is
\(\operatorname{Frob}_l+l\operatorname{Frob}_l^{-1}\)
by the characteristic polynomial on each constituent.
These operators generate the coefficient field by multiplicity
one \cite[Theorem 1.22 and (3.1.1)]{II-DDT}. The completed endomorphisms
therefore preserve the block. On it they commute with the
matrix units, hence are scalars in \(K\) preserving \(L_e\).

Conversely, extend such a scalar by zero on the other completions
and multiply by \(2^b\) to put it in \(O_g\otimes\Z_2\).
The resulting operator kills \(A_g[2^b]\) since the full
Tate lattice is the product of the projected lattices.
An integral representative modulo \(2^b\) thus factors through
multiplication by \(2^b\) over \(\Q\). Dividing recovers the
scalar in the completed endomorphism ring. Indeed if \(z\)
is the scalar and \(a\in O_g\) represents \(2^b z\), then
\(a/2^b\) is an endomorphism and \(z-a/2^b\) belongs to
\(O_g\otimes\Z_2\). Faithfulness after completion follows from
the action on integral homology and flatness of \(\Z_2\). This proves the identification. Now use
\((L_e:L_e)\subseteq(L_e:J)\) and Theorem~\ref{th:maninmult}.
\end{proof}

Compare \v{C}esnavi\v{c}ius \cite[Corollary 5.18]{II-CesManin},
who obtains equality with the coefficient order for squarefree
level when at every place above two the coefficient order is
regular or the Hecke ring is Gorenstein. The formula here
measures the failure of equality in an ordinary block.
At \(431\) the type in Theorem~\xref{I.1}{th:primenormal} gives
multiplicity two by \cite[Corollary 2.5 and Proposition 2.6]{II-KW}.
Thus the endomorphism order contains the local coefficient
order with index two and has index two in the normalisation
by Section~\ref{sec:manintwists}.

There is also a direct reading in the family of
Theorem~\ref{th:semimanin}. In the quadratic factor the first
column of \(H/2\) reduces to \((1,\beta)^t\), with
\(\beta^2+\beta+1=0\). Its two entries therefore generate
\(W(\F_4)\) over \(\Z_2\). The multiplier ring alone forces a
missing differential. Here multiplicity two follows from the
type in Theorem~\xref{I.1}{th:primenormal} and
\cite[Corollary 2.5 and Proposition 2.6]{II-KW}
at \(8623\) and its preservation at a transvection prime by
Theorem C. Thus \(\mathcal E=W(\F_4)\).

\subsection{Several rational lines}

Let \(k=\F_2\). In the principal projection \(B=PT,\ D=PV\)
of Section~\ref{ch:20} let \(X=P-e=\sum_{i=1}^n e_i\)
consist of \(n\ge1\) distinct \(\Q_2\)-lines, and put
\[
 R=\Z_2^n,\qquad F=XT,\qquad d=\ell_{\Z_2}(R/F).
\]
Assume the same absolutely irreducible residual representation
on all these lines. For each \(i\) let \(\tau_i\) be the least
power of two times \(e_i\) belonging to \(B\).

\Needspace{4\baselineskip}\phantomsection\label{pf:prop:maninlines}
\begin{proof}[\textbf{\ref{prop:maninlines}\quad The cost of joint projection}]
The vector \(e_iv\) is primitive in \(e_iV\). In fact
\(PC\subset D\) is saturated, since multiplication by the
generator of the supported ideal identifies this inclusion with
\(C\cap PV^0\subset V\cap PV^0\). Thus divisibility of \(e_iv\)
by two would imply divisibility of \(\tau_i v\) in \(D\),
contrary to minimality in \(B\simeq PC\).
Consequently in the coordinate \(Xv\) one has
\[
                 F\subset S_X\subset R,\qquad 2S_X\subset F .
\]
The quotient \(R/F\) needs \(n-1\) binary generators since
the residue image in \(R/2R\) is diagonal. Its subgroup killed
by two has that same dimension. This gives the bound.
Equality with \(d\) means \(S_X=R\), or equivalently that
\(XD\) contains each individual vector \(e_iv\). Its Galois
translates then generate \(e_iD\) by irreducibility and Nakayama.
The converse is immediate. The target modulo the maximal ideal
has dimension \(2n\), giving \(n\le M\).

Now assume independence. The intersection \(B\cap XB^0\)
is the direct sum of the \(\Z_2\tau_i\), by saturation.
Thus \(c_X(B)=\sum_i b_i-d\), with \(\tau_i=2^{b_i}e_i\).
The lattice \(D\) is self-dual for the modified pairing of
Section~\ref{ch:20}. For each \(i\) the image of \(\tau_i\)
modulo two has rank two by faithfulness and irreducibility.
Hence \(D\cap e_iD^0=2^{b_i}e_iD\).
Taking the dual of the inclusion
\(XD\subset\bigoplus_i e_iD\) gives the same colength
on the intersection lattices. Subtracting both colengths
from \(2\sum_i b_i\) gives \(c_X(D)\). This proves the formula.

Under independence each pair projects jointly by the
two-line argument of Section~\ref{ch:20}. Indeed coincident
simple images modulo two would give the same kernels by
self-adjointness and the same maps by Schur's lemma over
\(\F_2\). The pair projection thus has order colength one
by the first part, applied to that pair using \(i(X)\) in
place of \(i_T(g)\). Now take \(M=2\). The kernels of the surjections
\(L/\mathfrak m_TL\to e_i L/2e_i L\) are pairwise distinct.
There are only three lines in a binary plane.

For three lines the order \(F\) contains \(4R\). For each
coordinate multiply two elements with value two there, each
vanishing on one of the other coordinates. Modulo the diagonal
in \(R/4R\), the order contains at least one nonzero difference
by pair projection. Thus \(2\le d\le3\). The correction is
positive since \(3>M\), and even by the matrix units.
Nonnegativity forces it to be two.
\end{proof}

\subsection{Two branches over a larger base}

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:maninbase}
\begin{proof}[\textbf{\ref{cor:maninbase}\quad Quadratic coefficient orders}]
Subtracting the constant coefficient gives the indicated
description of \(O_X\). The module \(J\) contains \(1\) and
is \(R_0+(I+bR_0)\theta\). It is a ring by the quadratic
relation for \(\theta\), so \((J:J)=J\). Apply
Theorem~\ref{th:maninmult}.
\end{proof}

For the split order \(S=R_0^2\) take \(\theta=(0,1)\).
Then \(O_X=R_0\times_{R_0/I} R_0\) and \(b\) is the
difference of the two slopes. For two rational lines we can
always choose a basis giving finite integral slopes \(t_1,t_2\).
At most two of the three residual lines are forbidden for the
kernel of the first coordinate. With \(R_0=\Z_2,\ I=2^d\Z_2\)
and \(M=2\), the formula becomes
\[
 i_T(g)=d-\min\{d,v_2(t_1-t_2)\}\in\{0,1\}
\]
with \(v_2(0)=\infty\). At \(431\) the two slopes differ
modulo two, as also seen from the two connected lines in
Section~\ref{sec:connected}. The nonsplit order
\(S=W(\F_4)\) over \(\Z_2\) gives the calculation at \(8623q\).

\subsection{A local test in unbounded rank}

The bound from Frobenius restricts the choice of the dyadic trace.
In the case \(I=2R_0\) with \(b\) a unit,
\(S/O_X\) is a copy of \(R_0/2R_0\). Thus
\(T_2^2=1\) modulo \(2S\) is necessary. One can meet
this condition and generate the whole order by traces at a
fixed number of places.

\Needspace{4\baselineskip}\phantomsection\label{pf:lem:maninmodel}
\begin{proof}[\textbf{\ref{lem:maninmodel}\quad Local data with growing multiplier quotient}]
Take a primitive \(2^s\)-th root \(\zeta\) and put
\[
 u=\zeta+\zeta^{-1},\qquad \theta=(1+\sqrt5)/2,\qquad
 R_0=\Z_2[u],\quad S=R_0[\theta],\quad O=R_0+2S .
\]
The shifted cyclotomic polynomial \((1+X)^{2h}+1\)
is Eisenstein. Thus \(v_2(u-2)=v_2((\zeta-1)^2/\zeta)=1/h\).
Since \(u\) has at most \(h\) conjugates, this gives full
degree and total ramification. The powers of \(u-2\) through
degree \(h-1\) have distinct valuations modulo one and hence
give an integral basis. The equation for \(\theta\) is irreducible
modulo the uniformiser, giving the unramified quadratic extension.
Thus \(\Q(u,\theta)\) already has its full degree locally.

Let \(\alpha\) be the unramified character at two with arithmetic
Frobenius value the unit root of \(X^2+X+2\). For the
cyclotomic character \(\chi\) use
\[
 \rho(\sigma)=\alpha(\sigma)I_2+
       (\chi(\sigma)\alpha(\sigma)^{-1}-\alpha(\sigma))
                \begin{pmatrix}1&0\\\theta&0\end{pmatrix}.
\]
The constant matrix on the right is idempotent and its coefficient is
even. This gives a representation over \(O\) with the asserted
determinant and reduction. Over \(S\) it splits as the indicated
unramified character and its cyclotomic dual. Their torsion
models are \'etale and of multiplicative type. Since
\(2S^2\subset O^2\subset S^2\), each \(O^2/2^nO^2\) is a
subquotient of \(S^2/2^{n+1}S^2\). Schematic closure and the
finite flat translation quotient as in the
finite flat test (Lemma~\xref{I.1}{lem:flattest}) give finite flat models.
The connected column is \((1,\theta)^t\), so
\(J=S\) and \((J:J)/O=S/O\simeq R_0/2R_0\).

Finally take \(a_2=-1,\ a_3=u,\ a_5=2\theta\). These generate
\(O\) over \(\Z_2\), and every conjugate has absolute value at
most \(2\sqrt l\) at the respective prime \(l\).
For \(l=3,5\) take the unramified representation with Frobenius
the companion matrix of \(X^2-a_l X+l\). Its determinant is
cyclotomic. These choices give separate local representations.
\end{proof}

The first test has \(h=2\), with coefficients
\(-1,\sqrt2,1+\sqrt5\). No global representation joining the
three places has been constructed. Even matching those three
coefficients on a newform would leave the full coefficient order,
the connected line in a common integral basis and the orbit
projection to check. Unboundedness requires simultaneous
realisation with unbounded rank.

\subsection{Two missing differentials at prime level}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:manin1319}
\begin{proof}[\textbf{Theorem~\ref{th:manin1319}\quad Manin index four at \(1319\)}]
A missing line over \(\F_4\) costs two binary dimensions.
We first give a criterion for detecting the entire connected lattice
from the action of twice a projector. We then check that the resulting
line accounts for the global index.

\emph{The rank test.}
In the notation of Theorem~\ref{th:maninconnected} suppose
\(2e\in T\), and write \(O=eT\), \(r=\operatorname{rank}_{\Z_2}O\)
and \(\mathfrak f=T\cap eT^0\).
Use \(ev\) as coordinate on the rational connected part.
If \(2e\) has binary rank \(2r\) on \(V/2V\), then
\[
  S_e=\tfrac12\mathfrak f,\qquad
  i(e)=r-\operatorname{rank}_{\F_2}(2e\mid T/2T).
\]
Indeed \(2eV\) has its full rational rank after reduction, so it
equals \(V\cap eV^0\). Intersect with the connected subspace.
Saturation of \(C=Tv\) gives \(2S_e=\mathfrak f v\).
The image of \(2e\) on \(T/2T\) is \(2O/2\mathfrak f\).
Taking lengths between \(2O,\mathfrak f,O\) proves the formula.
In particular, suppose \(T\) is local with residue degree \(f\),
\(e\ne0,1\) and \(r=2f\). Under this rank hypothesis \(i(e)=f\).
Indeed the rank on the order is a multiple of \(f\), is positive
since \(e\notin T\), and is less than \(r\) since
\(\mathfrak f\ne O\). Thus a single such projection suffices
for a factor \(2^f\).

\emph{Which orbit?}
On weight-two cusp forms of level \(1319\), \(T_3\) has
squarefree characteristic polynomial \(P\) with irreducible
factor degrees \(2,2,4,33,69\). All forms are new.
Thus the factor \(R\) of degree \(69\) defines a single rational
orbit, with projector \(e\). Semistability and absolute simplicity
follow by the inertia argument at the end of the proof of
Theorem~\ref{th:semimanin}.
Let \(\phi=X^2+X+1\). Its multiplicities in \(P,R\) modulo two
are \(4,2\). We write a subscript \(\phi\) for the corresponding
primary summand for \(T_3\). On the full order and cohomology the
integral operator \(2e\) has the following binary ranks.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{lattice rank}}&
   \multicolumn{2}{c}{\text{rank of }2e\bmod2}\\
 &\text{total}&\phi&\text{total}&\phi\\ \hline
 \text{order}&110&8&33&2\\
 \text{cohomology}&220&16&70&8
\end{array}
\]
Duality gives the same ranks on the Tate lattice.
On the \(\phi\)-part \(T_2-1\) is nilpotent modulo two, so this
part is ordinary. On its projected order \(O\) of rank four the
binary ranks of \(\phi(T_3),\phi(T_3)^2,T_2-1,(T_2-1)^2\)
are \(2,0,2,0\). Thus the minimal polynomial of \(T_3\) on
\(O/2O\) is \(\phi^2\), of degree four. In particular
\(O/2O=\F_2[X]/\phi^2\), a local ring. The rank test adds over local factors and applies on
the whole primary summand, with \(r=4\), giving
\[
                  i(e)=4-2=2,\qquad S_e=\tfrac12\mathfrak m_O .
\]
Indeed \(\mathfrak f\) has colength two in \(O\), so is its maximal
ideal. The radical modulo two has binary basis
\(T_2-1,T_3(T_2-1)\) since it is a line over \(\F_4\).
The connected calculation of Theorem~\ref{th:maninconnected}
identifies the added Lie lattice modulo \(O\) with this radical
by multiplication by two. The coefficient pairing of
Section~\ref{sec:manintwists} therefore gives the two asserted
conditions, using \(T_3T_2=T_6\).

For every lattice \(L\) on which \(2e\) is integral,
multiplication by two identifies \(eL/(L\cap eL^0)\)
with the image of \(2e\) on \(L/2L\).
Thus the global contribution at two is \(70/2-33=2\)
by \cite[Proposition 5.8]{II-CesManin}. Nonnegativity excludes
any further contribution. The odd parts vanish by
\cite[Theorem 5.19]{II-CesManin} since the level is squarefree.

\emph{The local order.}
In fact put \(W=W(\F_4)\). The coefficient order and its
connected saturation in this calculation are
\[
 O=\{(a,b)\in W^2:a\equiv b\bmod 2W\},\qquad S_e=W^2 .
\]
Modulo eight, \(R\) is divisible by
\((X^2+5X+3)(X^2+3X+5)\) with quotient prime to \(\phi\)
modulo two. Over \(W\) each root of either quadratic lifts to
a root of \(R\) congruent modulo four. To see the precision,
the quadratics differ by \(2(X-1)\) up to sign and neither root
reduces to \(1\). Thus at each approximate root \(a\),
\(v_2(R'(a))=1\) and \(v_2(R(a))\ge3\), so Hensel's lemma applies. The roots over the same residue
therefore differ by twice a unit. Hence the local algebra is
a product of two unramified quadratic fields. By Nakayama
\(O=\Z_2[T_3]\) on this summand. Matching the residue embeddings,
it contains the diagonal \(W\) by lifting a primitive cube
root of unity. The difference of the two \(T_3\) values now
gives the claimed order and \(S_e=\tfrac12\mathfrak m_O=W^2\).

\emph{Reproducing the ranks.}
The calculation in \texttt{check\_\allowbreak{}manin\_\allowbreak{}1319.py} uses PARI/GP
\(2.15.4\). Remove the boundary factor \(X-4\) from the rational
plus symbols to obtain \(P\). On those symbols take the vector
\((T_3-4)(1,2,\ldots,111)^t\). Its images under \(T_j\) through
\(220\) span rank \(110\), so their Hermite basis represents the
full order by the integration pairing and the generation bound
\cite[Chs.~8--9 and Theorem 9.23]{II-Stein}.
For cohomology use full relative symbols of rank \(221\).
As at \(431\), the effective group has no elliptic stabilisers,
and path evaluations are integral of full rank modulo two.
The boundary has eigenvalue \(4\) and \(R(4)\) is odd, so it
adds nothing to either projector rank.

Put \(h=(X-4)P/R\), \(E=h(h^{-1}\bmod R)\). The coefficient
denominator of \(E\) at two is \(16\). Evaluate \(16E(T_3)\)
modulo \(32\) on both lattices. All entries are divisible by
eight, giving \(Z=2e\bmod4\) after division. The primary rank
on its binary image is the nullity of \(\phi(T_3)^8\) there.
To compute the projected order we need \(Z\) modulo \emph{four}.
A class \(\bar u\in T/2T\) maps to zero in \(eT/2eT\) precisely
when some lift \(u+2v\) has \(Z(u+2v)=0\bmod4\). Indeed
\(eu\in2eT\) allows a lift killed by \(e\), and conversely
\(e(u+2v)\in 2T\) implies \(eu\in2eT\).
Thus for each \(\bar u\in\ker\bar Z\) test whether
\(Zu/2\bmod2\) belongs to \(\operatorname{im}\bar Z\).
Changing the lift adds an element of this image.
The resulting kernel has dimension \(41=110-69\).
Taking the primary part of the quotient gives the four ranks above.
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\clearpage
\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading{III}
\title{Selmer Groups, Congruences\\and Rational Points}
\runningtitle{III. Selmer Groups and Rational Points}
\author{Roy van Rijn}
\date{}
\bookstart{III}{0}{III. Selmer Groups, Congruences and Rational Points}
\maketitle
\begin{abstract}
At \(431\) two elliptic curves with isomorphic two-torsion have
different Selmer dimensions. After level raising the gap can be
arbitrarily large even with fixed signs and connected line. Joint
Selmer sizes recover congruence depths in the degree-one setting.
Over a number field, if one elliptic curve has full \(S_3\) image
at two, the two-Selmer dimensions of common quadratic twists
stay a bounded distance apart precisely when the four-torsion
modules agree.
We use the finiteness preprint of OpenAI and Sweeting's split
ordinary converse to pass from coranks to rational and analytic
ranks. At \(5603\) the limiting rank correlation is \(-6/7\) in
absolute discriminant order. At \(13361\) rational points give
reciprocal visible classes of order \(32\) on a positive density
of twists. We prove a joint Gaussian law for shifted logarithms
with prescribed Selmer data and reduce the central law to
individual limits.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
Volume I supplies the Hecke calculations. Volume II supplies the local Kummer calculation and the squarefree quotient lemma.
A prefix I.\(j\) indicates paper \(j\) of Volume I. Other Roman
prefixes indicate volumes. The P numbers identify supplementary proofs.
\end{readingguide}

\section*{Introduction}\label{intro:IV}
\paragraph{Which line survives descent?}
In Section~\xref{I.1}{intro:line} we identified the two-torsion of two
elliptic curves \(E_0,E_1\) of conductor \(431\). Their connected
lines are \(W_0=\langle P_1\rangle\) and \(W_1=\langle P_2\rangle\).
The strict dimension is the binary class rank of the cubic field,
here zero. In the descent of Theorem~\ref{th:selmerline} the unit
\(13-6\theta\) has residues \(5,7,3\) modulo eight. Reading the
entries \(3\bmod4\) gives \((0,1,1)\), the vector for \(P_1\).
Thus the global line \(D\) is \(W_0\), and
\[
  \dim_{\F_2}\Sel_2(E_i/\Q)=\mathbf1_{\{W_i=D\}}
    =\begin{cases}1&i=0,\\0&i=1.\end{cases}
\]
The curves have the same residual Galois representation and the
same value of \(a_2\). The dimension changes because just one of
the two connected lines meets the global condition nontrivially.

We follow the two-torsion of \(E_1\) to two levels. At
\(431\cdot13=5603\) two factors have dimensions \(108\) and
\(87\). As we twist both by the same character, how often do both
have a rational point of infinite order? At \(431\cdot31=13361\)
we can ask a finer question. If both have such a point, can
one point account for an obstruction to divisibility on the
other factor? We first explain how to read a rank from local lines.

\paragraph{An edge that can be read from either rank.}
Choose two primes. At the level obtained by adjoining both to 431, ask
for the finite Selmer dimension of any qualifying newform with the two
added signs split. Call the primes adjacent if the answer is zero or one.
Call them nonadjacent if it is two or three. Why should this answer be
independent of the choice of newform?

Take the binary representation on the roots of \(y^3-y-8\).
For a set \(Q\) of added transvection primes, write \(b_Q\) for the
strict dimension, \(D_Q\) for the line obtained by relaxing the
condition at two, and \(W_A\) for the connected line of the chosen
factor. Use the full coefficient-ring model and residue field \(k\)
of Theorem~\ref{th:selmerline}. Then
\[
 \dim_k\Sel_\lambda(A/\Q)=b_Q+\mathbf1_{\{W_A=D_Q\otimes k\}}.
\]
Only the last term can change with the factor. On the primes with
\(b_{\{q\}}=1\), Theorem~\ref{th:selmergraph} gives a symmetric binary adjacency
matrix with zero diagonal. Each finite subset has strict dimension
equal to the nullity of its principal submatrix. An edge contributes
a nonsingular two by two matrix, a nonedge the zero matrix. This
proves the asserted independence.

\subsection*{How far do the signs and the line determine the rank?}
At \(431\) changing the connected line changes the answer.
One might therefore keep both the signs and the line. At a new
scalar prime a further choice survives. The toric line of each
eigenpoint enters its Kummer condition (Theorem~\ref{th:scalartoric}).
At \(431\cdot41\cdot61\), with the same three signs and the
same connected line, two residual Selmer dimensions are zero and
one. At \(431\cdot61\cdot3837469\) they are zero and two.

Theorem~\ref{th:fixedsigngaps} makes the difference arbitrarily large.
For every \(k\ge1\) there are infinitely many squarefree levels
with \(2k\) added scalar primes where two congruent new eigenpoints
have \(U_{431}=+1\), every added sign \(U_q=-1\), and connected
line \(P_2\). One residual Selmer space is zero. The other has
dimension at least \(k\). The construction needs actual eigenpoints,
so the lifting step in Proposition~\ref{th:isolated} is essential.
The conclusion concerns residual Selmer dimensions over the two
residue fields. No Mordell--Weil rank assertion follows from the gap.

\paragraph{Two opposite signs.}
At \(5603=431\cdot13\), Theorem~\ref{th:jointprimary} gives a
joint law on all four sign families for the two primary groups.
Its proof first works modulo divisible subgroups, which vanish
by \cite[Theorem 1.1]{III-OAIsha}.
The starting dimensions are coupled. The subsequent nullity
transitions factor. At \(13361=431\cdot31\), the two representations
agree modulo \(64\). For twists ramified at \(31\), their marked
images agree through \(32\)-Selmer. At \(64\)-Selmer the subspaces
can differ even when their dimensions agree.

\paragraph{From Selmer groups back to traces.}
Take the difference of the base-two logarithms of two
\(2^h\)-Selmer orders as the common twist varies. At \(5603\)
its support first becomes unbounded at \(h=2\). At \(13361\)
the first such index is \(6\). In the setting of
Section~\ref{sec:inverse-selmer} this index recovers the mutual
congruence depth (Theorem~\ref{th:sizes}). Within a cluster
agreeing modulo four the sizes also determine the affine relations
among the leading differences. At depth one even the marked laws
can miss a nonzero product (Corollary~\ref{th:squareframe}).
For certain lists of opposite signs at several squarefree levels,
the marked law recovers the entire projected order
(Theorem~\ref{th:oppseveral}).

\paragraph{Recovering four-torsion over any number field.}
For elliptic curves \(E,A\) over \(K\) with \(S_3\) acting on
\(E[2]\), Theorem~\ref{th:splitnear} characterises the pairs
whose two-Selmer dimensions stay a bounded distance apart on
all common quadratic twists. They are exactly the pairs with
\(E[4]\simeq A[4]\) as \(G_K\)-modules. Corollary~\ref{cor:fourselmer}
deduces the Mazur--Rubin near-companion conjecture at \(n=4\)
under the same image hypothesis. The proof selects split
primes one at a time. The same choices let us retain prescribed
classes and remove the other old classes whenever the linear
constraints permit it (Theorem~\ref{th:keepmarks}).

\paragraph{Rational ranks at 5603.}
The two coefficient fields have degrees \(108\) and \(87\).
For \(d=-91,1,5,13\), respectively, the rational ranks of the
two twisted factors are
\[
  (0,0),\quad (0,87),\quad (108,0),\quad (108,87).
\]
The fifth twist, \(d=8\), is ramified at two and gives
\((108,0)\) again (Proposition~\ref{th:fivetwists}).
These four rank pairs have respective densities
\(1/28,13/28,13/28,1/28\). Finiteness over number fields
\cite[Theorem 1.1]{III-OAIsha} converts Selmer coranks to ranks.
To obtain analytic orders as well, Section~\ref{sec:dyadic-converse}
pairs each twist with one of complementary rank and applies
Sweeting's converse at a split ordinary prime. This also gives a
positive density of twists on which both factors have positive
rank and the two primary exponents can be prescribed separately.
If each primary group is a pair of equal cyclic groups of order
at least two, their rational Kummer lines agree with probability
\(1/7\) conditional on these groups and both negative signs
(Corollary~\ref{th:rationallines}).

\paragraph{How much do rare high ranks contribute?}
Densities alone cannot answer this. In Section~\ref{sec:ranktails}
we replace one high derivative in the method of \cite{III-OAImean}
by a weighted sum of derivatives of the same parity. The error
becomes small enough to control every fixed power of the analytic
order. At \(5603\) the mean product of the two orders tends to
\(1/28\), exactly the mass of the pair \((1,1)\). Their limiting
correlation is \(-6/7\) in order of absolute discriminant.
Ordering by the conductor of the twisted newform gives
\((1-\sqrt{13})/(1+\sqrt{13})\) instead. A twist ramified at
\(13\) costs less conductor and is exactly where the signs agree.

\subsection*{What can one point on the first factor tell us about the second?}
At \(13361\) impose ramification at \(31\), both negative signs
and initial Selmer dimension three. Consider the twists on which
both factors have coefficient rank one and each marked primary
group is \((\Z/32)^2\). There are seven possible lines in the
common three-dimensional binary space. Once the first rational
line is fixed, six choices for the second give reciprocal classes
of order \(32\).

Here is the calculation. Transport the Kummer class of a primitive
generator on the first factor modulo \(32\) and quotient by the
rational image on the second. Its sixteenth multiple is the image
of the first line modulo the second. Distinct lines make this
multiple nonzero, proving exact order \(32\). The conditional
probability of distinct lines is \(6/7\). Theorem~\ref{th:visjac}
locates the two classes in the Jacobian of the primitive twisted
level. At mutual congruence depth \(D\) the same test gives
order \(2^{D-1}\) (Theorem~\ref{th:visibleorder}).

\paragraph{Returning to \(5603\).}
The orders of vanishing have correlation \(-6/7\). What about
the sizes of the first nonzero Taylor coefficients? In
Section~\ref{sec:logarithms} we move a little to the right of
the centre. There the normalised logarithms have independent
Gaussian limits even after fixing both primary groups and the
incidence of the rational lines on a positive-density stratum.
At the centre we obtain an upper bound for joint upper tails.
Equality would follow from the two individual central limit laws.
The lower tails of the individual logarithms remain open.

\section{Local conditions and Selmer dimensions}\label{ch:16}\label{sec:selmerline}

At \(431\) two elliptic curves with the same residual system
and the same \(a_2=-1\) have \(2\)-Selmer ranks one and zero.
What distinguishes their local conditions? The connected part
of the finite flat model singles out a line in the common
residual space. Three integral trace differences recover it.
This gives a version of the rank argument of Le Hung and Li
\cite[Theorem 1.4]{III-LHL} with one binary choice left over.

\paragraph{What a Selmer class represents.}
For an elliptic curve over \(\Q\), multiplication by two gives
a connecting map \(E(\Q)/2E(\Q)\to H^1(\Q,E[2])\).
A point \(P\) maps to the class of \(g\mapsto gR-R\) for any
half \(R\) of \(P\). The choice of half changes this cocycle
by a coboundary. Do the same at every completion. A global
class belongs to the Selmer group if it comes from a point at
each completion. The local points need not come from a single
rational point. The difference is measured by
\[
 0\longrightarrow E(\Q)/2E(\Q)
 \longrightarrow\operatorname{Sel}_2(E/\Q)
 \longrightarrow\Sha(E/\Q)[2]\longrightarrow0 .
\]
This follows from the global and local Kummer sequences by
taking the kernel of localisation on \(H^1(\Q,E)\). It needs
no finiteness assumption on \(\Sha\).

For modular abelian varieties we make the same comparison at
a prime \(\lambda\) above two. What can be determined from the
shared residual module alone? We will impose the same conditions
away from two on all the forms. At two we first impose a smaller
condition, then a larger one. Only the intervening choice uses
the integral representation of the particular form.

\paragraph{Two lines to compare.}
Use the family of Section~\xref{II}{sec:connected}. The elliptic curve
\(E/\Q\) has negative discriminant and odd squarefree conductor
\(N\). Its module \(V=E[2]\) has image \(S_3\), Serre conductor
\(N\) and trivial action at \(2\). This reverses condition (4) of
\cite[Assumption 2.1]{III-LHL}. For a finite set \(Q\) of transvection
primes away from \(2N\), take a weight-two newform in this block
with trivial character, level \(N\prod_{q\in Q}q\) and all
\(U_q=+1\) for \(q\in Q\). Theorem~C of Volume~I, paper~2 gives
existence, since the conductor forces newness at \(N\).

Let \(A\) be the associated variety with action by the full ring
of integers of the Hecke field as in
\cite[Definitions 2.11 and 6.3]{III-LHL}. At \(\lambda\mid2\) write
\((\cO,\pi,k)\) for the completed integers, a uniformiser and the
residue field. Identify \(A[\lambda]\) with \(V_k=V\otimes_{\F_2}k\)
up to scalar. The connected part at two gives a line \(W_A\subset V_k\).

For the global comparison impose on \(V\) the unramified condition
at odd primes outside \(Q\), the image of
\(H^1(\Q_q,V^{\operatorname{Frob}_q})\) at \(q\in Q\), and zero at
infinity. At two use square classes \([2],[-1],[5]\), with \([5]\)
unramified. Imposing \(U=[5]V\) or \(U^+=[5]V+[-1]V\) gives
\(S^-(Q)\) or \(S^+(Q)\), respectively. Thus
\[
  0\longrightarrow S^-(Q)\longrightarrow S^+(Q)
   \xrightarrow{\ \operatorname{loc}_{2,[-1]}\ }D_Q\longrightarrow0 ,
\]
where \(D_Q\subset V\) is the image of the indicated coefficient.
Put \(b_Q=\dim_{\F_2}S^-(Q)\). For fixed \(Q\), the global conditions
are common to all the forms. An extra Selmer dimension occurs
precisely when \(W_A\) is the line supplied by the global image.

\Needspace{14\baselineskip}
\begingroup\renewcommand{\thetheorem}{F}
\begin{theorem}[Selmer ranks with scalar restriction at two]\label{th:selmerline}
The subspace \(D_Q\) is a line. The local Kummer condition
and the global rank are
\[
 \mathcal L_2(A)=[5]V_k+[-1]W_A,\qquad
 \boxed{\displaystyle
 \dim_k\operatorname{Sel}_\lambda(A/\Q)
   =b_Q+\mathbf 1_{\{W_A=D_Q\otimes k\}}.}
\]
The integral representation modulo \(2\pi\) determines \(W_A\).
If \(K\) is a cubic subfield of \(\Q(V)\), then
\(b_\varnothing=\dim_{\F_2}\operatorname{Cl}(K)[2]\).
\end{theorem}\endgroup

\begin{proof}

By the local Kummer lemma in Section~\xref{II}{sec:connected},
the local image at two is \([5]V_k+[-1]W_A\). We must recover
\(W_A\) and show that the global choices form one line.

\emph{Recovering the line.}
Take \(\tau\) in dyadic inertia mapping to \(-1\) by local
reciprocity and let \(\rho\) act on the covariant
\(\lambda\)-adic Tate module. The matrix \(H=\rho(\tau)-I\)
has image in the saturated connected line, and trace \(-2\)
since inertia acts cyclotomically on that line and trivially
on the quotient. Thus for \(s=\min_{i,j}v_\pi(H_{ij})\),
\[
  1\le s\le v_\pi(2),\qquad
  W_A=\operatorname{im}(\pi^{-s}H\bmod\pi).
\]
Choose \(g_0=1,g_1,g_2,g_3\) whose residual matrices form a
basis of \(M_2(\F_2)\), possible by absolute irreducibility.
Read
\[
 d_i=\Tr\rho(\tau g_i)-\Tr\rho(g_i),\qquad d_0=-2 .
\]
The trace pairing is perfect, so \(s=\min_i v_\pi(d_i)\).
The equations \(\Tr(X\bar\rho(g_i))=\pi^{-s}d_i\bmod\pi\)
recover \(X=\pi^{-s}H\bmod\pi\). This uses only three unknown
differences modulo \(2\pi\), hence reduction modulo \(4\)
suffices even at ramified coefficient primes. Chebotarev
realizes the individual traces at good primes in this finite
quotient. The ordinary unit alone need not determine \(W_A\).

\emph{The global line.}

At \(2\), \(U^\perp=U^+\) since the unramified quadratic
character kills units and detects \(2\). Applying the Selmer
size formula \cite[Theorem 2.18]{III-DDT} in both orders to these
dual structures and dividing gives
\[
  2(\dim S^+(Q)-\dim S^-(Q))=\dim U^+-\dim U=2 .
\]
The kernel of the coefficient map is \(S^-(Q)\).
This proves the line assertion and, by extension of scalars
and intersection with \(W_A\), the rank formula.

For \(Q=\varnothing\) the smaller group is everywhere
unramified. Identify \(V\) with the even-sum summand of the
three-letter permutation module. Shapiro and Kummer theory
give
\[
 H^1(\Q,V)=
 \ker\big(K^\times/K^{\times2}\xrightarrow{\rm Norm}
                    \Q^\times/\Q^{\times2}\big).
\]
Restriction to inertia in the permutation module tests
unramifiedness at every place above the prime, by Shapiro on
each inertia orbit. The real condition is splitting.
Conversely a class unramified at every finite place and
split at the real place has positive norm with even valuations.
Thus the norm condition is automatic here and class field
theory gives the asserted class rank.

\end{proof}

\paragraph{A jump of two at a transvection prime.}\label{par:selmer503}
For the displayed \(2351\) curve in \cite[Remark 7.3]{III-LHL}
the division polynomial satisfies
\[
 4X^3+X^2-18X-19\equiv4(X+2)(X+4)(X+8)\pmod {11}.
\]
Thus Frobenius at \(11\) is the identity. A jump of two there
is within the order-one bound in their Corollary 7.2.
Here is a pair where Frobenius really has order two.
Write curves by their five Weierstrass coefficients. Take
\[
 E=[1,0,0,-210,-1189],\qquad A=[1,1,1,20,36].
\]
The discriminants are \(-503,-503\cdot41^2\), the conductors
\(503,503\cdot41\), and \(a_{41}(A)=1\). Both have \(a_2=-1\),
so even the integral ordinary unit is the same.

In \(K=\Q(y)\), \(y^3-y^2+2y+8=0\), the two curves have points of order two with abscissae
\[
  a_E=(9y^2-22y+16)/4,\qquad
  a_A=(3y^2+11y-4)/8 .
\]
The change of generator \(x=(y^2-3y+2)/2\) identifies \(K\)
with the cubic field at \(503\). The field has discriminant
\(-503\) and class number one. Thus the residual fields agree, with transposition
inertia at \(503\). Order the dyadic roots by
\(y\equiv4,26,3\bmod32\). Denote by \(P_i\) the nonzero
even-sum vector zero at \(i\), corresponding to the point
above the \(i\)-th division root. The unique nonzero point
reducing to the origin has \(x\)-valuation \(-2\). Its index
is \(3\) for \(E\) and \(2\) for \(A\).

The norm-one fundamental unit \(u=5y^2+y-9\) has residues
\((3,5,7)\bmod8\), giving \(D_\varnothing=\langle P_2\rangle\).
At \(41\) the cubic factors as \((y+9)(y^2+31y+10)\)
with the quadratic irreducible. Put \(w=y^2+5y+5\) of norm
\(-41\), and \(z=-41w\). The valuations of \(z\) at the
degree-one and degree-two primes are \(2,1\).
In the permutation coordinates the fixed line at \(41\)
is zero at the fixed letter and constant on the other two.
On square classes its cohomological image therefore has
trivial first component and second component restricted
from \(\Q_{41}\). Both \(u,w\) are squares at the degree-two
prime by the residue test (power \(840\)). Thus \(u,z\)
satisfy this condition, the first component being trivial
by the norm. The dyadic residues of \(z\) are \((7,5,3)\bmod8\).

These classes exhaust \(S^+(\{41\})\). Valuations must be even
outside \(41\), and also at the degree-one prime by the norm.
Removing \(z\) if needed leaves a unit modulo squares by
class number one, with its sign fixed by the norm. Both
classes have the same nonzero coefficient of \([-1]\).
Consequently
\[
\begin{array}{c|c|c|c|c}
 \text{conductor}& b_Q&D_Q&W&\text{Selmer rank}\\ \hline
 503&0&\langle P_2\rangle&\langle P_3\rangle&0\\
 503\cdot41&1&\langle P_2\rangle&\langle P_2\rangle&2
\end{array}
\]
Keeping the original line would give rank one upstairs.

\paragraph{The fixed level and the inertia check.}
At \(431\) take the curves \([1,0,0,0,-1]\) and
\([1,-1,1,-9,-8]\). In \(y^3-y-8=0\) the respective division
roots are \((y^2-1)/4,(3y^2+7y)/8\).
Order the embeddings by \(y\equiv24,13,27\bmod32\).
The class number is one and \(13-6y\) has residues
\((5,7,3)\bmod8\), giving \(D_\varnothing=\langle P_1\rangle\).
The connected indices are \(1,2\). Thus the first line agrees
with the global line and the second misses it. The Selmer
dimensions are \(1,0\) even though the level and ordinary unit
agree. The four-torsion test in Section~\xref{II}{sec:connected}
recovers the connected indices for both pairs of curves.
 In Section~\ref{ch:17} we prescribe the lower
endpoint at many levels without having to predict the
connected line of any individual newform.

\phantomsection\label{route:lines}

\section{Scalar raising and unbounded Selmer gaps}\label{sec:scalar-lines}

At the same squarefree level, fixing every Atkin--Lehner sign and even
the connected line at two leaves \emph{unbounded} variation in the
residual Selmer dimension. The examples below all reduce to the
representation of \(E=[1,0,0,0,-1]\) at 431. Two primes already
suffice for a difference. At \(431\cdot41\cdot61\) we get 0 and 1,
and at \(431\cdot61\cdot3837469\) we get 0 and 2.

We work with eigenpoints, so the place above two is part of the data.
Dimensions are over the respective residue fields. Compare lines over
a common algebraic closure, using the residual isomorphism unique up
to scalar. At different places fix embeddings to label the three
nonzero binary points. We give existence by lifting specified local
matrices through the integral comparison. We do not identify global
coefficient fields or claim ranks of rational points.

\subsection{The local condition}

\begin{theorem}[Scalar toric conditions]\label{th:scalartoric}
Keep the base, newness, ordinary
and maximal real multiplication conventions of
\hyperref[th:selmerline]{Theorem F}.
Allow also newly Steinberg primes \(q\) at which residual Frobenius
is identity, with either \(U_q=-W_q=\pm1\). Retain \(U=+1\)
at any added transvection primes. Write \(T=T_\lambda A\) for the
covariant lattice, \(\pi\) for a uniformiser, \(e=v_\pi(2)\),
\(V_k=T/\pi T=V\otimes k\). For tame inertia and Frobenius put
\[
 P=\rho(\tau_q)-I,\qquad M=U_q^{-1}\rho(F_q)-I,\qquad
 n=\min v_\pi(P_{ij}).
\]
Choose Frobenius over the uniformiser by local reciprocity. Write
\((y,x)\) for evaluations of a residual class at \(F_q,\tau_q\).
The residual toric line \(L\) is the image of the first nonzero
divided reduction of \(M\), or of \(P\), or of their concatenation.
The local Kummer condition is
\[
 \begin{array}{c|c}
 U_q=+1\ \text{or}\ n<e & y,x\in L\\
 U_q=-1,\ n\ge e & x=\overline{P/2}\,y .
 \end{array}                                                    \tag{L1}
\]
In particular a sign and a line need not specify the condition.
When \(U_q=-1,\ n>e\) it is unramified. Frobenius alone recovers
the line to precision \(\pi^{1+e v_2(q-1)}\), since
\(\operatorname{tr}M=q-1\).

Use (L1) away from two together with the other conditions of Theorem F.
With \([5]V_k\) at two let the dimension be \(b\). With
\([5]V_k+[-1]V_k\) the image under projection onto the second
summand is a line \(D\) over \(k\). Then
\[
 \dim_k\operatorname{Sel}_\lambda(A)=b+\mathbf1_{W_A=D}.
 \tag{L2}
\]
Both \(b\) and \(D\) now use individual local data.
\end{theorem}

\paragraph{Proof.} The saturated toric sublattice and the unramified quotient
give an integral basis in which
\[
 P=\begin{pmatrix}0&c\\0&0\end{pmatrix},\qquad
 \rho(F_q)=\begin{pmatrix}qU_q&a\\0&U_q\end{pmatrix}.
\]
Steinberg inertia gives \(c\ne0\), and residual triviality gives
\(n>0\). This proves the line assertions. The split calculation
in \href{https://arxiv.org/abs/1501.01344}{Le Hung--Li, Lemma 6.6(3)}
has a distinguished residual invariant line at a transvection.
Here all residual lines are stable. Moreover their
\href{https://arxiv.org/pdf/1501.01344\#page=4}{Assumption 2.1(4)}
excludes the dyadic case of interest.

At this odd prime a pro-\(q\) open subgroup makes the Kummer
calculation one on the finite primary torsion. For a representative
\(z\in T[1/2]\) of an invariant in \(T[1/2]/T\) use the lift
\(z/\pi\). Its boundary reads \(((\rho(F_q)-I)z,Pz)\bmod\pi\).
The restrictions on \(z_2\) are exactly integrality of \(cz_2\)
and \((U_q-1)z_2\). The first coordinate of the Frobenius value
is arbitrary by varying \(z_1\), since \(qU_q-1\ne0\). This proves
both rows, including the equality case \(n=e\). The two conditions
are self-dual. In the first row all pairings on the line vanish.
In the second row the matrix is trace zero, hence self-adjoint
for the alternating form on the plane, and its image is isotropic.
These facts kill the cross terms and the possible ramified
self-symbol term. Both conditions have dimension two.

At two the connected condition is \([5]V_k+[-1]W_A\), with
\(W_A\) the first divided image of \(\rho(\tau_{-1})-I\).
The duality count of Theorem F works over \(k\) by composing the
perfect pairing with the field trace. The strict and relaxed
structures are dual and differ in dimension by one globally
(the intermediate connected condition is self-dual and differs
from strict by one locally). Projection has kernel the strict group.
This proves (L2). In particular one must allow \(D\) to move together
with the odd local conditions.

\subsection{Obtaining forms from local matrices}

We specialise to 431, adding \(l\) distinct completely split primes
\(q\equiv1\bmod4\) in the residual splitting field. We describe
the leading equations used in the two constructions below. All
matrices are in a common residual frame. Put
\[
 K=\mathbb Q[y]/(y^3-y-8),\quad \eta=6y-13,\quad
 N(v)=\sum v_i n_i=
 \begin{pmatrix}v_3&v_1+v_3\\v_2+v_3&v_3\end{pmatrix}.
\]
Here \(P_1,P_2,P_3=(1,0),(0,1),(1,1)\) correspond to the even
triples \(011,101,110\) and \(n_i\) is the nonzero binary square-zero
matrix with image \(P_i\). The map from triples modulo constants
to the plane is \(p(v)=(v_1+v_3,v_2+v_3)\). It reads the two
off-diagonal entries of \(N\). At two use roots \(24,13,27\bmod32\)
in that order. For each \(q\) order the roots and take generators
\(z_{qi}\) of its three primes, square at the ramified prime over
431, first dyadic entry \(1\bmod4\). The unit \(\eta\) is fundamental,
has norm \(-1\) and is square there, while \(-1\) is nonsquare
there. The two normalisations are possible by these units.
Write \(\epsilon,\gamma\) for triples of local bits against \(-1,2\)
at two (residues \(3\bmod4\) and \(3,5\bmod8\), respectively).
Write \(R_q\) for the three nonsquare bits after removing powers of
the uniformiser \(q\). Extend these readings linearly to formal sums
\[
 Z=s\eta+\sum x_{qi}z_{qi}.
\]

Fix the added signs \(U_q=(-1)^{i_q}\). Use \(u=U_{431}+1\),
the unit coordinate \(s\), the triples \(x_q\), and the change in
ordinary mark from \(E\). Divide these parameters and 2 by a common
element of least valuation and reduce. Use the same letters for
\(s,x_q\), write \(h,r\) for the divided \(u,2\), and absorb a
scalar translation in the divided mark \(t\). If the least valuation
is \(e\), divide by 2, giving \(r=1\) and \(h=(1+U_{431})/2\).
Otherwise \(h=r=0\) and the coordinates are projective. With
\(O_q=(\rho_E(F_q)-I)/2\bmod2\), the required matrices are
\[
 \begin{aligned}
 H&=r\,\operatorname{diag}(1,0)+hI+N(\epsilon Z),&
 J&=B+tI,\quad B=N(\gamma Z),\\
 P_q&=N(x_q),&
 M_q&=r(O_q+i_q I)+N(R_q Z).
 \end{aligned}                                                    \tag{L3}
\]
Use all two-row minors of \([H\ J]\) and of each \([P_q\ M_q]\).
These are the initial matrices of the \emph{integral} restrictions.
In particular \(H\) and \(J\) come from
\(\rho(\tau_{-1})-I,\rho(F_2)-\alpha I\).
For \(r=1\), \(H\) is a projector once its determinant vanishes.
The remaining condition says \((I+H)BH=0\), with \(t\) then
unique, since \(B\) has trace zero. For \(r=0\), \(H\ne0\),
use \(\operatorname{tr}(HB)=0\) instead, by putting \(H\) in
nilpotent normal form. If \(H=0\), a scalar shift of \(B\) with
zero determinant always exists over the algebraic closure.
A projective point supported just on \(t\) is impossible.

\begin{proposition}[Lifting isolated directions]\label{th:isolated}
For the above 431
problem, suppose \(H\) in (L3) spans the four matrix coordinates
as linear forms including \(r,h\). An isolated geometric solution
with \(H\ne0\) at \(r=1\), or an isolated projective solution with
\(H\ne0\) at \(r=h=0\), occurs on a simultaneous-new eigenpoint.
In the second case either original sign can be prescribed. In the
first case the sign is given by \(h\). Nonzero matrix pairs give
the actual lines by (L1) and (L2).
\end{proposition}

\paragraph{Proof.} We include the lifting step because a necessary tangent
condition alone gives no newform. Use the
parameter construction (S5)~(\xref{I.2}{sec:scalar-primes})
and simultaneous new quotient~(\xref{I.2}{th:scalar}).
At 431 no extra ambient variables are needed. Indeed the three
tangents are the sign, the unit and the ordinary mark. The first
two give \(I,n_1\) on dyadic inertia and the third is read by the
mark. Thus the framed dyadic coordinates already surject, and any
extra ambient variables in the parameter construction can be
eliminated by their graph equations. Equivalently use the
three-class presentation~(\xref{I.2}{th:threeclasses})
at 431. After eliminating traces the ambient regular ring has
\(7+6l\) variables over \(\mathbb Z_2\) for fixed added signs.
Its local equations are the indicated minors. The new local
ring before fixing a sign is a tensor product with the sign ring,
so the same global parameter cut after fixing signs is finite flat
by the parameter argument there.

There are \(4+3l\) lifted global equations. They have independent
linear parts. Before fixing the signs, set all added inertia to zero.
On that old quotient the four base equations have independent
linear parts since the base has embedding dimension three and
the local minors have no linear terms. The other \(3l\) equations
specify the three free Frobenius entries at each prime in terms
of the base. The old quadratic for each new mark has no linear
term modulo two at the scalar point (the first trace variation
vanishes by determinant). These old equations can be chosen
independent of the added marks to first order. They lift through
(S5), hence remain independent after fixing those marks. Formal
elimination leaves \(3+3l\) variables over \(\mathbb Z_2\) and
only the local minors, now in power series.

To see the coordinates on this regular ambient ring, use the
trace-zero row argument~(\xref{I.1}{ch:3}).
Conjugation permutes the \(n_i\). Shapiro and Kummer give square
classes in \(K\) modulo the discriminant, the ambiguity of an
infinitesimal change of basis. The level trace removes the
ramified valuation at 431, and the discriminant removes the simple
one. Finite flatness gives units at two. Each added prime allows
three valuation bits. Since \(K\) has class number one, a basis
for this upper bound is \(-1,\eta,z_{qi}\). The class of \(-1\)
is measured by \(u\) at the ramified prime, and the valuation
triples are measured by the inertia matrices. The ordinary mark
adds at most one dimension. The count just obtained gives equality,
so we can use these coordinates, choosing the unit row by a
linear combination of good traces shifted from \(E\). Indeed
all trace rows detect the underlying tangent by absolute
irreducibility. Use the exact \(u\) and lift the remaining
coordinates to the ambient ring.

The constant terms in the linear calculation can be taken from
\(E\bmod4\). Either added sign satisfies the old root equation
there since \(\det(F_q-I)\) is divisible by four. Thus \(E\) with
these marks is a point modulo four, including the new equations
\(U_q^2=1\). The \(E\)-values of the shifted parameters vanish.
Local evaluations at residual identity are unaffected by a basis
change. The \(-1\) row contributes \(I\) on dyadic inertia and
zero on the other displayed arguments. For the constants at two
and at \(q\), apply the Kummer map to the three two-torsion points
with abscissae \(a_i=(y_i^2-1)/4\). Column \(i\) of the divided
matrix in even triples has off-index entries the bits of
\(a_i-a_j\) for \(j\ne i\), with the remaining entry determined
by even sum. Indeed the functions \(X-a_j\) have divisor
\(2(P_j)-2(O)\) and give the pairings of the half-point cocycle
with \(P_j\). This gives the displayed dyadic projector, a scalar
at dyadic Frobenius and \(O_q\) at the odd primes. This proves
(L3), as in the
\hyperref[sup:conductors]{first derivative calculation}.

For precision about the original sign, in the eliminated ambient
ring \(u^2-2u\) is a combination of the minors by the tame
coinvariant line at 431. The coefficient of \(\det H\) is a unit
by comparing \(u^2\) in degree two. The coefficient of \(\det J\)
has zero constant by comparing the square of the mark variable.
The four mixed coefficients have zero constants by comparing the
mark times the four independent entries of \(H\). Here and below
the undivided matrices are meant in ambient identities. No odd
minor uses the mark to first order.

Set \(u=0\) or \(2\). In the first chart substitute 2 times the
new variables for the remaining parameters. In a projective chart
use a nonzero parameter as scale \(a\), substitute \(a\) times
the ratios for the others and impose \(2=ar\) with \(r\) a
variable. Divide the matrices by the scale and the identity by
its square before taking the special fibre. Complete at the
chosen point over an unramified extension containing its coordinates.
These regular ambient charts have dimension \(3+3l\) including
the scale. Impose the odd minors. Using a pivot in divided \(H\),
require just the two columns of divided \(J\) to be proportional to
that pivot column. Then \(\det J=0\) and the mixed minors are
multiples of \(\det H\). The divided identity forces \(\det H=0\)
since its coefficient remains a unit. Thus only two equations
are needed at two.

Each odd determinantal condition costs at most three dimensions,
even at a zero matrix. For instance adjoin eight generic entries
per prime, impose rank at most one on each generic matrix (the
rank-one cone has dimension five), then specialise by eight
equations per prime. The completed quotient has dimension at least
one. Its fibre at scale zero is isolated by hypothesis, so some
component survives inversion of the scale. In the projective
chart it cannot have \(2=0\) generically, since the original
mod-two ring is Artinian and the chosen scale is an original
parameter. Equivalently the chart is finite over the coefficient
DVR because every prime above two contains the scale and its
scale-zero fibre is finite. We get a characteristic-zero point,
and the integral comparison gives the required form. With all
odd pairs nonzero, three pivot equations per odd prime suffice,
so the chart is a finite flat complete intersection. In the
first chart its rank equals the local length of (L3) with fixed
\(h\). Its generic points are reduced since after inverting 2 the
coordinates are determined by the original finite Hecke order
and that order is generically reduced.

\subsection{The line and rank computation}

There is a small global calculation for any of the examples here.
Use variables \(s,x_q\) \emph{afresh} in (L3), with each \(x_q\) an
even triple, and put \(h=r=0\). Read the off-diagonal pairs of
\(H,P_q,M_q\) as the dyadic \([-1]\) coefficient and the two
odd components \(x,y\), respectively. Require the first to lie
in the actual connected line and impose (L1) with the actual
matrices of the form. Take the nullity over its residue field.

Indeed \(V\) is the even summand of the permutation triples.
Projecting square classes to it removes the rational summand.
At 431 an unramified class has trivial valuation at the ramified
prime by restriction to the inertia square, and projection removes
the simple valuation via the rational prime. Equivalently a
norm-one class then has even simple valuation as well. At two we
want unit classes. Outside the indicated primes require even
valuations. Thus by class number one the unit and the two independent
valuation bits per added prime give a basis. For the norm, the
rational sign can be corrected by \(-1\), which disappears under
projection. The real local cohomology vanishes by transvection.
This proves the calculation, including extension to nonbinary
lines. For a solution at \(r=0\) used below all added \(P_q\)
are nonzero, so \(n<e\). At \(r=1\) use the actual leading \(P_q\)
as \(\overline{P/2}\).

\begin{theorem}[The first two scalar primes]\label{th:twoscalar}
At 431 times the indicated
set the following are the exact sets of possible residual Selmer
dimensions. Signs in these tables are \emph{\(U\)} in level order beginning
with 431. Negate every sign for the Atkin--Lehner convention.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Added primes & \(U\) & Dimensions & \(U\) & Dimensions\\
\midrule
41 & \(-+\) & 0,1 & \(++\) & 1\\
41 & \(--\) & 1 & \(+-\) & 0,1,2\\
61 & \(-+\) & 0,1,2 & \(++\) & 1\\
61 & \(--\) & 1 & \(+-\) & 0,1\\
41,61 & \(-++\) & 1 & \(+++\) & 0,1,2\\
41,61 & \(-+-\) & 0,1 & \(++-\) & 1\\
41,61 & \(--+\) & 0,1 & \(+-+\) & 1\\
41,61 & \(---\) & 1 & \(+--\) & 0,1,2\\
\bottomrule
\end{tabular}
\end{center}

Here are all individual single-raise pairs \((W_A,L_q)\) up to
simultaneous coefficient Frobenius. Numbers \(1,2,3\) denote
the lines of \(P_i\). The notation \(x_j\) denotes the slope
with binary polynomial mask \(j\) in the field specified by
the subscript on the pair. For instance \(7\) means a root
\(\zeta\) of \(X^2+X+1\), and \(x_3\) there means slope
\(1+\zeta\). The pair in the last column occurs in every sign row.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
Prime & \(U\) & Other pairs & Common pair\\
\midrule
41 & \(-+\) & \((3,3),(1,2)\) & \((2,2)\)\\
41 & \(++\) & \((x_9,x_{13})_{55}\) & \((2,2)\)\\
41 & \(--\) & \((x_{12},x_{57})_{97}\) & \((2,2)\)\\
41 & \(+-\) & \((1,3),(3,1),(x_3,x_3)_7\) & \((2,2)\)\\
61 & \(-+\) & \((1,3),(2,x_3)_7\) & \((3,x_3)_7\)\\
61 & \(++\) & \((2,3)\) & \((3,x_3)_7\)\\
61 & \(--\) & \((2,2),(2,1),(1,3)\) & \((3,x_3)_7\)\\
61 & \(+-\) & \((2,3)\) & \((3,x_3)_7\)\\
\bottomrule
\end{tabular}
\end{center}

At \(1\,077\,931\) take \(U=(+,-,-)\).
Here are two particular forms specified by their reduction data,
with a common choice of \(\zeta\). Write \(L(t)=\langle(1,t)\rangle\).
Both have \(W_A=L(\zeta)\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}
\toprule
\(r\) & \(s\) & \(x_{41}\) & \(x_{61}\) & \(L_{41},L_{61}\) & Dimension\\
\midrule
1 & 1 & \((0,0,\zeta^2)\) & \((\zeta,0,0)\) & \(3,1\) & 0\\
0 & \(\zeta^2\) & \((1,\zeta^2,\zeta)\) & \((\zeta^2,\zeta,1)\) & \(L(\zeta^2),L(\zeta^2)\) & 1\\
\bottomrule
\end{tabular}
\end{center}

The checker \texttt{check\_scalar\_selmer.py}
prints the joint triples by sign, with \emph{two undecided entries}
specified below. Each row describes individual eigenpoints lifting
the indicated data, without counting conjugates or lifts. The two
ranks just displayed use separate local conditions even though the
residual representations, signs and connected lines agree.
\end{theorem}

\paragraph{Proof and calculation.} Use ordered roots \(7,11,23\) at 41 and
\(12,19,30\) at 61. The checker supplies the generators, certifies
the class and unit inputs and evaluates (L3). For example \(O_{41}=n_2\)
and \(O_{61}=I+n_3\). The inertia entries span as required in the
proposition (besides the two diagonal directions one gets \(n_1\)
and either \(n_2\) or \(n_3\)). In the projective case the second
coordinate at 41 for the single raise, or the last at 61 whenever
present, cannot vanish, by the dimension-zero homogeneous
complement calculation. Normalise that coordinate to one.
The three possibilities for \(x_q\) in level order are
\[
 (010),\qquad(\zeta^2,\zeta,1),\qquad
 (1,\zeta^2,\zeta),(\zeta^2,\zeta,1)
\]
for the single 41, single 61 and joint level respectively. The
corresponding \(s\) are \(0,0,\zeta^2\). For \(r=1\) at fixed
\(h\) the affine lengths are 6 at 61, \(26+2i_{61}\) at the joint
level, and 6 for negative added sign at 41. At 41 with positive
added sign the length is 2 for \(h=0\).

For \(h=1,U_{41}=+1\) there is one affine line
\(s=0,x_{41}=(0,b,0)\), and a disjoint length-five locus with
third coordinate nonzero. The line and its projective limit give
the same lines \(W_A=L_{41}=2\) and dimension one, including at
\(b=0\) where \(M_{41}=n_2\). The pair actually occurs on the
elliptic newform 17671b1. This avoids needing a count of the
other characteristic-zero points on this sign space.

Here are three direct checks with individual integral Tate modules.
The equations come from \href{https://johncremona.github.io/ecdata/}{Cremona's tables}.
Only the equations are used. The checker verifies the conductors,
the signs and the identity of the two-division field using the
abscissa \(a\) below. Modularity gives the corresponding newform.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}
\toprule
Curve & Coefficients & \(8a\) & \(U\) & \(W_A,L_q\) & Dimension\\
\midrule
17671a1 & \(1,1,0,8,-37\) & \(7y^2-3y-8\) & \(-+\) & 3,3 & 0\\
17671b1 & \(1,1,0,13,-32\) & \(7y^2-5y-8\) & \(++\) & 2,2 & 1\\
26291a1 & \(1,0,0,358,-26101\) & \(-13y^2+119y+8\) & \(--\) & 2,2 & 1\\
\bottomrule
\end{tabular}
\end{center}

For the connected line use the same half-point calculation at
\(-1\) as in (L3). At the added prime exactly two abscissae coincide
modulo \(q\). Their difference has valuation one by the discriminant
valuation two. In the half-point calculation tame inertia reads the
valuation parity, so its divided image is the line of the third
point. This gives \(n=e=1\), including the nonsplit example where
the second row of (L1) is essential.

For the other rows all the solutions are isolated and \(H\ne0\).
The checker decomposes the leading ideals into minimal primes,
changes to lexicographic bases on the finite reduced components
and evaluates the matrices in their residue fields. In output
order the columns before the arrow are chart, field modulus mask,
\(s,h,x_{41},x_{61}\) with absent triples zero. Those after it
are \(W_A,L_q\) and the dimension. The two rows with a zero
leading pair at an added prime are as follows.

\begin{itemize}
\item At \(+ - +\), \(r=s=1,\ x_{41}=100,\ x_{61}=000\), we have
  \(W_A=3,L_{41}=1\). The connected and 41 conditions kill the
  global unit and both 41 valuation coordinates. On the two
  remaining coordinates at 61 the two local readings coincide
  and give an isomorphism to the plane. Every possible \(L_{61}\)
  therefore gives dimension one.
\item At \(- - -\), \(r=s=1,\ x_{41}=000,\ x_{61}=100\), we have
  \(W_A=2,L_{61}=1\). Here \(P_{41}/2\) reduces to zero and
  the condition is unramified, again giving dimension one.

\end{itemize}
The first matrices do not determine the missing \(L_q\) in these
rows. One can use \(M_q\) through \(4\pi\) at 61 or \(8\pi\)
at 41 by the trace bound. No higher matrix reading is assumed
in the tables.

\subsubsection{Bounds on the two undecided lines}

One further consequence of the integral equations is accessible
without computing their quadratic coefficients. The missing
\(L_{61}\) is \emph{binary}. In the other row either \(L_{41}=2\),
or \(M_{41}\) is divisible by four. In this last case a nonzero
reduction of \(M_{41}/4\) gives a line over \(\mathbb F_4\).
Here \(M_q\) denotes the undivided operator.

To see this use the \(r=1\) chart. Write \(x_{41}=(a,b,c)\),
\(x_{61}=(d,l,f)\) for its scaled coordinates in the valuation
ring. The matrix entries after division by two are the affine
expressions (L3) plus twice integral series. The same holds for
the preservation equation after eliminating the mark by a pivot.
The error divided by two evaluates residually in \(\mathbb F_2\)
at either of the two binary points, since the ambient elimination
and the pivot are defined over \(\mathbb Z_2\). The mark residue
itself is binary by uniqueness.

For the missing 61 line use deviations
\[
 T=s-1,\qquad A=a-1+c,\qquad B'=b+c,\qquad d,l,f.
\]
Let \(\mu\) be the minimum of their valuations and \(e\).
We can omit the remaining variable \(c\) because changing the
41 triple by a constant triple affects only the 41 inertia
matrix in (L3). Its effect there is scalar. In computing the
mixed minors with the 41 Frobenius matrix it multiplies entries
already vanishing to order \(\mu\). Thus these minors, and
preservation at two, can be read after division by an element
of valuation \(\mu\) (use 2 for \(\mu=e\)). Denote divided
residues by the same letters. The bottom row of the first
41 Frobenius variation must vanish since the pivot is \(n_1\).
Preservation of \(P_3\) for the residual exchange matrix is
stationary to first order in the line, since that matrix has
a repeated eigenvalue. Consequently the three equations are
\[
 T=0,\qquad A+d+f=0,\qquad T+A+B'=0
\]
up to additive binary constants when \(\mu=e\). For the last
equation one can just sum the two off-diagonal variations of
the dyadic Frobenius. The 61 Frobenius variation therefore has
the form
\[
 C+(l+f)(I+n_2)
\]
with \(C=0\) below \(e\), and binary \(C\) of trace one at
\(e\), by \((61-1)/4=15\). Below \(e\), zero determinant forces
\(l=f\). The 61 inertia variation is then \(fI+(d+f)n_1\),
so \(f=0\) and necessarily \(d\ne0\) by minimality. The line
is \(P_1\). At \(e\) put \(t=l+f\). The determinant equation
is \(t^2+(1+C_{12})t+\det C=0\). If \(C_{12}=0\), the two
binary diagonal entries differ and \(\det C=0\). Otherwise
the middle term vanishes. Either way \(t\) is binary, and
trace one supplies a nonzero matrix.

For the missing 41 line take all deviations
\(T=s-1,a,b,c,D=d-1,l,f\) in the minimum with \(e\).
The corresponding divided equations from (L3) are
\[
 l+f=0,\qquad T+l+f=0,\qquad D+l+b+c=f,\qquad
 a+c=0,
\]
again up to binary constants at \(e\). Indeed the first is the
61 inertia determinant, the next two equate the bottom rows of
the variations of the two matrices reducing to \(n_1\), and
the last is preservation at \(P_2\) by the repeated-root
dyadic matrix. Below \(e\) the 41 inertia variation becomes
\(cI+(b+c)n_2\) and the Frobenius variation is
\((b+c+f)(I+n_1)\). Their determinants force \(c=0,\ b=f\ne0\),
giving \(P_2\). At \(e\) we get a binary constant matrix plus
a multiple of \(I+n_1\) for \(M_{41}/4\). Since \(I+n_1\) is
invertible the determinant gives a monic quadratic for that
multiple. This proves the claimed bound whenever the reduction
is nonzero. Its trace is zero since \(41-1=40\), so the argument
at 61 cannot exclude one more division here.

\subsection{Repeating a difference}

\begin{theorem}[Unbounded Selmer gaps with fixed signs]\label{th:fixedsigngaps}
For every \(k\ge1\) there are infinitely many squarefree levels with base
431 and \(2k\) added scalar primes, carrying two congruent new
eigenpoints with \(U_{431}=+1\), every added \(U=-1\) and
connected line \(P_2\), one of Selmer dimension zero and the
other of dimension at least \(k\). At
\(431\cdot61\cdot3837469=100890897479\) the same choices give
dimensions zero and two.
\end{theorem}

\paragraph{Proof.} First we give a prescription that leaves the self-readings
of each new prime free. Compare
\href{https://arxiv.org/pdf/0904.3709\#page=9}{Mazur--Rubin, Lemma 3.5}
on prescribing localisations of global classes. Here both the
dyadic rows and the mutual readings of several generators matter.

Take primes with the data of 61. They split completely in the
normal closure of \(K\), are \(5\bmod8\), have \(O_q=I+n_3\),
\(R_q(\eta)=110\) and the three generators have respective dyadic
residues \(553,553,555\) and norm signs \(-,-,+\). Prescribe
Frobenius equal to that at a fixed place over 61 in the compositum
of the 4-division field, the eighth cyclotomic field, the normal
closures of the ray field of \(K\) of modulus \(8\) times the
ramified prime over 431 times the real place, and of
\(K(\sqrt\eta)\). Order the roots by this place. Equal ray classes
give generators with the stated residues, signs and square
condition at 431. The compositum is unramified at every previous
added prime.

For target \(i\) and source \(j\) take the three columns of
\(R_{q_i}(z_{q_j,t})\), \(1\le t\le3\). For distinct primes we
may prescribe this matrix arbitrarily with all row and column
sums zero. Indeed over the preceding fixed compositum adjoin
square roots of all conjugates of all previously chosen generators.
The action on their signs is additive. At a previous prime inertia
changes exactly the entries of a permutation matrix, by the
valuations of the three generators under the three embeddings,
and vanishes on all other blocks. Conjugate primes give all six
permutations since the normal closure has group \(S_3\).
Their binary span contains every matrix with zero row and column
sums (subtracting permutations gives every two-by-two rectangle).
Any initial lift of the desired Frobenius has row and column
sums all equal: the product over embeddings is \(\pm q_j\)
and the product over generators is \(q_j\) times a unit.
The dyadic residues of the product
divided by \(q_j\) are \(111\) modulo eight, whereas
the only nonsquare norm-positive unit class \(-\eta\) reads
\(573\). Thus the extra unit is square.
The common sum can be toggled by one permutation. Chebotarev
therefore realises all the requested matrices simultaneously.

In the opposite direction the matrices are transposes by quadratic
reciprocity in \(K\). The ramified level contributions vanish,
and the dyadic Hilbert contribution from the last coordinate of
the first two generator types cancels the real contribution.
The same reasoning applies to two distinct generators at the
same prime, with the uniformiser stripped off. The diagonal is
unconstrained by this argument. Column sums for the self matrix
are zero by the norm and \(-1\) square locally. Symmetry gives
zero row sums too. Via \(p\) on the even triples the dot product
becomes the alternating plane pairing \(\langle\ ,\ \rangle\).
Thus the mutual maps on the plane can be arbitrary \(C,C^*\)
and each self map is one of the eight self-adjoint \(R\).
The projection determines the whole matrix with sums zero.

Group the primes into pairs, with zero interactions between
different pairs. For now suppose the two self maps within a pair
are equal to \(R\). Use the table below. A matrix mask has bits
in column order \(11,21,12,22\) starting at the low bit. Put
\(C_{11}=C_{22}=R,C_{12}=C,C_{21}=C^*\) within this pair.
The labels \(a,b\) are vectors \(P_a,P_b\) for the second point.
The last column is a finite quotient length used only for isolation.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
\(R\) & \(C\) & \(a,b\) & Length\\
\midrule
0 & 1 & 2,1 & 4\\
2 & 0 & 1,1 & 4\\
4 & 0 & 2,2 & 4\\
6 & 0 & 1,1 & 16\\
9 & 7 & 2,1 & 2\\
11 & 9 & 1,1 & 2\\
13 & 9 & 2,2 & 2\\
15 & 6 & 1,2 & 6\\
\bottomrule
\end{tabular}
\end{center}

To obtain each required pair, use leaves of a binary tree of
depth eight, one depth for each possible \(R\). For two leaves
prescribe the ordered mutual map from right to left by the row
at their first split. Choose the primes successively as above.
Colour each leaf by its actual self map. If no pair works, at
the first split one child lacks the first colour. Continue inside
that child, discarding one colour at every step. This leaves an
uncoloured leaf, a contradiction. Keep a successful pair and
repeat, making the cross maps to all earlier retained pairs zero.
The last tree can use arbitrarily large primes.

We explain why these prescriptions give forms. Work at \(r=h=1\).
Set \(v_i=p(x_i),\ m_i=\sum_t x_{it}\) and
\[
 N_0(v)=\begin{pmatrix}v_1+v_2&v_1\\v_2&v_1+v_2\end{pmatrix},
 \qquad Q(v)=v_1^2+v_1v_2+v_2^2.
\]
Then \(P_i^{\rm mat}=m_iI+N_0(v_i)\) and
\[
 M_i=I+N_0(w_i),\qquad w_i=(1+s)P_3+\sum_j C_{ij}v_j .
\]
Write \(D'=\sum_i(v_{i1}+v_{i2})\). We have
\(H=\operatorname{diag}(0,1)+s n_1+D'n_3\) and \(B=s n_2\)
up to a scalar. Near \(s=D'=0\) the determinant gives
\(D'(1+s)=0\), then preservation of the image gives \(s^3=0\).
On reduced points we are left with
\[
 Q(w_i)=1,\qquad v_i=m_i w_i.
\]
Indeed \(M_i\) is a nonzero trace-zero nilpotent there and every
trace-zero matrix with image in that line is a multiple of it.
The multiple is \(m_i\) by the unique decomposition into scalar
and \(N_0\) parts. For each pair the four equations
\(Q(w_i)=1,\ \langle v_i,w_i\rangle=0\), at \(s=0\), in the
four entries of the two \(v_i\) give the lengths tabulated above
by polynomial division. In particular there is no moving component.
Take all \(v_i=0\) for the first point and the table vectors
for the second. In the first case \(w_i=P_3,m_i=0\), and in
the second \(w_i=v_i,m_i=1\). Each pair contributes zero to
\(D'\). Both points lift by the proposition, with \(W_A=P_2\).

Finally, at the first point all added conditions are unramified
and the unit fails the connected test. At the second point put
\(a_i=v_i\), and write the ramified Selmer readings as \(t_i a_i\)
and the unit coefficient as \(z\). Since \(\overline{P_i^{\rm mat}/2}\)
in undivided notation is the binary nilpotent with image \(a_i\),
(L1) and the connected condition read
\[
 (I+B')t=zd,\qquad z=d^t t,\qquad
 B'_{ij}=\langle a_i,C_{ij}a_j\rangle,\quad
 d_i=\langle a_i,P_3\rangle .
\]
Here \(d\) is all ones. The two-by-two blocks of \(B'\) are
the exchange matrix for \(R=0,9\) and the identity otherwise.
With \(j>0\) identity blocks one has \(z=0\) and dimension
\(k+j-1\), since the last equation cuts one dimension. With
only exchanges the sum on each pair equals \(z\), giving
\(z=kz\) and dimension \(k+(k\bmod2)\). At 61 and 3837469 the ordered roots at the
second prime are \(1178043,3692197,2804698\). The readings give
\(R=9,C=7\), hence \(d=(1,1)^t\) and the only equation is
\(t_1+t_2=z\). This proves the claimed difference.

\subsection{Replay}

From the extracted archive run

\begin{verbatim}
python3 replay/check_scalar_selmer.py
\end{verbatim}

Python 3.12.3, PARI/GP 2.15.4 and Singular 4.3.2 were used.
The script imports the common field setup of
the connected-line checker \texttt{check\_selmer\_line.py}.
The local field calculations, ideal decompositions, residue-field
eliminations and eight small polynomial cuts are internal checks.
The passage to newforms and the infinite construction use the
proofs above.

\section{Selmer ranks at squarefree levels}\label{ch:17}\label{sec:selmergraph}

At \(431\) a two-vertex test already reads an edge.
Adjacency gives strict dimension zero and nonadjacency gives
two. Even allowing one extra class, the two ranges are disjoint.
The issue is to impose these tests simultaneously.

At base level \(431\), take two primes from the set we will
construct. At the level raised by both, a rank of zero or one
means they are adjacent. A rank of two or three means they are
not. One can use \emph{any} of the qualifying newforms at that
level. This works simultaneously for the pairs of any prescribed
graph, and the same edges determine the two candidate ranks for
every larger subset.

Keep the hypotheses and the split signs \(U_q=+1\) of
Theorem~\ref{th:selmerline}. Write \(b=b_\varnothing\),
\(D=D_\varnothing\) and \(B^\pm=S^\pm(\varnothing)\).
For a finite set \(S\) of primes write \(\Gamma[S]\) for a principal
submatrix and \(\nu\) for nullity over \(\F_2\), with
\(\nu(\varnothing)=0\).

\Needspace{17\baselineskip}
\begin{theorem}[Graphs from Selmer ranks]\label{th:selmergraph}
The set
\[
           \mathcal P=\{q\nmid 2N:\operatorname{Frob}_q
               \text{ is a transvection on } V,\ b_{\{q\}}=b+1\}
\]
has natural density \(2^{-b-3}\) among all primes. It carries a
canonical simple graph with adjacency matrix \(\Gamma\) such that,
for every finite \(S\subset\mathcal P\),
\[
 D_S=D,\qquad
 S^-(S)/B^-\simeq\ker \Gamma[S],\qquad
 \dim_k\operatorname{Sel}_\lambda(A/\Q)
      = b+\nu(\Gamma[S])+\mathbf1_{\{W_A=D\otimes k\}} .
\]
For any \(m\) distinct vertices, every prescribed pattern of
adjacencies to them occurs with relative natural density
\(2^{-m}\) in \(\mathcal P\). In particular every finite or
countable simple graph occurs as an induced subgraph.
\end{theorem}

For \(b=0\) this gives the adjacency nullity itself as the
strict dimension. In general subtract \(b\) from a two-prime
rank to apply the test above. The density is for the next
prime with the earlier vertices fixed.

\paragraph{Relation to other rank constructions.}
Le Hung and Li \cite[Lemmas 8.5--8.7]{III-LHL} arrange an isotropic
new line and zero localisation on the previous Selmer group to
raise the rank. Here we retain a separate class for each prime
and prescribe its localisation at every later prime. We use the
evaluation argument of Mazur and Rubin \cite[Lemma 3.5]{III-MRtwists}.
Graphs also occur in isogeny descent on twists. For example
Feng and Xiong \cite[Lemma 1 and p.~15]{III-FXgraph} count even
partitions using a graph Laplacian. Here deleting a prime just
deletes its row and column. The diagonal is a local quadratic
obstruction fixed before any neighbours are chosen.

We give one matrix for arbitrary subsets of transvection primes.
This extra generality will let us count transitions even after
a prime at which the split line is not isotropic for the original
quadratic form.

Write \(d\) for the nonzero vector of \(D\) and choose \(c\in V\)
independent of \(d\). For a binary line \(L\subset V\) write
\(H_L(S)\) for the group with local condition \(U+[-1]L\) at
two and the odd conditions of \(S^-(S)\). These conditions are
self-dual by the alternating pairing on \(V\) and the Hilbert
symbol. Thus
\(\dim H_L(S)=b_S+\mathbf1_{\{D_S=L\}}\).

\Needspace{16\baselineskip}\phantomsection
\begin{lemma*}[A symmetric matrix with one extra row]\label{lem:selmermatrix}
Choose an auxiliary set \(R\) of \(b\) transvection primes as
in the proof. It can avoid any fixed finite set. There is a symmetric binary
matrix indexed by all transvection primes, and a binary vector
on the same indices. The \(R\)-corner and \(R\)-part are zero.
For finite \(S\) disjoint from \(R\), restrict both to
\(R\cup S\), writing \(M_S,v_S\) for these restrictions. Then
\[
 S^-(S)\simeq\ker\binom{M_S}{v_S^{\rm tr}},\qquad
 S^+(S)\simeq\{(x,t):M_Sx=t v_S\}.
\]
The coefficient of \([-1]\) on the latter is
\((v_S^{\rm tr}x)c+td\). For fixed \(S\), as a fresh transvection
prime varies, the new column including its diagonal and the new
vector entry are jointly uniform in \(\F_2^{b+|S|+2}\) in relative
natural density.
\end{lemma*}

\begin{proof}
\emph{The local coordinates and their distribution.}
At a transvection prime \(q\nmid2N\) let \(f_q,t_q\) be
the nonzero elements of the unramified and split toric lines
in \(H^1(\Q_q,V)\). These form a basis, paired to one by local
Tate duality. Indeed the fixed vector is in the image of
Frobenius minus one, so its unramified character dies, while its
ramified character survives on inertia. Write \(\ell_q\) for
the \(f_q\)-coordinate. On an unramified class it is evaluation
at Frobenius in \(V/(\operatorname{Frob}_q-1)V\simeq\F_2\).

Use the quadratic form \(\mathcal Q_q\) of
\cite[Definition 8.1]{III-LHL}, the Brauer boundary for translation
by \(E[2]\) on the \(X\)-line. Its polar form is the Tate pairing.
The original Kummer condition is totally isotropic
\cite[Remark 8.3]{III-LHL}, so \(\mathcal Q_q(f_q)=0\).
Put \(\delta_q=\mathcal Q_q(t_q)\). We first show that for
\emph{any} finite-dimensional \(C_*\subset H^1(\Q,V)\),
\[
             (\ell_q|_{C_*},\delta_q)
           \quad\text{is uniform on }C_*^\vee\times\F_2
\]
among transvection primes away from the finite ramification set.

Complete the square in a minimal equation for \(E\) to write
\(Y^2=F(X)\) with \(F\) monic cubic. Let \(a\) be its unique
root in \(\Q_q\) and put \(\Delta_q=F'(a)\), a unit.
In the coordinate \(X-a\), translation by \((a,0)\) acts by
\(z\mapsto\Delta_q/z\), as in \cite[proof of Lemma 8.6]{III-LHL}.
Represent \(t_q\) by this point times the quadratic character
of \(q\). The matrix of the involution squares to
\(\Delta_q I\), so the boundary is the cyclic algebra
\((q,\Delta_q)\). Its bit is the nonsquare bit of \(\Delta_q\).

Take a root \(\theta\) of \(F\) in the cubic field and set
\[
       B=\operatorname{Norm}_{K/\Q}F'(\theta)
            =-\operatorname{disc} F,\qquad
       \alpha=B F'(\theta).
\]
The norm \(B^4\) makes \(\alpha\) a class in \(H^1(\Q,V)\).
At a transvection prime it is unramified. In the even-sum
module the coordinate of the fixed letter identifies the
Frobenius coinvariants with \(\F_2\). Thus the degree-one
residue of \(\alpha\) gives
\[
                \delta_q=\ell_q(\alpha)+\chi_B(q)
\]
for the additive quadratic character of \(B\).

Enlarge \(C_*\) by \(\alpha\) if necessary. Over
\(\Q(V)\) restriction of a basis of \(C_*\) cuts out the
full group \(V^{\dim C_*}\). Indeed restriction is injective
since \(H^1(S_3,V)=0\) by the odd rotation subgroup. Its joint
image is an \(S_3\)-submodule. A proper submodule would be
killed by a nonzero equivariant map to \(V\), since a sum of
simple modules is semisimple. Such a map is a binary linear
combination of projections by \(\operatorname{End}_{S_3}V=\F_2\),
contradicting independence.

Here \(B>0\) and \(B\) has square class \(-1\) at \(2\)
since \(F\) splits there. Thus \(\Q(\sqrt B)\) is real
quadratic, whereas the unique quadratic subfield of \(\Q(V)\)
is imaginary. Adjoining \(\sqrt B\) over \(\Q(V)\) is independent
of the preceding extension since \(V^{\dim C_*}\) has no trivial
\(S_3\)-quotient. For each fixed residual reflection its lifts
therefore give uniform evaluations on \(C_*^\vee\) and a
separate fair bit \(\chi_B\). Indeed multiplication by elements
over \(\Q(V)\) translates the cocycle values freely before
passing to coinvariants. The binary evaluations are conjugacy
invariant, so Chebotarev gives the assertion.

\emph{Removing the initial kernel.}
Prescribe the evaluations \(\ell_p\) on \(B^-\) one prime at
a time, using the uniform law above. Choose \(R\) so that they
form a basis of \((B^-)^\vee\), with dual basis \(a_p\) in \(B^-\). Choose \(a_*\in B^+\) with dyadic coefficient \(d\),
subtracting the \(a_p\) as needed to make it zero locally at
\(R\). Now \(H_{\langle c\rangle}(R)=0\). Indeed an element
pairs globally with each \(a_p\) and the only possible local
contribution is its \(t_p\)-coordinate at \(p\). Hence it
vanishes on \(R\) and belongs to
\(H_{\langle c\rangle}(\varnothing)=B^-\), where these
localisations are injective.

For each remaining transvection prime \(q\), enlarge the local
condition at \(q\) from a line to the full plane. The dual group
stays zero and the local factor doubles. Thus the Selmer size
formula \cite[Theorem 2.18]{III-DDT} gives a unique nonzero class \(a_q\).
Its localisation is \(t_q+M_{qq} f_q\). Define \(v_q\) by its
dyadic coefficient \(v_q c\). Pairing with \(a_*\) gives
\(v_q=\ell_q(a_*)\), since the pairing of the two \([-1]\)
directions \(c,d\) is one. Put
\[
       M_{iq}=M_{qi}=\ell_q(a_i)\qquad(i\ne q).
\]
For \(i\notin R\) the two definitions agree by reciprocity
on \(a_i,a_q\). For \(p\in R\) the same pairing gives
\(\operatorname{loc}_p a_q=M_{pq}t_p\).

\emph{Restoring the original conditions.}
At \(R\) we want the unramified lines again. Every class
with the larger condition at two, unrestricted at \(R\cup S\)
and unramified at all other odd primes, is uniquely
\[
                 \sum_{i\in R\cup S} x_i a_i+t a_* .
\]
Indeed subtract the \(a_q\), \(q\in S\), matching its ramification.
The remainder has split localisation at \(R\) after removing
its \(f_p\)-coordinates by the \(a_p\). Subtract \(a_*\) if
necessary to leave dyadic coefficient in \(\langle c\rangle\).
The resulting class belongs to the zero group above.
Each subtraction was forced.
Conversely a combination restores the unramified lines at
\(R\) precisely when its \(t_p\)-coordinates vanish there.
These are the first \(b\) rows of \(M_Sx=t v_S\). The remaining
rows impose the split lines at \(S\). The dyadic coefficient
is as stated. This proves both kernel descriptions.

\emph{Why an earlier diagonal does not bias the next one.}
Let \(\kappa=\mathcal Q_2([-1]c)\). Quadratic reciprocity on
\(a_q\) gives
\[
          M_{qq}=\delta_q+\kappa v_q+
                       \sum_{p\in R}\delta_p M_{pq}.
\]
Indeed the terms at \(q,R,2\) are respectively
\(\delta_q+M_{qq}\), \(\delta_p M_{pq}\), and \(\kappa v_q\),
since \(U\) is totally isotropic and perpendicular to \(U^+\).
All other local values vanish. The classes \(a_i\) for
\(i\in R\cup S\), together with \(a_*\), are independent by
ramification at \(S\) and the basis of \(B^+\). Their
evaluations give exactly the new entries off the diagonal
and the vector bit. Even after fixing them, \(\delta_q\)
is uniform by the first step. This proves the lemma.
\end{proof}

\begin{proof}[Proof of the graph theorem]
A prime \(p\in R\) cannot increase \(b\). Pairing with
\(a_p\) forces the ramified coordinate to vanish. For
\(q\notin R\) the strict kernel has dimension \(b+1\)
exactly when the whole one-prime matrix and its extra row
are zero. Thus in addition to the transvection condition of
density \(1/2\), we impose \(b+2\) zero bits.

On these vertices the auxiliary rows, the vector and the
diagonal vanish identically. The remaining entries give
the asserted graph. They are intrinsic since for a pair the
strict dimension is \(b\) on an edge and \(b+2\) otherwise.
The auxiliary coordinates give precisely \(B^-\), and
\(a_*\) still gives the line \(D\). The new off-diagonal
entries against any \(m\) previous vertices remain independent
fair bits. Choosing vertices successively in any enumeration
realises the desired induced graph.
\end{proof}

\paragraph{All ranks in pairs.}
An infinite edgeless graph now gives \(b_S=b+|S|\) and \(D_S=D\)
simultaneously for all finite subsets. More generally every
\(n\ge0\) occurs as \(b_Q\) with \(D_Q=D\) at infinitely many
levels. For \(n\ge b\) take \(n-b\) isolated vertices and
arbitrarily many disjoint edges. For \(n<b\) start with those
edges alone and lower the minimum one step at a time.
When \(b_Q>0\), choose a nonzero strict class. Its restriction
over \(\Q(V)\) surjects onto \(V\) by the same evaluation
argument. Choose a fresh transvection prime detecting it.
For each binary line \(D'\subset V\) impose \(U+[-1]D'\)
at two. These three conditions are self-dual by the alternating
pairing on \(V\) and the Hilbert symbol. All three groups contain
the detected class. Each dimension therefore drops by one on
imposing the new split line \cite[Lemma 7.1(2)]{III-LHL}.
The minimum drops and the unique maximising line stays fixed.
Thus every specified newform at the resulting levels has rank
\(n\) or \(n+1\).

\Needspace{17\baselineskip}
\paragraph{A four-cycle at \(431\).}\label{par:selmercycle}
In \(K=\Q(y)\), \(y^3-y-8=0\), take \(u=13-6y\) as above.
Here \(b=0\) and \(B^+=\langle u\rangle\). At each prime in
the table \(u\) is a square at the degree-two place. Put
\(z_q=q w_q u^{e_q}\). Each integral \(w_q\) has norm \(q\),
so \(z_q\) has square norm and valuations \(2,1\) at the
degree-one and degree-two places. Its three dyadic residues
put it in the strict condition. Thus it represents \(a_q\).
\[
\begin{array}{c|r|c|c|c}
 q&w_q&e_q&z_q\bmod8&M_{\cdot q}\\ \hline
 73 &9-4y&0&155&0101\\
 79 &2y+3&1&155&1010\\
 239&2y^2+2y-13&0&515&0101\\
 743&4y+7&0&155&1010
\end{array}
\qquad
\vcenter{\hbox{\begin{tikzpicture}[x=1.6cm,y=1.12cm,
every node/.style={fill=white,inner sep=2pt}]
\draw[ink,thick] (0,1) -- (1,1) -- (1,0) -- (0,0) -- cycle;
\node at (0,1) {\(73\)}; \node at (1,1) {\(79\)};
\node at (1,0) {\(239\)}; \node at (0,0) {\(743\)};
\end{tikzpicture}}}
\]
To read row \(p\) of column \(q\), test \(z_q\) for nonsquareness
at the degree-two place of \(p\), dividing first by \(p\) if
\(p=q\). Indeed the toric line restricts from rational square
classes there, so removing the uniformiser leaves a square on
that line. The four columns give the cycle
\(73,79,239,743,73\). The nullities are one for singletons
and triples, zero for edges, two for opposite pairs and two
for the whole cycle. Thus the full level gives rank two or
three. The script \texttt{check\_selmer\_line.py} also counts
the strict classes directly for all sixteen subsets and checks
a nonzero diagonal at \(7\).

\phantomsection\label{route:graph}

\subsection{Successive prime selection}\label{sec:selmerlaw}

We now allow every transvection prime, including those which
change the global line. Keep the hypotheses of
Theorem~\ref{th:selmerline}. Given a finite prefix \(Q\), take
relative natural density among fresh transvection primes
\(q\nmid2N\). For several steps use iterated density. Average
over the last prime with its predecessors fixed, take its cutoff
to infinity, then do the same for the preceding prime and work
backwards. One may require increasing primes. This is a law on
sequences of levels. It assigns no weights to eigenforms within
a level. The \hyperref[lem:selmermatrix]{matrix lemma} gives
a single model for all subsets of a finite list. Starting with
the zero auxiliary corner and vector, append independent fair
bits at each step and restrict to the desired indices.

\Needspace{20\baselineskip}
\begin{theorem}[The strict dimension and the global line]\label{th:selmerlaw}
Under successive relative natural densities among transvection primes, the pairs \((b_Q,D_Q)\) form a Markov
chain. At \(b_Q=j\) the next strict dimension has law
\[
\begin{array}{c|ccc}
       &j-1&j&j+1\\ \hline
 \Pr   &1-2^{-j}&3\cdot2^{-j-2}&2^{-j-2}.
\end{array}
\]
On a change of dimension the line stays fixed. On a hold it is
uniform over the three binary lines, including the previous one.

Starting at any fixed prefix, the limiting law is the product
of the uniform law on lines and
\[
 \boxed{\displaystyle
 \pi_j=\prod_{i=2}^{\infty}(1+2^{-i})^{-1}
                  \frac{2^{-j}}{\prod_{i=1}^{j}(2^i-1)}
 \qquad(j\ge0).}
\]
After \(t\) steps from dimension \(b_0\) the joint total variation
error is \(O((1+2^{b_0})2^{-t})\). The expected size of the strict
group is \(3/2+(2^{b_0}-3/2)2^{-t}\).
\end{theorem}

\begin{proof}
\emph{Three nullities at a fixed level.}
In the \hyperref[lem:selmermatrix]{matrix lemma} choose \(R\)
disjoint from the prefix \(Q\). Write \(M=M_Q,\ v=v_Q\).
The three choices for the dyadic line \(L\) give the following
matrices, each of nullity \(h_L=\dim H_L(Q)\).
\[
 \begin{array}{c|c|c}
  L & \text{condition on }(x,t) & \text{matrix}\\ \hline
  \langle c\rangle & t=0 & M\\
  \langle c+d\rangle & t=v^{\rm tr}x & M+vv^{\rm tr}\\
  \langle d\rangle & v^{\rm tr}x=0 &
     \left(\begin{smallmatrix}M&v\\v^{\rm tr}&0\end{smallmatrix}\right)
 \end{array}
\]
Two nullities equal \(j\). The unique maximum \(j+1\) identifies
\(D_Q\).

Write the new column of \(M\) as \((w,z)\), and let \(e\)
be the new entry of \(v\). The three matrices acquire symmetric
borders with column and diagonal
\[
 (w,z),\qquad(w+ev,z+e),\qquad ((w,e),z)
\]
after reordering. Each border separately is uniform. Their
dependence will determine the line.

For a symmetric matrix of nullity \(h\) a uniform border gives
a drop with probability \(1-2^{-h}\). This happens precisely
when the column pairs nontrivially with the kernel. Otherwise
it is in the image. Subtracting a suitable combination of the
old columns and the same combination of rows leaves a single
fair diagonal bit, giving a hold or a rise equally often.
In particular the probability of a rise is \(2^{-h-1}\).

\emph{Combining the three tests.}
All three borders restrict to \(w\) on the strict kernel
\(\ker M\cap v^\perp\), embedded by \(x\mapsto(x,0)\) for the
third matrix. With probability \(1-2^{-j}\) this functional is
nonzero. All three nullities then drop and the line stays fixed.
Otherwise the two smaller nullities cannot drop, since their
kernels are exactly the strict kernel.

The new triple must again consist of two equal minima and a
unique maximum one higher. Thus a rise of the maximum at its
old line forces all three nullities to rise. This has probability
\(2^{-j-2}\). Each smaller nullity rises with probability
\(2^{-j-1}\). Subtract the common rise and we obtain \(2^{-j-2}\)
for a switch to each of the other lines. This leaves \(2^{-j-2}\)
for a hold with the same line. The calculation applies at every
fixed prefix, so iterating the prime averages gives the chain.

\emph{Limit and rate.}
Detailed balance gives
\(\pi_{j+1}/\pi_j=1/(2(2^{j+1}-1))\).
The generating function after normalisation is
\[
                 \sum_{j\ge0}\pi_j s^j
          =\prod_{i\ge2}\frac{1+s2^{-i}}{1+2^{-i}} .
\]
Indeed replacing \(s\) by \(2s\) multiplies the product by
\(1+s/2\), giving the same coefficient recursion. At \(s=2\)
the value is \(3/2\). The transition sends the function \(2^j\)
to \(2^{j-1}+3/4\), proving the finite-time expectation.

Couple two dimensions by the same uniform quantile at each step.
This preserves order since the chance of rising from \(j\)
is at most that of staying at or above \(j+1\) from \(j+1\).
Thus the expected distance \(|2^i-2^j|\) halves at every step.
Starting one chain in stationarity bounds the dimension error by
\(2^{-t}(2^{b_0}+3/2)\). For the line, the first hold makes it
uniform even conditional on the dimension path. Removing the
hold term from the transition sends \(2^j\) to \(2^{j-1}\),
so the probability of no hold is at most \(2^{b_0-t}\).
Adding these bounds proves joint convergence.
\end{proof}

\paragraph{Which rank has this law?}
For \(b_Q\) from zero to four the limiting percentages
are \(62.9134,\allowbreak 31.4567,\allowbreak 5.2428,\allowbreak 0.3745,\allowbreak 0.0125\), respectively.
For a fixed binary line \(L\) the limiting mass of \(h_L=j\)
is \((2\pi_j+\pi_{j-1})/3\), with \(\pi_{-1}=0\).
The first law describes the lower endpoint of the two possible ranks for
all the split-sign forms at that level. For example, on a set
of limiting mass \(\pi_0\) every such form has rank at most one.
The fixed-line law describes a prescribed local condition.
Theorem~\ref{th:selmerline} uses the connected line of the
actual eigenpoint, which can vary with the level and the form.
Theorem~\ref{th:conductorlaw} gives the strict law in conductor order. Corollary~\ref{cor:actualranks}
shows why the lines are dependent on the negative sign at \(431\).
For a positive-sign selection, Theorem~\ref{th:parityfrequency}
gives finite ranks zero, one and two in proportions \(8:10:1\)
on a family specified by two dyadic readings.

\paragraph{Comparison.}
Klagsbrun, Mazur and Rubin \cite[Theorem A and Definition 2.1]{III-KMRmarkov}
use a parity-reversing transition in their model for quadratic
twists. Here the diagonal bit allows a hold even for one fixed
line. The transition for \(h_L\) agrees numerically with
\cite[(5.2)]{III-ShuCM} at \(q=2,\epsilon=1\), in a paper on CM
twists. Its limiting law is the symmetric matrix law of
\cite[(20) and Theorem 4.1]{III-FGmatrix}. The strict transition
corresponds formally to \(\epsilon=2\) in the same expression,
outside the two cases of \cite[Theorem 5.7]{III-ShuCM}. The extra
row and the line calculation here account for the difference.

\paragraph{Direct count at \(431\).}
The option \texttt{-{}-transitions} of \texttt{check\_selmer\_line.py}
runs through the transvection primes below \(10^5\), omitting
the prefix. The middle columns count holds by the resulting
line \(\langle P_i\rangle\) of Section~\ref{sec:selmerline}.
\[
\begin{array}{c|cc|r|rrr|r}
 Q&b_Q&i\ (D_Q)&-1&1&2&3&+1\\ \hline
 \varnothing&0&1&0&1204&1153&1220&1215\\
 \{7\}&0&1&0&1205&1204&1169&1213\\
 \{73\}&1&1&2388&602&585&620&596\\
 \{73,239\}&2&1&3578&303&294&317&298\\
 \{7,13\}&0&2&0&1223&1186&1188&1193
\end{array}
\]
The last row includes a nonzero diagonal and a change of line.
For each set of primes use the norm-one unit and one class
\(q w_q\) per prime as in the four-cycle, without imposing
dyadic conditions on the generators. These span the candidates
by class number one and the valuation parities. Take the kernel
of the odd local tests, then read the image and kernel of the
dyadic bits on it. This count uses no transition probabilities.

\subsection{Rank-zero twists and Tate--Shafarevich groups}\label{ch:18}\label{sec:sha}

\subsubsection{Central values with bounded extra ramification}

A large Selmer group might consist entirely of rational points.
We first prescribe many classes at a squarefree level, then
make the Mordell--Weil group finite by twisting. The key is to
bound the number of primes in the second step independently
of the first level. Each new twist prime can cost at most two
dimensions, however large the coefficient field is.

Keep the hypotheses of Theorem~\ref{th:selmerline}, write
\(M=N\prod_{q\in Q}q\), and write \(A^{(d)}\) for the quadratic
twist by the fundamental discriminant \(d\). Use classical
normalisation, with centre \(1\), except in the analytic
calculation below.

\Needspace{17\baselineskip}
\begin{theorem}[Rank zero after bounded extra ramification]\label{th:sharaise}
For every qualifying newform at \(M\) with \(U_q=1\) for
\(q\in Q\), there are infinitely many negative \(d\) coprime
to \(2M\), with at most five prime factors, such that
\[
 L(A^{(d)},1)\ne0,\qquad
 \operatorname{rank} A^{(d)}(\Q)=0,\qquad
 \dim_k\Sha(A^{(d)}/\Q)[\lambda]\ \ge\ b_Q-2\omega(|d|).
\]
The entire Tate--Shafarevich group is finite. The newform has
level \(Md^2\) after twisting, with the same residual
representation and the same signs at \(Q\). The choice of \(d\)
may depend on the form.

In particular, above \(431\), for each \(n\ge1\) we may prescribe
\(n+10\) transvection primes at exponent one with split signs
and obtain
\(\dim_k\Sha[\lambda]\ge n\), with at most five further primes
at exponent two. Here the prescribed primes can be chosen as any
edgeless set of that size in Theorem~\ref{th:selmergraph}.
\end{theorem}

The five-prime bound uses two preprints, the twisted first
moment of Hamdar and Leung \cite[Lemma 2.1]{III-HLmoment} and the
weighting argument of Hua \cite[\S4]{III-HuaFive}. For elliptic
curves we give a variant using the earlier theorem of Hua and
Huang below.

\Needspace{10\baselineskip}
\phantomsection
\begin{lemma*}[Five auxiliary primes]\label{lem:shasieve}
Let \(f\) be a primitive weight-two form of level \(M\) and
trivial character. Fix a reduced class \(a\bmod H\), where
\(H=\operatorname{lcm}(8,M)\), with \(a\equiv1\bmod8\), such
that the negative fundamental discriminants \(d\equiv a\bmod H\)
give root number \(+1\). For all sufficiently large \(X\) there is
such a \(d\) with \(X\le |d|\le2X\), \(\omega(|d|)\le5\) and
\(L(f\otimes\chi_d,1)\ne0\).
\end{lemma*}

\begin{proof}
Use unitary normalisation in this proof. Take a nonnegative
smooth weight \(\Phi\) supported inside \((1,2)\) with positive
integral. On the indicated discriminants set
\(a_d=L(1/2,f\otimes\chi_d)\Phi(|d|/X)\).
These weights are nonnegative by Lapid and Rallis
\cite[Theorem 1]{III-Lapid}, since the twist has trivial central
character. For squarefree \(m\) prime to \(H\), insert
\(\mathbf1_{m\mid d}=\sum_{h\mid m}\mu(h)\chi_d(h^2)\).
Applying \cite[(2.2)--(2.7)]{III-HLmoment} with \(r=0,\ u=h^2\)
gives
\[
 \sum_{d:\,m\mid d} a_d = C_f X g(m)+r_m,\qquad
 |r_m|\ll_{\epsilon,f,\Phi,H} X^{1/2+\epsilon}m^{1+3\epsilon}.
\]
Here \(C_f>0\) depends also on the class and weight, \(g\) is
multiplicative, and, for \(p\nmid H\),
\[
 B_p=(1+1/p)^2-\lambda_f(p)^2/p,\qquad
 g(p)=1-\frac{1+1/p}{1+1/p+B_p/p}
     =\frac{B_p}{p+1+B_p}.
\]
The squarefree part of \(u\) is one. Summing
\((Xh^2)^{1/2+\epsilon}\) over \(h\mid m\) gives the stated error.
Ramanujan gives \(0<g(p)<1\) and \(g(p)=1/p+O(p^{-2})\).
For \(D=X^{0.249}\) and \(0<\epsilon\le10^{-3}\) we have
\(\sum_{m\le D}|r_m|\ll X^{0.998+1.747\epsilon}=o(X/\log X)\).

Here are details of the sieve step adapted from
\cite[\S4]{III-HuaFive}. Put \(z=D^{1/5}\), \(v=3.99\), \(y=z^v\).
Let \(S\) be the mass with no prime below \(z\), and \(S_p\)
the part of this mass divisible by \(p\). Put
\(V(w)=\prod_{\ell<w,\ \ell\nmid H}(1-g(\ell))\).
The estimate on \(g\) and Mertens' theorem give the dimension-one
product condition and \(V(w)\sim C/\log w\).
Use the linear sieve in \cite[Lemma 2.4]{III-HHtwist}, with lower
and upper functions \(f_0,F_0\). At levels \(D\) and \(D/p\)
respectively it gives
\[
 \begin{aligned}
 S &\ge C_f XV(z)(f_0(5)+o(1)),\\
 \sum_{z\le p<y}(1-\log p/\log y)S_p
 &\le C_f XV(z)(I(v)+o(1)),\\
 I(v)&=\int_1^v(1-t/v) F_0(5-t)\frac{dt}{t}.
 \end{aligned}
\]
For the upper bound each remainder \(r_{pm}\) occurs at most
once since \(m\) has all primes below \(z\). If
\(s=\log(D/p)/\log z<2\), sift only to \((D/p)^{1/2}\).
The ratio of the two products is \(2/s+o(1)\), giving
\(2F_0(2)/s=F_0(s)\). These estimates are uniform since
\(s\ge5-v>1\). Partial summation over \(p\) gives the integral.

For clarity, with \(C_0=2e^\gamma\) the sieve equations give
\(F_0(t)=C_0/t\) for \(1<t\le3\), \(F_0(t)\le C_0/3\)
for \(3\le t\le4\), and \(5f_0(5)\ge C_0\log4\).
The middle bound follows by integrating
\((tF_0(t))'=C_0\log(t-2)/(t-1)\le C_0/3\).
Splitting the integral at two gives
\[
 I(v)\le I(4)\le C_0\left(\tfrac8{15}\log2-\tfrac1{12}
             -\tfrac1{20}\log3\right)<\tfrac67 f_0(5).
\]
Thus some sifted \(d\) of positive weight has
\(\sum_{p\mid d,\,p<y}(1-\log p/\log y)<6/7\).
Six or more prime factors would give a sum at least
\(6-\log(2X)/\log y>6/7\) for large \(X\).
\end{proof}

\begin{proof}[Proof of the rank-zero theorem]
Choose \(a\) to be one at \(8\) and at every prime of \(Q\).
At the primes of \(N\) prescribe the quadratic symbols so that
the sign \(w(f)\chi_d(-M)\) is positive. One prime factor
of the squarefree \(N>1\) suffices. Apply the
\hyperref[lem:shasieve]{five-prime lemma}. At each prime of
\(d\) the unramified two-dimensional representation acquires
nontrivial tame scalar inertia, of conductor exponent two.
All other conductor exponents are unchanged. Quadratic twisting
acts trivially on the residual representation, and the twist
is locally trivial at \(2\) and \(Q\).

\emph{From nonvanishing to finiteness.}
Nonvanishing holds for every coefficient conjugate. To see this,
on the modular curve of the twisted level project the rational
relative path from \(0\) to \(i\infty\) to the eigensystem of
the twisted newform. The projection is in absolute homology
since at good primes \(\ell\) congruent to one modulo the level
the cusp boundary has eigenvalue \(1+\ell\). The path is fixed
by complex conjugation. In absolute plus homology this eigenspace
is one-dimensional by multiplicity one and Eichler--Shimura,
and integration of the corresponding differential is nonzero
on a generator. By equivariance and the Mellin integral, the path has
nonzero projection exactly when the central value is nonzero. The Hecke
operators on the relative space are rational, so the conjugate
projections vanish together. This gives \(L(A^{(d)},1)\ne0\).

The twisted newform gives a surjection from \(J_1(Md^2)\)
through \(J_0(Md^2)\) onto \(B=A^{(d)}\), composing with a
\(\Q\)-isogeny if necessary. Take the trivial extension and
character in Kato \cite[Corollary 14.3(1--2)]{III-KatoSha}.
Both \(B(\Q)\) and the usual Selmer group are finite. The
latter is the sum over \emph{all} primes by his \S14.1, so
the Kummer sequence
\[
  0\longrightarrow B(\Q)\otimes\Q/\Z
   \longrightarrow\operatorname{Sel}(\Q,B)
   \longrightarrow\Sha(B/\Q)\longrightarrow0
\]
gives finiteness also at \(2\). Kato credits Kolyvagin and
Logachev for this \(J_0\) case over \(\Q\) (p.~236).

\emph{Which classes survive?}
Start with the strict group \(S^-(Q)\otimes k\) of
Theorem~\ref{th:selmerline} inside the common residual cohomology.
The twist is locally trivial at \(2\) and \(Q\). At \(p\mid N\)
it is unramified, so the torus still supplies the entire line of
inertia invariants. By the local Kummer argument in
Section~\xref{II}{sec:connected}, the condition remains unramified,
as it is at the other good odd primes. At each \(p\mid d\)
impose zero localisation. The cost is at most
\[
 \dim_k H^1_{\rm ur}(\Q_p,V_k)=
 \dim_k V_k/(\operatorname{Frob}_p-1)V_k\le2 .
\]
This leaves a subspace of the twisted Selmer group.
The map from this Selmer group to \(\Sha[\lambda]\) is an isomorphism.
Indeed the rational points are finite with no \(\lambda\)-torsion
by irreducibility, so their \(\lambda\)-completion is zero.
Equivalently take the \(\lambda\)-part of the Kummer sequence
for an endomorphism of valuation one there. In particular
the surviving classes are specified by an injection
\[
 \ker\left(S^-(Q)\longrightarrow
       \bigoplus_{p\mid d} H^1_{\rm ur}(\Q_p,V)\right)\otimes_{\F_2} k
 \lhook\joinrel\longrightarrow \Sha(A^{(d)}/\Q)[\lambda].
\]
Finally choose an edgeless set by Theorem~\ref{th:selmergraph}.
Theorem C (Volume I, paper~2) supplies the forms before twisting.
\end{proof}

\paragraph{What is specific to raising the level?}
Varying the squarefree part \(M\) gives systems which cannot all
be quadratic twists of a single form. At a new prime of \(M\)
the Steinberg monodromy is nonzero, and twisting an unramified
representation cannot create it. The bounded loss applies to
\emph{each} split-sign form at the chosen squarefree level.
It gives no nonvanishing assertion at \(M\) itself.

For the elliptic curve \(E=[1,-1,1,-9,-8]\) at \(431\), Smith's
distribution already gives rank-zero twists with arbitrarily large
\(\Sha[2]\) \cite[Assumption 1.1(1), Definition 1.4 and Theorem 1.5]{III-SmithSha}.
Indeed \(E(\Q)[2]=0\), and the same holds for every twist.
For each \(m\), the transition from \(2m\) to zero has positive
mass since a nonsingular alternating matrix of size \(2m\) exists.
Thus the \(2^\infty\)-Selmer corank is zero on this event, giving
Mordell--Weil rank zero and \(\dim_{\F_2}\Sha[2]=2m\) by Kummer.
Analytic rank zero also follows using the separate converse
\cite[Theorem 1.1]{III-GoldfeldSha}. We give a direct argument
that prescribes the initial primes and retains specified classes.

\Needspace{12\baselineskip}
\begin{corollary}[An elliptic family at \(431\)]\label{cor:shaell}
Let \(E=[1,-1,1,-9,-8]\). For \(n\ge1\), take any edgeless set
\(Q\) of \(n+40\) vertices and its signed product \(D\equiv1\bmod4\).
There are infinitely many fundamental discriminants
\(d'\equiv1\pmod{8\cdot431D^2}\)
with at most twenty prime factors for which \(E^{(Dd')}\) has
analytic and algebraic rank zero. The classes in \(S^-(Q)\)
vanishing locally at every prime of \(d'\) inject into
\(\Sha(E^{(Dd')}/\Q)[2]\), giving dimension at least \(n\).
\end{corollary}

\begin{proof}
We show that all strict classes are
Selmer classes of \(E^{(D)}\). At a vertex \(q\) the split
line \(t_q\) has \(\mathcal Q_q(t_q)=0\) by the
\hyperref[lem:selmermatrix]{matrix lemma}. The Kummer line of
a ramified quadratic twist is transverse to the unramified
one \cite[Lemma 2.11]{III-MRtwists}, and isotropic for the same
quadratic form \cite[Lemmas 5.2 and 5.4]{III-KMRsha}. Indeed
\([-1]\) acts trivially on the \(X\)-line, so twisting
preserves the Brauer boundary. The only other candidate
\(t_q+f_q\) has value one. At \(431\) the discriminant valuation
is odd, so the unramified twist leaves the Kummer condition
unchanged \cite[Lemma 2.10]{III-MRtwists}. At \(2\) the twist is
unramified and has good ordinary reduction, so its Kummer
condition contains \(U\). This proves the assertion. If
\(D\equiv1\bmod8\), even the connected line is unchanged.

Apply the published theorem of Hua and Huang \cite[Theorem 1.1]{III-HHtwist} to the fixed
curve \(E^{(D)}\) of conductor \(431D^2\). Choose the next
discriminant to be one modulo \(8\cdot431D^2\), with sign
chosen to give root number \(+1\). Their result gives
infinitely many such twists with nonzero central value and at
most twenty prime factors. As in the preceding proof, Kato gives
rank zero, and imposing zero at the new primes costs at most
forty of the \(n+40\) strict dimensions. Only the central-value
theorem of Hua and Huang is used, independently of their
application assuming BSD.
\end{proof}

\Needspace{21\baselineskip}
\paragraph{Explicit classes at two pairs of primes.}
For a numerical example it is possible to dispense with
the sieve. We give one squarefree level and one twist, with
two independent classes specified in the same cubic field.

\begin{proposition}[Two central values]\label{prop:shacert}
Both curves below have rank
zero and \(\Sha[2]\simeq(\Z/2)^2\).
\[
\begin{array}{c|c|c}
\text{curve}&\text{conductor}&\text{bounds on } L(1)\\ \hline
 [1,-142,1,-263892,-41639165]&431\cdot1327\cdot2963
        &(6.69719,6.69720)\\
 E^{(-79\cdot113)}&431\cdot79^2\cdot113^2
        &(0.90187,0.90188)
\end{array}
\]
Identify both residual modules with the even-sum module for
\(K=\Q(y)\), \(y^3-y-8=0\). Under the Kummer isomorphism
a basis in each case is given by the two classes \(z_q=q w_q\)
from the corresponding row.
\[
\begin{array}{c|c|c}
 (p,q)& w_p&w_q\\\hline
 (1327,2963)&8y^2+16y+31&-2y^2+6y+7\\
 (79,113)&-12y^2+8y+39&2y^2-14y+21
\end{array}
\]
\end{proposition}

\begin{proof}
In the notation of the four-cycle, for each pair the two
singleton states are \((1,\langle P_1\rangle)\) and the pair
state is \((2,\langle P_1\rangle)\), computed by the cubic
descent of \S\ref{sec:selmerlaw}.
More explicitly \(\operatorname{Norm} w_q=q\), and \(z_q\)
has valuations two and one above \(q\) in order of residue
degree. Thus its norm is a square and the two classes are
independent by the odd valuations. Each is one modulo four at
all three dyadic places. At the two primes in its row the
degree-two residue is a square after stripping the uniformiser
at its own prime. These are precisely the odd split tests in
the four-cycle calculation. This identifies the strict basis.

For the first curve
the discriminant is \(-431(1327\cdot2963)^2\) and the three
multiplicative primes are split. A division root is
\((567y^2+1165y)/8\) for \(y^3-y-8=0\). Its three valuations
are \(0,0,-2\), giving connected line \(\langle P_3\rangle\).
Theorem~\ref{th:selmerline} gives Selmer dimension two.
For the second curve the preceding twist argument applies with
\(-79\cdot113\equiv1\bmod8\), so its connected line is still
\(\langle P_2\rangle\) and the rank is again two.
At the squarefree level \(431\cdot79\cdot113=3847537\) the
same two classes give the strict basis. We have no certificate
of central nonvanishing at that level.

Both root numbers are \(+1\). For conductor \(C\), put
\(x=\exp(-2\pi/\sqrt C)\) and \(B=4\lfloor\sqrt C\rfloor\).
Splitting the Mellin integral at \(1/\sqrt C\) gives
\[
 \left|L(1)-2\sum_{m=1}^B a_m x^m/m\right|
 \le 4x^{B+1}/(1-x),
\]
since \(|a_m|\le\sqrt m\,\tau(m)\le2m\).
The \texttt{-{}-sha} option of \texttt{check\_selmer\_line.py}
uses exact coefficients through \(164664\) and \(741316\),
respectively. It encloses \(\pi\) by Machin's formula with
32 and 33 arctangent terms, bounds the exponential by Taylor
polynomials of degrees five and six, and rounds each power
and summand outwards on a \(2^{-96}\) grid. The intervals in
the statement include the tails. Kato and Kummer theory now
give the result.
\end{proof}

\subsection{Finite Selmer parity and the depth of inertia}\label{ch:19}\label{sec:finiteparity}

Above \(431\), at the three added primes \(13,31,43\), the
connected line equals the global line exactly on the forms of
negative root number. At \(37\) the lines also agree on three of the
five positive-sign eigenlines. We explain both outcomes by
the depth to which inertia at the added prime is trivial.
Here \(w(f)\) is the sign of the individual newform.

Keep the notation of Theorem~\ref{th:selmerline}. Write
\(S_\infty=\operatorname{Sel}_{\lambda^\infty}(A/\Q)\),
\(r_\lambda=\operatorname{corank}_{\cO} S_\infty\) and
\(X_\lambda=S_\infty/(S_\infty)_{\rm div}\).
By Kummer theory this last group is also the quotient of
\(\Sha(A/\Q)[\lambda^\infty]\) by its divisible subgroup.
There are no nonzero rational \(\lambda\)-torsion points. Thus
\(\operatorname{Sel}_\lambda=S_\infty[\pi]\) by the Kummer
sequences, and
\[
 b_Q+\mathbf1_{\{W_A=D_Q\otimes k\}}
       = r_\lambda+\dim_k X_\lambda[\pi],
 \qquad (-1)^{r_\lambda}=w(f).
\]
The second equality is already a theorem of Nekov\'a\v r
\cite[(12.1.4.2) and Theorem 12.2.3(1)]{III-NekParity}.
Take \(p=2\), trivial twist and all base fields \(\Q\).
The degree of the base is odd and our form is ordinary.
Thus finite parity holds exactly when \(\dim_k X_\lambda[\pi]\)
is even.
The relative result of Garai, Jha and Shekhar
\cite[Theorem 1.4]{III-GJSpar} assumes odd \(p\) and matching
residual ordinary quotients. The question here is what
happens to \emph{finite} Selmer parity at \(2\).

At \(2\), even a principal polarisation need not give an alternating
Cassels--Tate pairing. Poonen and Stoll
\cite[Theorem 5 and Corollary 7]{III-PoonenStoll} describe the obstruction.
For our coefficient lattices we use the Tate-module version of
Morgan and Smith \cite[Definition 1.6 and Theorem 1.7]{III-MSct}.
Li \cite[Remark 3.4]{III-LiParity} already gives a modular
surface at level \(65\) with odd \(\lambda\)-torsion dimension
in \(\Sha\) over \(\Q\). His Theorem 3.3 concerns quadratic
base change. Here we compute the correction over \(\Q\)
from a local inertia entry.

Now take \(E=[1,0,0,0,-1]\) of conductor \(431\), and \(q\)
eligible in Theorem~\xref{I.1}{th:raised431}. Take any newform in
this block at \(431q\) with \(U_q=1\). Put \(T=T_\lambda A\)
and \(e=v_\pi(2)\), and let
\[
 d=\max\{0\le a\le e:\ I_q\text{ acts trivially on }T/\pi^aT\}.
\]
Thus \(d=e\) tests the lattice modulo \(2\), which can contain
more information than the residual representation.

\Needspace{16\baselineskip}
\begin{theorem}[Finite parity at a split raise]\label{th:finiteparity}
Here \(b_{\{q\}}=0\) and \(w(f)=W_{431}\). We have
\[
\begin{array}{c|c|c|c|c}
 w(f)& W_A=D_{\{q\}}\otimes k&
 \dim_k\operatorname{Sel}_\lambda&r_\lambda&X_\lambda\\ \hline
 -1&\text{yes}&1&1&0\\
 +1,\ d=e&\text{no}&0&0&0\\
 +1,\ d<e&\text{yes}&1&0&\cO/\pi^{e-d}
\end{array}
\]
On using \cite[Theorem 1.1]{III-OAIsha}, the negative row has
coefficient rank one and trivial primary group.
In both positive rows \(A(\Q)\) is finite and \(X_\lambda\)
is the entire \(\lambda\)-primary Tate--Shafarevich group.
For the unequal pair of residues \(1,5\) in
Theorem~\xref{I.1}{th:raised431}, every such form has \(d=e\).
Thus at a set of added primes of density \(1/8\) we obtain
finite Selmer dimensions zero and one on the respective
positive and negative spaces, of dimensions three and one.
\end{theorem}

\begin{proof}
We first compute both lines without using parity. We then
use corank parity and calculate the finite group in the last
row by testing quadratic refinements.

\emph{The global line.}
Order the embeddings as in Section~\ref{sec:selmerline}.
Let \(x\) be the normalised generator in
Theorem~\xref{I.1}{th:raised431}, and \(i=2\) or \(3\) the position
of its unique residue \(3\bmod4\). The norm-one square class
\(Z=x\operatorname{Nm}(x)\) has valuation two at the simple
prime of \(q\) and one at the quadratic prime. At the latter
\(Z/q\) is square by the trace-form calculation of that
theorem. The norm condition then makes \(Z\) square at the
simple prime. This is the split local class \(t_q\) of
Section~\ref{sec:selmergraph}. Its dyadic coefficient is \(P_i\).
The only nonzero old relaxed class is \(13-6y\), since the
class number is one. Its unramified coordinate at \(q\) is
one by eligibility, so it misses the split line. Subtracting
\(Z\) to remove ramification now gives \(S^+(\{q\})=\langle
Z\rangle\), \(b_{\{q\}}=0\) and \(D_{\{q\}}=\langle P_i\rangle\).

By the divisibility calculation of Section~\xref{I.2}{ch:15},
\(4\mid\#E_j(\F_q)\) for either curve at \(431\) exactly when \(i=2\).

On \(E=E_0\) put \(H_0=(\rho_E(\tau)-I)/2\bmod2\).
The division-root calculation of Section~\ref{sec:selmerline}
gives \(H_0P_1=P_1,\ H_0P_2=0\). With
\(\mu=(q+1-a_q(E))/2\bmod2=[i=3]\), the operator
\(H_0+\mu n_1\) is therefore the projector onto \(P_1\)
along \(P_i\).

\emph{Comparing with the old lattice.}
Take the integral trace order \(C\) on the old representation
of \(E\) and the split new points together. The
four-matrix lemma (Lemma~\xref{I.1}{lem:fourmat}) gives matrices over
\(C\), in the common residual basis. At a new point the
specialised lattice agrees up to homothety with \(T\) by
residual irreducibility. Use the three elements
\[
 u=U_{431}+1,\qquad s=\Tr F_q-a_q(E),\qquad
 c=\frac{(\rho(\tau_q)-I)_{ab}}{(F_q-I)_{ab}}.
\]
Here \(F_q\) is the matrix of the Frobenius lift used in
Theorem~\xref{I.1}{th:raised431} and \(\tau_q\) generates the
\(2\)-part of tame inertia. On the split new points \(F_q-I\)
maps into the Steinberg line, but need not kill it.
For precision, in an adapted basis these two matrices are
\[
 F_q-I=\begin{pmatrix}q-1&B\\0&0\end{pmatrix},
 \qquad \rho(\tau_q)-I=\begin{pmatrix}0&C_q\\0&0\end{pmatrix}.
\]

Use the unit pivot (\S\xref{I.2}{par:unitpivot}) with \(\sigma=1\)
and \(D=F_q-I\). Its coefficient \(c\) generates the inertia-entry
ideal and \(\rho(\tau_q)-I=cD\) modulo two.

The tame mark lemma (Lemma~\xref{I.1}{lem:tamemark}) puts \(U_{431}\) in \(C\).

The maximal ideal is \((2,u,s,c)\). Here is why the tangent
calculation for the repeated root applies to this trace
order. A tangent of \(C/2\) has the dyadic unit condition.
Indeed the lattice \(C^2\) embeds, after scaling, in a sum
of the good-reduction Tate lattices. Its reduction modulo two
is a subquotient of their reductions modulo a sufficiently
high power of two, by the elementary divisors of the inclusion.
Apply the finite flat test (Lemma~\xref{I.1}{lem:flattest}). At \(q\)
the two moving inertia bits vanish by the matrix formula.
As in Theorem~\xref{I.1}{th:raised431} the only remaining classes
modulo the discriminant are \(-1,\eta,x\), read respectively
by \(u,s,c\). They detect every tangent. Nakayama gives the
claim, and the old augmentation has kernel \((u,s,c)\),
since all three vanish there and \(C\) is complete.

With \(H=\rho(\tau)-I\) at two and \(G=\sum_j\gamma_j(x)n_j\),
the same rows, now subtracting the old point, give modulo
\(\mathfrak m_C^2\)
\[
 \begin{aligned}
 H &\equiv 2H_0+uI+s n_1+c n_i,\\
 \rho(\sigma)-\rho_E(\sigma)&\equiv s(n_1+n_3)+cG,\\
 a_\ell-a_\ell(E)&\equiv u+s+c .
 \end{aligned}
\]
In the last row use any inert cubic prime \(\ell\equiv3\bmod4\)
with \((\ell/q)=1\). The first two differences are basis
independent to this order since the residual matrices are
identity. The old augmentation fixes the coefficient of \(2\)
in every row. At a new point \(u\in\{0,2\}\) and
\(s=q+1-a_q(E)\) is even. Thus \(\mathfrak m_C\cO=(2,c)=(\pi^d)\)
with \(d=\min(e,v_\pi(c))\). In the trace row the error has
valuation at least \(2d>d\). If \(d<e\), only \(c\) contributes
at order \(d\). If \(d=e\), every term is divisible by two. Hence
\[
 d=\min(e,v_\pi(a_\ell(f)-a_\ell(E))).
\]
If \(d=e\), the representation on \(T/2T\) is the old binary
representation extended to \(\cO/2\), by the generators of
the augmentation ideal.

\emph{The connected line.}
If \(d<e\), division of \(H\) by \(c\) and reduction give
\(n_i\). Thus \(W_A=\langle P_i\rangle\).
The connected line upstairs is Frobenius stable, so dividing
\(\rho(\sigma)-I\) by \(c\) shows that \(G\) preserves \(P_i\).
This requires the two other \(\gamma\)-bits to agree, since
\(n_jP_i=P_j\) for \(j\ne i\). This excludes the unequal pair.

If \(d=e\), put \(h=u/2\bmod\pi\) and
\(\beta=c/2\bmod\pi\). In the basis \(P_1,P_i\) we have
\[
 \frac H2\bmod\pi=\begin{pmatrix}1+h&0\\ \beta&h\end{pmatrix},
 \qquad
 \beta=\frac{a_\ell(f)-a_\ell(E)}2+h+\mu\bmod\pi .
\]
Its image is \(P_i\) for \(h=1\) and the line through
\(P_1+\beta P_i\) for \(h=0\). Now \(w(f)=-W_{431}W_q=W_{431}\)
and \(h=1\) exactly on the negative sign. This proves the
finite dimensions. The density and dimensions of the two sign
spaces follow from Theorem~\xref{I.1}{th:raised431} and the
newform sign count (Corollary~\xref{I.2}{cor:localpairs}).

\emph{The size of the correction.}
Corank parity and the bound of one give the stated coranks.
In particular on the positive sign the Mordell--Weil group
is finite, \(X_\lambda=S_\infty=\Sha[\lambda^\infty]\) is
finite and cyclic over \(\cO\), and on the negative sign
\(X_\lambda=0\). On the negative sign \cite[Theorem 1.1]{III-OAIsha}
therefore gives coefficient rank one and trivial primary group.
It remains to compute the length on the positive sign when
\(d<e\).

Write \(R=\cO/2\). Choose a generator \(L\) of
\(\operatorname{Hom}_{\Z_2}(\cO,\Z_2)\) over \(\cO\) and
denote its reduction by \(\bar L\). Compose the determinant
\(T\times T\to\cO(1)\) with \(L\) to obtain a perfect
alternating pairing. The rational Kummer subspaces are
self-orthogonal with equality for this pairing and every
unit rescaling. Indeed the rational Kummer conditions are the finite
local conditions. At two they are exact orthogonal complements
for the representation and its Tate dual
\cite[12.1.4(ii) and 12.5.6.2]{III-NekParity}. The determinant
identifies these representations and the finite subspaces
are coefficient subspaces. At odd places the rational local
cohomology in degree one vanishes by local duality and the
Euler characteristic, since the local torsion is finite.

Let \(B\) denote the resulting Cassels--Tate pairing on
\(X_\lambda\). It is perfect and \(\cO\)-balanced by
naturality and \cite[Section 4.2, Proposition 4.11]{III-MSct}.
Indeed the image of the rational Selmer group, the pairing
kernel, vanishes here. The local conditions on the discrete
quotient are the images of the rational Kummer spaces by
the local Kummer sequences. For \(a\in\cO\) put
\(\mathcal B_a(v,w)=\bar L(a\det(v,w))\) on \(T/2T\).
We will use the criterion
\[
 aX_\lambda=0\quad\Longleftrightarrow\quad
 \mathcal B_{at}\text{ has an invariant refinement for every }t\in\cO .
\]
Indeed for a generator \(g\) we have \(B(g,atg)=B(ag,tg)\).
As \(t\) varies, \(tg\) runs through \(X_\lambda\), so all these
values vanish exactly when \(ag=0\).

Here is the refinement test, including the nonunit scalars.
For \(b\in\cO\) write \(\partial_b\) for the class of the
torsor of quadratic refinements of \(\mathcal B_b\) in
\(H^1(\Q,(T/2T)^\vee)\). Taking the Galois differences
of any refinement shows additivity in \(b\).
Identify the dual using \(\mathcal B_1\) and map to
\(H^1(\Q,T[1/2]/T)\) by division by two. This map is
injective since the discrete quotient has no invariants.
Write \(z_b\) for the image. For a unit \(b\),
Morgan and Smith \cite[Definition 1.6 and Theorem 1.7]{III-MSct}
give
\[
           z_b\in X_\lambda,\qquad B(y,by)=B(y,z_b).
\]
Indeed splittings of their extension are precisely quadratic
refinements. Their identification by \(\mathcal B_b\) gives
\(b^{-1}z_b\), and their rescaled pairing is \(B(-,b\,{-})\).
For a nonunit write \(b=(1+b)-1\) and use additivity. Thus
\(B(y,by)=0\) for all \(y\) exactly when \(z_b=0\), equivalently
when \(\partial_b=0\). Taking \(b=at\) gives the test.

If \(ac=0\) in \(R\), the action on \(T/2T\) modulo the
annihilator of \(a\) is binary by the trace generators.
For every \(t\) an invariant refinement in residual basis is
\[
            (v,w)\longmapsto
               \bar L\big(at(v^2+vw+w^2)\big),
\]
since the binary quadratic polynomial is invariant under
\(\mathrm{GL}_2(\F_2)\). Hence \(\pi^{e-d}\) kills the group.

Conversely, over \(R\) take a cyclic basis at \(q\) in which
\(F_q=I+e_{12}\) and \(\rho(\tau_q)=I+c e_{12}\).
The first matrix has this form since \((F_q-I)^2=0\) and
its reduction is a transvection. Absorb the determinant
of the basis change into \(L\). Any refinement invariant
under \(F_q\), evaluated on \((0,t)\) and its translate,
must satisfy \(Q(t,0)=\bar L(a t^2)\). Invariance under
inertia would therefore require
\[
                  \bar L\big(a(c+c^2)t^2\big)=0
                   \quad\text{for every }t\in R.
\]
For \(a=\pi^{e-d-1}\), \(a(c+c^2)\) generates the socle of
\(R\). Squares cover the residue field and \(\bar L\) is
nonzero on this socle by perfection. This is impossible.
Consequently \(\pi^{e-d-1}X_\lambda\ne0\), as required.
\end{proof}

\Needspace{16\baselineskip}
\begin{proposition}[Four split sign spaces]\label{prop:paritycheck}
In the notation of Theorem~\ref{th:finiteparity}, every
negative-sign eigenform has connected line \(P_i\). The positive spaces
give the following list, counting embeddings over \(\Q_2\).
A polynomial in \(b\) denotes the lines through \(P_1+bP_i\)
for its roots, counted with multiplicity.
\[
\begin{array}{r|r|c|c|c|c}
 q&431q&i& W_A\ (w=+1)&
 \dim_k\operatorname{Sel}_\lambda\ (w=+1)&
 \dim_k\operatorname{Sel}_\lambda\ (w=-1)\\ \hline
 13&5603 &2&P_1,P_3,P_3&0,0,0&1\\
 31&13361&2&P_1,P_1,P_1&0,0,0&1\\
 43&18533&3&b^3+b^2+1&0,0,0&1\\
 37&15947&3& b^2+b+1,\ P_3,P_3,P_3&0,0,1,1,1&1,1,1
\end{array}
\]
Every positive line here has \(L(f,1)\ne0\).
At \(15947\) the last three positive lines form a totally
ramified cubic orbit over \(\Q_2\). There
\[
          \Sha(A/\Q)[\lambda^\infty]\simeq\cO/\pi^2,
          \qquad (-1)^{\dim_k\operatorname{Sel}_\lambda}=-1
                         \ne +1=w(f).
\]
In particular even a finite Tate--Shafarevich group does
not by itself give equality of the two signs.
\end{proposition}

\begin{proof}
The command \texttt{check\_selmer\_line.py -{}-parity} uses
\(x=y^2+y-7,-5y^2+3y+17,7y^2+y-35,-7y^2+11y+9\)
in table order. These give residue triples \(175,135,517,113\).
The last prime has \(j=4\) by the computation in
Theorem~\xref{I.1}{th:raised431}. For a probe \(\ell\) as in the
proof above, let \(Y=T_\ell-a_\ell(E)\). Here are the
coefficients of its characteristic polynomial on the
positive space in descending order modulo \(256\), with
the leading one omitted. The last column is a winding
determinant valuation.
\[
\begin{array}{r|r|r|r|l|r}
 q&\ell&a_\ell(E)&\mu&\text{coefficients}&v_2\\\hline
13&3&1&0&236,124,128&11\\
31&19&5&0&188,152,208&9\\
43&11&-5&1&28,196,8&8\\
37&3&1&1&62,128,110,172,104&12
\end{array}
\]

We give the projection details to specify the lattice in
this check. Use plus modular symbols and saturate the joint
rational sign space with \(W_q=-1,\ U_q=1\) and prescribed
\(W_{431}\), as in Section~\xref{I.2}{ch:15}. On its
dual of rank \(m\), modulo \(2^{24}\), quotient by the sum
of the images of \((T_3-1)^{24m}\) and \((T_5-1)^{24m}\).
On each primary part either both powers vanish or one is
invertible, by reduction modulo two and commutation.
The checker eliminates a minor invertible modulo two and
checks that the other rows satisfy the same relations
modulo \(2^{24}\). The quotient contains the desired system
since \(a_3(E)=a_5(E)=1\). Its ranks on both signs agree
with the sign count (Corollary~\xref{I.2}{cor:localpairs}), so this
isolates the block. On the positive space of rank \(m'\),
the winding columns \(Y^j\{0,\infty\}\), \(0\le j<m'\),
have determinant with the valuation displayed, less than
\(24\). Thus every eigenprojection is nonzero. The Mellin
integral as in Section~\ref{sec:sha} gives nonvanishing,
and the same application of Kato's Corollary 14.3 gives
finiteness of the full Tate--Shafarevich group.

For the first three rows substitute \(2X\) in the monic
polynomial, divide by eight and reduce modulo two. This
gives \(X(X+1)^2,X^3,X^3+X+1\), respectively.
Translate by \(\mu\) to obtain the listed lines.
At \(q=37\) the lower Newton polygon has two roots of
valuation one and three of valuation \(1/3\).
The same substitution and division gives \(X^2+X+1\),
unchanged by translation by one. The other three roots
force a single cubic orbit since the ramification index
is divisible by three. Thus \(e=3,d=1\) there. Apply the
theorem to obtain \(X_\lambda\simeq\cO/\pi^2\). Its length is
two, but its \(\pi\)-torsion is the single line \(\pi\cO/\pi^2\).
This line contributes one to the finite Selmer dimension and
nothing to the corank.
\end{proof}

\paragraph{From \(15947\) to a family.}
Here \(g,\pi g\) for any generator \(g\) of \(X_\lambda\) form a binary
basis. Balance gives \(B(\pi g,\pi g)=0\), so perfection gives
\(B(g,\pi g)\ne0\). The additive diagonals of \(B\) and its rescaling
by \(1+\pi\) agree at \(\pi g\) and differ at \(g\). Exactly one
is nonzero, without assuming a principal polarisation.
Theorem~\ref{th:semisha}
gives a set of primes \(q\) of density \(1/32\) with
\(X_\lambda\simeq(\Z/2)^{j-2}\), \(j\ge4\), on one totally ramified
orbit at \(431q\). Theorem~\ref{th:singleorbit} gives exactly five binary dimensions
at \(q=2131\) and exactly seven at \(8447\) and \(38921\).

\section{Congruence depth and Selmer companionship}\label{sec:companionship}

At \(13361=431\cdot31\) the two opposite-sign lines are congruent
as Galois representations modulo \(64\), although each agrees with
the old elliptic curve only modulo four. On \emph{every} quadratic twist
ramified at 31 the marked images from \(2,4,8,16,32\)-Selmer agree.
The first possible separation occurs at \(64\)-Selmer. It has
positive density, even if we require equal dimensions and different
subspaces. See \hyperref[th:mutual]{the mutual depth},
\hyperref[th:onedigit]{the local comparison} and
\hyperref[th:separation]{the separation law}.

At \(5603=431\cdot13\) the mutual depth is two. Here we can
follow the two groups beyond the first possible separation.

When the twist ramifies at 13 their two-Selmer spaces coincide.
Otherwise one is a hyperplane in the other.
Once the two starting dimensions are known, the later
lifting steps on the two factors are independent in the limit.

At simultaneous rank zero with finite primary groups this gives a
sharp prescription rule. The groups must have the \emph{same number of
binary generators}. Their exponents can then be specified separately at 5603.
For instance one group can be \((\mathbb Z/8)^2\) and the other
\((\mathbb Z/2)^2\).

\subsection{Notation for the two lines}

Use the two newform lines~(\xref{I.2}{th:pairdegrees})
at \(431\cdot13\), with \(W_{431}=-1\), in order of global degrees
\(108,87\). Their \(W_{13}\) signs are \(+,-\).
Use the full integer models and the indicated degree-one places
\(\lambda_i\) of \hyperref[th:twistlaw]{the one-place theorem}
(P11.1). Write \(A_i\) for the varieties, indexed by \(i=0,1\), and
\[
 X_i(d)=\Sha(A_i^{(d)}/\mathbb Q)[\lambda_i^\infty].
\]
Count all fundamental discriminants of either sign by \(|d|\). Put
\(Y_i=X_i/(X_i)_{\rm div}\), the finite quotient by the maximal
divisible subgroup. Use the root number of the individual twisted
newform, writing \(b_i=0\) for \(+\) and \(b_i=1\) for \(-\).

Let \(p(a\mid n)\) be the probability of nullity \(a\) for a uniform
alternating binary matrix of size \(n\), including \(p(0\mid0)=1\).
For \(n\ge0\) of parity \(b\) put
\[
 p_b(n)=
 \frac{2^{-n(n-1)/2}\prod_{l\ge1}(1-2^{1-2l})}
      {\prod_{l=1}^n(1-2^{-l})}.
\]
It is zero on the opposite parity. Write \(C=p_0(0)\simeq0.41942\)
in the numerical examples.

\subsubsection{Inputs and conventions}\label{sec:twoinputs}
Here and in Section~\ref{sec:primary} I and II in citations to Smith denote his two
papers specified below. The prefix P11 refers to the one-place
argument in the present article.

Use the following primary sources, with theorem numbers in the linked versions.

\begin{itemize}
\item \href{https://arxiv.org/pdf/2103.08530v3}{Morgan--Smith} (MS), Theorem 1.3,
  Example 1.4, Theorem 1.7, Remark 1.8 and Definition 3.2, for
  naturality, alternation and the local difference formula.
\item \href{https://arxiv.org/pdf/2207.05674v2}{Smith I} (I), \S{}\S{}3--4 for
  ramification parameters and pairings, \S{}\S{}6--8 for the test estimate.
\item \href{https://arxiv.org/pdf/2207.05143v2}{Smith II} (II), \S{}2 for the
  marginal law, \S{}\S{}5--7 for counting with parameters and \S{}\S{}8--10 for
  passage to conductor order. We use the alternating matrix
  probabilities in I, Definition 4.17, as in P11.1.

\end{itemize}
Suppressing twists, write \(T_i\) for the two Tate lattices,
\(V_i=T_i[1/2]\), \(N_i=V_i/T_i\), and \(U\) for the common
two-torsion. Write \(e\) for the determinant on \(U\).
For a twistable module \(N\) below use the rational finite local
subspaces, their images on \(N\), and preimages on \(N[2^j]\).
Write \(S_N\) for the infinite Selmer group on the twist in question,
\[
 F_{N,j}=2^{j-1}S_N[2^j],\qquad
 b_{N,j}(x,y)=\langle \widetilde x,y\rangle_N,\quad
 2^{j-1}\widetilde x=x,\quad \widetilde x\in S_N[2^j].
\]
Here the pairing is written in binary units on these arguments.
All residual modules will be sums of \(U\), without global invariants.
Thus the finite-level groups identify with \(S_N[2^j]\).
The forms are alternating with radical \(F_{N,j+1}\) by MS and
I (4.6). For \(N_i\) use the determinant pairing and the invariant
quadratic form equal to one on the three nonzero vectors of \(U\).
For the auxiliary module we give the pairing below. Write \(i\)
instead of \(N_i\) in subscripts.

By P11.1 and its \hyperref[pf:th:twistlaw]{proof},
parity equals root sign on each twist, in the sense that
\(\dim F_{i,1}\equiv b_i\bmod 2\). The Selmer corank equals
\(b_i\) outside a density-zero set simultaneously for the two
factors. The Kummer kernel of \(S_i\to X_i\) is divisible.
Consequently \(Y_i=S_i/(S_i)_{\rm div}\) on every twist, since
the inverse image of a divisible subgroup under this surjection
is divisible. This quotient is a doubled finite group by
alternation and nondegeneracy. The eventual Selmer dimension adds
to each layer dimension of \(Y_i\), giving the formula for
\(n_{i,j}\) off the exceptional set. Finiteness of \(S_i\) is
equivalent to rank zero and finiteness of \(X_i\), in which case
\(S_i=X_i\) and necessarily \(b_i=0\).

At 5603 the two signs agree exactly for \(13\mid d\) by P11.1, with
probability \(1/14\). The common sign factor is fair in each
case, giving \(w\). We work in each fixed local family, allowing
ramification at two and at 431. No support restriction on moving
primes will enter.

\subsection{The mutual depth of the two lines}

Use the set \(\mathcal Q\) of the two-depth theorem~(\xref{I.2}{th:pairdegrees}).
Thus \(q\) is inert in the quadratic resolvent at 431 and the
normalised dyadic residues are \(1,*,5\) or \(5,*,1\), with
\(*=3,7\). The two lines have \(U_{431}=1,\ U_q=\sigma=\pm1\).
Set
\[
 d_\sigma=v_2(\sigma(q+1)-a_q(E)),\qquad
 t_\sigma=\begin{cases}5&d_\sigma=2,\\ d_\sigma+2&d_\sigma>2,\end{cases}
 \quad E=[1,-1,1,-9,-8].
\]
The first depth compares a line with \(E\). The second is the last
precision at which that line is unramified at \(q\).

\begin{theorem}[Mutual depth at opposite signs]\label{th:mutual}
The largest \(D\) for which the two integral Galois representations
are isomorphic modulo \(2^D\) is
\[
 \boxed{D=\min\{1+v_2(q+1),\,1+t_+,\,1+t_-\}.}
\]
The comparison uses all good traces. The separate operators \(U_q\)
already differ modulo four. Conditional on \(q\in\mathcal Q\),
for \(s\ge2\) the natural prime density of \(D\ge s\) is
\[
  2^{-(s-2)-a(s)},\qquad
  a(s)=\begin{cases}0&2\le s\le6,\\ s-5&s\ge7.\end{cases}
\]
\end{theorem}

\paragraph{Proof.} Put \(c=v_2(2(q+1))\), \(t=\min t_\sigma\).
Steinberg Frobenius has trace \(\sigma(q+1)\), giving the bound
\(c\). For a common lift modulo \(2^h\), a common inertia
difference \(P=\rho(\tau_q)-I\) satisfies \(P(F_q-\sigma I)=0\)
for both signs. Hence \(2P=0\) at this precision. Choosing the
tame generator, its least entry valuation on the shallower side
is \(t\), giving the bound \(t+1\).

For the converse use the signed old and new intersection~(\xref{I.2}{th:pairdegrees})
in the proof of ``Two independent congruence depths''. In the 431 order \(S\) at
\(U_{431}=1\), all good traces lie in \(\mathbb Z_2[T_q^{(0)}]\).
Indeed they lie in the trace order generated by \(T_3\) after
fixing the sign, and \(T_q^{(0)}-a_q(E)\) is a power series in
\(T_3-3\) with unit linear coefficient. For this generation
use the cyclic trace order lemma~(\xref{I.1}{lem:signorder})
at depth two. The two good traces have nonzero row on the
unit after fixing the conductor sign, as checked in that proof
of the two-depth theorem. For each sign the common
weak quotient is
\[
 S/(T_q^{(0)}-\sigma(q+1))
  \simeq(\mathbb Z/2^{t_\sigma+1})[\epsilon]/(2\epsilon,\epsilon^2).
\]
Choose either of its two evaluations into the constant ring.
It agrees with the new line through \(t_\sigma\) digits. Thus
through \(\min(c,t)\) both lines give the same good traces.

If \(c>t\), then \(d_+=d_-\), since otherwise \(c=\min d_\sigma\).
Compare both weak evaluations through \(t+1\) digits. They still
give the same good traces. We must check that the corrections
back to the new lines agree. Subtract the actual evaluation from
the weak one on the \emph{full raised order} and divide by \(2^t\)
modulo two. The two resulting derivations kill both tame marks
and take value one on the same inertia entry at \(q\). Indeed
the weak system is unramified, and the entry is a unit pivot
times the inertia coefficient in the full order, as in
the integral inertia calculation~(\xref{I.2}{th:branches}).
By the fixed-mark tangent calculation~(\xref{I.1}{th:raised431})
at the repeated root, the only tangent killing both marks and
that entry moves just the ordinary unit. It kills every good
odd trace. Apply this to the difference of the derivations.
This proves the extra digit on all good traces.

Chebotarev gives equality of traces on the whole group. Lift
four residual basis matrices. Their trace Gram matrix is a unit,
and the triple traces recover all structure constants. Matching
the matrices gives an algebra automorphism taking each group
element to its mate by the same trace pairing. Matrix units
show it is inner over the local coefficient ring. This proves
the Galois assertion and also shows that any two matchings differ
by a scalar, harmless for the marked subspaces.

For the density use the simultaneous trace and determinant digits
in the proof of the two-depth theorem. Conditional on the selection,
\(V=(a_q(E)-q-1)/4\) and \(U'=(q+1)/2\) are independent Haar
integers at every finite precision. Thus \(V,V+U'\) are independent.
The trace bound requires them to agree modulo \(2^{s-2}\).
The inertia bounds require both to be divisible by \(2^{a(s)}\).
Since \(a(s)\le s-2\), these tests give the stated probability.
In particular arbitrarily large mutual depths occur.

\paragraph{The two checks.} At 13 the depths \(d_+,d_-\) are \(4,2\)
and \(D=2\). At 31 we have \(a_{31}(E)=4\), \(d_+=d_-=2\),
\(t_+=t_-=5\), \(c=6\). The signed symbol calculation \texttt{check\_431\_signs.py}
gives the following residues modulo 256.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Level & \(U_q\) & \(a_2\) & \(a_3\) & \(a_{19}\)\\
\midrule
5603 & +1 & 15 & 211 & 183\\
5603 & -1 & 59 & 7 & 211\\
13361 & +1 & 203 & 119 & 163\\
13361 & -1 & 139 & 119 & 227\\
\bottomrule
\end{tabular}
\end{center}

At 13361 the difference at 19 has valuation six, an independent
upper bound. Agreement of a few coefficients would give no
lower bound without the trace argument.

\subsection{One digit for the Kummer conditions}

\href{https://arxiv.org/pdf/1203.0620}{Mazur--Rubin, Theorem 3.1 and Remark 3.2}
already use an extra digit at two and identify actual subgroups for
elliptic curves. Their dyadic hypothesis excludes good reduction
over \(\mathbb Q_2\) at two.
\href{https://arxiv.org/pdf/1806.04944}{Jha--Majumdar--Shekhar, Corollary 0.2}
assume an odd prime. \href{https://arxiv.org/pdf/2506.23805}{Abhishek--Jha--Shekhar, Theorem 0.3}
compare residual Greenberg groups at two under conductor equality
at the odd level primes. Here at \(q\) the conductor drops, and we
compare the Kummer conditions at every indicated power.

\begin{theorem}[One-digit Selmer companionship]\label{th:onedigit}
Take two weight-two newforms of the same odd squarefree level
and trivial character as in P11.1, with coefficient completions
\(\mathbb Q_2\), good ordinary at two and the same residual
representation \(U\) of image \({\rm GL}_2(\mathbb F_2)\).
Assume \(U\) is trivial at two and the Tate lattices agree modulo
\(2^D\), \(D\ge2\). At each odd level prime require either

\begin{itemize}
\item primitive transvection inertia and the same Steinberg sign, or
\item trivial residual inertia and a \emph{ramified} local quadratic twist.

\end{itemize}
Twist both by the same quadratic character, arbitrary elsewhere.
Then for \(1\le j<D\) all local Kummer subgroups match and
\[
 \operatorname{Sel}_{2^j}(N_0^{(d)})
   =\operatorname{Sel}_{2^j}(N_1^{(d)}),\qquad F_{0,j}=F_{1,j}.
\]
The finite groups here are at the specified places, in common
cohomology under the matching. The pairings on these marked
spaces agree for \(j<D-1\).
\end{theorem}

\paragraph{Proof.} Write \(T,V,N\) for the lattice, rational space and
divisible group of one factor, with twist understood. The coefficient
at level \(j\) is \(M_j=T/2^j=N[2^j]\).
Use local Kummer images \(L_{v,j}\) as in P11.1. Reduction
\(L_{v,h}\to L_{v,j}\) for \(h\ge j\) is onto, and reduction to
level one has kernel \(2L_{v,h}\). This follows from the description
by local points modulo powers of two on the full integer model.
The preimage convention in the inputs above gives the same groups.

\paragraph{Odd places.} At good primes with unramified twist the condition
is unramified. At every odd place the rational finite space is zero,
so the local condition consists of connecting classes of \(N^{G_v}\).
When the twist ramifies and the original inertia is residually
trivial, a tame generator has twisted difference
\(-2I-P\), with \(P\) even and \(P^2=0\). This is twice an
invertible matrix. The invariants are killed by two, so taking
their \(2^j\)-th roots to form the connecting classes requires
only precision \(j+1\).

At a primitive Steinberg prime adapt both bases to the image of
the inertia difference before twisting. This saturated line is
recovered modulo \(2^D\) from a primitive column, so the bases can
still be matched to that precision. The diagonal characters agree
integrally by the sign hypothesis. For an unramified twist inertia
invariants are the entire divisible first line. Taking roots there
shows the connecting condition agrees. For a ramified twist the
fixed subgroup of the twisted inertia generator has order four
by the determinant of its difference from one, and its second
coordinates are killed by two. The invariant subgroups therefore
agree in the matched four-torsion. Align roots of a common invariant
in the two rational coordinate systems. Only the upper right
entry can differ and the second coordinate of a root is killed
by \(2^{j+1}\). Thus the coboundaries agree even if the first
coordinate requires \(j+2\) digits.

At infinity the negative cubic discriminant gives
a transvection in the 431 examples. Whenever complex conjugation
acts by a residual transvection, the finite module is induced
from the trivial subgroup (use a cyclic vector), so \(H^1=0\).
If conjugation reduces to the identity, the rational finite
condition is zero and its integral eigenspaces split under
\((1\pm\rho(c_\infty))/2\). Their reductions agree through
\(D-1\), giving the same condition from the negative eigenspace
by the cyclic cohomology formula.

\paragraph{The dyadic line.} Before twisting write \(T^+\) for the
multiplicative line and \(T^-\) for the unramified quotient.
For inertia \(\tau\) with cyclotomic value \(-1\), the image
of \((\rho(\tau)-I)/2\) is exactly \(T^+\). Indeed it is integral
by the residual hypothesis, lands in that saturated line, and acts
on it by \(-1\). This lifts \hyperref[th:selmerline]{the connected-line test}
through \(D-1\) digits. The quotient characters even agree through
\(D\). In common coordinates with the first line horizontal,
the second has slope in \(2^{D-1}\mathbb Z_2\). Shearing it to
the horizontal changes its lower diagonal entry by the slope times
an even upper right entry. The common twist preserves the two
comparisons.

For unramified dyadic twists use good reduction. The local image
is flat cohomology by \href{https://arxiv.org/pdf/1301.4724v4}{Česnavičius, Proposition 2.5(d)}
applied to multiplication by \(2^j\), then projected to the
chosen place. The matching extends to the ordinary finite flat
groups. In fact it respects the connected parts and étale
quotients, where it extends by étale equivalence and Cartier duality.
After finite unramified extension making the quotients constant,
the fibres are torsors for the connected part. Over each section
the equivariant isomorphisms form a finite flat torsor, so the
given generic isomorphism extends by properness. Compatibility
with addition and descent follow from generic equality and
flatness.

For ramified dyadic twists let the superscripts \(+,-\) now
include the twist. The rational finite space is the image of
\(H^1(\mathbb Q_2,V^+)\). Indeed after restriction to the field
killing the twist, Kummer classes project to unramified classes
on the étale quotient, by good reduction. Rationally this projection
vanishes because the unit root is no root of unity by the Weil
bound. Restriction is injective rationally. Both spaces have
dimension one by the local point rank and Euler characteristic,
since \(H^0(V^-)=0\) and \((V^+)^*(1)=V^-\).

The preimage of this space in \(H^1(T)\) is the sum of the
image of \(H^1(T^+)\) and the connecting classes of \(H^0(N)\).
Indeed its projection to \(H^1(T^-)\) is torsion. This torsion
comes from \(H^0(N^-)\), of order two by ramification. It lifts
to \(H^0(N)\) since \(N[2]\) is trivial locally. Subtract the
lifted boundary and use exactness. Reducing this integral
preimage gives the finite Kummer image by the inverse limit of
the local Kummer sequences. It suffices to add the boundary
of a single invariant of order two projecting nontrivially,
computed at precision \(j+1\).

Finally the image of \(H^1(T^+)\) in \(H^1(M_j^+)\) annihilates
exactly the connecting subgroup from \(H^0(N^-)/2^j\) in
\(H^1(M_j^-)\). This is local Tate duality applied to reduction
of \(T^+\) and the dual inclusion \(M_j^-\to N^-\). Again
\(j+1\) digits of the quotient character suffice, and the inclusion
of the positive line is needed only modulo \(2^j\). This proves
the local claim. The global equalities follow by taking kernels.
For the pairing at step \(j\), use I (4.6) with middle term
\(M_{j+1}\) and end terms \(U,M_j\). All finite local conditions
in this sequence agree for \(j+1<D\).

\subsection{The common first space at 5603}

Apply the local comparison with \(D=2\), \(q=13\), common
Steinberg sign and primitive inertia at 431. For \(13\mid d\)
the residual conditions \(L_v\) coincide everywhere. Otherwise
they agree outside 13. At that prime the two twisted Steinberg
signs remain opposite.

\subsubsection{The two possibilities at 13}

Write \(S=F_{0,1}+F_{1,1}\) and \(H=F_{0,1}\cap F_{1,1}\) in
the common \(H^1(\mathbb Q,U)\). If \(13\mid d\) we have
\(S=H=F_{0,1}=F_{1,1}\). Otherwise Frobenius at 13 acts on
\(U\) as a transvection by eligibility, so the local cohomology
has dimension two by local duality and the Euler characteristic.
The local conditions are lines by self-duality. They must
differ, since the global parities differ and all other local
conditions agree.
Their intersection is zero. Thus \(H\) is the space with zero
localisation at 13. The relaxed global image at 13 has dimension
one. Indeed it is isotropic by global reciprocity and the
self-dual conditions elsewhere, in a nondegenerate local
plane. It is nonzero by the different global parities. Each initial
space contains \(H\) with codimension at most one, and the two
codimensions have opposite parities. Hence one space is \(H\)
and the other is the full relaxed group \(S\).

This hyperplane argument applies unchanged at every
\(q\in\mathcal Q\) for \(q\nmid d\), since the good local
comparisons elsewhere still apply and the signs differ by P11.1.
Thus the residual images differ on every unramified twist at the
added prime, even for arbitrarily deep congruences.

At 5603 the two marginal laws in P11.1 now determine the joint starting
law. In the mixed case the only edges are between neighbouring
nonnegative integers of opposite parity. The mass at zero fixes
the first edge. Successive subtraction at \(1,2,\ldots\) fixes
all remaining edges. To check the table, write \(p(n)\) for
\(p_{n\bmod 2}(n)\) in this paragraph. Then
\[
       p(n)(1-2^{-n})=2^{1-n}p(n-1)\qquad(n\ge1).
\]
Thus the mass of edge \((n,n+1)\) is \(2^{-n}p(n)\) and the
two incident masses at every vertex sum to its marginal. This
also establishes uniqueness of the limit by tightness of the
marginals.

\subsection{The first difference at exact depth}

Return to the one-digit theorem. Suppose the mutual depth
\(D\) is finite and exact. Put \(r=D-1\). On the twists specified
there write \(S=H=F_{0,1}=F_{1,1}\), \(n=\dim S\).
We also allow the earlier mixed case at 5603 with \(D=2\),
\(S\) the larger space and \(H\) the smaller one.

\begin{theorem}[First separation of marked Selmer images]\label{th:separation}
Count signed fundamental discriminants by absolute value on
any nonempty family with fixed local twists at the level, two
and infinity, subject to the ramification requirements. Use
a uniform basis of \(S\) to record the marks. Start with
the initial dimension law \(p_b\) of P11.1 at the common root
sign. Until \(F_r\) use one chain of uniform alternating forms
and take their radicals. Given this history, the two forms at
step \(r\) on the common \(F_r\) are independent uniform alternating
forms in the limit. In particular, conditional on \(\dim F_r=m\),
the limiting probability that \(F_{0,D}\ne F_{1,D}\) is
\[
  1-\sum_{h=0}^m \frac{p(h\mid m)^2}{G(m,h)},
  \qquad G(m,h)=\#\{h\text{-planes in }\mathbb F_2^m\}.
\]
Thus \(D\) is the \emph{first} possible separation. This statement
concerns twists with matching residual conditions. For the mixed
case at 5603 we use only the difference calculation below on \(H\).
\end{theorem}

The argument has two parts. We compute the difference on the
surviving space from a bilinear form on the \emph{initial} space.
Then we show that the difference and the history of either
single factor are asymptotically independent. This avoids applying
a one-module distribution theorem to the direct sum.

\subsubsection{A form visible before the higher lifts}\label{sec:localdiff}

Choose bases agreeing modulo \(2^D\), normalising the unit
multiples of the determinant pairings in these coordinates. Define
\[
 Z(g)=\frac{\rho_1(g)\rho_0(g)^{-1}-I}{2^D}\bmod 2
       \ \in\operatorname{End}U.
\]
It is a cocycle unchanged by the common twist. On \(G_K\),
\(K=\mathbb Q(U)\), it is a nonzero homomorphism. Indeed
\(H^1(S_3,\operatorname{End}U)=0\), by inflation from the quotient
of order two acting by Frobenius on the \(C_3\)-invariants
\(\mathbb F_4\), a free binary module. If \(Z\) vanished on \(G_K\),
a conjugation by \(1+2^D X\) would give one more digit of
congruence, contradicting exactness.

In both examples we can give a specific element. Take arithmetic
Frobenius \(g\) at 19 before twisting. The two traces are odd
with difference of valuation exactly \(D\), so the common
residual matrix has order three. For \(B_i=\rho_i(g)\) and
\(a_i=\operatorname{tr}B_i\), Cayley--Hamilton gives
\[
  B_i^3=(a_i^2-19)B_i-19a_i I.
\]
The first terms agree modulo \(2^{D+1}\) since \(a_i^2-19\)
is even and \(a_1^2-a_0^2\) is divisible by \(2^{D+1}\).
Thus \(g^3\in G_K\) and \(Z(g^3)=I\). On the corresponding
moving prime class the summand in (J2) is simply the determinant
of the two ramification vectors.

At a fixed place \(v\), lift a common local class at level \(r\)
to the two Kummer conditions at level \(D\). Their difference in
\(H^1(M_D)\) comes from \(H^1(U)\). Its preimage is well defined
modulo \(L_{v,1}\). Indeed each lift ambiguity comes from
\(L_{v,1}\) by the preimage condition, and the connecting classes
of local invariants lie there too. Thus the difference is additive
into a binary quotient. It factors through \(L_{v,1}\) on the
source since \(L_{v,r}/2=L_{v,1}\). Pair it with a second
residual local class by Tate duality. This gives a bilinear
form independent of the lifts by self-orthogonality. In the
mixed case take the term at 13 to be zero since both arguments
restrict to zero there.

Let \(L\) on \(H\) be the sum of these forms on restrictions.
Then
\[
             b_{0,r}(x,y)+b_{1,r}(x,y)=L(x,y)
\]
for \(x,y\) in \(F_r\), or in \(H\) in the mixed case.
To see this, lift \(x\) to one common level-\(r\) Selmer class.
In MS, Definition 3.2, use the same global cochain and correction
cochain for both sequences \(0\to U\to M_D\to M_r\to0\).
The remaining local terms are exactly the differences above
paired with \(y\), by I (4.6). For \(r>1\) this argument proves
alternation only on \(F_r\). We address the initial space below.

Take a common unpacked starting tuple \((K/\mathbb Q,\Sigma,2)\)
as in I, Proposition 3.12, containing two, infinity and all level
primes in \(\Sigma\). Fix the local characters there. In the notation of
II, \S{}5.2, a parameter \(m_x=(\phi_x,(n_{x,s})_s)\) for \(x\in S\)
consists of an old class and ramification vectors
\(n_{x,s}\in U^{\sigma_s}\) at the moving primes. Here \(\sigma_s\)
represents the prescribed Frobenius class. Write \(\mathcal M\)
for the parameter space and \(\mathcal M_0\) for the subspace
imposing the fixed local conditions on the factor being counted.
In the mixed case the extra condition cutting out \(H\) inside
either initial space is vanishing of the localisation at 13.

For \(x,y\in H\),
\[
 L(x,y)=L_\Sigma(x,y)+
              \sum_s e\big(Z(\sigma_s)n_{x,s},n_{y,s}\big).      \tag{J2}
\]
Indeed \(L_\Sigma\) factors through restriction at just the fixed
places. At a moving prime \(s\) the twist has inertia \(-1\)
on the lattice. The local class comes from the invariant
\(n_{x,s}\), read off on inertia. Lift to the level-\(D\)
condition by taking the coboundary of a \(2^D\)-th root of
\(n_{x,s}\) in the \(2^{D+1}\)-torsion, in the same coordinates
for both roots. The difference is unramified with Frobenius
value \(Z(\sigma_s)n_{x,s}\) in coinvariants. Pairing with
the inertia value of \(y\) gives the summand by local duality.
The formula is constant in the moving prime classes by I,
Remark 3.7, applied to \(Z\) and then evaluated on a fixed vector.
At good unramified places the difference vanishes since both
conditions are unramified. Thus \(L\) is fixed on each initial
grid class, using I, Proposition 4.8 and the first paragraph
of its proof for the old restrictions.

\subsubsection{Counting with the sign in (J2)}\label{sec:countsign}

Use the good filtered grids and refinements of II, \S{}\S{}8--10. All uses
of the estimates below are for fixed tuple size and fixed step as
height tends to infinity. The bad ideals have negligible mass, also
with any fixed moment weight for either \(N_i\), by II, Theorem 2.6 and
\S{}\S{}9--10. Both ratios for each \(N_i\) are one. A fixed local
family has positive density and height a constant times \(|d|\).

For an ordered independent \(t\)-tuple, \(t\) fixed, the ramification
submodule \(Q\) of II, Definition 5.2, is all \(U^t\) on good grids
of sufficiently large height. Indeed \(U\) is simple with endomorphism
field \(\mathbb F_2\). A proper submodule would give a nonzero binary
combination with all moving entries zero (their common value would
be invariant). By (5.3) of II the old cocycle in this combination
is zero in the coinvariants at every Frobenius class, since all occur.
It vanishes on \(G_K\) by I, Remark 3.7, and \(H^1(S_3,U)=0\).
Conversely full \(Q\) implies independence.

Here is the useful quantifier in II, Assumption 7.6 and Proposition 7.7.
Take \(N=N_i^t,\ a=b=t,\ Q=U^t\) for either \(i\). \emph{Any subset} of the
full-\(Q\) parameters in \(\mathcal M_0^t\) is allowed in this case.
Indeed an equivariant alternating map to the dual is a symmetric
binary matrix of copies of \(e\). They all commute with the connecting
maps since \(e\) lifts to the determinant duality. Equivalently,
for full \(Q\) both dual vectors in Definition 7.2 are prescribed,
and naturality of the connecting map and symmetry give equality
in its test (7.1). Thus no cancellable map triggers (7.5).
The other hypotheses are those verified for P11.1 on every local
family, and (7.4) follows from the good grid counts with balanced
representatives as in II, \S{}10. We can distribute the representatives
evenly within a class because its maps to coinvariants are fixed.
The expected count of tuple parameters in any such subset is
\(2^{t(t+1)/2}\) times its proportion among full-\(Q\) parameters
plus \(o(1)\), uniformly by II, Proposition 9.3.

\subsubsection{Conditioning on which space is larger}

Let \(\epsilon=0\) for the common space and \(1\) for mixed signs.
Choose \(i=0\) for equal signs. In the mixed case run the following
count for each \(i\) separately. We want only the event
\(S=F_{i,1}\), with \(\dim S=n\), \(\dim H=n-\epsilon\).

For the common space test the strictly upper triangular entries
in the ordered basis. This convention works before alternation
on the entire space has been checked.

Choose a nonzero wedge \(w\in\bigwedge^2\mathbb F_2^t\). For any
fixed \(a\ge0\) count independent tuples of length \(t+\epsilon+a\)
in \(F_{i,1}\), weighting them by the sign of (J2) on \(w\) on the
first \(t\) arguments. In the mixed case require those arguments
to have zero localisation at 13 and the next argument to have
\emph{nonzero} localisation there. The latter is a single prescribed
value in a binary line. It selects exactly the event that \(i\)
is larger. The last \(a\) arguments have no extra restrictions.

Apply the preceding parameter count to the two signs separately.
The new requirements are affine conditions of bounded codimension
on the parameters, since the restrictions at 13 are fixed linear
functions throughout the grid. If inconsistent the sum is zero.
Otherwise the exponent of the sign is a quadratic polynomial by
(J2). Its polar rank tends to infinity. Indeed choose a
\(\sigma\in G_K\) with \(Z(\sigma)\ne0\). Its class in
\(\operatorname{Gal}(K(\Sigma)/\mathbb Q)\) is a singleton in
the equivalence of I, Definition 3.6. A growing number of positions
have this class, and each supplies a nonzero polar block on \(U^t\)
by any nonzero entry of \(w\). Blocks have disjoint variables.
The old restrictions contribute bounded rank, and restriction
to the fixed local conditions and the specified affine slice costs
at most twice their bounded codimension. Full \(Q\) has proportion
\(1-o(1)\) even after slicing by the growing number of identity
positions and the finite union over nonzero combinations.
Squaring the mean of a quadratic sign and summing over differences
bounds its absolute value by \(2^{-\mathrm{rank}/2}\) for polar
rank \(\mathrm{rank}\). This proves vanishing of the expected
\emph{sum} of the sign over the specified tuples.

Let \(a_n\) be any simultaneous subsequential limits of the
probability of the indicated event at dimension \(n\) times the
conditional sign mean on a random independent \(t\)-tuple in
\(H\), zero for \(n<t+\epsilon\). Put
\[
 J(t,h)=\prod_{l=0}^{t-1}(2^h-2^l),\qquad
 A_n=a_n J(t,n-\epsilon)\,2^{\epsilon(n-1)}\quad(n\ge t+\epsilon)
\]
and \(A_n=0\) below this range. The factor \(2^{n-1}\) in the
mixed case counts the choices outside \(H\), all independent
of the first \(t\) vectors. Thus for every \(a\ge0\)
\[
 \sum_n A_n\prod_{l=t+\epsilon}^{t+\epsilon+a-1}(2^n-2^l)=0
\]
by the preceding count and uniform integrability from II, Theorem
2.6. These identities are triangular in powers of \(2^n\). Hence
\(f(z)=\sum_n A_n z^n\) vanishes at every \(2^a\) and by fixed
parity at \(-2^a\). Since \(|a_n|\le p_{b_i}(n)\), its maximum
on \(|z|=2^m\) is at most \(2^{m^2/2+O_t(m+1)}\).
If nonzero, after dividing out its initial power of \(z\), Jensen's
formula at that radius gives at least \(2^{m(m+1)+O_t(m+1)}\)
from the paired zeros, a contradiction. Taking \(t=n-\epsilon\)
for each \(n\) and using binary Fourier inversion proves the claim.
In dimensions zero and one there is just the zero alternating form.

\subsubsection{Independence from the common history}

For the common-space assertion we need only \emph{one} original
module here. On a ready initial grid class of bounded dimension,
Smith I, Definition 6.1 and Theorem 6.2, give vanishing of every
nontrivial alternating character at each fixed step, restricted
to any given earlier history. The mean is normalised by the size
of the initial class. There are no invariant vectors to divide
out, so the prefix kernels identify with the full initial spaces.
The size condition (6.2) holds for bounded dimensions and steps
as height grows. Fourier inversion and induction give uniform
alternating transitions in the common labels, with additive \(o(1)\)
on each prescribed history. The discarded mass tends to zero
by II, \S{}10.4, using the single-module hypotheses of P11.1. In
particular, the chance of all forms through \(r-1\) being zero
on such a class is \(2^{-(r-1)\binom n2}+o(1)\). Hence on each
sufficiently large ready class some twist has \(F_r=S\).
Equation (J2) is fixed there, so \(L\) is alternating on all
of \(S\). Exceptional classes also have negligible tuple mass
by II, Theorem 2.6. This justifies using wedges in the preceding
signed count. Equivalently, test the upper triangular entries
first and discard the exceptional classes at the end.

In a random initial basis, the signed count with \(\epsilon=0\)
therefore makes \(L\) uniform on alternating forms conditional
on \(n\). The single-module estimate on each initial class
is uniform in the labelling, and \(L\) is already fixed on that
class. Consequently the whole fixed finite history of factor
zero is independent of \(L\) in the limit. Restriction of a
uniform alternating form to any fixed subspace is uniform, by
extending a basis. Conditional on the common past, adding
\(L|_{F_r}\) to the uniform \(b_{0,r}\) thus gives an independent
uniform \(b_{1,r}\). Truncation at bounded \(n\) costs arbitrarily
little by P11.1. A uniform alternating form of nullity \(h\) has
uniform radical among the \(h\)-planes by change of basis.
This proves the formula. Positive mass at initial dimension
two or three according to parity, followed by zero forms up
to \(r-1\), proves sharpness in either parity. Only the single
module estimates of Smith are needed for this conclusion.

\subsubsection{How often the marked spaces first separate}

For \(q\in\mathcal Q\), consider the largest \(k\) for which
every twist ramified at \(q\) has matching images through
\(2^k\)-Selmer. It is exactly \(D-1\). Indeed the one-digit
argument applies since 431 is primitive with common sign and
the residual inertia at \(q\) is trivial. The separation law
gives positive density of exceptions at \(k+1\) for each fixed
\(q\). Thus the proportion of these primes with \(k\ge s-1\)
is \(2^{-(s-2)-a(s)}\) for \(s\ge2\). This counts primes after
determining the threshold for each one, with no uniform error
estimate in the twist count.

At 13361 impose \(31\mid d\), with either local character there.
At 431 use primitive inertia from the discriminant of \(E\) and
the common sign. The residual restriction at two is trivial by
complete splitting. We obtain the following comparison.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}cp{.69\linewidth}@{}}
\toprule
\(j\) & Marked images in \(H^1(\mathbb Q,U)\)\\
\midrule
1 through 5 & Equal on every twist in the family, including the full finite Selmer comparison at each precision\\
6 & Two radicals on \(F_5\) with the independent law above\\
\(j>6\) & Each lies in its own sixth image. The individual chains follow P11.1.\\
\bottomrule
\end{tabular}
\end{center}

When \(F_5\) is a plane the sixth images are independently the
whole plane or zero, each with probability \(1/2\). Conditional
on a plane at \emph{level one}, four common zero forms are required
first. Hence the chance of separation at six is \(2^{-4}/2=1/32\).
When \(\dim F_5=3\), each radical is the full space or one of its
seven lines with equal weights. The probability of different
subspaces is \(7/8\), while that of different dimensions is \(7/32\).

For every fixed \(j\ge6\) there is also a positive-density
event on which just one image is still the initial plane.
Given that plane at level one, the chance that factor zero
keeps it through \(j\) while factor one dies at six is \(2^{-j}\).
Indeed the first \(j-1\) forms of factor zero must vanish and
the independent \(L\) must be nonzero. We make no joint
independence claim beyond the first separation step when both
sixth images survive.

For example, conditional on a common plane at level one, for each
\(a\ge6\) the ordered pair of primary groups
\[
           (\mathbb Z/2^a)^2,\quad(\mathbb Z/32)^2
\]
with both factors of rank zero occurs with probability
\(2^{-a-1}\). The first form of factor zero that is nonzero
is its \(a\)-th, and \(L\) is nonzero on the plane. These
conditions are necessary and sufficient on that stratum.
Both chains terminate, so the Kummer formula identifies the
actual primary groups. Interchanging the factors gives the
same probability.

For an unconditional calculation \emph{within} \(31\mid d\), start
with \(p_b\), apply the transition \(p(h\mid m)\) four times and
average the separation formula. For dimension alone delete the
Gaussian denominator. Both signs have weight \(1/2\) by P11.1.
The following are lower endpoints for the limiting probabilities,
each with error less than \(10^{-10}\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Common twisted root sign & Different sixth images & Different sixth dimensions\\
\midrule
Positive & 0.0182291669 & 0.0182291665\\
Negative & 0.0000344912 & 0.0000086228\\
Either & 0.0091318290 & 0.0091188947\\
\bottomrule
\end{tabular}
\end{center}

The rational calculation \texttt{check\_selmer\_companionship.py}
uses alternating-matrix counts, with the convention checked at
the end of P11.1. It also grows the matrices by one row and column
at a time. A uniform column kills the old radical of dimension
\(h\) with probability \(2^{-h}\), increasing nullity by one,
and otherwise decreases it by one. For the initial law retain
\(n\le15\) and bound the omitted unnormalised mass by twice the
next term, since consecutive weights have ratio \(2/(2^{n+1}-1)\).
These are bounds on limiting constants, with no numerical
estimate for the error at a finite conductor cutoff.

From the extracted archive run

\begin{verbatim}
python3 replay/check_selmer_companionship.py --symbols
\end{verbatim}

Python 3.12.3 and PARI/GP 2.15.4 suffice. Omitting the flag skips
the original modular-symbol replay. The remaining checks include
the elliptic traces, the congruence-depth count through threshold
11 and the rational probability bounds. No individual twist
descent or empirical twist frequency enters the calculation.

\section{Reconstructing congruences from Selmer statistics}\label{sec:inverse-selmer}

Suppose we know only the sizes of the Selmer groups of a list of
forms as we twist them together. Can we recover the congruences
among the forms? In the degree-one setting below,
Theorem~\ref{th:sizes} recovers every pairwise depth. For a pair of forms,
take the first \(h\) for which the difference of the base-two
logarithms of their \(2^h\)-Selmer sizes is unbounded across twists.
That \(h\) is the depth. Within each
cluster agreeing modulo four it also recovers the affine relations
among the leading Galois differences. Neither conclusion requires
matching local conditions.

The change at four is visible on a list of four forms. Two common
digits give a shared Selmer space up to bounded codimension.
Under the local conditions (L) we can compute the probabilities
of the distinguishing pairings explicitly. With only one common
digit in every pair, the spaces themselves move apart. Even the
complete limiting histories can then fail to distinguish a square
of characters from four affinely independent characters. A mixed
product survives in the square. In the other configuration the
radical squares to zero.

At depth at least three, pairings on the common intersection
detect which relations lift one more digit. This
\hyperref[sec:inverse-second]{second test} needs no local information.

One \hyperref[th:oppseveral]{squarefree family}
realises both four-point configurations at every common depth
\(D\ge5\). On arbitrarily many pairs of opposite signs the first two
distinguishing pairing stages together recover the entire integral
order on the list.

For example, the first unbounded difference occurs at \(h=2\)
for the pair at \(5603\) and at \(h=6\) for the pair at \(13361\),
by the \hyperref[th:mutual]{mutual depths}. Both conclusions hold
without sorting the twists by local character.

\subsection{Data retained}\label{sec:inverse-data}

Start with ordinary weight-two newforms of trivial character and
odd squarefree level with coefficient completion \(\mathbb Q_2\),
cyclotomic determinant and stable rank-two lattices over \(\mathbb Z_2\).
The common residual module
\(U\) has full image \({\rm GL}_2(\mathbb F_2)=S_3\). Use the projected
point conditions of \hyperref[th:twistlaw]{P11.1}
on the full integer models. Allow also fixed quadratic twists of
these systems. For a fixed twist count a further variable twist
of the original system with the fixed character included. Everywhere
the residual identification is unique. Put \(K=\mathbb Q(U)\).

Choose a finite set \(\Sigma\) containing infinity, two and all bad
primes, enlarged to unpack the residual module as in \hyperref[sec:twoinputs]{the two-form argument}.
Fix local
quadratic characters there in a nonempty family. Count signed
fundamental discriminants by absolute value. Fixed twists permute
the corresponding families, preserving the height outside \(\Sigma\).
The initial dimension parity \(p_i\) is fixed on each family.
All limiting statements concern a fixed finite list before passage
to the height limit.

For the \(i\)-th system write \(S_i\) for the residual Selmer group
and \(F_{i,j}\subset S_i\) for the image from precision \(2^j\).
In particular \(F_{i,1}=S_i\). Retain the labelled configuration
inside \(\sum S_i\), including all linear incidences, and the binary
Cassels--Tate lifting forms \(b_{i,j}\) on \(F_{i,j}\), whose radicals
are \(F_{i,j+1}\). Take isomorphism classes under \emph{one} common
linear change of basis. Equivalently, choose a uniform basis of the
sum. A law gives all finite histories. We do not name a cocycle,
a Frobenius or a local evaluation of a Selmer vector. Giving actual
subgroups of a fixed Galois cohomology group together with evaluations
would be a stronger observation. In the converse direction we will
often need only the subspaces.

The integral order in question is the image \(T\subset\mathbb Z_2^I\)
on this \emph{list} of points, generated by the diagonal scalars and
the tuples of good traces. All Galois traces give the same order by
Chebotarev and closedness. We do not include independent choices of
bad operators, or claim to see a kernel of evaluation on the list.
The depth \(D_{ij}\) is the largest exponent of agreement of the two
representations, equivalently of all good traces, allowing infinity.
For the equivalence see the four-matrix argument in
\hyperref[th:mutual]{Mutual depth}.

For the exact pairing probabilities take the following local
conditions, denoted below by (L).

\begin{itemize}
\item Use the original P11.1 forms with \(U\) trivial at two. Use twists
  unramified at two. Assume complex conjugation is a transvection
  on \(U\).
\item At a primitive residual level prime use the same Steinberg sign
  throughout and an unramified twist. At every other prime in the
  union of the levels require trivial residual inertia and a ramified
  twist. A form good at such a prime is allowed.

\end{itemize}
These restrictions specify one positive-density experiment. They
are unnecessary for the theorem on pairwise depth one below. They
can be imposed without inspecting any varying Selmer classes.

\subsection{The depth and the leading trace space}

\begin{theorem}[Inverse at the first differing pairing]\label{th:firstinverse}
Under (L), recover every \(D_{ij}\) as the first index \(k\)
for which \(F_{i,k}\ne F_{j,k}\) with positive limiting probability.
An empty set of indices means infinity.

Take any cluster of forms agreeing to depth \(D\ge2\), index one
form by \(0\) and choose bases in which the matrices agree modulo
\(2^D\). Put
\[
 Z_i(g)=2^{-D}(\rho_i(g)\rho_0(g)^{-1}-1)\bmod 2,\qquad
 V=\langle [Z_i]\rangle\subset H^1(\mathbb Q,\operatorname{End}U).
\]
Here \(Z_0=0\). The binary space \(C\subset\mathbb F_2^I\) of
affine functions evaluated on \(([Z_i])_i\) is recovered exactly.
In fact the image of the order modulo coordinatewise \(2^{D+1}\) is
\[
               \mathbb Z_2{\bf1}+2^D C\pmod {2^{D+1}}.          \tag{IS1}
\]
This is a statement about the image in the product of truncated
coefficient rings. In general its kernel in \(T\) is larger than
\(2^{D+1}T\).

Up to \(F_{D-1}\) there is one common history. Conditional on it,
on \(W=F_{D-1}\) the tuple of forms at step \(D-1\) is uniform on
\[
                        C\otimes\operatorname{Alt}(W).          \tag{IS2}
\]
Equivalently each independent upper triangular position is an
independent uniform word of \(C\). Here a conditional law
means the limit on a fixed positive-mass stratum.
\end{theorem}

For four labels with every pair at depth \(D\), the only possible
nontrivial affine relation is the sum of all four. On a surviving
plane the dependent case gives the eight even words with probability
\(1/8\) each. The independent case gives all sixteen with probability
\(1/16\) each. A zero bit means that the entire plane survives.
Thus a plane needs no choice of basis or even the values of the
pairings. In odd parity use a surviving three-space. The zero form
has radical the whole space and each nonzero form is determined by
its radical line, since the quotient is a binary plane. Both
experiments have positive mass by P11.1 and the common history.

How often does \emph{one} twist exhibit the whole relation space?
Put \(c=\dim C\), \(m=\binom{\dim W}2\). The conditional probability
that the only relations are \(C^\perp\) is zero for \(m<c\) and
\[
                      \prod_{j=0}^{c-1}(1-2^{j-m})
\]
otherwise. Indeed the \(m\) sampled words must span \(C\).
They form a uniform \(m\)-by-\(c\) matrix in any basis, so count
independent columns successively. On a three-space the square
has probability \(21/64\) of revealing precisely its one relation.
Testing just the specified four-term sum on a plane is easier,
but a single plane necessarily introduces extra relations.

\subsubsection{Why these are exactly trace relations}

Changing a matching adds a coboundary, since the commutant of four
residual basis matrices over any common truncation consists of the
scalars. Restriction to \(G_K\) is injective on the cohomology in
question. Indeed \(H^1(S_3,\operatorname{End}U)=0\) by first taking
invariants by the order-three subgroup. They are \(\mathbb F_4\)
with the remaining involution acting by Frobenius, a free binary
module for that involution.

For any coefficients of even sum, vanishing of the combined trace
difference means
\(\operatorname{tr}(Z(g)\bar\rho(g))=0\) for every \(g\), where
\(Z\) is the same combination of the \(Z_i\). Subtract the equations
for \(sg,g\), with \(s\in G_K\). This gives
\(\operatorname{tr}(Z(s)\bar\rho(g))=0\) for every \(g\).
The residual matrices span the full matrix algebra, so \(Z(s)=0\).
The converse follows from the trace of a commutator. This identifies
the annihilator of the space in (IS1). Products give no additional
first differences by the product rule. In particular these are
relations among good-trace derivations. The observation identifies
their represented binary configuration, without specifying vectors
in a preassigned ambient cohomology basis.

\subsubsection{What happens at the fixed places}

Put \(r=D-1\). The \hyperref[th:onedigit]{one-digit comparison}
gives the common history through \(F_r\). Its proof also covers
mixed good and residually unramified Steinberg primes, since the
inertia difference \(P\) before twisting can be zero. By
\hyperref[sec:localdiff]{the local difference formula}
the difference at step \(r\) is the restriction to \(F_r\) of
\[
 L_i(x,y)=L_{i,\Sigma}(x,y)+
       \sum_s e(Z_i(\sigma_s)n_{x,s},n_{y,s}),                  \tag{IS3}
\]
on the common \(S=F_1\). Here \(e\) is the residual determinant,
\(s\) runs through moving ramified primes, \(\sigma_s\) denotes
Frobenius and \(n_{x,s}\) the residual inertia value. The formula
uses the common middle term at precision \(D\) in
\href{https://arxiv.org/pdf/2103.08530v3}{Morgan--Smith, Definition 3.2}.
The fixed terms compare lifts of local Kummer classes from precision
\(r\) to \(D\), taking the residual difference modulo the initial
local condition and pairing with \(y\).

We claim that any linear combination with zero cohomology class
has zero combined form. For a nonempty combination, conjugate one
participating nonbase representation by \(1+2^D X\) so the sum of
cocycles is identically zero. This changes neither the common
matching nor the local subgroups at precision \(D\).

At odd ramified twist primes with trivial residual inertia the local
condition comes from invariant halves of lattice vectors. Indeed
the twisted inertia difference is twice an invertible matrix.
For a common invariant half \(n/2\), take the connecting cocycle
using \(n/2^{D+1}\). Subtracting the base cocycle gives exactly the
linear difference in matrices divided by \(2^D\), evaluated on the
common residual vector after applying the residual action. Thus
these differences sum to zero. At a primitive prime the saturated
inertia line is common to precision \(D\) and the sign is fixed.
All invariant points come from this line and their connecting
cocycles agree by taking roots there. At good unramified primes
the conditions coincide. At infinity \(H^1\) vanishes by induction
from the trivial subgroup of the group of order two.

At two work before the unramified twist. In a base adapted basis
write the connected lines modulo \(2^D\) as
\((1,2^{D-1}a_i)\), with \(a_0=0\). For inertia \(\tau\) with
cyclotomic value \(-1\), apply
\((\rho_i(\tau)-1)/2\) to the first basis vector. Its first entry
is odd and its image generates the line. The second entry gives
\(a_i=(Z_i(\tau))_{21}\) in binary units. The shear
\(1+2^{D-1}a_i E_{21}\) commutes with the common action modulo
\(2^D\), since that action is residually trivial. It carries the
base line onto the other line and therefore identifies the finite
flat groups by the torsor argument of the one-digit comparison.
The Kummer subgroups match under this shear by
\href{https://arxiv.org/pdf/1301.4724v4}{Česnavičius, Proposition 2.5(d)}.
On cocycles the lift difference is linear in \(a_i\), so its sum
also vanishes. This proves the claim without any assumption that
the fixed terms average to zero.

\subsubsection{Counting the characters of the law}

Use \href{https://arxiv.org/pdf/2207.05674v2}{Smith I} and
\href{https://arxiv.org/pdf/2207.05143v2}{Smith II}, abbreviated I and II.
Use the full-parameter count and the fixed-parity moment inversion
in \hyperref[sec:countsign]{the sign calculation}
and the two following subsections. Here is the modification required
for the whole vector. In a random ordered independent tuple test
a sum of upper triangular entries from (IS3), allowing a different
combination of \(i\)'s for each pair of positions. Unless all
combinations vanish in cohomology, some pair has nonzero combined
matrix at a \(\sigma\in G_K\). Such a class factors through the
unpacked extension of I, Definition 3.6, and the class of this
element is a singleton. At every position of this class the polar
block between those two tuple arguments is nonzero. No other pair
changes that block. Thus the rank grows without bound, even after
the bounded-rank terms at \(\Sigma\) and the bounded codimension of
the old local conditions. The binary quadratic sign has mean
\(o(1)\). II, Proposition 7.7 is applied only to copies of \emph{one}
module with full ramification submodule, where every symmetric
matrix of determinants commutes with the connecting maps. Hence
the two sign subsets are allowed. Adding any fixed number of
further independent arguments leaves the argument unchanged.

The moment inversion therefore kills each such character at every
fixed initial dimension. On an initial grid class the differences
are fixed. I, Theorem 6.2 applied to the base form makes its bounded
history independent of them in the limit. In particular the
positive chance of all earlier forms vanishing on a ready class
shows that the differences there are alternating on all of \(S\).
Restriction from \(S\) to \(W\) is onto on alternating forms.
Adding the uniform base form proves (IS2). The possible empty test
spaces in dimensions zero and one do not affect recovery. For
depth at least two this proves separation at exactly the asserted
index. Infinite agreement gives equality at every finite stage.
The depth-one case follows below.

\subsubsection{A consequence for multiplication}

The degree \(D\) part for the coordinate filtration
\(T\cap 2^j\mathbb Z_2^I\) is \(C\), and products of \(s\) such
classes have image exactly the span of the coordinatewise
\(s\)-fold products in degree \(sD\). Thus the law determines this
whole multiplication map, including its kernel. These images need
not exhaust those graded pieces. If the points are affinely
independent then \(C=\mathbb F_2^I\), and subtracting constants
in (IS1) and applying Nakayama in the ambient lattice gives
\(T=\mathbb Z_2{\bf1}+2^D\mathbb Z_2^I\). This recovers the full
projected order in that case.

\subsection{The other side of the threshold}

\begin{theorem}[Independence for distinct reductions modulo four]\label{th:depthone}
Take any fixed finite list as in Data retained, with \(D_{ij}=1\)
for every distinct pair. In particular we may take distinct fixed
quadratic twists of a single system, provided their differences
are nontrivial on \(G_K\). Conditional on the fixed local family,
the following law holds.

\begin{enumerate}
\item With probability tending to one the sum of all initial spaces
   in \(H^1(\mathbb Q,U)\) is direct.
\item Their dimensions are asymptotically independent with the respective
   fixed-parity laws of P11.1.
\item Given the dimensions, the limiting marked histories are independent
   chains of uniform alternating forms and their radicals.

\end{enumerate}
Consequently the only input to this limiting law for a pairwise
depth-one list of given size is its parity vector. Without conditioning,
the mixing weights are exactly the joint parity probabilities. Those
weights are themselves observed from the initial dimensions. This
proves an equivalence for this class of lists and these marks.
\end{theorem}

\subsubsection{Full ramification tuples}

We give the joint count, since no independence assertion follows
from the marginal laws. Let \(N_i\) be the twisted coefficient
module before the variable twist. Work with
\(N=\bigoplus_i N_i^{a_i}\), for fixed nonnegative integers \(a_i\),
\(a=\sum a_i\). All modules use the same starting tuple
\((K/\mathbb Q,\Sigma,2)\) and the same residual sections. The
spaces of initial parameters are those of II, \S{}\S{}5--7. For clarity,
a tuple consists of an old class and vectors \(n_s\in (U^a)^{\sigma_s}\)
at moving primes. The space \(M_0\) imposes just the fixed local
conditions, of bounded codimension. The dual parameter group is
\(R=\bigoplus_s ((U^a)^\vee)^{\sigma_s}\). The conditions in
\(M_0\) are separate by component and
\[
                        |M_0|=|R| .
\]
Indeed apply the size calculation at the end of II, Proposition 7.7
to each single module at full \(Q\). There are no invariants and
no universal classes by P11.1. The hypotheses on class frequencies
follow from II, Notation 8.4(3--5), distributing representatives
inside each class as in the two-form count.

We use good filtered grids and refinements of II, \S{}\S{}8--10. All errors
here are for fixed tuple lengths. Bad grids may be discarded even
with the product of fixed powers of the individual sizes as weight,
by Hölder and II, Theorem 2.6 on each factor, whose two Tamagawa
ratios are one. II, Propositions 9.2--9.3 give the refinement weights
and the negligible character errors. We need no bound for the
largest Tamagawa ratio of the direct sum.

Let \(Q\) be the ramification submodule of II, Definition 5.2.
We show that outside a set of twists of negligible mass, Selmer
tuples independent within each factor have \(Q=U^a\). Any proper
\(Q\) gives a nonzero binary row killing all ramification differences
by simplicity and \({\rm End}_{S_3}U=\mathbb F_2\).
The common value of that row is invariant and thus zero. Project
II (5.3) along the row. The connecting term need not vanish for
a mixed row, so \emph{one must not discard it merely because the row
of inertia values is zero}. We use a full subtuple to control this term.

Choose from the tuple a maximal set of entries with jointly
independent \emph{ramification vectors}, i.e. independent as rows in
\(\bigoplus_s U^{\sigma_s}\). Their subtuple has full ramification
submodule. Any omitted entry \(y\) has ramification values
\(\sum_j c_j n_{j,s}\) in these rows. The difference of the
cohomology classes is an old class \(\phi\). Subtracting the
moving equations II (5.2) gives
\[
 \phi(\sigma_s)=\sum_j c_j
       (\delta_{y,\sigma_s}-\delta_{j,\sigma_s}) n_{j,s}
                  \quad\text{in }U_{\sigma_s}.                 \tag{IS4}
\]
Here \(\delta\) is the local connecting map from four-torsion,
and \(U_\sigma\) denotes coinvariants. Spin, pairwise symbols and
the common varying twist cancel. At residual identity the difference
of the connecting maps is exactly the first Galois difference
matrix at precision one. For each distinct pair this matrix is
nonzero at some \(\sigma\in G_K\), by restriction injectivity and
failure of congruence modulo four.

Fix a full subtuple with sizes \(a_i'\). Outside a set of twists of
negligible mass, each pattern in \(U^{\sum a_i'}\) occurs at the
large positions of every detecting class. It also occurs arbitrarily
often among the possible prefix positions and among the late
identity positions of I, Definition 4.19. The estimate proving both
assertions will also enter the moment calculation.

\begin{itemize}
\item For full \(Q\), borderline tuples (II, Definition 6.5) have
  negligible expected count by II, Proposition 6.11 with
  \(Q_0=Q= N[2]\), summing over the proper \(Q_1\).
  The corresponding ratio is one and the number of large identity
  indices minus twice the number of small and medium indices grows
  linearly in the number of positions.
\item For every subset of full nonborderline tuples the expected count
  is bounded by a constant times its size divided by \(|R|\), plus
  \(o(1)\). Indeed in II (5.4) the ignorable terms have total
  absolute contribution after averaging bounded by
  \(\exp(O_a(|S_{\rm pos}|))(c_{\rm bilin}+c_{\rm Cheb})=o(1)\)
  by Proposition 9.3, where \(S_{\rm pos}\) indexes the moving
  positions. Proposition 6.8 leaves only boundedly many other dual
  parameters for each such tuple.
\item The position counts tend to infinity by II, Notation 8.4(5),(7).
  Missing a pattern, or having only boundedly many occurrences,
  has proportion \(o(1)\) in independent unrestricted coordinates
  and hence also in \(M_0\). This proves the assertion simultaneously
  for the finitely many subtuple types.

\end{itemize}
Varying a single row at a detecting class in (IS4) rules out any
nonzero coefficient from a different factor. For the remaining
rows the connecting maps coincide. Thus the old class is zero
in coinvariants at every class, so is zero by I, Remark 3.7 and
\(H^1(S_3,U)=0\). This also handles a subtuple of size zero.
Consequently any tuple independent within each factor is jointly
independent and full outside negligible mass. Conversely joint
dependence always precludes full \(Q\). Taking bases with bounded
dimensions, then removing the cap by the marginal laws, proves
directness. For two factors it proves that the initial spaces
differ with positive probability, already by the positive marginal
probability of a nonzero space. This completes the depth test.

\subsubsection{Mixed moments}

Write \(J(t,n)=\prod_{l=0}^{t-1}(2^n-2^l)\). We claim
\[
 \lim {\mathbb E}\prod_i J(a_i,\dim S_i)
                    =2^{\sum_i a_i(a_i+1)/2}.                 \tag{IS5}
\]
The preceding reduction and uniform integrability allow us to count
only full nonborderline tuples. Their proportion in \(M_0\) tends
to one, since each pattern occurs at least three times at large
identity positions for almost every unrestricted tuple. Such
positions are not pariahs in II, Definition 6.3.

In the character sum above, II, Proposition 6.6 and Remark 6.7
identify every unignorable dual tuple as \(r_s=\Gamma n_s\)
for an equivariant alternating map \(U^a\to (U^a)^\vee\).
Indeed the differences agree and there is no invariant offset.
Conversely these maps give unignorable tuples by Definition 6.1
and are distinct for full \(Q\). They are symmetric binary
matrices of copies of \(e\).

For a matrix with a cross entry between distinct factors, take
the two test vectors of II, Definition 7.2 supported on those
two copies. On a detecting residual-identity class, duality via
the individual determinants turns the discrepancy in (7.1) there
into \(e((\delta_i-\delta_j)v,w)\), nonzero for suitable \(v,w\).
Thus the map is cancellable. By Proposition 7.3 its quadratic
phase on the moving coordinates has polar rank tending to infinity.
Fixing the old class adds at most a linear term by II (5.2).
Restricting to \(M_0\) costs bounded codimension. Restore the
omitted negligible proportion of parameters for each of these
boundedly many phases and apply the quadratic sum estimate II (7.3).
Their total contribution tends to zero.

For a block diagonal matrix each phase is identically zero by II,
Proposition 7.4 on each factor and polarization on two copies of
the \emph{same} factor. The number of these symmetric matrices is
the right hand side of (IS5). This proves (IS5) without applying the
identical-copy assumption of Proposition 7.7 to unlike modules.

These moments determine the joint law here. Compare a subsequential
law with the product of its marginals. Their difference annihilates
all products of powers of \(2^{n_i}\) by triangularity. Keep fixed
powers on all but one variable. By Hölder with exponent three on
the fixed weight, the resulting signed coefficients in \(n\) are
\(O(2^{-n^2/3+O(n)})\), since the individual nullity probabilities
are \(O(2^{-n(n-1)/2})\). Their generating function vanishes at
\(\pm2^j\) for every \(j\ge0\), by fixed parity. On radius \(2^m\)
its maximum is at most \(2^{3m^2/4+O(m)}\), whereas Jensen's
formula for a nonzero series after removing its initial power
requires \(2^{m^2+O(m)}\). Thus every coefficient vanishes.
Freeze one dimension and repeat, using the same bounds with
indicators. This proves independence of the dimensions.

\subsubsection{Going through all the pairings}

On a common initial grid class the separate initial spaces and
their ramification maps are fixed by I, Proposition 4.8. For
bounded ranks and any fixed number of steps we have the pattern
availability just proved. In particular one may take prefix
indices zero on \emph{every} summand. For any nonzero character of
the tuple of current forms choose a summand on which its wedge
is nonzero. On that summand choose two linear functionals whose
exterior product detects it, extending from the current space
to the initial one. Use the two late positions to realise these
functionals times \(u,v\in U\) with \(e(u,v)=1\), identically
zero on the other summands. These positions give precisely the
two separating maps in I, Definition 4.19(5) for this test
vector on the sum.

Apply the restricted simultaneous grid test, (J6)--(J7), in Section~\ref{sec:primary}
with these positions. Only one component is active. The higher
class of the orthogonal sum fixes exactly the previous diagonal
forms, the cross blocks being identically zero. The test only
uses a single chosen pair of active positions in I, Definition
6.3 and \S{}\S{}6.2, 8. The size and class conditions (1--3) there
in Definition 4.19 follow as for one module from II, \S{}10.4,
since the grid data are common and the sum has bounded rank.
The orthogonal sum has the invariant sum of the quadratic
refinements. No readiness for \emph{cross} wedges is asserted.
This uses the restricted test proved in the linked argument.
The sum need not be fully ready for I, Theorem 6.2.

Every nontrivial character therefore has vanishing unnormalised
mean with any fixed earlier history imposed. Fourier inversion
and induction give independent transitions. Removing the rank
cap costs arbitrarily little by the marginal laws. This gives
all finite histories, hence also the law on infinite histories.

\subsection{Removing the local matching assumptions}

Exact probabilities such as \(1/8\) in (IS2) use local matching.
For reconstruction alone the tails of a much smaller observation
suffice. Return to Data retained, \emph{without} (L). Put
\[
 m_{i,k}=\log_2|\operatorname{Sel}_{2^k,i}|,\qquad
 n_{i,k}=m_{i,k}-m_{i,k-1}=\dim F_{i,k},\qquad m_{i,0}=0.
\]
Use the specified primary component throughout. The equality follows
by applying \(2^{k-1}\) to the Selmer group killed by \(2^k\).

\begin{theorem}[Recovering congruences from sizes alone]\label{th:sizes}
For any pair and \(h\ge1\) the following are equivalent.

\begin{itemize}
\item \(D_{ij}\ge h+1\).
\item \(m_{i,h}-m_{j,h}\) is bounded in absolute value over all twists.
\item The difference has bounded support in a subsequential limiting
  joint law of sizes.

\end{itemize}
If the depth is too small, either sign of the difference exceeds
every fixed bound in magnitude with positive lower density, even
in any one fixed local family. Thus \emph{every} subsequential law gives
the same depth, as the first unbounded difference. These laws exist
along subsequences by marginal tightness. We need no joint convergence
theorem in the presence of arbitrary fixed-place mismatches.

For a cluster agreeing modulo \(2^D\), \(D\ge2\), write
\[
                      R_i=n_{i,D-1}-n_{i,D}.
\]
For \(J\ne\varnothing\) and \(i\notin J\),
\[
 [Z_i]\in\operatorname{Aff}\{[Z_j]:j\in J\}
 \quad\Longleftrightarrow\quad
 R_i-\sum_{j\in J}R_j \text{ is bounded above}.                \tag{IS6}
\]
Again the bound is uniform on twists or fails with positive lower
density beyond each cutoff. The minimal affinely dependent subsets
therefore follow from the joint size law. Over the binary field
each has its unique relation with all coefficients one, and
subtracting minimal supports generates all relations. This
recovers (IS1) and the multiplication consequence without (L).
\end{theorem}

\subsubsection{A common subspace of bounded codimension}

Whenever \(k<D\), the local conditions at precision \(k\) coincide
outside \(\Sigma\). At a moving ramified prime the connecting class
of an invariant half uses precision \(k+1\), and at all remaining
good primes the condition is unramified. Imposing zero at the
fixed places gives a common strict Selmer group. Its index in
each group is bounded by the product of the orders of the local
\(H^1\)'s at \(\Sigma\). These are uniformly finite since there
are only finitely many local twists at each fixed place. This
proves boundedness for \(h<D_{ij}\). In fact both groups embed
with bounded cokernel in the common group relaxing \(\Sigma\).

Take \(k=D-1\). The image \(W_*\) of the strict group in residual
cohomology has bounded codimension in every \(F_{i,D-1}\).
On \(W_*\) choose one common level-\((D-1)\) lift with zero
localisations at \(\Sigma\). In the difference formula at step
\(D-1\) the fixed places now contribute zero. Indeed local lifts
of the zero class can be taken to be the same coboundary in the
common middle module. Thus
\[
       (b_{i,D-1}+b_{0,D-1})|_{W_*}=B_i|_{W_*},\qquad
 B_i(x,y)=\sum_s e(Z_i(\sigma_s)n_{x,s},n_{y,s}).              \tag{IS7}
\]
Here \(B_i\) is defined on the whole initial space of the base
form, even when the other initial spaces differ from it. It is
symmetric because \(Z_i\) is traceless by the common determinant.
A coboundary contributes zero on fixed vectors in each term,
so the \(B_i\) depend linearly on the classes. If there is an
affine expression as in (IS6), the form on \(W_*\) is the same
linear combination of those of the contributing labels in \(J\).
Restriction to codimension \(c\) decreases rank by at most \(2c\).
Subadditivity proves the bound in (IS6).

\subsubsection{Seeing a missing relation}\label{sec:inverse-upper}

Use a base label in \(J\), called \(0\). Select labels in \(J\)
whose differences form a basis of their span, of dimension \(t\).
If the affine inclusion fails, adjoining label \(i\) gives \(t+1\)
independent differences. In a random ordered basis of the base
initial space of any fixed dimension \(n\), the strictly upper
triangular entries of these \(t+1\) matrices \(B\) are asymptotically
uniform, even with any prescription on their diagonal entries
in the following additive sense. The probability of a specified
upper pattern together with a diagonal event differs by \(o(1)\)
from the uniform upper probability times the probability of the
diagonal event. The base pairing history also has its independent
single-form law.

Indeed in the character count for (IS3), omit the fixed terms and
allow any diagonal character in addition to a nonzero test on
the upper entries. The diagonal is linear even on the unrestricted
ramification parameters by symmetry of each local summand.
Consequently it does not change the polar rank. The same count
with extra arguments and the fixed-parity inversion apply, using
only the base module. All these statistics are fixed on each initial
grid class before applying the base history estimate. This argument
does not assert that \(B_i\) is alternating off \(W_*\).

Let \(n\) tend through large allowed dimensions \emph{after} taking
the height limit for each \(n\). Require the base to retain its
initial space through any fixed precision \(h\ge D\). This has
positive limiting probability at each \(n\). For the selected
\(t\) matrices require zero upper entries and diagonal entries
zero beyond the first \(t\) basis vectors. The latter event has
probability bounded below at fixed \(n\) by the reciprocal of
\(|{\rm GL}_n(\mathbb F_2)|\), since the common kernel of the
\(t\) diagonal functionals has dimension at least \(n-t\).
For \(B_i\) prescribe an identity submatrix between the first
and last \(\lfloor n/2\rfloor\) vectors. The preceding character
calculation gives positive lower density for the intersection.
All \(B_j\), \(j\in J\), have rank at most \(t\), and \(B_i\)
has rank at least \(\lfloor n/2\rfloor\). Since the base pairing
at \(D-1\) vanishes, (IS7) gives
\[
             R_j=O(1)\ (j\in J),\qquad
             R_i\ge\lfloor n/2\rfloor-O(1),
\]
with constants independent of \(n\). This proves the reverse
direction of (IS6).

For a pair of finite depth \(D\ge2\) take just the base in \(J\).
The base has \(m_{0,h}=hn\). The other initial dimension is at
most \(n+O(1)\) by the strict comparison at level one, and it
drops by at least \(\lfloor n/2\rfloor-O(1)\) at level \(D\).
Thus the difference at every fixed \(h\ge D\) is unbounded on
the indicated positive-mass events. Interchange the base to
reverse its sign. At depth one the independent initial dimension
law alone suffices, by making one initial dimension arbitrarily
large and the other minimal. This finishes the proof.

For elliptic curves within this scope, the same equivalence holds
with \(2^h\)-Selmer near-companionship over \(\mathbb Q\). The
relaxed group above supplies the comparison homomorphisms, and
bounded kernels and cokernels force bounded log-size difference.
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Definition 7.12 and Theorem 7.13}
(\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.11 and 7.12})
give the sufficient extra digit. Here the residual module is given
and the inverse test recovers the next digit at every fixed height
within the stated binary family.

\subsection{Explicit losses of information}

\begin{corollary}[A square and a frame at 431]\label{th:squareframe}
Let \(E=[1,-1,1,-9,-8]\). Write \(E_m\) for its quadratic twist
by \(m\). Use the two lists of twist parameters
\[
  (1,41\cdot337,97\cdot337,41\cdot97),\qquad
  (1,41\cdot337,97\cdot337,41\cdot97\cdot337).
\]
Their marked limiting laws coincide, including all lifting pairings.
Their good-trace orders have respective index \(16,8\) in
\(\mathbb Z_2^4\) and special fibres
\[
 \mathbb F_2[X,Y]/(X^2,Y^2),\qquad
 \mathbb F_2[X,Y,Z]/(X,Y,Z)^2.
\]
Thus even the embedding dimension and the nonvanishing of a mixed
product can be lost. These examples use eigenforms of different
conductors. They do not give four newforms of the same squarefree
level. One may compare all the good operators at a common multiple
of the levels on the old and new eigenpackets.
\end{corollary}

\paragraph{Proof.}
The curve has discriminant \(-431\), good ordinary reduction at
two with \(a_2=-1\), and multiplicative reduction at 431. Its
two-division polynomial \(4x^3-3x^2-34x-31\) is irreducible
modulo three and has discriminant \(16(-431)\). Thus \(U\) has
full image, with unique quadratic subfield
\(\mathbb Q(\sqrt{-431})\) in \(K\). Use the elliptic curve at
431 as in \hyperref[th:mutual]{the two-form example}.

More generally take independent positive prime square classes
\(q_i\equiv1\bmod8\) which are squares modulo 431. They remain
independent over \(K\). Each binary vector \(v\) denotes the
twist by \(\prod q_i^{v_i}\). The first differences are the
corresponding quadratic characters times the identity in additive
notation, independent on a basis by restriction to \(G_K\). Distinct
points always have depth one. All parities agree for \emph{every}
variable twist by the \hyperref[th:twistlaw]{root sign formula}
at the original level. Indeed the fixed character is positive and
trivial at 431, even when the variable twist is itself ramified at
some \(q_i\). Thus the theorem applies on every fixed local family
for these primes, and summing gives equality on all discriminants.
The same reasoning allows any further fixed local specifications.

On a subset \(V_0\) of the cube define \(u_i(v)=2v_i\). The good
order is
\[
                         \mathbb Z_2[u_1,\ldots,u_s]\big|_{V_0}.
\]
Indeed every trace is a scalar times a product of the \(1-u_i\).
Conversely prescribe a three-cycle in \(K\) and the sign pattern
negative only at \(q_i\). Chebotarev supplies a good prime with
odd base trace and that pattern, recovering \(u_i\). For the two
lists the first is a binary plane and the second is an affine frame.
On the plane a basis is \(1,u_1,u_2,u_1u_2\) in independent
coordinates. On the frame it is \(1\) and twice the three nonbase
point indicators. Taking determinants and using \(u_i^2=2u_i\)
gives the claimed orders and fibres. In particular with the same
first two coordinate marks the product survives only on the plane.

\subsubsection{A difference at any specified product degree}

Take as points the faces of a finite simplicial complex on \(s\)
vertices, including the empty face. The order has basis
\(u_J=\prod_{i\in J}u_i\) for faces \(J\). The other monomials
reduce to these by the square relations or vanish. The evaluation
matrix is the inclusion matrix of faces times the diagonal entries
\(2^{|J|}\), hence triangular with nonzero diagonal after ordering
by size. Its special fibre has the square-zero variable presentation
with precisely the nonfaces set to zero.

For every \(h\ge2\) use \(2h\) vertices, all subsets of size less
than \(h\), exactly two \(h\)-faces and no larger faces. Take the
two top faces disjoint in one example and overlapping in one
vertex in the other. The laws coincide and all marked products
agree through degree \(h-1\). Even the Hilbert functions agree.
The kernel of multiplication of degree one against degree \(h-1\)
has dimension zero versus one. Indeed its basis consists of the
vertices omitted by both faces, since each coefficient at a covered
vertex can be tested using the face with that vertex deleted.
This distinguishes the algebras even after forgetting the generators.
Arbitrarily many suitable primes exist by Chebotarev.

\subsubsection{A quadratic expression with a cubic correction}

There is also a filtered example with five \emph{fixed} good operator
marks. Denote the bits by \(a,b,c,d,e\) and the corresponding
twice-indicator shifts by \(A,B,C,D,E'\). Use the following
two sets of sixteen points.

\begin{itemize}
\item Take \(ab=cd\) and \(e=0\), together with \(e=1\) and the first
  four bits of weight \(0,1,4\).
\item Take the graph \(e=ab\mathbin{\rm xor}cd\).

\end{itemize}
Use \(41,97,337,353,433\) as the five prime square classes in
this order. The respective good primes \(2069,907,197,449,677\)
have base traces \(11,3,-15,15,-1\). Each shift is
\(1-T_\ell/a_\ell(E)\) for the corresponding prime, in both
examples. In each order take the list
\[
  1,\quad A,B,C,D,E',\quad
  \text{all ten distinct pairs except }CD,\quad E'AB .
\]
After dividing each column by its displayed power of two this
is a binary evaluation basis. For the first set, restriction to
\(e=0\) gives ten independent columns by testing weight zero,
the four singletons, the four mixed pairs and the full set.
On the remaining six points the six columns involving \(e\)
give the constant, the four bits and \(ab\). On the graph the
substitution for \(e\) gives all sixteen squarefree monomials
in four bits by triangular operations. The four products with
\(e\) supply the triples and \(eab\) supplies the full monomial.

The displayed integral list spans both orders. Indeed the first
set gives \(AB+CD=2AB\), and on the graph
\[
                     AB+CD=2E'+2AB-E'AB .
\]
All monomials of degree at least three are divisible pointwise
by eight, and the lattice generated by the list contains the
whole ambient lattice times eight by the evaluation basis.
The index valuation in each case is \(5+18+3=26\).
In the special fibres the fourth radical power vanishes and
the third is spanned by the nonzero \(E'AB\), since every
degree-three column is a multiple of that column modulo twice
the order. The common marked presentation through degree two
has the five square relations and \(AB+CD=0\). In the actual
algebra the same expression is zero in the first case and
\(E'AB\ne0\) in the second. This concerns the indicated marks.
It makes no assertion about removing a correction by a generator
change or equality of the full associated graded rings.

The finite check \texttt{check\_selmer\_inverse.py}
uses integer point counts, quadratic symbols and binary row
reduction. Run from the extracted archive with Python 3.12.3.

\begin{verbatim}
python3 replay/check_selmer_inverse.py
\end{verbatim}

It checks the five named good operators, the two four-point
evaluation bases in affine coordinates, the word counts, the
sixteen-point bases and the integral identities. Add the flag
`--pari` for a second calculation with PARI/GP 2.15.4. It
checks all 32 conductors and 160 traces on the actual twists, and
computes the four character lattices in Hermite normal form. Both
sixteen-point orders have elementary divisors \(1,2^{[5]},
4^{[9]},8\), where brackets denote repetitions. The mixed products
are tested in those integral bases. Neither computation estimates
a density or tests a sample of Selmer groups.

\subsection{Can a trace relation be lifted one digit further?}

The preceding counterexamples use depth one. At larger depth one
can sometimes read a second layer even when the affine span is
proper. The observable below uses no marking of lifts of Selmer
classes.

\begin{theorem}[Lifting a relation among traces]\label{th:nextdigit}
Under (L) take a cluster of common depth at least \(D\ge3\).
For \(a\in C^\perp\) ask whether there are integral coefficients
\(c_i\equiv a_i\bmod2\), with sum zero, satisfying
\[
           \sum_i c_i t_i=0\bmod 2^{D+2}
                         \quad\text{for every }t\in T.          \tag{IS8}
\]
Condition on \(S\) of any fixed allowed dimension at least two
and on every \(F_{i,D}=S\). This has positive probability.
On this event
\[
                         \sum_i a_i b_{i,D}                     \tag{IS9}
\]
is identically zero if (IS8) holds and asymptotically uniform on
\(\operatorname{Alt}(S)\) otherwise. In particular the law recovers
\[
        C'=(T\cap 2^{D+1}\mathbb Z_2^I)/(
                         T\cap 2^{D+2}\mathbb Z_2^I)
                \ \subset\ \mathbb F_2^I
\]
using division by \(2^{D+1}\). For four distinct leading points
forming an affine plane the index valuation is \(3D+1\) if their
relation fails to lift, and at least \(3D+2\) otherwise.
\end{theorem}

\subsubsection{The next Galois class}

Take \(a\ne0\) and any integral lifts of sum zero. As above choose
bases with \(\sum c_i Z_i=0\) as cocycles. Put \(P=D+1\), \(l=D-1\).
Then
\[
 W_c(g)=\left(2^{-P}\sum_i c_i \rho_i(g)\right)
                   \rho_0(g)^{-1}\bmod2 .
\]
This is a cocycle. The cross terms in the product formula have
valuation at least \(2D>P\). The common twist cancels out.
At fixed \(c\), the class after alignment is determined by the
combined traces, by the restriction and trace argument above.
Changing \(c\) by twice a row of sum zero changes the class by
the corresponding combination of the \([Z_i]\), and gives all of
\(V\). Consequently (IS8) holds exactly when \([W_c]\in V\).
Indeed the trace test applies to all group elements by Chebotarev,
and a linear identity with these coefficients on all traces holds
on the generated order by the two-dimensional trace product identity
with common determinant. If (IS8) holds we can take \(c\) and bases
such that \(W_c=0\) as a cocycle, adjusting a participating nonbase
factor by \(1+2^P X\).

\subsubsection{Adding local lifts}

Write \(M_{i,h}=T_i/2^h T_i\) for the lattice truncations, with the
variable twist understood. Use actual local cocycles representing
Kummer classes, including all coboundaries. Suppose a tuple \(z_i\)
of such cocycles at precision \(P\) agrees through precision \(l\).
In the base coordinates its weighted sum is a cocycle modulo
\(2^P\). Indeed the sum of the matrix differences vanishes there
and the mixed error is divisible by \(2^{D+l}\). Modulo base Kummer
cocycles its value is
\[
                  2^{P-1}\eta_v(W_c,\bar z).                   \tag{IS10}
\]
Here the notation means inclusion from residual cochains. The
following verification describes \(\eta_v\), linear in \(W_c\)
and in the residual local input separately. Two inequalities used
in the verification are \(2l\ge P\) and \(D+l\ge P\).

At an odd ramified twist prime with trivial residual inertia the
local cocycles are
\[
        z_i(g)=(\rho_i^{\rm tw}(g)-1)t_i/2\bmod 2^P,
        \qquad \bar t_i\in U^{G_v}.
\]
This includes adding coboundaries by changing \(t_i\) by twice
a vector. The twisted inertia difference divided by two is a unit
matrix, so \(t_i\) agree modulo \(2^l\) by evaluating at inertia.
The base term uses \(\sum c_i t_i\). Products of differences in
the matrices divided by two and in the parameters vanish modulo
\(2^P\) by \(2l\ge P\). The remaining residual cocycle is
\(W_c(g)\bar\rho(g)\bar t_0\). At moving primes its pairing with
a second argument gives exactly the summand of (IS3) with \(W_c\).

At good unramified primes the sum is unramified. At a primitive
prime the local cocycles are sums of coboundaries and unramified
cocycles valued in the inertia line. Every Frobenius value on
that line is allowed, since its characteristic-zero eigenvalue
is \(\pm p\) at the prime \(p\). Normalize a primitive column
of the tame difference by a common unit pivot, and use the same
complementary vector in every basis. The resulting line vectors
agree modulo \(2^D\) and their weighted sum vanishes modulo
\(2^P\), by expansion of the inverse pivot and the matrix identity.
One can take the coboundary vector in the complement alone,
since a line coboundary is unramified. Its coefficient is
determined by inertia using the pivot and thus agrees through
\(l\). Subtracting these coboundaries leaves line coefficients
agreeing through \(l\) on Frobenius. Summing now gives a base
coboundary and a base line cocycle, by \(D+l\ge P\). At infinity
there is no local cohomology.

At two write the slopes modulo \(2^P\) as \(s_i\in2^l\mathbb Z_2\),
with \(s_0=0\). Applying the inertia column computation above
and expanding its unit denominator gives
\[
              \sum_i c_i s_i=2^{P-1}W_c(\tau)_{21}\bmod 2^P.
\]
Indeed the denominator changes only in \(2^l\) and the numerator
is already in \(2^l\). On the fibre product of the \(M_{i,P}\)
over the common \(M_l\) consider the generic map to \(M_{0,P}\)
\[
       (v_i)\longmapsto
           \sum_i c_i v_i-2^{P-1}W_c(\tau)_{21}E_{21}v_0 .
\]
It is equivariant by \(D+l\ge P\) and residual triviality at two.
It preserves the connected parts by the slope identity, since
the first coordinates agree through \(l\). Thus it extends over
the integers. Here are details for the use of finite flatness.
Reduction to level \(l\) is faithfully flat on the ordinary
groups and on their multiplicative and étale pieces, with the
common identification at \(l\) from the one-digit argument.
The fibre product is finite flat with these fibre products as
its multiplicative and étale pieces. This follows by lifting a
common section and adjusting differences in the kernels fppf
locally. A generic map preserving the two pieces extends there
by étale equivalence and Cartier duality. After an unramified
extension trivialising the étale quotients, on each component
one pushes the source torsor forward by the map of multiplicative
parts. The resulting generic isomorphism to the target torsor
extends by properness of the finite isomorphism torsor. Addition
and descent follow by flatness.

The tuple of cocycles represents a flat class on that fibre
product. Indeed their generic torsors come with identifications
of their reductions using the common cocycle. These isomorphisms
of reduced torsors also extend by properness. The fibre product
of the torsors with these identifications is a torsor by faithful
flatness of the reduction maps. Pushing forward by the corrected
map gives a flat class on the base, proving (IS10) with residual
term \(W_c(\tau)_{21} E_{21}\bar z\). This step is why matching
the connected lines just through \(l\) suffices.

\subsubsection{Adding global lifts}

Take \(x,y\in S\). Since all \(F_{i,D}=S\), each reduction from
\(D\) to \(l\) on global Selmer classes is onto. For instance the
successive layers through \(D\) all have \(\dim S\) generators,
and the kernel at the last reduction is the initial Selmer group.
Choose a common level-\(l\) Selmer lift of \(x\) and level-\(D\)
lifts \(x_i\) represented by cocycles agreeing exactly through
\(l\), adjusting by coboundaries. Their weighted sum at level
\(D\) is \(2^l\) times a residual cocycle. It belongs to the base
local conditions everywhere by (IS10) reduced one digit, since local
Kummer cocycles lift from \(D\) to \(P\). The residual preimage
is therefore Selmer by the preimage convention. Subtract its
inclusion from one \(x_i\) with odd coefficient. This arranges
\(\sum c_i x_i=0\) as cochains at level \(D\).

Choose cochain lifts \(f_i\) of these cocycles to precision \(P\)
with weighted sum zero, again adjusting at an odd coefficient.
Then \(\sum c_i d_i f_i=0\bmod 2^P\), since the lifts agree
through \(l\). In Morgan--Smith, Definition 3.2 the weighted
sum of the global correction cochains is consequently a closed
two-cochain. Its local invariants sum to zero. At each place
choose local Kummer cocycle lifts \(z_i\) of the \(x_i\).
Their sum with weights reduces to zero modulo \(2^D\), so by
(IS10) its residual preimage is \(\eta_v\) modulo the initial
Kummer condition. This ambiguity pairs trivially with \(y\).
The result for (IS9) is exactly (IS3) with \(W_c\) in place of
\(Z_i\) and fixed terms from (IS10).

If (IS8) holds this expression is identically zero. Otherwise the
new class is independent of \(V\). Apply the upper triangular
character count above to \(W_c\) together with a basis of \(V\).
The new expression on the initial space is fixed on each initial
grid class and has the same growing polar-rank test. Alternation
of this last expression is needed only on the specified event,
where it is (IS9). The event imposes zero earlier base forms through
\(D-1\) and zero difference forms for \(V\) on \(S\). It has
conditional probability \(2^{-(D-1+\dim V)\binom{\dim S}2}\)
given the initial dimension. Independence of the base history
and uniformity of the additional upper triangular entries give
the assertion.

Finally the liftable rows are exactly \((C')^\perp\). Necessity
follows by testing on the intersection lattice. Conversely
start with any integral lift of sum zero of a row killing \(C'\).
It kills \(C\subset C'\). On \(T\cap 2^D\mathbb Z_2^I\) its
evaluation divided by \(2^{D+1}\) modulo two factors through
\(C\), since it vanishes on the next intersection. It kills the
constant word and extends to a functional on the ambient binary
space represented by an even row. Subtract twice an integral
sum-zero lift of that row. This gives (IS8) because constants and
that intersection generate \(T\). For the index assertion each
coordinate grade below \(D\) contributes codimension three,
grade \(D\) contributes one and grade \(D+1\) contributes zero
or one. A full grade stays full by multiplication by two.

This test reads whether a row lifts. It need not specify the
integral coefficients of a lift. At \(D=2\) the discarded product
of divided differences has order \(2^{2l}=4\) and can survive
modulo eight. The argument for (IS9) stops there.

\subsubsection{Reading the second layer without sorting twists}\label{sec:inverse-second}

In fact (L) is needed here for the exact probabilities only. There
is an inverse using the \emph{unstratified} marked law. Return to the
systems of \hyperref[sec:inverse-data]{Data retained} with \(D\ge3\), and use \(a\in C^\perp\).
On each twist form the observables
\[
 X=\bigcap_i F_{i,D},\qquad
 L=\sum_i(\dim S_i-\dim F_{i,D}),\qquad
 H_a=\operatorname{rank}\left(\left.\sum_i a_i b_{i,D}\right|_X\right)
                    -2L .                                      \tag{IS11}
\]
Then (IS8) holds if and only if \(H_a\) has support bounded above.
For a row which lifts, the bound is uniform on twists. Otherwise
each upper tail has positive lower density, even in each fixed
local family. As in (IS6), one may use any subsequential limiting
law. In particular this recovers \(C'\) without access to any
local label.

\paragraph{Proof of the support test.}
Fix aligned bases and a sum-zero lift \(c\) of the row. There is
a subspace \(X_*\subset X\) of codimension at most \(L+O(1)\)
such that on \(X_*\)
\[
                     \sum_i a_i b_{i,D}= B_{W_c},                \tag{IS12}
\]
where the right side is the moving sum in (IS7) for \(W_c\).
All constants may depend on the list and the precision, never
on the twist or its initial Selmer dimensions.

Indeed use the common level-\(l\) group relaxing \(\Sigma\) as in
the size test. For each label the reduction image from level \(D\)
has index in this relaxed group bounded by a constant times
\(2^{\dim S_i-\dim F_{i,D}}\). More precisely the base-two logarithm of
the index \emph{inside} the level-\(l\) Selmer group is
\(m_{i,l}-(m_{i,D}-\dim S_i)=\dim S_i-\dim F_{i,D}\),
since the kernel is the initial Selmer group. Thus intersecting
all the images costs index at most \(2^{L+O(1)}\). Take the
group of tuples of level-\(D\) Selmer cocycles reducing to exactly
one common level-\(l\) cocycle. It surjects onto this intersection
of classes, by adjusting coboundaries. Impose zero restrictions
\emph{as cocycles} at \(\Sigma\), at bounded additional index.
Indeed each local group of cocycles is finite, by finiteness of
local cohomology and of the coboundaries. Take \(X_*\) to be the
residual image of the resulting tuples. This proves the claimed
codimension since \(X\) lies in the residual image of the relaxed
group.

For each such tuple the calculation of the weighted sum of global
lifts applies verbatim outside \(\Sigma\). At \(\Sigma\) use the
zero local cochain lifts. In particular the residual correction to
the tuple is Selmer for every label and zero there as a cocycle.
Only good reduction with unramified twist and the invariant-half
calculation at moving primes are used. This proves (IS12), including
for the fixed twists allowed in Data retained. If the row lifts
choose \(W_c=0\). Restriction loses at most \(2L+O(1)\) in rank,
giving the bound.

Conversely, if the row fails to lift then \([W_c]\) is independent
of a basis of \(V\). It is traceless. Indeed in each ratio to
\(\rho_0\) the trace of the difference from the identity is
divisible by \(2^{2D}\) by the determinant equation. Repeat
\hyperref[sec:inverse-upper]{the upper entry test} with this basis
and \(W_c\), for large allowed initial dimension \(n\) of the
base. Require full survival of the base through \(D\), bounded
rank for every basis matrix (zero upper entries and diagonal
supported on the first \(\dim V\) positions), and rank at least
\(\lfloor n/2\rfloor\) for \(B_{W_c}\) by prescribing the rectangular
block there. The same proof gives positive lower density at
each \(n\). On this event the common strict image through \(l\)
has dimension \(n-O(1)\), and every initial dimension is at most
\(n+O(1)\). By (IS7) the rank of each step-\(l\) pairing is bounded,
so \(L=O(1)\). Thus \(X\), then \(X_*\), have bounded codimension
in the base initial space. Formula (IS12) proves
\(H_a\ge\lfloor n/2\rfloor-O(1)\), as required.

\subsection{Full reconstruction on arbitrarily long lists at squarefree levels}

\begin{theorem}[Opposite signs at several levels]\label{th:oppseveral}
For every \(D\ge5\) there is an infinite set of primes \(q\)
with the following property. At each level \(431q\) use the
two lines \(f_{q,+},f_{q,-}\) of the
two-depth theorem~(\xref{I.2}{th:pairdegrees}).
On any \(m\ge1\) pairs every mutual good-trace depth is \(D\).
The leading space is
\[
  C=\{v\in\mathbb F_2^{2m}:
             v_{q,+}+v_{q,-}\text{ is independent of }q\}.
\]
The joint marked law, even without sorting twists by local character,
recovers the \emph{entire} projected order
\[
 T=\mathbb Z_2{\bf1}
        +2^D\{y\in\mathbb Z_2^{2m}: y\bmod2\in C\},\qquad
 v_2[\mathbb Z_2^{2m}:T]=D(2m-1)+m-1.                            \tag{IS13}
\]
In particular two complete pairs give a dependent quartet.
Taking one sign at each of four primes in the same set gives an
independent quartet with the very same six depths. The two index
valuations are \(3D+1\) and \(3D\). These are lists from several
squarefree levels. No quadratic twisting is used to create the points.
\end{theorem}

\paragraph{Proof.}
In the selection \(\mathcal Q\) there, require
\[
 v_2((q+1)/2)=D-2,\qquad v_2((a_q(E)-q-1)/4)=D-4.
\]
The simultaneous digit law gives density
\(2^{-4}2^{-(D-1)}2^{-(D-3)}=2^{-2D}\) before further selection.
Both elliptic depths are \(D-2>2\), so both lines have last
unramified precision \(D\) at \(q\). Their
\hyperref[th:mutual]{mutual depth}
is exactly \(D\). They have \(U_{431}=1\). On each finite
list (L) allows the common twist to be ramified at all selected
primes and trivial at 431 and two. The required local prescriptions
are compatible by choosing the remaining squarefree factor in a
residue class. Either sign at infinity is available.

Pass to an infinite subset on which the common representation
modulo \(2^D\) is fixed up to conjugacy, and match the bases.
Indeed these reductions are unramified outside \(2,431,\infty\).
At each successive digit lifts of any one such reduction differ
by cocycles with values in \(\operatorname{End}U\). There are
only finitely many classes unramified outside that set. Restrict
injectively to \(G_K\) as above, and use the finiteness of the
square classes of \(K\) of even valuation away from a fixed finite
set, by the unit theorem and finiteness of the class group.

At a selected \(q\), for the same tame generator and Frobenius
lift put
\[
 \rho_{q,\sigma}(\tau_q)=1+2^D M_\sigma,\qquad
 F_\sigma=\rho_{q,\sigma}(\operatorname{Frob}_q).
\]
The matrices \(M_\sigma\) are primitive, square-zero and satisfy
\(M_\sigma(F_\sigma-\sigma I)=0\) by the Steinberg quotient line.
The residual Frobenius is a transvection by inertness in the
quadratic resolvent. Thus both reduced matrices have kernel and
image the line \(\operatorname{im}(\bar F-I)\). There is only
one such nonzero binary matrix. Consequently the leading difference
of the signs is unramified at \(q\). It is nonzero by exact mutual
depth. By the same finiteness argument pass to an infinite subset
on which this difference is a \emph{single} nonzero class. We need
no density statement for this subset.

Different levels separate at depth \(D\) by inertia at either
added prime. On inertia at \(q\) any affine relation has equal
coefficients on its two signs, since the other levels are good
there and coboundaries vanish there. A sum of complete pairs
vanishes exactly when the number of pairs is even, by the common
nonzero class. This proves the description of \(C\).

Finally \emph{no nonempty relation lifts} in (IS8). Suppose a lift with
coefficients \(c_i\) exists and select one participating pair at
\(q\). Subtract its trace equation at \(g\) from that at
\(\tau_q g\) and divide by \(2^D\). All systems agree modulo
four, giving
\[
  \operatorname{tr}((c_+ M_++c_- M_-)\rho_0(g))=0\bmod4
                          \quad\text{for all }g .
\]
The trace pairing on a lifted residual basis makes the matrix
in parentheses zero modulo four. Both coefficients are odd.
Thus the matrices are unit multiples modulo four, yet
\(F_+\equiv F_-\bmod4\) and their quotient eigenvalues are
opposite. The two Steinberg equations force \(2M_+=0\bmod4\),
contradicting primitivity. This step uses only good traces through
Chebotarev, even though the proof evaluates inertia.

By the lifting theorem \(C'\) is full. Nakayama gives
\(2^{D+1}\mathbb Z_2^{2m}\subset T\), proving (IS13) since
\(\dim C=m+1\). Thus (IS6) and (IS11) recover the order from
any limiting law. In particular one need not know which signs
belong to which added prime to reconstruct the lattice.

There is also a finite-dimensional probability test. Use (L) with
positive discriminant and trivial twist at 431 and two. The common
root number is positive by the
\hyperref[th:twistlaw]{sign formula},
since \(W_{431}=-1\) and every added prime ramifies in the
twist. Conditional on the initial space being a plane surviving
everywhere through \(F_D\), put
\(s_q=b_{q,+,D}+b_{q,-,D}\) in its one binary coordinate.
The \(m-1\) bits \(s_q+s_{q_0}\) for \(q\ne q_0\) are jointly
uniform. Indeed every nonempty sum is the test (IS9) for a
nonempty even collection of pairs, and is fair. This is how
the next stage detects all the missing directions simultaneously.
The independent sublist uses (IS1) alone.

\subsection{Scope of the inverse question}

\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Conjecture 7.15} (\href{https://arxiv.org/pdf/1203.0620\#page=17}{arXiv 7.14})
concerns near-companionship of elliptic curves and isomorphism
of torsion modules. Here the input is a distribution of marked
flags for simultaneous twists. The size test uses unbounded
support even on one fixed local family.
The distinct-modulo-four theorem uses an extension of Smith's
moment calculation and the restricted grid argument. It does
not require an independence theorem for arbitrary direct sums.

\href{https://hexagonmath.org/pdf/2612.04853v1}{Tong, Theorems 1.1--1.2}
classifies universal first-pairing relations for a family with a
rational point of order two and supplies simultaneous witnesses.
Here the full binary residual image and the variation of the
inertia vectors give the law (IS2) at the first differing step.
A different experiment fixes the initial spaces by restricting the moving
primes to three-cycles. That population does not sample the
residual-identity positions used here.

The squarefree construction uses different levels within each
quartet. The loss of information at depth one is realised by
modular twists of 431. Determining the whole projected order
of an arbitrary dependent deeper cluster, or recovering arbitrary
local marks outside (L), remains open here.

\section{Recovering four-torsion from two-Selmer ranks}\label{sec:splitnear}

The preceding chapter recovers congruence depths in a family of
modular forms. At the first step we can dispense with the modular
family entirely. For an elliptic curve over a number field \(K\) set
\[
 s_E(d)=\dim_{\F_2}\operatorname{Sel}_2(E^d/K),\qquad
                   d\in K^\times/K^{\times2}.
\]
Always twist both curves by the same \(d\). They are
\emph{two-Selmer near-companions} when the difference of these
dimensions is uniformly bounded. This is equivalent to
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Definition 7.12} (\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.11}).
Both spaces surject onto a space of the smaller dimension,
and bounded kernels and cokernels give the converse.

\begin{theorem}[Four-torsion and two-Selmer near-companionship]\label{th:splitnear}
Let \(K\) be a number field, \(M=K(E[2])\) with
\(\Gal(M/K)=S_3\), and \(A/K\) any elliptic curve. Then
\[
 \sup_d|s_E(d)-s_A(d)|<\infty
 \quad\Longleftrightarrow\quad E[4]\simeq A[4]\quad
                         \text{as }G_K\text{-modules}.
\]
Suppose the two-torsion modules agree and the four-torsion
modules differ. Fix a finite set \(S\) containing infinity, the
dyadic places and both bad sets. For each \(m\ge1\) infinitely
many \(d\), square throughout \(S\), give
\(s_E(d)=2m+O(1)\), \(s_A(d)=O(1)\), with bounds independent
of \(m\). Outside \(S\) the twist ramifies at \(m\) split primes
of \(M\) and one prime of three-cycle Frobenius.
\end{theorem}

With \(S_3\) image on \(E[2]\), the forward implication is the
converse of \href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Theorem 7.13} (\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.12})
at \(p=2,\ k=1\). It strengthens the conclusion of
\href{https://doi.org/10.1090/tran/7563}{Yu, Theorem 2.1}
(\href{https://arxiv.org/pdf/1610.01195\#page=2}{arXiv Theorem 2}),
which gives \(E[2]\simeq A[2]\) without the image hypothesis,
as predicted by
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Conjecture 7.15} (\href{https://arxiv.org/pdf/1203.0620\#page=17}{arXiv 7.14})
at \(n=2\).

\paragraph{Proof. The local calculation.}
Mazur--Rubin give sufficiency over every finite extension of \(K\).
For necessity we assume the bound only over \(K\). By Yu we may
identify \(V=E[2]=A[2]\). We prove the quantitative separation
when the four-torsion modules differ.
For a fixed curve the Kummer conditions are maximal totally
singular spaces for the same local quadratic refinements
throughout its twist family. We use \cite[Proposition 2.4,
Lemma 3.7, Theorem 3.9 and Propositions 5.8--5.9]{III-KMRsha}.
Localising the classes unramified outside \(S\) gives a maximal
totally singular space \(U\) in \(\bigoplus_{v\in S}H^1(K_v,V)\).
The kernel imposes zero at all places in \(S\). We call it the
strict group.

At a good odd split prime, take a Frobenius lift \(\sigma\).
For a ramified quadratic character \(\chi\), inertia acts on
the twisted two-power torsion by a sign, so its local two-primary
subgroup is exactly \(V\). It maps bijectively to points modulo
doubling. On choosing \(2Q=P\in V\), the cocycle
\(\chi(g)\rho_4(g)Q-Q\) takes the following values at a tame
inertia generator and at \(\sigma\), respectively.
\[
 P,\qquad
 \left(\frac{\rho_4(\sigma)-1}{2}+
             \frac{\chi(\sigma)-1}{2}I\right)P\pmod2.       \tag{N1}
\]
They determine the class. Changing the unit part toggles the
second map by \(I\). Comparing curves cancels this term.

\paragraph{Two choices of primes.}
For independent global classes we may prescribe their evaluations
in \(V/(\sigma-1)V\) while retaining the residual and abelian
actions of \(\sigma\), by \cite[Lemma 3.5]{III-MRtwists} and Chebotarev.
In particular we can enlarge \(S\) by transposition primes until
the strict group vanishes. Choose evaluations detecting a basis of
the original Selmer group. A new strict class would belong to
that group and vanish under all these evaluations.

At a finite list of fresh split primes we may prescribe one
ramified squareclass each, keeping \(d\) square at \(S\).
By weak approximation choose \(a\) with those values, valuation
one at the listed primes and valuation zero at the finite places
of \(S\). Write \((a)=IJ\), with \(I\) the product of the listed
primes. Take the ray modulus on the list and \(S\) deep enough
to force local squares, include real signs and the conductor of
the quadratic subfield of \(M\). Choose a prime \(\mathfrak r\)
in the ray class of \(J\), with three-cycle Frobenius in \(M\).
Indeed the ray field meets \(M\) just in its quadratic subfield,
and \(J\) has trivial sign since \(I\) splits and \(a\) is locally
square on the conductor. Thus Chebotarev applies in the compositum
\cite[Chapter V, Theorems 3.5--3.6]{III-MilneCFT}.
Writing \(\mathfrak rJ^{-1}=(b)\) with \(b\) ray-trivial gives
\(d=ab\). The extra prime has zero local cohomology and can
vary infinitely often.

\paragraph{Proof of the separation.}
In compatible bases write
\(\rho_{A,4}(g)\rho_{E,4}(g)^{-1}=1+2c(g)\).
The determinants agree. Thus \(c\) is trace zero, and it is not
a coboundary in \(\operatorname{End}V\), since a basis change
\(1+2B\) removes a coboundary. Now
\(H^1(S_3,\operatorname{End}V)=0\). Taking invariants by the
order-three subgroup leaves \(\F_4\), with the involution acting
by Frobenius, so additive norm and difference have the same
image and kernel line. Hence \(c(G_M)\ne0\). This conjugation-stable
additive subgroup contains an invertible matrix \(D\). The three
nonzero singular trace-zero matrices form one orbit, and the sum
of any two distinct ones is invertible.

Choose a totally singular complement \(L\) to \(U\) for the
quadratic structure of \(E\). Use \(L\) as one combined condition
at \(S\). Relaxing at a fresh split prime \(p\) now gives a space
mapping bijectively by inertia to \(V\). Indeed the enlarged
global image has dimension \(\dim U+2\), still with zero strict
kernel. Its old projection modulo \(L\) is onto already on \(U\).
A vector in the remaining kernel with zero inertia is old and
hence zero. Its local image at \(p\) is therefore a totally
singular plane transverse to the unramified plane, one of the
two ramified choices for \(E\).

Choose \(m\) such primes with \(c(\sigma_p)=D\), imposing zero
evaluation of all earlier pairs of basis classes at every new
prime. To keep both four-division actions fixed, start with a
lift in \(G_M\) giving \(D\). Earlier classes are homomorphisms
on \(G_M\). At each earlier prime one inertia element gives a basis
in its own two slots and zero elsewhere. Both four-division
actions there are unramified. Conjugation supplies all ordered
bases in those slots. They span \(V^2\), since invertible binary
matrices span the matrix space by elementary shears and row
permutation. Products of conjugates correct all evaluations
before applying Chebotarev.

Reciprocity gives zero cross evaluations also in reverse. The
old contribution vanishes by isotropy of \(L\), and the two
inertia vectors span the dual of the unramified plane. Hence
the \(2m\) classes form a basis for the combined relaxation.
Choose \(d\) matching their planes for \(E\). All survive on \(E\)
and none on \(A\), by (N1) and invertibility of \(D\).
Replacing \(L\) by the true old conditions costs at most
\(\dim U\) dimensions on either side. The argument uses the quadratic refinement of \(E\) alone.
\hfill\(\square\)

At \(431\) the gap of one in Section~\ref{sec:selmerline} thus
becomes unbounded on common twists. The two-torsion identification
is unique since \(S_3=\mathrm{GL}_2(\F_2)\) has trivial centre.
It cannot lift to the four-torsion, which recovers the distinct
connected lines by Section~\xref{II}{sec:connected}.

\begin{corollary}[Four-Selmer near-companions]\label{cor:fourselmer}
Let \(K\), \(E\) and \(A\) be as in Theorem~\ref{th:splitnear}, and
let \(4\mid n\). If \(E\) and \(A\) are \(n\)-Selmer near-companions
over \(K\) in the sense of
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Definition 7.12} (\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.11}),
then \(E[4]\simeq A[4]\) as \(G_K\)-modules. In particular
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Conjecture 7.15} (\href{https://arxiv.org/pdf/1203.0620\#page=17}{arXiv 7.14})
holds at \(n=4\) whenever one of the two curves has
\(\Gal(K(E[2])/K)=S_3\).
\end{corollary}
\begin{proof}
For a finite abelian group \(G\) write
\(r(G)=\dim_{\F_2}G[2]=\dim_{\F_2}G/2G\). For a subgroup \(S\),
\(0\to S[2]\to G[2]\to(G/S)[2]\) and the surjection
\(G/2G\to(G/S)/2(G/S)\) give
\(r(S),\,r(G/S)\le r(G)\le r(S)+r(G/S)\).
If \(f\colon G\to H\) has kernel and cokernel of order at most
\(C\), apply this to \(\ker f\subseteq G\) and \(f(G)\subseteq H\):
both \(r(G)\) and \(r(H)\) lie within \(\log_2C\) of \(r(f(G))\).
Hence the \(2\)-ranks of \(\operatorname{Sel}_n\) of the two
twisted curves differ by at most \(4\log_2C\) on every common
twist. Write \(n=2^km\) with \(m\) odd and \(k\ge2\). The
decomposition \(B[n]=B[2^k]\oplus B[m]\) splits the Kummer
conditions, so the \(2\)-rank of \(\operatorname{Sel}_n(B/K)\)
is that of \(\operatorname{Sel}_{2^k}(B/K)\).

Let \(B=X^d\) with \(X=E\) or \(A\), and
\(j\colon B[2]\to B[2^k]\) the inclusion. We claim that
\(j_*\) maps \(\operatorname{Sel}_2(B/K)\) into
\(\operatorname{Sel}_{2^k}(B/K)[2]\) with kernel of order at
most \(4^{k-1}\) and cokernel of order at most \(4\), so
\(|r(\operatorname{Sel}_{2^k}(B/K))-s_X(d)|\le2k\).
For \(X=E\) both bounds are \(1\), since \(E^d(K)[2]=0\).
Doubling on \(B[2^k]\) is \(i\circ\pi\) with
\(\pi=2\colon B[2^k]\to B[2^{k-1}]\) and \(i\) the inclusion.
The kernel of \(i_*\) on \(H^1(K,\cdot)\) is a connecting image
of \(B(K)[2]\), of order at most \(4\). So the \(x\) with
\(2x=0\) map by \(\pi_*\) into a group of order at most \(4\),
with kernel \(\operatorname{im}j_*\). The kernel of \(j_*\) is
the connecting image of \(B(K)[2^{k-1}]\), of order at most
\(4^{k-1}\) for every twist. It remains to show that
\(j_*y\in\operatorname{Sel}_{2^k}\) forces
\(y\in\operatorname{Sel}_2\). Locally, if \(j_*y_v=\kappa_{2^k}(P)\) then
\(\kappa_{2^{k-1}}(P)=\pi_*\kappa_{2^k}(P)=0\), so
\(P=2^{k-1}P'\) and \(\kappa_{2^k}(P)=j_*\kappa_2(P')\).
The local kernel of \(j_*\) is the connecting image of
\(B(K_v)[2^{k-1}]\), which is \(\kappa_2(B(K_v)[2^{k-1}])\).
Hence \(y_v\) lies in the local Kummer image and \(y\) is a
Selmer class. Each element of \(\operatorname{Sel}_{2^k}[2]\) in
\(\operatorname{im}j_*\) is thus \(j_*\) of a Selmer class.

So \(\sup_d|s_E(d)-s_A(d)|<\infty\), and
Theorem~\ref{th:splitnear} gives \(E[4]\simeq A[4]\).
\end{proof}

For \(n=4\) this is the full conjecture under the image
hypothesis. For \(n=2^k\) with \(k\ge3\) it gives only the
four-torsion, and \(E[8]\simeq A[8]\) suffices for \(4\)-Selmer
near-companionship by
\href{https://doi.org/10.1090/S0002-9947-2014-06114-X}{Mazur--Rubin,
Theorem 7.13} (\href{https://arxiv.org/pdf/1203.0620\#page=16}{arXiv 7.12}),
leaving a gap between the necessary and sufficient conditions at \(n=4\).

\subsection{Keeping the classes themselves}\label{sec:keepmarks}

For twists of a single curve we can choose which old global
classes survive. Write \(K(\sqrt\Delta)\) for the quadratic
subfield of \(M\). Take distinct squareclasses \(t_i\), include
their ramification in \(S\), and put
\(S_i=\operatorname{Sel}_2(E^{t_i}/K)\subset H^1(K,V)\).
The label \(x_i\) is the class of \(t_i\) modulo
\(\langle\Delta\rangle\).

\begin{theorem}[Simultaneous retention]\label{th:keepmarks}
Let \(L_i\subseteq S_i\) and \(D=\sum_iL_i\). Infinitely many
\(d\), square at \(S\), give
\(\operatorname{Sel}_2(E^{dt_i}/K)=L_i\) for all \(i\) exactly when
\[
       D\cap S_i=L_i,\qquad \dim S_i\equiv\dim L_i\pmod2
                            \quad\text{for all }i.             \tag{N2}
\]
With distinct labels and (N2), one may also add disjoint spaces
of new classes of arbitrary even dimensions.
\end{theorem}

We record the slightly more flexible form of the construction
needed when some additional old classes must stay. With
distinct labels, even without (N2), put \(M_i=D\cap S_i\).
We may prescribe \(M_i\oplus N_i\) with
\(\dim N_i\) any nonnegative integer congruent to
\(\dim S_i-\dim M_i\bmod2\), and \(D\oplus\bigoplus_iN_i\)
direct. The added coordinates are detected by inertia.

\begin{proof}
At any new ramified prime the retained unramified classes must
vanish by transversality. Hence their entire span vanishes
there and \(D\cap S_i\) survives. The parity change counts new
ramified transpositions modulo two by \cite[Theorem 3.9]{III-KMRsha}.
This count is even by Hilbert reciprocity for \((d,\Delta)\).

Use the preceding enlargement of \(S\) and identify the old space
with \(U\oplus U^*\), with quadratic form \(\xi(u)\).
Let \(Y_i\) be the actual old Kummer condition, so
\(U\cap Y_i=S_i\). At new split primes use two inertia inputs per
prime, with dual outputs given by unramified coordinates relative
to a chosen ramified plane. The relaxed global image is the graph
of an alternating matrix. Indeed zero inputs give an old strict
class, dimensions agree, and total singularity gives alternation.
The old corner is zero. When adding a prime we may prescribe its
links to all previous inputs by the evaluation lemma, retaining
the abelian action. Reciprocity supplies the transpose.
In the local equations the internal block can be any
\[
 (b+\ell(x_i))\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The linear form is arbitrary since the old multiquadratic field
meets \(M\) in at most its sign field. The constant absorbs
the unknown internal entry by (N1) and the ray choice.

\emph{Separating labels.}
On \(U\) and any even number of extra coordinates \(W\) we
can thus implement an arbitrary alternating matrix \(H_x\)
at each label, with equations
\[
       (\xi,\eta)=H_{x_i}(u,w),\qquad (u,\xi)\in Y_i,\qquad \eta=0 .
\]
Indeed, in coordinates on the label span of dimension \(k\), add
a single off-diagonal entry between inputs \(a,b\), multiplied
by \([x=y]=\prod_{\nu=1}^k(1+x_\nu+y_\nu)\).
Use auxiliary coordinates \(r_1,\ldots,r_{k+1},s_1,\ldots,s_{k+1}\)
with zero like blocks and cross block \(T\) unit upper bidiagonal,
of superdiagonal \(1+x_\nu+y_\nu\). Pair \(r_\nu,s_{\nu+1}\)
at actual primes, and \(r_{k+1},s_1\) at the last. Link \(a\)
to \(s_1\), \(b\) to \(r_{k+1}\). Elimination adds precisely
\((T^{-1})_{1,k+1}=[x=y]\) and its transpose, with unique
auxiliary solution. Disjoint blocks add.

\emph{Retaining marks.}
In \(D^\perp/D\) choose a totally singular complement to
\(((Y_i\cap D^\perp)+D)/D\) for each label. For a shared label
there are at most two such spaces. Under (N2) their intersections
with \(U/D\) have even dimensions, so their mutual distance is
even by three-Lagrangian parity. In a hyperbolic basis adapted
to the pair use dual vectors on the common part and the graph
of an invertible alternating matrix on the differing pairs.
This gives a common complement. The inverse image \(Z\)
contains \(D\) and intersects \(Y_i\) in \(M_i\).

Write \(P=\operatorname{pr}_U Z\). Then \(Z\) is given by
\(u\in P,\ \xi|_P=B(u,-)\) with \(B\) alternating, since
\(Z\cap U^*\) annihilates \(P\). Choose \(R\) onto with kernel
\(P\), extend \(B\) keeping \(D\) radical, and use the matrix
\[
                 \begin{pmatrix}\widetilde B&R^t\\R&0\end{pmatrix}.
\]
Its multiplier coordinates impose \(Ru=0\) and parametrise
\(\xi\) without repetition. Their number is
\(\operatorname{codim}P\equiv\dim S_i-\dim M_i\bmod2\),
by three-Lagrangian parity for \(U,Y_i,Z\) and even rank of \(B\).
Leave the requested free coordinates in disjoint blocks for
distinct labels and pair unused coordinates invertibly. A single
sufficiently large even \(W\) works for all labels.

In a basis starting with \(D\), omit every auxiliary block
incident to these initial rows. The old classes in \(D\) then
evaluate to zero before elimination. For \(u\in M_i\) with
\(\xi=0\) the multipliers vanish by injectivity of \(R^t\).
With zero new inertia we recover the original class. The free
coordinates prove directness by projection. Varying the last
three-cycle prime gives infinitely many choices.
\end{proof}

\section{Joint primary distributions}\label{sec:primary}
\subsection{Twisting a fixed pair instead of raising the level}
There is a second way to vary the Selmer group. Keep both newforms
of Section~\xref{I.2}{ch:15} at \(5603\) and give them the \emph{same} quadratic
twist. They have dimensions \(108\) and \(87\), but each has a
place at which its Tate module has rank two over \(\Z_2\).
It is this single factor that enters Smith's distribution theorem
\cite[Theorem 2.14]{III-SmithII}.

Order fundamental discriminants of both signs by absolute value.
Write \(s_{108},s_{87}\) for the two Selmer coranks at these places.
Theorem~\ref{th:twistlaw} gives
\[
\begin{array}{c|cccc}
(s_{108},s_{87}) &(0,0)&(0,1)&(1,0)&(1,1)\\ \hline
\text{density}&1/28&13/28&13/28&1/28 .
\end{array}
\]
The two signs are opposite until the twist ramifies at \(13\).
There the local sign forgets which Steinberg line we started with.
In particular both Mordell--Weil groups are finite on a set of
density \(1/28\). Indeed \cite[Theorem 1.1]{III-OAIsha} identifies
the two coranks with the rational ranks divided by \(108,87\).

Even with both ranks zero we can prescribe the primary group
\(B\oplus B\) at either one of these places with positive density,
for any finite abelian \(2\)-group \(B\).

We use the notation \(A_i,X_i,Y_i,p_b\) of
Section~\ref{sec:companionship}. We determine the joint law by
following both systems through the successive lifting pairings.
\begin{theorem}[Joint primary law at 5603]\label{th:jointprimary}
For any finite abelian 2-groups \(B_i\) define the desired
Selmer dimensions by
\[
 n_{i,j}=b_i+2\dim_{\mathbb F_2}(2^{j-1}B_i/2^j B_i),
 \qquad n_i=n_{i,1}.
\]
The density of twists with the specified ordered signs and
\(Y_i\simeq B_i\oplus B_i\) for both \(i\) is
\[
 \boxed{\displaystyle
 w(b_0,b_1)\,M(n_0,n_1)
 \prod_{i=0}^1\prod_{j\ge1}p(n_{i,j+1}\mid n_{i,j}).}            \tag{J1}
\]
Here \(w=1/28\) for each equal-sign pair and \(13/28\) for each
mixed pair. The initial probability \(M\), conditional on the signs,
is given by this table. For mixed signs, \(n_+\) and \(n_-\)
follow the signs, independently of the order of the two factors.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Signs & Starting dimensions & \(M\)\\
\midrule
Equal, with bit \(b\) & \(n_0=n_1=n\) & \(p_b(n)\)\\
Mixed & \(n_-=n_++1\) & \(2^{-n_+}p_0(n_+)\)\\
Mixed & \(n_-=n_+-1\) & \((1-2^{-n_+})p_0(n_+)\)\\
Any & All other cases & \(0\)\\
\bottomrule
\end{tabular}
\end{center}

All products terminate because \(p(b\mid b)=1\). These masses sum
to one. The conditional law is unchanged on any nonempty family
with fixed local quadratic characters at \(2,13,431,\infty\).
\end{theorem}

\paragraph{Both signs positive.} Formula (J1) gives the density of rank
zero on both factors with the actual \(X_i\) finite and prescribed,
without any conjecture on finiteness. Unequal generator counts
are impossible in this event, even on exceptional twists. Every
compatible prescription has positive mass. Given common dimension
two on this stratum, the two groups are \((\mathbb Z/2^{a_i})^2\)
with probabilities \(2^{-a_0-a_1}\) for \(a_0,a_1\ge1\).

\paragraph{Mixed signs.} The negative-sign finite quotient has either the
same number of binary generators as the positive one or two fewer,
up to density zero. In either ordered mixed family the probabilities
for the pair \((Y_+,Y_-)\) are

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.52\linewidth}c@{}}
\toprule
Outcome & Conditional probability\\
\midrule
Both trivial & \(C\)\\
Only \(Y_-\) trivial & \(C\)\\
Only \(Y_+\) trivial & \(0\)\\
Both nontrivial & \(1-2C\)\\
\bottomrule
\end{tabular}
\end{center}

Indeed \(n_+=0\) forces \(n_-=1\), and \(p_1(1)=2C\).
When \(n_+=2\), the negative starting dimension is one with
probability \(3/4\) and three with probability \(1/4\).
The corank on the negative sign comes from rational points by
\cite[Theorem 1.1]{III-OAIsha}. See Corollary~\ref{th:twoperiods}
for a simultaneous prescription at positive rank.

There are three steps. Identify the two first spaces using the
congruence modulo four and the one exceptional local condition.
The failure of congruence modulo eight makes the \emph{difference}
of the first pairings random on the intersection. At every later
step we lower a difference of pairings by one level on an auxiliary
lattice. This needs simultaneous tests on Smith's grids. Applying
a one-module distribution theorem to a direct sum would predict
spurious entries between the summands. We keep the source
abbreviations of Section~\ref{sec:companionship}. In the grid
argument I and II refer to Smith's two papers and MS to
Morgan--Smith.

\subsection{Lowering the higher differences}

Return now exclusively to 5603, so \(D=2\). Take \(B=N_0\oplus N_1\) and \(C=B/\Delta U\) with quotient
\(\phi\) and reverse map \(\psi\) induced by multiplication by two.
These are maps of twistable modules. On the common rational space
use twice the sum of determinants for \(C\). In the bases above the
new lattice is the inverse image of the diagonal two-torsion. Its
integral coordinates on a vector \((r,s)\) are
\((X,Z')=(2r,r-s)\). The new pairing is integral and perfect with
residual form
\[
 e_C((x,z),(y,w))=e(x,y)+e(x,w)+e(y,z).
\]
Indeed substitution gives also the integral term \(2e(Z',W')\)
which disappears on reduction. Thus \(\phi^\dagger=\psi\).
The action in these coordinates is
\[
 \begin{pmatrix}
 \rho_0&0\\ (\rho_0-\rho_1)/2&\rho_1
 \end{pmatrix}.
\]
In particular \(C[2]=U\oplus U\), with invariant quadratic refinement
\(\mathbf1_{x\ne0}+e(x,z)\). The connecting matrix at a
\(\sigma\) fixing \(U\) has lower left block \(Z(\sigma)\).
This is the reason to use the diagonal quotient even though its
two-torsion splits. The rational conditions are the direct sums on
both sides. They give dual local structures for the rescaled form,
and the automatic conditions away from \(\Sigma\) by I, \S{}4.
The maps respect the local conditions in both directions.

Write \(\pi(x,z)=x,\ \iota(z)=(0,z)\).
On two-torsion \(\psi=(\pi,\pi)\) and \(\phi(u,v)=\iota(u+v)\).
Thus \(\pi F_{C,1}\subset H\) and \(\iota S\subset F_{C,1}\). In fact
\[
                 \ker(\pi|F_{C,1})=\iota S.                   \tag{J3}
\]
For the reverse inclusion needed in (J3), suppose \(\iota z\)
satisfies a local condition. Its image in \(H^1(C)\) is represented
by a rational finite class. Lift this class on the rational space
to \(B\) and subtract its image from \((z,0)\) in \(H^1(B)\).
The result comes from \(H^1(\Delta U)\). Thus \(z\) is a sum of
classes satisfying the two original local conditions. The sum
is \(L_v\) where the conditions coincide, and the full local
space at 13 for mixed signs. The resulting global space is
exactly \(S\) in both cases by the calculation at 13. This
proves (J3).

For \(j\ge2\) take \(x,y\in F_{0,j}\cap F_{1,j}\) and put
\(T=F_{C,j-1},\ K'=\ker(\pi|T),\ \beta=b_{C,j-1}\).
We have
\[
 b_{0,j}(x,y)+b_{1,j}(x,y)=\beta(X,Y),\quad
 \pi X=x,\quad\pi Y=y,\qquad X,Y\in T\cap (K')^{\perp_\beta}.  \tag{J4}
\]
Indeed lift \((x,x)\) to \(u\in S_B[2^j]\) under \(2^{j-1}\).
Then \(\phi u\) is killed by \(2^{j-1}\) and \(X=2^{j-2}\phi u\)
works. Naturality in MS, Theorem 1.3(ii), or I (4.6), gives
\(\langle\phi u,Y\rangle_C=\langle u,\psi Y\rangle_B\);
putting an element of \(K'\) in place of \(Y\) gives orthogonality.
The ambiguity is in \(K'\cap (K')^{\perp_\beta}\).
Adding \(\pi^*\eta\) to \(\beta\) preserves the choices and changes
(J4) by \(\eta(x,y)\). This is the pairing comparison
on coefficient lattices.

\subsubsection{Enough independent coordinates}

On an initial grid class, keep \(n=\dim S\) bounded. The spaces and
maps on two-Selmer groups above are fixed in the parameters of I,
Definition 4.7 and Proposition 4.8, using the same ramification
sections for direct sums. Put \(c=\dim\pi F_{C,1}\), choose a basis
\(x_1,\ldots,x_n\) of \(S\) starting with a basis of this image,
extending first to \(H\), and take lifts \(X_l=(x_l,z_l)\) for
\(l\le c\). By (J3) these lifts
and the \(\iota x_i\) form a basis upstairs.

The following availability statement is for almost all twists,
uniformly for these bounded dimensions. On the potential prefix
indices and the potential late indices of I, Definition 4.19,
every prescribed vector in \(U^{n+c}\) occurs arbitrarily often as
the ramification values of
\[
                  x_1,\ldots,x_n,z_1,\ldots,z_c.               \tag{J5}
\]
It suffices that the number of occurrences exceed any fixed bound.
Here and below discard whole initial classes, using properties of
their two-Selmer parameters. We give the count since applying the
one-place theorem to \(C\) would bypass an extra submodule.

\begin{enumerate}
\item Choose \(i\) with \(F_{i,1}=S\), treating each possibility
   separately. For the \(x_l\) alone the full-\(Q\) count on
   \(N_i^n\) bounds all deficient tuples and hence those with the
   chosen larger factor. On a growing set of positions fixed by
   the residual action, independent
   uniform coordinates miss a given pattern except a bounded number
   of times with probability exponentially small in the set size.
   The same bound up to a constant holds on the bounded-codimension
   subspace. This also applies to the growing set of positions with
   the particular class \(\sigma\) of (J2), where \(Z(\sigma)\ne0\).
\item Regard the whole tuple as a Selmer element for
   \(N'=C^c\oplus N_i^{n-c}\). Its ramification submodule must be
   full outside the exceptional set in step 1. Otherwise a binary
   combination of the \(z_l\) with coefficients \(a_l\), not all
   zero, would agree at every position with a combination of the
   \(x_i\). Apply that relation to the difference of (5.3) of II
   at two positions of class \(\sigma\). The common diagonal
   connecting blocks cancel. The result is
   \[
        Z(\sigma)\sum_{l\le c}a_l(n_{x_l,s}-n_{x_l,t})=0 .
   \]
   All patterns on the \(x_i\) occur there, a contradiction.
\item For this full submodule use II, Proposition 6.11 with \(Q=Q_0=N'[2]\)
   (ratio one) to discard borderline parameters in the terminology
   of II, Definition 6.5. For the remaining full tuples Proposition
   6.8 bounds the number of unignorable dual parameters per tuple by
   a constant, since all its quotient factors are trivial.
   In the character sum of II, \S{}5.3 the ignorable terms contribute
   \(o(1)\) by Proposition 9.3 and \S{}6.1, also after restricting the
   parameter set. The size of the full parameter space divided by
   the number of dual parameters is bounded by a constant, since
   \(\dim (N'[2])^{\sigma_s}=\dim (N'[2]^\vee)^{\sigma_s}\).
   Thus the expected number of deficient full tuples is at most
   a constant times their unrestricted proportion plus \(o(1)\).
   Use the same elementary counting bound as in step 1. This is
   the argument of II, \S{}10.4 with the second step added.

\end{enumerate}
Smith II, Notation 8.4(5) gives balanced classes, and part (7)
supplies growing sets of early and late identity positions.
These are the two growth assertions used in steps 1 and 3.
In the use of Proposition 6.11 the number of large identity
positions minus twice the number of small and medium positions
grows linearly in the number of positions by 8.4(3--5). The errors
in Proposition 9.3 absorb the exponential in the number of positions
for our fixed modules.
All estimates count tuples, so they allow any choice of basis and
lifts on the class. The finitely many \(n,c\) under a fixed cap
cost a bounded sum. The height, size and initial class density
requirements of I, Definition 4.19(1--3), hold after discarding
negligible mass as in II, \S{}10.4. Proposition 9.2 of II accounts
for the multiplicities of refined tuples in the conductor count.

\subsection{A restricted simultaneous grid test}

We spell out the modification of I, Theorem 6.2. It concerns a
fixed list of alternating modules with bounded initial ranks, at
fixed step \(k\). Only diagonal blocks of their pairing matrix are
tested. On a common initial grid class fix all the forms through
step \(k-1\), hence the spaces at step \(k\). Choose \(k\) prefix
positions with all initial ramification zero, and two late positions
\(a,b\) as in I, Definition 4.19. In each component \(D\) denote
the residual ramification maps by \(a_D,b_D\). Require
\(\operatorname{rank}a_D\le1\) on its initial space. The second map
is unrestricted. Define the alternating form
\[
 t_D(v,w)=e_D(a_D v,b_D w)+e_D(a_D w,b_D v).                   \tag{J6}
\]
Restrict it to \(F_{D,k}\). For a test \(w_D\in\bigwedge^2 F_{D,k}\)
on each component, if \(\sum_D t_D(w_D)=1\), then
\[
 \frac1{|[x_0]|}\sum_{\substack{x\in[x_0]\\
                       \text{specified previous forms}}}
              (-1)^{\sum_D b_{D,k,x}(w_D)}=o(1).               \tag{J7}
\]
The bound is relative to the \emph{initial} class. Equivalently, with
any previous history imposed, the unnormalised distribution of
current forms is invariant up to \(o(1)\) under translation by
\((t_D)_D\). This follows by Fourier inversion in bounded dimension.

Here are the changes in the proof. The full readiness condition
I, Definition 4.19(5), would ask to separate arbitrary pairs in the
direct sum. In particular it would ask for tests across components.
For a fixed character we need only one translation on which it
takes the value \(-1\). The tuple of directions in (J6) supplies
that translation. The issue is to preserve the earlier forms
while varying this single tuple.

\begin{itemize}
\item \emph{The initial grid.} The higher class of the sum is exactly the intersection of the
  higher classes of the summands, since its forms are orthogonal
  sums. The covering by suitable prefixes in I, \S{}6.2 uses only the
  sizes, prime classes and symbols once the active indices have
  been chosen. Work on one such prefix, as in I, Theorem 6.4.
\item \emph{One expansion.} Choose \(u_D\) generating \(\operatorname{im}a_D\), zero for
  image zero. Construct \emph{one} governing expansion of I,
  Definition 8.6 for the direct sum with initial vector
  \((u_D)_D\), by lifting this vector under \(\omega^k\) as on
  p. 68 of I. All submodules and quotients in that definition
  commute with finite direct sums. The same restriction of the
  expansion at \(b\), with scalar function \(g\) in I, Notation 8.11,
  therefore gives \(g u_D\) in each projection. This construction
  requires a vector of the residual module fixed at the active
  prime, with no requirement that it be the inertia value of a
  \emph{single tested argument}.

  The bound on governing
  classes in Proposition 8.16 uses the size of the module and its
  field. In Proposition 8.19 the nested commutator with the \(k\)
  prefix inertias sends the chosen lift to its \(\omega^k\)-multiple
  in the selected prefix coordinate. This acts componentwise and
  gives every required array of multiples of the tuple with the
  \emph{same} coefficients. Thus Proposition 8.20, which requests
  differences in just that direction (the common offset disappears
  modulo the diagonal of Notation 8.8), and the density estimates
  of \S{}8.3 apply with the sum as coefficient module. There is no
  assertion of independent governing expansions.
\item \emph{Distinguishing the classes.} On the small product of I, Notation 8.3, impose strict signatures
  componentwise as in Theorem 8.12. One can include the value at
  the fixed \(b\) inertia in the signature, as in Definition 8.4.
  The number of joint signatures is bounded at fixed \(k\) and
  initial dimensions by (8.1) and the finite signature target.
  Include also the values at a bounded number of constant inertia
  generators detecting the entire initial space of each component.
  Such generators exist by (J5), using occurrences outside the fixed
  active set. Indeed any nonzero combination of the listed basis
  classes has a nonzero ramification value on some pattern. Successive
  choices thus need at most the initial dimension. These extra
  signature coordinates preserve the closure proof of Lemmas 8.5
  and 8.9. In (8.3) their values are constant, and (8.5) holds on
  their inertia since these primes belong to \(V_1\) of I, \S{}8.
  When extending over a zero-sum relation with coefficient one at
  the new point, the correction is therefore zero at these generators
  and their values extend unchanged.

  Normalise cocycles by vanishing at the first prefix inertia.
  This is possible since the value there reduces to zero on
  residual projection, so belongs to \(2D[2^k]\), and a coboundary
  changes the value by \(-2\) times any element of \(D[2^k]\).
  The remaining coboundaries are binary and fixed. An element
  with zero signature is zero by reduction to the binary kernel
  of Definition 8.2 and induction on its order.
\item \emph{Preserving the history.} To see closure, start with a point of the required history and
  signature. The set carrying certificates for all its normalised
  cocycles is closed by Lemma 8.9 and intersections. Indeed (8.4)
  holds with either the projected expansion or zero, by the rank
  condition at \(a\). This also works for cocycles of smaller
  order included in \(D[2^k]\), with zero expansion. The certificates
  preserve orders since the signature is injective. For a cocycle
  of order \(2^l\) its \(2^{l-1}\)-multiple has the same initial
  parameter everywhere on the piece. Indeed the constant inertia
  readings are preserved and distinguish these parameters.

  To check closure inside the prescribed history, adjoin a point
  in the closure of a common signature piece. By I, Definition 7.2
  there is a zero-sum-in-lines relation supported there with
  coefficient one at that point. In increasing order of earlier
  steps apply Lemma 8.10 to the smaller-order certificates. Each
  test wedge can be expanded into pairs with second argument in
  \(\ker a_D\), since the latter has codimension at most one.
  That argument is unramified at all varying positions. The
  zero expansion gives zero sum for each earlier entry. Its value
  at the added point must agree, so the radicals agree and the
  next step is on the same space. At the end the ranks through
  \(k\) agree, so containment of the strict signatures is equality
  by the order count at the end of Theorem 8.12. This proves
  closure of the pieces used in (J7).
\item \emph{The final sign.} At step \(k\) expand the character into the same kind of pairs.
  In a zero-sum-in-lines relation \(a'\), Lemma 8.10 gives zero
  if the first argument also has zero ramification at \(a\).
  Otherwise the coefficient of \(a'\cdot g\) is
  \(e_D(u_D,b_D w)\) for second argument \(w\).
  Summing gives exactly \(\sum_D t_D(w_D)\) in binary units.
  This replaces the last contraction in (8.9). Hence the
  discrepancy argument of Proposition 7.9 and Corollary 8.13
  gives the same vanishing test mean. The passage back to the
  suitable prefix and the initial class in \S{}\S{}8.3 and 6.2 only
  uses this estimate and the preceding size bounds.

\end{itemize}
This proves (J7) for the specified tests. In particular there is no
need to infer conditional independence from uniform marginals.

\subsection{Separating the two chains}

Work first in a good initial class of bounded dimension. All estimates
below are in mass relative to this class. Label \(S\) in a basis
adapted to \(H\), with the same labels on the intersection.

At the first step (J5) permits \(a_i(v)=l(v)u,\ b_i(v)=m(v)v_0\)
on \emph{both} original modules by restriction, for any linear forms
\(l,m\) on \(S\) and any \(e(u,v_0)=1\). Thus (J7) gives common
translations by \(l\wedge m\), which span all alternating forms
on \(S\). These translations are transitive on pairs with the
given difference \(L\) on \(H\). In fact one factor has initial
space \(S\), so its entire form can be translated arbitrarily,
and the other form on \(H\) is then its restriction plus \(L\).
Thus the larger form is uniform to \(o(1)\) on each initial class.
Average over classes in a random basis of \(H\) extended to \(S\).
By the signed count with the localisation test, conditional on both
starting dimensions the first forms are independent uniform forms
in the limit.

At step \(j\ge2\) fix the earlier original forms. A character is
specified by two wedges \(w_i\in\bigwedge^2 F_{i,j}\). If their
sum in \(\bigwedge^2 S\) is nonzero, the same choice of \(l,m\)
detects it by (J7) at \(k=j\).

Otherwise a nontrivial character is a common nonzero wedge \(w\)
on \(F_{0,j}\cap F_{1,j}\), by extending a basis of the intersection
to bases of the two spaces and then of their sum. Apply (J7) at
\(k=j-1\) to \(N_0,N_1,C\). Partition by earlier auxiliary forms
through \(j-2\). Choose \(l,m\) on \(S\) with
\((l\wedge m)(w)=1\). Use (J5) at \(a\) to set all \(x_i\) values
zero and the values of \(z_i\) to \(l(x_i)u\).
At \(b\) set the values of \(x_i\) to \(m(x_i)v_0\) and those
of \(z_i\) to zero. At the prefix use zeros everywhere.
The translation at step \(k\) is then
\[
                        (0,0,\pi^*(l\wedge m)).
\]
Indeed on the lifts the first map into \(C[2]\) takes values in
the second copy of \(U\), which pairs with the first copy at \(b\).
On \(\iota S\) it vanishes and the second map takes values in the
isotropic second copy.

Consequently this translation preserves \emph{all} the imposed original
history, including the two forms at \(j-1\). Formula (J4) makes the
character at \(j\) a function of these data and the auxiliary form
at \(j-1\), and the translation reverses its sign. For the finite
Fourier argument define that function to be zero when orthogonal
lifts do not exist. This exceptional condition is translation
invariant and never occurs on the specified actual history.
The resulting mean is zero in the limit. There are only boundedly
many histories in this calculation.

Thus, given the two starting dimensions, the two strings have
independent uniform alternating transitions at every fixed finite
depth. For a finite prescription it suffices to reach \(b_i\) at
the required step on each side, since the parity prevents any
further decrease. The probability of never reaching \(b_i\) in
the limiting chain is zero, since there is a positive chance of
decreasing from each larger state. The same holds for the pair
by the union bound. Summing over the local families gives (J1).

\subsubsection{What is being counted}

The simultaneous inputs are the weighted first difference (J2)
with a prescribed local reading when the signs differ,
the use of \(Z\) to force the extra coordinates in (J5), and the
restricted test (J7). The latter is a proof adaptation of Smith I,
not an assertion that the direct sum satisfies its full readiness
hypothesis. The numerical check at 5603 concerns the eigenvalue
input. No empirical sampling of the joint distribution enters the
proof. The quotient calculation is independent of the finiteness
input identifying \(Y_i\) with \(X_i\).

\section{From Selmer corank to rational and analytic rank}\label{sec:dyadic-converse}

For a weight-two newform \(f\) as in Theorem~\ref{th:twistlaw},
let \(g_d\) denote the primitive form attached to \(f\otimes\chi_d\).
Write \(\nu_d=\operatorname{ord}_{s=1}L(g_d,s)\),
\(b_d=(1-w(g_d))/2\), and retain the Selmer corank \(s_d\)
and coefficient rank \(r_d\) of that theorem.

A density-one law can supply a companion for any given \(d\).
It cannot decide whether \(d\) itself is exceptional. The proof
uses the following inputs at different stages.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Input & Conclusion\\
\midrule
Projected Kummer sequence & \(s_d-r_d=\operatorname{corank}_{\Z_2}\Sha_d\)\\
Finiteness over \(\Q\) & \(r_d=s_d\) for each \(d\)\\
Corank law of Theorem~\ref{th:twistlaw} & \(s_d=b_d\) on a set of density one\\
Finiteness over \(K\) and ordinary converse & Rank-one test for the pair \(d,dD\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(\Sha_d\) is the projected primary group of
Theorem~\ref{th:twistlaw} and \(K=\Q(\sqrt D)\) is chosen below.

\begin{theorem}[Ranks of individual twists]\label{th:individualrank}
For every fundamental discriminant \(d\), including \(1\),
\[
 r_d=s_d,\qquad
 \min(\nu_d,s_d)\le1\quad\Longrightarrow\quad \nu_d=s_d=b_d .
\]
This holds at every complex embedding. In particular analytic
orders zero and one each have density one half, as do coefficient
ranks zero and one, in order of \(|d|\) with both signs.
\end{theorem}

\begin{proof}
Finiteness of the Tate--Shafarevich group over number fields
\cite[Theorem 1.1]{III-OAIsha} gives \(r_d=s_d\) by the projected Kummer
sequence in Theorem~\ref{th:twistlaw}. The parity argument there
gives \(s_d\equiv b_d\bmod 2\) for each twist. To apply the ordinary
converse we choose a companion of complementary algebraic rank
before determining either analytic order.

\emph{An ordinary auxiliary place.}
Put \(g=g_d\) and write \(N\) for its level. Twisting preserves
the coefficient field \(L\), since the good eigenvalues off any finite
set determine the form and twisting twice recovers \(f\).
The abelian variety of \(g\) is isogenous over \(\Q\) to \(A_f^{(d)}\)
by the good Euler factors and the isogeny theorem. All primes of \(N\)
divide \(2Md\). There is a Steinberg place of \(f\), since \(M\)
is squarefree and weight two has no level-one cusp forms. Its
monodromy remains nonzero after twisting, excluding CM.

Take a large prime \(p\nmid 2Md\) unramified in \(L\) at which
the residual binary Frobenius has order three. Chebotarev gives
infinitely many such primes. Its trace is one modulo \(\lambda\),
so \(a_p(f)\ne0\). Some \(\wp\mid p\) is ordinary. Otherwise
\(a_p(f)/p\) would be a nonzero algebraic integer with all conjugates
of absolute value at most \(2/\sqrt p<1\). This place is ordinary
for \(g\) as well.

For completeness, if the residual representation of \(f\) at
\(\wp\) were reducible over the algebraic closure, both constituent
characters would be unramified outside \(p\), by unipotent inertia
at the primes of \(M\). Good ordinarity makes one of them unramified
also at \(p\). A character of \(\Q\) unramified at every finite
place is trivial. The determinant would then give
\(a_\ell(f)\equiv1+\ell\bmod\wp\) at a fixed good prime \(\ell\ne p\).
Only finitely many places divide this nonzero difference, by the
Weil bound. Excluding them gives absolute irreducibility, preserved
by twisting. We take \(p>5\).

\emph{Two complementary ranks.}
Choose a negative fundamental discriminant \(D<-4\) congruent to
one modulo eight and modulo each odd prime dividing \(Mdp\).
These choices have positive density by the squarefree residue
count in Theorem~\ref{th:twistlaw}. They are coprime to \(d\), so
\(dD\) is fundamental. The map \(D\mapsto dD\) is injective and
scales height by the fixed factor \(|d|\). Thus the density-zero
exception in that theorem cannot exhaust these choices. Its sign
formula gives \(b_{dD}=1-b_d\), even at a prime common to \(M\)
and \(d\). Choose \(D\) with \(r_{dD}=s_{dD}=1-b_d\).

Set \(K=\Q(\sqrt D)\). All level primes and \(p\) split in \(K\).
Apply \cite[Theorem 8.1.1, \S8.1.2 and Corollary 8.1.3]{III-SweetOrd}
with \(N^+=N,\ N^-=1\). Only the inert part is required to be
squarefree. The split ordinary case uses no Hypothesis 8.5.4.
In (75) of that paper, with auxiliary index one, the local conditions
on the lattice are inverse images of the rational finite conditions.
After inverting \(p\) these are exactly the projected Kummer
conditions for the abelian variety of \(g\). Indeed the rational
Tate module at \(\wp\) is its two-dimensional summand, and the
finite local subspace for an abelian variety is the image of
local points after completion and scalar extension
\cite[12.1.4(ii)]{III-NekParity}. Changing the lattice has no effect
on this rank. By \cite[Theorem 1.1]{III-OAIsha} over \(K\) the Tate module
of the Tate--Shafarevich group vanishes. The compact Selmer rank
over \(\cO_{L_\wp}\) is therefore the \(L\)-dimension of the
Mordell--Weil space over \(K\). Splitting into the two eigenspaces
of \(\operatorname{Gal}(K/\Q)\) gives \(r_d+r_{dD}\).

The base-change \(L\)-function is the product for \(g_d,g_{dD}\).
One factor has negative sign. Thus the derivative of the product
is nonzero exactly when the orders sum to one. Sweeting gives
\[
             r_d+r_{dD}=1\quad\Longleftrightarrow\quad
             \nu_d+\nu_{dD}=1 .
\]
If \(s_d\le1\), parity gives \(r_d=b_d\), proving the forward
claim for every such twist. If \(\nu_d\le1\), the functional equation
gives \(\nu_d=b_d\). The forward claim already applies to the
companion, so \(\nu_{dD}=1-b_d\). The reverse implication now gives
\(r_d=b_d\). The density assertion follows from
Theorem~\ref{th:twistlaw}.
\end{proof}

\subsection{Several forms on a common twist}

\begin{corollary}[A joint sign transform]\label{th:jointsign}
Fix \(m\) forms in the setting of Theorem~\ref{th:twistlaw}. For the common fundamental discriminant
\(d\), outside a set of density zero the analytic orders and
coefficient ranks coincide and belong to \(\{0,1\}^m\). For
\(a\in\{0,1\}^m\) the density of this vector is
\[
 2^{-m}\!\sum_{\substack{J\subseteq\{1,\ldots,m\}\\ |J|\ {\rm even}}}
 (-1)^{\sum_{j\in J}a_j}
 \prod_{\ell\mid\prod M_i}
 \frac{1+\ell\,{\bf1}_{\,|J_\ell|\ \mathrm{even}}
                          \prod_{j\in J_\ell}W_{\ell,j}}{\ell+1},
 \qquad J_\ell=\{j\in J:\ell\mid M_j\}.                 \tag{R1}
\]
The same formula gives the joint law of the Selmer coranks.
Congruence is allowed and no independence of the Selmer groups
is required. Each marginal gives mass one half to each order.
The mean \emph{coefficient rank} tends to one half.
Section~\ref{sec:ranktails} supplies the separate tail estimate
needed for the mean analytic order and all higher moments.
\end{corollary}

\paragraph{Proof.} By P11.1 the union of the exceptions for the fixed list
has density zero. On the complement put \(w_j=(-1)^{a_j}\).
In the product of the signs over \(J\), the common archimedean
sign kills every odd moment. For an even moment and an odd
\(\ell\), ramification has probability \(1/(\ell+1)\) and
removes the entire local factor. Otherwise a single fair common
Legendre sign is raised to \(|J_\ell|\). Its expectation vanishes
for odd \(|J_\ell|\), and for even cardinality the contribution
is the product of the indicated Atkin--Lehner signs. The local
symbols at distinct odd primes are independent by squarefree
residue counting, including both signs of \(d\) and the dyadic
classes. Expanding \(\prod_j(1+(-1)^{a_j}w_j)/2^m\) gives (R1).
The mean coefficient rank follows by domination by the uniformly
integrable coranks in P11.1. The proof is for \(|d|\le X\)
with both signs. The same probabilities hold for signed squarefree
parameters since a density-zero exception remains one under the
factor-of-four change in height, and the same odd residue count
applies.

For two equal levels the sign correlation is the product of
\((1-\ell)/(1+\ell)\) over the primes of disagreement. At 5603
it is \(-6/7\), giving weights \((1,13,13,1)/28\) in lexicographic order. Conditional on \(13\nmid d\)
only the two mixed orders have positive density, equally split.
For \(13\mid d\) the same holds for the two equal orders.
More generally, on conditioning on the set of ramified level
primes, the rank bits have the uniform distribution on the affine
binary space generated by the all-ones vector and the incidence
columns of the unramified level primes, translated by the remaining
Atkin--Lehner bits. This describes even the impossible sign patterns.
The \hyperref[th:jointprimary]{joint primary law}
also measures actual finite primary groups on both signs,
since all divisible subgroups vanish. The joint sign transform
alone says nothing about independence of their finite parts.

\subsection{Two primary groups on twists of positive rank}

\begin{corollary}[Two prescribed periods]\label{th:twoperiods}
On the two factors at 5603 take the full integer models and the
places in Theorem~\ref{th:jointprimary}. For any \(h_0,h_1\ge1\)
the density of twists with coefficient ranks \((1,1)\) and
respective primary groups \((\Z/2^{h_i})^2\) is
\[
  \frac{p_1(3)}{28}\left(\frac18\right)^{h_0+h_1-2}
                       \left(\frac78\right)^2 .
\]
On each factor there is an everywhere locally soluble torsor of
period \(2^{h_i}\) and a single algebraic Brauer class on it whose
local evaluations are constant with sum of invariants \(2^{-h_i}\)
in \(\Q/\Z\).
\end{corollary}

\begin{proof}
By \cite[Theorem 1.1]{III-OAIsha} the groups \(Y_i\) in (J1) are
the actual primary groups. Up to density zero both signs are
negative for this rank pair. The common starting dimension is
three. An alternating binary matrix of size three has nullity
three in one of eight cases and one otherwise. The two chains
are independent conditional on the start. Each stays at three for
\(h_i-1\) transitions and then drops to one. This proves the formula.
Take an element of exact order \(2^{h_i}\) on each side and apply
\cite[Corollary 1.10]{III-OAIsha}. This is an existence assertion for
the Brauer classes, without explicit equations.
\end{proof}

\subsection{All four pairs at level 5603}

\begin{proposition}[Five individual twists]\label{th:fivetwists}
In degree order \(108,87\) the analytic orders and coefficient
ranks are as follows. In each entry the projected Selmer corank
has the same value. This calculation uses no statistical assumption.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rccl@{}}
\toprule
\(d\) & Orders & Rational ranks & Reason to include it\\
\midrule
\(1\) & \(0,1\) & \(0,87\) & Original pair\\
\(5\) & \(1,0\) & \(108,0\) & Opposite mixed pair\\
\(13\) & \(1,1\) & \(108,87\) & Shared negative sign\\
\(-91\) & \(0,0\) & \(0,0\) & Shared positive sign\\
\(8\) & \(1,0\) & \(108,0\) & Ramification at two\\
\bottomrule
\end{tabular}
\end{center}

\end{proposition}
\paragraph{Proof.} Run the degree and sign check \texttt{check\_431\_signs.py}
with the newspace option for the underlying orbit statement. The
two sign spaces \((W_{431},W_{13})=(-1,j)\) at 5603 are each one
rational orbit. The twist checker \texttt{check\_dyadic\_5603.py}
uses PARI/GP 2.15.4 and python-flint 0.9.0. Run the following command in the extracted archive.

\begin{verbatim}
python3 replay/check_dyadic_5603.py
\end{verbatim}

First let \(b(n)\) be the \(n\)-th coefficient of the weight-two
newspace trace form at level 5603. For each sign \(j\) the trace
on the required orbit is exactly
\[
 b_j(n)=\bigl(b(n)+b(431n)-j b(13n)-j b(5603n)\bigr)/4 .
\]
This is the sign projector since \(U_p=-W_p\) at both primes,
also for indices divisible by them. At \(n=1\) it returns \(108,87\).
For \(d=1,5,13,8\) the primitive twist coefficients are
\(\chi_d(n)a_n\) and its conductor is
\(C=5603d^2/\gcd(d,5603)\). In particular the ramified twist
of Steinberg at 13 has no local Euler factor and conductor
exponent two. At two the original system is unramified and
twisting by the conductor-eight character gives exponent six.

Put \(\beta=2\pi/\sqrt C\). Split the Mellin integral at
\(1/\sqrt C\) and use the functional equation. For positive
sign the central value, and for negative sign the first derivative,
averaged over the orbit, are
\[
 \frac{2}{b_j(1)}\sum_{n\ge1}
    \frac{b_j(n)\chi_d(n)}n\, K(\beta n),\qquad
 K(x)=e^{-x}\ \text{or}\ E_1(x)=\int_x^\infty e^{-t}\frac{dt}t
\]
respectively. In the derivative the logarithmic weight is
\(\log(y\sqrt C)\), giving the second kernel by parts.
The checker evaluates 420 terms as real balls at 160 bits.
Deligne gives the following rigorous upper bound for the
absolute tail for the first kernel,
\[
 2\sum_{421\le n\le2000}\frac{\tau(n)}{\sqrt n}e^{-\beta n}
       +\frac{4e^{-2001\beta}}{1-e^{-\beta}},
\]
using \(\tau(n)\le2\sqrt n\) thereafter. Divide this bound by
\(421\beta\) for the second kernel. The partial sums and upper
bounds below are rounded outwards, in degree order.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rcc@{}}
\toprule
\(d\) & Lower bounds on partial sums & Upper bounds on tails\\
\midrule
\(1\) & \(2.65,\ 3.87\) & \(10^{-12},\ 10^{-12}\)\\
\(5\) & \(8.16,\ 2.89\) & \(0.005,\ 0.034\)\\
\(13\) & \(7.21,\ 7.41\) & \(0.001,\ 0.001\)\\
\(8\) & \(8.56,\ 2.22\) & \(0.169,\ 0.747\)\\
\bottomrule
\end{tabular}
\end{center}

An average detects \emph{at least one} embedding. For a central
value, algebraicity and equivariance give all conjugates.
For a derivative we need an additional argument. Use the same
companion discriminant \(-79\) in all four tests. It splits
\(2,5,13,431\). At each negative sign the checker verifies the
nonzero central value of the companion twist by \(-79d\).
It also checks the two central values for \(-91\) directly.
For a negative fundamental discriminant \(D\) it evaluates
\[
 \sum_{a=1}^{|D|-1}\chi_D(a)\,s\{a/|D|,\infty\}
\]
on an exact rational minus modular symbol in the specified new
sign space. The Fourier expansion and primitive Gauss sum give
the central value times a nonzero factor on each eigenline.
This works also when 13 divides \(D\), by the local Euler
calculation above. The functional has nonzero value in each
test. For instance at \(-91\) the two values on the chosen
PARI basis vectors were \(5596712917040,7979906738496\).
The magnitudes depend on the basis.

For a nonzero central value apply \cite[Corollary 14.3]{III-KatoSha}.
For the derivatives use the rank equivalence in
\cite[Corollary 8.1.3]{III-SweetOrd} over \(\Q(\sqrt{-79})\).
The auxiliary prime in the proof of Theorem~\ref{th:individualrank}
can also be required to split there. An element of order three acts
trivially on the intersection of the binary residual field with
any quadratic field, so the two Chebotarev conditions are compatible.
The product derivative is nonzero at the detected embedding.
The total coefficient rank over this field is one, with companion
rank zero. Thus the original coefficient rank is one. Applying the
same equivalence at every embedding gives all the asserted simple
zeros. Finiteness \cite[Theorem 1.1]{III-OAIsha} gives the projected
coranks. No twist density is inferred from this computation.

\section{Large analytic ranks and joint moments}\label{sec:ranktails}

The sign calculation in Section~\ref{sec:dyadic-converse} determines
the limiting frequencies. An exceptional set of density zero could
still change a mean or a higher moment. We bound its contribution by
using many derivatives at once. If the central order exceeds \(2K\),
every derivative through \(2K\) vanishes. The functional equation
lets us use half of them. A Poisson average over that half produces
an exponential weight with exponentially small error.

\begin{theorem}[A uniform tail for central orders]\label{th:ranktail}
Fix a holomorphic weight-two newform \(f\) with trivial character,
in one complex embedding. Write \(\nu_d\) for the central order of
its primitive quadratic twist by the fundamental discriminant \(d\).
There are \(c,C>0\) depending on \(f\) such that for \(Y\ge2,\ R\ge1\)
\[
 \#\{0<|d|\le Y:\ d\text{ fundamental},\ \nu_d\ge R\}
       \le C Y\exp(-c\sqrt R).
\]
The bound holds also for signed squarefree twist parameters.
There is no residual, ordinarity or squarefree level hypothesis.
\end{theorem}

Miller and Wong \cite[Theorem 1.1 and Corollary 1.2]{III-MWranks}
bound weighted moments for elliptic curves under the Riemann
hypothesis for their twists. Our input is the analytic argument of
OpenAI \cite[\S\S2--5]{III-OAImean}. Its Proposition 6.1 counts orders
above \(k\) with a \(k^{-2}\) saving up to \((\log X)^{3/5}\) for
elliptic curves. We use its short polynomial comparison and its
bound for long sums. We give the changes to the derivative weights,
the Euler products and the range of uniformity below. In particular
we do not assume a rank comparison or a zero hypothesis for this bound.

\begin{proof}
\emph{The analytic inputs.}
Use unitary normalisation, with centre \(1/2\). Put \(S=\{p:p\mid 2N_f\}\)
and take the finite family of primitive twists \(F\) of \(f\) by
signed squarefree products of primes in \(S\). Removing that part of
a signed squarefree parameter and adjusting its sign leaves a signed
\(d\equiv1\bmod4\) prime to \(S\). This reduction has bounded fibres
and does not increase height. Call the remaining parameters admissible.
For \(F\) of level \(N_F\) put \(C_F=\sqrt{N_F}/(2\pi)\).
For admissible \(d\) the coefficients are \(\lambda_F(n)\chi_d(n)\),
where \(\lambda_F(n)=a_n(F)/\sqrt n\), and the completion uses
\((C_F|d|)^s\Gamma(s+1/2)\). Indeed the twist is unramified at
\(S\), and at a prime of \(d\) the unramified two-dimensional
parameter acquires conductor exponent two and no inertia invariants.

Here are the hypotheses needed to use the proofs of Propositions
3.1, 3.2 and 3.7 of \cite{III-OAImean} for this family.
The normalised coefficients are real and multiplicative. The inverse
local polynomial is \(1-\lambda_F(p)T+{\bf1}_{p\nmid N_F}T^2\).
At good primes its parameters have modulus one by the
Ramanujan--Petersson bound, at primes dividing the level exactly
once the parameter is \(\pm p^{-1/2}\), and at the remaining bad
primes the polynomial is one by newform theory. Thus
\(|\lambda_F(n)|\le\tau(n)\), with \(\tau\) the divisor function.
The completed functions are entire of finite order with self-dual
functional equation. These give (2.1)--(2.4) there. In the dual
frequency calculation (3.7), outside \(S\) the same quadratic twist
rule holds for \emph{every} signed squarefree parameter. In particular
a prime dividing the frequency exactly once and prime to the multiplier
has trivial twisted Euler factor there. At \(S\) only bounded inverse
local factors are needed. The square inflation identity (3.18) uses
multiplicativity, and the height induction closes within this finite
family since the reduction above never increases height. The contour
identity (3.23) uses exactly the completion just given. This verifies
the changes of input in those proofs, including when a dual twist
ramifies at two.

Work on \(X\le|d|<2X\) with \(X\) dyadic, and write
\(\ell=\log X,\ x=d/X,\ u=\log n/\ell\).
Use the integer character \(z_m(p)=(m/p)\) at odd primes, with
\(z_m(2)\) fixed to one of \(1,-1\). Its comparison model \(Z\)
has the same fixed value at two and independent odd-prime values
\(0,1,-1\) of probabilities \(1/p,(1-1/p)/2,(1-1/p)/2\).
Extend both completely multiplicatively. We will use two estimates.
\begin{itemize}
\item For sums \(S_V(x)=\sum_n\lambda_F(n)V(n)n^{-1/2}w_x(u)\)
of length \(X^{1-\Delta}\), \(\ell^{-1/10}/4\le\Delta\le1/2\),
let \(H(V)=\sum_{r\le L}h_rV(r)\), \(L\le X^{\eta\Delta}\),
\(\sum|h_r|\ll L^2\), with \(\eta\) as in (3.32) of \cite{III-OAImean}.
Then the smooth integer mean square of \(H S-A(x)\), normalised
by \(X\), is its integrated model mean square up to
\(O(e^{-\Delta\ell/2})\) by (3.31) there. Use a fixed smooth
nonnegative majorant of the two intervals in the \(x\)-variable
supported away from zero. The weights and \(A\) need polynomial
bounds in \(\ell\) for a fixed number of scaled derivatives.
\item For the part near and beyond length \(X\) we use (4.18)
there, the mean square bound for a smooth dyadic block of length
\(N\) with extra phase \(n^{-it}\). It costs at most
\(\ell^B(1+|t|)^B(1+N/X)^B\) for a fixed \(B\).
\end{itemize}

\emph{Averaging derivatives of one parity.}
Take an integer \(K_0\le K\le\ell/1000\), with \(K_0\) a sufficiently
large fixed constant. Set \(s=K/\ell\). For each sign
\(\epsilon\in\{1,-1\}\) put
\[
 P(t)=2e^{-K}\!\!\sum_{\substack{K/2\le h\le2K\\(-1)^h=\epsilon}}
                  \frac{K^h}{h!}\,t_+^h,\qquad
 W_x(u)=\int_0^\infty e^{-v}
       P\bigl(1-u+\ell^{-1}\log(C_F|x|v)\bigr)\,dv .
\]
When the twist has sign \(\epsilon\) and order \(>2K\), we have
\[
       \sum_{n\ge1}\frac{\lambda_F(n)\chi_d(n)}{\sqrt n}W_x(u)=0 .
                                                               \tag{D1}
\]
Indeed for each \(h\) the sum with \(t_+^h\) alone is
\(g_d^{(h)}(0)/(2\ell^h)\) by the contour shift in
\cite[Lemma 4.1]{III-OAImean}, where
\(g_d(z)=(C_F|d|)^z\Gamma(1+z)L_{F\otimes\chi_d}(1/2+z)\)
in unitary normalisation.

For each fixed derivative order \(a\), uniformly for \(|z|\le K/8\),
\[
 \left(\frac{d}{dz}\right)^a P(1-z/K)
      =(-1)^a e^{-z}\bigl(1+O_a(e^{-cK})\bigr).
                                                               \tag{D2}
\]
After differentiation the sum divided by \((-1)^ae^{-z}\) is twice
the probability that a Poisson variable of mean \(K-z\), increased
by \(a\), has the indicated parity and lies in the window.
The parity error for the full sum is \(e^{-2(K-z)}\). The discarded
tails are exponentially small by the exponential moment formula
\(\mathbb E e^{tN}=\exp((K-z)(e^t-1))\).
For every real \(z\) the derivative has absolute value at most
\(2e^{-z}\), including the cutoff at \(z=K\) once \(K/2>a\).

\emph{Lengths and the first weight.}
If \(K\le\sqrt\ell\) put \(J=\lfloor(\log_2\ell)/10\rfloor\).
Otherwise take \(J=1\). Put \(\delta_j=2^{-j}\) for \(0\le j\le J\)
and \(F_j(u)=\phi((1-u)/\delta_j)\) for a fixed smooth nondecreasing
cutoff, zero up to \(1/4\) and one from \(1/2\) onwards.
Split \(W_x\) using \(F_0,F_j-F_{j-1}\ (1\le j\le J),1-F_J\).
Write \(w_{j,x},w_{*,x}\) for the resulting weights and
\(S_{j,V},S_{*,V}\) for their sums. The short sums have
\(\Delta_j=\delta_j/4\).

Let \(A(x)=(C_F|x|)^s\Gamma(1+s)\), bounded above and away from zero.
For \(y\ge-2\), through every required fixed order \(a\),
\[
 \left|\partial_y^a\bigl(w_{0,x}(y/K)-A(x)e^{-y}\bigr)\right|
                  \ll_a e^{-cK}e^{-3y/4}.                    \tag{D3}
\]
To see this put \(z=y-s\log(C_F|x|v)\) in (D2).
For \(|z|>K/8\) bound the error by \(3e^{-z}\).
If \(y\ge K/16\) the factor \(e^{-y/4}\) pays for this.
For \(-2\le y<K/16\) the exceptional range requires
\(|s\log(C_F|x|v)|>K/16\). Against \(e^{-v}(C_F|x|v)^s\,dv\)
its mass is exponentially small, by inserting the factor
\((C_F|x|v)^{\pm s}\) with the appropriate sign. Derivatives of
the cutoff cost bounded factors and its transition has \(y\ge K/2\).
This proves (D3). Multiplying the difference by \(e^{y/2}\)
and cutting it off smoothly to the left of \(-1\), vanishing by
\(-2\), gives a function whose Fourier transform is
\(O_a(e^{-cK}(1+|\theta|)^{-a})\).

For clarity, the other weight estimates remain uniform even in
the larger range of \(K\). For \(1\le j\le J\), on the support of
the \(j\)-th piece, \(1-u\le\delta_j\). Differentiating a summand
of degree \(h\) through total order \(a\) in \(u,x\) gives the bound
\[
  |\partial^{a} w_{j,x}|\ll_a (K/\delta_j)^a\delta_j^{K/2}.
                                                               \tag{D4}
\]
Indeed the remaining power of degree \(h-b\), \(b\le a\), is at
most \(\delta_j^{h-b}(C_F|x|v)^{(h-b)/(\ell\delta_j)}\).
The exponent is at most one by the choice of \(J\), the gamma
integral is bounded and the mixing coefficients sum to at most
two. The same calculation with \(1+(\log 2)/\ell\) in place of
\(\delta_j\) bounds the first piece by \(O_a(K^a)\) on \(n\ge1/2\).
As in \cite[Corollary 4.3]{III-OAImean} cut off between \(1/2\) and
one. These bounds verify the smoothness required for the short sums.

For the terminal weight use (D4) with \(j=J\) and the extra
factor \(e^{-c n/X}\), since positive powers require
\(v>n/(C_F|x|X)\) and we may keep half the exponential decay.
Mellin inversion on each dyadic length \(N\) now gives a kernel
bounded uniformly in \(x\) by
\(\ell^{O_a(1)}\delta_J^{K/2}(1+N/X)^{-a}(1+|t|)^{-a}\)
by integration by parts. Take \(a>B+2\), apply the long sum
estimate and sum the dyadic norms as in \cite[Proposition 4.4]{III-OAImean}.
Thus for a fixed \(B'\)
\[
 \frac1X\sum_{\substack{d\ {\rm admissible}\\ X\le|d|<2X}}
      |S_{*,\chi_d}(d/X)|^2
       \ll \ell^{B'}2^{-JK}\ll 2^{-3JK/4}.                   \tag{D5}
\]
For \(K\le\sqrt\ell\) choose \(K_0\) large after \(B'\) is fixed.
For larger \(K\) the exponential already absorbs this loss.

\emph{The cost of approximating Euler products.}
For \(Y_j=X^{\delta_j^2/\sqrt K}\) write
\[
 D_p(b,V)=1-\lambda_F(p)V(p)p^{-1/2-b}
       +{\bf1}_{p\nmid N_F}V(p)^2p^{-1-2b},\qquad
 P_j(V)=\prod_{p\le Y_j}D_p(s,V)^{-1}.
\]
All \(P_j\) are positive. As in \cite[(5.7)]{III-OAImean}, in each block
\(I_{ji}=(Y_j^{2^{-i-1}},Y_j^{2^{-i}}]\) of primes, \(i\ge0\),
truncate the product of the \(D_p(s,V)\) by total degree in \(V(p)\)
at
\[
                   m_{ji}=\lceil\beta\sqrt K+j+i\rceil ,
\]
where \(\beta>0\) is fixed and sufficiently small. Multiply the
truncations to get \(H_j\). Here and below empty blocks are omitted.
Its length \(L_j\) satisfies
\[
 \log L_j\le (2\beta\sqrt K+2j+4)\log Y_j\le\eta\Delta_j\ell
\]
on first choosing \(2\beta<\eta/8\) and then increasing \(K_0\),
since \((j+2)\delta_j\) is bounded. Its coefficients are bounded
by \(\tau(r)/\sqrt r\) at index \(r\).

We claim that outside \(O(Xe^{-c\sqrt K})\) integers \(X\le|m|<2X\)
we have, at \(V=z_m\),
\[
 \tfrac12\le H_jP_j\le2,\qquad
 P_j\le2^{jK/8}P_0\quad(1\le j\le J),\qquad
 1\le2^{JK/8}P_0 .                                            \tag{D6}
\]
Here the first inequality includes \(j=0\).
For a set \(I\) of primes up to \(Y_0\) put
\(B_I=\sum_{p\in I}\lambda_F(p)V(p)p^{-1/2-s}\),
\(v_I=1+\sum_{p\in I}1/p\). Take \(q=\lfloor\sqrt K/16\rfloor\).
Then
\[
 X^{-1}\sum_{X\le |m|<2X}|B_I(z_m)|^{2q}\ll(Cqv_I)^q .
\]
Indeed the centred independent odd-prime terms have moment
generating function bounded in product by \(\exp(Ct^2 v_I)\)
using \(\cosh u\le e^{u^2/2}\). Integrating the resulting Gaussian
tail and restoring the bounded term at two gives the model bound.
The discrepancy on expanding the moment is
\(O(2^{2q}Y_0^{4q}/X)\) by complete periods, since the number of
tuples and each period are at most \(Y_0^{2q}\). The discrepancy is \(O(X^{-1/2})\)
in our range.

In a block \(v_I\ll1\). The proportion where some
\(|B_{I_{ji}}|>m_{ji}/100\) is
\[
 \ll (Cq)^q\sum_{i,j\ge0}(\beta\sqrt K+i+j)^{-2q}
 \ll e^{-c\sqrt K}.
\]
On the complement, inserting a variable marking degree and using
Cauchy's bound on the circle of radius two gives relative truncation
error \(\ll 2^{-m_{ji}}\exp(3|B_{I_{ji}}|)\) per block, as in
(5.13) of \cite{III-OAImean}. Summation gives the first assertion.
For the other two use \(\log\prod_{p\in I}D_p(s,V)^{-1}
=B_I+O(v_I)\). On \((Y_j,Y_0]\) one has \(v_I\ll1+j\),
and on all primes up to \(Y_0\) one has \(v_I\ll1+\log\ell\).
In the latter case \(1+\log\ell\ll J\) in the small range,
and \(1+\log\ell=o(K)\) when \(J=1\) in the large range.
The moment bound at thresholds \((\log 2)jK/16\) and
\((\log 2)JK/16\) gives a total exceptional proportion
\[
 \ll \sum_{j=1}^J\left(\frac{Cq}{jK^2}\right)^q+
 \left(\frac{Cq(1+\log\ell)}{J^2K^2}\right)^q
 \ll e^{-c\sqrt K}.
\]
This proves (D6).

\emph{Comparison and nonvanishing.}
In the independent model let \(L_Q(b)=\prod_{p\le Q}D_p(b,Z)^{-1}\)
with finite \(Q\ge Y_0\) exceeding every short sum length.
The required \(L^2\) bounds are uniform in \(Q\) and take the form
\[
\begin{aligned}
 \|H_0L_Q(s)-1\|_2&\ll e^{-c\sqrt K},\\
 \|H_0L_Q(s/2+i\theta s)\|_2&\ll(1+|\theta|)^C,\\
 \|H_jL_Q((1+i\theta)/\ell)\|_2
                   &\ll(K2^j)^C(1+|\theta|)^C.
\end{aligned}                                                  \tag{D7}
\]
For \(P_j^{-1}\) in place of \(H_j\) these are precisely the
estimates from \cite[Lemma 5.4]{III-OAImean}. The first uses
\(s\log Y_0=\sqrt K\), the second \((s/2)\log Y_0=\sqrt K/2\),
and the last uses \(\log Y_j/\ell=\delta_j^2/\sqrt K\).
That lemma allows all these shifts between zero and one in real
part. Lemma 5.5 there bounds the norm of the change relative to
the untruncated norm by
\(\exp(C\sum_i2^{-m_{ji}})-1\ll e^{-c\sqrt K}\).
Indeed each block has bounded reciprocal-prime sum. The exact
block times its local \(L\)-factors has norm bounded below, and
inserting a degree variable of modulus two bounds the norm above,
by centring at odd primes. Cauchy's estimate and independence then
give this relative bound. These arguments use neither the original
degree cutoff nor a restriction \(K\le\ell^{3/5}\).

Fourier inversion of the extended error in (D3), evaluated at
\(y=s\log n\), expresses \(S_{0,Z}-A(x)L_Q(s)\) as the integral
of \(L_Q(s/2+i\theta s)\) against that Fourier transform divided
by \(2\pi\). This is an identity of absolutely convergent expansions
at finite \(Q\). All indices in the short sum are present, and
the weight is zero for omitted indices. Thus (D7) gives
\[
           \|H_0S_{0,Z}-A(x)\|_2\ll e^{-c\sqrt K}.
\]
For \(j\ge1\) invert \(e^u w_{j,x}(u)\) at \(u=\log n/\ell\).
By (D4) its Fourier transform is
\(O_a((K2^j)^a2^{-jK/2}(1+|\theta|)^{-a})\).
Using the last line of (D7) with \(a>C+2\) gives
\(\|H_jS_{j,Z}\|_2\ll(K2^j)^{C'}2^{-jK/2}\).

Transfer these squares to integers. The error
\(e^{-\Delta_j\ell/2}\) is at most \(2^{-2jK}\) for \(j\ge1\),
since \(\delta_J\ell\gg\ell^{9/10}\) in the small range and
\(J=1,\ K\le\ell/1000\) otherwise. At \(j=0\) it is \(e^{-\ell/8}\).
Thus the later mean squares are \(\ll 2^{-3jK/4}\).
Restrict the nonnegative estimates to admissible parameters of
the chosen dyadic character value. By Chebyshev and (D5), outside
\(O(Xe^{-c\sqrt K})\) exceptions we have simultaneously
\[
 |H_0S_0-A(x)|< A(x)/2,\qquad
 |H_jS_j|\le 2^{-jK/4}\ (1\le j\le J),\qquad
 |S_*|\le2^{-JK/4}.
\]
Together with (D6) these give \(|S_0|\ge A(x)P_0/4\), whereas
\[
        \sum_{j=1}^J |S_j|+|S_*|
        \le P_0\left(2\sum_{j=1}^J2^{-jK/8}+2^{-JK/8}\right)
        < A(x)P_0/4
\]
for large \(K_0\). This contradicts (D1). Summing over the two
signs and two values at the prime two proves the count for \(\nu_d>2K\).

Finally \(\nu_d\ll_F\log X\) on this block by Jensen's formula
as in \cite[Lemma 6.2]{III-OAImean}. It uses the uniform Euler-product
lower bound at \(2\) and polynomial growth on the disc of radius
\(5/2\) about \(2\) in unitary normalisation. In the nonempty range
choose \(K=\min(\lfloor R/3\rfloor,\lfloor\ell/1000\rfloor)\).
Then \(K\gg_F R\) for large \(R\). Bounded thresholds and small
blocks are covered by increasing the constant. Summing dyadically
and undoing the bounded-fibre reduction gives the assertion for
signed squarefree parameters. A fundamental discriminant corresponds
injectively to such a parameter of no greater absolute value.
\end{proof}

\subsection{Mixed moments at level 5603 and beyond}

\begin{corollary}[Joint rank moments]\label{th:rankmoments}
In Corollary~\ref{th:jointsign} all fixed mixed moments of analytic
orders, coefficient ranks and Selmer coranks converge to those of
the repeated sign vector. More precisely,
the average of any fixed polynomial in those coordinates tends to
its expectation under \textup{(R1)}, substituting the same sign bit
for each of the three ranks of a given form. This holds under
either ordering of Theorem~\ref{th:ranktail} and on conditioning
on any fixed positive-density local family with its corresponding
sign law. In particular every fixed positive power of an individual
analytic order has limiting mean \(1/2\) in the full family.

At \(5603\), write \(U,V\) for the central orders in degree order
\(108,87\). For any fixed \(a,b>0\),
\[
 \lim\mathbb E(U^a V^b)=1/28,\qquad
 \lim\operatorname{Cov}(U,V)=-3/14,\qquad
 \lim\operatorname{Corr}(U,V)=-6/7 .
\]
The same limits hold with the respective coefficient ranks in
either or both slots.
\end{corollary}

\begin{proof}
By Theorem~\ref{th:ranktail} the average of \(\exp(c'\sqrt{\nu_d})\) is uniformly bounded for small \(c'>0\), by summing the tail. For the other two ranks the first size moment in the
proof of Theorem~\ref{th:twistlaw} bounds the average of \(2^{s_d}\),
and \(r_d\le s_d\). For signed squarefree parameters this bound
transfers by the height change of at most four. The maximum over
a fixed finite list therefore has uniformly bounded moments of
every fixed order. Restriction to a positive-density family changes
the upper bounds by a bounded factor. By Cauchy--Schwarz the
exceptional set of Corollary~\ref{th:jointsign} contributes \(o(1)\)
to each fixed product, also for nonnegative real powers. On the
complement each positive power equals its bit. The two bits at
\(5603\) have joint mass \(1/28\) at \((1,1)\) and each has
variance \(1/4\), giving the displayed limits.
\end{proof}

For a fixed elliptic curve over \(\Q\) the same analytic tail also
upgrades \cite[Theorem 1.2]{III-GoldfeldSha} to the limit \(1/2\) for
every positive analytic moment in the signed squarefree ordering.
Indeed the curve is modular and the order on the exceptional set
is uniformly integrable to every fixed power by the theorem above.
We make no passage from these moments to a density on prime twists.

\subsection{Ordering the twists by conductor}

\begin{corollary}[Changing the height]\label{th:twistheight}
For the same fixed list of levels \(M_i\), count a common twist
once, in order of the largest of the individual newform conductors.
Write \(T\) for the subset of primes dividing \(\prod_i M_i\) that
ramify in the twisting field. Keep the conditional sign law given
\(T\) in \textup{(R1)} and multiply the probability of \(T\) by
\[
       \left(\max_i\frac{M_i}{\prod_{p\in T,\ p\mid M_i}p}
       \right)^{-1/2}
\]
before normalising to total mass one. The resulting law gives
all the mixed moments in Corollary~\ref{th:rankmoments}.

At level \(5603\) the four masses in lexicographic order become
\[
           \frac{(1,\sqrt{13},\sqrt{13},1)}{2(1+\sqrt{13})}.
\]
Thus the marginal means are still \(1/2\), while the limiting
correlation becomes \((1-\sqrt{13})/(1+\sqrt{13})\).
\end{corollary}

\begin{proof}
The individual conductor is \(M_i d^2/\gcd(M_i,d)\).
At a ramified odd prime the conductor exponent is two, including
when a Steinberg parameter loses its inertia-fixed line. At two
the original parameter is unramified, so the new exponent is
twice the character exponent. All remaining exponents are unchanged.
Consequently a conductor cutoff \(Y\) restricts \(|d|\) to
\(\sqrt Y\) times the displayed weight on each of finitely many
strata. The count of fundamental discriminants on each stratum
is asymptotically linear in its own cutoff by the squarefree count
in Theorem~\ref{th:twistlaw}. The conditional moment limits thus
mix with exactly these weights.

For a common level the weight is proportional to
\(\prod_{p\in T}\sqrt p\). The independent ramification probabilities
change from \(1/(1+p)\) to \(1/(1+\sqrt p)\), with the conditional
Legendre symbols unchanged. At \(5603\) precisely ramification
at \(13\) gives equal signs, proving the formulas.
\end{proof}

\section{Rational Kummer lines and visibility}\label{sec:visibility}

Equality of ranks does not identify a rational point in a common
residual representation. For two factors of coefficient rank
one, each rational Kummer image is a line. We ask when the two
lines agree and when a point on one factor gives a nonzero class
on the other. Indeed, on the common initial Selmer space the
kernel of the map to the second primary group at level one is
exactly \(R_1\) by the Kummer sequence. Thus the nonzero class of
\(R_0\) gives a nonzero class on the second factor precisely when
the lines differ. This comparison uses the residual identification
and requires no isomorphism of rational abelian varieties.
\subsection{Which rational lines agree?}

Fix the residual identification of Theorem~\ref{th:jointprimary}.
On a twist of coefficient rank one let \(R_i\) be the Kummer
image modulo two of the \(\lambda_i\)-component of the completed
Mordell--Weil group. This is a line in \(H^1(\Q,U)\).
It records the reduction of a local generator, without choosing
a rational point of a particular height.

\begin{corollary}[Coincidence of rational lines]\label{th:rationallines}
At 5603 condition on both signs being negative and a common
initial Selmer dimension \(n\). The limiting probability that
\(R_0=R_1\) is
\[
                         \frac{1}{2^n-1}.
\]
It is unchanged on further prescribing any two primary groups
of positive conditional mass in (J1). In particular it is
\(1/7\) for the two groups of Corollary~\ref{th:twoperiods},
regardless of their exponents.
\end{corollary}

\begin{proof}
Write \(S_i\) for the projected infinite Selmer group. Its
divisible part is the rational Kummer image by finiteness.
There is no rational residual torsion. Consequently
\(F_{i,j}=2^{j-1}S_i[2^j]\) contains \(R_i\) and equals it as
soon as \(2^{j-1}\) kills the primary group. There is no need to
approximate this stopping time on a fixed prescription.

In a common random basis of the initial space, the proof of
Theorem~\ref{th:jointprimary} gives independent uniform alternating
\emph{forms} at every fixed finite depth given the past. This is
stronger than independence of the dimensions. Prescribing the
groups fixes the two dimension paths down to one by (J1), outside
a density-zero set. The paths impose separate conditions on
the two chains. Each final line remains uniform by invariance
under change of basis and the lines remain independent. There
are \(2^n-1\) lines. Without a prescription truncate both chains
at a fixed depth. The limiting mass not yet at one tends to zero
by absorption, proving the same formula.
\end{proof}

At 13361 one can already see this effect at the first possible
separation. Take twists ramified at 31 with common negative sign,
and condition on initial dimension three. The first four common
forms vanish and both fifth forms have rank two with probability
\(8^{-4}(7/8)^2\) by Theorem~\ref{th:separation}. On this event
both primary groups are \((\Z/32)^2\), the two sixth images
are rational lines and they agree with probability \(1/7\).
Indeed the common dimension stays three through step five and
drops to one at step six. Parity and finiteness force rank one
and the dimension drops give two cyclic factors of order \(32\).
This use of the first separation needs no joint higher-step law
at 13361.

\section{Reciprocal visibility in modular Jacobians}\label{sec:reciprocal}

At \(13361=431\cdot31\), take a common quadratic twist ramified
at 31 with both root numbers negative. On the
rank-one stratum of Section~\ref{sec:visibility} with both primary groups \((\Z/32)^2\)
and distinct rational Kummer lines, \emph{a primitive rational point on
either factor gives a class of exact order 32 on the other}. Indeed,
its sixteenth multiple is the nonzero element of the source line,
which survives modulo the target line. These classes are visible
in the Jacobian at the primitive twisted level.

There are three separate issues. The order follows from finite
Kummer theory. The frequency uses only the first separation of the
two Selmer filtrations. Realising the visibility in a modular
Jacobian requires an integral intersection calculation. In particular
one cannot substitute the twisted Jacobian of the original level.

\subsection{The exact kernel in the graph quotient}

Use two abelian varieties \(A_0,A_1\) over \(\Q\) with
specified coefficient actions and degree-one dyadic factors
\(T_i\simeq\Z_2^2\) of their Tate modules, cut out by
integral idempotents at two. Put \(M_{i,j}=T_i/2^j T_i\), realised
in \(A_i[2^j]\). Assume absolutely irreducible common residual
representation and an isomorphism
\(\phi:M_{0,r}\longrightarrow M_{1,r}\) of Galois modules matching
the projected local Kummer subgroups everywhere through \(r\ge1\).
We use its reductions in both directions. All such isomorphisms
differ by a scalar unit, by Schur's lemma followed by induction
after subtracting a scalar and dividing by two.

Write \(S_j\) for the common finite Selmer group and \(K_{i,j}\)
for the projected rational Kummer image. The marked primary
summand \(X_i\) of the Tate--Shafarevich group satisfies
\[
  0\longrightarrow K_{i,j}\longrightarrow S_j
   \longrightarrow X_i[2^j]\longrightarrow0 .
\]
This follows by projecting the Kummer sequences. Equivalently take
the map from \(H^1(\Q,M_{i,j})\) into \(H^1(\Q,A_i)\)
and impose local vanishing there. The kernel consists of the
projected rational points, since the finite-level idempotents
preserve the Kummer images. For the coefficient actions used below
they are reductions of endomorphisms over \(\Q\).

\begin{proposition}[Reciprocal transport and the graph quotient]\label{prop:graphtransport}
Suppose the two projected Mordell--Weil completions have rank one
over \(\Z_2\). Put \(m=2^r\) and
\[
 c=\max\{0\le j\le r:K_{0,j}=K_{1,j}\},\qquad K_{i,0}=0.
\]
Transporting a generator of \(K_{i,r}\) to the opposite primary
group gives order \(2^{r-c}\) in either direction. For
\[
 Z=(A_0\times A_1)/\{(a,-\phi a):a\in M_{0,r}\}
\]
these transported subgroups are exactly the respective kernels of
\(H^1(\Q,A_i)\to H^1(\Q,Z)\). In particular the
kernels are everywhere locally trivial.
\end{proposition}

\begin{proof}
There is no rational residual torsion. Hence \(K_{i,j}\)
is cyclic of order \(2^j\), and coefficient inclusion embeds the
smaller cohomology groups into the larger ones, by the vanishing
of invariants in the quotient. In \(S_r\) the image of \(K_{i,j}\)
is \(2^{r-j}K_{i,r}\), by the division-point cocycle. The two
cyclic groups intersect in order \(2^c\) by uniqueness of their
subgroups of each order. This proves the order assertion. In
particular, writing \(R_i=K_{i,1}\), one gets the full order \(m\)
exactly when \(R_0\ne R_1\).

Both factors embed in \(Z\), meeting along the indicated finite
subgroup. In cohomology a class \((x,0)\) dies precisely when it
comes from a class on the graph whose second component dies in
\(H^1(\Q,A_1)\). Such classes on the graph correspond
exactly to \(K_{1,r}\). This proves the assertion for \(A_0\) and
interchanging the factors proves the other. The matching of local
conditions puts both images in \(\Sha\).

For an actual point choose \(P\in A_1(\Q)\) representing
the desired generator with the complementary components zero
modulo \(m\). This is possible by reducing the completed rational
point group modulo \(m\) and applying the idempotent. Choose
\(mQ=P\) and adjust \(Q\) by geometric torsion to make the cocycle
land in \(M_{1,r}\). Its coset in \(Z/A_0\) is rational, with
boundary the transported class. No computation of a generator of
the full Mordell--Weil lattice is needed.

This is the graph construction of visibility, compare
Agashe and Stein \cite[\S3.3 and Theorem 3.1]{III-ASvis}.
Their ramification inequality \(e_p<p-1\) excludes two. Here we use
projected torsion and check local solubility by companionship.
\end{proof}

\subsection{The frequency at every depth}

Take \(E=[1,-1,1,-9,-8]\) of conductor 431. Use the
prime set \(\mathcal Q\) of Theorem~\ref{th:mutual}
in the unequal-pair row with exceptional position two. Thus \(q\)
is inert in the quadratic resolvent and has normalised residues
\((1,*,5)\) or \((5,*,1)\), with \(*=3,7\). At \(M=431q\)
take the two newforms above \(E[2]\) with \(U_{431}=1\) and
\(U_q=\sigma=\pm1\), one line for each sign. At their specified
places \(\lambda_i\) the coefficient completions are \(\Q_2\).
Use the full integer models twisted by the same quadratic character
\(\chi_d\), where \(d\) is a signed fundamental discriminant
divisible by \(q\). These are the \(A_i\) of the proposition.

Write \(D\) for their mutual Galois depth. With
\(d_\sigma=v_2(\sigma(q+1)-a_q(E))\) and \(t_\sigma=5\) for
\(d_\sigma=2\), \(t_\sigma=d_\sigma+2\) for \(d_\sigma>2\), it is
\[
 D=\min(1+v_2(q+1),1+t_+,1+t_-),\qquad r=D-1.
\]
A common twist preserves the depth. The
one-digit comparison of Theorem~\ref{th:onedigit}
matches the projected Selmer groups through \(r\). The primitive
inertia at 431 has the same sign, the residual inertia at \(q\)
is trivial and the twist ramifies there. The untwisted residual
system is trivial at two.

\begin{theorem}[Exact visible orders in positive density]\label{th:visibleorder}
For each fixed such \(q\), count signed fundamental discriminants
by absolute value. Require \(q\mid d\), common negative sign,
coefficient rank one on both sides,
\(X_0\simeq X_1\simeq(\Z/2^r)^2\) and distinct rational
lines. The density among all discriminants is
\[
 \boxed{\frac{C}{(q+1)8^{D-1}}},\qquad
 C=\prod_{a\ge1}(1-2^{1-2a}).
\]
On every such twist each factor has a visible cyclic direct
summand of order \(2^{D-1}\) supplied by the other. Every integer
\(D\ge2\) occurs for a positive density of raising primes.
\end{theorem}

\begin{proof}
Conditional on ramification at \(q\) and the negative
sign, the initial law and sign count of Theorem~\ref{th:twistlaw}
give mass \(8C/21\) to initial dimension three. The conditioning
itself has mass \(1/(2(q+1))\). In the notation of the
separation theorem (Theorem~\ref{th:separation})
let \(F_{i,j}\) be the image of \(2^j\)-Selmer in residual Selmer.
Starting in dimension three require all \(r-1\) common alternating
forms to vanish. Then require two rank-two forms at step \(r\)
with different radicals. There are eight alternating forms on
the three-space, one zero and one for each possible radical line.
The conditional mass given initial dimension three is therefore
\[
       8^{-(r-1)}\frac{7\cdot6}{8^2}=\frac{42}{8^D}.
\]
This uses independence only at the first splitting step. The same
count holds in each fixed admissible local family, including at two.

The two \(F_{i,r+1}\) have dimension one. Negative parity forces
Selmer corank at least one, and that dimension bounds it above.
By \cite[Theorem 1.1]{III-OAIsha} both primary groups are finite.
Thus the corank
is the coefficient rank and
\[
 \dim F_{i,j}=1+\#\{\text{cyclic factors of }X_i
                              \text{ of order at least }2^j\}.
\]
Indeed the projected infinite Selmer group is an extension by
a divisible group, split abstractly, and the finite Selmer groups
are its torsion subgroups. The drop from three to one occurs
exactly after \(r\), so the groups and rational lines are as
claimed. Conversely the specified ranks, groups and lines force
just this history. Multiplying the three masses gives the formula.
Proposition~\ref{prop:graphtransport} supplies primitive elements on both sides.
They generate direct summands since each group is free of rank
two over \(\Z/2^r\).

Finally the mutual-depth tail of Theorem~\ref{th:mutual}
conditional on \(\mathcal Q\) is \(2^{-(s-2)-a(s)}\) for \(D\ge s\),
with \(a(s)=0\) through six and \(s-5\) thereafter. It decreases
strictly. This takes the twist limit for each fixed prime, with
no assertion of uniformity in \(q\).
\end{proof}

At \(q=31\), \(d_+=d_-=2\) and \(D=6\). The mass conditional
on negative sign, ramification and starting dimension three is
\(21/131072\), or \(6/7\) after also imposing the two prescribed
groups and ranks. The unconditional mass is \(C/2^{20}\).
The modular-symbol check in \texttt{check\_selmer\_companionship.py} gives \(a_{19}=163,227\bmod256\),
witnessing the upper bound. The lower bound uses the depth theorem.
This is an existence and density result, without a particular
twisting discriminant or point coordinates.

\subsection{How much common torsion lies in a Jacobian?}

Use the \emph{embedded dual} of each optimal quotient, via the canonical
principal polarisation. A congruence in good traces alone does not
identify two torsion subgroups inside the Jacobian.

\begin{lemma}[One digit from the connected lattice]\label{lem:vislattice}
Take two distinct new lines on the same ordinary full block of odd
level, trivial character, with both completions \(\Q_2\) and
absolutely irreducible residual representations. Suppose the two
characters of the full order \(T\) agree modulo \(2^k\), \(k\ge1\).
Then their embedded dyadic branches have identical \(2^{k-1}\)-torsion
in the Jacobian.
\end{lemma}

\begin{proof}
Write \(V\) for the covariant Tate lattice, \(e_i\)
for the two rational dyadic projectors and \(X=e_0+e_1\).
Such projectors on the new part can already be separated over
\(\Q_2\) by good operators. Put
\[
 L_i=e_i V,\quad L=XV\subset L_0\oplus L_1,\qquad
 W_i=V\cap e_iV[1/2].
\]
The two projections of \(L\) are onto. Each \(L\cap L_i\) is
\(2^h L_i\) for the same \(h\ge0\). Indeed any stable full lattice
inside \(L_i\), rescaled to have nonzero reduction, fills \(L_i\)
by irreducibility. The two quotients by the intersections are
isomorphic by projecting the graph \(L\) modulo the intersections.

Here \(h\) is the exact common torsion depth of the embedded
branches. To see the orientation, use the perfect Fricke-modified
Weil pairing with self-adjoint Hecke action as in
\v{C}esnavi\v{c}ius \cite[proof of (5.7.1)]{III-CesManin}.
The dual lattice of \(L_i\) in its space is \(W_i\), and that of
\(L\) is \(V\cap XV[1/2]\). Thus
\[
 \frac{V\cap XV[1/2]}{W_0\oplus W_1}
 \quad\text{is dual, up to twist, to}\quad
 \frac{L_0\oplus L_1}{L}\simeq(\Z/2^h)^2 .
\]
The saturated \(W_i\) are the Tate lattices on the two embedded
branches. The left group is the kernel of addition on their
divisible torsion groups \(e_iV[1/2]/W_i\), by taking representatives
whose sum lies in \(V\). It projects injectively to each, hence
onto the full \(2^h\)-torsion in each. This also gives an exact
lattice test for a proposed matching of depth \(r\), namely \(h\ge r\)
for agreement up to a scalar unit.

By the connected lattice formula of Theorem~\xref{II}{th:maninconnected},
the multiplicative lattice is \(C_T=Tv\), free of rank one, with
\(2(XV\cap XC_T[1/2])\subset XC_T\). Indeed inertia of cyclotomic
character \(-1\) minus the identity maps \(V\) into \(C_T\) and
acts there by \(-2\). Apply this to \((2^h e_0v,0)\in L\).
It gives \((2^{h+1},0)\in XT\) in the two scalar coordinates.
The full congruence forces \(k\le h+1\), as desired. No freeness
of \(V\) over \(T\) was assumed.
\end{proof}

\subsection{A quadratic character ramified at two}

\begin{lemma}[Twisting at two preserves the intersection]\label{lem:vistwist}
Let \(L\) be odd and let \(\psi\) be a primitive quadratic character
of conductor \(t=4\) or \(8\). On geometric torsion the twisting map
from \(J_0(L)\) to \(J_0(Lt^2)\) is injective on the dyadic branch
of a newform with degree-one dyadic place, \(a_2\) odd and residual
image \({\rm GL}_2(\F_2)\). It carries that branch into
the corresponding branch of the primitive twist.
\end{lemma}

\begin{proof}
We need the map only over \(\mathbb C\). Write
\(t=2^a\). On Picard varieties let \(P_{j,b}\) be pullback by
\[
 z\longmapsto (tz+b)/2^j,\quad 0\le j\le a,\qquad P_{0,b}=P_0 .
\]
The maps are defined from \(X_0(Lt^2)\) to \(X_0(L)\).
For a matrix with entries \(A,B,C,D\) in \(\Gamma_0(Lt^2)\)
the conjugated lower left entry is \(2^j C/t\) and the upper
right is \((tB+b(D-A)-b^2C/t)/2^j\). Use \(A\equiv D\bmod t\)
since every unit modulo \(t\) squares to one. The maps depend
only on \(b\bmod 2^j\).

The homomorphism
\[
        R_\psi=\sum_{b\bmod t,\ b\ {\rm odd}}\psi(b)P_{a,b}
\]
acts on tangent spaces by the conjugate of the corresponding
sum on holomorphic differentials. On Fourier series the sum is
the nonzero Gauss sum times coefficient twisting, which at this
level is primitive. Thus it maps the embedded new factor into
the embedded twisted factor and intertwines good operators
with their \(\psi\)-multiples. These identities on tangent spaces
are identities of homomorphisms in characteristic zero and
select the indicated dyadic place.

It suffices to check injectivity on two-torsion. For \(1\le j<a\)
the three branches of \(T_2\) give
\[
 P_{j+1,b}+P_{j+1,b+2^j}=P_{j,b}T_2-P_{j-1,b}.
\]
Indeed at \(w=(tz+b)/2^j\) they are \(w/2,(w+1)/2,2w\),
with the derivatives included on differentials. On the specified
two-torsion \(T_2=1\) and the signs of \(\psi\) disappear. At depth
two the odd sum is \(P_{1,1}+P_0\). At depth three it is the
same sum, since the two copies of \(P_{1,1}\) cancel in the
recursion. This map factors as the sum of the two degeneracy
pullbacks to \(J_0(2L)\), followed by pullback via
\(\gamma:z\mapsto(tz+1)/2\). By
Ribet \cite[Propositions 1 and 2]{III-RibetLevels}
the first kernel on the product is the antidiagonal Shimura
subgroup. Its Eisenstein annihilators exclude a nonzero marked
point there, since some good odd trace is odd.

For the last pullback the conjugated subgroup
\(\gamma\Gamma_0(Lt^2)\gamma^{-1}\) lies in \(\Gamma_0(2L)\)
and contains \(\Gamma_0(2L)\cap\Gamma(2^s)\) for \(s\) sufficiently
large. Indeed inverse conjugation replaces the lower left entry
by \(tC/2\) and the upper right by \((2B+A-D-C/2)/t\), so
\(s\ge a+1\) suffices. A class killed in compact
\(H^1(-,\F_2)\) would therefore give a character of the
image of \(\Gamma_0(2L)\) modulo \(2^s\), trivial on parabolics.
Here one pulls back to the upper half-plane quotient before
filling the cusps, so compact classes give such characters even
in the presence of elliptic stabilisers. That finite image is
generated by the upper elementary matrix of entry 1 and the
lower one of entry \(2L\). Their powers give every upper entry
and every even lower entry. Eliminate with the odd top left
pivot, observing that the diagonal with entries \(u,u^{-1}\)
is itself obtained by eliminating in the product of the upper
matrix of entry 1 and the lower matrix of entry \(u-1\).
Both generators are parabolic. Thus the character vanishes,
proving injectivity on geometric two-torsion by Kummer theory.
\end{proof}

\subsection{The primitive twisted level}

\begin{theorem}[Visibility in the primitive modular Jacobian]\label{th:visjac}
For the pairs above and every \(d\) with \(q\mid d\), put
\[
       N_d=\frac{431q\,|d|^2}{\gcd(431q,|d|)},\qquad
       g_i=f_i\otimes\chi_d .
\]
In \(J_0(N_d)\) the embedded duals \(B_i\) of the optimal quotients
for \(g_i\) share their marked \(2^{D-1}\)-torsion. Their common
marked torsion depth lies in \(\{D-1,D\}\). On the positive-density
event the reciprocal order-\(2^{D-1}\) classes on these models die
already in \(H^1(\Q,B_0+B_1)\), hence in the Jacobian.
\end{theorem}

\begin{proof}
At a ramified twist prime the new conductor exponent
is twice the character exponent and the local Euler factor is
one. The original component is unramified or an unramified twist
of Steinberg, so both characters become ramified. See
\v{C}esnavi\v{c}ius, Neururer and Saha \cite[\S3.6]{III-CNS}.
This gives \(N_d\), and all \(U_\ell=0\) for \(\ell\mid d\).
In particular the conflicting signs at \(q\) have disappeared.
Untwisting at the good primes and multiplicity one show that
the coefficient fields are unchanged and the two orbits remain
distinct.

First suppose \(d\) odd. The good odd operators agree through
\(D\) digits, as do the remaining bad operators since the original
431 signs agree. So does \(T_2\). Indeed by the
dyadic calculation in Theorem~\ref{th:onedigit}
the two connected lines agree through \(D-1\) digits, and moving
one line to the other changes the quotient diagonal by its slope
times an even upper right entry. Thus the ordinary quotient units
agree through \(D\), and so do the traces \(\alpha+2/\alpha\).
This gives a full-order congruence on the ordinary block. The
first lattice lemma gives the required intersection.

For even \(d\), first apply this argument with the dyadic
character removed, leaving \(q\) ramified. Apply the same
\(R_\psi\) of the second lemma to both factors. It preserves the
order of every element of the common marked torsion, so the two
target subgroups coincide at the required precision. We used
a complex map to compare geometric subgroups. The resulting
equality is between Galois-stable subgroups defined over
\(\Q\). In either case agreement through \(D+1\) would
give an isomorphism of the two Galois representations modulo
\(2^{D+1}\), impossible by the mutual depth theorem.

We give the model check explicitly. On each \(B_i\) the marked
place is isolated integrally by the good Hecke algebra. Indeed any
other embedding of the \emph{same orbit} with the same residual good
traces would untwist to one at level \(431q\). By Chebotarev it
would match all good odd traces there, even at any discarded good
primes, and the original bad signs are rational. Thus the two
normalised reductions \(f,g\) would have identical odd coefficients.
They must also have the same eigenvalue at two. To see this on
\(\Gamma_1(431q)\), write \(U f=f,\ U g=b g\) for the weight-two
operator modulo two. By Wiese \cite[(2.4), Lemma 2.3 and Proposition 2.4]{III-WieseOne}
we have \(h=f+g=F k\) for a weight-one form \(k\), of trivial
diamonds by injectivity of \(F\). With \(H\) the Hasse invariant,
\[
 U h=H k,\qquad U^2h+h=H T_2^{(1)}k=(1+b^2)g .
\]
If \(b\ne1\), first \(g\) and then \(f\) are Hasse multiples.
Hence \(h\) is one too, contrary to the vanishing of every
odd coefficient of \(h\) and the weight-one injectivity on those
coefficients. Now the one-dimensional sign space in Corollary~\xref{I.2}{cor:localpairs}
at the original level leaves only the marked embedding. Hence the
corresponding local summand of the good order on \(B_i\) is
\(\Z_2\). Its projector and all its reductions preserve
rational and local Kummer images.

The full integer model \(A_i\) and \(B_i\) are rationally isogenous.
Indeed Darmon, Diamond and Taylor \cite[Theorem 1.22, 1.44--1.49 and Theorem 3.1]{III-DDT}
give the new decomposition and the rank-two representations.
Their good traces match after twisting, embedding by embedding,
so the rational Tate modules match with coefficient action.
Apply Faltings \cite[S\"atze 3--4]{III-Faltings}
to the product. The coefficient-linear Hom space contains an
invertible element after extension to \(\Q_2\), hence also
over \(\Q\) by nonvanishing of the determinant.
The marked Tate lattices are homothetic by
residual irreducibility. Normalise a rational quasi-isogeny to
identify those lattices. It can be made integral without losing
this property. Multiply on the full integer side by an integer
of the coefficient field that is a unit at the selected place
and sufficiently divisible at the other dyadic places, then
clear odd denominators. Integrality on Tate modules suffices
since a morphism killing the full \(2^a\)-torsion factors through
multiplication by \(2^a\). Do the same for the inverse, multiplying
on the target this time. The compositions act by units on the
marked parts. Consequently these maps identify the marked Kummer,
Selmer and primary groups, including the orders of the classes.

Finally take \(\phi\) from the actual common subgroup of \(B_0,B_1\).
It differs by at most a unit from the transported matching.
Addition factors through the graph quotient for these models,
which therefore maps onto \(B_0+B_1\). This proves visibility.
The graph quotient need not embed, and this calculation need
not exhaust all classes visible in the larger Jacobian.
\end{proof}

Inside \(J_0(431q)^{(d)}\) the original two embedded
factors still have intersection killed by two, since \(U_q\)
acts by opposite signs. Their sum there cannot give this pairwise
visibility at orders greater than two. This does not exclude
visibility using further factors.

\section{Logarithms of twists with prescribed Selmer data}\label{sec:logarithms}

At \(5603\) the orders of vanishing have limiting correlation
\(-6/7\). We ask whether the logarithms of the first nonzero
Taylor coefficients, centred separately by sign and normalised,
have independent Gaussian limits. We first prove this product
law at a shrinking positive shift. We then compare with the centre
and isolate the missing lower-tail estimate.

\subsection{The distribution at 5603}

Count fundamental discriminants of either sign by \(|d|\le X\).
Take the degree 108 and 87 orbits in that order, one complex
embedding each, and their specified degree-one places above two.
Use the full integer models in the joint primary law of Theorem~\ref{th:jointprimary}.
All logarithms are natural. Put
\[
 V=\log\log X,\quad b_i=(1-w(f_i\otimes\chi_d))/2,\qquad
 L_i(s,d)=L_{\rm classical}(f_i\otimes\chi_d,s+1/2).
\]
For \(a_i=\operatorname{ord}_{1/2}L_i\) write
\[
 Z_i=\frac{\log|L_i^{(a_i)}(1/2,d)/a_i!|-(b_i-1/2)V}{\sqrt V},
 \qquad
 Z_i^+=\frac{\log|L_i(1/2+V^4/\log X,d)|+V/2}{\sqrt V}.
\]
An exceptional zero at the shifted argument may be given any value.
The rank transfer in Theorem~\ref{th:individualrank} and Section~\ref{sec:ranktails} gives \(a_i=b_i\) simultaneously
off a density-zero set. Thus the relevant central normalisations
are \(+V/2\) added to the logarithm for values and \(V/2\) subtracted
for derivatives. Rank one means coefficient rank one.

\begin{theorem}[Transfer from individual laws to marked joint laws]\label{th:logtransfer}
Let \(\mathcal A\) prescribe the signs, both finite primary groups
and, when both ranks are one, coincidence or separation of the two
rational Kummer lines in the common residual cohomology. Components of
this prescription may be omitted. For a positive-mass event and fixed
real \(s,t\),
\[
 \Pr(Z_0^+>s,Z_1^+>t\mid\mathcal A)
   \longrightarrow \bar\Phi(s)\bar\Phi(t),\qquad
 \limsup\Pr(Z_0>s,Z_1>t\mid\mathcal A)
   \le \bar\Phi(s)\bar\Phi(t),
\]
where \(\bar\Phi\) is the standard normal upper tail. The same upper
bound holds with either coordinate omitted. If each \(Z_i\) separately
has standard normal limit over \emph{all} twists, the second limit
exists with equality, simultaneously for every such prescription.
For a fixed joint sign it suffices to assume each marginal limit
on its own relevant single-sign family.
\end{theorem}

In particular put \(C=\prod_{l\ge1}(1-2^{1-2l})\). Here are the first
strata. Multiply the last column by the Gaussian probabilities for
the joint mass with the indicated size test, with the qualifications
above.

\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
Signs & Primary groups & Lines & Density\\\midrule
\(+,+\) & both zero & none & \(C/28\)\\
\(-,-\) & both zero & same & \(2C/28\)\\
\(-,-\) & \((\Z/2^{h_i})^2,\ h_i\ge1\) & distinct & \(0\)\\
\(-,-\) & \((\Z/2^{h_i})^2,\ h_i\ge1\) & same & \(p_1(3)8^{2-h_0-h_1}(7/8)^2/(28\cdot7)\)\\
\(-,-\) & as above & distinct & \(6\) times the previous mass\\
\bottomrule\end{tabular}
\end{center}

Indeed equal signs require \(13\mid d\) and each equal pair has mass
\(1/28\). The initial residual dimension \(n\) is common. For trivial
groups it is \(b\), of conditional masses \(p_0(0)=C,\ p_1(1)=2C\)
respectively. In the last two rows \(n=3\). The transition out of
dimension three has probability \(7/8\) at each step. For arbitrary
groups use (J1) of the joint primary law and multiply, in the double
negative case, by \(1/(2^n-1)\) or its complement by
Corollary~\ref{th:rationallines}.
Here and below the rational lines mean images modulo two, with no
condition on heights of generators.

\subsubsection{Scope for longer lists}

Use any fixed list satisfying the hypotheses of
Theorem~\ref{th:twistlaw}
with an identified common residual representation \(U\).
Thus the forms have weight two, odd squarefree level, trivial character,
ordinary degree-one dyadic place with completion \(\Q_2\), and
full binary residual image. Arbitrary fixed mutual congruence depths
are allowed. Use any fixed test of signs, local square classes at a
fixed finite set, primary groups and incidences of the rational
reductions, or of the finite histories defined below. The product
law and upper bound apply with the corresponding number of coordinates.
Repeated copies of the same analytic newform use the \emph{same}
Gaussian. Different primitive eigenforms, including distinct Galois
conjugates in the sense of coefficient-field embeddings giving different
eigenvalues, use independent coordinates. This is a covariance statement
about the limiting Gaussian, with no claim of moment convergence for
the central logarithms.

More precisely the shifted law factors with the \emph{actual probability
at \(X\)} of the arithmetic event up to \(o(1)\), and similarly
for the central upper bound and the conditional implication. Thus one
needs only positive lower density to divide. The proof does not give
the missing joint arithmetic masses for general lists. In particular
it never assumes independence of their Selmer processes.

\subsection{A source of randomness invisible to bounded descent}

Put \(W=\exp(V^2)\), \(Y=X^{1/V^6}\), and at good primes write
\(\lambda_i(l)=a_l(f_i)/\sqrt l\). Define
\[
 P_i(d)=\sum_{W<l\le Y}\frac{\lambda_i(l)\chi_d(l)}{\sqrt l}
 \quad(l\text{ prime}),\qquad G_i=P_i/\sqrt V .
\]
We prove the following factorisation before comparing any \(L\)-values.

\begin{lemma}[Independence of prime sums from finite histories]\label{lem:loghistory}
Take distinct forms as above and fix a real vector \(t\).
For any test \(B\) of the finite arithmetic data below with
\(|B|\le1\), we have
\[
 \mathbb E_X B(d)\big(\exp(i t\cdot G(d))-\exp(-|t|^2/2)\big)=o(1).
 \tag{LG1}
\]
A history to height \(h\) records the first residual Selmer space,
the successive images \(F_j=2^{j-1}S[2^j]\) in it for the projected
infinite Selmer group \(S\), and their Cassels--Tate lifting forms
\(B_j\), \(1\le j\le h\). Include identifications in residual
cohomology, so incidences between forms are allowed. The test only
uses these spaces and forms, the fixed local data and their natural
maps, without extra labels depending on the twisting primes.
\end{lemma}

\begin{proof}
There are two separate assertions. On a suitable product
of prime sets a bounded history uses at most \(h\) successive
differences. On the same product a centred prime-sum test has
vanishing correlation around every fixed-dimensional box of dimension
at least two, on average over its vertices.

\subsubsection{Producing the boxes in discriminant order}

Take \(k=h+1\ge2\), \(\eta=1/(4k)\) and \(0<\delta<\eta\) fixed
until the end. Use primes in \([X^\delta,X^\eta]\) with three-cycle
Frobenius on \(U\). Their reciprocal sum tends to
\(\mu=\log(\eta/\delta)/3\) by Chebotarev and partial summation.
On integers through \(X\) the count of such divisors has mean
\(\mu+o(1)\) and variance at most \(\mu+o(1)\), by summing over
single primes and pairs with rounding loss \(O(X^{2\eta-1})\).
The proportion with fewer than \(k\) tends to zero as
\(\delta\downarrow0\), also on fundamental discriminants by positive
density. Restrict to \(\omega(d)\le C_0V\) for large fixed \(C_0\),
using \(\sum_{n\le X}2^{\omega(n)}\le X(1+\log X)\).

Use intervals of ratio \(1+1/V\) and vary the \(k\) largest eligible
factors in this range. Discard collisions of two eligible factors
in one interval. The reciprocal sum of the pairs is \(O_\delta(1/V)\)
by bounding one interval by the sum over all its integers.
Freeze the signed cofactor \(m\), including the dyadic part, so
\(d=m p_1\cdots p_k\). Require no eligible divisor of \(m\) in
or above the first selected interval within the range. Discard
boxes straddling \(X\), at cost \(O_k(X/V)\) integers. Colour
the primes of each interval by their local square classes at
\(2,\infty\), all level and fixed test primes and all primes of
\(m\). The number of colours per slot is at most \((\log X)^c\)
for fixed \(c\). Each resulting product is wholly retained or
wholly excluded by fundamentality and the fixed local restrictions.
The slots are independent with uniform counting measure. No variable
prime divides \(m\).

In an interval starting at \(P\) discard colours of size below
\(P/(\log X)^{c+5}\). To bound the loss for a given slot, fix
\(m\) and the other primes, of absolute product \(u\) including
\(|m|\). The sum of the left endpoints up to \(X/u\) is
\(O(VX/u)\). Sum over \(u\le X\), counting at most
\(O_{\delta,k}(1)\) choices of the other designated divisors of
\(u\). This costs \(o(X)\). Finally impose a fixed large bound on
all residual dimensions. These are tight by the first-space law
used in P11.1, and constant on a box as shown next.

\subsubsection{What happens to a pairing under one difference}

At a moving prime \(p\), \(H^0(\Q_p,U)=H^2(\Q_p,U)=0\)
by the three-cycle and self-duality. Local Euler characteristic gives
\(H^1=0\) too. This remains true for any successive extension of copies
of \(U\), by exactness. At the fixed bad places the twists are
locally identified by the colours, uniquely on two-torsion.
Everywhere else the conditions are unramified. This proves constancy
of the first spaces.

We give the descent detail since fixing a first space need not fix
even its first pairing. Use the self-dual two-divisible modules
with determinant pairing and projected local conditions of P11.1.
Allow also restrictions of scalars formed in earlier differences.
Their pairings are the orthogonal sums in geometric coordinates.
The local conditions are the induced rational finite conditions,
passed to torsion by image and inverse image. The sum and difference
maps below preserve them, by restriction and trace on local points
or on the rational finite conditions. The residual modules have a
filtration by \(U\) since the added permutation group is a two-group.
In particular there are no rational invariants, the finite Selmer
groups identify with \(S[2^j]\), and the previous local vanishing
applies at all previously used primes.

Duplicate a slot using \(p,p'\) in the same colour. Suppress the
common remaining twist. For any one current module write \(D_p,D_{p'}\)
for its two versions. Take \(D_*\) induced from \(D_p\) over
\(\Q(\sqrt{pp'})\) for distinct choices. The comparison and
its adjoint in geometric coordinates are given by
\[
 \phi:D_p\oplus D_{p'}\longrightarrow D_*,
 \qquad (a,b)\longmapsto(a+b,a-b),\qquad \phi^\dagger\phi=2 .
\]
The relative character interchanges the outputs. On residual modules
the reverse map is \((\pi,\pi)\) for coordinate sum \(\pi\).
The residual exact sequence has diagonal kernel and quotient the
old residual module. On first Selmer spaces the kernel of \(\pi\)
is contained in the diagonal old space. Indeed a kernel class lifts
globally along the diagonal. At all fixed bad places the quadratic
extension splits and either projection tests its local condition.
At comparison and variable primes the cohomology vanishes, and
at good unramified places the diagonal is injective on inertia
cohomology since inertia acts trivially. Thus the new first
dimension is at most twice the old one and is fixed as the other
slots vary. This argument iterates with the old comparison primes
included among the vanishing places.

For \(j\ge2\) take \(x,y\) surviving on both sides to \(F_j\).
Let \(T=F_{*,j-1}\), \(C_*=B_{*,j-1}\) and \(K=\ker(\pi|_T)\).
Choose \(X_0,Y_0\in T\) over \(x,y\) orthogonal to \(K\). Then
\[
 B_{p,j}(x,y)+B_{p',j}(x,y)=C_*(X_0,Y_0).                    \tag{LG2}
\]
Indeed lift the two copies of \(x\) to \(u\) at level \(2^j\).
Then \(2^{j-1}\phi u=0\) and \(X_0=2^{j-2}\phi u\) works,
since the adjoint annihilates \(K\). For the analogous lift \(v\)
of \(y\), naturality gives
\(2^{j-2}\langle\phi u,\phi v\rangle=2^{j-1}\langle u,v\rangle\)
in the Cassels--Tate pairing. Any ambiguity is in \(K\cap K^\perp\).
This is the adjoint calculation of (J4) in Section~\ref{sec:primary}
with the induced module in place of the diagonal quotient. The
identity uses only the adjoint maps and the common local conditions.
For induction and its pairing see also \cite[Theorem 4.5 and Example 4.6]{III-MSfield}.
No distribution on the induced space is assumed.

At \(j=1\) the difference is \emph{constant over the remaining slots}.
Use the Baer sum of the two sequences of four-torsion with common
residual ends and their Selmer conditions. The middle term consists
of pairs with equal doubles modulo diagonal two-torsion. Doubling a
pair therefore gives zero in the quotient. A further common quadratic
twist acts trivially there. The summed local structures are fixed
at the coloured places by the local identifications, zero at moving
and previous comparison primes, and unramified elsewhere. For the last
assertion one can take the fibre product of unramified classes
and project. Unramified cohomology is coinvariants, right exact,
so these operations give the unramified condition. By
Morgan and Smith \cite[Theorem 1.3, Definition 4.3 and Proposition 4.4]{III-MSct}
this computes precisely the sum of the two first pairings. Their
kernel theorem also identifies the radical of each lifting form with
the next image. Thus histories up to \(j-1\) specify the spaces on
which (LG2) is needed.

\subsubsection{From differences to a box average}

Let \(g\) be the parentheses in (LG1). For independent pairs of draws
from each slot write \(d_\epsilon\) for the \(2^k\) corners, and
\(\mathcal C\) for complex conjugation. Uniformly on the retained boxes,
\[
 |\mathbb E B g|^{2^k}
 \ \ll\ \mathbb E\prod_{\epsilon\in\{0,1\}^k}
             \mathcal C^{|\epsilon|}g(d_\epsilon)+o(1).          \tag{LG3}
\]
For details, partition by all histories below the highest height
and Fourier expand the remaining bounded function in the entries
of the top forms, extending by zero on unused matrices. There are
boundedly many terms since all dimensions and the list are bounded.
On each term square by Cauchy--Schwarz over the remaining slots,
duplicating the first slot inside the square. The two lower-history
indicators remain. On their support the top characters evaluate sums
on the same vectors, so (LG2) replaces them by a function of histories
one step shorter, on the two original lists and the induced list.
At height one use the constant difference instead. The cost of
identical duplicate choices is \(o(1)\). After taking absolute values
outside the remaining-slot averages, repeat, using Jensen on earlier
duplicates. After \(h\) steps there is only a constant bounded weight
inside the last slot. One more squaring gives (LG3). No estimate of
the rate of convergence in any arithmetic distribution is required.

\subsubsection{The vertices have independent Gaussian limits}

For primitive forms the fixed Rankin--Selberg pole and nonvanishing
at one give
\[
 \sum_{l\le u}\lambda_i(l)\lambda_j(l)/l
    =\mathbf1_{i=j}\log\log u+O(1).
\]
Here and in prime sums omit fixed bad primes. Take the log Euler
product at \(1+1/\log u\). Prime powers of order at least two
cost \(O(1)\) by Deligne, and removing the smoothing costs \(O(1)\)
by partial summation and the prime counting upper bound.
See Harcos and Thorner \cite[p.~2 and Theorem 1.1]{III-HT}.
Over the indicated interval the sum is
\(\mathbf1_{i=j} V+O(\log V)\). Removing the primes of \(m\)
costs \(O(V/W)\).

Expand any fixed joint moment of order \(a\) at the vertices.
For one slot draw from a colour \(D\) in \([P,2P]\) put
\(c_D(L)=\mathbb E_{p\in D}(p/L)\) for odd squarefree \(L\).
Then
\[
 \sum_{1\le L\le Y^a}|c_D(L)|^2\ll P/|D|\ll(\log X)^{c+5}.
\]
Indeed the character rows on \emph{all integers} of the interval
have squared norm at most \(2P\), and inner products between
distinct rows \(O(Y^{2a})\) by complete periods. The maximum
absolute row sum of their Gram matrix is \(O(P+Y^{3a})=O(P)\).
Apply this bound to \(\mathbf1_D/|D|\).

Partition moment terms by equality of the summation primes.
Each of the \(2k\) slot draws contributes \(c_D\) at the product
of the primes occurring an odd number of times at that draw.
There are no zeros from divisibility of a slot by a small prime.
If there are singleton primes, freeze all repeated primes, whose
total absolute coefficient cost is \(O_a((1+V)^a)\). Keep just
the factors for axes one and two, dropping the other factors in
absolute value. Each singleton occurs in precisely one draw on
each of these axes. Bound its coefficient by \(2/\sqrt W\).
Cauchy--Schwarz over all singleton primes separates the two axes.
For each axis the square sum then factors after relaxing distinctness
between its two draws. Within one draw the squarefree product
determines its singleton primes up to \(a!\) assignments, since the
frozen primes are disjoint. The preceding row estimate thus costs
only a fixed power of \(\log X\), absorbed by \(W^{-1/2}\).

Without singletons any multiplicity above two is negligible by
\(\sum_{l>W}l^{-3/2}\ll W^{-1/2}\). For a pair at distinct
vertices some axis sees it once in one draw. Keep this factor
and sum over that prime last by Cauchy--Schwarz using the row
estimate and \(\sum_{l>W}l^{-2}\ll W^{-1}\). Only within-vertex
pairings remain. Their slot characters square to one, and the
prime covariance above gives exactly the independent Gaussian
moments after division by \(V^{a/2}\). Repeated choices across
different pairs in the factored main term cost \(O_a((1+V)^a/W)\).

The moment argument is uniform, and the Gaussian law is
moment-determinate. Thus the right side of (LG3) tends to zero
by bounded continuous testing. Sum the boxes, let the dimension
bound grow and then let \(\delta\) decrease to zero. This proves
(LG1) for histories. For prescribed groups and rational lines use
finiteness and the rank transfer. Beyond the exponent of the prescribed
group the image must have dimension \(b_i\) and equals the rational
reduction. The dimensions up to that step determine all elementary
divisors on the density-one rank set. For unspecified groups one
can truncate using tightness of each single primary law. This proves
(LG1) in the stated scope.
\end{proof}

\subsection{Going from primes to values}

We use the mean-square estimate in \cite[Proposition 3.1]{III-OAImean}.
Factor a fundamental
discriminant into prime discriminants and put all factors supported
on \(S=\{p:p\mid 2M_i\}\) into a fixed primitive twist \(F\).
The remaining \(d'\) is signed squarefree, prime to \(S\), and
\(1\bmod4\). Then \(L_i(s,d)=L(s,F\otimes\chi_{d'})\),
with unitary coefficients \(\lambda_F(n)\chi_{d'}(n)\) and
completion \((C_F |d'|)^s\Gamma(s+1/2)\),
\(C_F=\sqrt{N_F}/(2\pi)\). There are finitely many \(F\).
We use the extension to such forms verified in
Section~\ref{sec:ranktails},
paragraph on analytic inputs. In particular this
uses the finite family closed under twisting at the bad primes,
Ramanujan, the same gamma factor and quadratic twist rule at all
remaining primes. It does not require the eigenvalues to be rational.

\begin{lemma}[Approximation at a shrinking real shift]\label{lem:logshift}
For each coordinate \(Z_i^+=G_i+o_{\Pr}(1)\) over all discriminants.
\end{lemma}

\begin{proof}
Write \(s=V^4/\log X\), \(R=X^{1/10}\),
\(U_0=X^{1/V^2}\). Replace the \(L\)-function at \(1/2+s\) by
its Dirichlet polynomial with smooth cutoff \(w(n/R)\) equal to
one up to \(R\) and zero beyond \(2R\). In Mellin inversion move
the line to \(-s\). The residue is the value in question. By
Proposition 3.1 the error in averaged \(L^2\) norm is
\(\ll R^{-s}(\log X)^{O(1)}\), since the transform on the new
line costs at most \(O_A(s^{-1}(1+|t|)^{-A})\).

For polynomials of length at most \(2R\) used here we can compare
their squared norms to a simple model, as an \emph{upper bound}.
Sum over all integers in each fixed residue class modulo eight
before restricting to fundamental parameters. Outside two, replace
\((d'/p)\) by independent \(Z(p)\) with probabilities
\(1/p,(1-1/p)/2,(1-1/p)/2\) at \(0,1,-1\). Fix the symbol at two.
The error per coefficient pair in the normalised sum is \(O(R^2/X)\)
by complete periods, hence a power saving after summing, since the
coefficient one-norm is \(O(\sqrt R\log(2R))\).

In this polynomial discard indices with some prime factor above
\(U_0\). In the model squared norm only pairs with even total
valuation at each odd prime contribute. With absolute coefficients
the resulting Euler majorant has \(p\)-factor
\(1+O(p^{-1-2s})\) and bounded dyadic factor. Requiring at least
one large prime thus costs
\[
  (\log X)^{O(1)}\sum_{p>U_0}p^{-1-2s}
     \ll \exp(-2V^2+O(V)).
\]
To restore all smooth indices, compare the truncated smooth
polynomial with the finite Euler product
\(P_*=\prod_{p\le U_0}L_p(1/2+s,F\otimes\chi_{d'})\).
Here one must control the tail on \emph{integers}, not only in the
model. Use blocks \(U_0^{2^{-i-1}}<p\le U_0^{2^{-i}}\) and truncate
each local product by total degree \(m_i=\lceil c V^2+i\rceil\)
in the symbols for sufficiently small absolute \(c>0\). The
product \(Q_*\) of truncations has length
\(\le U_0^{2c V^2+6}<R\).
The model norm of the difference from the smooth polynomial is
\(O(\exp(-c' V^2))\). In fact each discarded monomial exceeds
one block cutoff. In the absolute even-pair majorant insert a
degree weight \(2^{\deg}\) in that block on one side at cost
\(O(1)\), then sum \(2^{-m_i}\) and absorb \(\exp(O(V))\).
For primes up to 16 use degree weight \(6/5\) instead throughout,
so the local geometric series converge even at two. The stated
bound follows with smaller \(c'\), also for integers by the short
polynomial comparison.

For the relative approximation \(Q_*/P_*\), put
\(H_i=\sum_{p\ {\rm in\ block}\ i}\lambda_F(p)\chi_{d'}(p)p^{-1/2-s}\).
With probability tending to one \(|H_i|\le c_1 m_i\) for all
blocks, for any fixed \(c_1>0\). Indeed their second moments are
bounded by complete periods and the reciprocal-prime sum per block
is bounded. Sum the Chebyshev bounds. On \(|z|\le6/5\) the log
of the block product with symbols multiplied by \(z\) equals
\(z H_i+O(1)\) by the same reciprocal-prime bound. Cauchy's
estimate, divided by its value at one, gives relative error
\(O(e^{-c_2 m_i})\) on choosing \(c_1\) small. Thus \(Q_*/P_*\)
tends to one in probability.

Finally the logarithm of \(P_*\) is
\[
 \sum_{p\le U_0}\lambda_F(p)\chi_{d'}(p)p^{-1/2-s}
 +\tfrac12\sum_{p\le U_0,\ p\notin S}
    (\lambda_F(p)^2-2)\chi_{d'}(p)^2p^{-1-2s}+O(1).
\]
Replacing squares by one costs \(O_{\Pr}(1)\) by summing \(O(p^{-2})\)
in expectation. Partial summation of the prime covariance gives
\(-V/2+O(\log V)\) for the second term, using
\(\log(1/s)=V-4\log V\). The linear term differs from \(P_i\)
by \(O_{\Pr}(\sqrt{\log V})\) by the short second moment, since
the omitted intervals have reciprocal sum \(O(\log V)\) and
\(s\log Y=V^{-2}\). In particular \(\log P_*=O_{\Pr}(V)\),
so the exponentially small absolute errors above are negligible
even relative to \(P_*\). This proves the lemma.
\end{proof}

\subsection{Why individual central laws suffice}

\begin{lemma}[One-sided comparison at the centre]\label{lem:logupper}
For each \(\epsilon>0\),
\[
 \Pr_X(Z_i>G_i+\epsilon)=o(1).                                \tag{LG4}
\]
This holds for both signs without a zero hypothesis.
\end{lemma}

\begin{proof}
Work on \(X/2<|d|\le X\) and a fixed progression as
above, fixing also \(d'\) modulo \(H=8\prod_{p\in S,\ p>2}p\)
and its sign. We may enlarge \(H\) by fixed prime powers if
necessary. Suppress \(i\) and use the parity bit \(b\).
For fundamental parameters the weight
\(L^{(b)}(1/2,F\otimes\chi_{d'})\) is nonnegative. For values this
is Lapid and Rallis \cite[Theorem 1]{III-Lapid}
for the trivial-central-character form. For a negative sign fix
the twist first and choose an imaginary quadratic discriminant
\(D<-4\) splitting every prime of its level, coprime to \(d\).
One can choose \(D\) with the companion central value nonzero by
the rank transfer for the \emph{original} form on the positive-density
subfamily of parameters \(dD\), whose root sign is positive.
Apply Cai, Shu and Tian \cite[Theorem 1.1]{III-CST}
with trivial class character and conductor one. Every level prime
splits, so both Heegner conditions hold, even for nonsquarefree
twisted level. The derivative of the product is the derivative
in question times the positive companion value, and is a positive
constant times a nonnegative height.

Here is the first moment needed for (LG4). We include the details
for both signs of the discriminant and for \(d\) ramified at
level primes. This is the short-multiplier range of the method of
Radziwi\l\l{} and Soundararajan \cite[Proposition 1]{III-RSmoments}
and Hamdar and Leung \cite[Lemma 2.1]{III-HLmoment}.
The latter is stated for negative discriminants. We give a weaker
power saving directly to avoid extending its range by assumption.

Use a nonnegative smooth majorant \(\Phi(d'/X)\) of the scaled
interval supported away from zero with the specified sign. Let
\(\xi_p\) be independent with masses \(1/(p+1),p/(2p+2),p/(2p+2)\)
at \(0,1,-1\) away from \(S\), and fixed by the progression in \(S\).
Extend multiplicatively. For \(l\le X^{o(1)}\) prime to \(S\), the
normalised sum
\[
 X^{-1}\sum_{d'}\Phi(d'/X)\chi_{d'}(l)L^{(b)}(1/2,F\otimes\chi_{d'})
\]
equals, up to \(O(X^{-c_3})\) for a fixed \(c_3>0\),
\[
 2c_H\,\operatorname{Res}_{z=0}
 \frac{\Gamma(1+z)(C_F X)^z}{z^{1+b}}
 \int\Phi(x)|x|^z\,dx\ \mathbb E_\xi[\xi(l)\mathcal L(z,\xi)] .   \tag{LG5}
\]
Here the entire product is inside the residue,
\(c_H=H^{-1}\prod_{p\nmid H}(1-p^{-2})\) and \(\mathcal L\)
is the formal Euler product at \(1/2+z\) with symbols \(\xi\).
Expectations are continued from absolute convergence.

To see (LG5), integrate the completed function, divided by its
conductor factor at the centre, against \(dz/(2\pi i z^{1+b})\).
The functional equation gives twice the right integral and the
derivative of the conductor and gamma factors makes no contribution
when \(b=1\). This supplies the weight
\[
 V_b(y)=\frac{1}{2\pi i}\int_{(2)}\Gamma(1+z)y^{-z}\frac{dz}{z^{1+b}},
 \qquad y=n/(C_F|d'|).
\]
Its scaled derivatives grow at most logarithmically near zero
and decay faster than any power at infinity.

Insert \(\sum_{a^2\mid d'}\mu(a)\) and truncate at \(a\le X^\alpha\)
for small fixed \(\alpha>0\). For the discarded terms write
\(d'=v^2 d_0\) with fundamental \(d_0\) prime to \(S\).
There are at most \(\tau(v)\) terms per parameter. The Dirichlet
series in the weight integral is now the primitive series for
\(d_0\) with factors at \(p\mid v\) removed. Move to
\(\Re z=1/\log X\), without crossing the pole of the weight.
The removed factors cost \(O_\epsilon(v^\epsilon)\). By Proposition
3.1 and Cauchy--Schwarz in \(d_0\) the normalised total is
\(\ll_\epsilon(\log X)^{O(1)}\sum_{v>X^\alpha}v^{-2+2\epsilon}\).
This use of the primitive mean square avoids treating nonsquarefree
parameters as primitive twists.

For retained \(a\), write \(d'=a^2u\), so \((a,nl)=1\) is
necessary and \(u\) runs through a fixed reduced class modulo \(H\).
Poisson summation in \(u\) on this progression gives the complete
mean at frequency zero. Restoring the \(a\)-sum there gives exactly
\(c_H\) times the fundamental symbol model. Indeed at \(p\nmid H\)
an odd exponent in \(nl\) gives zero. A positive even exponent
replaces \(1-p^{-2}\) by \(1-p^{-1}\). The cost of restoration
is \(O_\epsilon(X^{-\alpha+\epsilon})\), since off \(S\) the
index must be the squarefree part of \(l\) times a square and the
\(S\)-part sums absolutely with weight \(n_S^{-1/2}\).

We spell out the nonzero-mode bound to track uniformity. Split
\(n=n_S n'\) with \(n_S\) supported on \(S\) and on a smooth
block \(n'\asymp N\) put \(U'=X/a^2\). Apart from the factor
\(O(\tau(n_S)/(\sqrt{n_S}a^2))\), frequency \(h\ne0\) costs at most
\[
 (\log X)^{O(1)} N^{-1/4}(a l |h|)^{C_1}
 \left(1+\frac{|h|U'}{H l N}\right)^{-J}
 \left(1+\frac{n_S N}{X}\right)^{-J}                           \tag{LG6}
\]
for every fixed \(J\), with \(C_1\) independent of \(J\). Here is
the one-variable version of the Poisson estimate in Lemmas 3.4--3.5
of the mean-rank paper. For \(r=l n'\) coprime to \(H\), summing
the additive phase modulo \(Hr\) gives the Gauss sum modulo \(r\)
at \(h\bar H\), times a phase depending on \(r\bmod H\) and the
progression. The former differs from the sum at \(h\) by \((H/r)\).
Expand the periodic factors in characters modulo \(H\), including
the mod-four units converting the Gauss sum to the multiplicative
normalisation \(B_{\pm h}\) of (3.4) there. After division by \(r\)
and inclusion of \(1/\sqrt{n'}\), the variable Dirichlet coefficients
are \(\lambda_F(n')\psi(n')B_{\pm h}(ln')/n'\) with overall
factor \(1/\sqrt l\), restricted by \((n',a)=1\).
Mellin inversion in \(n'/N\) permits moving the series line from
absolute convergence to \(3/4\). Away from \(2Hahl\) the local
series is \(1+\lambda_F(p)\psi(p)(\pm h/p)p^{-s}\), so after
extracting the corresponding twisted cusp \(L\)-function the
remaining product converges absolutely there. At exceptional primes
(3.5) gives support only up to \(v_p(h)+1\) in the Gauss argument
and bound \(p^{v_p(ln')/2}\), hence polynomial cost in \(al|h|\).
The twisted cusp function is entire with polynomial vertical
and conductor bounds by its functional equation, since the twisting
conductor divides \(4H|h|\). The line shift gains \(N^{-1/4}\).
Fourier integration by parts in \(u/U'\) followed by Mellin
integration by parts gives both cutoffs in (LG6) with arbitrary
vertical decay. These bounds also cover bounded first blocks.

For \(n_SN>X^{1+\alpha}\) use rapid weight decay directly before
Poisson summation. For the other blocks with \(N<X^{1/2}\) the
frequency cutoff saves an arbitrary power. Above that range the
sum over \(h\) costs \(X^{O_{C_1}(\alpha)+o(1)}\), since
\(lN/U'\le X^{3\alpha+o(1)}\). Choose \(J>C_1+10\) sufficiently
large and then \(\alpha\) small. The factor \(X^{-1/8}\) pays
also for summing the \(a\)'s and blocks. This proves power saving.

For the zero mode move the expectation integral to \(\Re z=-1/10\).
Off the primes of \(Hl\) the expected Euler factor is
\(1+\lambda_F(p^2)p^{-1-2z}+O(p^{-2-4\Re z}+p^{-2-2\Re z})\).
Extract the incomplete symmetric square at \(1+2z\). It is regular
in this strip with polynomial growth, by the symmetric-square
continuation for a non-CM form (also recalled in
Harcos and Thorner \cite[\S2.2]{III-HT}).
The exceptional factors cost at most \(l^{O(1)}\). The shift gives
(LG5), including a power saving for \(l=X^{o(1)}\).

\subsubsection{Removing the expected exponential}

Put \(P=P_i(d)\), \(D=\sum_{W<p\le Y}\lambda_i(p)^2/p
=V+O(\log V)\) and take the nonnegative multiplier
\[
 M(P)=\left(\sum_{j=0}^{\lceil V^2\rceil}
                    \frac{(-P/2)^j}{j!}\right)^2 .
\]
It is a linear combination of \(\chi_{d'}(l)\) of length
\(Y^{2\lceil V^2\rceil}=X^{o(1)}\) and coefficient one-norm
\(X^{o(1)}\), by the trivial bound for each prime coefficient sum.
On \(|P|\le V\) it equals \((1+o(1))e^{-P}\) uniformly.
The complement has negligible probability by the prime sum law.

On \(|z|\le1/\log X\) the expectation with this multiplier in
(LG5) is \(O(e^{-D/2})\). Here is a justification that keeps
the cancellation in the first moment. Write \(a_p=\lambda_F(p)/\sqrt p\),
so \(P=\sum a_p \xi_p\) in the model. For bounded complex \(t\)
the expected Euler product with multiplier \(e^{tP}\) equals the
unweighted one times
\[
 \exp\left(\sum_{W<p\le Y}a_p^2(tp^{-z}+t^2/2)+O_t(1)\right).
\]
Only the large-prime factors are divided out. Expand them through
degree two, using the zero mean and variance \(p/(p+1)\) of \(\xi_p\).
The errors are absolutely summable and the unweighted product is
bounded near zero. Replacing \(p^{-z}\) by one costs \(O(1)\)
since \(\log Y/\log X=V^{-6}\). Evaluate at \(t=-1\).
For the two Taylor truncations use two variables \(t_1,t_2\) with
\(t=t_1+t_2\). On both unit circles the bound is \(\exp(O(V))\),
so Cauchy's estimate makes the discarded terms at
\((-1/2,-1/2)\) negligible relative to \(e^{-D/2}\).
Bounding the residue on the indicated \(z\)-circle now gives
\[
 X^{-1}\sum_{d'}\Phi(d'/X)L^{(b)}(1/2,F\otimes\chi_{d'}) M(P)
       \ll (\log X)^b e^{-D/2}.
\]
On the event in (LG4), outside the exceptional ranks and \(|P|>V\),
each summand on the interval is at least
\(\tfrac12\exp((b-1/2)V+\epsilon\sqrt V)\).
Nonnegativity and Markov's inequality give
\(O(\exp(O(\log V)-\epsilon\sqrt V))\) for its probability there.
The argument applies also on every fixed dyadic fraction of the
original interval with the same cutoffs, and omitted fractions have
arbitrarily small mass. This proves (LG4).
\end{proof}

\subsubsection{Completing the transfer}

\begin{proof}[Proof of Theorem~\ref{th:logtransfer}]
Apply (LG1) to the indicator of the prescribed data. Characteristic
functions give the claimed independent normal limits for \(G\),
also after division by any event mass bounded below. The shift lemma
transfers these limits to \(Z^+\). Equation (LG4) and continuity of
the Gaussian tails give the upper bounds.

Suppose now that \(Z_i\) has the proposed marginal law on the whole
population or on its own sign family. Any subsequential joint limit
of \((Z_i,G_i)\) there has equal standard normal marginals and first
coordinate at most the second. It is supported on the diagonal,
as seen by integrating any bounded strictly increasing function.
Thus \(Z_i-G_i\to0\) in probability there and on each positive-mass
subevent. Take the union of the finitely many exceptional sets.
This proves the transfer theorem. In particular \emph{any failure}
of the full product law over all the strata requires a failure of a
single-form law. No separate mixed small-value estimate is necessary.
\end{proof}

\subsection{The remaining analytic question}

\begin{proposition}[A necessary and sufficient spacing test under GRH]\label{prop:logspace}
Assume GRH for the primitive quadratic twists in question. On any
one of the indicated positive-mass families, let \(1/2+i\gamma\)
denote the nontrivial zeros of a given coordinate, counting both
signs and multiplicities. The standard normal marginal law there
is equivalent to
\[
 \Pr\left(\exists\gamma:\ 0<|\gamma|<
        e^{-\epsilon\sqrt V}/\log X\right)\longrightarrow0
 \quad\text{for every fixed }\epsilon>0.                       \tag{LG7}
\]
Consequently the simultaneous law on that family is equivalent to
the separate tests (LG7). No independence of the smallest zeros is
required.
\end{proposition}

\begin{proof}
Write \(x=X^{1/10}\), \(v=10/\log x\), and
\(F(u)=\sum_\gamma u/(u^2+\gamma^2)\). The logarithmic derivative
of the completed function at \(1/2+u\) is \(F(u)\) by the paired
Hadamard product. We first verify
\[
 F(v)=O_{\Pr}(\log X),\qquad
 \log L(1/2+v)=P_i-V/2+o_{\Pr}(\sqrt V).                      \tag{LG8}
\]
Here \(L=L_i(\,\cdot\,,d)\) is positive to the right of the centre
under GRH. Put \(A(u)=-L'/L(1/2+u)\), with Dirichlet coefficients
\(\Lambda_L(n)\) for \(-L'/L\). Smoothing with \(\log(x/n)/\log x\)
gives for \(u\ge v\)
\[
 \sum_{n\le x}\frac{\Lambda_L(n)}{n^{1/2+u}}
                       \frac{\log(x/n)}{\log x}
 = A(u)+\frac{A'(u)}{\log x}
 -\frac{1}{\log x}\sum_\gamma\frac{x^{-u+i\gamma}}{(u-i\gamma)^2}
 +O(x^{-1-u}/\log x).
\]
Indeed integrate the translated logarithmic derivative against
\(x^s/(s^2\log x)\). The double pole at zero gives the first two
terms, the nontrivial zeros give the displayed sum, and the trivial
zeros at \(-1/2,-3/2,\ldots\) give the error. To shift left, first
fix the left line between successive trivial zeros, sending the
horizontal edges to infinity away from the ordinates. The paired
product and the \(O_d(\log(2+T))\) unit-interval zero count allow
heights separated by \(\gg_d1/\log(2+T)\), with logarithmic
derivative \(O_d(\log^2(2+T))\) in the fixed strip. On successive
left lines use the functional equation and Stirling. These contour
limits need no uniformity in \(d\).

The left side at \(v\) is \(O_{\Pr}(\log X)\) by complete periods
for the prime sum, using \(\sum_{p\le x}\log^2 p/p\ll\log^2 x\).
The higher powers cost \(O(\log x)\) absolutely. Since
\(A(v)=O(\log X)-F(v)\) and
\(|A'(v)|\le O(1)+F(v)/v\), the two error terms involving zeros
cost at most \((1+e^{-10})F(v)/10\), which can be absorbed.
Integrating from \(v\) to infinity now costs \(O_{\Pr}(1)\) in
the derivative and zero terms, using
\(\sum_\gamma (u^2+\gamma^2)^{-1}\le F(v)/v\) for \(u\ge v\).
The integrated polynomial has the prime terms with the smooth
weight \(p^{-v}\log(x/p)/\log x\). Replacing these by \(P_i\)
costs \(O_{\Pr}(\sqrt{\log V})\) as in the shift lemma. The prime
squares give \(-V/2+O_{\Pr}(1)\) by partial summation, and the
higher powers are bounded. This proves (LG8).

Remove the central zero of order \(b_i\) on the density-one set.
For the completed function the remaining log change from zero
shift to \(v\) is exactly the paired-zero sum below. The conductor
and gamma terms cost \(O(1)\), and \(-b_i\log v=b_i V+O(1)\).
Thus
\[
 Z_i=G_i-\frac1{2\sqrt V}\sum_{\gamma\ne0}
               \log(1+v^2/\gamma^2)+o_{\Pr}(1).
\]
The nonnegative deduction must vanish in probability for a normal
marginal, by the diagonal argument, and this suffices. For
\(|\gamma|\ge v\) the unnormalised sum is \(O_{\Pr}(1)\) by
\(2v F(v)\). The number with \(|\gamma|<v\) is tight by the same
bound. Hence (LG7) suffices by first bounding their number and then
taking \(\epsilon\) arbitrarily small. Conversely even one such
noncentral zero costs at least \(\epsilon+o(1)\) after scaling.
All probability estimates pass to a positive-lower-density selection.
\end{proof}

\subsubsection{Comparison with the literature and limits}

Hough \cite[Hypothesis 1.3]{III-Hough}
uses low zeros in other orthogonal and symplectic families.
Radziwi\l\l{} and Soundararajan \cite[Theorem 1]{III-RSlower}
give a conditional lower bound for central values of elliptic twists.
Wong \cite[Theorem 1.1]{III-Wong} gives
a GRH lower bound with factor \(1-M/4\) for joint derivative boxes
of up to three distinct newforms on the specified common family.
These bounds do not supply the marginal limit assumed here.
In particular a family restricted to discriminants prime to 5603
misses \emph{both} equal-sign strata.

The contribution here is the separation of marked finite descent
from the prime sums, and the reduction of the entire conditioned
question to individual lower tails. The central upper bound applies to increasing tails. It gives no
corresponding estimate on bounded boxes. We have
neither proved (LG7) nor excluded dependence of exceptionally small
values on the arithmetic data. We make no prediction here for
twisting only by primes, varying the forms or the prescribed
heights with \(X\), conditioning on zero-density strata, or for
the unnormalised lower-order covariance.

\supplements

\setcounter{section}{4}
\section{Rank zero at squarefree levels}\label{sup:semisha}\label{group:p5}
Above \(E[2]\) for \(E=[1,0,0,0,-1]\) of conductor \(431\), take
a nonempty finite set \(Q\) of transvection primes. Use newforms of
level \(431\prod_{q\in Q}q\) with all \(U_q=1\), in the full
coefficient model of Section~\ref{ch:16}. At \(\lambda\mid2\) write
\(\cO,\pi,e\) for the local integers, uniformiser and ramification
index. Let \(d_Q\) be the largest \(a\le e\) for which every \(I_q\),
\(q\in Q\), acts trivially on \(T_\lambda A_f/\pi^a T_\lambda A_f\).

\begin{theorem}[Simultaneous rank zero at squarefree levels]\label{th:semimulti}
Suppose \(b_Q=0\) in \hyperref[th:selmerline]{Theorem F}
and \(Q\) contains an eligible prime of Theorem~\xref{I.1}{th:raised431}.
For every form on the positive root number sign
\(W_{431}=(-1)^{|Q|+1}\) we have
\[
  \operatorname{rank} A_f(\Q)=0,\qquad
  \Sha(A_f/\Q)[\lambda^\infty]\simeq\cO/\pi^{e-d_Q}.
\]
Such forms exist. The connected line equals the global line
exactly when \(d_Q<e\).
\end{theorem}

\paragraph{One eligible prime.}
For \(Q=\{q\}\) with \(q\) eligible in Theorem~\xref{I.1}{th:raised431}
take \(U_{431}=-1\). Sum \(\dim_{\F_2} X_\lambda\) for
\(X_\lambda=\Sha(A_f/\Q)[\lambda^\infty]\) once per \(\Q_2\)-orbit
in this block and call the sum \(s(q)\). The groups are killed by
two by Theorem~\ref{th:finiteparity}. At \(y^3-y-8=0\) order the
embeddings by \(y\equiv24,13,27\bmod32\). In the normalised
generator \(x\) of the degree-one prime in Theorem~\xref{I.1}{th:raised431}
delete the unique entry \(3\bmod4\).

\begin{theorem}[Primary groups at squarefree raises]\label{th:semisha}
All these varieties are semistable, absolutely simple and of
Mordell--Weil rank zero. Distinct \(q\) give geometrically
nonisogenous varieties.
Suppose the two retained residues of \(x\) agree. Let \(i\) be
the deleted position, and put \(\nu=\gamma_i(x)+\gamma_k(x)\)
for either \(k\ne i\), with \(\gamma\) the bit of \(5\) modulo eight.
Write \(\dim_{\F_2} A=4(j+2)\) for the full raised block.
Then
\[
\begin{array}{c|c|c}
  & s(q)&\#\{\lambda:X_\lambda\ne0\}\\ \hline
 i=3 & j-2 &1\\
 i=2,\ \nu=1 & j-2 &1\text{ or }2\\
 i=2,\ \nu=0 &\le j-3&\le j-3
\end{array}
\]
In the last row equality \(s(q)=j-3\) holds if
\(v_2(q+1-a_q(E))=2\). In the first row the unique contributing orbit is totally ramified
of degree \(j-1\), and
\[
 X_\lambda\simeq\cO_\lambda/\pi_\lambda^{j-2}
            \simeq(\Z/2)^{j-2}\quad\text{as additive groups}.
\]
In particular a set of primes of natural density \(3/64\) gives
exactly one nonzero group, of order two. A disjoint set of
density \(1/32\) gives at least two independent binary classes
on a single orbit.
\end{theorem}

\begin{proposition}[Two squarefree sign checks]\label{prop:semicheck}
At \(431\cdot17\) and \(431\cdot47\) the positive split signs
each have one contributing local orbit. Their primary groups
are \((\Z/2)^2\) and \(\Z/2\), respectively.
Every newform in these two sign blocks has nonzero central value.
\end{proposition}

\begin{corollary}[Prescribing the single-prime groups on a graph]\label{cor:semigraph}
Fix a finite or countable simple graph. At each vertex prescribe
the total binary primary dimension on its single raise to be zero,
one or at least two. There are distinct eligible primes realising
all prescriptions, with
\[
             b_S=\operatorname{nullity}_{\F_2}(I+\Gamma[S])
\]
for every finite vertex set \(S\), where \(\Gamma\) is the adjacency
matrix. Every nonempty set with invertible \(I+\Gamma[S]\) satisfies
Theorem~\ref{th:semimulti}. In particular an edgeless graph allows
all single-prime choices while retaining rank zero on the specified
signs for every nonempty finite subset.
\end{corollary}

\paragraph{Three reciprocity tests.}
Take an eligible \(q\) above \(431\) with normalised residues
\(11e'\), \(e'=3\) or \(7\), in the order \(315\) for \(\eta\).
In the normal closure \(\Omega\) label the conjugates so that
\(\eta_1,\eta_2,\eta_3\) read \(5,3,1\) at a chosen place over two.
Put \(L=\Omega(\sqrt{x_2},\sqrt{x_3})\). The two dyadic places of
\(\Omega\) with \(x_1\) exceptional each split into four in \(L\).
The remaining eight places of \(L\) over two are ramified over \(\Q_2\).

Test square classes of \(L\) with even valuations outside \(2q\)
and square unit parts at the four places over \(q\) where \(x_1\)
has odd valuation. At a split dyadic place write \(2^v u\) and
record \(I=[u\equiv3\bmod4]+[e'=3]v\) and \(V=v\bmod2\).
At ramified places count odd valuations modulo two, both in total
(\(D\)) and where \(\eta_1\equiv1\bmod8\) (\(D_0\)).
Use the following three tests, with stars denoting unrestricted bits.
\[
\begin{array}{c|cc|cc}
 &I& V&D&D_0\\ \hline
 A&\text{constant}&\sum V=1+D_0&0&*\\
 B&\text{constant per fibre}& *&1&*\\
 C&\text{all zero}&\text{one pair}&0&0
\end{array}
\]
For \(C\) the odd split valuations occur at exactly two places
in one fibre interchanged by changing a single radical sign.
At each ramified place require even valuation and unit part
\(1\bmod2\) after removing a uniformiser power.

\begin{theorem}[Depth and primary groups on one orbit]\label{th:singleorbit}
Given witnesses for \(A,B,C\), put \(\epsilon=D_0(A)\).
Then \(j\ge7\), with \(j\ge8\) if \(\epsilon=0\) or \(e'=7\).
On the positive split sign one totally ramified local orbit of degree
\(j-1\) contributes. Its variety is semistable, absolutely simple
and of rank zero, with \(\Sha(A_f/\Q)[\lambda^\infty]\simeq(\Z/2)^{j-2}\).
The depths at \(q=2131,8447,38921\) are \(7,9,9\),
with \((e',\epsilon)=(3,1),(7,0),(7,1)\), respectively.
Without requiring witnesses, for pattern \(117\) each possible Frobenius class in the maximal
elementary abelian \(2\)-extension of \(\Omega\) unramified outside
\(2,431\), taken over \(\Q\), occurs at both depths four and nine.
\end{theorem}

\subsection*{Proofs}

At \(431\cdot37\) a cubic completion of a coefficient field supplies
two binary classes in \(\Sha\). We can predict the field degree and
the number of classes together. The key is to count the inertia
depths on a whole sign space before trying to separate its lines.

Suppose an auxiliary prime acts as a three-cycle. Its
residual trace is one, so Theorem~\xref{I.1}{th:once} gives only old
forms at squarefree raises there. Even at another good odd prime,
ramified quadratic twisting acts by \(-I\) on four-torsion at
some inertia element, whereas Steinberg inertia fixes a primitive
vector. We change the primes and use the connected line instead.

\paragraph{Several primes at once.}
Write \(T=T_\lambda A_f\). Two primes play different roles in
the proof. One eligible prime makes the traces binary up to
depth \(d_Q\). Any prime attaining this minimum detects the
first failure beyond it. The same prime may do both.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:semimulti}
\begin{proof}[\textbf{\ref{th:semimulti}\quad Simultaneous rank zero at squarefree levels}]
Both original signs occur by the newform sign count (Corollary~\xref{I.2}{cor:localpairs}).
The root number is \(-W_{431}\prod_{q\in Q}W_q\), with \(W_q=-1\).
Theorem~\ref{th:selmerline} bounds the finite Selmer dimension by one.
On the positive sign, the corank parity formula at the start of
Section~\ref{ch:19} forces corank zero. Thus \(A_f(\Q)\) is finite
and the entire primary group \(X_\lambda\) is finite cyclic over
\(\cO\), possibly zero.

We verify the two inputs to the quadratic refinement argument
of Theorem~\ref{th:finiteparity}. First, modulo \(\pi^{d_Q}\)
the representation is the binary one extended to this ring.
Indeed every added inertia ideal vanishes in this quotient.
The simultaneous old quotient of Theorem C (Volume I, paper~2)
therefore applies at all the added primes, including the
ineligible ones. The old quadratic at an
eligible \(q_0\in Q\) forces \(T_{q_0}^{(0)}=q_0+1=0\) there.
At \(431\) the sign reduces to one. In the base special fibre
the good trace radical is spanned by \(1+U_{431},T_{q_0}^{(0)}\)
by the base computation in Theorem~\xref{I.1}{th:raised431}. Both
vanish. The remaining ordinary mark does not affect the traces.
Absolute irreducibility and the four-matrix lemma (Lemma~\xref{I.1}{lem:fourmat})
give the asserted basis.

Second, if \(d_Q<e\), choose a prime attaining the minimum.
Over \(\cO/2\) its Frobenius and tame inertia have simultaneous
matrices \(I+e_{12}, I+c e_{12}\), with \(v_\pi(c)=d_Q\).
Indeed the first difference squares to zero and is residually
nonzero. Both differences map into the same Steinberg line
and kill it modulo two. No other prime enters this test.

For clarity, let \(L\) generate the integral dual of \(\cO\)
over \(\cO\). The refinement criterion in the proof of
Theorem~\ref{th:finiteparity} uses only cyclicity, corank zero
and the determinant pairing with the rational Kummer conditions.
These apply unchanged at several primes. The binary invariant
quadratic \(v^2+vw+w^2\) modulo \(\pi^{d_Q}\) gives invariant
refinements for every scalar multiple of \(\pi^{e-d_Q}\).
Thus \(\pi^{e-d_Q}X_\lambda=0\). For \(d_Q<e\), the two matrices
above would force
\(\bar L(\pi^{e-d_Q-1}(c+c^2)t^2)=0\) for all \(t\in\cO/2\)
at the preceding power. This fails on the socle, proving equality
of lengths. The line assertion follows from Theorem~\ref{th:selmerline}.
Under the other hypotheses, exponent four in this component
therefore requires \(b_Q>0\).
\end{proof}

\paragraph{One prime and a positive-density conclusion.}
Return to the single raise with \(U_q=1,\ U_{431}=-1\).
In the sum \(s(q)\) write \(f_\lambda\) for the residue
degree of each local orbit. We count only the specified block.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:semisha}
\begin{proof}[\textbf{\ref{th:semisha}\quad Primary groups at squarefree raises}]
Apply Lemma~\xref{II}{lem:squarefreevarieties} to squarefree level \(431q\). Inertia is unipotent and nontrivial
at each level prime. Every geometric endomorphism is defined over
\(\Q\), and the bad primes distinguish different \(q\). These
properties persist under isogeny. The root number is positive.
Theorem~\ref{th:finiteparity} gives rank zero and computes
\(X_\lambda\) from inertia. We determine how much inertia can vanish.

\emph{The cost of killing inertia.}
Use \(c\) from the proof of Theorem~\ref{th:finiteparity},
generating the inertia ideal at \(q\), and write \(R\) for the
integral new order on these signs. By
Theorem D (Volume I, paper~2) at one prime the indicated
sign quotient is torsion-free, of rank \(j+1\) by the
sign count (Corollary~\xref{I.2}{cor:localpairs}). At the base let \(B\)
be the integral block and \(S=B/(1+U_{431})\).
The same theorem with no added primes gives
\(S\simeq\Z_2\oplus\F_2^2\) as a module. Its free quotient is
evaluation at \(E\) by the base sign calculation (\S\xref{I.2}{par:signcut}).
The torsion injects into \(S/2S\) as its radical, whose square
is zero by the base calculation in Theorem~\xref{I.1}{th:raised431}.
Thus the maximal ideal kills the torsion.

Put \(\Delta=q+1-a_q(E)\) and \(a=v_2(\Delta)\).
By Theorem C (Volume I, paper~2), imposing oldness and
the two signs in either order gives
\[
 R/cR=S/(q+1-T_q^{(0)}).
\]
Indeed the new equation \(U_q^2=1\) is automatic at \(U_q=1\),
and the old quadratic specialises to the displayed relation.
The relation on the right kills the torsion and projects to
\(\Delta\ne0\). A multiple in the torsion must therefore have
torsion multiplier, so the intersection is zero.
For the characteristic polynomial \(P(X)\) of \(c\) on \(R\),
\[
             v_2(P(0))=\ell_{\Z_2}(R/cR)=a+2.             \tag{FP1}
\]
Omitting the torsion would change (FP1) by two.

\emph{A determinant with exactly this constant term.}
In the proof of Theorem~\ref{th:finiteparity} the joint trace
order of \(E\) and the split new points has maximal ideal
\((2,u,s,c)\), with \(u=U_{431}+1\) and \(s=\Tr F_q-a_q(E)\).
Write the matrices \(H=\rho(\tau)-I,\ M=\rho(\sigma)-I\)
at two as power series over \(\Z_2\) in \(u,s,c\), using
reciprocity at \(-1,2\), respectively. Their constant matrices
are \(H_E,M_E\) by the old augmentation. Substitute
\((0,\Delta,X)\), the new sign values with \(c\) left variable.
In a basis lifting \(P_1,P_i\) take the first column \(v=H e_1\)
and form
\[
                     D(X)=\det(v,Mv).
\]
At every new point \(H\) maps into the connected line, which
\(M\) preserves. Hence \(D(c)=0\). Moreover \(c\) separates the
geometric points on these signs. Equal values give equal good
traces by the same generators and hence the same normalised
newform by multiplicity one. The sign space is new at both primes, so \(P\) has simple roots.
All reduce to zero, so division by the distinguished polynomial
\(P\) gives \(D=P\,U\) in \(\Z_2[[X]]\), since the remainder
vanishes on all \(j+1\) roots.

Write \(n_kP_k=0,\ n_kP_l=P_k\) for \(l\ne k\).
The first-order rows used in Theorem~\ref{th:finiteparity} give
\[
 H=H_E+\Delta n_1+X n_i,\qquad
 M=M_E+\Delta(n_1+n_3)+XG,\quad G=\sum_k\gamma_k(x)n_k
 \quad\bmod (2,X)^2 .
\]
Lift the binary matrices entrywise. Choose the series using these
linear terms and an error in \((2,u,s,c)^2\) with zero constant
term, as evaluation at \(E\) sets all three variables to zero.
Thus at \(X=0\) the errors are multiples of \(2\Delta\).

The matrix \(M_E/2\) is scalar modulo two. Indeed the
division derivatives (\S\xref{I.2}{par:both431}) at the three roots
have odd parts \(1,1,7\bmod8\). All pair trivially with \(2\) by the dyadic Hilbert symbol.
A half of \(P_k\) has abscissa differing from its root by the
square root of this derivative. Thus \(\sigma\) sends each half
to itself or its negative, so \(M_E/2\) preserves all three lines.

Now \(v_E=H_Ee_1\) satisfies \(v_E/2\equiv e_1\bmod2\), and
\(M_Ev_E\) is on its line. Since \(n_1e_1=0\bmod2\), we have
\(v(0)-v_E\in2\Delta\Z_2^2\). Expanding the determinant gives
\[
 \frac{D(0)}{4\Delta}\equiv
      \det(e_1,(n_1+n_3)e_1)=1\pmod2 .
\]
Indeed replacing \(v_E\) costs a multiple of \(8\Delta\)
since \(M(0)\) is even. By (FP1), \(U\) is a unit.

\emph{Counting the valuations.}
Set \(\mu=\Delta/2\bmod2=[i=3]\) by the
divisibility test (\S\xref{I.2}{par:both431}). At \(X=2Y\), modulo two,
\(v/2=(1,Y)^t\) and, up to a scalar,
\(M/2=\mu(n_1+n_3)+Y\nu n_i\). Consequently
\[
 \frac{P(2Y)}8\equiv\frac{D(2Y)}8\equiv
 \begin{cases}
  1+\nu Y+Y^2 & i=3,\\
  \nu Y & i=2
 \end{cases}\pmod2 .                                      \tag{FP2}
\]
The determinant supplies divisibility by eight coefficientwise,
and \(U(2Y)\equiv1\). For \(i=3\) the off-diagonal entries of
\(n_1+n_3\) are both one. For \(i=2\) its coefficient vanishes.

Let \(m\) be the minimum coefficient valuation of \(P(2Y)\).
Factoring into \(2Y-\alpha\) over a splitting field gives
\[
 m=\sum_{\alpha}\min(1,v_2(\alpha))
   =\sum_\lambda f_\lambda d_\lambda,\qquad
 s(q)=j+1-m .
\]
Indeed coefficient minima add by reduction after scaling, and
\(d_\lambda=\min(e_\lambda,v_{\pi_\lambda}(c))\).
The last equality is Theorem~\ref{th:finiteparity}.
In \(2^{-m}P(2Y)\bmod2\) the degree counts roots of valuation
at least one and the order at zero counts those strictly above
one, both with multiplicity.

For \(i=3\), (FP2) gives \(m=3\) and two roots of valuation one.
The other \(j-1\) roots have total valuation one by (FP1).
Each local orbit contributes the positive integer
\(f_\lambda v_{\pi_\lambda}(c)\), so they form a single orbit,
with \(f_\lambda=d_\lambda=1\). For \(i=2,\nu=1\) there is one
root above one and none at one. Thus the remaining roots have
total valuation two after truncation, allowing at most two
contributing orbits. In the last row \(m\ge4\), with equality if \(a=2\)
by the constant term (FP1).

Finally the ray count (\S\xref{I.1}{par:raycounts}) makes \(i\)
uniform on \(2,3\) and the three \(\gamma\)-bits independent
and uniform given eligibility, of density \(1/4\). The pair
\(5,5\) gives \(j=3\). Three quarters of this row give exactly
one binary dimension, the rest zero. The pair \(1,1\) gives
\(j\ge4\), and half this row has \(i=3\). This gives
\(3/64\) and \(1/32\), respectively.
\end{proof}

\paragraph{Which lifts survive?}
For \(i=3\) put \(h=j-2\) on the contributing orbit.
By Kummer and rank zero, \(\lambda^a\)-Selmer maps onto
\(\pi_\lambda^{a-1} X_\lambda[\pi_\lambda^a]\) in \(\lambda\)-Selmer,
nonzero exactly for \(1\le a\le h\). For a generator \(g\),
balance and perfection give \(B(g,\pi_\lambda^{h-1}g)\ne0\).
Yet \(2X_\lambda=0\), so this component receives zero from
\(4\)-Selmer in \(2\)-Selmer. This calculation does not determine
the joint higher pairings as the squarefree level varies.

\Needspace{4\baselineskip}\phantomsection\label{pf:prop:semicheck}
\begin{proof}[\textbf{\ref{prop:semicheck}\quad Two squarefree sign checks}]
The normalised generators in \(y^3-y-8=0\) are
\(19y^2-y-87\) and \(y^2+3y-11\), with residues \(171,557\).
At \(17\) we have \(i=2,\nu=0,\ a=2\) and \(j=5\) by P2.
At \(47\) we have \(i=3,\ j=3\). Thus
Theorem~\ref{th:semisha} gives totals two and one.

Use the positive cut of Proposition~\ref{prop:paritycheck}.
For \(Y=T_\ell-a_\ell(E)\) the checker gives the nonleading
coefficients of its characteristic polynomial modulo \(256\)
in descending order and the winding determinant valuation.
\[
\begin{array}{c|c|c|c|c|c}
 q&\ell&a_\ell(E)&\text{ranks}&\text{coefficients}& v_2\\\hline
 17&19&5&164\to10\to6&64,246,102,128,32,16&15\\
 47&3&1&437\to4&148,222,204,168&10
\end{array}
\]
At \(17\) the generalised kernel for \(T_3-1,T_5-1\) still
has rank ten. The desired block has rank \(j+1=6\) and lies in
the generalised kernel of \(T_{19}-5\) as well. Intersecting with
this third kernel removes exactly the four excess dimensions.
At \(47\) the first two probes already give \(j+1=4\). The slopes for roots of valuation
below one give three roots of valuation \(1/3\) and two of
valuation \(1/2\), respectively. These valuations agree with
those of \(c\) by the probe formula of Theorem~\ref{th:finiteparity}.
Each set is one orbit by ramification. The winding determinants
are nonzero modulo \(2^{24}\), so the Mellin argument of
Proposition~\ref{prop:paritycheck} applies to every line.
Run \texttt{check\_selmer\_line.py -{}-semistable} to reproduce the cuts.
\end{proof}

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:semigraph}
\begin{proof}[\textbf{\ref{cor:semigraph}\quad Prescribing the single-prime groups on a graph}]
Require \(i=3\) and pair \(15,55,11\), respectively.
Apply Theorem~\ref{th:finiteparity} for \(15\) and
Theorem~\ref{th:semisha} otherwise. In the
\hyperref[lem:selmermatrix]{matrix lemma} take \(d=P_1,c=P_2\).
There is no auxiliary corner since the cubic class number is one.
Eligibility gives \(v_q=1\) by evaluation of \(13-6y\) at the
quadratic prime. The singleton global line is \(P_3=c+d\)
by Theorem~\ref{th:finiteparity}, so \(M_{qq}=1\).

Take the normal closure \(F\) of the
ray field (\S\xref{I.1}{par:raycounts}), including \(\Q(V)\).
It is unramified outside \(2,431\) at finite places.
The \(n\) earlier classes \(a_p\) restrict to a homomorphism
\(G_F\to V^n\). Inertia at each earlier \(p\) has nonzero image
in just its own coordinate, by the \(t_p\)-term and unramifiedness
of \(F\) there. The image is \(S_3\)-stable, so contains that
whole copy of \(V\) and hence all of \(V^n\). Lifting a reflection
over any allowed Frobenius in \(F\) therefore translates the
\(n\) coinvariant evaluations independently. These evaluations are
conjugacy invariant. Chebotarev gives density \(2^{-n}\) times
\(1/16,1/32,1/32\), respectively, for each required column.
Choose successively. On every subset \(M=I+\Gamma[S]\), and
\(Mx=0\) gives \(\mathbf1^t x=x^tMx=0\), as required.
\end{proof}

\subsection{Depth and primary groups on one orbit}

\Needspace{4\baselineskip}\phantomsection\label{pf:th:singleorbit}
\begin{proof}[\textbf{\ref{th:singleorbit}\quad Depth and primary groups on one orbit}]
Use the slope calculation in P2 (\S\xref{I.1}{sec:depthsix}).
We change the unit order there from \(1,3,5\) to \(5,3,1\).
The exceptional conjugate is still \(x_1\). The index
\(j'=[\eta_1\equiv3\bmod8]\) still distinguishes the two
nonexceptional positions, and \(1+j'=[\eta_1\equiv1\bmod8]\)
at ramified places. The frame calculation only uses these
permutations. The places over \(q\) have exactly the same local
description by the square conditions of Theorem~\xref{I.1}{th:raised431}.

Write \(M\) for adjusted Frobenius in the sheared frame and
\(l_n,b_n\) for its lower and upper coefficients.
The pair \(11\) gives \(j\ge4\) and
\(M=(1+ac^2)\mathbf1+O(c^3)\). At the available precision its determinant gives
\(\Tr M=ac^4+O(c^6)\).
In the original frame the coefficients \(Z_n\) of the slope
on \(G_L\) are characters through degree six whenever defined.
We pair each with the indicated global class. At a split dyadic
place the two entries of the row are the coefficients of the
inertia and adjusted Frobenius readings. Contributions at \(q\)
vanish by the unit test and the trivial Frobenius square as in P2.

\emph{The first two rows.}
For \(I\) constant on each split fibre the
inertia sum vanishes in degrees three and four. On each four-point
fibre the cubic bits are a translate of \(0,1,1,0\) and the
quartic bits are zero. The remaining pairing in degree \(n=3,4\)
is
\[
          (\textstyle\sum V)l_n+D b_n+D_0(l_n+[n=4]a).
\]
Use the ordinary lift through each degree once the preceding
lower entries vanish. Since \(\sum V+D_0=1\) on \(A\), row \(A\)
gives \(l_3=0\), then \(B\) gives \(b_3=0\). In degree four
\[
           l_4=\epsilon a,\qquad
           b_4=(\textstyle\sum V(B)+D_0(B))l_4+D_0(B)a.
\]

\emph{The fifth character on a flat lift.}
Suppose \(a=1\). If \(l_4=1\), then \(j=5\) and
Theorem~\xref{I.1}{th:flatdepth} supplies a flat lift modulo \(c^6\).
If \(l_4=0\), the ordinary lift already reaches that precision.
In either case keep both tame marks.
Lift the parameter and the sheared
frame compatibly modulo \(c^5\). Additivity
of \(Z_5\) on \(G_L\) uses only the first two matrix coefficients,
hence applies to this lift. We check its inertia carefully.

Over \(\Q_2\) write an inertia difference as \(H(g)\).
Its entries are additive on inertia by finite flatness.
Modulo \(c^5\) the matrix is a fixed matrix times the unit
character of \(e'\) on inertia by the local calculation in P2.
Indeed the lower entry and trace of \(M\) have order at least four, so
conjugation fixes inertia through degree four. The entries in
degree five are invariant under the square of Frobenius, since
\(M^2\) is scalar modulo \(c^6\). They therefore extend to unit
characters over the unramified quadratic field \(E_2\).
For this last assertion extend across Frobenius and apply the
unit test (Lemma~\xref{I.1}{lem:flattest}) after further unramified
extension. Valuation parity is unchanged there.

At a split place \(Z_5\) on inertia differs from a degree-five
entry only by a multiple of the same unit character, since its
positive powers all agree as functions on inertia. Thus its square class is a unit.
At a ramified place \(F=\Q_2(\sqrt{e'})\), the lower-degree
inertia terms vanish on \(I_F\). The restriction of \(Z_5\)
there is just a degree-five entry. It kills \(1+2\cO_F\).
Indeed lift such a unit by norm from \(1+2\cO_{FE_2}\),
possible by surjectivity of the residue trace on successive
unit quotients. Its norm to \(E_2\) is in \(1+4\cO_{E_2}\),
since \(\Tr_{F/\Q_2}\cO_F\subset2\Z_2\). This group pairs
trivially with unit classes, as its square roots are unramified.
Apply compatibility with norm twice
\cite[III, Lemma 3.2]{III-MilneCFT}, restricting the character from
\(F\) to \(FE_2\) and then evaluating the character from \(E_2\).
In this quadratic setting the norm rule also follows from the
norm criterion. The pullback of a quadratic symbol by norm kills
norms from the compositum by transitivity. If the quadratic field
does not split upstairs, the pullback is nontrivial since distinct
quadratic fields have distinct norm groups. This identifies the
pulled-back symbol.
This explains the extra unit requirement in \(C\).

Only the two specified Frobenius values now enter the pairing
with \(C\). In the bottom row \((B',D')\) of the local frame
we have \(B'=B'_1c+O(c^2)\), \(D'=1+O(c)\).
The lower entry in the original frame is
\[
       (B')^2 M_{12}+(D')^2 M_{21}+B'D'\Tr M .
\]
The denominator of the slope is \(1+O(c^2)\) and its numerator
has order at least four. The squares have no linear terms.
Thus only \((B'_1)^2 b_3\) and \(B'_1a\) can modify \(l_5\).
Since \(B'_1\) is binary, the fifth reading is
\(l_5+B'_1(b_3+a)\), where \(l_5\) now refers to the flat lift.
Changing one radical sign adds one to \(B'_1\) by the tangent
matrix of P2. The change of frame reduces to the identity and its linear
matrix is \(N_2\) or \(N_3\), both with lower entry one.
The two values sum to \(b_3+a=1\), contradicting
reciprocity. Thus \(a=l_4=b_4=0\).

\emph{Two more ordinary coefficients.}
On each split fibre the sums of both the fifth and sixth inertia
bits are one. Indeed the polynomials \(bd+t(b+d)\) and
\((b+d)(d+u')\) in P2 both have mixed coefficient one.
The two fibres cancel because \(I(A)\) is constant across them.
On the ramified fibres the terms \(b_{n-2}\) in P2 vanish
for both degrees, since \(b_3=b_4=0\).
Write \(a_3=[c^3]M_{11}\). The determinant gives
\(\Tr M=a_3c^6+O(c^7)\) to the precision available.
For \(n=5,6\) in succession the Frobenius readings are
\[
        l_n\quad\text{at split places},\qquad
        b_n+(1+j')(l_n+[n=6]a_3)\quad\text{elsewhere over two}.
\]
Indeed in the frame formula the squares have no linear terms,
the off-diagonals start in degree five and the slope denominator
is \(1+O(c^3)\). Thus row \(A\) first gives \(l_5=0\), making
degree six available, then
\[
                         l_6=\epsilon a_3 .
\]
Thus \(j\ge7\), with equality exactly when \(\epsilon=a_3=1\).

\emph{A scalar on the fixed sextic field.}
Suppose \(e'=7\). On \(G_\Omega\) put \(X=\chi_{x_1}\),
\(Y=\chi_{x_2}\), \(Z=\chi_{x_3}\) and \(A_i=[c^i]R_{11}\)
before the shear. As in P2 the first matrix has rows
\((Z,X+Z),(Y+Z,Z)\), and the quadratic off-diagonals are
\(XZ,YZ\) by \(Z_2=d\) and interchange of axes.
With juxtaposition denoting pointwise products, multiplication gives
\[
\begin{aligned}
 \partial A_2&=X\smile Y+X\smile Z+Z\smile Y,\\
 \partial A_3&=Z\smile A_2+A_2\smile Z
              +(X+Z)\smile(YZ)+(XZ)\smile(Y+Z),\\
 \partial(A_3+ZA_2+XZ)&=Z\smile(X+Y).
\end{aligned}
\]
Indeed \(\partial(A_3+ZA_2)=Z\smile Y+X\smile Z\)
by expanding at \(gh\) and squaring bits. The cubic slope has coboundary \(X\smile(Y+Z)\)
by the slope law in Section~\xref{I.1}{ch:5}. Conjugate it by a lift interchanging
indices one and three to get a cochain \(Z_3'\) with the last
displayed coboundary. Thus \(\xi=A_3+ZA_2+XZ+Z_3'\) is a character.

Here \(X,Y,Z\) are read off the linear matrix, so \(\xi\)
factors through the representation modulo \(c^4\), including
its conjugated slope term. Its class has even valuations away from \(q\).
Indeed at \(431\) inertia is squared on \(\Omega\), killing
the transvection, and the other odd primes away from \(q\) are
unramified. At every dyadic place the representation through
degree three kills inertia over \(\Q_2(\sqrt{7})\) by P2.
So do the conjugate representation and \(\xi\), which therefore
has a unit class. On a Frobenius corresponding to \(2\) no
adjustment is needed since \((7,2)_2=1\). Its matrix through
degree three is \((1+a_3c^3)\mathbf1\) at all six places.
Indeed the first two coefficients vanish and the cubic one is
scalar, so undoing the shear and conjugating preserve it. Thus \(Z_3'=0\) there and \(\xi\) reads \(a_3\).

Norm the square class down to \(\Q(\sqrt{-431})\). At either
dyadic place its reading is \(3a_3=a_3\). The quadratic field has
class number \(21\), units \(\{\pm1\}\) and a single principal
prime over the inert \(q\). Thus the norm class is generated by
\(-1,q\). Both pair trivially with \(2\), since
\(\pm q=\operatorname{Nm}x\equiv7\bmod8\). Hence \(a_3=0\).

\emph{Certificates.}
For \(y^3-y-8=0,\ \eta=6y-13\), use respectively
\(21y^2-57y+25,\ -9y^2+13y+17,\ 3y^2-7y-31\) for \(x\).
The checker \texttt{check\_raised\_reciprocity.py} with
\texttt{-{}-single-orbit} verifies eligibility, residues, embeddings
and support off \(2q\), then solves for the three rows.
For \(C\) use the uniformiser \(1+\sqrt{x_i}\) where \(x_i\)
is exceptional, \(i=2,3\). Even valuation makes the unit test
independent of this choice since unit squares are one modulo two.
The classes need not exhaust the square-class space.

\emph{One sign suffices.}
Before imposing newness at \(q\), the proof of
Theorem D (Volume I, paper~2) gives freeness for both signs,
hence rank \(4(j+2)/4=j+2\) per pattern. Use the definite algebra
of discriminant \(431\), level \(q\). Its cusp space transfers to the
\(431\)-new space including both old translates \cite[Theorem 3.9 and \S4]{III-DV5}.
The ramified uniformiser acts as \(-W_{431}\) \cite[p.~8]{III-MartinC}
and edge reversal as \(W_q\). The good projector including \(T_2\)
selects the block on integral functions invariant under both permutations,
since the conductor forces \(431\)-newness and both old roots and
new signs reduce to one at \(q\). Since \(3\) is inert in the cubic,
reduction gives a direct summand of the generalised kernel of \(T_3+1\)
by the same idempotent. Constants have \(T_3=4\).

In \texttt{check\_raised\_brandt.py} the 37 right ideal classes of the
maximal order on \(1,i,(1+J)/2,i(1+J)/2\), \(i^2=-1,J^2=-431,iJ=-Ji\),
exhaust mass \(430/12\) \cite[Theorem 25.1.1]{III-VQ}. Mark a line modulo
\(q\) up to units. Relative norms \(3,431\) transport lines modulo target
units, norm \(q\) pairs kernel and image lines. Successive kernels
in the orbit basis give
\[
\begin{array}{c|ccccc}
q&991&1801&2131&8447&38921\\ \hline
\text{orbits}&8992&16311&19255&75772&349164\\
\text{block sizes}&2,2,2&4,2&4,3,2&9,2&5,4,2
\end{array}
\]
The bounds \(j\ge4,4,7,8,8\) exhaust the first three columns and
leave at most one dimension in each of the last two. A one-dimensional
complement would require a size-one block. Thus \(j=4,4,7,9,9\).
Apply Theorems~\ref{th:semimulti} and~\ref{th:semisha}.

\emph{The fixed quadratic data.}
The controls \(991,1801\) match \(8447,38921\), respectively,
in the binary ray group of Section~\xref{I.3}{ch:10}. For \(117\) only the
norm sign varies, since inertness fixes the last odd bit given
the sign. Both occur. Let \(V\) be the Galois group over
\(\Omega\) of the stated elementary extension. Align two
Frobenii above the transposition \(\tau\) fixing \(K\).
Complex conjugation lifts \(\tau\) with order two, so each
\(\tau\)-invariant character of \(V\) extends over \(K\).
It factors through that ray group since local squares contain
\(1+8\Z_2\) and odd principal units. Thus matching Frobenii
differ by an element of \((1+\tau)V\), the annihilator of the
invariant characters. Conjugation by \(v\in V\) changes a lift
by \((1+\tau)v\). Hence each matched pair gives a single
conjugacy class at two different depths.
\end{proof}

\subsection{Eight binary classes on one orbit}\label{sec:depth-ten}

\begin{theorem}[Depth ten at 13039043]\label{th:depthten}
Take \(q=30253\) and \(x=61y^2-33y-215\) in \(K=\Q[y]/(y^3-y-8)\).
The depth is \(j=10\) and the full block has length \(48\).
On the positive split sign there is one contributing local orbit,
of totally ramified degree nine, with
\[
             \Sha(A_f/\mathbb Q)[\lambda^\infty]
                    \simeq(\mathbb Z/2)^8 .
\]
This is the entire primary component at the indicated place.
The variety is semistable, absolutely simple and of rank zero by
Theorem~\ref{th:semisha}. Its newform level
is \(431q=13039043\).
\end{theorem}

The checker \texttt{check\_raised\_brandt.py}
verifies primality, inertness in the quadratic field, norm \(-q\),
the two required square tests for \(x\), nonsquareness of \(\eta\)
at the degree-two prime and residues \(113\) in unit order \(315\).
In particular \(i=3\).

\paragraph{The field bound.} The short three-class search above
did not find \(C\) among the tested products. Instead, use the
full elimination through degree six~(\xref{I.1}{group:p2}).
As in Theorem~\ref{th:singleorbit} use unit order \(531\) in the normal closure, so \(x_1\)
is exceptional. The local formula of Section~\xref{I.1}{group:p2} distinguishing the two
nonexceptional indices by \([\eta_1\equiv3\bmod8]\) still applies.
On the reference split fibre \(\eta_2\equiv3\bmod8\), and the
two remaining unit values \(1,5\) are both \(1\bmod4\). Thus
the reference labels for the conjugation identity are unchanged.

The field calculation \texttt{check\_raised\_reciprocity.py}
takes the first 28 local columns of the 36 verified test classes
over \(L\), allowing all origins of the three split fibres.
The cubic pairs \((l_3,b_3)\) allowed by these equations are
\((0,0),(0,1)\). The fourth triples \((l_4,b_4,a)\) are
\((0,0,0),(0,1,0)\), so in particular the quadratic scalar
vanishes. Both \(l_5\) values pass the fifth equations until imposing
\(r_{2,1}+r_{3,0}=l_5+b_3 h\) from Section~\xref{I.1}{group:p2}. This forces \(l_5=0\).
Keeping the surviving origins and allowing both fourth upper bits,
the sixth equations give only \(l_6=0\). At each step the preceding
vanishing ensures existence of the lift being tested. Thus
\emph{\(j\ge8\) by field arithmetic alone}. This uses only necessary
equations and requires no completeness assertion on the degree-24
square classes.

\paragraph{Exact depth.} Use the same
\hyperref[th:singleorbit]{orbit lattice} as above.
The following test identifies the summand even without the field bound.

There are 271875 orbits. Successive kernel dimensions of
\(N=T_3+1\) are \(5,7,8,9,10,\allowbreak 11,12,13,14,15,15\).
Intersect the stable kernel with \(\ker (T_2+1)^{15}\), obtaining
a space \(V\) of dimension 12. On \(V\), \(N\) has blocks \(10,2\)
and \(U=T_2+1\) has rank five and square zero. As before, the
integral Hecke projector cuts out a nonzero direct summand of
dimension \(j+2\) in \(V\). It commutes with both operators.
The backend \texttt{raised\_brandt.cpp}
computes both matrices on the first kernel by checking
\(T_\ell X=XD_\ell\) on every row of a basis matrix \(X\).

The simultaneous commutant on \(V\) has binary dimension 14.
The checker solves the two linear commutation equations and
checks on a basis that
\[
            \operatorname{tr}(D\mid\ker N)=0
            \qquad(DN=ND,\ DU=UD).
\]
Here the kernel is taken in \(V\). Any proper nonzero commuting
projector would split this two-dimensional kernel into two
nonzero parts, since the nilpotent \(N\) has a kernel on each
nonzero summand. Its trace there would be one. Thus \(j+2=12\).
In particular, discarding the three singleton blocks by \(T_2\)
alone would still have left a possible \(10+2\) splitting.

\begin{verbatim}
python3 replay/check_raised_reciprocity.py --through-six
sage -python replay/check_raised_brandt.py 30253
\end{verbatim}

\setcounter{section}{5}
\section{Counting levels by conductor}\label{sup:conductors}\label{group:p6}
Count each level once, irrespective of how many eigenpoints it carries.

\begin{theorem}[Selmer matrices in conductor order]\label{th:conductorlaw}
Use the family of \hyperref[th:selmerline]{Theorem F}, with fixed
base \(N\). Choose \(m\le X\) uniformly among squarefree products of
transvection primes away from \(2N\). Write \(Q=\{q:q\mid m\}\).
Thus the ordering is by newform conductor \(Nm\). For each binary
line \(L\) and \(j\ge0\),
\[
 \Pr(b_Q=j,D_Q=L)\ \longrightarrow\ \pi_j/3,\qquad
 \sum_{j\ge0}\pi_j s^j=\prod_{i\ge2}\frac{1+s2^{-i}}{1+2^{-i}} .
\]
The joint convergence holds in total variation, and
\(\mathbb E\,2^{k b_Q}\to\sum_j 2^{kj}\pi_j\) for each fixed
positive integer \(k\). In particular \(\mathbb E\,2^{b_Q}\to3/2\).
If instead we require exactly \(t\ge1\) added primes with \(t\)
fixed, the limit is the \(t\)-step law of Theorem~\ref{th:selmerlaw}
from the original level.
\end{theorem}

Above \(431\), omit \(m=1\) and fix a root number. At each level
choose any point on that sign as in P5, possibly at random.
Compare lines over \(\overline{\F}_2\). Put
\(H=\dim_k\operatorname{Sel}_\lambda(A_f/\Q)\), let \(r_\lambda\)
be the primary Selmer corank, and set
\(\xi_j(X)=\Pr(b_Q=j,W_A=D_Q)\), \(\xi_{-1}(X)=0\).

\begin{corollary}[Actual ranks and the two lines]\label{cor:actualranks}
In conductor order, for each fixed \(j\ge0\),
\[
         \Pr(H=j)=\pi_j-\xi_j(X)+\xi_{j-1}(X)+o(1).
\]
On the negative root number sign, for every binary line \(L\),
\[
 \Pr(b_Q=0,\ W_A=D_Q=L,\ H=r_\lambda=1)\longrightarrow \pi_0/3 .
\]
In particular the lower limiting probability of agreement
is at least \(\pi_0=0.62913\ldots\), and
\[
  \pi_0\ \le\ \liminf\Pr(H=1)\ \le\ \limsup\Pr(H=1)
                         \ \le\ \pi_0+\pi_1 .
\]
For the ranks of the newforms the negative sign gives more.
At every level with \(b_Q\le1\) all such negative-sign points
have coefficient rank one and a simple central zero. In particular
\[
  \liminf\Pr(\text{both ranks one}\mid w=-1)
      \ \ge\ \pi_0+\pi_1=3\pi_0/2=0.9437\ldots .
\]
On the positive sign, a set of levels of limiting mass \(\pi_0\)
has \(b_Q=0\) and every selected form there has Mordell--Weil
rank zero and \(H=\mathbf1_{\{d_Q<e\}}\).

If \(Q\) contains an eligible prime and \(d_Q=e\) for the
chosen point, then at \emph{every} strict dimension and for
either sign
\[
             W_A=D_Q\quad\Longleftrightarrow\quad
                      (-1)^{b_Q}\ne w(f).
\]
Already with one added transvection prime, on a set of
relative density \(3/16\) the positive sign contains points
of \emph{both} finite Selmer dimensions zero and one.

The same limiting assertions for growing sets hold under successive prime
selection followed by letting the number of primes grow.
For arbitrary choices of points, bounds use iterated lower
and upper limits.
\end{corollary}

\paragraph{Selecting a point by its inertia depth.}
Stay above \(431\), with \(U_q=1\) at every added prime.
Write \(L=D_Q\) and let \(\Phi\) read the coefficient of \([5]\)
at two, just as \(D_Q\) records the image of the \([-1]\) coefficient.
Define an affine translate \(\mathcal A_Q\) of \(S^+(Q)\) by changing
only the conditions at \(q\in Q\). In the unramified and split basis
\(f_q,t_q\) of Section~\ref{ch:17} require the \(f_q\)-coordinate to be
\(\mu_q=(q+1-a_q(E))/2\bmod2\), for \(E=[1,0,0,0,-1]\).
Keep the levels where
\[
  \Phi(S^-(Q))\subseteq L,\quad
  \ker(\Phi|_{S^-(Q)})=0,\quad 0\notin\Phi(\mathcal A_Q).                            \tag{*}
\]
The first two conditions embed \(S^-(Q)\) in the line \(L\),
so \(b_Q\le1\). All three tests use only the cubic field and level.

\begin{theorem}[Finite parity on a family selected by dyadic readings]\label{th:parityfrequency}
In the level count of Theorem~\ref{th:conductorlaw}, the test
\((*)\) has limiting mass \(19\pi_0/32\).
At each retained level choose a point of positive root number
minimising \(d_Q/e\), breaking ties arbitrarily. Counting each
retained level once gives
\[
 \begin{array}{c|c|c|c|c}
 b_Q&\text{depth}&H&(-1)^H\ne w(f)&\text{limiting proportion}\\ \hline
 0&d_Q=e&0&\text{no}&8/19\\
 0&d_Q<e&1&\text{yes}&10/19\\
 1&d_Q<e&2&\text{no}&1/19
 \end{array}
\]
Thus among the selected points with \(d_Q<e\) finite parity fails
with limiting probability \(10/11\).
Without \((*)\), for the same minimising rule,
\[
 \tfrac7{16}-o(1)\ \le\ \Pr(d_Q<e\mid b_Q=0)\
     =\Pr(H=1\mid b_Q=0)\ \le\ \tfrac{15}{32}+o(1).
\]
Here at \(b_Q=0\) the positive sign has dimension \(3,4,\ge5\)
with probabilities tending to \(1/2,1/4,1/4\).
In dimension four \(d_Q/e=1/2,2/3,3/4,1\) with limiting weights
\(4,2,1,1\) out of eight, giving failure rate \(7/8\).
Both laws also hold for successive selection with growing prime count.

On the same positive sign at \(431\cdot37\cdot47\) all primary
groups vanish. More generally one can choose infinitely many
primes so that every nonempty finite subset gives rank zero,
with no contributing orbit for even cardinality and a unique
one of binary dimension at least two for odd cardinality.
\end{theorem}

\subsection*{Proofs}

A fixed small prime divides a positive proportion of the levels.
We keep the initial part of the Selmer matrix and replace only
the last columns by independent symmetric borders. The mixing
estimate of Theorem~\ref{th:selmerlaw} then removes the dependence
on that initial part.

\Needspace{4\baselineskip}\phantomsection\label{pf:th:conductorlaw}
\begin{proof}[\textbf{\ref{th:conductorlaw}\quad Selmer matrices in conductor order}]
Use the \hyperref[lem:selmermatrix]{matrix lemma}. Choose its
auxiliary set \(R\) once and first count only \(m\) prime to \(R\).
Write \(b=b_\varnothing\).
Index the matrix after its fixed corner by the increasing primes
of \(m\). Use one bit per off-diagonal pair, one per diagonal,
and one per vector entry.
We need uniformity for a growing number of bits, but only two
kinds of sums. A selected edge gives a bilinear sum. If no such
edge is available, all variable ramification in the remaining
test at a large prime comes from small primes.

\paragraph{Cancellation at a pair of primes.}
For different transvection primes \(p,q\notin R\) the off-diagonal
entry is \(M_{pq}=\ell_q(a_p)\). In the cubic field \(K\) of
Section~\ref{ch:16}, let \(\mathfrak q\) be the degree-one prime
over \(q\). The norm-one square class representing \(a_p\) gives a
quadratic ideal character \(\chi_p\) with
\[
           (-1)^{M_{pq}}=\chi_p(\mathfrak q).
\]
Indeed the fixed letter reads the Frobenius coinvariant. Outside
a fixed finite set only \(p\) can ramify. At \(p\) the nonzero
inertia value of \(a_p\) is the vector zero on the fixed letter
and one on the moving pair. Thus \(\chi_p\) ramifies at the
degree-two prime over \(p\). Its finite conductor divides
\(C p\cO_K\) for a fixed integer \(C\), by tame ramification and
finiteness of local square classes at the fixed places.

For \(p\asymp P,\ q\asymp H,\ P\le H\), in dyadic intervals
and with coefficients bounded by one, we claim
\[
 \left|\sum_{p,q}\alpha_p\beta_q\chi_p(\mathfrak q)\right|
                      \ll P^{1-1/18}H .                        \tag{DS1}
\]
Use zero for \(p=q\) by excluding all ideals over \(p\) in
\(\chi_p\), and similarly at the fixed primes. We take \(P\)
sufficiently large. The high power argument follows the method
of Friedlander, Iwaniec, Mazur and Rubin \cite[\S7]{III-FIMRspin}.
Their spin estimate assumes a totally real Galois field.
Here multiplicativity in \(\mathfrak q\) suffices.

By H\"older the ninth power is bounded by \(O(P^8)\) times
\[
  \sum_p\left|\sum_{\mathfrak a} B_{\mathfrak a}
                      \chi_p(\mathfrak a)\right| ,
 \qquad
 B_{\mathfrak a}=
  \sum_{\mathfrak q_1\cdots\mathfrak q_9=\mathfrak a}
                       \beta_{q_1}\cdots\beta_{q_9}.
\]
There are \(O(H^9)\) products, with \(|B_{\mathfrak a}|\le9!\).
Split by narrow ideal class. Multiply the ideals in one class
by a fixed integral representative of the inverse class prime
to \(C\), absorbing its character into the phase at \(p\).
Choose a totally positive generator for each resulting ideal,
balanced by totally positive units. Indeed the logarithms of
these units form a lattice in the norm-zero hyperplane of log
coordinates. In a fixed integral basis the generators therefore
give distinct points in a cube of side \(O(H^3)\).

Remove the absolute values by phases \(\gamma_p\) of modulus one
and apply Cauchy in these
generators. Extend the sum of squares to the entire integral
cube, using the finite residue character modulo \(Cp\) which
agrees on positive generators. Denoting it by \(\tilde\chi_p\), we have
\[
 \sum_{\|\theta\|_\infty\ll H^3}
 \left|\sum_p\gamma_p\tilde\chi_p(\theta)\right|^2
               \ll PH^9+P^2\,(P^2H^6)\ll PH^9.
\]
For \(p\ne p'\) the product of the two residue characters has
zero sum over a complete cube of period \(Cpp'\) by ramification
over \(p\) and the Chinese remainder theorem. The boundary has
\(O(P^2H^6)\) lattice points. The diagonal costs \(O(H^9)\) per
prime. Thus the ninth power is \(O(P^{8+1/2}H^9)\), proving (DS1).
An interval restriction on \(q\) depending on \(p\) costs at most
\(O(\log(2H))\). Expand the interval in additive characters modulo
an integer above \(2H\). At frequency \(r\) of least absolute
value the normalised coefficient is \(O(1/(1+|r|))\) by the
geometric sum. This handles both ordering and the product cutoff.

\paragraph{A single prime against the small ones.}
Put \(L_X=\log\log X,\ Y=\exp(L_X^3),\ Z=\exp(L_X^{12})\).
Fix at most \(A L_X\) primes at most \(Y\), for any fixed \(A\).
At a transvection prime \(q>Z\) take a nonempty binary sum of
any of the following bits, each at most once.
\[
  M_{qq},\quad v_q,\quad M_{pq}\quad
        (p\in R\text{ or among the fixed small primes}).
\]
For \(Z\le U\le V'\le X\), summing the corresponding signs on
\(U<q\le V'\) gives
\[
               O_A\big(V'\exp(-c L_X^6)\big) .                \tag{DS2}
\]
To see this, the diagonal formula of the matrix lemma writes
the sum of bits as \(\ell_q(a)+\epsilon\chi_B(q)\), with
\(\chi_B\) additive and \(B=-\operatorname{disc} F\) for the
division cubic \(F\) there. The diagonal contributes
\(\delta_q=\ell_q(\alpha)+\chi_B(q)\) plus a linear combination
of the other bits. If \(\epsilon=0\), then \(a\ne0\) by
independence of the classes \(a_*,a_p\). All characters are
unramified outside the fixed bad places, \(R\) and the small primes.

Let \(F_0=\Q(E[2],\sqrt B)\). The argument of the matrix lemma
shows that the signed mean over the reflection classes is zero.
If \(a\ne0\), adjoining the cocycle to \(F_0\) gives a Galois
field \(F_a/\Q\) with group over \(F_0\) the additive \(E[2]\).
Indeed restriction to \(\Q(E[2])\) is injective on cohomology,
and the nonzero image is the full simple module. It has no
trivial quotient to lose on adjoining \(\sqrt B\).
If \(a=0\), use \(F_a=F_0\) and the independent quadratic bit.
The degrees are bounded and
\(\log|\operatorname{disc} F_a|\ll_A 1+L_X^4\), by tame
ramification at large primes and bounded local discriminants
at the finitely many others.

Here the possible exceptional zero needs attention. When
\(F_a\ne F_0\) its three intermediate quadratic extensions of
\(F_0\) are conjugate under \(S_3\). For any one \(J\),
\[
                       \zeta_{F_a}\zeta_{F_0}^2=\zeta_J^3
\]
by the biquadratic factorisation over \(F_0\).
A real zero sufficiently close to one would have multiplicity
divisible by three, since \(F_0\) is fixed. Thorner and Zaman
\cite[Theorems 1.1 and 3.1]{III-TZuniform} allow only a simple
exceptional zero. Thus their exceptional term, if present,
is bounded away from the pole in its exponent. Their range
\(x\ge (|\operatorname{disc} F_a|\,n^n)^{C_0}\) with
\(n=[F_a:\Q]\) holds for \(x\ge Z\). Both
\(\log x/\log(|\operatorname{disc}F_a|\,n^n)\) and
\(\sqrt{\log x/n}\) are then \(\gg_A L_X^6\).
Summing their class estimates at the endpoints gives (DS2).

\paragraph{Replacing the last columns.}
Fix the counts of primes in \([2,Y],(Y,Z],(Z,X]\), with
total \(t\le A L_X\). Keep the matrix and vector through \(Z\).
In a comparison model resample all bits involving a prime above
\(Z\) independently and uniformly, retaining symmetry.
For the two laws of the counts and the entire matrix data the
total variation error on these strata tends to zero faster than
any negative power of \(\log X\).

Indeed expand in binary characters of all the bits. Characters
using only the retained data agree exactly. Every other
character has model sum zero. If any selected off-diagonal edge
has both endpoints above \(Y\), fix the primes other than those
two, with product \(d'\). All other factors of the character
now separate into weights in the two variables. The sorted
positions and the cutoff \(m\le X\) impose intervals as in (DS1).
On each contributing dyadic box \(PH\le X/d'\), giving a bound
\(\ll (X/d')Y^{-1/18}\log(2X)\). There are \(O(\log^2 X)\)
boxes. If there is no such edge, choose a selected index
above \(Z\). Fix the other primes, again of product \(d'\).
Its variable sign satisfies (DS2) with \(V'\le X/d'\).
In either case the sorted remaining primes are unique for
each \(d'\), so summing costs only \(\sum_{d'\le X}1/d'\).
There are \(\exp(O_A(L_X^2))\) characters and polynomially
many strata in \(L_X\). Normalise by the entire sample size,
keeping the mass of each stratum in its Fourier coefficients.
The sum of absolute probability differences is bounded by the
sum of the absolute coefficient errors. Both savings absorb these costs.

\paragraph{Size and mixing.}
For clarity, the normalising count is asymptotic to
\(C_R X/\sqrt{\log X}\), \(C_R>0\), by
Bella\"iche and Soundararajan \cite[Theorem 6]{III-BScoeff} with
the trivial target on the Frobenian set of density \(1/2\).
Write \(s=\#\{q\mid m:q\le Z\}\), \(h=t-s\). For fixed
\(u,v>0\) we have
\[
             \mathbb E\,u^s v^h
          \ll_{u,v,R}(\log X)^{(v-1)/2}(\log Z)^{(u-v)/2}.     \tag{DS3}
\]
Indeed write \(f(m)=u^s v^h\) on this squarefree support and
zero elsewhere. Summing \(f(m)\log m\) by a prime divisor and
using \(\sum_{q\le y}\log q\ll y\) gives
\(O(X\sum_{d\le X} f(d)/d)\). This handles \(m>\sqrt X\).
For smaller \(m\) bound the sum by
\(\sqrt X\sum_{d\le X}f(d)/d\). Use the Euler product upper
bound and \(\sum_{q\le y}1/q=\frac12\log\log y+O_R(1)\)
on the allowed primes, by fixed-field Chebotarev.

The strict dimension through \(Z\) is at most \(b+s\).
The entire retained matrix need not be uniform.
Given it, the \(h\) independent borders act by Theorem~\ref{th:selmerlaw}
from this state. Indeed every finite sequence of borders occurs
by the positive densities in the matrix lemma, and the transition
depends just on the current strict dimension and line.
The total variation estimate has expectation
\(o(1)\) by (DS3) with \(u=2,v=1/2\).
For the moments, one step from \(j\) sends \(2^{kj}\) to
\[
        2^{-k}2^{kj}+
         (3/4+2^{k-2}-2^{-k})2^{(k-1)j}.
\]
Subtract the stationary moments and induct on \(k\), summing the
geometric progression for \(k>1\). After \(h\) steps the error
is \(O_k(2^{-h}(1+2^{k(b+s)}))\), again negligible by (DS3).
The replacement error absorbs \(2^{k(b+t)}\) on the retained strata.
For larger \(t\) bound the tail by
\(2^{kb-A L_X}\mathbb E\,2^{(k+1)t}\) and take \(A\) large in (DS3).

For fixed \(t\), the normalising count is
\(\asymp_t X L_X^{t-1}/\log X\). For the lower bound choose
\(t-1\) distinct primes below \(X^{1/(2t)}\) and a last prime
between \(X/(2d')\) and \(X/d'\), using Chebotarev and the
harmonic sum for the first primes. For the upper bound restrict
to \(m>\sqrt X\) and remove the largest prime, at least
\(X^{1/(2t)}\). Its count is \(O_t(X/(d'\log X))\).
Requiring one of the others at most \(Z\) replaces one factor
\(L_X\) by \(O(\log\log Z)=o(L_X)\). Thus with probability
tending to one all \(t\) borders are resampled. The same
Fourier bounds apply with this normalisation.

Finally we can choose \(R\) arbitrarily far out.
For unrestricted \(t\), split off the product \(r\) supported
on \(R\). Its limiting weight is proportional to \(1/r\)
by the same counting theorem at \(X/r\). Restoring these primes
raises the strict dimension by at most \(\omega(r)\), since
imposing zero on the newly allowed odd lines costs at most
one dimension each. The total limiting upper bound on the
\(k\)-th moment from \(r>1\) is therefore at most the stationary
moment times \(\prod_{p\in R}(1+2^k/p)-1\), arbitrarily small
since \(|R|=b\). The same argument applies to probabilities.
For fixed \(t\) every fixed prime is already negligible.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{What a level count tells us about a form.}
At \(431\), discard \(m=1\) and use the newforms and coefficient
lattices of P5. Pick a root number, then at each level choose
any such eigenpoint \((f,\lambda)\) of that sign. The choice may
be random and depend on the level. Compare lines after scalar
extension to \(\overline{\F}_2\), and put
\[
  H=\dim_k\operatorname{Sel}_\lambda(A_f/\Q),\qquad
  \xi_j(X)=\Pr(b_Q=j,\ W_A=D_Q),\quad \xi_{-1}(X)=0 .
\]
This sampling gives each level equal weight. Counting each
eigenpoint once would weight the levels differently.

\Needspace{4\baselineskip}\phantomsection\label{pf:cor:actualranks}
\begin{proof}[\textbf{\ref{cor:actualranks}\quad Actual ranks and the two lines}]
Both signs exist by the newform sign count (Corollary~\xref{I.2}{cor:localpairs}).
The formula for \(H\) in Theorem~\ref{th:selmerline} gives the
first identity by partitioning according to \(b_Q\). By the
corank parity calculation in Section~\ref{ch:19},
\[
 H=r_\lambda+\dim_k X_\lambda[\pi],\qquad
                        (-1)^{r_\lambda}=w(f).
\]
Here \(r_\lambda\) is the corank of the infinite Selmer group
and \(X_\lambda\) its quotient by the divisible part.
For \(b_Q=0\) the upper bound is one, forcing equality on
the negative sign and \(X_\lambda=0\). Apply
Theorem~\ref{th:conductorlaw}. More generally if \(b_Q\le1\),
then \(H\le2\). The only possible odd corank is one.
Finiteness \cite[Theorem 1.1]{III-OAIsha} and the projected Kummer
sequence identify this with coefficient rank. When \(b_Q=1\)
the primary group is therefore trivial for unequal lines and
nonzero cyclic over \(\cO\) for equal lines, by the dimension
of its \(\pi\)-torsion. The bound follows from \(\pi_1=\pi_0/2\).

\emph{The analytic rank at negative sign.}
Here the dyadic completion need not have degree one. Fix the
point and put \(M=431\prod_{q\in Q}q\). We need only coefficient
rank one and sign \(-1\). Choose a squarefree fundamental
discriminant \(D\) with \(\chi_D(\ell)=1\) at every \(\ell\mid 2M\)
and \(L(f\otimes\chi_D,1)\ne0\) by \cite[Corollary 3]{III-OSnonvan}.
The sign of this twist is \(-\operatorname{sgn}D\), so necessarily
\(D<0\), and we can take \(D<-4\). Its coefficient rank is zero
by \cite[Corollary 14.3]{III-KatoSha}, using conjugacy of nonvanishing
as in Section~\ref{ch:18}.

Now choose the ordinary prime in the proof of
Theorem~\ref{th:individualrank} \emph{after} fixing \(D\).
An order-three element of the binary image fixes its intersection
field with \(K=\Q(\sqrt D)\), so we can impose splitting in \(K\).
The trace is still one in the residue field at two. The argument
with the Weil bound and Steinberg inertia therefore gives a split
ordinary place with absolutely irreducible reduction for this \(f\).
By \cite[Theorem 1.1]{III-OAIsha} over \(K\) the compact Selmer rank
there is \(1+0=1\). As all primes of \(M\) split, the same application
of \cite[Corollary 8.1.3]{III-SweetOrd} gives a simple zero for \(f\)
at every embedding. The companion may vary with the point.
No uniform twist estimate is needed for this implication.

On the positive sign apply
Theorem~\ref{th:semimulti}. Indeed by the
ray count (\S\xref{I.1}{par:raycounts}) the transvection primes
remaining after excluding eligible ones have density \(1/4\)
among all primes and form a Frobenian set. By
\cite[Theorem 6]{III-BScoeff} their squarefree products have
relative proportion \(O((\log X)^{-1/4})\). Under successive
selection the probability of avoiding eligibility is \(2^{-t}\)
after \(t\) steps. Use Theorem~\ref{th:selmerlaw} in that order.

For the rule at \(d_Q=e\) we need the diagonal of the pairing for
all scalar multiples, since \(X_\lambda\) can have several generators.
The oldness argument of
Theorem~\ref{th:semimulti} uses eligibility and the split
added signs alone to give binary matrices modulo \(\pi^{d_Q}\).
Thus for \(d_Q=e\) the binary invariant \(v^2+vw+w^2\) gives
an invariant quadratic refinement modulo two for every unit
rescaling of the determinant pairing after applying the reduced
integral dual generator. Work first on the full Selmer group
and then quotient by its divisible subgroup.
As in Theorem~\ref{th:finiteparity},
Morgan and Smith \cite[Proposition 4.11 and Theorem 1.7]{III-MSct}
give a perfect balanced pairing \(B\) on \(X_\lambda\) with
\(B(x,ax)=0\) for every \(a\in\cO\). Indeed the refinement
class is zero already on the full Selmer group for units,
and every nonunit is a difference of units.

Consequently the elementary divisors of \(X_\lambda\) occur
in pairs. Choose \(x\) of maximal order as an \(\cO\)-element,
say with annihilator \((\pi^l)\). Choose \(y\) pairing
nontrivially with \(\pi^{l-1}x\). The two cyclic submodules
are individually isotropic and pair perfectly with each other:
neither radical can contain the socle, by balance. They split
off together by perfection. Induct on the orthogonal complement.
Thus \(\dim_k X_\lambda[\pi]\) is even and the rule follows.

\emph{Two choices on the same sign.}
Take one eligible prime with equal retained residues and use
\(i,\nu,j\) of Theorem~\ref{th:semisha}. Here \(j\ge3\)
by Theorem~\xref{I.1}{th:raised431}. Among the \(j+1\) geometric
points on the positive sign the counts are
\[
 \begin{array}{c|cc}
     & H=0 & H=1\\ \hline
   i=3 & 2 & j-1\\
   i=2,\ \nu=1 & 1 & j
 \end{array}
\]
Indeed the proof of Theorem~\ref{th:semisha} counts the roots
of its inertia polynomial with valuation at least one, respectively
two roots and one root. Those points have \(d_Q=e\) and
the others have \(d_Q<e\). All have \(b_Q=0\) by eligibility
and Theorem~\ref{th:finiteparity}. Given a transvection prime,
eligibility costs a factor \(1/2\), equal retained residues another
\(1/2\), and the displayed rows together have conditional probability
\(1/2+1/4\) by the independent ray bits. This gives \(3/16\).
Two rules making opposite choices here and agreeing elsewhere
therefore differ by \(3/16+o(1)\) in their rank-one frequencies.
\end{proof}

Independence would give agreement at most \(1/3+o(1)\), since
\(D_Q\) becomes uniform and \(W_A\) need not even be binary.
For the negative sign the joint law therefore stays at total
variation distance at least \(\pi_0-1/3-o(1)\) from the product
of its marginals. Even a fair choice of sign gives agreement
at least \(1/2\) conditional on \(b_Q=0\), where \(D_Q\) is
again asymptotically uniform. For the negative sign this failure of independence holds
even with any \emph{fixed} number \(t\ge1\) of added primes.
Indeed \(b_\varnothing=0\) at \(431\). The monotone coupling
of Theorem~\ref{th:selmerlaw} gives mass at least \(\pi_0\)
at zero at every step. For \(t\ge2\) no hold has probability
at most \(2^{-t}\), so the largest line mass is at most
\(1/3+(2/3)2^{-t}\le1/2\). At \(t=1\) a hold has probability
\(3/4\), giving the same upper bound. These comparisons
use the fixed-\(t\) limit in Theorem~\ref{th:conductorlaw}.

For unrestricted \(t\) in conductor order, the first
missing negative-sign frequency satisfies
\[
               \Pr(H=1)=\pi_0+\pi_1-\xi_1(X)+o(1).
\]
Up to a set of density zero, a contribution to \(\xi_1\) requires
\(d_Q<e\). Determining its size requires information on the
chosen points. This ambiguity at \(b_Q=1\) concerns the finite
primary group. The coefficient rank there is already determined.

\paragraph{How much of the rank distribution remains to be determined?}
For a fixed root number \(w\), round \(b_Q\) up to the nearest
integer of parity \(w\), meaning the unique \(J\in\{b_Q,b_Q+1\}\)
with \((-1)^J=w\). Its limiting distribution is
\[
    \nu_w(j)=\mathbf1_{\{(-1)^j=w\}}(\pi_j+\pi_{j-1}),
                     \qquad \pi_{-1}=0 .
\]
Then, writing \(\mathcal L\) for law and \(d_{\rm TV}\) for total
variation distance,
\[
 d_{\rm TV}(\mathcal L(H),\nu_w)
   =\Pr\big((-1)^H\ne w\big)+o(1)
   \le \Pr(d_Q<e)+o(1).
\]
Indeed the coupling with \(J\) gives the upper bound by the
probability of a parity error. Testing the set of integers of
the wrong parity gives the reverse inequality. Theorem~\ref{th:conductorlaw}
allows replacement of the law of \(J\) by \(\nu_w\), and
Corollary~\ref{cor:actualranks} bounds the error outside a
negligible set. In particular a selection with \(d_Q=e\)
on a density-one set would have the displayed distribution.
No such selection is assumed or constructed here.

\subsection{A parity frequency from two dyadic readings}\label{sec:frequency}

The difference between the two systems of local conditions in
Theorem~\ref{th:parityfrequency}
is the first digit of the trace change from the original elliptic
curve to a split Steinberg point. An inertia entry of valuation
below \(e\) gives the homogeneous system. Dividing by \(2\) at
full depth gives its translate. At strict dimension zero a determinant compares
the number of positive points with the sum of their normalised
depths. Keeping the scalar part of Frobenius will decide this
comparison for all but \(1/32\) of those levels in the limit.

\Needspace{5\baselineskip}\phantomsection\label{pf:th:parityfrequency}
\begin{proof}[\textbf{\ref{th:parityfrequency}\quad Finite parity on a family selected by dyadic readings}]
\leavevmode\par\nobreak
\emph{The two systems.}
Write \(t=|Q|,\ b=b_Q\) and take \(P_1,P_2\) as basis, with the
dyadic ordering of Theorem~\ref{th:finiteparity}.
In the \hyperref[lem:selmermatrix]{matrix lemma} use \(d=P_1,c=P_2\)
and \(R=\varnothing\). Write \(M,v\) for the matrix and extra
column, and \(\delta=\operatorname{diag}M\).
Then \(S^+(Q)\) and \(\mathcal A_Q\) are respectively
\[
  Mx+yv=0,\qquad Mx+yv=\delta,
  \qquad \ell(x,y)=yP_1+(v^tx)P_2
\]
where \(\ell\) reads \([-1]\). We verify the diagonal
and the Frobenius reading together.

At each transvection prime choose \(x_q\) generating the simple
prime of the cubic field, square at the ramified factor of \(431\)
and \(1\bmod4\) at the first dyadic place. The normalisation in
Theorem~\xref{I.1}{th:raised431} works before imposing eligibility.
Write its \(-1\) bits as \(0,\epsilon_{2q},\epsilon_{3q}\).
The unit \(\eta=6y_K-13\), with \(y_K^3-y_K-8=0\), gives the old
norm-one class \(a_*=-\eta\). The proof there gives
\(v_q=\epsilon_{2q}+\epsilon_{3q}\) and the nonsquare bit
\(\epsilon_{2q}\epsilon_{3q}\) of \(x_q\) at the quadratic factor.
Thus the normalised class in the matrix lemma is
\[
 a_q=x_q\operatorname{Nm}(x_q)\,a_*^{\epsilon_{3q}} .
\]
It has dyadic coefficient \(v_qP_2\). At the quadratic prime
strip the uniformiser from the norm factor, whose remaining
rational unit is square there. The diagonal is consequently
\(\epsilon_{2q}\epsilon_{3q}+v_q\epsilon_{3q}=\epsilon_{3q}\).
This equals \(\mu_q\) by the derivative test (\S\xref{I.2}{par:both431}):
its reciprocity proof needs only the normalisation, even if neither
or both of the last two bits are set.
In these coordinates
\[
 \Phi(x,y)=yP_2+\sum_q x(q)\Phi(a_q),\qquad
 \Phi(a_q)=\epsilon_{3q}P_2+\sum_i\gamma_i(x_q)P_i .
\]
Indeed multiplying by the norm adds the same bit at each place
and \(\sum P_i=0\). Here \(x(q)\) denotes the coordinate of the
vector \(x\), distinct from the chosen generator \(x_q\).

Since \(z^tMz=\delta^tz\) on binary vectors,
\(\delta\in\operatorname{im}M\). Fix \(Mx_0=\delta\).
Then \(\delta^tx_0=\operatorname{rank}M\bmod2\): split the
symmetric form into norm-one lines and an alternating remainder
by successive orthogonal complements. Each line contributes one
and the remainder has even rank and contributes zero.
In particular \(\mathcal A_Q=(x_0,0)+S^+(Q)\).
Also \(\ker\ell\) on \(S^+(Q)\) is \(S^-(Q)\), and its image is \(L\).

\emph{First derivatives of the traces.}
Take the integral order \(C\) generated by the good traces on \(E\)
and all positive split new points together. The
four-matrix lemma (Lemma~\xref{I.1}{lem:fourmat}) gives matrices over \(C\).
At a point the lattice is the Tate lattice up to homothety by
absolute residual irreducibility. Let \(u=U_{431}+1\) and let
\(c_q\) be the inertia entry divided by a unit entry of \(F_q-I\)
as in Theorem~\ref{th:finiteparity}. These elements lie in \(C\)
by the tame mark (Lemma~\xref{I.1}{lem:tamemark}) and the
unit pivot (\S\xref{I.2}{par:unitpivot}). In characteristic zero
\(c_q=0\) on \(E\) and the inertia ideal on each new point is
generated by \(c_q\). We put \(x=(c_q)_q\) in the formulas below.

We spell out the choice of the last trace coordinate.
As in Section~\xref{I.1}{sec:selmer}, tangents of \(C/2\) inject into
the square classes with possible odd valuations also above \(Q\),
modulo the discriminant. The dyadic unit condition follows from
the finite flat test (Lemma~\xref{I.1}{lem:flattest}) on the joint lattice
as in Theorem~\ref{th:finiteparity}. At \(q\) the unit pivot gives
\(\rho(\tau_q)-I=c_q(F_q-I)\bmod 2C\).
Thus its tangent is a multiple of the fixed nilpotent, with
zero moving entries. Only the simple prime can have odd valuation.
The class number is one, and the possible classes therefore have
coordinates on \(-1,\eta,(x_q)_q\). The first coordinate is read
by \(u\), the last ones by the \(c_q\). Choose a linear combination
of shifted traces \(s\) reading the \(\eta\)-coordinate on this
subspace, and put \(y=s+\delta^tx\). All shifts are from \(E\).
Consequently \(2,u,x,y\) generate the maximal ideal \(\mathfrak n\)
of \(C\), even if some of their classes are dependent.

Write \(H_2=\rho(\tau)-I,\ B_2=\rho(\sigma)-I\) for the dyadic
arguments corresponding to \(-1,2\). Denote by \(n_i\) the
nilpotent with kernel \(P_i\) sending the other nonzero binary
vectors to \(P_i\). Modulo \(\mathfrak n^2\) we have
\[
\begin{split}
 (\Tr F_q-a_q(E))_q&=Mx+yv,\\
 H_2&=2\operatorname{diag}(1,0)+(u+\delta^tx)I+y n_1+(v^tx)n_2,\\
 B_2&\equiv \mathcal N(\Phi(x,y))\pmod{\text{scalar matrices}},
 \qquad\mathcal N(aP_1+b'P_2)=a n_1+b'n_2 .
\end{split}                                                     \tag{D}
\]
Indeed each trace row reads the quadratic prime, so switching
from \(s\) to \(y\) adds the unit exactly as in \(a_q\).
The inertia contribution of \(x_q\) is
\(\epsilon_{2q}n_2+\epsilon_{3q}n_3\) and \(n_3=I+n_1+n_2\).
The Frobenius row uses the \(5\)-bits, with \(-1\) contributing
zero. These derivatives are independent of infinitesimal basis
changes because both residual matrices are identity. Evaluation
at \(E\) supplies the constant terms: \(H_2(E)/2\) is the
projector computed in Theorem~\ref{th:finiteparity}, and
\(B_2(E)/2\) is scalar modulo two by the derivative calculation
in the proof of Theorem~\ref{th:semisha}.

\emph{Which line can occur?}
At a new point \(u=2h\) with
\(h\equiv t+1\bmod2\) on the positive sign, since
\(w(f)=(-1)^{t+1}W_{431}\). The left hand trace row in (D)
equals \((q+1-a_q(E))_q\). Thus the minimum valuation of
\(\mathfrak n\) at the point is \(d_Q\). Indeed if \(y\)
had smaller valuation, dividing \(H_2,B_2\) by that power would
give nonzero multiples of \(n_1,n_2\) modulo scalars. The first is nilpotent since
the inertia difference has determinant zero and trace \(-2\).
It would force \(W_A=\langle P_1\rangle\) while the second must preserve \(W_A\),
an impossibility.

When \(d_Q<e\), divide by \(\pi^{d_Q}\) and reduce. The leading
pair \(\alpha\) of \(x,y\) is nonzero in \(S^+(Q)\otimes k\).
The leading inertia matrix has square zero. Its image, if nonzero,
is \(W_A\), and the leading Frobenius difference preserves \(W_A\).
If \(\ell(\alpha)\ne0\), the inertia matrix modulo scalars
is a nonzero multiple of \(n_L\), the binary nilpotent for \(L\).
Its square forces the scalar correction to vanish.
If \(\ell(\alpha)=0\) and \(\Phi\) embeds \(S^-\) in \(L\),
then \(\Phi(\alpha)\ne0\) belongs to
\(L\otimes k\), so the Frobenius matrix modulo scalars is a
nonzero multiple of \(n_L\). Its only invariant line is \(L\).
In both cases \(W_A=L\otimes k\).

When \(d_Q=e\), divide by \(2\) and reduce. The divided pair belongs
to the affine space \((x_0,0)+S^+(Q)\otimes k\). The divided
inertia \(J\) is a rank-one projector, since its trace is one
and its image lies in \(W_A\). On the entire affine space it varies
as \(J_0+z n_L\), where \(z\) is the coordinate of the change in
\(\ell\) along \(L\). Moreover \(J_0\) acts by \(b\bmod2\) on \(L\).
Here are the two matrix checks, writing \(r=\operatorname{rank}M\).
At \((x_0,0)\),
\[
 J_0=\operatorname{diag}(1,0)+(h+r)I+(v^tx_0)n_2.
\]
If \(v\notin\operatorname{im}M\), then \(L=\langle P_2\rangle\),
\(b=t-r-1\), and translations have \(y=\delta^tx=0\).
If \(v=Mw\), put \(a=v^tw=\delta^tw=v^tx_0\).
Now \(L=\langle P_1+aP_2\rangle,\ b=t-r\), and translations
have \(v^tx=\delta^tx=ay\). Their matrix is
\(y(n_1+a n_2+aI)=y n_L\). These formulas also show that all
the indicated \(J\)'s are projectors.

If \((*)\) holds and \(b=1\), we have
\(L=\Phi(S^-)\subseteq\Phi(S^+)\). Since the affine image omits
zero in the binary plane, \(\Phi(S^+)=L\) and
\(\Phi(x_0,0)\notin L\). Full depth would give a projector with image \(L\).
But the divided Frobenius cannot preserve it. Indeed
\(\mathcal N(w')\) preserves the binary line \(L\) precisely
when \(w'\in L\otimes k\), and \(\Phi\) modulo \(L\) is constant
nonzero on the affine space. Thus every positive point has
\(d_Q<e\). At \(b=0\) the projector has kernel \(L\), hence its image
differs from \(L\). Thus at strict dimension zero on this sign,
\(H=1\) precisely at depth below \(e\): in the homogeneous case
the nonzero leading pair cannot be strict.
This argument includes \(v=0\).

\emph{The determinant counts all points at strict dimension zero.}
Suppose \(b=0\). Write \(s_1\) for the nonzero vector of
\(S^+(Q)\), \(g=\Phi(s_1)\) and \(g_0=\Phi(x_0,0)\).
Let \(n\) be the dimension on the positive sign, with the added
signs fixed as above. It is at least three by the
sign count (Corollary~\xref{I.2}{cor:localpairs}). We first give a determinant
whose order modulo two is exactly \(n\). This will distinguish
two levels even when their first projective readings both vanish.

The trace row in (D) has rank \(t\) in the \(t+1\) variables.
Write the matrix entries as integral series in \(u,x,y\) by
completeness. Substitute the sign \(u=2h\), \(h\in\{0,1\}\),
and the required new traces. Take as free parameter \(Z\) an
integral linear form taking value one modulo two at \(s_1\),
translated by twice its value at \((x_0,0)\). The augmented
linear system is invertible modulo two. Solving successively
in \((2,Z)\) expresses all variables as integral series in \(Z\).
At \(Z=2Y\) the divided pair reduces to \((x_0,0)+Ys_1\);
since \(2,Z\) generate the maximal ideal on this sign,
\(\min(1,v_2(Z))=d_Q/e\) by the valuation calculation above.
Distinct geometric points have distinct \(Z\) by multiplicity
one. Thus the image \(C_+\) of the good trace order on this
sign is \(\Z_2[Z]/(P)\) for the monic product over those
\(n\) values. In particular \(C_+/2=\F_2[Z]/Z^n\).

Use a basis lifting \(l,p\), with \(l\) generating \(L\).
Put \(J=H_2,\ B=B_2\) and form the series
\[
             D(Z)=\det(Jp,BJp).
\]
It vanishes at every point by ordinarity, so \(P\mid D\) by
distinguished division. To see the reverse divisibility we
must reduce the trace order itself. In the full integral sign
order let \(\alpha\) denote the ordinary unit. Then
\[
             BJ=(\alpha^{-1}-1)J,\qquad
             \Tr(JB)=-2(\alpha^{-1}-1).
\]
Here \(\alpha^{-1}\notin C_+\). Indeed the base block has a
quotient \(\F_2[t]/t^2\) killing every good trace shift and
\(U_{431}+1\), with \(T_2=1+t\), by the
base calculation (Theorem~\xref{I.1}{th:raised431}). Every old quadratic
holds there at root one. By Theorem C (Volume I, paper~2)
this quotient survives on fixing the added signs, and also the
positive original sign since its integral cut is torsion-free
by Theorem D (Volume I, paper~2). Membership would imply
\(T_2=\alpha+2/\alpha\in C_+\), a contradiction.

Consequently \(\Tr(JB)\) is nonzero modulo \(2C_+\).
By (D), \(w=J_{12}=Z+O(Z^2)\bmod2\). The two identities give
\(w\Tr(JB)=-2(BJ)_{12}\in2C_+\), although the ordinary unit
lies outside \(C_+\). The annihilator of \(w\) modulo two
is the line spanned by \(Z^{n-1}\), so \(\Tr(JB)\) reduces to
\(Z^{n-1}\). For traceless \(J\) in
characteristic two, expansion gives
\[
           D=w\Tr(JB)+\det(J)B_{12}.
\]
Take the series lift with trace \(-2\). Since \(\det J=0\)
in \(C_+\) and \(B_{12}\) has zero residual value,
\(D\equiv Z^n\bmod(2,Z^{n+1})\). Thus \(D/P\) is a unit.

Write \(m\) for the least total degree in \(2,Z\) of \(D\),
equivalently the minimum coefficient valuation of \(D(2Y)\).
As in Theorem~\ref{th:semisha}, multiplying the linear factors
and using additivity of coefficient minima gives
\[
 m=\sum_{\text{geometric points}}\min(1,v_2(Z))
   =\sum_\lambda f_\lambda d_Q,\qquad
 H_{\rm selected}=\mathbf1_{\{m<n\}} .
\]
Here \(f_\lambda\) denotes residue degree. When an eligible
prime occurs, \(n-m\) is also the total binary dimension of
the primary groups by Theorem~\ref{th:semimulti}.

\emph{Recovering the scalar bit.}
Retain the entire linear coefficient of \(B\) from (D).
On the homogeneous direction \(s_1=(x,y)\) it is
\[
 G=(y+\delta^tx)(n_1+n_3)+
             \sum_q x(q)\sum_i\gamma_i(x_q)n_i .
\]
This follows from the unit residues \(315\) and
\(\sum_i n_i=I\) by the square-class rows of
Section~\xref{I.1}{sec:selmer}. If \(g\notin L\), then
\(\Tr(n_L G)=1\), hence \(n=3\) by \(\Tr(JB)\).
Otherwise \(n\ge4\). Write \(G=\kappa I+\nu n_L\),
\(\sigma_*=\sigma\tau^\nu\). We claim
\[
          n=4\quad\text{if }\kappa=1,\qquad
          n\ge5\quad\text{if }\kappa=0 .
\]

Work over \(C_+/2\). Identify the cubic with the fixed field
of the stabiliser of \(l\). Normalise inertia at the simple
place above \(431\) to \(I+e_{12}\) by the
tame mark (Lemma~\xref{I.1}{lem:tamemark}). This change of basis is
the identity residually. For \(a\in G_K\) denote by \(d_a\)
the first diagonal entry of the linear correction to the left
of the residual matrix. Write \(Z_2(a)\) for the quadratic
coefficient of \(\rho(a)_{21}/\rho(a)_{11}\).
As in the slope identity (\S\xref{I.1}{sec:depthreadings}),
\(\partial Z_2=\chi_{-431}\smile c=\partial d\), where \(c\)
is the linear lower entry. Thus we have a character
\(\theta=Z_2+d\). At \(431\) use the normalisation and the
square of inertia. At each simple place over \(q\) the
character is unramified as well. Indeed \(F_q-I\) reduces to
\(e_{12}\) there and squares to zero in \(C_+/2\), so its
linear correction has zero lower entry. The inertia difference
is a radical multiple of this matrix. At two the
finite flat test (Lemma~\xref{I.1}{lem:flattest}) applies to the trace
lattice as above, so \(\theta\) is a unit class.

The quadratic places over \(Q\) are the only possible odd
valuation bits. Since \(a_q\) has exactly the corresponding
bit, the class number and unit calculation give
\[
            \theta=(-1)^\epsilon a_*^{y'}\prod_q a_q^{x'(q)}
                  \quad\text{in }K^\times/K^{\times2}.
\]
Evaluate at each quadratic place on the square of a Frobenius
lift corresponding to \(q\) by reciprocity. Its matrix is the
identity. Transfer reads the same uniformiser \(q\) upstairs,
so the diagonal is obtained by stripping \(q\), as in (D)
(\(-1\) is square in the residue field). Hence
\(Mx'+y'v=0\). This is the point of retaining all the quadratic
places together. Their ambiguity belongs to \(S^+(Q)\), so
its \([5]\) reading lies in \(L\). Here \(\sigma\) lifts the reciprocity image of \(2\).
The individual \([5]\)
bit at the embedding fixed by \(l\) is therefore zero. Indeed
the three bits sum to zero by the square norm of the \(a\)'s,
and \(-1\) contributes none. Of the even triples, only
the zero triple and the one with zero at \(l\) and ones
elsewhere project into \(L\).

Also \(\theta(\tau)=0\). The linear term of \(J\) is \(e_{12}\),
and the cubic coefficient of \(J^2=0\) kills its quadratic
lower entry since \(n\ge4\). Thus \(\theta(\sigma_*)=0\).
The linear term of \(\rho(\sigma_*)-I\) is \(\kappa I\),
so its quadratic lower entry is \(Z_2(\sigma_*)=\kappa\).
Its product with \(J\) has the same trace as \(JB\) since
\(J^2=0\). The cubic trace coefficient is therefore \(\kappa\),
proving the claim.

\emph{Returning to the depth.}
At \(Z=2Y\), \(Jp/2\) reduces to \(p+(\beta+Y)l\) for a bit
\(\beta\), since the divided projector kills \(L\). Hence
\[
 D(2Y)/8\bmod2 =
 \det\big(p+(\beta+Y)l,\,
         \mathcal N(g_0+Yg)(p+(\beta+Y)l)\big).
\]
For \(g\in L\) the quadratic coefficient is one if
\(g_0\notin L\). Otherwise the polynomial reads the coordinate
of \(g_0+Yg\) on \(L\). Thus \(m=3\) for every nonzero pair
with \(g\in L\), and \(m\ge4\) for the zero pair.
The latter gives full depth if \(\kappa=1\), as then \(n=4\).
When \(\kappa=0\) as well, the next test is
\(D(2Y)/16\bmod2\), of degree at most three since \(n\ge5\).
A nonzero polynomial forces smaller depth. If it vanishes
and \(n=5\), all points have full depth. In general the exact
test is membership of \(D\) in \((2,Z)^n\).

For example, at \(q=17,373\) the normalised generators
\(19y_K^2-y_K-87,-9y_K^2-5y_K+53\) read \(171,535\).
Both have \(M=0,v=1,L=\langle P_2\rangle,x_0=0\) and
\(g=g_0=0\). At \(373\) the three Frobenius bits are all
one, so \(\kappa=1\) and \(m=n=4\). At \(17\) they are
all zero. Proposition~\ref{prop:semicheck} gives \(n=6\)
and \(n-m=2\), so the minimum is strictly smaller.

Thus at \(b=0\) a nonzero pair with \(g\in L\) gives \(H=1\).
At \(b=1\) under \((*)\) the earlier line argument gives
\(H=2\) by Theorem~\ref{th:selmerline}.

\emph{Counting the readings.}
In the successive model, conditional on \(M,v\), the matrices
\(\sum_i\gamma_i(x_q)n_i\) are independent and uniform in
the traceless space. Indeed the
ray count (\S\xref{I.1}{par:raycounts}) before eligibility gives
independent bits \(\epsilon_2,\epsilon_3,\gamma_1,\gamma_2,\gamma_3\)
at a reflection. They give the two bits \(v_q,\delta_q\)
and all three matrix coordinates since the \(n_i\) form a basis.
Earlier edges
remain independent of these ray data by the disjoint inertia
argument of Corollary~\ref{cor:semigraph}.

For conductor order the replacement of the last columns in
Theorem~\ref{th:conductorlaw} holds with these three extra bits
per prime. In the two-prime estimate they enter only the separate
weights. In the one-prime estimate enlarge the fixed field \(F_0\)
by the normal closure of the ray field. A nontrivial ray test alone
has mean zero on reflections by the preceding count. With a
nonempty sum of earlier edges the field of the corresponding
cocycle still has group \(V\) over this enlarged field, by
inertia at any one of the selected earlier primes. Its three
quadratic subfields over the fixed field remain conjugate.
Thus the same zeta factorisation excludes an exceptional zero
approaching one, the discriminant bound is unchanged up to fixed
constants, and \cite[Theorems 1.1 and 3.1]{III-TZuniform} gives
the same estimate. The extra \(8^t\) characters fit the same
Fourier bound.

To see why the retained small primes do not bias this calculation,
let \(s,h'\) be the counts of retained and resampled primes.
Except with conditional probability at most \(4\cdot2^{s-h'}\)
in the replacement model, projection of
\[
              Mx+yv=\lambda\delta,\qquad\lambda\in\F_2
\]
to the \(h'\) fresh coordinates of \(x\) is injective.
For any nonzero \((x,y,\lambda)\) supported on the old coordinates
of \(x\), each fresh row gives an independent fair condition,
using the cross entries, vector bit or diagonal. Take a union bound.
The expected bound tends to zero by (DS3) in the proof of
Theorem~\ref{th:conductorlaw}, with weights \(2,1/2\).
In successive selection take \(s=0\). Thus even after fixing
the matrix, vector and retained data outside this negligible event,
the full readings on a basis of \(S^+\) and at \((x_0,0)\)
are independent uniform matrices since the fresh coefficient
vectors are independent. In particular \(v\ne0\).
Projection gives uniform independent vectors in \(V\), and
each fibre has a fair scalar bit.

At \(b=0\), \((*)\) says \(g_0\notin\langle g\rangle\).
Of the sixteen pairs, three pass with \(g=0\), two with \(g\)
generating \(L\), and four with \(g\notin L\). The first five
give depth below \(e\) by the determinant, the last four give full depth.
At \(b=1\) the strict generator must map to the nonzero vector
of \(L\), a relaxed complement into \(L\), and \((x_0,0)\) outside
\(L\). This has probability \((1/4)(1/2)(1/2)=1/16\).
Since \(\pi_1=\pi_0/2\), the three masses before conditioning
are \(4\pi_0/16,5\pi_0/16,\pi_0/32\), respectively.

Without \((*)\), conditional on \(b=0\), count the two projected
readings and the scalar bit of the first matrix. The last column
counts cases out of \(32\).
\[
\begin{array}{c|c|c|c|c|r}
 \text{condition}&\kappa& n&m&H&\#\\ \hline
 g\notin L & - &3&3&0&16\\
 g\in L,\ (g,g_0)\ne(0,0)&1&4&3&1&7\\
 g\in L,\ (g,g_0)\ne(0,0)&0&\ge5&3&1&7\\
 g=g_0=0&1&4&4&0&1\\
 g=g_0=0&0&\ge5&\ge4&\mathbf1_{\{m<n\}}&1
\end{array}
\]
In the first row \(m=3\) since \(3\le m\le n\).

There is a finer count when \(n=4\). In the second row, let
\(k\) be the degree of \(D(2Y)/8\bmod2\). It counts full-depth
points since the normalised linear factors reduce to linear
polynomials at these points and nonzero constants at the others.
The seven cases give
\[
\begin{array}{c|c|c|c}
  & k &\#& \min d_Q/e\\ \hline
 g_0\notin L &2&4&1/2\\
 g_0\in L,\ g\ne0 &1&2&2/3\\
 g_0\in L,\ g=0 &0&1&3/4
\end{array}
\]
Indeed \(1=n-m=\sum_\lambda f_\lambda(e_\lambda-d_Q)\),
so just one orbit has smaller depth. It has residue degree one,
ramification index \(4-k\) and depth \(3-k\). The eighth case,
in the fourth row of the previous table, has full depth.
This proves the asserted law independently of the tie rule.

Thus the unrestricted probability is
\(7/16+\theta_X/32+o(1)\), where \(\theta_X\) is the
fraction of the last row with \(m<n\) at cutoff \(X\).
The count does not establish convergence of this fraction.
\end{proof}

\paragraph{Combining the single raises.}
Use the graph construction of Corollary~\ref{cor:semigraph}
with normalised residues \(113,117,553,557\) and invertible
\(M=I+\Gamma[Q]\). Thus \(v=\delta=\mathbf1\) and \(b=0\).
Write \(a_q'\) for the common first two Frobenius bits of
\(x_q\), and \(b_q'\) for their difference from the third.
Put \(x_0=M^{-1}\mathbf1\),
\(R=\sum x_0(q)a_q'\), \(S=\sum x_0(q)b_q'\) and
\(h=|Q|\bmod2\). Then \(\mathbf1^t x_0=h\), so
\(s_1=(x_0,1)\). Substituting in (D) and the scalar calculation gives
\[
 L=\langle P_1+hP_2\rangle,\quad
 g_0=hP_2+SP_3,\quad g=g_0+P_2,\quad
 G=(1+h)(n_1+n_3)+RI+Sn_3 .
\]
If \(h=S=0\) then \(g\notin L\), hence \(m=n=3\).
All primary groups in the specified block vanish by
Theorem~\ref{th:semimulti}.

At \(37,47\) the generators \(-7y_K^2+11y_K+9,\ y_K^2+3y_K-11\)
read \(113,557\). The single raises contribute two and one
binary dimensions. To combine them, evaluate
\(a_{37}=-37(-7y_K^2+11y_K+9)(13-6y_K)\) at the simple root
\(y_K=17\bmod47\). The result is \(18=21^2\bmod47\).
There is no edge. Thus \(M=I,\ h=0,\ S=1+1=0\), and at
\(431\cdot37\cdot47=749509\) both contributions disappear.

For the other three pairs \((h,S)\), we have
\(g\in L,\ g_0\notin L\) and \(\kappa=R\).
Thus \(m=3\), with \(n=4\) if \(R=1\) and \(n\ge5\) otherwise.
The reduction of \(D(2Y)/8\) has degree two, giving exactly two
full-depth geometric points. The remaining \(n-2\) points
contribute just one to \(\sum f_\lambda d_Q\). Since each term
is a positive integer there is one orbit, with residue degree
and depth one and ramification index \(n-2\). Its group is
\((\Z/2)^{n-3}\) by Theorem~\ref{th:semimulti}.

By P5.4 choose an edgeless countable graph with pair \(11\) at
every vertex. Pass to an infinite subset with constant third
residue. Now \(R=0\) always. Even subsets have \(h=S=0\).
Odd subsets have \(h=1\), so the unique contributing orbit has
binary dimension \(n-3\ge2\).

\paragraph{Bounds without the field test.}
Keep the positive sign and minimise \(d_Q/e\) at every nonempty
level. Let \(A,B\) be the masses at \(d_Q<e\) failing and
satisfying finite parity respectively. Up to \(o(1)\),
\[
 \frac{7\pi_0}{16}\le A\le 1-\frac{17\pi_0}{32}-\frac{\pi_1}4,
 \qquad \frac{\pi_1}{16}\le B\le 1-\pi_0.
\]
Indeed at \(b=0\) the only contribution is to \(A\). At \(b=1\)
the event that the strict generator maps to the generator of \(L\)
has probability \(1/4\) conditional on this dimension. It rules
out a contribution to \(A\): a nonstrict leading pair gives \(L\)
by inertia and a strict one gives \(L\) by Frobenius, regardless
of the reading on a complement. The lower bound for \(B\) uses
the last row of the theorem. Thus the lower and upper limits of
\(A/(A+B)\) lie between \(7\pi_0/(16-9\pi_0)\) and
\(1-\pi_0/(32-20\pi_0)\). A pooled error rate alone would still
leave its allocation across strict dimensions to be determined.

\paragraph{Two levels with the same global line.}
Use \(Q=\{7,43\}\) and \(Q=\{7,43,47\}\).
In the order \(a_*,a_7,a_{43},a_{47}\) the dyadic readings and
the local rows are
\[
  \ell=(P_1,0,P_2,P_2),\quad
  \Phi=(P_2,P_3,P_3,P_1),\quad
  M=\mathbf1\mathbf1^t,\quad v=(0,1,1)^t
\]
where \(\mathbf1\) is the all-ones vector. Delete \(47\) for the
first example. The classes \(a_q\) are represented by \(q w_q\)
times \(a_*\) at \(7,47\), and by \(q w_q\) at \(43\), with
\[
 w_7=2y_K^2+4y_K+7,\quad w_{43}=y_K^2+y_K+1,\quad
 w_{47}=y_K^2+3y_K-11 .
\]
In both cases \(L=\langle P_2\rangle\) and \(a_7\) is in the
affine system with reading \(P_3\). A relaxed generator is
\(a_7a_{43}\) with zero reading. The second level adds the
strict generator \(a_{43}a_{47}\) with reading \(P_2\).
Thus the rule gives ranks one and two. The script
\texttt{check\_parity\_frequency.py} verifies the field inputs
and the finite linear algebra independently of the eigenpoints.

\setcounter{section}{10}
\section{Quadratic twists of a fixed newform}\label{sup:twistlaw}\label{group:p11}
\begin{theorem}[Ranks at a degree-one place]\label{th:twistlaw}
Let \(f\) be a weight-two newform of odd squarefree
level \(M\), trivial character and coefficient field \(L\).
Assume \(L_\lambda=\Q_2\), ordinarity at \(\lambda\) and residual image
\({\rm GL}_2(\F_2)\). Order all fundamental discriminants \(d\) of
either sign by \(|d|\). Write \(s_d\) for the \(\lambda^\infty\)-Selmer
corank of \(A_f^{(d)}\) and \(r_d\) for its rational rank divided by
\([L:\Q]\). On a set of density one
\(r_d\le s_d=(1-w(f\otimes\chi_d))/2\).
Each corank has density \(1/2\) and the mean of \(s_d\) tends to \(1/2\).
For each finite abelian \(2\)-group \(B\), a positive proportion satisfy
\[
           r_d=s_d=0,\qquad
           \Sha(A_f^{(d)}/\Q)[\lambda^\infty]\simeq B\oplus B .
\]
Use the full integer action as in Section~\ref{ch:16}. The corank formula holds
simultaneously for any fixed finite list. For the two lines of
Theorem~\xref{I.2}{th:pairdegrees} the ordered coranks \((0,0),(0,1),(1,0),(1,1)\)
have respective densities \((1,q,q,1)/(2(q+1))\).
\end{theorem}

\subsection*{Proofs}
\Needspace{4\baselineskip}\phantomsection\label{pf:th:twistlaw}
\begin{proof}[\textbf{\ref{th:twistlaw}\quad Ranks at a degree-one place}]
The distribution input is Smith's theorem for Galois modules
\cite[Case 2.13 and Theorem 2.14]{III-SmithII}. Its elliptic
specialisation would be insufficient. We check the module at one
place of \(L\), identify the parity on each local family, then
count the local families. The joint assertion needs no independence
of Selmer groups.

\emph{Which rank is measured?}
Take an isogenous model \(A\) with the full integer action as in
Section~\ref{ch:16}. Put \(T=T_\lambda A,\ V=T[1/2],\ D=V/T\). Thus \(T\)
has rank two over \(\Z_2\), with cyclotomic determinant. Write
\(S_d=\operatorname{Sel}_{\lambda^\infty}(A^{(d)}/\Q)\) and
\(\Sha_d=\Sha(A^{(d)}/\Q)[\lambda^\infty]\). The rational
Mordell--Weil space is an \(L\)-vector space of dimension \(r_d\).
Projecting the Kummer sequence by the integral idempotent of
\(\cO_L\otimes\Z_2\) gives
\[
 0\longrightarrow(\Q_2/\Z_2)^{r_d}
       \longrightarrow S_d\longrightarrow\Sha_d\longrightarrow0 .
\]
In particular \(s_d=r_d+\operatorname{corank}_{\Z_2}\Sha_d\).
Ranks are isogeny invariant. We specify the lattice for statements
about finite groups.

\emph{Local conditions and alternating structure.}
Use the quadratic twistable module \(D\) with \(\omega=-2\).
At the places over \(2M\infty\) use the projected local Kummer
condition for each local quadratic character. These subgroups are
divisible. At the other places projection preserves the automatic
conditions of \cite[Definition 4.3 and Example 4.4]{III-SmithSha},
including when the twist ramifies. Indeed both the maps from
rational cohomology and restriction to inertia commute with direct
sums. Enlarge the initial set if needed by
\cite[Proposition 3.12]{III-SmithSha}, using the field cut out by
\(D[2]\).

The determinant gives a perfect alternating pairing into
\(\Z_2(1)\) on \(T\), unchanged by quadratic twisting. On the
rational representation the local Kummer subspace is the finite
subspace and is its own annihilator by local duality
\cite[12.1.4(ii) and 12.5.6.2]{III-NekParity}. The determinant
identifies the representation with its Tate dual, taking finite
subspaces to finite subspaces. At infinity rational cohomology
vanishes. Passing to the images in torsion cohomology gives exactly
the dual local conditions in \cite[Definitions 4.10 and 4.12]{III-SmithSha}.
Here Definition 4.12 in the second arXiv version is the alternating
structure referred to in Case 2.13 of \cite{III-SmithII}.
On \(D[2^i]=T/2^iT\) the induced pairing is the determinant modulo
\(2^i\), hence alternating at every step. This argument requires
no principal polarisation of \(A\).

There is also no obstruction from a quadratic refinement. On
\(D[2]\) give zero the value \(+1\) and each nonzero vector the
value \(-1\). Two distinct nonzero vectors have determinant one,
so this refines the pairing and is invariant under the entire
image for every twist. By \cite[Theorem 1.7 and Remark 1.8]{III-MSct}
the pairing on \(S_d/(S_d)_{\rm div}\) is alternating. Thus the
finite quotient is a sum of equal pairs of cyclic groups. Indeed
an element of largest order pairs primitively with an element
of that order, splitting off a perfect plane. In particular
\(\dim_{\F_2} S_d[2]\equiv s_d\bmod2\).

\emph{No exceptional submodule.}
Write \(U=D[2]\). It is simple, so the only submodules used
in the Tamagawa ratios are \(0,U\). Both ratios are one since
multiplication by two identifies \(D/U\) with \(D\).
Thus all twists are favoured and there is no proper nonzero
cofavoured submodule. The only equivariant automorphism of \(U\)
is the identity. Finally a universal class in the sense of
\cite[Definition 2.10]{III-SmithII} restricts trivially to the
procyclic subgroup generated by each element of \(G_\Q\),
since \(\mu_2\subset\Q\). On the kernel of the residual action
its cocycle is a homomorphism, hence zero. But
\(H^1(S_3,U)=0\) by restriction to the normal subgroup of
order three, which has odd order and fixes no vector other than
zero. This verifies the universal-class condition on every local
family. In particular \(U^{G_\Q}=0\), so the finite-level ranks
in Smith's notation are exactly
\[
               n_i(d)=\dim_{\F_2} 2^{i-1}S_d[2^i],\qquad i\ge1.
\]
Indeed \(D^{(d)}\) has no rational invariants, so the preimage
definition identifies the finite-level group with \(S_d[2^i]\).
The eventual value is \(s_d\).

\emph{The distribution in each family.}
Fix the local characters at \(2M\infty\), or at any larger
fixed finite set. In each nonempty family the height of
\cite[Definition 2.2]{III-SmithII} is \(|d|\) divided by a fixed
integer, since the omitted local conductor exponents are fixed.
The parity character in (2.4) there is the sign of the permutation
of the three nonzero vectors of \(U\). Thus we are in the
parity-invariant case. For the common parity \(b\in\{0,1\}\)
use Nekov\'a\v r \cite[(12.1.4.2), 12.2.2 and Theorem 12.2.3(1)]{III-NekParity}:
\[
                 (-1)^{n_1(d)}=(-1)^{s_d}=w(f\otimes\chi_d).
\]
Here the starting newform \(f\) is ordinary at \(2\), all base
fields are \(\Q\), and the twisting character in 12.2.2 is
\(\chi_d\). Ordinarity is imposed on \(f\) even when \(\chi_d\)
ramifies at two.

By \cite[Theorem 2.14]{III-SmithII} the entire sequence converges
in total variation to the alternating-matrix chain. Its initial
law is the limiting nullity of a uniform alternating binary
matrix of size \(2a+b\) as \(a\to\infty\). From \(n\) the
next state is the nullity for size \(n\). Each \(n\equiv b\bmod2\)
has positive initial mass. For example, counting the radical
and a symplectic form on its quotient gives this mass as
\[
  \frac{2^{-n(n-1)/2}\prod_{i\ge1}(1-2^{1-2i})}
       {\prod_{i=1}^{n}(1-2^{-i})}.
\]
Every allowed decrease has positive probability by taking
symplectic planes and a zero block. From any state greater than
one the chance of staying there is strictly less than one.
The chain therefore reaches \(b\) almost surely. Total variation
allows us to take the event on the entire sequence that its
eventual value is \(b\). The moment bound
\cite[Theorem 2.6]{III-SmithII} with exponent one bounds the
mean of \(2^{n_1(d)}\), since all ratios are one. This remains
a bound on each fixed positive-density local family. Thus
\(s_d\le n_1(d)\) is uniformly integrable there.

When \(b=0\), write \(B=\bigoplus_j\Z/2^{a_j}\).
The finite path \(n_i=2\#\{j:a_j\ge i\}\) down to zero has
positive mass. It gives \(S_d\simeq B\oplus B\), so Kummer gives
the claimed rank and primary group. For example the conditional
probability of \(B=(\Z/2)^m\) is
\[
       2^{-m(2m-1)}
       \frac{\prod_{i\ge1}(1-2^{1-2i})}
            {\prod_{i=1}^m(1-2^{-2i})}.
\]
Here the probability of dropping from \(2m\) to zero is
\(\prod_{i=1}^m(1-2^{1-2i})\).

\emph{Counting the signs.}
In unitary normalisation the individual root number is
\[
  w(f\otimes\chi_d)=-\operatorname{sgn}(d)
       \prod_{\ell\mid M,\ \ell\nmid d}W_\ell(f)\chi_d(\ell).
\]
Indeed an unramified twist of Steinberg multiplies its sign by
\(\chi_d(\ell)\). At a finite prime ramified in the twist both
characters of the Weil representation become ramified. The
monodromy correction disappears and the two unramified factors
cancel by the central character. The remaining product is the
square of a normalised quadratic Gauss sum, equal to
\(\chi_{d,\ell}(-1)\). This holds also at two, where the original
representation is unramified. Compare \cite[Theorems 3.2 and 4.2]{III-PacTw}.
Their product over the ramified primes is \(\operatorname{sgn}(d)\).
The archimedean weight-two factor stays \(-1\).

Write \(d=m\) for signed squarefree \(m\equiv1\bmod4\) and
\(d=4m\) otherwise. At each odd \(\ell\mid M\), the probabilities
of \(\chi_d(\ell)=0,+1,-1\) are
\[
                  \frac{1}{\ell+1},\quad
                  \frac{\ell}{2(\ell+1)},\quad
                  \frac{\ell}{2(\ell+1)} .
\]
They are independent across the primes and independent of the
sign of \(d\). Indeed modulo \(\ell^2\) there are \(\ell-1\)
nonzero multiples of \(\ell\) and \(\ell(\ell-1)\) units,
half of either symbol. Combine these counts with any admissible
dyadic residue by the Chinese remainder theorem. Sieving out
squares at primes above a cutoff \(Y\) changes the count up to
\(X\) by \(O(X\sum_{n>Y}n^{-2})\). The two half-lines have
equal density in every fixed residue class. This proves both
the asserted balance and positivity of the local families used
above. There are finitely many of them, so the mean tends to
\(1/2\) as well.

\emph{Two signs on one twist.}
Intersecting finitely many density-one sets costs zero density.
In Theorem~\xref{I.2}{th:pairdegrees} the signs at \(431\) coincide
and the signs at \(q\) differ. Thus the twisted signs disagree
exactly when \(q\nmid d\), an event of probability \(q/(q+1)\).
Within either case the common factor from \(\operatorname{sgn}(d)\)
is fair. This proves the joint law. For the
two global degrees at \(5603\) (Corollary~\xref{I.2}{cor:localsigns}) put
\(q=13\) to obtain the table in Section~\ref{sec:primary}. On the joint positive-sign set
of density \(1/(2(q+1))\), prescribe \(B\oplus B\) on either
one of the two lines. Its conditional probability is the same
positive path mass in every fixed local family there. The other
line has corank zero outside a set of density zero even after
this restriction. Both varieties therefore have rank zero with
this prescription on a set of positive density. We have used
no joint law of their finite groups.

For finitely many distinct such \(q\), conditional on avoiding them all, the
choices of which line has corank zero are independent fair bits. Given the common sign at infinity and the data at \(431\), the
symbols at these \(q\) are independent. In particular any one
choice of a line per prime gives simultaneous rank zero on at
least a fraction \(2^{-t}\) of these twists for \(t\) primes.
The degree bounds of Theorem~\xref{I.2}{th:pairdegrees} allow both
dimensions in each pair to be arbitrarily large. This is a
fixed-list assertion, without uniformity in the levels.
\end{proof}

\paragraph{Removing the divisible subgroup.}
The distribution proof up to this point uses no finiteness
theorem on the negative sign. By \cite[Theorem 1.1]{III-OAIsha}
the Kummer formula now yields \(r_d=s_d\) for every \(d\).
Section~\ref{sec:dyadic-converse} obtains the analytic order
when either rank is at most one.

\paragraph{Two details of the distribution input.}
We record the conventions and the estimate needed in the alternating
case of \cite{III-SmithII}, version 2. The
\href{https://elvia-atlas.org/atlas/cases/math2025-0036.html}{ELVIA
note on Smith II} flags both displays. Here are direct checks.

Use the random-matrix definition in \cite[Definition 4.17]{III-SmithSha}.
For nullity \(j\) in size \(n\), with \(n-j=2a\ge0\), the probability is
\[
  2^{-j(j-1)/2}\prod_{i=1}^{j}\frac{1-2^{-n+j-i}}{1-2^{-i}}
                         \prod_{i=1}^{a}(1-2^{1-2i}).
\]
Indeed choose a \(j\)-plane as radical, then one of
\(|{\rm GL}_{2a}(\F_2)|/|{\rm Sp}_{2a}(\F_2)|\) forms on the quotient,
and divide by \(2^{\binom n2}\). In particular \(P(2\mid2)=1/2\).
The numerator printed in Case 2.13 gives \(7/8\) here.
Its fixed-\(j\) limit is unaffected.

For the use of Proposition 10.5 on p.~61, let \(F(z)=\sum a_i z^i\)
be the difference of the two rank generating functions,
\(B=\sum|a_i|2^{mi}\), and \(|F(\pm2^j)|\le\epsilon\) for \(0\le j<m\).
We need only
\[
                \sup_i |a_i|\ll B\,2^{-m(m+1)}+m\epsilon .
\]
Indeed put \(P(z)=\prod_{j<m}(1-z^2/4^j)\) with \(j\ge0\).
On \(|w|=2^m\) we have \(|P(w)|\gg2^{m(m+1)}\), while
\(|P(z)|\ll1\) on \(|z|=3/2\). At each root \(u\),
\(|uP'(u)|\gg1\), by the positive product \(\prod_{j\ge1}(1-4^{-j})\).
Integrate \(F(w)P(z)/(P(w)(w-z))\) on the outer circle.
The residues other than \(F(z)\) are each \(O(\epsilon)\).
Cauchy's bound on the inner circle proves the estimate.
By Propositions 10.3 and 10.4 the common parity gives the signed
tests and \(B\ll 2^{m(m+1)/2}\). Taking
\(m=\lfloor(\log\log H)^{1/8-\eta}\rfloor\) with the moment error
\(\epsilon=\exp(-(\log\log H)^{1/4-\eta})\) gives the required
saving with \(3\eta\) in place of \(\eta\), for arbitrarily small
\(\eta>0\). No extra factor \(2^{-im}\) is needed.

\clearpage

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading{IV}
\title{Randomness and Extremes\\in Arithmetic Families}
\runningtitle{IV. Randomness and Extremes in Arithmetic Families}
\author{Roy van Rijn}
\date{}
\bookstart{IV}{0}{IV. Randomness and Extremes in Arithmetic Families}
\maketitle
\newcommand{\division}[2]{%
 \par\Needspace{10\baselineskip}\bigskip
 \phantomsection\addcontentsline{toc}{section}{\protect\textsc{Part #1. #2}}%
 \begin{center}\raleway{10.5}\caps[80]{Part #1. #2}\end{center}}
\begin{abstract}
A fixed plane of two-Selmer classes can lift at every vertex of
a large space of twists. For the twist by \(-17447\) of a curve
of conductor \(431\), we determine the largest dimension for
lifting to \(16\)-Selmer in two families ordered by prime product.
The threshold in dimension \(n\) after the first test is
\(d^2+9d+8=6n\). At equality the number of successful
\(d\)-spaces has a Poisson limit. We also count twists of rank
zero with two-primary group \((\Z/8)^2\). The fluctuation
combines a discrete shift and an independent Gaussian.
At each fixed height we give a joint law for the successive
lifting tests on a subspace of logarithmic codimension and
determine the threshold on the full cube.
The proofs use simultaneous Cassels--Tate pairings and higher
reciprocity for directions with overlapping supports.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
Volume III supplies the graph construction and the local conditions. The first six chapters develop the pairing tests used throughout this volume.
A prefix I.\(j\) indicates paper \(j\) of Volume I. Other Roman
prefixes indicate volumes. The P numbers identify supplementary proofs.
\end{readingguide}

\section*{Introduction}\label{intro:random}
\paragraph{Which twists lift together?}
Take the curve \(E=[1,-1,1,-9,-8]\) of conductor \(431\).
Twist by \(-17447\) and mark two Selmer classes on the resulting
curve \(A\). For the primes of Section~\ref{sec:cubes}, the two
classes persist on every subproduct. Their lifts do not.
A first pairing tests lifting to \(4\)-Selmer. When it vanishes a
second tests lifting to \(8\)-Selmer, and so on. The question is
how much freedom these tests have when several twists use the same
primes.

For the opposite pair \(73,239\) on the cycle of Section~\ref{sec:arithmetic-graphs}, \(15193\) and
\(19417\) give the same first bit, zero. For the first prime
the whole plane survives every step. For the second it dies at
the next step (Theorem~\ref{th:primebits}). Two primes can even
agree in the full first-pairing field and differ at the next
step, by Corollary~\ref{th:samefield}.

With \(k\) admissible primes ordered by size and their product
bounded by \(X\), use the second pairing on each two-prime twist
as an edge bit. In the limit each labelled graph has probability
\(2^{-\binom{k}{2}}\) for fixed \(k\). The quadratic law in
Section~\ref{sec:prime-pairings} recovers every subproduct bit
from the edges and singletons. The distribution for an individual
prime remains conditional. For several curves with a common twist,
the vertex test
of Theorem~\ref{th:vertex} controls the later forms. Four shared
planes can have eight or sixteen possible second tuples even
with the same graph and initial forms.

\paragraph{Three ways of choosing directions.}
With \(k\) primes there are \(2^k\) subproducts. We can retain a
subset of the primes, partition them into disjoint blocks, or use
any subspace of the binary vector space of squareclasses. The
last choice lets different directions share prime factors.
A difference of the height \(j\) test lowers its height, provided
all earlier lifts exist on the face under consideration. That
identity survives overlaps. It explains why one cannot assign
independent bits at every vertex.

For example, take four disjoint blocks of four primes. If the
plane passes the first two tests at every vertex, the sixteen
third bits sum to zero. The origin passes every test. Thus at
most fourteen vertices can have rank zero and exact two-primary
group \((\Z/8)^2\). The bound is attained in
Section~\ref{sec:cubes}. Section~\ref{sec:counting} asks instead
how many such vertices are typical in a growing cube.

\paragraph{Where the maximum changes.}
Use the two product-ordered populations of Section~\ref{sec:sixteen},
with \(k\to\infty\), \(k\le C\log\log X\), and let \(n\) be the
typical dimension after the first linear test. A candidate
\(d\)-space for lifting to \(16\)-Selmer must then pass a
quadratic and a cubic test. The expected count changes scale at
\[
  d(n-d)=\sum_{i=1}^2\binom di+\sum_{i=1}^3\binom di,\qquad
  d^2+9d+8=6n.
\]
At equality the count has a Poisson limit of mean
\(\prod_{i\ge1}(1-2^{-i})^{-1}\). At \(n=20\) the critical
dimension is seven. The limit concerns a sequence of such
dimensions, not the distribution of a single twenty-dimensional cube.

\paragraph{Reading the proofs.}
Sections~\ref{sec:arithmetic-graphs}--\ref{sec:overlap} give
the lifting rules and their joint laws. Section~\ref{sec:growing}
keeps the arithmetic of the small primes visible. The individual
half-density in Section~\ref{sec:spin} uses a short character
sum hypothesis. Theorems~\ref{th:spin-range} and~\ref{th:spin-required}
isolate the conductors already covered unconditionally and the
large character sums any persistent bias would require. The linear threshold uses averaging over several
primes and requires no such estimate. Sections~\ref{sec:hidden}
and~\ref{sec:origin} distinguish permuting the labels from changing
the origin. The order of the choices matters. Once the probes
are fixed, any word of \(s\) signs occurs with relative density
\(2^{-s}\) among eligible translating primes
(Theorem~\ref{th:fixed-mark-force}). A search on a finite sample
can therefore produce an apparently exceptional prime.
Sections~\ref{sec:extremes}--\ref{sec:counting} count
the largest spaces and the exact groups on their ambient cube.

The comparison of two translates uses two primes \(a,b\) and a common product
\(m\). The tables for \(am\) and \(bm\) have exactly the same
quadratic part. Yet with at least three moving primes in the
range of Theorem~\ref{th:two-marks-fixed}, the limiting frequency
of two groups of type \((8,8)\) is \(1/16\), the product of the
two individual frequencies. The dependence reappears when we
include the twists by \(m\) and \(abm\). On the square with \(a=19417,\ b=2393\),
suppose all four planes lift to \(8\)-Selmer. Only the sum of
the four next bits can be read from Frobenius classes at the
primes of \(m\). Even this sum needs degree \(3\,145\,728\).
Theorem~\ref{th:fieldcube} gives the general law when the
directions stay fixed and the common multiplier varies.

On a six-cube, even one more observation can change the answer.
Under (T) and the sampling conditions of Section~\ref{sec:twentyninth},
suppose \(28\) specified vertices survive to \(32\)-Selmer. The sum
of their fifth bits is asymptotically fair given the Frobenius data
in any fixed field. Require survival at any one further vertex and
a field of degree \(6\cdot2^{119}\) reads that sum.

\paragraph{What survives at the next height?}
Each pairing is defined only at the zeros of the preceding tests.
Section~\ref{sec:histories} records the entire history with one
polynomial modulo a power of two. Ordinary integer addition keeps
the carries from earlier steps. The law for all entries together
holds after a small restriction of the directions. For the
maximum dimension and the fluctuations of the counts we keep
every direction, including the small primes.

\division{I}{Higher arithmetic information}
\section{Arithmetic graphs and Selmer kernels}\label{sec:arithmetic-graphs}

Take \(E=[1,-1,1,-9,-8]\) of conductor \(431\).
We use its two-torsion representation and the graph of
Theorem~\xref{III}{th:selmergraph}. Each eligible vertex
supplies a cohomology class. On a finite set \(S\) of vertices the
strict conditions give the kernel of the principal adjacency matrix
\(\Gamma[S]\) over \(\F_2\). Write \(\nu\) for its nullity.
Section~\xref{III}{sec:selmerlaw} gives the successive prime selection.

\subsection{One cycle, three planes}\label{intro:cycle}
Each prescribed pattern of edges to \(m\) previous vertices occurs
with relative density \(2^{-m}\) among candidate primes. Choosing
one vertex at a time therefore realises any finite graph. The same
induction on a countable enumeration realises any countable graph.
For the following calculation four vertices suffice.

\begin{center}
\begin{tikzpicture}
\foreach \name/\x/\y/\v in {a/0/1.85/73,b/3.2/1.85/79,c/3.2/0/239,d/0/0/743}{
\node[draw=black,fill=white,thick,circle,minimum size=10mm,inner sep=2pt,font=\bfseries] (\name) at (\x,\y) {\v};}
\draw[thick,black](a)--(b)--(c)--(d)--(a);
\node at (7.9,.94) {\(\displaystyle\Gamma=
  \begin{pmatrix}0&1&0&1\\1&0&1&0\\0&1&0&1\\1&0&1&0\end{pmatrix}\)};
\end{tikzpicture}
\end{center}
For the two opposite pairs the kernels have bases
\((e_1,e_3)\) and \((e_2,e_4)\). For the cycle the equations are
\(x_1=x_3\) and \(x_2=x_4\), giving the basis
\((e_1+e_3,e_2+e_4)\). The three exterior products are independent.
Indeed only the last has a nonzero \(e_1\wedge e_2\) coefficient,
and the first two are distinct coordinate vectors.

\paragraph{Changing the arithmetic family.}
Now take \(E=[1,-1,1,-9,-8]\) in Weierstrass notation. For each
vertex subset take its signed prime product congruent to one modulo
four. The argument in Section~\ref{sec:graphsha} identifies the graph kernel with the marked
\(2\)-Selmer group of the corresponding twist of \(E\). The three
initial twisting parameters in the picture are
\[
             -17447,\qquad 58697,\qquad -1024086559.
\]
Take one further common positive squarefree twist \(m\), supported
away from the bad places on primes acting as three-cycles. Require
\(m\) to be locally square at two, infinity and all original bad
primes of the three curves. These conditions preserve the three
Selmer spaces. Each new prime divides the conductor to the second
power, unlike the squarefree raises of the previous calculation.

\subsection{Graph kernels in the Tate--Shafarevich group}\label{sec:graphsha}

Return to \(E=[1,-1,1,-9,-8]\) at \(431\).
For a finite set \(S\) of vertices of Theorem~\xref{III}{th:selmergraph},
write \(\Delta_S\) for their signed product congruent to one modulo
four, and \(K_S=\ker\Gamma[S]\), with zero coordinates off \(S\).
The vertex classes identify these spaces in a common cohomology group.

\Needspace{15\baselineskip}\phantomsection
\begin{corollary*}[Graph kernels at rank zero]\label{cor:graphsha}
If \(\dim K_S=2t\), a relative proportion
\[
                    \prod_{j=1}^t(1-2^{1-2j})
\]
of admissible primes \(\ell\) for \(E^{(\Delta_S)}\) give rank zero
and an identification by the original vertex classes
\[
       K_S \ \simeq\ \Sha(E^{(\Delta_S\ell)}/\Q)[2^\infty].
\]
The same proportion holds for the admissible products ordered by
conductor. For odd nullity one can realise \(K_S\oplus\F_2\)
by adjoining one isolated vertex, retaining the original classes.

More generally, for any finite graph on these primes, a single
extra prime can realise the conclusion simultaneously on all
its two-vertex subsets. For all induced subgraphs at once one
can embed their kernels in the \(2\)-primary groups of rank-zero
curves using a common extra prime and a separate set of
\(\dim K_S\) isolated vertices for each subset \(S\).
\end{corollary*}

\begin{proof}
\emph{The whole Selmer space.}
We use only the local twist argument. At \(q\in S\) the split
line is isotropic by the singleton test. The ramified twist
line is transverse to the unramified line
\cite[Lemma 2.11]{IV-MRtwists} and isotropic for the same quadratic
form \cite[Lemmas 5.2 and 5.4]{IV-KMRsha}. In the hyperbolic plane
this forces the split line. At \(431\) the odd discriminant
valuation preserves the unramified condition under unramified
twist \cite[Lemma 2.10]{IV-MRtwists}. At two the twist is unramified, so the
finite flat two-torsion is unchanged: the twisting automorphism
\([-1]\) acts trivially on that group scheme. In particular
the connected index stays \(2\), whereas the global line has
index \(1\) by Theorem~\xref{III}{th:selmergraph}. It follows that
\[
 \operatorname{Sel}_2(E^{(\Delta_S)}/\Q)=S^-(S)
   =\left\{\sum_{q\in S}x_q a_q:x\in K_S\right\},
\]
using the singleton classes of the
matrix lemma in Section~\xref{III}{ch:17}. These coordinates
agree for every subset by ramification at each vertex.

For a single space \hyperref[th:jointpair]{Theorem G} makes
the resulting form uniform among all alternating forms.
On a \(2t\)-space the first basis vector pairs nontrivially with
probability \(1-2^{1-2t}\). Given this nonzero row, split off
a hyperbolic plane. The remaining alternating block is uniform,
since after fixing the second row it differs from a free block
by a fixed matrix. Induction gives the product. Conversely
rank zero with elementary \(2\)-primary group forces radical
zero by the Kummer sequences. Adding an isolated vertex adds
one independent coordinate, proving the odd case.

A fixed subspace of an \(s\)-space is the exact lifting space
only in even codimension \(2j\). Its probability is
\(2^{\binom{2j}{2}-\binom{s}{2}}\prod_{i=1}^{j}(1-2^{1-2i})\)
by pulling back perfect forms on the quotient.

\emph{One prime for a list.}
An edge has zero kernel. Each nonedge \(\{i,j\}\) has kernel
spanned by the two coordinate vectors, and their wedges are
independent over the list of nonedges. Thus any pattern of
perfect and zero pairings on these planes occurs, with relative
proportion \(2^{-b'}\) for \(b'\) nonedges. In particular one
can make them all perfect.

For every subset \(S\), add a separate set \(R_S\) of \(\dim K_S\)
vertices, all isolated in the enlarged graph. Such a finite
extension exists by Theorem~\xref{III}{th:selmergraph}. Use the curves
indexed by \(S\cup R_S\) in \hyperref[th:jointpair]{Theorem G}.
In \(K_S\oplus\F_2^{R_S}\) prescribe the final pairing in chosen
bases to have the form
\[
                     \begin{pmatrix} *& I\\ I&0\end{pmatrix}.
\]
Each prescribed entry involves a vertex of \(R_S\). Hence
their wedges are independent across the list and independent
of all wedges on the original vertices. Every such matrix is
nonsingular regardless of the upper left block. One common
prime therefore works for every subset, and its original
kernel is exactly the subgroup unramified at its added vertices.
\end{proof}

At isolated vertices any adjacency matrix can be the pairing.
Its kernel lifts to \(4\)-Selmer. On three vertices the changes
on the three pairs are the restrictions of the change on the triple.

\section{Simultaneous Cassels--Tate pairings}\label{sec:jointpair}
\subsection{Prescribing the surviving classes}\label{intro:flags}
For the cycle in Section~\ref{sec:arithmetic-graphs}, can one
twist give the group \((\Z/8)^2\) on both opposite pairs and
on the full cycle? On each of the three planes the successive
pairings must give the bits \(0,0,1\). The planes share classes,
but their exterior products are independent. In conductor order,
among admissible twists with exactly three additional prime
factors, the limiting proportion is therefore
\(2^{-9}=1/512\).

Theorem G supplies the first three bits. Theorem H gives the
next three at each step, conditional on earlier survival.
The \hyperref[cor:graphfour]{flag count} in the next section
also specifies \emph{which} classes lift when the dimension
drops. We begin with the compatibility needed at the first step.

Morgan \cite[Theorem 5.8]{IV-MorganTwist} varies the Cassels--Tate
pairing while fixing one \(2\)-Selmer space. We use his local
variation formula. The issue for several spaces is that classes
in different spaces need not have zero cup product. We only take
primitives for pairs that occur together. For a different
simultaneous problem see Tong \cite[Theorems 1.1 and 1.2]{IV-TongTwist},
where the curves have a rational point of order two and the
marked spaces vary with the twist.

Let \(E_i/\Q\) be a finite nonempty list of elliptic curves with
a common marked module \(V=E_i[2]\) of image \(S_3\). The markings
preserve the Weil pairing \(e\), written additively. Inside
\(H^1(\Q,V)\) put
\[
 S_i=\operatorname{Sel}_2(E_i/\Q),\qquad U=\sum_i S_i,\qquad
 L=\sum_i\bigwedge\nolimits^2 S_i\ \subseteq\ \bigwedge\nolimits^2 U,
 \qquad h=\dim_{\F_2}L .
\]
An alternating form on \(S_i\) is a functional on
\(\bigwedge^2 S_i\). Write \(B_i\) for the Cassels--Tate pairing
pulled back to \(S_i\), identifying \(\tfrac12\Z/\Z\) with
\(\F_2\). It is alternating since the origin gives a rational
theta divisor.

\paragraph{One lifting rule.}\label{par:liftrule}
For any one of these curves or its twists write
\(D_j=\operatorname{Sel}_{2^j}\), \(D_0=0\) and
\(F_j=2^{j-1}D_j\subset D_1\) for \(j\ge1\).
We identify \(D_j\) with the subgroup killed by \(2^j\) in
each later group. Indeed there is no rational two-torsion, so
the torsion inclusions induce injections on \(H^1\), and a
preimage satisfies the Kummer conditions because its local
classes on the curve are unchanged. Exactness for the torsion
sequence then gives the identification.

Use the higher pairing of Smith
\cite[Definition 4.11, (4.6)]{IV-SmithSha}. On \(F_j\), for lifts
\(x_j,y_j\in D_j\), it is
\[
  \langle x_j,y\rangle_{\rm CT}
     =2^{j-1}\langle x_j,y_j\rangle_{\rm CT}
     \quad\text{on the images in }\Sha .
\]
It is alternating and has radical \(F_{j+1}\). Indeed by
Morgan--Smith \cite[Theorem 1.3 and Example 1.4]{IV-MSct} the
pairing of \(D_{j-1}\) with \(D_1\) has right kernel \(F_j\).
This gives independence of the lift and says that changing it
adds any functional on \(D_1\) vanishing on \(F_j\). Hence if
\(x_j\) pairs trivially with \(F_j\) it can be adjusted to pair
trivially with \(D_1\), precisely the condition to lift to
\(D_{j+1}\) by the same theorem. This includes \(j=1\), with
no adjustment.

Thus \(\dim F_i\) counts the cyclic factors of \(D_j\) of
order at least \(2^i\) for \(1\le i\le j\).
If \(F_j=0\), rational points modulo two vanish since they lift,
and \(\Sha\) contains no class of order \(2^j\) since such a
class would give a nonzero element of \(F_j\). The rank is zero
and \(D_j=\Sha[2^\infty]\) by Kummer.

\paragraph{The twist family.}
Take \(\Sigma\) to consist of \(2,\infty\) and the bad primes
of all the curves. Let \(\mathcal U\) be the primes outside
\(\Sigma\) acting as three-cycles on \(V\). Call a positive
squarefree \(m\) admissible if all its primes belong to
\(\mathcal U\) and \(m\) is locally square throughout \(\Sigma\).
The latter condition is on the product.

Smith studies higher Selmer distributions on suitable grids
\cite[Theorem 4.18]{IV-SmithSha}, and Morgan prescribes an admissible
pairing on one fixed space \cite[Theorem 5.8]{IV-MorganTwist}. Here
one twist must work on several marked spaces at once. The sum
\(L\) records exactly the compatibility required on their exterior
squares.

\Needspace{16\baselineskip}\phantomsection
\renewcommand{\mainletter}{G}
\begin{theorem*}[Simultaneous Cassels--Tate pairings]\label{th:jointpair}
For admissible \(m\), the curves \(E_i^{(m)}\) still have
\(2\)-Selmer spaces \(S_i\) with their original markings.
Their joint pairings run through exactly
\[
       \left(B_i+\xi|_{\wedge^2 S_i}\right)_i,
                     \qquad \xi\in L^\vee .
\]
Each tuple has relative natural density \(2^{-h}\) among
admissible primes. The same proportion holds among all admissible
\(m\) ordered by the maximum conductor of the twists. The number
up to conductor \(X\) is asymptotic to a positive constant times
\(X^{1/2}/(\log X)^{2/3}\).

Fix the field \(F\) of the action on \(V\), the cocycles in \(U\)
and all quadratic characters unramified outside \(\Sigma\).
The least finite Galois extension of \(\Q\) containing \(F\)
whose Frobenius classes determine the tuples at admissible
primes has degree \(2^h\) over \(F\).

For a resulting form of radical dimension \(a_i\), precisely
the radical lifts to \(4\)-Selmer, and for \(s_i=\dim S_i\)
\[
 \operatorname{Sel}_4(E_i^{(m)}/\Q)
 \simeq(\Z/4)^{a_i}\oplus(\Z/2)^{s_i-a_i}.
\]
If \(a_i=0\), the twist has rank zero and Kummer identifies
\(S_i\) with \(\Sha(E_i^{(m)}/\Q)[2^\infty]\).
\end{theorem*}

\begin{proof}
\emph{Changes of the pairings.}
Choose a linear section from \(U\) to cocycles, using the
same letter for a class and its representative. These cocycles are unramified outside \(\Sigma\) by the good reduction
condition. For \(a,b\) belonging to one \(S_i\), local isotropy
and injectivity of Brauer localisation give a continuous cochain
\(\gamma_{ab}\) with
\[
 d\gamma_{ab}(g,g')=e(a(g),g b(g')) .
\]
We can choose it unramified outside \(\Sigma\). At \(p\notin\Sigma\) its restriction to inertia is a quadratic character.
If nonzero, subtract the character of \(\sqrt p\), which has
the same restriction since \(p\) is odd. This introduces no
other odd ramification. Only finitely many adjustments are needed.

For \(\sigma\) over a three-cycle put
\[
 P_a=(\sigma-1)^{-1}a(\sigma),\qquad
 \psi_{ab}(\sigma)=\gamma_{ab}(\sigma)+e(P_a,b(\sigma)).
\]
Morgan \cite[Lemma 2.8, Remark 3.2 and Proposition 3.3]{IV-MorganTwist}
gives equality of the Selmer spaces and the class function formula
\[
 (B_i^{(m)}+B_i)(a,b)=\sum_{p\mid m}\psi_{ab}(\operatorname{Frob}_p).
\]
Here the character is trivial at \(\Sigma\), and at the new
primes \(V^{\operatorname{Frob}_p}=0\). In fact the full local
\(H^1\) vanishes there.

\emph{Why every relation in \(L\) persists.}
Put \(A_\Sigma=\Q(\sqrt{-1},\sqrt2,\sqrt p:\ p\in\Sigma,\ p\text{ odd prime})\).
This contains every quadratic field unramified outside \(\Sigma\).
For admissible \(m\) the product of the Frobenius elements in
\(A_\Sigma\) is trivial by quadratic reciprocity. Thus added
characters of this field have zero sum.

Suppose \(\sum_j a_j\wedge b_j=0\) for pairs used in the formula.
The tensor \(\sum_j a_j\otimes b_j\) is a sum of squares
\(x\otimes x\) in \(U\otimes U\), by polarisation in characteristic
two. There is a canonical quadratic refinement \(q\) of \(e\)
on \(V\), equal to one on the three nonzero vectors. It is
Galois invariant. The cocycle identity and
\(q(v+w)+q(v)+q(w)=e(v,w)\) show that for a square the primitive is \(g\mapsto q(x(g))\),
and
\[
       e(P_x,x(\sigma))=q((\sigma-1)P_x)=q(x(\sigma)).
\]
Indeed \(q(\sigma P_x)=q(P_x)\) and \(q\) polarises to \(e\).
By bilinearity the sum of the chosen primitives differs from the
sum of these square primitives by a character of \(A_\Sigma\).
Consequently the sum of the changes is zero. The same character
argument removes the choice of each primitive. The changes give a single \(\xi\in L^\vee\).

\emph{Why there are no other relations.}
Choose pairs \(a_j,b_j\) from individual spaces whose wedges form
a basis of \(L\). Let \(F\) be cut out by \(A_\Sigma\), the action
on \(V\), and the cocycles of a basis of \(U\). Over \(\Q(V)\)
the cocycles alone give all of \(\operatorname{Hom}(U,V)\).
Indeed \(H^1(S_3,V)=0\) by the normal subgroup of order three.
The joint image is an \(S_3\)-submodule of a direct sum of simple
copies of \(V\). A proper one would give a linear dependence by
\(\operatorname{End}_{S_3}(V)=\F_2\). It has no trivial quotient,
so adjoining \(A_\Sigma\) does not reduce this image.

Adjoin also the \(h\) primitives to obtain a finite Galois
extension \(F'/\Q\). More explicitly, on \(G_F\) the primitives
are characters. For \(u\in G_F\) and \(g\in G_\Q\),
the coboundary formula gives
\(\gamma_{ab}(gug^{-1})=\gamma_{ab}(u)\), since \(u\) acts
trivially on \(V\) and all the cocycles vanish on \(u\).
Thus \(\Gal(F'/F)\) embeds in \(\F_2^h\). For \(g,g'\) fixing
\(\Q(V)\), their commutator fixes \(F\) and
\[
 \gamma_{ab}([g,g'])=e(a(g),b(g'))+e(a(g'),b(g)).
\]
Choose \(g,g'\) with evaluations \(x\mapsto\alpha(x)v\),
\(x\mapsto\beta(x)w\), where \(\alpha,\beta\in U^\vee\) and
\(e(v,w)=1\). This gives evaluation by
\(\alpha\wedge\beta\) on every basis wedge at once. These
functionals span \(L^\vee\). Hence \([F':F]=2^h\), and above
each element over a three-cycle the \(h\) readings run once
through all bit strings. Multiplying by a lift from \(G_F\)
adds its primitive values and fixes the terms involving \(P_a\).

In particular this is the least governing field \emph{over
\(F\)} for the joint pairings at admissible primes. If a
finite Galois extension of \(\Q\) containing \(F\) misses part
of \(F'\), work in the compositum. Multiply an admissible
Frobenius lift by an element fixing the proposed field but
acting nontrivially on \(F'\). This keeps the prescribed data
and changes a reading. Chebotarev realises both conjugacy classes.

\emph{Counting the twists.}
Let \(H=\Gal(A_\Sigma/K_2)\), where \(K_2\) is the quadratic
subfield of \(\Q(V)\). It lies in \(A_\Sigma\) and is the full
intersection since \(S_3^{\rm ab}=C_2\). On \(\mathcal U\)
record the Frobenius in \(H\) and the \(h\) basis readings.
Every value of \(H\times\F_2^h\) has the same prime
density by the preceding calculation and Chebotarev. The first
coordinate of the product is trivial exactly for the local
square conditions, by the tests modulo eight and quadratic
reciprocity. Thus admissibility fixes the \(H\)-coordinate and leaves
all \(2^h\) readings equally frequent.

For squarefree products apply Bella\"iche--Soundararajan
\cite[Theorem 6]{IV-BScoeff} to this surjective Frobenian map
on the density-\(1/3\) set \(\mathcal U\). With \(m\le Y\)
each target contributes asymptotically
\(C_{\mathcal U}Y/(|H|2^h(\log Y)^{2/3})\) for a common
positive \(C_{\mathcal U}\). At each new odd prime a ramified
quadratic twist of good reduction has conductor exponent two
by the tame conductor formula. Thus the maximum conductor is
\(m^2\max_i N(E_i)\), as required.

\emph{What lifts.}
Apply the \hyperref[par:liftrule]{lifting rule} with \(j=2\).
Here \(F_1=S_i\) and \(F_2\) is the radical of the first pairing.
\end{proof}

\section{Prescribing higher primary groups}\label{sec:secondpair}

In Section~\ref{sec:arithmetic-graphs} the vertices were primes.
The kernel of the adjacency matrix selected the classes. Now the
vertices can be the selected classes themselves, with an edge
where the pairing is nonzero. A change of basis can change this
second graph while leaving the abstract group unchanged. We keep
the labels so that we can ask which classes lift together.

For the curves of \hyperref[th:jointpair]{Theorem G} let \(B_{i,j}(m)\)
be the \hyperref[par:liftrule]{lifting pairing} on \(F_{i,j}(m)\),
so \(F_{i,1}=S_i\) and \(F_{i,j+1}=\operatorname{rad}B_{i,j}\).
Smith \cite[Theorems 1.5, 4.18 and 8.12]{IV-SmithSha},
\cite[Theorem 2.14 and Example 3.3]{IV-SmithII} treats rank sequences
for unrestricted \(S_3\) twists. Our three-cycles cannot supply
the active indices of \cite[Definition 4.19]{IV-SmithSha}.
Here we compare two twists chosen at the same step. A Weil
restriction expresses their pairing difference one step lower.
Repeating this comparison reduces the question to a first
pairing, where a commutator can change the required bit.

\Needspace{11\baselineskip}\phantomsection
\renewcommand{\mainletter}{H}
\begin{theorem*}[Marked higher pairings in conductor order]\label{th:secondpair}
Fix \(j\ge2\) and prescribe all earlier pairings on all the
curves. On this event take \(t_i\in\bigwedge^2 F_{i,j}\) and put
\(f(m)=(-1)^{\sum_i B_{i,j}(m)(t_i)}\), extending by zero off the
event. If \(\sum_i t_i\ne0\) in \(\bigwedge^2 U\), then
\[
  \sup_{\substack{|g|\le1\\g\ {\rm multiplicative}}}
  \left|\sum_{\substack{m\le Y\\m\ {\rm admissible}}}
                            g(m) f(m)\right|=o(N(Y)),
\]
where \(N(Y)\) counts all admissible products up to \(Y\).
The estimate still holds on restricting \emph{both} sum and count
to exactly \(s\) prime factors for any fixed \(s\ge j\), even if
each prime is required to be individually admissible. In these
counts the first forms have the law of Theorem G for every \(s\ge1\).
Thus on every earlier event of positive relative density, entries
with independent wedges are jointly uniform in maximum conductor
order. At each such step the next form on one curve is uniform
alternating. The forms on a list are jointly independent and uniform if \(\bigoplus_i\bigwedge^2 S_i\to\bigwedge^2 U\)
is injective.
\end{theorem*}

\begin{proof}
\emph{The comparison.}
Let \(B\) be a principally polarised variety occurring below
and \(B_p,B_q\) its twists by distinct admissible primes. Put
\(K=\Q(\sqrt{pq})\) and \(A=\operatorname{Res}_{K/\Q}(B_p)_K\).
Suppress a further common twist by \(n\). In geometric coordinates
\[
 \phi:B_p\times B_q\longrightarrow A,\qquad
             (P,Q)\longmapsto(P+Q,P-Q).
\]
It descends since conjugation interchanges the outputs and
changes the relative sign of \(Q\). For the product polarisation
\(\phi^\dagger\phi=[2]\). On two-torsion \(\phi\) kills the
diagonal and \(\phi^\dagger=(\pi,\pi)\) where \(\pi\) sums the
two coordinates. We use \(\pi\) also on cohomology.

Take \(x,y\) in both \(j\)-th spaces, under the identification
of the two-torsion. Write \(T=F_{A,j-1}\), \(C=B_{A,j-1}\) and
\(K_0=\ker(\pi|_T)\). Choose \(X,Y\in T\) over \(x,y\),
orthogonal to \(K_0\) for \(C\). Then
\[
       B_{p,j}(x,y)+B_{q,j}(x,y)=C(X,Y).                 \tag{*}
\]
Indeed lift \(x\) on both sides to a pair \(u\) of \(2^j\)-Selmer
classes. Then \(2^{j-1}\phi u=\phi(x,x)=0\), so \(\phi u\)
belongs to \(D_{A,j-1}\). Put \(X=2^{j-2}\phi u\).
Applying \(\phi^\dagger\) gives \((x,x)\), and for \(k\in K_0\)
we have \(C(X,k)=\langle u,\phi^\dagger k\rangle_{\rm CT}=0\).
With \(v\) lifting \(y\) similarly, the right side is
\(2^{j-2}\langle\phi u,\phi v\rangle_{\rm CT}
=2^{j-1}\langle u,v\rangle_{\rm CT}\) by naturality
\cite[Theorem 1.3(ii) and Example 1.4]{IV-MSct}.
Two orthogonal choices of \(X\) differ by an element of
\(K_0\cap K_0^\perp\), which pairs trivially with \(Y\).
The same holds with the variables reversed. Moreover adding
\(\pi^*\beta\) to \(C\) leaves every test against \(K_0\)
unchanged and adds exactly \(\beta(x,y)\) to the answer.

\emph{What the induction keeps.}
Fix a finite set \(D\subset\mathcal U\) of excluded primes and
\(d\) disjoint pairs in \(D\) of admissible primes. Index the
pairs by \(1,\ldots,d\). For \(J\subseteq\{1,\ldots,d\}\)
adjoin the square roots of the products of the pairs in \(J\)
to get \(K_J\). Allow any finite list of restrictions of
scalars from \(K_J\) of the original curves, also twisted by
products of primes in \(D\). The two-torsion of such a variety is
\[
             W_J=V[\operatorname{Gal}(K_J/\Q)],\qquad
             \pi_J:W_J\to V\quad\text{(coordinate sum)} .
\]
The action combines the residual action with translations of the
indices. The pairing is the orthogonal sum of copies of \(e\).

All factors in a filtration of \(W_J\) by the augmentation ideal
are copies of \(V\), refining each graded piece if necessary.
Thus there is no rational two-torsion. At every prime of
\(\mathcal U\) the full local \(H^1\) vanishes, first for \(V\)
by the three-cycle action and local duality, then for \(W_J\)
by exactness, even at the excluded primes. Consequently the
two-Selmer spaces stay fixed for admissible \(n\) prime to \(D\).
At \(\Sigma\) use local squareness and elsewhere good reduction
away from the twist and excluded primes. The lifting rule applies
unchanged. The sum of the origin divisors on the geometric factors
descends, so the pairings are alternating.

On these products we prove the following induction assertion.
Fix all forms before step \(j\). Counts of the step \(j\) tuple
are unchanged up to \(o(N(Y))\) by
\[
           C_i\longmapsto C_i+\pi_J^*\beta
               \quad\text{on the factors with }J=\{1,\ldots,d\},
                                                        \tag{**}
\]
leaving every other factor alone. Here \(\beta\) is any alternating
form on the span in \(H^1(\Q,V)\) of the coordinate sums.
For \(j\ge2\) allow the weights in the theorem.
Equivalently, by finite Fourier inversion, every character
nontrivial on these translations has negligible sum.
We prove this for all \(d,D\) at each step. For \(d=0,D=\varnothing\)
it is the desired result.

\emph{First forms.}
Use the primitive formula in \hyperref[th:jointpair]{Theorem G}
on each \(W_J\), with representatives and primitives unramified
outside \(\Sigma\cup D\). There is one adjustment to Morgan's
hypotheses. At \(v\in D\) the twisting character \(\chi_n\)
can be unramified nontrivial. For local inputs \(a,b\) write
\(a=dP_v\) by the vanishing above. In
\cite[(3.5)--(3.6), proof of Proposition 3.3]{IV-MorganTwist}
use \(d(1\otimes P_v)\) as local lift. Its class is zero and
the extra term is
\[
     \operatorname{inv}_v\big(\chi_n\cup(P_v\cup b+\gamma_{ab})\big).
\]
Indeed the difference between \(1\otimes a\) and this lift
is the diagonal image of \(\chi_n\cup P_v\).
Both \(P_v\cup b\) and \(\gamma_{ab}\) have differential
\(a\cup b\), so their sum is a fixed character. The local term
is therefore additive in the prime factors of \(n\) and uses
only quadratic residue bits at \(D\).

Choose \(h,h'\) fixing \(V\) and all the quadratic fields of the
pairs. Their evaluations on the coordinate sums still fill the
two copies of the evaluation space of Theorem G independently,
since that module has no trivial quotient.
Starting with \(b_0=h\), put \(b_r=[g_r,b_{r-1}]\) for inertia
\(g_r\) interchanging the indices of pair \(r\) only.
Each \(b_r\) acts trivially on every \(W_J\). For any input \(a\),
\[
                 a(b_r)=(g_r-1)a(b_{r-1}).
\]
Hence \(a(b_d)=0\) if an index is missing. Otherwise it is the
constant vector with entry \((\pi_J a)(h)\), since the product
of the differences is the group norm.

Now \([b_d,h']\) kills all input cocycles and quadratic labels.
As in Theorem G, multiplying Frobenius by this commutator adds to
the primitive on a full set of indices precisely
\[
 e((\pi_J a)(h),(\pi_J b)(h'))+
 e((\pi_J a)(h'),(\pi_J b)(h)).
\]
It adds zero on the other sets. These translations span \((**)\).
Thus for a character nontrivial on \((**)\) its prime bit is
balanced over each old local square label by Chebotarev.
Apply \cite[Theorem 6]{IV-BScoeff} to that bit together with
the local square labels, excluding \(D\). The flip supplies
both bits above every label, so the generated group is the
product. This proves the unweighted assertion for \(j=1\).

\emph{Reducing the step.}
Let \(f\) be a character as above times the indicator of the
prescribed earlier forms. For fixed distinct admissible primes
\(p,q\notin D\) we claim
\[
     \sum_{\substack{n\le Y,\ n\ {\rm admissible}\\(n,pq\prod_{v\in D}v)=1}}
                              f(pn)f(qn)=o(N(Y)).
\]
Enlarge \(D\) by \(p,q\) as one new pair. Include in the new list
both twists \(B_p,B_q\) and the variety \(A\) of \((*)\) for
each old \(B\). The former omit the new index. The latter adds
it to \(J\) since the quadratic fields are independent, and its
coordinate sum is \(\pi_J\pi\).

Partition by all earlier forms through step \(j-2\) on this list.
On each part, the two original indicators are functions of
the step \(j-1\) forms on the factors omitting the new index.
Where both hold, compute the product of characters by \((*)\)
on the remaining factors. This defines a function of the step
\(j-1\) tuple alone. Extend it to formal tuples by zero if either
indicator fails or an orthogonal lift does not exist.
The translation \((**)\) fixes both indicators because
\(B_p,B_q\) omit the new index. On each enlarged restriction
it preserves the lift test because the added form factors
through \(\pi\).
By the last assertion of \((*)\) the function transforms by the
original nontrivial character of translations. Explicitly, let
\(t_i\) index the original character and sum
\(t=\sum_i(\wedge^2\pi_J)t_i\) over the old full sets only.
Choose \(\beta(t)=1\), extending the form to the sum of the old
and new projected spaces. If \(H\) is the function of the new
tuple and \(\tau_\beta\) the new translation, then
\[
           H(\mathbf C+\tau_\beta)=(-1)^{\beta(t)}H(\mathbf C)
                                    =-H(\mathbf C).
\]
The induction hypothesis at \(j-1,d+1\) gives
the claim. In particular no frequency estimate for individual
parts of the partition was assumed.

\emph{Averaging with the conductor cutoff.}
Fix a finite set \(P\) of admissible primes outside \(D\).
Among admissible \(m\le Y\) prime to \(D\), their divisibility
indicators are asymptotically independent with means \(1/(p+1)\).
Indeed removing them preserves local squareness, and subsets
of product \(a\) have weights proportional to \(1/a\) by
the count in Theorem G. Put \(L_P=\sum_{p\in P}1/(p+1)\).
The number \(\omega_P\) of such divisors has limiting variance
at most \(L_P\).

As in K\'atai's argument (cf. \cite[Theorem 1.2]{IV-KataiCrit}),
weight the sum by \(\omega_P\), write \(m=pn\) and apply
Cauchy--Schwarz in \(n\). Its absolute square is bounded by
\[
 N(Y)\sum_n\left|\sum_{\substack{p\in P,\ p\nmid n\\pn\le Y}}
                                  g(p)f(pn)\right|^2
\]
over admissible \(n\le Y\) prime to \(D\).
The diagonal inside the outer sum costs at most
\((L_P+o(1))N(Y)\) and each cross term is negligible by the
claim with cutoff \(Y/\max(p,q)\). Replacing \(\omega_P\) by
\(L_P\) costs at most \((\sqrt{L_P}+o(1))N(Y)\) by the variance.
The normalised limsup is therefore at most \(2/\sqrt{L_P}\).
Let \(P\) grow now, using positive prime density. This proves
the induction for unrestricted products.

\emph{One new prime per step.}
For a fixed count of \(s\) primes the variance argument is
unavailable. Instead use \(j-1\) different small primes for the
successive comparisons, leaving one large prime for the first
pairing. This explains the condition \(s\ge j\).
The \hyperref[sup:fixedcount]{proof in P14} gives the uniform
estimate for the moving pairs and sums it in conductor order,
both for a prescribed product label and for individually
admissible primes.
\end{proof}
\Needspace{14\baselineskip}\phantomsection
\begin{corollary*}[Prescribed flags in the primary group]\label{cor:graphfour}
In the \hyperref[cor:graphsha]{graph construction at \(431\)}
choose a vertex kernel \(S\) and any flag
\[
 S=R_1\supseteq R_2\supseteq\cdots\supseteq R_{h+1}=0,\qquad
 s_j=\dim R_j,\qquad s_j-s_{j+1}=2a_j.
\]
Write \(P_{2a}=\prod_{k=1}^a(1-2^{1-2k})\). Among admissible
products in conductor order the relative proportion giving rank
zero and
\[
 \Sha[2^\infty]\simeq\bigoplus_{j=1}^h(\Z/2^j)^{2a_j},
 \qquad 2^{j-1}\Sha[2^j]=R_j\subseteq\Sha[2]=S
\]
is
\[
             \prod_{j=1}^h 2^{\binom{2a_j}2-\binom{s_j}2}P_{2a_j}.
\]
The same proportion holds with exactly \(s\ge h\ge1\) additional
twisting primes for each fixed \(s\), also with individual admissibility.
For several vertex kernels with independent exterior squares,
the proportions multiply for a common twist using the largest height.
The bound counts primes beyond the fixed graph. We claim no minimality.
\end{corollary*}

\begin{proof}
At step \(j\) there are \(2^{\binom{s_j}2}\) alternating forms.
Exactly \(2^{\binom{2a_j}2}P_{2a_j}\) have radical \(R_{j+1}\),
since these are the pullbacks of perfect forms on the quotient
by the \hyperref[cor:graphsha]{first count}. This includes a
repeated subspace, where only the zero form works. Theorem G
gives the first ratio. By \hyperref[th:secondpair]{Theorem H}
every earlier history gives the same next ratio. Independence
of the exterior squares persists on restriction to the surviving
subspaces, so these factors multiply over curves as well as steps.

Vanishing of \(F_{h+1}\) gives rank zero and the
whole primary group by the lifting rule. Conversely at rank zero
the marked subgroups are exactly the successive \(F_j\).
The pairing is perfect. Indeed a nonzero class of order two lies
in a last \(F_j\) and pairs nontrivially with a lift at that step.
This excludes any nonzero radical. Splitting off pairs of maximal
order gives the symplectic decomposition.
Use \(2\sum a_j\) isolated vertices for existence.
\end{proof}

On a plane ask for \(h-1\) zero forms and then a perfect form.
With exactly \(2,3,4\) new primes respectively, the proportions
for \((\Z/4)^2,(\Z/8)^2,(\Z/16)^2\) are \(1/4,1/8,1/16\).
Every fixed finite list of
auxiliary primes may be avoided.

\paragraph{When the total wedge vanishes.}
Fix the first forms. For any two marked curves, or any finite
list of the graph curves at \(431\), the sums of second entries with
zero total wedge have a joint law given by finitely many
Frobenius and local square labels, even on prime twists.
On products the remaining entries are uniform subject to these
relations.

Repeat curves to write the test as a sum on pairs \(x_i,y_i\)
in their first radicals. Seek a self-dual binary code \(L=L^\perp\)
for the dot product on the list of copies, with both tuples in
\(L\otimes U\) (enlarging \(U\) if necessary). For two curves
the cancelling wedges are equal on the intersection of the
radicals, by extending a basis of the intersection. Repeat each
simple wedge on both curves and use the diagonal code on each pair.

For graph curves put \(M=\sum_i x_i y_i^{\rm tr}\) in vertex
coordinates. It is symmetric since the wedges cancel. At each
vertex \(v\), \(\sum_{w\sim v}M_{vw}=0\) since \(x_i,y_i\)
belong to the same induced kernel. Hence \(M\) is a sum of
\(zz^{\rm tr}\) for indicators of sets inducing even degrees.
Indeed the occupied edges form an even subgraph. Split cycles
along chords to write it modulo two as a sum of induced cycles.
Subtract their squares, then use nonedge pairs and singletons.

For each such \(z\) on \(s\) vertices add a curve with Selmer
space exactly \(\langle z\rangle\). Adjoin \(s-1\) independent
vertices with incidence columns a basis of \(z^\perp\) on its
support (Theorem~\xref{III}{th:selmergraph}). The new rows force the
old coordinates into \(\langle z\rangle\), then the old rows force
the new coordinates to vanish. The twisting primes act by three-cycles, so none can be an
added vertex. At each added vertex the twist is unramified and
the local line remains split by the argument of
\hyperref[cor:graphsha]{the graph-kernel corollary}. The line lifts by alternation. Append \((z,z)\),
contributing zero to the test. Now \(M=0\). Append
\((x_i,0),(0,y_i)\) for each current pair. This doubles both
diagonal blocks in the Gram matrix of the coordinate rows and
leaves the cross block \(M\) unchanged. All three blocks are
therefore zero. Pad to even
length with a zero pair and extend to \(L\) by adjoining the
all-ones vector and completing in its symplectic perpendicular
quotient.

On the product \(B\) take \(\phi:B\to A=B/(L\otimes V)\).
The kernel is maximal isotropic. Writing \(\psi\phi=[2]\),
we have \(\psi(A[2])=\ker\phi\), so \(\psi^\vee\) kills this
kernel by Weil duality. It factors through \(\phi\) by an
isomorphism \(A\to A^\vee\) by degrees, pulling back to twice
the product polarisation. Thus \(\phi^\dagger=\psi\).
Both tuples are killed by \(\phi\) on cohomology. The proof of
\((*)\) with \(\pi=\psi\) computes the test from the first pairing
on \(A^{(m)}\) by orthogonal lifts of the two tuples. This uses
symmetry, with no need for alternation on \(A\).

The factors of \(A[2]\) are copies of \(V\). Partition by local
square classes at the added vertices and in each occurring
part choose one reference twist \(m_0\). Compare to \(A^{(m_0)}\)
by the character of \(mm_0\), trivial at the old bad places and
added vertices. At primes of \(m_0\) local \(H^1\) vanishes,
so the same local coboundary calculation works even for a ramified
character, using its local square class. Elsewhere Morgan's
formula gives sums of fixed prime labels. This proves the
finite rule by Chebotarev on primes and \cite[Theorem 6]{IV-BScoeff}
on products, separating divisibility at the finitely many reference
primes. Label indicators expand in multiplicative weights, so
Theorem H kills every remaining Fourier character on products.

\subsection{The eight outcomes on the four-cycle}

\label{par:cyclepair}
In the cycle of Section~\ref{intro:cycle}, order the vertices
as \(73,79,239,743\). The opposite pairs and the full cycle give
the three independent wedges
\[
 e_1\wedge e_3,\qquad e_2\wedge e_4,\qquad
 (e_1+e_3)\wedge(e_2+e_4).
\]
Thus all eight patterns have relative density \(1/8\) in both
orderings, without adding vertices. Here \(1\) means a
perfect pairing and \(0\) means both basis classes lift.
At \(\ell=19417\) all three \(4\)-Selmer groups are \((\Z/4)^2\).
At \(\ell=63097\) they are \((\Z/2)^2\), and all three curves
have rank zero with the prescribed planes as their entire
\(2\)-primary Tate--Shafarevich groups.
\[
\begin{array}{c|rrrrrrrr}
 \text{pattern}&000&001&010&011&100&101&110&111\\\hline
 \ell&19417&2393&15193&7673&3593&8849&36833&63097
\end{array}
\]
For each listed prime \(\ell\), the three curves are the twists
of \(E\) by \(-17447\ell\), \(58697\ell\) and \(-1024086559\ell\).
Run \texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py} with \texttt{-{}-pairings}
to check admissibility and read twice each bit from the
third entry \(\dim_{\F_2}(\Sha[2]/2\Sha[4])\) of PARI/GP 2.15.4
\texttt{ellrank} \cite{IV-PariRanks}. All 28 products satisfy
\(b(pq)=b(p)+b(q)+b(1)\) with \(b(1)=011\). The extra primes
enter squared. For squarefree level see Theorem~\xref{III}{th:semimulti}.

On the \hyperref[par:cyclepair]{three planes} ask for \(b_i-1\)
zeros then a one on plane \(i\), with \(b_i\ge1\). Independence
on every surviving subset gives rank zero and \((\Z/2^{b_i})^2\)
simultaneously with frequency \(2^{-\sum_i b_i}\), even with exactly
\(\max_i b_i\) extra primes. Thus two suffice for exponent four
at frequency \(1/64\), three for eight at \(1/512\). This works for
all nonedges. Prime \(19417\) tests only the first zeros.

\phantomsection
\begin{corollary*}[The limits of prime labels]\label{cor:primelabels}
On one curve of Theorem G write \(B_j(m)\) for its \(j\)-th
form. Take distinct admissible primes
\(p_0,\ldots,p_t\), \(t\ge1\), with the same first form.
Fix \(B_1(r)\) as the admissible prime \(r\) varies.
On the common radical \(F\) of the first forms at \(p_i r\),
the differences \(B_2(p_i r)+B_2(p_0 r)\), \(1\le i\le t\),
are independent uniform alternating forms in prime density.
One may also take \(p_0=1\) if the first forms equal \(B_1(1)\).
If \(m=\dim F\ge2\), every finite Galois field governing the tuple
by Frobenius at \(r\) ramifies at every prime in the list. Its
degree is a multiple of the following attainable minimum over \(\Q\):
\[
                    6\cdot 2^{\,2m(t+1)+t+t\binom m2}.
\]
\end{corollary*}

The proof in \hyperref[sup:primelabels]{P14.a} counts the two
kinds of information required. The field must retain enough
cocycle evaluations to produce every change of pairing, as well
as the changes themselves. The degree includes both, even if the
residual field was never requested.

\subsection{What prime labels miss}\label{intro:labels}
The first coordinate \(\epsilon\) of the table has
\(\epsilon(1)=\epsilon(19417)=\epsilon(2393)=0\).
For admissible \(r\) with \(\epsilon(r)=0\) compare the twists by
\(19417r\) and \(2393r\). A Galois field of degree \(6144\) can
decide whether their \(8\)-Selmer images differ.
For \emph{every} smaller Galois field,
even after fixing a Frobenius class that occurs in this sample,
the probability of disagreement is exactly \(1/2\) in the limit.
To compare both with the twist by \(r\) costs \(393216\).
These are the cases \(t=1,2\) of Proposition~\ref{prop:paircost}.
The unconditional law of the individual bit at \(r\) remains
open. The short character sum hypothesis in
Theorem~\ref{th:spinsums} gives a conditional law.

Here is why no finite labelling of individual primes suffices. Infinitely
many admissible primes have zero first bit. Two distinct such primes
\(p,q\) must share a label. The first forms at \(pr,qr\) agree and
vanish for \(r\) as above, by Theorem G. The difference theorem P14.a
applies to any such pair \(p,q\). Infinitely many larger \(r\) therefore
give opposite answers despite equal ordered labels.

The omitted-coordinate estimate of P14.a gives success rate \(1/2+o(1)\) for
binary prediction from bounded finite labels on all proper subproducts
of a product of \(j\) primes, for the step-\(j\) bit on a surviving
plane, \(j\ge2\). See Theorems~\ref{th:primebits} and~\ref{th:spinsums} for examples and the conditional law, and Theorem~\ref{th:pairgraph} for the graph on two-prime products.

\subsection{Which graphs occur on the marked group?}\label{sec:marked-graph}

There are two graphs on the same vertices. The first determines
which classes survive in Selmer. Choose \(s\) transposition primes
with \emph{no} edges, by the construction of
\hyperref[sec:arithmetic-graphs]{Section 1}. On twisting
\(E=[1,-1,1,-9,-8]\) by their signed product \(\Delta\equiv1\bmod4\),
the singleton classes \(a_i\) form a basis of the entire
binary Selmer group by the \hyperref[cor:graphsha]{kernel calculation}.
The second graph records which pairs of these classes pair to
\(1/2\) under Cassels--Tate. This is the graph we prescribe.

Twist further by a positive squarefree \(m\) supported on
three-cycle primes, prime to \(2\cdot431\Delta\), and square
locally at the excluded primes. Use relative proportions in
conductor order with the vertices fixed. The same laws through
height \(h\) hold with any fixed number \(b\ge h\) of added
primes, including individually admissible primes, by
\hyperref[sup:fixedcount]{P14}.

\begin{lemma}[Extending the marks]\label{lem:marked-isometry}
On a finite abelian two-group \(H\) with perfect alternating
pairing \(\lambda\), put \(R_j=2^{j-1}H[2^j]\) and
\[
 C_j(x,y)=2^{j-1}\lambda(\widetilde x,\widetilde y),\qquad
 2^{j-1}\widetilde x=x,\quad 2^{j-1}\widetilde y=y.
\]
Every isomorphism of two such spaces \(H[2]\) preserving the
flags and forms extends to an isometry of the paired groups.
\end{lemma}

\begin{proof}
The form equals \(\lambda(x,\widetilde y)\), independent of
division since \(x\) is a \(2^{j-1}\)-multiple. Its radical is
\(R_{j+1}\) since \(H[2^j]^\perp=2^j H\).
For \(H\ne0\) take the least \(j\) with \(C_j\ne0\). Then
\(R_j=H[2]\). Lift a pair of value \(1/2\) and rescale one lift
by an odd unit to make the value \(1/2^j\), preserving its mark.
The two lifts split off a perfect plane of type \((2^j,2^j)\).
Its orthogonal complement has two-torsion exactly the
\(C_j\)-orthogonal complement of the marked pair, because the
splitting respects every flag and form. Match the normalised
planes on both sides and induct on the complements.
\end{proof}

Fix \(h\ge1\) with \(2^hH=0\). Write
\(s_j=\dim R_j,\ s=s_1,\ k=s_2\), so \(s_{h+1}=0\).
For a prescribed ordered basis of \(H[2]\), the probability
of rank zero with exactly this marked isometry type is
\(2^{-\sum_{j=1}^h\binom{s_j}2}\). Indeed each successive
matrix is fixed, its radical gives the next space, and
\hyperref[th:jointpair]{Theorem G} and
\hyperref[th:secondpair]{Theorem H} give the successive uniform
probabilities. The terminal zero gives rank zero and the exact
group by the \hyperref[cor:graphfour]{flag calculation}.
The lemma shows why no factor counting choices of lifts occurs.

\begin{theorem}[Completing a prescribed graph]\label{th:marked-completion}
Let \(G\) be a labelled simple graph on \(n\) vertices with
binary adjacency matrix of nullity \(d\). There are rank-zero
twists as above with two-primary group \(H\) and graph \(G\)
on the first \(n\) independent marks exactly when
\[
                 s-k\ge n-d,\qquad s+k\ge n+d.
\]
For \(s\ge n\) the relative frequency is
\[
       2^{-\binom n2}(K^{s-n})_{d,k}
                  \prod_{j=2}^h(K^{s_j})_{0,s_{j+1}},
 \qquad K_{a,a+1}=2^{-a},\quad K_{a,a-1}=1-2^{-a},
\]
with other entries zero and the downward step omitted at zero.
\end{theorem}

\begin{proof}
The first \(n\) rows and columns cost \(\binom n2\) bits.
A uniform border of an alternating matrix of nullity \(a\)
annihilates its radical with probability \(2^{-a}\).
Then the column is in the image and clears by a basis change,
increasing nullity by one. Otherwise it pairs with a radical
vector, decreasing nullity by one. Thus \(|k-d|\le s-n\) is
necessary and sufficient. Indeed \(d\equiv n\bmod2\) and each
\(s_j\) is even, so one may take all needed up steps first.
At every later stage start again with the empty matrix, on
the actual radical left by the preceding form. The resulting
counts give the formula. The successive even drops determine
the unmarked type by splitting off perfect planes.
\end{proof}

\begin{corollary}[Least order]\label{cor:marked-minimum}
The least possible order is \(2^{n+d}\). Its types are exactly
\[
       (\Z/2)^{n-d+2t}\oplus(\Z/4)^{d-t},
       \qquad 0\le t\le d,\qquad t\equiv n\bmod2 .
\]
\end{corollary}

\begin{proof}
The marks span a subgroup of order \(2^n\) meeting its
annihilator in order \(2^d\), giving the bound by perfection.
Equality in \(\log_2|H|=\sum_j s_j\ge s+k\ge n+d\) forces
\(s=n+t,\ k=d-t,\ s_3=0\). The completion criterion realises
all these possibilities. When \(n\) is even take \(t=0\).
For odd \(n\) one more mark suffices. Attach it to a single
vertex on which a radical vector is nonzero. This reduces the
nullity by one and attains the same bound.
\end{proof}

For instance an edgeless target on two vertices has least order
sixteen. The two marks can span the two-torsion of \((\Z/4)^2\)
or sit in a four-dimensional symplectic binary group. What
changes is whether the marked classes themselves are doubles.

\section{Second pairings and shared Selmer planes}\label{sec:prime-pairings}

On the first opposite pair of the 431 cycle, the second bits on
two-prime twists give \hyperref[th:pairgraph]{a uniform random graph in product order}.
The \hyperref[th:pairlaw]{quadratic law} then determines
the bits on all subproducts from this graph and the individual bits.
For a single prime the distribution is known under the short
character sum hypothesis of Theorem~\ref{th:spinsums}.

Put \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\) and \(A_m=A^{(m)}\).
The opposite vertices \(73,239\) of the
431 cycle~(Section~\ref{intro:cycle}) give the factor
\(-17447=-73\cdot239\). Use the common admissibility conditions for
the whole cycle. Thus \(r\) is a positive prime congruent to one
modulo eight, a nonzero square at \(431,73,79,239,743\), with
\(x^3-x-8\) irreducible modulo \(r\). The examples also work if one
omits the tests at 79 and 743.

Write \(B_j(m)\) for the alternating lifting forms on
\(F_j(m)=2^{j-1}\operatorname{Sel}_{2^j}(A_m)\) with radical
\(F_{j+1}(m)\). We use only the pairing and its radical here
\cite[Theorem 1.3 and Example 1.4]{IV-MSct}.
On a binary plane there is just one nonzero alternating form.
A bit of one means that form.

\begin{lemma}[The plane from two rational points]\label{lem:pointplane}
The binary Selmer group of \(E\) vanishes. That of \(A\)
is a plane generated by rational points, with coordinates given by
the ramified parities at \(73,239\). The binary Selmer plane is
unchanged by any product of admissible primes.
\end{lemma}

\paragraph{Proof.} Put \(K=\mathbb Q(y)\), \(y^3-y-8=0\),
\(\alpha=(3y^2+7y)/8\), a root of the completed-square cubic
\(g=x^3-3x^2/4-17x/2-31/4\). The permutation module on the
roots splits as the constants and \(E[2]\), so classes are
norm-square classes in \(K^\times/K^{\times2}\). On the twist
\(Y^2=d^3g(x/d)\) the Kummer map is \(x-d\alpha\).

For \(d=1,-17447\) the dyadic conditions agree. Order the roots
of \(y^3-y-8\) by \(24,13,27\bmod32\). On \(E\) the local
points at \(x=0,2,6\) give even valuations and odd parts
\((7,5,3),(1,5,5),(5,5,1)\) modulo eight. The eight distinct
products exhaust the local image of size \(2|E[2](\mathbb Q_2)|\).
Thus the norm-square classes allowed have even valuations and
second odd part \(1\bmod4\). At 431 both valuations must be even.
For integral \(x\) only the linear or the ramified quadratic
factor can have positive valuation, since their residual roots
are distinct. Both residue degrees are one, so the norm forces
even parity. Negative valuation is even by the monic equation.
Extend by continuity at the roots. At good odd primes the
condition is unramified.

The field has class number one. The norm-one unit generator
\(13-6y\) has residues \((5,7,3)\), failing the dyadic test.
These local and unit calculations are checked in
\texttt{check\_paired\_paths.py}. Thus a class of even valuations
everywhere is trivial. This proves \(\operatorname{Sel}_2(E)=0\).
For \(A\) only \(73,239\) remain, both of splitting type \((1,2)\).
The norm forces the linear valuations even, so the two quadratic
valuation parities give an injection. It is onto. On the monic
model for \(d=-17447\), the two abscissae
\[
 \frac{160997901231293566}{1453415902929},\qquad
 \frac{4957841435300389}{195827490576}
\]
give rational squares by substitution and parities \(11,01\).
Indeed \(\alpha\) has nonrational residue at each quadratic prime.
These points span the binary Selmer group, hence all its
lifting forms vanish. Twisting further by admissible primes
preserves the plane. The twist is locally square at the original
places, and at each added prime local cohomology on two-torsion
vanishes by the three-cycle action and local duality. \(\square\)

\begin{theorem}[Two individual prime twists]\label{th:primebits}
Both second bits occur after a zero first bit. At \(r=15193\)
the entire plane lifts at every stage. At \(r=19417\) its image
from 4-Selmer is the full plane and its image from 8-Selmer is zero.
In the latter case
\[
  \operatorname{rank} A_{19417}(\mathbb Q)=0,\qquad
  \Sha(A_{19417}/\mathbb Q)[2^\infty]=(\mathbb Z/4)^2 .
\]
\end{theorem}

Run \texttt{check\_\allowbreak{}prime\_\allowbreak{}pairing.py}
with Python 3 and PARI/GP from the extracted archive.

\begin{verbatim}
python3 replay/check_prime_pairing.py
\end{verbatim}

The checker imports the graph calculation from
\texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py}.
Its separate \texttt{--pairings} run gives first triples 010 and 000
in the order above. None of the rank estimates from that run enter this proof.

\subsection{A point and a pencil}

\paragraph{Proof.} On the PARI model obtained by applying elltwist to \(E\)
with parameter \(-17447\cdot15193\), a point \((x,y)\) has coordinates
\begin{gather*}
 x=\frac{84200653749315980885109535570}{214702930203232529601},\\
 y=\frac{3168207872350177463706469059087094226129609}{3145987244294881321505131354401}.
\end{gather*}
The two good reductions at 3 and 7 have orders 1 and 10. Reduction
injects on torsion of order prime to the residue characteristic, so
the point has infinite order. The Mordell--Weil space modulo two is
therefore nonzero, even if this particular point is divisible. It
lies in every \(F_j\). An alternating form on a plane with nonzero
radical vanishes, proving the assertion inductively.

For \(T=A_{19417}\) use the curve \(X\subset\mathbb P^3\) given by
\(z^tCz=z^tDz=0\), where
\[
 C=\begin{pmatrix}36&2&8&8\\2&100&-47&48\\8&-47&15&-24\\8&48&-24&-88\end{pmatrix},
 \qquad
 D=\begin{pmatrix}652&-465&424&-191\\-465&-168&-71&-30\\
 424&-71&-487&-323\\-191&-30&-323&299\end{pmatrix}.
\]
The irreducible quartic \(G(t)=\det(2D-2tC)\) has discriminant
\(-2^{32}431(17447\cdot19417)^6\). Thus the intersection is smooth
of genus one. The curve of rulings \(s^2=G(t)\) is \(\operatorname{Pic}^2(X)\).
Indeed a degree-two pencil and its complement in the hyperplane
class give the rulings by multiplication of sections. The pencil
trick gives an isomorphism unless the two classes agree. Then the
quadric is a cone and the rulings coincide. The square root of the
determinant separates the two rulings on a smooth quadric.
Its four branch points are the halves of the hyperplane class \(H\).
Here \(I(G)=256c_4(T)\) and \(J(G)=8192c_6(T)\), so the
\href{https://arxiv.org/pdf/2208.14977\#page=2}{quartic Jacobian formula of Fisher, \S{}2}
gives the short model of \(T\) scaled by 24.

We check local solubility below. Consequently the torsor of fourth
roots of \(H\) in \(\operatorname{Pic}^1(X)=X\) defines a 4-Selmer
class. Indeed at a local origin \(O\) it gives the Kummer class
of \(H-4O\). Doubling takes it to the torsor of halves of \(H\),
which has no rational point by irreducibility of \(G\). Thus
\(F_2(19417)\ne0\) and \(B_1(19417)=0\).

\subsection{The local obstruction at 19417}

We prove \([X]\notin2\Sha(T)\). Use \(L=\mathbb Q[w]\) with
\(w^4-w^3-38w^2+49w+489=0\) and
\[
 \theta=(-34w^3+193w^2+383w-3583)/24,\qquad
 \gamma=-(w^3-16w^2+191)/2.
\]
Then \(G(\theta)=0\). The linear form \(\ell\) in the checker is
primitive over \(\mathcal O_L\) and tangent to the cone \(D-\theta C\).
The checker solves \(2(D-\theta C)v=\ell^t\) and verifies \(\ell v=0\).
The test element \(\gamma\) has norm \((73\cdot107)^2\), positive
real images and odd valuations only above 73.

By the tangent-plane criterion,
divisibility would imply that for some local points off the zeros,
\[
 \prod_p \epsilon_p=1,\qquad
 \epsilon_p=\prod_{\mathfrak p\mid p}(\gamma,\ell(z_p))_{L_{\mathfrak p}},
\]
including infinity. Indeed a locally soluble half-cover kills the
two-torsion differences between the four contact divisors under
pullback. The common class descends by Brauer reciprocity. Thus on
the cover the four evaluations come from a global element modulo
rational scalars and squares. The square norm removes scalars and
Hilbert reciprocity gives the formula. This uses only the necessary
direction of the descent test. See \href{https://mathe2.uni-bayreuth.de/stoll/papers/Stamminger-8descent.pdf\#page=38}{Stamminger, \S{}3.6}
and \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=250}{Milne, VIII, Theorem 4.2}.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lp{.29\linewidth}p{.43\linewidth}c@{}}
\toprule
Place & Solubility check & Why the sign is exhaustive & Sign\\
\midrule
Real & Four real roots after setting \(z=(x,y,0,1)\) and eliminating \(x\) & Positivity & +1\\
2 & Modulo \(2^{10}\) & All 512 primitive vectors modulo 16 & +1\\
73 & Modulo \(73^4\) & Two distinct projective square classes & -1\\
239 & Smooth residue & \(\gamma\) locally square & +1\\
431 & Smooth residues & Two distinct projective square classes & +1\\
19417 & Smooth residue & \(\gamma\) locally square & +1\\
\bottomrule
\end{tabular}
\end{center}

For the real check a linear equation recovers \(x\) at each root.
For a primitive solution modulo \(p^n\) let \(s\) be the least
valuation of a two-row Jacobian minor. The checker uses the index
of the column lattice. Since \(n>2s\), Hensel lifting in those two
coordinates preserves the vector modulo \(p^{n-s}\). At every
\(\mathfrak p\mid p\) it checks
\(v_{\mathfrak p}(\ell(z))+2v_{\mathfrak p}(2)<(n-s)e_{\mathfrak p}\),
so the lift preserves the square class. At two both completions are
unramified of degree two. For every primitive solution modulo 16
both valuations of \(\ell\) are one, so the unit parts are fixed
modulo eight. The checker enumerates these vectors by successive
binary lifts, independently of the solubility witness.

There is a check without the Hilbert-symbol routine. At odd places
use the usual residue character of the two unit parts with the tame
sign. At two the factors from pairing \(\gamma\) with 2 cancel in
the product by the square norm. In each unramified quadratic field
cube the two units \(\gamma,\ell(z)/2\) to write them as \(1+2a,1+2b\).
The sign is \((-1)^{\operatorname{Tr}_{\mathbb F_4/\mathbb F_2}(\bar a\bar b)}\).
Indeed the norm of \(1+t(\sqrt{1+2a}-1)\) is
\(1-2t-2at^2\). The equation \(-t-at^2=b\) is soluble modulo two
exactly under the zero-trace condition and then lifts by Hensel.
For necessity when \(a\) is a unit the translated polynomial
is Eisenstein, so every unit of norm \(1+2b\) has this shape up
to a scalar congruent to one modulo two. Its square is one modulo
four, giving the same residue test. When \(a\) is even the trace
condition is automatic.

At 73 and 431 the projective class of the evaluation modulo squares
is constant on each translate of \(2T(\mathbb Q_p)\) by the same
pullback argument with a local origin. There are exactly two translates.
In fact the two-division cubic has one local root and doubling is
invertible on an open pro-\(p\) subgroup. The two displayed witnesses
in the checker have distinct classes even after trying all four
rational square classes as scalars. Both give the indicated sign.

At every remaining finite prime the discriminant gives good reduction,
so the Hasse bound and Hensel give a point. The primitive tangent
has even valuation on any primitive point away from its zeros.
One can see this on the smooth integral model over each local factor
of \(L\). The horizontal zero divisor is double and there is no
vertical component, since a smooth intersection of two quadrics
spans the projective space and the form is primitive. On the regular
model the half divisor is Cartier. Thus each symbol is trivial,
including at 107 where \(\gamma\) has even valuation. This proves
local solubility and gives product \(-1\), as required.

If \(B_2(19417)\) vanished, every element of \(\Sha(T)[2]\)
would lift under multiplication by four from \(\Sha(T)[8]\), by
the Selmer exact sequence. For \(a=[X]\in\Sha(T)[4]\) take \(b\)
with \(4b=2a\). Then \(a-2b\in\Sha(T)[2]\) is divisible by two,
contrary to the obstruction. So \(F_3=0\), which excludes positive
rank and every element of order eight. Now \(F_2=F_1\) gives two
independent doubles from \(\Sha(T)[4]\). This proves the claimed
primary group without assuming finiteness of the full group.

\subsection{How to find a pencil}

The original twist \(A\) has a quartic model \(y^2=g(t)\) with
\[
 g(t)=25404t^4-182792t^3+265209t^2+96068t+12848 .
\]
The invariants are \(c_4(A),2c_6(A)\), and \(t=3196/4395\) gives a
rational point. The branch quartic is irreducible, so the degree-two
fibre class has no rational half. With this point as origin its
difference from twice the origin is a nonzero class modulo doubling.
In particular \(B_1(1)=0\).

Take \(\eta=(-11w^3+65w^2+91w-1049)/174\), a root of \(g\).
To search, choose \(b\in L^\times\) of norm \(25404r\) times a square
and impose \(bz^2\in\langle1,\eta\rangle_{\mathbb Q}\) for \(z\in L\).
These are the two trace equations with multipliers \(1/g'(\eta)\)
and \(\eta/g'(\eta)\), by Lagrange interpolation. Taking norms gives
a map to the twist \(y^2=r g(t)\) on writing \(bz^2=s(t-\eta)\).
For \(19417\) a search element was \(964w^3-3337w^2-14141w+91378\)
with norm \(25404\cdot19417\cdot717^2\). Reducing the pencil and
finding a tangent over the quartic field makes the local calculation
small. The certificate starts from the integral matrices, so neither
a search for generators nor a class-group computation is needed to
check the answer.

\subsection{The full first-pairing field misses a lift}

\begin{corollary}[Equal Frobenius in the first field]\label{th:samefield}
At \(19417\) and \(331217\) the triples of first bits on the
two opposite pairs and the whole cycle are both \(000\). The primes
have conjugate Frobenius in the joint field \(F'\) constructed in
\hyperref[th:jointpair]{Theorem G}
for those three planes. Their second bits on the first plane are
one and zero, respectively. Thus no class function on this field
recovers the second bit at \emph{every} admissible prime of zero
first bit. This finite comparison allows larger fields and does
not exclude a rule with finitely many exceptions.
\end{corollary}

\paragraph{Proof.} At \(331217\) the point on the same twist convention is
\[
  \left(\frac{9322188438680210}{1940449},
        \frac{1582643910334430151571383}{2703045457}\right).
\]
The good reduction orders at 3 and 13 are 7 and 16. Reduction
at 3 restricts possible torsion primes to 3 and 7. Reduction
at 13 restricts them to 2 and 13. Thus again
the point has infinite order and all lifting forms on this plane
vanish. For the other two planes the separate first-stage check
uses the third component of \href{https://pari.math.u-bordeaux.fr/dochtml/html/Elliptic\_curves.html\#ellrank}{PARI/GP ellrank},
the dimension of \(\Sha[2]/2\Sha[4]\). It is zero at both primes
on both planes. No inference about the second pairing uses a
numerical rank estimate.

Here \(\Sigma\) comprises infinity, two, 431 and the four vertices.
In the notation of Theorem G, \(F\) records the action on \(V=E[2]\),
the quadratic labels supported at \(\Sigma\) and the cocycles of
the sum \(U\) of the three planes. The three exterior squares are
independent. In cyclic vertex order they are generated by
\(e_1\wedge e_3,\ e_2\wedge e_4\) and
\((e_1+e_3)\wedge(e_2+e_4)\). Over \(F\) the field \(F'\)
adds their three cup primitives. Both primes have trivial quadratic labels and we may
conjugate the residual actions to the same three-cycle \(\sigma\).
By the evaluation step of Theorem G, conjugation by an element
fixing \(V\) and the quadratic labels changes the cocycle vector
by \((1-\sigma)t\) for arbitrary \(t\in\operatorname{Hom}(U,V)\).
Since \(1-\sigma\) is invertible, conjugate both vectors to zero.
The resulting restrictions to \(F\) agree. Over this fixed element
of \(\operatorname{Gal}(F/\mathbb Q)\) the eight lifts correspond
bijectively to the eight first triples by the primitive formula.
The conjugated elements therefore coincide in the full group.

\subsection{What the difference law implies for one moving prime}

Let \(\mathcal P\) be the admissible primes with \(B_1(r)=0\) on
the first plane. It has positive density by Theorem G. For
\(a\in\{1\}\cup\mathcal P\) put \(s_a(r)=(-1)^{B_2(ar)}\) for
\(r\in\mathcal P\) distinct from \(a\). The first form at \(ar\)
vanishes by additivity of changes and \(B_1(1)=0\). For \(a>1\)
this describes a single moving prime \emph{on the new base} \(A_a\).
To enforce individual admissibility there, impose also
\((r/a)=1\). Let \(I_a\) be that indicator, \(I_1=1\), and set
\(d_1=1,\ d_a=1/2\) otherwise. Write \(\mu_a(X)\) for the mean of
\(s_a(r)\) on \(r\le X\) in \(\mathcal P\) with \(I_a=1\).

\begin{proposition}[A bound for individual biases across base twists]\label{th:bias}
For any finite list of distinct such bases,
\[
 \limsup_{X\to\infty}\ \sum_a d_a\,\mu_a(X)^2\ \le 1 .
\]
For all but at most one base \emph{both} values occur infinitely often
on its individually admissible primes of first bit zero. In fact,
outside at most one base each value has relative upper density at
least \(1/8\). The exceptional base could be \(A\).

The existence of a finite Frobenius governing field (allowing
finitely many exceptions) for the single bit on \(\mathcal P\) is equivalent to its existence for \(s_a\) on
the same \(\mathcal P\), without imposing \(I_a=1\), for any fixed
\(a>1\). If a field \(M\) governs \(s_1\), then for every finite
list of distinct \(a>1\) unramified in \(M\) the \(s_a\) are
independent fair signs in relative prime density, even after fixing the Frobenius class in
\(M\) and all the \(I_a\) on a nonempty Chebotarev set.
\end{proposition}

\paragraph{Proof.}
Apply the comparison in \hyperref[sup:primelabels]{P14.a} with
\(p_0=1\). Each \(D_a(r)=B_2(ar)+B_2(r)\) is Frobenian, including
when \((r/a)=-1\). Inertia at \(a\) supplies just the \(a\)-th
shear. Its double commutator with two evaluations translates
\(D_a\) alone. It fixes the old form, every quadratic label and
every field unramified at \(a\), even in their compositum.
Thus the differences are conditionally uniform as asserted.
The quadratic labels themselves are independent fair bits on
\(\mathcal P\), since that inertia fixes the old first field
and changes just its own label. Multiply \(s_1\) by
\((-1)^{D_a}\) to get the field assertions.

Average over \(\mathcal P\) up to \(X\). The Gram matrix of
\(I_as_a/\sqrt{d_a}\) tends to the identity. Its diagonal follows
from the label densities. Off the diagonal the unknown sign
\(s_1\) cancels, leaving a nonconstant character of the uniform
differences with fixed labels. Projecting the constant function
one onto this finite span gives the bound, since the inner products
are \(\sqrt{d_a}\mu_a(X)+o(1)\).

For the upper density assertion suppose two bases each have a
value of upper density less than \(1/8\) in their respective sets.
On the intersection of those sets the two values together have
upper frequency less than \(1/4+1/4\), by independence of the
quadratic labels. But off their union the sign product is fixed,
and that product is balanced on the intersection. This contradiction
also proves the infinitude assertion. No individual limit was used.

On the common sample \(\mathcal P\) without the tests \(I_a\),
one can replace each mean by the correlation with a sign predictor
from a common Galois field of degree below \(6144\):
\[
 \limsup_{X\to\infty}\sum_a
  \left(\mathbb E_{r\le X,\ r\in\mathcal P}
               h_a(\operatorname{Frob}_r)s_a(r)\right)^2\le1 .
\]
Indeed the product for distinct indices has mean tending to zero by
Proposition~\ref{prop:paircost}, so the same projection works.
Even separate Galois fields of degree at most \(78\) work, since
\(78^2<6144\). If one predictor is eventually correct, the others
have limiting success probability \(1/2\).

\subsection{The graph of two-prime twists}

Use \(\mathcal P\) as above, including the square tests at 79 and
743. Take \(p_1<\cdots<p_k\) in \(\mathcal P\) with
\(p_1\cdots p_k\le X\), each tuple counted once. Graph labels are
the positions in this increasing order. Write
\[
 e_{ij}=B_2(p_i p_j),\qquad (-1)^{l_{ij}}=(p_i/p_j),\qquad i<j.
\]
By quadratic reciprocity \(l_{ij}=l_{ji}\) when extended to both
orders. Every pair has first bit zero. An edge means that the entire plane
stops at 4-Selmer, so the pair twist has rank zero and full
two-primary Sha \((\mathbb Z/4)^2\). On a nonedge the entire
plane lifts to 8-Selmer, leaving open how far it lifts.

\begin{theorem}[The graph of second pairings]\label{th:pairgraph}
For three primes each of the eight binary triples in edge order \(12,13,23\)
has relative density \(1/8\). For every fixed \(k\ge2\) put
\(m=\binom{k}{2}\) and write \(N_k(X)\) for the tuple count. Then
\[
 N_k(X)\sim \frac{1}{384^k}
       \frac{X(\log\log X)^{k-1}}{(k-1)!\log X},\qquad
 \Pr_X(e=G)=2^{-m}+O_k(1/\log\log X).
\]
Thus the limiting law is \(G(k,1/2)\). The graph \(l\) is a
second independent copy in the limit. In fact for \emph{arbitrary}
vertex weights \(w_i(p)\) of absolute value at most one, possibly
depending on \(X\), and any two labelled graphs \(G,H\),
\[
 \left|\mathbb E_X\!\left[
    \left(\mathbf1_{e=G,\,l=H}-4^{-m}\right)\prod_i w_i(p_i)
 \right]\right|\ll_k 1/\log\log X.                             \tag{G}
\]
In particular (G) applies with \(w_i\) the indicator of either
value of \(B_2(p_i)\). The graph law survives conditioning on any
such pattern of positive lower relative density. The error in (G)
is absolute before conditioning. There is no assumption on the distribution of
the individual bits.
\end{theorem}

\subsubsection{Why sharing a vertex costs no independence}

Here is the reduction, first for \(k=3\). Write \(s(p,r)=(-1)^{B_2(pr)}\).
In the triangle character \(s(p,q)s(p,r)s(q,r)\), fixing \(q\)
leaves the first and last signs as separate weights in \(p\) and
\(r\). The restrictions \(p<q<r\) also separate. The remaining
sum is a weighted \emph{single edge} under \(pr\le X/q\).
This works for any nonempty edge set by keeping one of its edges.
In particular, knowledge of every fixed-row difference law alone
would miss the required uniformity in the weights and cutoff.

\paragraph{Proof of the reduction.} For \(a,b\in\mathbb F_2\) with
\((a,b)\ne(0,0)\), the two-prime estimate proved below is
\[
 \sup_{|u|,|v|\le1}\left|
 \sum_{\substack{p<r,\ pr\le Y\\p,r\in\mathcal P}}
 u(p)v(r)s(p,r)^a (p/r)^b\right|
       \ll \frac{Y}{\log(2Y)}\qquad(Y\ge1).                   \tag{P}
\]
Expand the two graph indicators in binary characters. Keep one
edge with nonzero coefficient pair in a nonconstant character and
freeze the other \(k-2\) primes, of product \(d\). Every other
factor depends on at most one free endpoint. Each endpoint has
its own allowed range between fixed neighbours, and \(p<r\)
handles their mutual order. Apply (P) with \(Y=X/d\).

The sum of these bounds for \(d\le X/2\) is
\[
 \ll_k \frac{X}{\log X}(1+\log\log X)^{k-2}.
\]
Indeed \(Y/\log(2Y)\ll\pi(Y)\) for \(Y\ge2\). Append one
arbitrary prime, allowing repetitions. In a product of \(k-1\)
primes exceeding \(\sqrt X\) the largest is at least
\(X^{1/(2(k-1))}\). Count that prime last by the prime number
upper bound, then sum the reciprocals of the others. Smaller
products contribute \(O_k(\sqrt X)\) by unique factorisation.
This proves the error in (G) once we count the denominator.

The five odd square tests and the class \(1\bmod8\) cost
\(2^{-5}/4\). They force splitting in \(\mathbb Q(\sqrt{-431})\),
the maximal abelian subfield of the splitting field of \(x^3-x-8\).
Among the remaining three elements two are three-cycles. Thus
admissibility has prime density \(1/192\), halved by
\hyperref[th:jointpair]{Theorem G}
to \(1/384\). This is a fixed Chebotarev set.
For the tuple count put \(Z=X^{1/\log\log X}\).
Discard products up to \(\sqrt X\), then count the largest prime
last as above. Smaller primes exceeding \(Z\) cost negligible
relative mass since their reciprocal sum is \(O(\log\log\log X)\).
With those \(k-1\) primes at most \(Z\) and product \(d\), the
last prime has \((1/384+o(1))X/(d\log X)\) choices uniformly.
Its lower cutoff costs at most \(\sqrt X Z^{k-1}\) tuples in
total. Partial summation gives harmonic mass
\((1/384+o(1))\log\log X\) per small prime. Repeated primes have
negligible mass, and sorting divides by \((k-1)!\). This proves
the denominator. The same count for prescribed fixed Chebotarev
colours at each position uses the product of their prime densities.
Indeed the harmonic measures on the small primes, normalised within
each colour and scaled by \(\log\log p/\log\log X\), all converge
to uniform measure on \([0,1]\). The ordering simplex has boundary
of measure zero.

\subsubsection{The two-prime estimate}

\href{https://arxiv.org/pdf/0706.4344\#page=11}{Rhoades, Theorem 4.1}
treats the Legendre graph in this ordering with prescribed residues
modulo eight. We need the mixed character on a thinner set and
weights on both primes. For the unweighted graph \(e\) alone,
the qualitative version of (P) with error
\(o(Y\log\log Y/\log Y)\) already follows from the
\hyperref[sup:fixedcount]{omitted-coordinate argument in P14}
at \(s=j=2\), with the first bits as vertex labels. The following
proof keeps the product cutoff in the Cauchy--Schwarz step and
makes the saving explicit.

\paragraph{Proof of (P).} Take \(Y\) sufficiently large and fix a small
constant \(0<\eta<1/4\). Pairs with \(r\le\sqrt Y\) cost
\(O(Y/\log^2 Y)\). Those with \(p>Y^\eta\) cost
\(O_\eta(Y/\log Y)\) by summing \(Y/(p\log Y)\) up to \(\sqrt Y\).
Group the remaining \(p\)'s in dyadic intervals \([P,2P)\),
truncating the last one. Write \(R=Y/P\) and
\[
 H(P,Y)=\exp(-c\log Y/\log(2P))+\exp(-c\sqrt{\log Y})
\]
with a sufficiently small fixed \(c>0\).

For distinct \(p,p'\) in the interval, put
\(x=Y/\max(p,p')\). If \(a=1\), we have uniformly
\[
 \left|\sum_{\substack{\sqrt Y<r\le x\\r\in\mathcal P}}
 s(p,r)s(p',r)(pp'/r)^b\right|
     \ll \frac{R}{\log Y} H(P,Y).                             \tag{PC}
\]
Here and below the harmless lower endpoint \(\sqrt Y\) can be
subtracted trivially. We give the uniformity argument because
using just a density for each fixed \(p,p'\) would not prove (P).

\begin{itemize}
\item The \hyperref[th:secondpair]{orthogonal comparison}
  on the restriction of scalars from \(\mathbb Q(\sqrt{pp'})\)
  expresses the sign product using a first pairing. As in
  Section~\ref{sup:primelabels}, the
  double commutator \(z=[[g_p,h],h']\) with inertia \(g_p\)
  translates it by the nonzero bit on the plane. It fixes the
  old first form and both quadratic labels. In particular
  \((pp'/r)^b\) is unchanged. The sign reversal holds on every
  allowed Frobenius class, including when a quadratic label is
  negative.
\item The joint Galois field \(L\) of P14 has bounded degree and
  \(\log|\operatorname{disc}L|\ll\log(2P)\). Indeed the sum
  filtration of the induced two-torsion has two factors \(E[2]\).
  Allowing ramification at \(p,p'\) adds no classes for either
  factor by local vanishing. Hence only boundedly many cocycles
  and primitives are used. The auxiliary ramification is confined
  to \(p,p'\) after the primitive adjustments, and the degree
  bounds local discriminant exponents. The element \(z\) fixes
  all actions and cocycles, so lies in the central kernel of
  the primitive extension.
\item Apply \href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf\#page=6}{Thorner--Zaman, Theorems 1.4 and 3.1}
  as in \hyperref[sup:fixedcount]{the large-prime argument}.
  For \(g,zg\) use the same abelian subgroup \(\langle g,z\rangle\).
  The logarithm of its conductor parameter is \(O(\log(2P))\)
  by conductor--discriminant, so \(x\ge Y^{1-\eta}\) suffices
  on choosing \(\eta\) small. The classes have equal sizes.
  Zeros with \(1-\beta\ge c_0/\log(2P)\) contribute at most the
  stated error. For smaller distance choose \(c_0\) so that the
  zero is simple in \(\zeta_L\). Put \(u=[g_p,h]\). In the
  factorisation for \(\langle u,z\rangle\) the unique vanishing
  character is fixed by conjugation by \(h'\), taking \(u\)
  to \(z^{-1}u\). It kills \(z\), so the zeta function of the
  fixed field of \(z\) also vanishes. Factoring this last zeta
  function inside the factorisation for \(\langle g,z\rangle\)
  forces its exceptional character to kill \(z\) too. Thus
  both the principal and exceptional terms cancel. The two
  exponential errors of Theorem 1.4 give (PC).

\end{itemize}
For \(a=0,b=1\), absorb the restriction \(r\in\mathcal P\) into
\(v(r)\) and use \emph{all} primes \(r\) after Cauchy--Schwarz. The
cross sum is now the quadratic character \((pp'/r)\). The same
estimate holds apart from at most one unordered pair per interval.
Indeed apply the same prime count in \(\mathbb Q(\sqrt{pp'})\).
Two distinct exceptional pairs would give distinct quadratic
fields. Their biquadratic compositum has log discriminant
\(O(\log(2P))\), and both real zeros occur in its zeta function
by the Dirichlet factorisation, counted twice if equal. This
contradicts Theorem 3.1 for sufficiently small \(c_0\).

To finish, take Cauchy--Schwarz in \(r\), removing \(v\), and
expand the square of the sum over \(p\). The upper endpoint
in each cross term is exactly \(Y/\max(p,p')\). Write \(M\)
for the number of small primes in the interval. Use the trivial
prime bound on the diagonal and any exceptional pair. For the
interval sum \(S_P\) this gives
\[
 |S_P|\ll \frac{R}{\log Y}
        \left(\sqrt M+M\sqrt{H(P,Y)}\right).
\]
Since \(M\ll P/\log(2P)\), the diagonal costs \(O(Y/\log Y)\)
over all intervals. The other term has the same bound since
\[
 \sum_{1\le h\le C\log Y}\frac{\exp(-c'\log Y/h)}h\ll 1
\]
by grouping \(h\) by powers of two, and
\(\exp(-c'\sqrt{\log Y})\log\log Y=o(1)\). This proves (P)
and completes the proof of (G).

\subsection{Reciprocity on all subproducts}

The independence of the edges coexists with an exact relation
as soon as we include the twist by the whole triangle. Write
\(t_i=B_2(p_i)\) and \(b(I)=B_2(\prod_{i\in I}p_i)\). All
subproducts have first bit zero by additivity of first changes.

\begin{theorem}[Quadratic law for the second bit]\label{th:pairlaw}
For every tuple, with no density exception,
\[
 \boxed{\displaystyle
 b(I)=\sum_{\{i,j\}\subseteq I}e_{ij}
             + (|I|\bmod2)\sum_{i\in I}t_i.}                 \tag{Q}
\]
In particular
\(B_2(pqr)=e_{12}+e_{13}+e_{23}+t_1+t_2+t_3\).
For even subproducts all the vertex terms disappear. On the
Boolean cube of these primes all third differences vanish.
\end{theorem}

\paragraph{Proof.} The two points on \(A\) give \(b(\varnothing)=0\).
Fix \(a\in\mathcal P\) and let \(m\) be any subproduct avoiding
\(a\). We show that
\[
 D_a(m)=B_2(am)+B_2(m)
\]
is an affine sum of prime readings. Put \(V=A[2]\),
\(S=\operatorname{Sel}_2(A)\) and
\(R=\operatorname{Res}_{\mathbb Q(\sqrt a)/\mathbb Q}A_{\mathbb Q(\sqrt a)}\).
On \(W=R[2]\) use the sequence
\[
 0\longrightarrow V \xrightarrow{\Delta} W
       \xrightarrow{\pi} V\longrightarrow0
\]
with diagonal and coordinate sum. All twists \(R^{(m)}\) have
the same two-Selmer space \(T\). Indeed at the original places
\(m\) is locally square. At \(a\) and the factors of \(m\),
\(H^1(\mathbb Q_v,V)=0\) by the three-cycle action and local
duality, so the sequence gives the same vanishing for \(W\).
Elsewhere the conditions are unramified.

The important point is that \emph{one can use the same lifts for
every \(m\)}. In fact
\[
             0\longrightarrow S \xrightarrow{\Delta} T
                    \xrightarrow{\pi} S\longrightarrow0          \tag{R}
\]
is exact. Inclusion and trace carry Kummer classes to Kummer
classes. The diagonal is injective on cohomology since \(V\)
has no global invariants. A class in the kernel of \(\pi\)
therefore has a unique diagonal preimage. This preimage is Selmer.
At the original places use splitting of \(\sqrt a\), at the
three-cycle primes use vanishing, and elsewhere use injectivity
on unramified tests since inertia acts trivially on the sequence.
For surjectivity take \(x\in S\) and lift it to 4-Selmer on both
\(A_m\) and \(A_{am}\), possible since both first bits vanish.
The sum-and-difference isogeny from their product to \(R^{(m)}\)
sends this pair to a class killed by two, since it kills
\((x,x)\) on two-torsion. This is a class in \(T\), as \(W\)
has no global invariants. Applying the adjoint gives \((x,x)\)
so the class maps to \(x\).

Write \(C_m\) for the first form on \(T\). The diagonal and trace
are adjoint. By \href{https://arxiv.org/pdf/2103.08530v3}{naturality},
\(C_m(\Delta x,Z)=B_{1}(m)(x,\pi Z)=0\).
Thus the entire kernel in (R) is radical. Choose \emph{any} fixed
lifts \(X,Y\in T\) of a basis of \(S\). The
\hyperref[th:secondpair]{orthogonal comparison at step two}
now reads
\[
                         D_a(m)=C_m(X,Y).
\]
Indeed the isogeny sends paired lifts to such lifts, and its
adjoint composite is multiplication by two. This explains why
the usual dependence of orthogonal reduction on the pairing
itself disappears here.

By the first-form calculation,
\[
 C_m(X,Y)+C_1(X,Y)=
       \sum_{r\mid m}\big(C_r(X,Y)+C_1(X,Y)\big).
\]
To check the extra place in \href{https://arxiv.org/pdf/2309.02374}{Morgan, Proposition 3.3 and (3.5)--(3.6)}
, use a cup
primitive \(\gamma\) unramified outside the original places and
\(a\), removing other odd inertia by quadratic characters.
At \(a\) the twisting character \(\chi_m\) can be unramified
nontrivial. Write the local cocycle \(X=dP\) using local vanishing
and lift by the coboundary of \(1\otimes P\). The extra invariant
is that of \(\chi_m\cup(P\cup Y+\gamma)\), linear in \(\chi_m\).
At each prime dividing \(m\), Frobenius minus one is invertible
on \(W\), so the remaining local term is the usual single-prime
reading. At the original places the change is zero.

Consequently
\[
 D_{p_i}(m)=t_i+\sum_{p_j\mid m}(e_{ij}+t_i+t_j)
\]
with symmetric edge indices. Starting at the empty set and
adding one prime at a time gives (Q). The proof works with any
fixed initial plane and zero first form under the same local
hypotheses. For a nonzero constant second bit, apply the formula
to \(B_2(m)+B_2(1)\).

\subsubsection{Which dependencies survive?}

\begin{itemize}
\item The directed differences obey
  \(D_{p_i}(p_j)+D_{p_j}(p_i)=t_i+t_j\).
  The symmetrised differences therefore sum to zero around every
  cycle. In contrast the triangle sum of the \emph{edges} is fair.
\item For any list of subsets \(I\) form a binary matrix \(M\)
  with one row per subset and one column per pair, entry one for
  containment of the pair. Put \(v_I=(|I|\bmod2)\sum_{i\in I}t_i\).
  Conditional on the vertex bits on a stratum of positive lower
  density, the subproduct vector is asymptotically uniform on
  \(v+\operatorname{im} M\), also after prescribing \(l\).
  Each attainable vector has limiting probability
  \(2^{-\operatorname{rank} M}\). Thus the left kernel gives
  all the affine constraints there. Without any condition on
  the vertex bits, every character outside the left kernel
  still has mean tending to zero. A character in that kernel
  is exactly its vertex sign by (Q).
\item For example, take all triples. In edge coordinates a triangle
  records the sum around it, plus its three vertex bits.
  The triangle sums have rank \(\binom{k-1}{2}\). The triangles
  through vertex 1 have private opposite edges and span, since
  the four boundaries of a tetrahedron add to zero. On four
  vertices the four \emph{triple twist} bits therefore sum to
  \(\sum_i t_i\). This last term is invisible in the graph law.

\end{itemize}
For a replay of the base point, the first inputs and finite
checks of the identities run

\begin{verbatim}
python3 replay/check_pairing_graph.py
\end{verbatim}

The checker \texttt{check\_\allowbreak{}pairing\_\allowbreak{}graph.py}
uses Python 3.12.3 and PARI/GP 2.15.4. Its graph enumeration is
binary linear algebra on formal bits. It does not evaluate the
second bits of any two-prime twists or estimate their density.

\subsection{Three planes on the same vertices}

\begin{corollary}[The coloured four-cycle law]\label{th:coloured}
Retain the same prime set \(\mathcal P\). Write \(c_i\) for the
triple of first bits at \(p_i\) on the \hyperref[th:jointpair]{two opposite pairs and the cycle}
.
Its first entry is zero. The other two entries give independent
fair vertex colours in the limit, independently over the \(k\)
vertices. Given the colours, the second tests on the first
plane are available on every pair. On either other plane they
are available exactly across the cut of its colour. \emph{All}
the available bits and the \(m\) unordered Legendre bits are
jointly independent and fair in the limit.
\end{corollary}

\paragraph{Proof.} The three exterior squares are independent as in
\hyperref[th:samefield]{the joint field calculation}.
Theorem G and the ordered count give the vertex law.
Since the untwisted triple is \(011\), the pair triple at
\(ij\) is \(c_i+c_j+011\). A zero coordinate leaves the
whole plane, while a one leaves no second test.

For fixed vertex colours freeze all but the two endpoints of
a pair carrying a nontrivial character, as in (G). In (P)
replace the second bit by any nonempty sum of available bits
on the edge. Restrict \(p,p'\) to the same specified first triple
and \(r\) to its specified triple. Use the joint fields for their
restrictions of scalars as in (PC). The double commutator still
fixes all three original first forms. It adds a common alternating
form on the span of the coordinate sums, pulled back to each
restriction. Each selected plane lies in those sums by the
orthogonal lifts for both pair twists. Their wedges are independent,
so some decomposable dual wedge evaluates to one on the selected
sum. Its commutator reverses the character. The degree and
discriminant bounds are unchanged up to constants for this fixed
list. In the pure Legendre case absorb both colour restrictions
into the weights. This proves the same bound and hence the
conditional law. The cut constraint belongs to the first
pairings. There is no further restriction on the available
second tests.

\subsection{The remaining moving evaluation}

Fix \(p=19417\). Reciprocity here has a literal symmetric form
\[
 B_2(r)=1+D_p(r)+D_r(p),\qquad r\in\mathcal P,\quad r\ne p .
\]
Expand both differences and cancel \(B_2(pr)\). The first difference
has a fixed field. The second requires evaluating at \(p\) a
restriction of scalars built with \(r\). Thus a finite field for
this last evaluation in the variable \(r\) is equivalent to a
finite field for the original problem. Half density is equivalent
to cancellation of the average of
\((-1)^{D_p(r)}(-1)^{D_r(p)}\). Separate marginal information would
not suffice even if available.

In particular the independent-difference \emph{distribution} alone
admits arbitrary individual signs. Add \(\sum_{\ell\mid m}c(\ell)\)
to a hypothetical bit at each squarefree \(m\) of zero first form,
for any binary function \(c\) on the eligible primes. This changes
each \(D_a\) by the constant \(c(a)\) and preserves its joint
uniform law. This is a statement about what the statistics determine,
without changing any actual arithmetic pairing. The examples give both outcomes for \(A\).
Under the short character sum hypothesis (C),
Theorem~\ref{th:spinsums} gives each outcome relative density
\(1/2\) and excludes every fixed governing field. The
unconditional questions remain open.

\subsection{Higher pairings on shared Selmer planes}\label{sec:shared-planes}

Two different graph twists can have exactly the same marked Selmer plane.
Their first forms then move together. \emph{From the second pairing on,
the two surviving forms are independent at every fixed step.} For the
\hyperref[th:thirdsum]{explicit pair} below, both planes
survive the first two steps with probability \(1/8\). Conditional on
this, the sum of the third pairings is a fair bit.

Four curves reveal a different phenomenon. Even with the same graph
and initial forms, one can force the four second bits to have even
sum or allow all sixteen patterns equally. In both constructions
the third bits are independent if all four planes survive.

\subsubsection{The vertex test}

Use the graph at 431 in Section~\ref{intro:cycle}
and \(E=[1,-1,1,-9,-8]\). For vertex sets \(I_i\) take the quadratic
twists \(E_i=E^{(\Delta_{I_i})}\) by the signed products congruent to
one modulo four. In the common space \(H^1(\mathbb Q,V)\), \(V=E[2]\),
the \hyperref[cor:graphsha]{whole two-Selmer spaces}
are \(S_i=\ker\Gamma[I_i]\), extended by zero in vertex coordinates.
Write \(U=\sum S_i\). All dimensions and pairings below are binary.

Take one common positive squarefree twist \(m\), supported on good
three-cycle primes and locally square at two, infinity and all old
bad primes. Probabilities are relative natural densities among these
products up to \(Y\), equivalently by maximum conductor. Write
\(F_{i,j}=2^{j-1}\operatorname{Sel}_{2^j}(E_i^{(m)})\subset S_i\).
The alternating pairing \(B_{i,j}\) on \(F_{i,j}\) is the Cassels--Tate
pairing on two lifts multiplied by \(2^{j-1}\), with radical \(F_{i,j+1}\).
A history specifies actual forms, including their domains.
\hyperref[th:jointpair]{Theorem G}
gives the first tuple by adding the restrictions of one uniform
alternating form on \(U\) to the initial forms at \(m=1\).

\begin{theorem}[A test at every vertex]\label{th:vertex}
Fix \(j\ge2\) and a history through
\(j-1\). On \(T_j=\bigoplus_i\bigwedge^2 F_{i,j}\) form the map
\[
  M_j(t)=\left(\sum_i t_i,\ \left(\sum_{i:v\in I_i}t_i\right)_v\right)
          \quad\text{in copies of }\bigwedge^2 U.
\]
If \(M_j(t)\ne0\), the sign of \(\sum_i B_{i,j}(t_i)\), extended by
zero off the history, has sum \(o(N(Y))\), where \(N\) counts the
admissible products. Thus conditional on a positive-density history
each such bit is fair. More precisely, frequencies of tuples in the
same coset of \((\ker M_j)^\perp\) differ by \(o(1)\). No limit on the
other characters is needed. This holds also for exactly \(s\ge j\)
prime factors with \(s\) fixed, including individually admissible factors.
For a cancelling total wedge detected at a vertex, \(s\ge j-1\) suffices
for this sign estimate.

Whenever \(M_j\) is injective the next tuple is uniform on the full
product of alternating spaces. A sufficient condition at all steps is
linear independence of the columns \((1,\mathbf1_{I_i})\) for the sets
containing each given pair of vertices, checked separately for each pair.
Indeed apply the test to each exterior coordinate. In particular any
two or three distinct sets qualify. Through height \(h\) in the injective
case the probability of a specified compatible history is
\[
  2^{-\dim(\sum_i\wedge^2 S_i)
     -\sum_{j=2}^h\sum_i\binom{\dim F_{i,j}}2}.
\]
Compatibility means the first tuple belongs to the affine space of
Theorem G and each subsequent domain is the preceding radical. This
formula also holds at fixed \(s\ge h\). It follows by finite Fourier
inversion and induction. Probabilities of flags alone follow by summing
over forms with the required radicals.
\end{theorem}

\paragraph{Translation on fixed auxiliary varieties}

Here is the extension of the proof of
\hyperref[th:secondpair]{Theorem H}
that we need. The distinction between fixed and moving fields matters.
Fix a finite list of principally polarised varieties \(B\) whose
\(W=B[2]\) have filtrations by copies of \(V\). Allow extra fixed bad
places in \(\Sigma\). For \(h,h'\) acting trivially on every \(W\) put
\[
  L_B(a,b)=e_W(a(h),b(h'))+e_W(a(h'),b(h)).
  \tag{V1}
\]
Evaluations here are independent of representatives. At step \(k\ge1\)
the tuple of forms can be translated by the simultaneous restrictions
of (V1), preserving all earlier forms, with error \(o(N(Y))\) in counts.
The same is true with exactly \(s\ge k\) factors. One can partition by
the product's local square labels at extra fixed transvection primes.
In these parts the two-Selmer spaces refer to that label.

We give the details that extend the argument. There is no rational
two-torsion. At every moving prime the full local \(H^1\) is zero by
the filtration, since inertia on \(V\) is trivial and a three-cycle
has no fixed vector. This applies also after the restrictions below.
At fixed places compare by a locally square ratio. Thus the two-Selmer
spaces are fixed in the indicated parts. Symmetric pairings suffice
on the auxiliary varieties. The proof of the radical rule uses the
kernel and naturality statements of
\href{https://arxiv.org/pdf/2103.08530v3\#page=5}{Morgan--Smith, Theorem 1.3 and Example 1.4}
and skew symmetry of Cassels--Tate under principal polarisation.
On binary values skew symmetry gives symmetry even without a rational
theta divisor.

As in \hyperref[th:secondpair]{the proof of H},
allow disjoint moving comparison pairs of primes \(p_r,q_r\), twists
by excluded primes and restrictions of scalars from composites indexed
by subsets \(J\) of those pairs, using \(\sqrt{p_rq_r}\).
The torsion is \(W[C_2^J]\) with orthogonal coordinate pairing and
coordinate sum \(\pi_J\). Translate by \(\pi_J^*L_B\) on the full
index sets only. One may arrange that \(h,h'\) fix all these
quadratic fields by multiplying by inertia at the moving primes.
This does not change evaluations of projected cocycles with values
in \(W\). Locally they are coboundaries and inertia acts trivially
on \(W\).

At the first step take primitives for the input pairs as in
\href{https://arxiv.org/pdf/2309.02374}{Morgan, Proposition 3.3}.
The varying primes have invertible Frobenius minus one. For ratios
nontrivial at excluded comparison or reference primes use the
coboundary lift in equations (3.5)--(3.6), as in H. If \(a=dP\)
locally and \(d\gamma=a\cup b\), the extra term pairs the twist
character with the fixed local character \(P\cup b+\gamma\).
For a nontrivial extra label use one reference product of that label,
separating divisibility at its primes. These terms only use quadratic
labels and constants. In particular no vanishing of local cohomology
at an old graph vertex has been assumed.

Starting with \(h\), commute successively with inertia at one prime
of each moving pair. The resulting element \(u\) acts trivially on
every coefficient module. At each commutation the cocycle value is
multiplied by the inertia difference. Their product kills every
proper subset and on a full subset gives the constant vector with
entry \((\pi_J a)(h)\). Thus \([u,h']\) fixes all actions, cocycles
and quadratic labels. The coboundary equation for the primitives
gives exactly (V1) on the full subsets and zero elsewhere. This
argument permits arbitrary fixed \(W\), including a nontrivial
extension of copies of \(V\).

For clarity, the rest of the counting argument uses the following
features of H.

\begin{itemize}
\item The commutator is central in the finite field cut out by actions,
  cocycles, labels and primitives. On their joint kernel before the
  primitives, each primitive is a conjugation-invariant character.
  Chebotarev pairs the two signs above each label for any character
  nontrivial on the translations. The squarefree product count of H
  then applies on each allowed product label. Fixed reference primes
  can first be separated into divisibility cases.
\item For \(k>1\) correlate twists by distinct new primes \(p,q\) of
  equal label. The comparison below replaces each sum by a step
  \(k-1\) pairing on the restriction with the new index. Partition
  by forms through \(k-2\). The two original history indicators at
  step \(k-1\) use factors omitting that index. The added translation
  on the other factors pulls back under coordinate sum. It preserves
  existence and orthogonality of lifts and changes the test by exactly
  the original translation. Extend the test by zero on formal tuples
  where the indicators or lifts fail. Its Fourier expansion therefore
  uses only characters changing under the enlarged translations.
  This proves negligible cross terms by induction. The divisor variance
  bound of H applies unchanged, using primes trivial at all fixed places
  to preserve the part. For a finite set of these primes with
  \(L=\sum 1/(p+1)\), the normalised limsup is at most \(2/\sqrt L\).
\item For fixed \(s\) use Section~\ref{sup:fixedcount}
  with the extra labels fixed on each prime before differencing.
  The bounded filtration length bounds all cohomology dimensions
  uniformly since adjoining moving primes does not enlarge the
  allowed \(H^1\) for \(V\). The primitive field still has bounded
  degree and log discriminant \(O(1+\log Z)\) for small primes
  bounded by \(Z=Y^{1/\log\log Y}\). The same central commutator
  works in the exceptional-zero argument. Conjugation by \(h'\)
  normalises \(\langle u,[u,h']\rangle\) and multiplies \(u\) by
  the inverse commutator, so the unique exceptional character
  there kills that commutator. Thus the uniform large-prime estimate
  and the box summation of P14 apply with one variable for each
  step. This argument uses three-cycles throughout. The active
  indices of \href{https://arxiv.org/pdf/2207.05674\#page=33}{Smith I, Definition 4.19}
  require identity Frobenius.

\end{itemize}
\paragraph{Lowering the pairing}

For a polarised isogeny \(\phi:B\to A\) with
\(\psi=\phi^\dagger,\ \psi\phi=2\), suppose \(x,y\in F_{B,j}\)
die under \(\phi\) on two-torsion cohomology. On \(T=F_{A,j-1}\)
write \(C=B_{A,j-1}\), \(K=\ker(\psi|_T)\). Then
\[
 B_{B,j}(x,y)=C(X,Y),\qquad \psi X=x,\quad\psi Y=y,
 \qquad X,Y\perp_C K.                                      \tag{V2}
\]
Indeed a \(2^j\)-lift \(u\) of \(x\) gives \(\phi u\) killed by
\(2^{j-1}\), so take \(X=2^{j-2}\phi u\). Orthogonality follows
from \(\langle\phi u,k\rangle=\langle u,\psi k\rangle\), and
naturality gives (V2). The possible differences lie in \(K\cap K^\perp\).
Adding a form vanishing against \(K\) preserves the choices.
For \(B=B_0\times B_0^{(d)}\) take the sum-and-difference isogeny
to the restriction of \(B_0\) from \(\mathbb Q(\sqrt d)\).
Then \(\psi=(\pi,\pi)\) on two-torsion, for coordinate sum \(\pi\).
On a common pair (V2) computes the sum of the two entries.

\paragraph{Proof of the vertex test}

The first coordinate is H. Suppose \(\sum_i t_i=0\). Write the
tests as pairs \(x_i,y_i\), repeating curves and their vertex sets
as necessary. Use the \hyperref[th:secondpair]{cancelling-wedge construction}
at this step. We explain why it still works. The matrix
\(\sum x_i y_i^{\rm tr}\) is symmetric with even incident edge
sums by the graph kernel equations. It is a sum of \(zz^{\rm tr}\)
on supports inducing even degrees, by splitting cycles along chords
and then using nonedges and singletons. As in that construction,
attach auxiliary graphs with Selmer space the single line of
each \(z\). Their ramified Kummer conditions at the added vertices
persist under unramified twisting there. \emph{A Selmer line lifts at
every step} by alternation and the radical rule. Thus the pairs
\((z,z)\) can still be appended. So can \((x_i,0),(0,y_i)\) on
copies of the current curves. These additions change no vertex test.
After zero padding, the rows of the two tuples together are totally
isotropic and extend to a self-dual binary code \(L\) as in H.

On the product \(B\) of the copies use \(A=B/(V\otimes L)\)
with the descended principal polarisation of H. Both tuples die
under \(\phi\) on cohomology. We have
\[
  0\longrightarrow V^{\oplus n}/(V\otimes L)
   \xrightarrow{\ \phi\ } W=A[2]\xrightarrow{\ \psi\ } V\otimes L
   \longrightarrow0 .
\]
For \(g\) fixing \(V\) let \(d_i(g)\) be the twist bit on copy \(i\).
For \(Z\in W\) write \(Z=\phi R\) with \(R\in B[4]\) and
\(2R=\psi Z\). The common action on \(E[4]\) contributes to
\((g-1)R\) a single linear map applied coordinatewise to \(2R\),
hence an element of \(V\otimes L\). Only the twist signs remain.
Weil duality gives
\[
  (g-1)Z=\phi((d_i(g)(\psi Z)_i)_i),\qquad
  e_W((g-1)Z,Z')=\sum_i d_i(g)e_V((\psi Z)_i,(\psi Z')_i).
                                                               \tag{V3}
\]
In particular the action factors through the residual and quadratic
fields.

Take \(g\) in inertia at vertex \(v\) with nontrivial quadratic
inertia. It fixes \(V\) and \(d_i(g)=\mathbf1_{v\in I_i}\).
Take \(h,h'\) fixing all these actions. In (V1) replace \(h\)
by \([g,h]\). On \(W\) this replaces \(a(h)\) by \((g-1)a(h)\).
On the original elliptic curves the translation vanishes. By (V3)
the translation on the quotient factors through \(\psi\), and
adds to (V2) the evaluation of
\(\sum_{i:v\in I_i}t_i\) against the form
\[
  (x,y)\longmapsto e_V(x(h),y(h'))+e_V(x(h'),y(h)).
\]
Such forms span the alternating forms. Over the residual field
evaluation on any finite space of global \(V\)-classes fills
\(\operatorname{Hom}(U,V)\) by \(H^1(S_3,V)=0\), simplicity and
\(\operatorname{End}_{S_3}V=\mathbb F_2\). Adjoining quadratic
fields cannot shrink this image since it has no trivial quotient.
Thus a nonzero vertex sum can be flipped.

Partition by all forms through \(j-2\) on the enlarged list.
Translation at \(j-1\) fixes the remaining elliptic history and
preserves the orthogonal lift conditions. As above set the function
to zero on inadmissible formal tuples. The sign changes, proving
the estimate. This proves the theorem.

\paragraph{Computing the second-step probabilities}

There is a useful explicit form of H's finite rule for \emph{any graph
list}. Work in unrestricted conductor order, fixing a possible first
tuple. For each cancelling character the conditional mean of its
sign is a finite weighted sum of numbers
\[
                        0\quad\text{or}\quad \pm 2^{-r/2},          \tag{VQ}
\]
where \(r\) is the binary polar rank of a quadratic polynomial
on a space of prime labels. Here are the polynomial and the weights.

Use the quotient in (V2) at \(j=2\). Partition by any extra local
square labels needed for auxiliary vertices. On a part choose a
fixed reference product of that label. Separate the divisibility
pattern at its primes. The first forms of the curves and the
first form \(C\) on the quotient are affine functions of the
\emph{sum} of the remaining prime labels by the cancelling-wedge
argument of H. The labels include primitive bits and local square
bits, including unit bits at the reference primes. Comparing to
the reference twist gives the fixed term. By the same squarefree
count as in G the label sum is uniform on the binary span of the
occurring labels. In detail the prime sets are Frobenian, and for
each character nontrivial on this span a positive-density set of
primes has negative sign. The squarefree product counts on the
generated group therefore give equal main terms. Impose local
labels and the first tuple by affine equations. For a fixed part
the relative weight is the fraction of the span satisfying these
equations times
\[
   \prod_{p\mid m_0,\ p\mid m}\frac1{p+1}
   \prod_{p\mid m_0,\ p\nmid m}\frac p{p+1},
\]
where \(m_0\) is that part's reference product. These are the
divisibility weights before imposing the labels, by the Euler
factors in H. Normalise over the parts. At fixed factor count
one uses the convolution of the prime-label distribution instead
of assuming a uniform sum.

The key simplification is that the restriction \(C|_K\) in (V2)
is constant on a part. Indeed the kernel classes can be represented
with values in the isotropic submodule \(\ker(\psi:W\to B[2])\).
This follows by exactness since the image \(V\otimes L\) in
\(B[2]\) is a direct summand as Galois module. Choose zero cup
primitives for pairs in this kernel. At a three-cycle the local
coboundary solutions can also be taken in that submodule by the
filtration. Thus all terms in the variation vanish, including
at the reference primes.

Choose a complement of the radical in \(K\), with basis \(k_i\)
and constant invertible pairing matrix \(D\). Fix arbitrary
preimages \(X,Y\) for the two tuples. Existence of orthogonal
lifts on the specified history says that both pair trivially
with the radical. Write \(c_X=(C(k_i,X))_i\) as a column, and
likewise \(c_Y\). Correcting both preimages in this complement,
the value in (V2) is
\[
                  Q=C(X,Y)+c_X^{\rm tr}D^{-1}c_Y.
\]
Use zero correction for an empty complement. Thus \(Q\) has degree
at most two on the allowed affine space. After choosing an origin,
the polar form is \(Q(x+y)+Q(x)+Q(y)+Q(0)\). A radical direction
changing the value gives mean zero. Otherwise pass to the
nondegenerate quotient and split off symplectic pairs. Each
pair with terms \(uv+au+bv\) contributes \((-1)^{ab}/2\) to
the sign average. Include the constant sign to get (VQ).
Fourier inversion with H's vanishing for noncancelling characters
recovers the tuple law.

\subsubsection{Two curves with the same plane}

\begin{corollary}[A third-pairing sum at 431]\label{th:thirdsum}
Take the two twists with parameters
\[
 d_0=-73\cdot239=-17447,\qquad
 d_1=d_0\cdot641\cdot857=-9584282639.
\]
Write \(P=\langle x,y\rangle\) for the classes of \(73,239\).
For admissible \(m\), let \(\mathcal E\) specify that both first and
both second forms vanish. Then
\[
 \Pr(\mathcal E)=\tfrac18,\qquad
 \Pr\big(B_{0,3}(x,y)+B_{1,3}(x,y)=1\mid\mathcal E\big)=\tfrac12.
\]
Both conclusions hold with exactly \(s\ge2\) twisting primes.
For unrestricted products or fixed \(s\ge3\), each ordered third
pair has conditional probability \(1/4\). In particular the outcome
where the first curve stops at eight and the second lifts to sixteen
has unconditional probability \(1/32\). On that outcome the first
has rank zero and \(\Sha[2^\infty]\simeq(\mathbb Z/8)^2\) by the
\hyperref[th:secondpair]{lifting rule}.
\end{corollary}

The induced graph has only the edge \(641\)--\(857\). Its two-endpoint
block is invertible, so both kernels are exactly \(P\).
The conductors \(431d_i^2\) differ, excluding a rational isogeny.
The curves are geometrically isomorphic, as are all these graph twists.
The two first forms at \(m=1\) are zero. By G the common bit vanishes
half the time. The two second bits are then independent and fair, so
the specified history has probability \(1/8\). The vertex \(641\)
detects the sum on \(x\wedge y\) at step three. In this example the
quotient used in (V2) is simply the restriction from
\(\mathbb Q(\sqrt{641\cdot857})\). The two-prime assertion for the
sum does not require equidistribution of either individual third bit.

In fact let \(J_i\) be the first step with nonzero bit on curve
\(i\), allowing infinity. In unrestricted conductor order the full
joint law is
\[
 \Pr(J_0=u,J_1=v)=
 \begin{cases}
  1/2 & u=v=1,\\
  2^{1-u-v} & 2\le u,v<\infty,\\
  0 & \text{otherwise}.
 \end{cases}
\]
After a shared zero first bit, the two waiting times are independent
geometric variables of parameter \(1/2\), by the history formula.
The upper density of either wait extending past step \(h\) is at
most \(2^{1-h}\) by the union bound. Thus almost every product
gives rank zero on both curves with respective primary groups
\((\mathbb Z/2^{J_i})^2\). This last limit uses unrestricted products.

\paragraph{Arithmetic check}

Run from the extracted archive with Python 3 and PARI/GP 2.15.4.

\begin{verbatim}
python3 replay/check_shared_planes.py
\end{verbatim}

The checker \texttt{check\_\allowbreak{}shared\_\allowbreak{}planes.py}
uses the field, unit and local tests of
the graph routine \texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py}.
It checks the kernels, torsion and conductors and calls
\href{https://pari.math.u-bordeaux.fr/dochtml/html/Elliptic\_curves.html\#ellrank}{PARI ellrank}
with seed 1. Its third entry is the dimension of
\(\Sha[2]/2\Sha[4]\), hence the rank of the first pairing by Kummer
and the radical rule. The second plus third gives the Selmer dimension
here because rational two-torsion is zero.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
Twist & Conductor & Two-Selmer dimension & First rank\\
\midrule
\(-17447\) & 131195455679 & 2 & 0\\
\(-9584282639\) & 39591002166526062662351 & 2 & 0\\
\(58697\) (control) & 1484940595679 & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}

The internal replay also checks (V3) on the extended binary Hamming
code and the character and norm calculations on a square. These
finite tests do not compute second or third pairings or establish
any limiting frequency.

\subsubsection{Four curves on a common plane}

\begin{theorem}[Four shared planes]\label{th:planes}
Suppose four distinct graph twists have the identical two-Selmer
space \(P=\langle x,y\rangle\). Use unrestricted admissible products,
or a fixed count of at least the step being tested. At every step
\(j\ge3\), conditional on any positive-density earlier history, the
bits on the surviving planes are independent and uniform.

For completeness the joint law through the second step is as follows.
The first bits differ by fixed constants. If at most three planes
survive, or the four vertex indicators have nonzero sum, the next
bits are independent. In the remaining case the distribution is
uniform within each parity of the four second bits. The two parity
masses are determined by the finite first-pairing calculation of
\hyperref[th:secondpair]{H for cancelling wedges}.
Indeed the vertex test kills all nonconstant characters except
possibly the sum of all four. That sum is read from first forms on
two fixed restrictions by (V2), even at prime twists. At fixed factor
count one counts their prime labels with the product label fixed,
as in P14. Thus this describes the distribution to every fixed depth
for lists of at most four distinct twists with the same plane.
\end{theorem}

\paragraph{A kernel that cannot grow}

Only the four-term test remains. In the exceptional configuration
write the curves as \(B,B^{(a)},B^{(b)},B^{(ab)}\) with independent
signed vertex products \(a,b\) modulo squares. They remain independent
over the residual field since its only quadratic subfield is
\(\mathbb Q(\sqrt{-431})\). Group the curves in two rows of ratio \(a\).
Their restrictions from \(\mathbb Q(\sqrt a)\) are \(A,A^{(b)}\),
with common two-torsion \(W=V[C_2]\) and maps
\[
  0\longrightarrow V\xrightarrow{\iota}W
   \xrightarrow{\pi} V\longrightarrow0
\]
given by diagonal and sum. The map \(\iota\) is injective also on
\(H^1\) since \(V\) has no rational invariants. Suppress \(m\).

If the two curves of a row survive to step \(j\ge3\), then for
\(2\le l\le j-1\)
\[
 \pi F_{A,l}=P,\qquad F_{A,l}\cap\ker\pi=\iota P,\qquad
 F_{A,l}=F_{A,2}.                                             \tag{V4}
\]
Indeed \(\psi=(\pi,\pi)\) gives containment of the image in \(P\),
and (V2) gives surjectivity even at \(j-1\). If \(k\in F_{A,2}\)
is in the kernel, take \(v\in\operatorname{Sel}_4(A)\) with \(2v=k\).
Then \(\psi v\) is killed by two, hence belongs to the two-Selmer
space of the row. Therefore \(k=\phi\psi v\in\iota P\).
Conversely \(\iota P\subset F_{A,j}\) by applying \(\phi\) to lifts
on one curve. This proves (V4) and makes every lift in \(F_{A,j-1}\)
orthogonal to its kernel. The same holds for the other row.

\paragraph{Different spaces on the two restrictions}

Partition by the first forms on the restrictions. Denote their
second spaces by \(T_0,T_1\). If they differ, take lifts \(X_i,Y_i\)
of \(x,y\) in them. Then
\[
  X_0+X_1=\iota z,\qquad Y_0+Y_1=\iota w
\]
for global \(V\)-classes, at least one outside \(P\) by (V4).
Choose \(h,h'\) fixing all coefficient modules with \(P(h)=0\).
Formula (V1) at step \(j-1\) is zero on both elliptic rows. On
the sum of the two evaluations in (V2) it gives
\[
                 e_V(z(h),y(h'))+e_V(w(h),x(h')).
\]
This follows from adjointness of diagonal and sum. Choose the
evaluations to make it one, as in the vertex proof. The translation
fixes the first forms on the restrictions since \(j-1\ge2\).
Consequently this part contributes zero in the limit.

\paragraph{Equal spaces on the two restrictions}

Now take common lifts \(X,Y\in T_0=T_1\). Apply (V2) a second time,
to \(A,A^{(b)}\). The four-term sum is a single step \(j-2\)
evaluation on the restriction from the biquadratic field of \(a,b\),
on orthogonal lifts of \(X,Y\). Call this variety \(R\).
The composite of the two sums on \(R[2]\) sends those lifts to
\(x,y\).

There is one conditioning issue. The last prescribed elliptic forms
are at step \(j-1\), one step \emph{above} this evaluation.
Fix the elliptic histories through \(j-2\) and expand the remaining
four zero-bit indicators in characters on subsets of the four curves.
On the restrictions require the common \(T_i\) to have the image
and kernel in (V4), and \(X,Y\in F_{A,j-1},F_{A^{(b)},j-1}\).
These are necessary tests using only forms through \(j-2\).
Compute the second reduction on this enlarged event, extending by
zero if orthogonal lifts fail. It agrees with the desired sign on
the original event, which is all that the expansion requires.

\begin{itemize}
\item For an odd subset use (V1) at step \(j-1\) on the original curves
  with all lower forms on the enlarged list fixed. It changes each
  elliptic bit by one. The extended evaluation uses only lower forms.
\item For an even subset pair its curves arbitrarily. Replace each pair
  of step \(j-1\) bits by (V2) at step \(j-2\). This only uses
  restrictions from quadratic subfields of the biquadratic field.
  The empty subset needs none.
  At step \(j-2\) replace \(h\) in (V1) by
  \([g_b,[g_a,h]]\), with \(g_a,g_b\) fixing \(V\) and changing
  the two independent signs separately. On cocycles the operator is
  \((g_b-1)(g_a-1)\). It kills every quadratic subfield module,
  including the one for \(ab\) where it is a squared difference.
  On \(R[2]\) it is the full group norm. The resulting translation
  pulls back from \(V\) by the composite sum. It leaves all tests
  and orthogonality conditions invariant and flips the evaluation
  on \(x,y\). Here \(h,h'\) fix the biquadratic and residual fields
  and have the requisite free evaluations on \(P\).

\end{itemize}
At \(j=3\) the last translation acts on first forms. It fixes both
row restrictions, hence even the partition by \(T_i\). All statements
about formal tuples use the zero extension in the proof of (V1).
Every Fourier term therefore cancels. This proves the four-curve law.

\subsubsection{The same graph with two different second laws}

\begin{proposition}[Realising both laws]\label{th:rectangles}
Start with the explicit pair \(B,B^{(a)}\) above, \(a=641\cdot857\).
There are infinitely many choices of a disjoint edge \(p,q\)
with no edges to the four old vertices such that for \(b=pq\)
all four initial bits on \(B,B^{(a)},B^{(b)},B^{(ab)}\) vanish
and, conditional on survival to step two, the second tuple is
uniform on the eight even patterns. There are also infinitely many
such edges giving the uniform law on all sixteen patterns.
Thus the probabilities of common survival to step three are
\(1/16\) and \(1/32\), respectively. The next tuple in each case
is uniform on all sixteen patterns. Use the same sampling as in
the four-curve theorem.
\end{proposition}

\paragraph{Choosing the two new primes}

Here first work at \(m=1\). Take the row restriction \(A\)
as above. Write \(\Sigma_0\) for the old places including two
and infinity. Let \(C=H^1(G_{\mathbb Q,\Sigma_0},V)\) be the finite
space of classes unramified outside them. It contains the old
vertex classes and the class \(a_*\) of the
Selmer matrix lemma in Section~\xref{III}{ch:17}.
Choose \(X,Y\in\operatorname{Sel}_2(A)\) over \(x,y\) by (V2)
using the two zero first forms. The kernel here consists of
diagonals of classes in \(C\), by exactness and unramifiedness
of \(W\) away from \(\Sigma_0\).

Choose a transvection prime \(p\) split in \(\mathbb Q(\sqrt a)\)
such that every class of \(C\) is locally zero there and
\(\delta_p=0\) in the matrix lemma. It is a graph vertex with no
old adjacencies. We may prescribe in addition either
\[
  \text{(i)}\quad X_p=Y_p=0,\qquad
  \text{or}\qquad
  \text{(ii)}\quad X_p\ne0,\quad Y_p=0 .
\]
Subscripts denote localisation. To see the simultaneous choices,
first fix a residual reflection, make \(a\) split and make \(431\)
a square at \(p\). These quadratic prescriptions are independent
over the residual field. The diagonal formula in the matrix lemma
is \(\delta_p=\ell_p(\alpha)+\chi_{431}(p)\), using
\(-\operatorname{disc} F\) of square class \(431\). Include
\(\alpha\) among the finitely many old classes if necessary.
Over the residual and quadratic fields we can set all their
cocycle values at this Frobenius to zero by the evaluation argument.
For this lift of Frobenius, \(X,Y\) have diagonal values.
Multiplication by \([g,h]\), with \(g\) fixing \(V\) and interchanging
the \(a\)-indices and \(h\) fixing both actions, preserves every
old \(V\)-value and adjusts the two diagonal values by
\(x(h),y(h)\) independently, up to the invertible reflection.
Since \(a\) splits, diagonal coinvariants are a line in the two
copies of the reflection coinvariants. This gives both choices.

Take a finite Galois field unramified outside \(\Sigma_0\)
recording these actions, cocycles, all old square labels and the
following additional data. Include all two-Selmer cocycles of
\(A,B,B^{(a)}\) and primitives for the first pairings on these
spaces. Such primitives exist and can be made unramified outside
\(\Sigma_0\) by the argument of G. Impose a Frobenius class
as above in this field, taking any lift of the prescribed data.
Chebotarev gives infinitely many \(p\). Choose \(q\ne p\) with the
same Frobenius class in this field and adjacent to \(p\).
Indeed the vertex class of \(p\) is ramified there and the field
is unramified there. Evaluation on the kernel of this field is
therefore nonzero, hence all of \(V\) by simplicity. This lets
us prescribe the off-diagonal entry at \(q\) while keeping that
Frobenius class. Chebotarev again gives infinitely many choices.
In particular \(pq\) is locally square at the old places and
is the signed product. The four graph kernels are \(P\).

\paragraph{Keeping the first forms fixed}

We spell out the local variation used here since the new primes
are transvections. For two inputs locally zero at \(p,q\),
choose \(a_1=dP\) locally for the first and let
\(d\gamma=a_1\cup a_2\). In Morgan's (3.5)--(3.6) the local
coboundary lift gives the cup of the twist character with
\(P\cup a_2+\gamma\). The latter is an unramified character.
Changing \(P\) by an invariant makes no difference since \(a_2\)
is locally trivial. The bit is its value on Frobenius since the
twist ramifies. This value agrees at \(p,q\) by matching the
Frobenius classes. More explicitly one may choose the primes
above them to have identical Frobenius elements and use the same
solution for \(P\). The terms cancel. The old local terms vanish
by squareness, and all other terms by unramifiedness. This proves
equality on the indicated inputs without assuming invertibility
of Frobenius minus one at a transvection.

Apply this to \(x,y\) on each elliptic row member to get four zero
initial bits. By G the four move together. In case (i) every
class of \(\operatorname{Sel}_2(A)\) is locally zero at both new
primes, by the description of its kernel and lifts. The two
restrictions have the same two-Selmer space and first pairing,
as we now check.

At \(p,q\) the module \(W\) is locally two copies of \(V\).
The old local Kummer condition is unramified and the new one is
the pair of ramified graph lines, transverse to it. Away from the
two primes the conditions agree. A kernel class of
\(\operatorname{Sel}_2(A^{(b)})\) is \(\iota z\) with \(z\)
unramified outside \(\Sigma_0,p,q\). Subtracting the vertex
classes of \(p,q\) with appropriate coefficients removes the
ramification and leaves a class of \(C\). There is only one
inertia coordinate at a transvection. Since \(C\) is zero locally
at both primes, the ramified graph conditions force both
coefficients to vanish by invertibility of the edge matrix.
Thus the kernel classes are locally zero and the two kernels
coincide. This kernel argument works in both cases.

In (i) the old lifts \(X,Y\) are also allowed in the new space.
Both images under \(\pi\) lie in \(P\), so the spaces agree.
The preceding variation calculation gives equality of the
first forms there. This equality persists under all admissible
\(m\) by Morgan's formula, using the same two-torsion, cocycles,
pairing and primitives, with \(m\) locally square at \(p,q\).
Consequently (V2) gives identical second sums for the two rows.
The vertex test makes the eight even patterns equiprobable.

\paragraph{Separating the second sums}

In case (ii) take a lift \(X'\) of \(x\) on \(A^{(b)}\).
Such a lift exists by (V2). Its restriction to inertia is nonzero
at \(p\) or \(q\). Otherwise it would be locally zero at both by
transversality. Then \(X+X'=\iota z\) with \(z\in C\), contradicting
\(X_p\ne0\). Choose \(h\) in that inertia group detecting \(X'\).
It fixes \(W\) and \(V\), and \(X'(h)\) is diagonal and nonzero.
It kills the evaluations of all old Selmer classes and both
kernels. For the new row its values are diagonal, since the
projected classes are in \(P\) and unramified there.

In (V1) choose \(h'\) fixing both actions, with \(x(h')=0\)
and \(y(h')\) pairing to one with the diagonal entry of \(X'(h)\).
On either restriction (V1) vanishes against the kernel, since a
kernel class evaluates diagonally at \(h'\) and to zero at \(h\).
It fixes all elliptic first forms and the old row form and flips
the reduced entry on the new row. The same calculation works for
all \(m\) since the two-Selmer spaces stay fixed. Thus the
four-term character also cancels. This gives all sixteen patterns.
The assertions about the next step follow from the four-curve
theorem.

\subsubsection{Scope}

These are proofs for fixed lists and fixed finite depths. The
rectangle constructions choose primes by Chebotarev. They make no
claim about the smallest such primes. The complete law for
arbitrary lists with noninjective vertex test is open here.
For instance on a common plane a sum over all eight corners of
a three-dimensional cube of twists evades both the total and the
vertex tests. Separate four-curve laws do not determine this
eight-term character. The arguments also leave the individual
third bits on twists by a single moving prime open.

\section{Higher reciprocity on cubes}\label{sec:cubes}

Take the first opposite pair of the 431 cycle. Multiply four disjoint
blocks of four admissible primes in all sixteen ways. If every curve
retains its Selmer plane through the first two pairings, then the
\emph{sixteen third bits sum to zero}. This is the only constraint besides
the zero at the empty product. Conditional on survival, each of the
\(2^{14}\) patterns has limiting probability \(2^{-14}\), in product
order. In particular \emph{fourteen} of the fifteen nonempty twists can
have rank zero and primary group \((\mathbb Z/8)^2\) at once. All
fifteen cannot.

The \hyperref[th:growing]{growing-dimension result}
counts the largest surviving cube both for a partition fixed in
advance and for disjoint blocks chosen after the pairings are known.

Two different principles explain the answer.

\begin{itemize}
\item Taking a difference in one direction lowers the pairing height by one.
  Full survival makes the lifts in this comparison interchangeable.
  After \(j-1\) differences only a first pairing remains.
\item On an input involving \(d\) blocks, a test at height \(t\) can be
  separated from all tests on proper subproducts when one can choose
  \(t\) distinct primes meeting every one of the \(d\) blocks. For
  constant block size \(s\) this is exactly \(d\le t\le sd\).

\end{itemize}
The first principle gives an identity on each cube. The second gives
the distribution.

\subsection{The family and the meaning of probability}

Use the notation of \hyperref[sec:prime-pairings]{Second pairings}.
Let \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\), \(V=A[2]\).
An admissible prime is positive, is one modulo eight, is a nonzero
square at each of \(431,73,79,239,743\), and makes \(X^3-X-8\)
irreducible. Denote the set by \(\mathcal U_0\). Also consider the
smaller set \(\mathcal P\) where \(B_1(p)=0\) on this plane.
These are fixed Frobenius sets of prime densities \(1/192,1/384\)
respectively, by \hyperref[th:pairgraph]{the graph count}.
We give the probabilities for both conventions.

Fix \(n\) labelled blocks, each of \(s\ge1\) distinct primes, with
no prime reused. Write \(u_i\) for the product in block \(i\),
\(m_I=\prod_{i\in I}u_i\), and \(A_I=A^{(m_I)}\) for
\(I\subseteq[n]\). The \(u_i\) are independent square classes.
We count by \(m_{[n]}\le Y\), or equivalently by the largest
conductor in the family, \(N(A)m_{[n]}^2\). One may assign any
fixed partition of the \(ns\) increasing prime positions to the
blocks, including consecutive groups, or count every labelled
partition. The primes are all in \(\mathcal U_0\) unless specified.
For a fixed partition the denominator, with prime density \(\delta\),
is asymptotic to
\[
       \frac{\delta^{ns}}{(ns-1)!}
       \frac{Y(\log\log Y)^{ns-1}}{\log Y}.
\]
This is the fixed-set count in the graph argument. Allowing all
partitions multiplies it by \((ns)!/(s!)^n\).

By the \hyperref[cor:graphsha]{graph construction}
all the two-Selmer groups are the same plane \(S\) in
\(H^1(\mathbb Q,V)\). At a new prime \(H^1(\mathbb Q_p,V)=0\)
by the three-cycle action and local duality. At the original places,
including two and infinity, the twist is locally square.
Use \hyperref[sec:secondpair]{the lifting rule}
\[
 F_t(I)=2^{t-1}\operatorname{Sel}_{2^t}(A_I),\qquad
 B_t(I)(x,y)=2^{t-1}\langle x_t,y_t\rangle_{\rm CT},\qquad
 \operatorname{rad}B_t(I)=F_{t+1}(I).
\]
Here \(x_t,y_t\) are Selmer lifts and the value is read in binary
units. A bit is the value of the alternating form on a basis of
the full plane. After the plane dies we assign no further bits.
Let \(\mathcal E_j\) mean \(F_j(I)=S\) for every \(I\), including
the empty set. Thus \(\mathcal E_1\) is automatic. The point and
torsion calculation in \hyperref[th:pairlaw]{the quadratic law}
gives a nonzero rational class on \(A\) after replacing a
nontorsion point by a primitive one. It lifts forever. Alternation on
a plane forces \(B_t(\varnothing)=0\) and full survival for all \(t\).

\subsection{A difference lowers the height}

\begin{theorem}[Higher reciprocity]\label{th:cubediff}
For any disjoint nonempty blocks as above, even of different sizes,
on \(\mathcal E_j\) the function \(I\mapsto B_j(I)\) has Boolean
degree at most \(j\). More precisely, for \(D\cap I=\varnothing\),
\(0\le |D|<j\), put \(K_D=\mathbb Q(\sqrt{u_i}:i\in D)\) and
\[
 R_D=\operatorname{Res}_{K_D/\mathbb Q}A_{K_D},\qquad
 T_D=\operatorname{Sel}_2(R_D).
\]
The two-Selmer space of \(R_D^{(m_I)}\) is \(T_D\), of dimension
\(2^{|D|}\dim S\). It survives in full through height \(j-|D|\).
With \(\pi_D:T_D\to S\) the surjective coordinate sum, its pairing
there is
\[
 B^{R_D}_{j-|D|}(I)=
 \pi_D^*\left(\sum_{J\subseteq D} B_j(I\cup J)\right).            \tag{CU1}
\]
The same result holds on a fixed higher-dimensional initial space
with all earlier forms zero, using form-valued differences.
\end{theorem}

\paragraph{Proof.}
The coefficient module for \(R_D[2]\) is \(V\) tensored with a
regular permutation module of an elementary abelian two-group.
Its augmentation filtration refines to copies of \(V\). Hence it has
no global invariants and zero local \(H^1\) at all admissible
primes, including primes dividing the defining blocks. All the
two-Selmer spaces in the statement are consequently fixed. The
geometric product polarisation and sum of origin divisors descend.
The lifting rule applies to these varieties as well.

Suppose at one step the variety is \(B=R_D\), the current height
is \(k\ge2\), and \(a=u_i\) is a new direction. Suppress a common
remaining twist. Assume both \(B,B^{(a)}\) retain their whole
two-Selmer space \(T\) through \(k\). Pass to
\(R=\operatorname{Res}_{\mathbb Q(\sqrt a)/\mathbb Q}B_{\mathbb Q(\sqrt a)}\).
Write \(T'\) for its two-Selmer space. We claim
\[
  0\longrightarrow T\xrightarrow{\Delta} T'
        \xrightarrow{\pi} T\longrightarrow0,\qquad
  F_{k-1}(R)=T',\qquad
  B^R_{k-1}=\pi^*(B^B_k+B^{B^{(a)}}_k).                       \tag{CU2}
\]
In the residual sequence the maps are diagonal and sum. There are
no invariants in the quotient, so the diagonal is injective on
cohomology. For the middle kernel its unique preimage is Selmer.
At the original places the quadratic extension splits. At the
added primes there is local vanishing. Elsewhere inertia acts
trivially on the residual sequence, so restriction to inertia
detects the unramified condition also on the preimage.

For the other assertions take paired \(2^k\)-Selmer lifts \(v\)
of \((x,x)\), for every \(x\in T\), and use
\[
 \phi:B\times B^{(a)}\longrightarrow R,\qquad
       (P,Q)\longmapsto(P+Q,P-Q).
\]
In geometric coordinates \(\phi^\dagger\phi=[2]\). The image of
\(v\) in the infinite Selmer group is killed by \(2^{k-1}\)
since \(\phi\) kills the diagonal on two-torsion. Finite Selmer
identifies with the corresponding torsion in infinite Selmer by
absence of global invariants. Thus \(X=2^{k-2}\phi v\in F_{k-1}(R)\)
and \(\phi^\dagger X=(x,x)\), so \(\pi X=x\). The entire diagonal
also belongs to \(F_{k-1}(R)\), by functoriality of the inclusion
\(B\to R\) on lifts. This proves surjectivity and full survival.

For paired lifts \(v,w\) naturality gives
\(2^{k-2}\langle\phi v,\phi w\rangle=2^{k-1}\langle v,w\rangle\).
Every diagonal element pairs to zero against \(T'\) since the
adjoint of the inclusion is trace and \(B^B_{k-1}=0\). Thus the
calculation on these lifts proves (CU2) on \emph{all} of \(T'\).
This uses \href{https://arxiv.org/pdf/2103.08530v3\#page=5}{Morgan--Smith, Theorem 1.3(ii) and Example 1.4}
as in \hyperref[th:secondpair]{the comparison in Theorem H}.
The full-survival assumption is what removes the need to choose
orthogonal representatives in that comparison.

Iterate (CU2). The fields are disjoint in the successive quadratic
directions, the traces compose, and induction gives (CU1).
For \(|D|=j-1\) we have a \emph{first} pairing on fixed inputs. Its
change is additive in the remaining blocks. Here the local
qualification in \href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
matters. Take a cup primitive \(\gamma\) for inputs \(x,y\)
unramified outside the original and defining primes, removing
extraneous odd inertia by quadratic characters as in Theorem G.
At an original place the twisting character is trivial. At a
defining prime the character can be unramified nontrivial. Write
\(x=dP\) locally by vanishing and use the coboundary lift of
\(1\otimes P\) in Morgan's (3.5)--(3.6). The contribution is
\(\operatorname{inv}_v(\chi\cup(P\cup y+\gamma))\), linear in
\(\chi\). At each new ramified prime Frobenius minus one is
invertible by the filtration and the contribution is the fixed
single-prime reading of that proposition. This gives additivity
including the previously introduced bad places. Two more
differences therefore vanish. Pullback by \(\pi_D\) is injective,
so all differences of order \(j+1\) vanish. This includes \(j=1\)
with no restrictions of scalars. Boolean inversion proves the claim.

\subsubsection{The fourth difference}

Write \(\Delta_i b(I)=b(I\cup\{i\})+b(I)\) for \(i\notin I\).
For \(n=4\), \(j=3\), apply (CU1) with \(D=\{1,2\}\).
The auxiliary space has dimension eight. On any two fixed lifts
of the original basis its first bits at \(1,u_3,u_4,u_3u_4\)
are \(c,c+v,c+w,c+v+w\). Thus
\[
         \bigoplus_{I\subseteq[4]} B_3(I)
            =\Delta_4\Delta_3\Delta_2\Delta_1 B_3(\varnothing)=0 .
\]
This proves the test on the actual pairings, with no density
exception. It uses full survival even at the last corner.

\subsection{The distribution in product order}

Put \(m_t=\sum_{d=1}^{\min(t,n)}\binom nd\). The binary coefficient
at \(D\ne\varnothing\) is
\[
 c_{D,t}=\sum_{I\subseteq D} B_t(I).
\]
On \(\mathcal E_t\) one has
\(B_t(I)=\sum_{\varnothing\ne D\subseteq I,\ |D|\le t}c_{D,t}\).

\begin{theorem}[Uniform coefficients]\label{th:uniformcube}
For any fixed \(j\ge1\) and \(s\ge j\), in the \(\mathcal U_0\)
population,
\[
 \Pr(\mathcal E_j)\ \longrightarrow\
       2^{-\sum_{t=1}^{j-1}m_t},\qquad
 \Pr((c_{D,j})_{1\le |D|\le j}=v\mid\mathcal E_j)\
       \longrightarrow 2^{-m_j}                               \tag{CU3}
\]
for every word \(v\). In the \(\mathcal P\) population all first
bits vanish. For \(j\ge2\) start the exponent sum at \(t=2\)
and keep the same conditional law. The survival formula alone
requires only \(s\ge j-1\).

Consequently for any list of subproducts the incidence matrix
with entries \(\mathbf1_{D\subseteq I}\), \(1\le |D|\le j\),
gives the exact limiting support and law. The image is the support,
each value has probability two to the negative rank, and the left
kernel gives every linear relation. There is no additional exclusion
even of a single polynomial. In particular these are all universal
relations in the stated range of block sizes.
\end{theorem}

\subsubsection{The estimate on one subset}

Write \(d=|I|\ge1\). On the twist by \(m_I\) put
\[
 f_{I,t}=\mathbf1_{F_t(I)=S}\,(-1)^{B_t(I)}
\]
with value zero when the bit is unavailable. For each
\(d\le t\le sd\) the mean of this function times \emph{any product}
of bounded functions of the primes on subsets \(J\) not containing
\(I\) is \(o(1)\). Take a bounded number of weights, of modulus
at most one, allowed to depend on \(Y\). In the \(\mathcal P\)
population use this only for \(t\ge2\).

Here are the analytic inputs and the uniformity needed for this
assertion. First count the \(b=sd\) primes of \(I\) alone, in
their inherited order, with cutoff \(X\) on their product. A
weight on a proper subset of the blocks omits every prime of
at least one block. Among the \(b\) prime positions choose \(t\)
active ones meeting every block, including the largest position.
This is possible also at \(t=d\). Each weight can be assigned
to one active position it omits. Multiply together the weights
assigned to the same position. For \(t\ge2\) we may also impose
\(\mathcal P\) instead of \(\mathcal U_0\) by single-prime
indicators, each assigned to another position.

We use the box estimate of \hyperref[sup:fixedcount]{P14, One small prime for each reduction}
in the proof of \hyperref[th:secondpair]{Theorem H}.
The multiplicative-weight assertion alone would not suffice.
Specifically, in a box of disjoint ordered small prime intervals
and one independent large prime range, freeze the \(b-t\) inactive
small primes. For a character at height \(t\) nontrivial on the
simultaneous translations, with the earlier history prescribed,
the normalised sum against
\(\prod_{\nu=1}^t w_\nu(\mathbf p_{\widehat\nu})\)
is \(o(1)\) uniformly. Our one remaining plane has nonzero
exterior square, and the indicator in \(f_{I,t}\) prescribes
exactly the zero earlier history.

We apply the estimate first on boxes of primes, lowering the
height one step at a time, and then sum over boxes.

\begin{enumerate}
\item \emph{Height one.} For the unweighted first step with no frozen primes use
   \hyperref[th:jointpair]{Theorem G}.
   In the uniform box argument there can also be frozen primes,
   paired comparison primes and auxiliary restrictions. These
   are exactly the moving lists of P14. All frozen twists are
   locally square at the original places. The extra local terms
   use only quadratic labels by the coboundary calculation above.
   The final prime estimate there uses the nested commutator on
   the full set of comparison indices and the two conjugate-class
   estimates of \href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf\#page=6}{Thorner--Zaman, Theorems 1.4 and 3.1}.
   The element changing the sign fixes quadratic labels and kills
   the input cocycles. P14 checks cancellation of a possible
   exceptional term. Its bounded-degree fields have log discriminant
   \(O_b(1+\log Z)\), \(Z=X^{1/\log\log X}\).
\item \emph{Induction.} At height \(t>1\), Cauchy--Schwarz in the other positions removes
   the first weight. Expanding in the first position gives a diagonal
   of cost at most the reciprocal of its prime count. Off the
   diagonal replace the two values by one comparison pair.
   Their sign product is a height-\((t-1)\) test on a restriction,
   with the old factors kept for the two history indicators.
   The full translation on the enlarged list preserves those
   indicators and reverses the character. This is the orthogonal
   comparison of H, with its zero extension when lifts fail.
   Each surviving weight still omits its assigned position. Thus
   the induction costs no division by a history probability.
\item \emph{The product cutoff.} Let the \(b-1\) small primes run
   in disjoint geometric intervals of ratio \(1+\epsilon\)
   between \(\log X\) and \(Z\), taking the large prime last.
   The omitted tuples have negligible relative mass by the
   harmonic count of P14. On a box replace the last cutoff by
   its minimum. The relative loss is \(O_b(\epsilon)+o(1)\)
   by the prime number theorem in the fixed set. Uniform bounds
   on the other weights suffice. Sum the boxes, then let
   \(\epsilon\) tend to zero. At \(b=1\) use the ordinary prime
   count. The resulting signed sum is \(o(N_b(X))\) uniformly,
   where \(N_b\) denotes the increasing \(b\)-tuple count.

\end{enumerate}
Finally fix the primes \emph{outside} \(I\), of product \(a\).
The remaining cutoff is \(X=Y/a\). Every other weight now omits
a block of \(I\). Ordering relative to the outside primes imposes
only individual intervals. For \(t\ge2\) absorb these as additional
weights. At \(t=1\), \(I\) is one block and the remaining weights
are constant. The same small-prime boxes work by discarding boxes
crossing a fixed interval endpoint, of bounded harmonic mass.
For the largest prime subtract two cutoffs. A cutoff below
\(\sqrt X\) is negligible, and for larger cutoffs the same final
prime bound holds, since \(\log Z=o(\log\sqrt X)\). Equivalently
at \(t=1\) use additivity of first changes and the prime number
theorem for the two fixed first colours of the largest prime.
This covers also \(b=1\).

Summing the unsigned \(N_b(Y/a)\) over the frozen tuples costs
\(O(N_{ns}(Y))\). Indeed, even allowing coincidences this counts
products of \(ns\) primes with boundedly many decompositions.
For products above \(\sqrt Y\) count a largest prime last using
the prime upper bound, and sum the other reciprocal weights.
Smaller products cost \(O_{ns}(\sqrt Y)\). For \(Y/a\) bounded
the \(b\) free primes have finitely many choices and the
\(ns-b\) remaining primes give negligible mass. First taking a
large fixed lower cutoff on \(Y/a\), then sending it to infinity,
proves the asserted mean. In particular one need not assume
that the largest prime of the entire tuple is in the tested subset.

\subsubsection{From the estimate to a joint law}

On \(\mathcal E_t\), the values at nonempty subsets of size at
most \(t\) and the coefficients of degree at most \(t\) determine
one another by a triangular binary change of coordinates. We
count \emph{values} first. Impose \(\mathcal E_j\) and prescribe
these values at height \(j\). Process subsets in decreasing
order of cardinality. A subset \(I\) of size \(d\le j\) asks for
zero bits through \(j-1\), followed by one specified bit at \(j\).
There are no tests on larger subsets. Indeed to get
\(\mathcal E_{t+1}\) from \(\mathcal E_t\) one need only require zero
at sizes through \(t\), by higher reciprocity. This proves the
equivalence of the tests inductively starting at \(t=1\).

At the current \(I\), all remaining factors apart from its own
test omit a block of \(I\). For any requested bit \(b'\) use
\[
 \mathbf1_{F_t(I)=S,\ B_t(I)=b'}
    =\tfrac12\mathbf1_{F_t(I)=S}+\tfrac12(-1)^{b'} f_{I,t}.     \tag{CU4}
\]
The second term costs \(o(1)\) in the original average. The
first drops one requirement and supplies the factor \(1/2\).
Continue down to \(t=d\). The remaining requirement \(F_d(I)=S\)
is automatic in the presence of the proper-subset requirements.
Indeed at any earlier step \(v<d\), once all vertices of this
face survive to \(v\), the \(v\)-th polynomial on the face vanishes
on every proper subset. Its degree is less than \(d\), so it
vanishes on \(I\) too. Induct from \(v=1\). For \(\mathcal P\)
stop at \(t=\max(d,2)\) since the first form is already zero.
This reasoning never assigns an arbitrary bit to a dead plane.

Thus each \(I\) costs \(j-d+1\) fair bits in the first population,
with one saved for a singleton in the second. Summing by height
and dividing by the survival probability gives (CU3). The proof
for survival alone ends at \(j-1\).

\subsubsection{Exactly what fixed block size gives}

There is a useful stronger version when \(s<j\). Set
\(d_0=\lceil j/s\rceil\). For \(j\ge2\) and either population,
keep all coefficients with \(d_0\le |D|\le j\). Write \(M\)
for their number. For any event \(W\) depending on the primes
in the smaller subsets \emph{through a product of boundedly many
indicators, one per subset} of size less than \(d_0\), one has
\[
 \Pr_Y(\mathcal E_j,W,\text{kept coefficients}=v)
        = 2^{-M}\Pr_Y(\mathcal E_j,W)+o(1).                   \tag{CU5}
\]
Indeed process the large subsets as above and leave all smaller
requirements in the weights. For prescribed coefficients expand
over the finitely many possible smaller height-\(j\) values.
Each specification of the smaller values simply translates the
triangular change of variables. For survival alone the same
elimination stops a step earlier on each large subset. If a
size-\(j\) test was removed, survival on that subset was already
automatic from its proper subsets.

In particular \emph{the homogeneous degree-\(j\) coefficients} are
independently fair on every survival event of positive lower
density, for every fixed \(s\ge1\). For \(s=4\) this gives a
conditional law without further assumptions through \(j=5\).
At five the singleton fifth bits are outside the estimate. At
six even the frequency of the conditioning event involves those
bits. Formula (CU5) has an absolute error before conditioning and
does not assert a relative estimate for a rare event. Taking
\(s\ge j\) gives the full law at arbitrary height without that issue.

\subsubsection{Arbitrary height with four-prime directions and a moving base}

A common twist can supply all the extra primes. This changes
the experiment, since the base curve now varies as well. Choose
\(b\ge1\) additional admissible primes, the \emph{smallest} \(b\)
positions in product order, and let \(v\) be their product.
Use a fixed partition into \(n\) blocks of size \(s\) on the
other positions. Count with \(v m_{[n]}\le Y\). Put
\(B_t^v(I)=B_t(v m_I)\) in twist notation and let
\(\mathcal E_j^v\) refer only to these translated vertices.

For every \(j\le b\), even with \(s=4\) or \(s=1\), (CU3) holds
with \(m_t\) replaced by \(1+m_t\) and \emph{including the constant
coefficient}. The first bit is again identically zero for
primes in \(\mathcal P\), with the same omission of the first
stage. Thus one may also prescribe zero at the translated origin
at height \(j\) and retain the full nonconstant law.

To prove this, use (CU2) with the common twist included. At primes
of \(v\) the local cohomology still vanishes, and the extra
term in the first variation is linear just as at a defining
prime. Hence the degree bound holds on this face without any
condition on the opposite face. Now include the empty subset
in decreasing-subset elimination. At \(I\) of size \(d>0\),
each remaining weight may depend on \emph{all} the primes of \(v\),
but it misses at least one of the \(d\) other blocks. For
\(d\le t\le b+sd\) choose a prime in each of these blocks,
including the largest prime of \(v m_I\), and fill out the
\(t\) active positions arbitrarily from \(v m_I\). The choice
of the smallest positions for \(v\) guarantees that the largest
is available even at \(t=d\). The box estimate applies unchanged.
At \(I=\varnothing\) there is just the single twist by \(v\)
and heights \(1\) through \(b\) are available. At \(t=1,d=1\)
any remaining weight on \(v\) omits the largest prime, so use
the same two-colour argument as before.

\subsection{Simultaneous primary groups over the rationals}

Write \(h_I\) for the first nonzero bit at a vertex, allowing
infinity. If \(h_I=h<\infty\), then
\[
  \operatorname{rank}A_I(\mathbb Q)=0,\qquad
  \Sha(A_I/\mathbb Q)[2^\infty]\simeq(\mathbb Z/2^h)^2 .          \tag{CU6}
\]
Indeed the successive residual images have dimension two through
height \(h\) and zero thereafter. They count the cyclic summands
of length at least that height, including any divisible part.
The infinite Selmer group is therefore finite of the displayed
type. Apply Kummer. No central value or finiteness conjecture is
used. At the empty vertex we always have \(h_\varnothing=\infty\).

\begin{corollary}[Simultaneous prescription]\label{th:cubeprimary}
Assume \(2\le n\le s\). Choose any collection \(\mathcal L\) of
nonempty subsets of \([n]\) and prescribe integers \(h_I^*\) with
\[
                    n\le h_I^*\le s|I|\qquad(I\in\mathcal L).
\]
Require \(\mathcal E_n\) and \(h_I=h_I^*\) on the chosen subsets.
The limiting probability in the full admissible population is
\[
    2^{-\sum_{t=1}^{n-1}m_t-\sum_{I\in\mathcal L}(h_I^*-n+1)} .  \tag{CU7}
\]
In the \(\mathcal P\) population omit \(m_1\). This allows \emph{all}
nonempty vertices at once. In particular for a common prescribed
height \(h\) and \(s\ge h\), simultaneous first failure at \(h\)
on every nonempty vertex is possible exactly when \(h\ge n\)
in the full admissible population.
\end{corollary}

\paragraph{Proof.}
In the decreasing-subset elimination, first use (CU4) at each selected
\(I\) down from its own height through \(n\), before removing its
survival requirements below \(n\). Every other remaining test
still omits a block and all these additional heights are in
\([|I|,s|I|]\). This gives (CU7). For necessity, a bit which is
one exactly away from the origin has Boolean polynomial
\(1+\prod_{i=1}^n(1+x_i)\), of degree \(n\).

More generally, on \(\mathcal E_j\) for \(n>j\), at least
\(2^{n-j}-1\) nonempty twists must lift further. Indeed \(1+B_j\)
is one at the origin. Choose a highest monomial, of degree \(d\le j\).
On fixing the other coordinates, the sum on each resulting
\(d\)-dimensional face is one. Hence there are at least
\(2^{n-d}\) zeros of \(B_j\), including the origin. Equality
in the claimed bound is attained with positive conditional
probability for \(s\ge j\), by taking
\(B_j=1+\prod_{i=1}^{j}(1+x_i)\) in (CU3). Thus the sharp maximum
number of simultaneous height-\(j\) failures is
\(2^n-2^{n-j}\).

There is also a version of (CU7) for a moving base which allows
the directions to contain just one prime each. Use the positions
and cutoff of the \hyperref[th:uniformcube]{translated cube}
with \(b\ge n\). Prescribe a first failure \(a_I\) at \emph{every}
translated vertex, including the origin, subject to
\(n\le a_I\le b+s|I|\). In the full population the probability
tends to
\[
        2^{-\sum_{I\subseteq[n]}(a_I-\max(1,|I|)+1)}.          \tag{CU7a}
\]
Indeed the translated estimate removes one test per height from
\(a_I\) down through \(\max(1,|I|)\) at each subset. All lower
steps on that subset follow from the proper subsets, which are
still required to vanish below \(n\). This only uses a degree
bound on faces where all earlier forms vanish.

\subsubsection{The sixteen vertices}

Take \(s=n=4\). The first two layers have respectively four
and ten independent entries on the all-surviving branch. Thus
\(\mathcal E_3\) has relative density \(2^{-14}\), or \(2^{-10}\)
for primes in \(\mathcal P\). Given that event, the third bit is
\[
 \sum_i a_i x_i+\sum_{i<j} b_{ij}x_i x_j+
              \sum_{i<j<k}c_{ijk}x_i x_j x_k .
\]
All fourteen coefficients are independent fair bits. Equivalently
the support on the fifteen nonempty vertices is a uniform even
subset. Its size \(w\) has probability \(\binom{15}{w}/2^{14}\)
for \(w\) even.

One can also stop \emph{all} the remaining nonempty vertices at the
very next step. For a prescribed subset \(Z\) of nonempty vertices
ask for (CU6) at height four on \(Z\) and height three elsewhere.
Given \(\mathcal E_3\) the limiting probability is
\[
             \begin{cases}
              2^{-14-|Z|} & |Z|\ \text{odd},\\
              0 & |Z|\ \text{even}.
             \end{cases}                                      \tag{CU8}
\]
To see this, eliminate the largest subsets first as above,
removing a fourth test by (CU4) wherever requested. At the
four-element subset keep only the third value forced by the
proper subsets and the fourth-difference identity. If it is
inconsistent, the event is empty. Otherwise its prescribed
history through three is automatic on the remaining event.
The other third entries give the fourteen free bits. This
proves (CU8) even when the sole height-four vertex is the full set.
For any specified singleton \(Z\) the unconditional density
in the full population is \(2^{-29}\).

\subsection{Two relaxed primes}\label{sec:relaxed}

The bits on a plane can be read from a single integral function,
even if the rational Selmer groups at some corners have positive
corank. We give the construction before allowing prime supports to
overlap. Put \(A=[1,-1,1,-9,-8]^{(-17447)}\).

\begin{lemma}[A common matrix for the lifting tests]\label{lem:commonmatrix}
Take \(T=A\) or \(A^{(19417)}\). Let \(G\) be the Galois group
of a finite multiquadratic field generated by square roots of
products of admissible primes as in Section~\ref{sec:cubes},
omitting \(19417\) in the second case. Suppose that the first
pairing vanishes for each character. For \(h\ge4\), relaxing at
two split test primes gives a two by two matrix \(L\) over
\((\Z/2^h)[G]\). Its evaluations give the corresponding rational
matrices. For \(2\le j\le h-2\), if the plane survives to height
\(j\) at \(\chi\), then
\[
  2^j\mid\chi(L_{12}),\qquad
  2^{-j}\chi(L_{12})\bmod 2=B_j(\chi).
\]
No finiteness hypothesis on the other twists is required.
\end{lemma}

\begin{proof}
Choose two good test primes splitting completely in the enlarged
multiquadratic field. Require Frobenius on \(T[2^h]\) conjugate to
the unipotent matrix with upper entry one and require the two
unramified residual evaluations to be coordinates on the common
Selmer plane. Here are details of compatibility. The discriminant at 431 has valuation one and the reduction
is multiplicative. Over an unramified extension its nonsingular
special fibre is a split torus. Its points of order \(2^h\) lift
to points of the same order over an unramified extension by
smooth lifting and unique division by \(2^h\) in the formal group.
Inertia therefore fixes a primitive vector and has determinant
one by the Weil pairing. It acts nontrivially modulo two, since
the quadratic sign field has discriminant \(-431\). Thus an
inertia element has unit upper entry, which can be scaled to
one. It fixes the multiquadratic field. The two
vertex classes of Section~\ref{intro:cycle}
are ramified separately at 73 and 239. On the Tate module
inertia at either of these acts by scalars, since the original
curve has good reduction there. A commutator with an element
acting by a three-cycle on \(V=T[2]\) thus fixes \(T[2^h]\) and
the multiquadratic field. On the two cocycles its evaluation is
zero on the other coordinate and \(1-\sigma\) times the nonzero
inertia value on this one, for a three-cycle \(\sigma\).
Conjugates span the full binary plane in that coordinate.
Multiplying the element at 431 by such elements prescribes both
evaluations in \(V/(\mathrm{Frob}-1)V\). Apply Chebotarev to the
joint finite field. All the indicated requirements are invariant
under conjugacy.

At either prime and any \(m\le h\), local \(H^1(T[2^m])\) is free
of rank two over \(\Z/2^m\). The unramified line is the
Frobenius cokernel and the inertia quotient the kernel of
\(\mathrm{Frob}-\ell\), where \(\ell\equiv1\bmod 2^h\) is the
prime. Both are free lines by the chosen matrix. The first is
the Kummer condition. Take a generator and a complementary
generator dual to it for local Tate duality, transporting these
choices to the split places and the twists. They can be used
compatibly at all precisions by taking Frobenius and tame inertia
values in the unramified module. The local form from the Weil
pairing is symmetric and the unramified line is isotropic.

Relax the Kummer conditions at these primes, keeping the others,
over the enlarged field. Projection onto the \emph{unramified
coordinates} is an isomorphism. First check injectivity modulo
two. Over the rationals the two original Selmer classes already
span the unramified coordinates. By reciprocity they force both
complementary coordinates of any relaxed class to vanish.
Thus the relaxed space there is the original plane. Upstairs
a nonzero kernel would have a nonzero invariant, since \(G\)
is a two-group. This descends to a rational relaxed class by
inflation--restriction. Indeed there are no global invariants
on \(V\), the original places split, all added three-cycle
places have zero local cohomology and elsewhere the unramified
test descends on inertia. This contradicts rational injectivity.

At precision \(2^m\) a nonzero kernel would contain an element
of order two. Such an element comes from the binary relaxed
space by the Kummer sequences and absence of global two-torsion.
At the relaxed places inclusion multiplies the coordinates by
\(2^{m-1}\), proving injectivity. Finally the image of relaxed
localisation is its own orthogonal complement in the sum of
the test planes. Indeed prescribe a tuple there and use
finite Poitou--Tate duality \cite[(3.7)]{IV-MSct}
with zero conditions there and self-dual Kummer conditions
elsewhere. The dual Selmer group is precisely the relaxed space.
This gives the required order, proving surjectivity.

At a shared ramified prime the residue degree is one or two.
The three-cycle still has no fixed vector after squaring, so the
vanishing used above also holds for overlapping supports.

At precision \(2^h\) the complementary coordinates are consequently
a two by two matrix \(L\) on the unramified coordinates over the
group ring. It reduces at all lower precisions. Its signed
specialisation is exactly the rational matrix for that character.
Indeed the rational relaxed space has the same graph description
by the preceding argument. Restrict its classes, using the twist
isomorphism. Their split coordinates are signed diagonal vectors.
The group ring acts on these by evaluation, and the coordinate
at the identity recovers the original vector. This argument
does not divide by the group order.

Write \(L_\chi\) for a rational matrix. Its kernel at precision
\(2^j\) is \(2^j\)-Selmer. Full survival to height \(j\) gives
two lifts with independent reductions, so \(2^j\mid L_\chi\).
The kernel of \(L_\chi/2^j\bmod2\) is exactly the next surviving
space. By alternation and the lifting rule in Section~\ref{sec:cubes}
this matrix is either zero or invertible. Moreover its diagonal
is zero. Orthogonality of the local graph gives
\[
 L_\chi+L_\chi^t+L_\chi^t C L_\chi=0\pmod {2^h}
\]
for the form \(C\) on the complementary generators. The diagonal
implies the assertion since \(2j\ge j+2\) and \(j+2\le h\).
Hence either off-diagonal entry reads exactly the bit in the lemma.

\end{proof}

\section{Reciprocity with overlapping prime supports}\label{sec:overlap}

Write each admissible squareclass as a binary vector. Multiplying
two directions now cancels the primes common to them. We first prove
that the pairing identities survive this cancellation. We count the
resulting subspaces in Section~\ref{sec:linear}.

\subsection{The family and the meaning of survival}

As in \hyperref[sec:cubes]{the disjoint cube theorem},
use primes in \(\mathcal U_0\), congruent to one modulo eight,
nonzero squares at \(431,73,79,239,743\), with \(X^3-X-8\)
irreducible modulo the prime. For \(x\in V=\mathbb F_2^k\) let
\(A_x\) be the twist by \(\prod_i p_i^{x_i}\). The two-Selmer groups
are one fixed plane \(S\). Put
\[
 F_t(x)=2^{t-1}\operatorname{Sel}_{2^t}(A_x)\subset S .
\]
On \(F_t(x)=S\) let \(B_t(x)\) be the bit of the alternating
lifting pairing on a basis. Its radical is \(F_{t+1}(x)\). We say
that \(x\) passes through \(j\) if \(F_{j+1}(x)=S\), equivalently
the successive bits \(B_1,\ldots,B_j\) all vanish. Later bits are
undefined after a failure. The origin passes at every height by
\hyperref[sec:cubes]{the rational point and alternation}.
The first bit is linear. Write \(K=\ker B_1\) and
\(\mathcal P=\{p\in\mathcal U_0:B_1(p)=0\}\).
Let \(M_j\) be the maximum dimension of a \emph{linear} subspace
passing through \(j\), including all of its \(2^{M_j}\) twists.
The arithmetic domain throughout is the span of admissible primes.
Arbitrary squareclasses outside this span need not even preserve \(S\).

\subsection{Reciprocity on every subspace}

\begin{theorem}[Overlap reciprocity]\label{th:overlap-reciprocity}
For any independent directions, with no restriction on common prime
factors, the restriction-of-scalars identity (CU1) of
\hyperref[sec:cubes]{higher reciprocity}
holds on full earlier survival. On every affine subspace with
\(F_t=S\) everywhere, \(B_t\) is a Boolean polynomial of degree at
most \(t\). In particular all fourth differences of the third bit
are zero on \emph{every} subspace that passes through two. For a fixed
precision \(j\ge2\) there is one integral function on \(K\)
\[
 a(x)=\sum_{g\in K^\vee}c_g(-1)^{g(x)}\pmod {2^{j+2}},
 \qquad
 B_t(x)=2^{-t}a(x)\bmod 2\quad(2\le t\le j,\ F_t(x)=S).       \tag{OC1}
\]
The indicated divisions are exact. Passing through \(j\) on \(K\)
is equivalent to \(a(x)=0\bmod 2^{j+1}\).
\end{theorem}

\paragraph{Proof.}
For the trace identity take the multiquadratic field generated by
the directions in \(D\), \(|D|<t\). On the two-Selmer space of the
Weil restriction the height \(t-|D|\) form is the pullback by
coordinate sum of the sum of the \(2^{|D|}\) height \(t\) forms in
those directions. Indeed the diagonal and sum sequence in
\hyperref[sec:cubes]{(CU2) of the cube proof}
uses a quadratic extension at each step. Squareclass independence
gives exactly this, even at shared ramification. At every prime in
the union of the supports the residual module of the restriction
has a filtration by \(A[2]\), which has zero local cohomology in
degrees zero through two there. This includes a prime ramifying in
both the previous field and the next direction. At original places
all directions split and elsewhere the good unramified test applies.
These are all the local checks for the exact sequence. The isogeny
\((P,Q)\mapsto(P+Q,P-Q)\), its adjoint and the full-survival argument
in that proof are unchanged. They give surjectivity of coordinate
sum, dimension \(2^{|D|}\dim S\) and the asserted pullback. The
same reasoning works with a common admissible translate.

For clarity, the last first-form step also works for overlapping
supports. In \href{https://arxiv.org/pdf/2309.02374\#page=11}{Morgan, Proposition 3.3, equations (3.5)--(3.6)}
the proposition itself requires local triviality at the excluded
places. At an admissible place already in the conductor use its
proof instead. For inputs \(u,v\) and cup primitive \(\gamma\),
write \(u=dP\) locally by vanishing. Use the zero-class lift
\(d(1\otimes P)\). Subtracting it from \(1\otimes u\) gives the
diagonal of \(\chi\cup P\), also for ramified \(\chi\), so the term
is \(\operatorname{inv}(\chi\cup(P\cup v+\gamma))\).
It is linear in the twisting character. One can include the whole
finite union in the excluded set, clearing any extraneous odd
ramification of the primitive as in the cube proof. All original
terms vanish by splitting. This proves first-form additivity in
the remaining directions. Two further differences after \(t-1\)
restrictions give zero, and pullback is injective. This argument
also gives the form-valued extension under the same local vanishing,
splitting and full-survival hypotheses as in the cube proof.

For the integral refinement take \(T=A\) and \(h=j+2\) in
Lemma~\ref{lem:commonmatrix} on the field cut out by \(K\).
Its Galois group is \(K^\vee\). Evaluation of \(a=L_{12}\)
gives (OC1). The first nonzero bit through \(j\), if any, occurs
precisely at the valuation of the corresponding evaluation.

In particular, writing \(\Delta_v a(x)=a(x+v)-a(x)\), each
difference contributes a factor \(-2g(v)\) on the \(g\)-summand.
On a surviving affine space divide by \(2^t\) and reduce modulo
two. All differences of order \(t+1\) vanish, another proof of
the polynomial assertion. There is no need to assign artificial
bits to twists outside the space. \(\square\)

\division{II}{Arithmetic randomness}
\section{Growing Selmer graphs}\label{sec:growing}

In conductor order the largest set of primes on which all pair twists
lift to 8-Selmer has size \((2+o_{\Pr}(1))\log_2 k\). This holds
even for the typical number \(k\) of prime factors, where the full
labelled graph \emph{does not} approach a uniform random graph. The key
is to keep the actual small prime data and randomise the other edges.

Allowing a direction to use a product of primes changes the scale.
If the supports can be chosen freely but must be disjoint, the
largest number of directions on which \emph{all} subproducts lift to
8-Selmer is asymptotic in probability to \(\sqrt{k\log_2 k}\).
The \hyperref[th:largest]{higher law} uses
matchings to count how many tests two candidate cubes can share.

\subsection{Population and scales}

Use the \hyperref[sec:prime-pairings]{first opposite pair}
of the 431 cycle. On \(A=[1,-1,1,-9,-8]^{(-17447)}\) the common
two-Selmer space is a plane. In \(\mathcal U_0\) take primes congruent
to one modulo eight, nonzero squares at \(431,73,79,239,743\), with
\(x^3-x-8\) irreducible. In \(\mathcal P\) impose also \(B_1(p)=0\).
These are fixed Frobenius sets of densities \(1/192,1/384\).
The \(t\)-th alternating bit is defined while both classes lift
to \(2^t\)-Selmer. Vanishing means both lift one step further.
The empty product survives forever. We use the
\hyperref[th:secondpair]{marked comparison}
and \hyperref[th:cubediff]{cube reciprocity}
with these conventions.

Unless specified, sample uniformly
\[
 p_1<\cdots<p_k,\qquad p_i\in\mathcal P,\qquad n=\prod p_i\le X.
\]
The largest conductor is \(N(A)n^2\). Put \(L=\log\log X\), with
natural logs unless a base is indicated. The labels are \emph{increasing
prime positions}. Write
\[
 t_i=B_2(p_i),\qquad e_{ij}=B_2(p_i p_j),\qquad
 (-1)^{l_{ij}}=(p_i/p_j).
\]
Thus a zero of \(e\) is a surviving pair. The labels \(t_i\) have
unknown distribution. At no point do we replace them by fair bits.

\begin{theorem}[Growing graphs]\label{th:growing} Fix \(C>0\). For \(2\le k\le CL\)
and \(1\le v\le\log L\), the joint law of \((t,e,l)\) is within
\[
 \boxed{\quad O_C\left(e^{-v}+
 \frac{k}{L}\big[1+\log(2+\log(k+1)+v)\big]\right) \quad}       \tag{GR1}
\]
in total variation of the actual vertex law times two independent
\(G(k,1/2)\) graphs. In particular at \(k=\lfloor L^{1/4}\rfloor\)
the discrepancy \emph{for every event} is
\(O(L^{-3/4}(1+\log\log L))\). This is an absolute error,
with implied constants depending on the fixed family. It gives
no relative estimate for each exponentially rare graph.

For \(k\to\infty\), \(k\le CL\), let
\(h=\lceil H_C(1+\log\log(k+3))\rceil\) with \(H_C\) sufficiently
large. Keep the labels and \emph{all edges touching the first \(h\)
vertices}. Replacing the two graphs on the remaining vertices by
independent uniform graphs, independent also of everything kept,
costs \(o(1)\) in total variation. Both assertions allow arbitrary
additional fixed finite-alphabet labels at individual primes, with
constants depending on alphabet size.
\end{theorem}

\subsubsection{Counting products}

Here and below implied constants may depend on fixed block size and
height. For either prime set of density \(\delta\), put \(M=\delta L\).
For \(1\le k\le CL\) the number of tuples satisfies
\[
 N_k(X)\asymp_C \frac{X}{\log X}\frac{M^{k-1}}{(k-1)!}.       \tag{GR2}
\]
The fixed-field prime theorem gives reciprocal mass \(\delta L+O(1)\)
by partial summation, and positive density in dyadic intervals.
For the upper bound count \(n\le\sqrt X\) trivially. For the rest
weight by \(\log n=\sum_{p\mid n}\log p\), sum one distinguished
prime by \(\sum_{p\le Y}\log p\ll Y\), then sum the reciprocals of
the other \(k-1\) primes. This gives
\(O(X(M+O(1))^{k-1}/((k-1)!\log X))\) for the large products
even without the restriction on \(k\).

For the lower bound draw \(k-1\) primes independently with weights
\(1/p\) in \([P_0,X^\eta]\) in the set. Their mass is \(M+O_{C}(1)\)
for fixed choices. The union bound for collisions is at most
\(\binom{k-1}2\sum_{p>P_0-1}p^{-2}/(M+O_C(1))^2<1/4\)
for sufficiently large \(P_0\). The expected log product is
\(O_C(\eta\log X)\). Take \(\eta<1/4\) sufficiently small.
With probability at least a half we obtain distinct primes with
product \(d\le X^{1/4}\). Sort and append a prime in
\((X/(2d),X/d]\). This proves (GR2), even excluding any fixed finite
set.

If \(a\) specified primes have product \(d\le\sqrt X\), their
inclusion probability is at most
\[
 C_1(C)(k/M)^a/d.                                             \tag{GR3}
\]
Apply (GR2) at \(X/d\) and drop coprimality. For \(a=k\) use the
single possible product and (GR2). In particular if \(y^i\le\sqrt X\),
\[
 \Pr(p_i\le y)\le C_1
 \left(\frac{C_2 k(1+\log\log(3y))}{i L}\right)^i .           \tag{GR4}
\]
Here and later useless bounds above one can be truncated.

We will sum estimates with a fixed number \(b\) of active positions
in dyadic intervals. For fixed outside primes keep only boxes
meeting the ordered product region. The total trivial mass, using
\(P/\log(2P)\) for an active interval \([P,2P)\), divided by
\(N_k(X)\), is \(O_{C,b}(k^b)\). Indeed one can count arbitrary
primes there, at a constant cost. Allow the \(b\) distinguished
positions to repeat or cross other positions. The product is at
most \(2^b X\). The same log weight argument gives reciprocal
factorials \(1/(k-b)!\) if a distinguished prime pays the log,
and \(1/(k-b-1)!\) otherwise, with total harmonic degree \(k-1\).
The unrestricted prime harmonic sums cost only a fixed factor for
these \(b\) positions. Products \(\le\sqrt X\) have at most \(k^b\)
representations each. If instead all prime positions must occupy
distinct dyadic intervals, this bound is \(O_{C,b}(1)\) by (GR2)
at \(2^b X\), since order is then preserved and the active intervals
contain the expected order of eligible primes when sufficiently large.

\subsubsection{The saving in a box}

The following argument replaces the separation of prime sizes in
\hyperref[th:pairgraph]{the fixed graph proof}.
It works when prime sizes are comparable. In particular it does
not require a growing-degree Chebotarev theorem for the whole graph.

For \(p\asymp P,\ q\asymp R,\ P\le R\) use either sign or their
product, written
\[
 S(p,q)=(-1)^{a B_2(pq)}(p/q)^b,\quad (a,b)\ne(0,0).
\]
Over the eligible primes in the two dyadic intervals, with arbitrary
separate weights of modulus at most one, the sum is
\[
 \ll \frac{P}{\log(2P)}\frac R{\log(2R)}
      \exp(-c\sqrt{\log(2P)}).                               \tag{GR5}
\]
An arbitrary interval in \(q\) depending on \(p\) is allowed.
Use Cauchy--Schwarz in \(q\), dropping its weight. The diagonal
fraction is \(O(\log(2P)/P)\). Off it, for two primes \(p,p'\)
the final \(q\)-sum has interval support. When \(a=1\) the
\hyperref[th:pairgraph]{comparison at two bases}
expresses the signed product, including membership in \(\mathcal P\),
as a bounded class function on a Galois field of bounded degree,
ramified only at the fixed places and \(p,p'\). The central
commutator \(z=[[g_p,h],h']\) reverses the sign and fixes the
labels, including the Legendre factor. Here \(g_p\) is inertia at
\(p\). For \(a=0\) use the quadratic character of \(pp'\) and
the fixed prime set, with inertia at \(p\) as the reversing element.

Expand in irreducible characters. \emph{Every constituent with nonzero
coefficient sees inertia at \(p\)}. Indeed translation by \(z\)
acts by minus one there, whereas killing \(g_p\) kills \(z\).
For the quadratic case the inertia image is central and the same
argument applies. Pass separately to the field fixed by each
character kernel. The character is faithful there and that field
is still ramified at \(p\). This passage is important because all
our original fields may share a bad subfield.

By bounded degree and the ramification support these fields have
discriminant \(\le (2P)^B\) for a fixed \(B\) (use tameness at the
large primes and bounded local differents at the others). Apply
\href{https://arxiv.org/pdf/2405.08383\#page=3}{Lemke Oliver and Smith, Definition 1.8 and Theorem 1.9}
over \(\mathbb Q\) with a fixed \(\epsilon>0\) so small that
\(2B\epsilon<1/4\). At most \(O(P^{1/4})\) fields are exceptional.
Each accounts for \(O(1)\) possible \(p\)'s by ramification in
\([P,2P)\). Discard these \(p\)'s even if every \(p'\) were bad.
For each remaining character the error at either endpoint \(x\)
in \([R,2R]\) is
\[
 \ll (R/\log R)\exp(-c'\sqrt{\log R}).
\]
Indeed \(R\ge P\) exceeds the required fixed power of the log
discriminant for large \(P\). The number of terms and coefficients
are bounded, and omitting the fixed and comparison primes costs
\(O(1)\). Taking the square root proves (GR5).

\subsubsection{Revealing one row}

Compare any test bounded by one before and after the replacements.
Replace rows in decreasing order of their larger endpoint \(j\),
integrating out independent coins already inserted. For a row
expand the test in Walsh characters on its edge pairs, treating
the retained edges of that row as variables too. Terms supported
only on retained entries cancel. Group the rest by the \emph{largest}
smaller endpoint \(i\) used. There are at most \(4^i\) terms
and each coefficient is bounded by one.

Freeze everything except \(p_i,p_j\). For the tail assertion
\(i>h\), so retained edges to later vertices involve neither
free prime. Earlier rows can depend on \(p_i\) only. Split the
two individual labels into their finitely many values. The
coefficient is then a weight in \(p_i\), and other signs of this
row are a weight in \(p_j\). Ordering, product cutoff and
individual size restrictions leave an interval for \(p_j\).
This gives exactly (GR5).

In the first assertion keep only tuples with
\[
 \log p_i\ge D(i+\log(k+1)+v)^2 \quad(1\le i\le k).
\]
In the second impose this only for \(i>h\), with \(v=\log k\).
Use (GR5) with the box mass bound for \(b=2\). The error on the
restricted tuples is at most
\[
 O_C\left(k^2\sum_{i<j}4^i
 e^{-c_0\sqrt D(i+\log(k+1)+v)}\right)\ll_C e^{-v}
\]
for a sufficiently large fixed \(D\). The dyadic factor two
only changes the constants. By (GR4) the discarded mass is bounded
by a constant times the sum over the imposed positions of
\[
 \left(\frac{C_3 k[1+\log(i+\log(k+1)+v)]}{iL}\right)^i .
\]
For (GR1) sum geometrically when the first base is small and use
the trivial bound otherwise. For the tail choose \(H_C\) so that
the bases are at most \(1/2\) beyond \(h\). This proves the theorem.

\subsection{Where total variation must fail}

\begin{theorem}[Three thresholds]\label{th:thresholds} Let \(k\to\infty\), along nonempty
populations. Write \(d_X\) for the distance of the actual graph
\(e\) from \(G(k,1/2)\).

\begin{itemize}
\item A necessary condition for \(d_X\to0\) is \(k=o(L)\).
  If \(k/L\to\infty\) the distance tends to one.
\item Uniformly over switches \(e_{ij}\mapsto e_{ij}+c(p_i)+c(p_j)\)
  by arbitrary binary prime labels, the necessary and sufficient
  condition is \(k(1+\log\log(k+3))=o(L)\).
\item For the graph \emph{modulo switching}, represented by the free
  triangle coordinates \(e_{1i}+e_{1j}+e_{ij}\), \(1<i<j\),
  convergence to independent fair bits holds exactly for \(k=o(L)\).
  If the individual bit \(B_2(q)\) is a fixed finite Frobenius
  label up to finitely many exceptions, this same threshold holds
  for \(e\) itself.

\end{itemize}
For the actual graph without that hypothesis the exact reduction,
uniformly for \(k\le CL\), is
\[
 d_X=d_{\rm TV}\big(\mathcal L((e_{ij})_{i\le h,\,i<j}),
              \text{uniform on those entries}\big)+o(1).       \tag{GR6}
\]
This follows by projection and the tail theorem. The gap between
the two rates for the actual graph is open. The switches used for
the lower bound below are synthetic. They preserve all triangle coordinates. Equidistribution of
those coordinates alone cannot give a sharper uniform claim.
\end{theorem}

\subsubsection{A forced initial segment}

Suppose \(c_0 L\le k\le CL\). Write \(a_1,\ldots,a_m\) for the
first \(m\) eligible primes, \(d=\prod a_i\). For fixed \(m\)
the probability they all occur is at least
\(\exp(-O_{c_0,C}(m\log(2m)))\) for sufficiently large \(X\).
Indeed \(a_m\ll m\log(2m)\). Use the lower construction of (GR2)
for the remaining factors above \(\max(P_0,a_m)\) at \(X/d\).
The mass loss is \(O_C(1+\log\log(3a_m))\), costing at most
\(\exp(O_C(1+\log\log(3a_m)))\) in the reciprocal probability
in addition to \(d\) and the factorial ratio
\(M^m/\big((k-1)\cdots(k-m)\big)\). The prescribed initial graph and its
triangle coordinates have uniform probabilities respectively
\(2^{-\binom m2}\) and \(2^{-\binom{m-1}2}\). Take \(m\) sufficiently
large and then fixed. The same obstruction applies after any switch.

If \(k/L\to\infty\), a fixed eligible \(p\) divides \(n\) with
probability tending to one. In a product missing \(p\) write
\(n=dq\ell\) with \(\ell\) largest and \(q>4p\) any other factor.
For fixed \(d,q\), put \(Y=X/(dq)\ge q\). There are
\(O(Y/\log Y)\) choices for \(\ell\). Replace \(q,\ell\) by
\(p,r\) with \(r\in(X/(2dp),X/(dp)]\). There are
\(\gg qY/(p\log Y)\) choices since \(q\le Y\), and \(r\) is
largest. For fixed \(q\) the output recovers \(d,r\). Summing
the comparison over \(q\) bounds the missing proportion by
\(O(pL/(k-1-\pi(4p)))\) when the denominator is positive.
Now force the first \(m\) vertices for every fixed \(m\).

\subsubsection{Sharpness for arbitrary individual labels}

Sufficiency follows by keeping one more label in (GR1). For necessity
it remains to take \(k=o(L)\) with \(k\log\log k/L\) bounded
below along a subsequence. Let \(B=\lfloor k^{1/4}\rfloor\).
With probability bounded below the sample meets the first \(B\)
eligible primes. Indeed the expected count is
\(\asymp (k/L)\log\log k\) by (GR3) and its single-prime lower
counterpart, obtained from (GR2) at \(X/p\) excluding \(p\).
This exclusion costs \(o(1)\) relatively by (GR3). The second
factorial moment is \(O((k\log\log k/L)^2)\), so use
Cauchy--Schwarz.

Assign independent fair signs \(\epsilon_p\) to these \(B\)
primes. Leave them unswitched and switch each later prime \(q\)
independently conditional on these signs, with mean sign
\[
 \mathbb E((-1)^{c(q)}\mid\epsilon)
       =B^{-1}\sum_{p\le a_B,\ p\in\mathcal P}
                    \epsilon_p(-1)^{B_2(pq)} .
\]
For a tuple meeting the initial set choose its first such \(p\).
In the signed degree of \(p\) the conditional expectation has
coefficient at least \((k-B)/B\) on \(\epsilon_p\). With
probability at least a half over this sign its magnitude is at
least that large, whatever the other signs. The conditional
variance is at most \(k\). Hence some deterministic switch gives
a positive probability of an absolute signed degree above \(k/(3B)\).
For a uniform graph this probability is \(o(1)\) by a two-sided
binomial tail bound and a union bound. This proves sharpness
for the supremum over switches allowed to depend on \(X\).

\subsubsection{Removing the individual bits}

We give details because this step needs uniformity for a growing
number of ordinary first-pairing fields. Take \(k=o(L)\). We may
require \(\log\log p_i\ge i\) for every \(i\) at cost \(o(1)\)
by (GR4). We may also require distinct dyadic intervals. For two
primes in the same interval below \(X^{1/5}\) use (GR3) and the
convergence of \(\sum_{P\ {\rm dyadic}}(\sum_{p\asymp P}1/p)^2\).
Above that scale, for a remaining product \(d\) the number of such
pairs is \(O(X/(d\log^2 X))\) by a geometric sum over intervals.
Summing reciprocals of \(d\) costs \(O_C(k/(L\log X))\) relatively.
Boundary intervals can be included in the latter estimate.

Use the row proof with the anchored triangles. A nonconstant
row character gives a product of an \emph{even}, nonempty set of
\(S(p_i,q)=(-1)^{B_2(p_iq)}\), where \(q=p_j\), times a weight from earlier rows. Let \(i\) be the largest index in the set. For the ordinary
graph under the finite-label hypothesis allow odd sets too, excluding
the finitely many ramified or exceptional small primes at cost
\(o(1)\) by (GR3).

In bins with \(\log P_i\ge D(i+\log j)^2\), (GR5) with the
distinct-bin mass bound costs a summable
\(O(2^i\exp(-c\sqrt D(i+\log j)))\) for large \(D\).
For each fixed \(i,j\) the contribution tends to zero since
\(p_i\to\infty\) in probability by (GR3) (first split at a fixed
large bin). In the remaining bins \(i=O(1+\log j)\) and
\(\log p_i=O((1+\log j)^2)\) by the imposed lower bounds.

Freeze all primes except \(q\). Pair up the factors of the row.
Each pair gives a bounded degree field by the same comparison
as in (GR5). For an odd set pair the leftover prime with the base
1, using the comparison over its quadratic field and the assumed
fixed label \(B_2(q)\). The comparison with 1 is the
\hyperref[th:bias]{one moving prime argument}.
The compositum has degree and log discriminant at most \(j^{O(1)}\).
Indeed there are \(O(1+\log j)\) bounded-degree fields with log
discriminants \(O((1+\log j)^2)\), and root discriminants are
submultiplicative under compositum. The reversing commutator
from inertia at \(p_i\) is trivial on every other paired field
and on the fixed labels. It is central in the compositum by
projection to the factors.

Apply \href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf\#page=6}{Thorner and Zaman, Theorems 1.4 and 3.1}
as in \hyperref[sup:fixedcount]{P14}.
For clarity, for a class representative \(g\) and its translate
\(zg\) use the same abelian subgroup \(\langle g,z\rangle\).
The log of its discriminant-conductor parameter is polynomial
in \(j\), whereas \(\log q\ge\exp(j)\). A real zero outside
the simple-zero region of Theorem 3.1 contributes at most
\(O(\exp(-\exp(j)/j^{O(1)}))\) relatively. For a zero inside,
write \(z=[b,h']\). In the abelian subgroup \(\langle b,z\rangle\)
the unique vanishing Hecke factor is fixed by conjugation by
\(h'\), hence its character kills \(z\). Thus the zero occurs
already in the zeta function of the fixed field of \(z\), and
factoring over the fixed field of \(\langle g,z\rangle\) shows
the exceptional terms agree there too. The paired class sizes
agree. The remaining relative-to-trivial errors after summing
classes are \(O(\exp(-\exp(j/4)))\) for large \(j\), also for
intervals by subtraction in the dyadic bin. These bounds are
summable even after counting characters. Each fixed small bin
range for \(p_i\) has vanishing probability. This finishes the
proof by truncating the summable tails. No field governing the
individual bit was used for the triangle coordinates.

\subsubsection{A prime sum that would close the gap}

The last proof needs much less than a governing field. Set
\(u=\log\log R\) and
\(D_a(q)=B_2(aq)+B_2(q)\) for distinct eligible primes. For a
sufficient condition, suppose that for some \(\nu>0\) and every
fixed \(D'>0\), uniformly on subintervals \(J\subseteq[R,2R]\),
\[
 \left|\sum_{q\in J\cap\mathcal P}
 (-1)^{B_2(q)+\sum_{a\in T}D_a(q)}\right|
 \ll_{D'} \frac{R}{\log R}\,u^{-1-\nu}.                       \tag{GRS}
\]
Here \(T\) runs through \emph{odd} sets of primes of \(\mathcal P\)
of size at most \(D'(1+\log\log u)\), with
\(\log a\le D'(1+\log u)^2\). This would give the exact threshold
\(k=o(L)\) for the original graph.

Indeed the small bins in the row proof satisfy
\(e^i\le D(i+\log j)^2+O(1)\), hence
\(i\le 2\log\log j+O_D(1)\) for large \(j\). There are only
\((1+\log j)^{O(1)}\) such row characters. The last scale has
\(u\ge j-O(1)\), and an odd row character is precisely the
summand of (GRS). The distinct-bin bound now leaves a summable
series in \(j\), with each fixed small-bin range negligible as
before. Even characters already have the unconditional argument.
The fields for the differences \(D_a\) explain the twists in
(GRS). They give no estimate of (GRS) by themselves. This is a
sufficient analytic condition, not an asserted cancellation bound.

\subsection{Higher pairings with many directions}

Partition the positions in advance into \(b=\lfloor k/s\rfloor\)
disjoint blocks of fixed size \(s\), ignoring unused positions.
A coordinate cube on \(U\subseteq[b]\) consists of all products of
the corresponding block directions, including 1. Call it surviving
through \(j\) if \emph{every} twist keeps the full plane in
\(2^{j+1}\)-Selmer. We also allow the population \(\mathcal U_0\)
in this section. Put \(t_0=2\) for \(\mathcal P\) and \(t_0=1\)
for \(\mathcal U_0\).

\begin{theorem}[Growing survival complex]\label{th:survival} Fix \(2\le j\le s\).
The model for all surviving coordinate cubes through height \(j\)
uses independent fair bits at
\[
  (I,t),\quad 1\le |I|\le j,\qquad
           \max(t_0,|I|)\le t\le j .
\]
Keep \(U\) if every bit indexed inside \(U\) vanishes. Equivalently
each \(d\)-subset passes an independent test of probability
\(2^{-(j+1-\max(d,t_0))}\), and a face needs every test inside it.
The same model gives the nested complexes by stopping at any earlier
height. A bit at \((I,t)\) is read only if every proper subface
survived through \(t-1\) and \(I\) itself has survived the earlier
tests. On that domain it gives the actual value at \(I\).

For \(k\to\infty\), \(k\le CL\), the total variation error is
\[
 O_{C,s,j}\big(k(1+\log k)/L+\exp(-k^{j+1})\big).              \tag{GR7}
\]
For the whole range \(k\le CL\) the error is \(o(1)\) after
dropping the blocks meeting the first \(H_{C,s,j}\log(k+1)\)
positions. If the partition ensures that each block has \(j\)
primes past those positions, no blocks need be dropped. This
includes a fixed interleaving into \(s>j\) bands, one prime per
band in each block. These estimates concern the observable tests,
including their availability. They do not assert independence
conditional on a rare history with probability smaller than the
error.
\end{theorem}

\subsubsection{Uniform estimate on a face}

Use \(I\) of size \(d\) and \(\max(d,t_0)\le t\le j\). Among its
primes choose \(t\) active positions meeting every block,
in any order. Suppose they all have \(\log p\ge U\)
on the region being counted. Write \(f_{I,t}\) for the sign of
the actual bit times its availability on that twist, extended by
zero. Multiply by arbitrary bounded factors each omitting at least
one active prime, of modulus at most one. Restrictions on sizes
may be individual intervals. The resulting average with the
original denominator has absolute value at most
\[
                  O_{C,j}(k^t e^{-c_j\sqrt U}).         \tag{GR8}
\]
The constants in (GR8) are \emph{independent of the number of inactive
primes}. Block sizes may vary, even with \(k\). At \(t=1\) this
uses the prime theorem for the two fixed first colours on \(\mathcal U_0\), with the inactive contribution a
constant by first-form additivity. Only \(d=1\) is possible then.
The usual fixed-field exponential error follows also from
Thorner--Zaman since any fixed exceptional zero is strictly below one.

For \(t\ge2\) freeze all other primes, take dyadic boxes on the
active positions and assign each weight to a coordinate it omits.
Take Cauchy--Schwarz as in
\hyperref[th:uniformcube]{the one-subset estimate}
\(t-1\) times, duplicating in increasing order and leaving the
largest prime \(q\asymp R\) last. Each step drops the weight
missing the duplicated coordinate. Expanding the square leaves
the product and ordering cutoffs as intersections, still an
interval in \(q\) at the end. Use complete prime counts as
normalisers. Diagonals and collisions between duplicated positions
cost \(O_j((1+U)e^{-U})\) before taking roots, by counting
one position after fixing the other. We can work with intervals
that overlap. Comparison primes from different positions must
be distinct, and the original tuple restrictions are retained.

Here are two details about uniformity of the final field.

\begin{enumerate}
\item The orthogonal comparison of Theorem H, equation \((*)\)
   and translations \((**)\), replaces two signed height-\(t\)
   tests by a bounded expansion at height \(t-1\) on an enlarged
   list. Partition by earlier histories and extend by zero if
   a lift fails. Each character used is nontrivial on the full
   translation. The number of terms is bounded by the augmentation
   filtration argument in \hyperref[sup:fixedcount]{P14}.
   Repetition gives first forms on the list of restrictions from
   products of the \(t-1\) comparison pairs, with twists by
   comparison primes. This is a pointwise expansion before the
   final prime sum. No cancellation on a subset of unknown
   relative density is required.
\item Keep the product \(a\) of inactive primes of \(I\) in the
   \emph{common twisting variable} \(aq\) throughout these comparisons.
   It is coprime to every comparison pair. The two-Selmer spaces on
   the lists stay fixed by the local vanishing at three-cycles.
   In the first-form calculation take the excluded set \(D\) to
   consist only of the comparison primes. Each first form for
   \(aq\) equals that for \(q\) plus a constant depending on \(a\)
   and the list. Indeed the change from the untwisted member of
   the list is additive in individually admissible primes, including
   the extra quadratic characters at \(D\) in the first-forms
   proof of Theorem H. Thus no inactive prime is needed in the
   discriminant bound, even if it is close to \(q\). At the final
   prime a restriction to \(\mathcal P\) is the old first bit,
   invariant under the full translation because it omits an index.

\end{enumerate}
Let \(P\) denote the largest dyadic scale among the duplicated
positions. The final fields have discriminant \(\le(2P)^{O_j(1)}\).
The reversing element is now the nested commutator of Theorem H
involving inertia at one prime in \emph{each} pair. Killing the inertia
from the pair at scale \(P\) kills the commutator. Apply exactly the
faithful-quotient argument of (GR5). Even after freezing all other
copies the exceptional fields exclude \(O_j(P^{1/4})\)
choices at that position, because the exceptional list is global
at this discriminant bound. The saving survives the bounded number
of square roots. Summing by the \(t\)-position mass estimate
proves (GR8).

\subsubsection{From one test to the complex}

On a face where all earlier tests inside it vanish, the
\hyperref[th:cubediff]{degree bound}
forces all earlier values, including those on sets larger than
the current polynomial degree. Thus a coordinate cube survives
exactly when the indicated tests vanish. To compute the law
record only the bits available under the reading rule above.
A consistent transcript imposes an initial run of zero tests
and possibly a final one at each read subset. The decision to
read each test is determined by the earlier transcript.

Process tested subsets in decreasing size. For one subset
remove its requested bits in decreasing height using
\[
 {\bf1}_{F_t(I)=S,\, B_t(I)=a}
    =\tfrac12{\bf1}_{F_t(I)=S}+\tfrac12(-1)^a f_{I,t}.
\]
All other remaining factors omit some block of this subset.
The sign term costs (GR8). The availability left after the last
removal is automatic from the proper faces by the same degree
bound. This proves the coin model for each transcript with additive
error \(O_{C,s,j}(k^{2j}e^{-c\sqrt U})\) on the restricted region,
with leading term multiplied by the probability of the region.
The argument also applies to specified simultaneous survival
events without summing over transcripts.

There are \(\exp(O_j(k^j))\) transcripts. Take \(U=k^{2j+4}\).
For (GR7) require all primes past this log threshold, losing
\(O_{C,j}(k(1+\log k)/L)\) by (GR4). For the trimmed law impose
it only past the stated initial positions, losing \(o(1)\)
again by (GR4). Choose active positions there whenever possible.
On this size-restricted population, whenever it has probability
bounded below, the error is small even relative to
\(2^{-O_j(k^j)}\). Thus \emph{conditional on that size restriction}
the highest coefficients on full earlier survival are uniform
in total variation up to \(o(1)\), by the invertible triangular
change of variables in \hyperref[th:uniformcube]{the coefficient law}.
For the untrimmed population one cannot simply divide (GR7) by a
vanishing survival probability.

\subsection{Which higher pairings can a fixed field detect?}\label{sec:fieldcube}

Fix \(d\ge1\) independent products \(a_1,\ldots,a_d\) of primes
in \(\mathcal P\), allowing overlaps. Put \(a_I=\prod_{i\in I}a_i\)
in squareclasses. This time the directions stay fixed. Only the
common multiplier \(m\) in the \(2^d\) twists \(A_{a_I m}\) moves.
Fix a square on which all the planes can lift to \(8\)-Selmer.
Among translates where they do, with at least three moving primes
in the range below, what can Frobenius classes tell us about the
four third bits? The answer is \emph{only their sum}. Even that bit requires
a field of degree at least \(3\,145\,728\).

For \(I\subseteq[d]\) let \(R_I\) be the restriction of scalars
in (CU1) for \(I\), and \(T_I=\Sel_2(R_I)\).
We test the fixed directions by asking for full trace.
\[
                 \pi:T_{[d]}\longrightarrow S=T_\varnothing
                 \quad\text{is onto}.                         \tag{T}
\]
Here \(\pi\) is coordinate sum. Write \(E_t\) for the event that
all the planes lift to \(2^t\)-Selmer, so the first \(t-1\)
forms vanish at every vertex. If even one translate satisfies
\(E_{d+1}\), (T) follows from (CU1) and
Theorem~\ref{th:overlap-reciprocity}. Directions passing (T)
exist in every dimension by Theorem~\ref{th:uniformcube} with
block size \(d\) and translate 1, using its survival assertion at height \(d+1\).

Sample uniformly among squarefree \(m\le X\) with \(k\) prime factors in \(\mathcal P\),
omitting the fixed supports. A field \(K\) observes the list
of Frobenius conjugacy classes in increasing prime order. It is
fixed, finite and Galois over \(\Q\). Exclude its ramified primes
and any other fixed finite list before sampling.

\begin{theorem}[Pairings on a fixed translated cube]\label{th:fieldcube}
Assume (T). Fix \(t\ge2,\ C>0\) and put
\(n_s=\sum_{i=0}^{\min(s,d)}\binom di\).
Uniformly for \(t-1\le k\le C\log\log X\),
\[
 \Pr(E_t)=2^{-\sum_{s=1}^{t-2}n_s}+o(1).
\]
Thus (T) is equivalent to the existence of a translate satisfying
\(E_{d+1}\). On \(E_t\), the height \(t\) bits form a Boolean
polynomial on the vertices of degree at most \(s=t-1\).

For \(t\le k\le C\log\log X\) all \(n_s\) coefficients, including the
constant, are asymptotically independent fair bits on \(E_t\).
The coefficients of degrees strictly below \(s\) remain so even
given the degree \(s\) coefficients and the observation in any
\(K\). More precisely the joint law differs by \(o(1)\) in total
variation from replacing those lower coefficients by independent
fair bits. If \(s>d\) this replaces the entire table.
When \(k\to\infty\), the survival and uniform table frequencies
without observations hold also in probability on all divisors
of a single sampled product.

For \(1\le s\le d\), the degree \(s\) coefficients together are
determined on the given event \(E_t\) by a field of minimum degree
\[
             6\cdot 2^{\,4n_s+d+\binom ds}.
\]
One specified coefficient costs \(6\cdot 2^{\,4\cdot2^s+s+1}\).
These minima divide every corresponding governing degree.
They already hold with \(k=t-1\), when no distribution for the
constant coefficient is asserted. In fact for \(k=t-1\) the
law above still holds after deleting just the constant coefficient.

There is a single law even when some vertices stop before the
others. Identify \(G=C_2^d\) with the Galois group on the fixed
square roots, with coordinate generators \(g_i\). Put
\(v_I=\prod_{i\in I}(1-g_i)\). For \(k\ge t\) take
\[
   f=\sum_{I\subseteq[d]} f_I v_I\in(\Z/2^t)[G],
   \qquad f_\varnothing\ \text{even}.
\]
Choose the coefficients independently and uniformly subject to this
one condition. For each vertex \(x\in\F_2^d\) use the ordinary
integer polynomial
\[
           P(x)=f_\varnothing/2+
             \sum_{I\ne\varnothing}2^{|I|-1} f_I x_I
             \pmod {2^{t-1}},\qquad x_I=\prod_{i\in I}x_i.       \tag{T1}
\]
The entire lifting history through \(t\) has this law up to
\(o(1)\) in total variation. Read the digits of \(P(x)\) from
the bottom, starting at height two and stopping at the first one.
Equivalently the first failure is \(2+v_2(P(x))\), censored after
\(t\). Even retaining the observations in \(K\), one uses the same
law with the actual first pairing on the full restriction fixing
\(f\bmod2\) as in the proof. Only this reduction can carry
information from \(K\).
\end{theorem}

The proof gives the minimum for any statistic of the degree \(s\)
coefficients in (T3). For \(t=d+1\) and \(k\ge t\) the only potentially
visible bit is the sum of all vertices. The minimum degrees at \(d=1,2,3\) are
\(6144,\ 3\,145\,728,\ 412\,316\,860\,416\).
With a field of smaller degree the whole table is asymptotically
uniform even given the observation for \(k\ge t\).
For \(k\ge t>d+1\) no field has an advantage on any
nonconstant linear combination. Conditional independence here
is in total variation, with no relative error guarantee on rare events.

\begin{proof}
First we determine the binary pairing on the entire restriction.
Two auxiliary primes then put all the higher tests in a single
matrix. A difference of integral matrices halves the order of
a character, even on twists where lifting has already failed.

\paragraph{A basis compatible with every trace.}
Take \(\xi,\eta\in T_{[d]}\) tracing to a basis of \(S\).
The spaces and maps are unchanged by admissible twists, as in
the overlap proof. These classes freely generate \(T_{[d]}\) over
\(R=\F_2[G]\). Indeed their group norms are the restrictions
of the basis classes, independent by the diagonal injection in
(CU2). Any nonzero kernel in a free module of rank two would
contain a nonzero invariant, a combination of these two norms
in the source. The upper bound \(2\lvert G\rvert\) for the
dimension follows by iterating the diagonal and sum sequence,
which is exact at the first two terms even without survival.

Write \(C\) for the first form of \(R_{[d]}^{(m)}\). For any
\(v\in T_{[d]}\) and \(g\in G\) one has \(C(v,gv)=0\).
For \(g\ne1\) use alternation to replace \(g\) by \(1+g\),
then pair the trace of \(v\) with itself over the quotient by
\(\langle g\rangle\), by adjunction. Thus the \(R\)-valued
pairing \(\sum_g C(v,gw)g\) is alternating. It is bilinear over
\(R\) by invariance and \(g^{-1}=g\).

\paragraph{The first row.}
With \(\mathfrak a\) the augmentation ideal, put
\[
             z(m)=\sum_{g\in G} C(\xi,g\eta)\,g\in R.
\]
By adjunction its augmentation is the first form on the traced
basis, hence zero. Write \(u_i=1+g_i\), \(u_I=\prod_{i\in I}u_i\).
The change from \(z(1)\) adds prime by prime.

We give the field for this assertion explicitly at the group level.
Use cocycles representing \(\xi,\eta\), with values in \(V\otimes R\).
Take the cup primitives for \(\xi,g\eta\), using the translates of
the same representative. As in Proposition~\ref{prop:paircost},
at each fixed support prime the local coboundary correction
is linear in the twisting character, hence absorbed by adding
a quadratic character to each primitive. Here the local
\(H^1\) vanishes by the augmentation filtration, even with
overlapping supports. This uses the calculation of
\cite[(3.5)--(3.6)]{IV-MorganTwist} at those places.
Together these data, the residual action and the old
quadratic labels give a field \(M\) with group
\[
 P\rtimes(S_3\times G\times H),\qquad
 W=(V\otimes R)^2,\quad Z=R,\quad P=W\times Z\ \text{as sets}.
\]
Here \(H\) retains the old square tests complementary to the
residual sign. Independence of the directions outside the old
places gives the full base group. It acts on the two evaluations
by the residual and regular actions and fixes \(Z\). In multiplying
two elements of \(P\), add the ordered cup
\(e_R(x,y')\) to the central sum, for evaluations
\((x,y),(x',y')\) and the \(R\)-bilinear extension of the Weil
form. Indeed the coefficient of \(g\) pairs one array with the
\(g\)-translate of the other, since \(g=g^{-1}\).

The cocycle and primitive equations give this homomorphism
and its image is full. Over the base group fields the evaluation
image is an \(R\)-submodule surjecting modulo \(\mathfrak a\)
by Theorem G on the two independent traces. Adjoining quadratic
labels does not restrict those evaluations since \(V^2\) has
no trivial quotient. Nakayama gives all \(W\). Commutators give
every central element by pairing the two coordinates.

As in Proposition~\ref{prop:paircost}, conjugate above a three-cycle
to kill the evaluations. This works since Frobenius minus one
is invertible on \(W\) by the augmentation filtration. The remaining
central coordinate is \(z(p)-z(1)\) at a moving prime \(p\).
Thus the changes on \(\mathcal P\) are uniform in \(\mathfrak a\)
in prime density, the augmentation being the only prescribed bit.
For any observation field \(K\), before fixing this bit the
conditional law is uniform on a coset of a common subspace
\(J_K\subseteq R\). Indeed the normalisation and alignment proof
of that proposition uses only invertibility, the commuting action
of the elementary abelian group and the central translations.

Here \(J_K=R\) if \(N=\Gal(M/(M\cap K))\) has nontrivial
residual projection. Otherwise it consists of the \(z\) with
\((0,z;1,g,0)\in N\) for some \(g\in G\).

For products these conclusions hold up to \(o(1)\) in total
variation, with direction \(J_K\cap\mathfrak a\) after prescribing
the augmentation. In fact for a fixed list of observations the
possible sums lie in one such coset. Each prime contributes a
fixed coset and we may randomise the last prime alone.
Discard \(m\le\sqrt X\) and for each prefix of product \(b\)
use the fixed-field prime theorem in the last interval, whose
lower endpoint is at least \(X^{1/(2k)}\). At either endpoint
the error per class is at most
\[
           O_{M,K}\big((X/b)\exp(-c\sqrt{(\log X)/k})\big).
\]
The sum of \(1/b\) is at most \((\delta L+O(1))^{k-1}/(k-1)!\).
Thus (GR2) absorbs the errors even keeping the actual prefixes.

\paragraph{A common choice of test primes.}
Use Lemma~\ref{lem:commonmatrix} at precision \(2^{t+2}\).
Before averaging choose its two test primes to split in the
field of \emph{all} square roots in this finite experiment,
including the moving primes up to \(X\). The Chebotarev argument
there works for any finite list. These primes need not be small.
We use them only for the following pointwise identities.

Use the same unramified and dual complementary generators at
both tests throughout, transported on each split orbit. Fix the
identifications coherently by using the torsion module tensored
with the sign character for each twist. All those characters
are trivial on the test decomposition groups. Write \(L(m)\)
for the relaxed matrix over the fixed directions, and similarly
after adjoining further directions. A signed projection in one
direction gives exactly the smaller matrix with the corresponding
twist. Indeed the inclusion into the larger restriction has
signed diagonal coordinates at the tests, both for the input
and the output. Comparing one component gives the assertion
without dividing by two. This is the specialisation argument of
the lemma with the other directions retained.

On any of these restrictions where binary trace is onto,
\(L\) is even. The binary Selmer space already has the full
dimension of the relaxed input. Conversely \(L\equiv0\bmod2\)
makes every input Selmer and trace is onto, since in split
coordinates trace sums the inputs. In this case
\[
           L/2\bmod2\quad\text{is the first pairing
                     in the split input basis}.                \tag{T2}
\]
To see this use a relaxed four-Selmer lift of a binary input
as the global cocycle in \cite[Definition 3.2]{IV-MSct}.
Its differential vanishes, so take the auxiliary cochain zero.
Off the tests it already gives the local lifts. At the tests
use the unramified lifts with the same input coordinates.
The difference is the complementary output divided by two
in binary coordinates. Pairing it with the second input gives
(T2) by local duality. In cochain terms the lifts can be adjusted
by coboundaries to reduce to the same representative. The local
binary preimage at the tests is unique since the unipotent
Frobenius fixes a primitive vector lifting its binary fixed line.

In particular \(L_{12}/2\bmod2\) is \(z(m)\) up to a fixed unit of
\(R\). Indeed the binary test basis is independent of \(m\),
by local squareness at the tests. In the group-ring pairing
the two diagonal entries vanish by the trace argument above,
so a basis change multiplies the cross entry by its determinant.
Normalise \(L_{12}/2\) by the inverse of any fixed lift of that
unit, obtaining \(f(m)\bmod 2^t\). Evaluating a character with
\(g_i\mapsto(-1)^{x_i}\) gives twice (T1), and multiplying by an
odd number preserves the first nonzero digit. Lemma~\ref{lem:commonmatrix}
therefore gives the asserted reading rule, including on partial
survival.

\paragraph{A difference halves the character order.}
It remains to randomise \(f(m)\) within its reduction. Take an
additive character of order \(2^j\), \(2\le j\le\min(k,t)\).
Absorb the normalising unit in the character. It has the form
\[
        \exp\big(2\pi i\,\lambda(L_{12}/2)/2^j\big)
\]
for a linear functional \(\lambda\) primitive modulo two.
We show that its mean is \(o(1)\) against any bounded test of the
observation list and \(z(m)\). Take the last \(j\) primes active.
As in (GR8), we allow factors each omitting one active position.
Indeed reveal the last prime's class in \(MK\) by a finite sum,
leaving an individual test and a function of the other primes.

At each Cauchy--Schwarz step first partition the prime to be
duplicated by its \emph{whole first-form increment on the current
restriction}. This takes boundedly many values since the dimension
is bounded. It depends only on that prime once previous pairs
are fixed, by first-form additivity including the local corrections.
Apply Cauchy--Schwarz separately to each part with the original
denominator. Use no estimate on the size of a part.

For distinct copies \(p,p'\) of the same colour, the two even
matrices \(L_+,L_-\) agree modulo four by (T2), for every choice
of the remaining primes. Adjoin the direction \(pp'\), twisting
the enlarged restriction by \(p\) as well as the common factors.
For its matrix \(L'=A_0+\sigma A_1\) in the new generator
\(\sigma\), signed projection gives
\[
        L_+=A_0+A_1,\qquad L_-=A_0-A_1 .
\]
Thus \(A_1\) is even and so is \(A_0\). Binary trace is again
onto. The character times its conjugate on the other copy now
has denominator \(2^{j-1}\), applied to \(L'_{12}/2\) by first
taking the coefficient of \(\sigma\) and then applying \(\lambda\).
This functional is still primitive. The two spare digits in the
original precision suffice throughout because all matrices are
constructed anew at that same precision.
After \(j-1\) duplications the phase is a sign on the first
pairing by (T2). Its functional takes the coefficient at the
product of the new generators and then applies \(\lambda\bmod2\).
The reversing element is the commutator from Theorem H using
one inertia interchange in each new pair. More explicitly take
two elements fixing the enlarged direction fields, the residual
field and old quadratic labels. In the first-row construction
their two evaluations can be prescribed arbitrarily over the
enlarged binary group ring, since binary trace is onto.
Commute the first element successively with the interchanges,
then with the second element. Each interchange multiplies
its evaluation by \(1+\sigma\) in its own direction. Hence the
final commutator can add
\[
             \prod_{\rm new}(1+\sigma)\,w,\qquad w\in R,
\]
to the cross pairing in the test basis. Choose
\(\lambda(w)=1\bmod2\). The commutator fixes all eligibility
conditions and is killed by killing the chosen inertia in
\emph{any} duplicated pair.

In particular the test primes do not enter the discriminant
bound. After duplication the basis consists of genuine binary
Selmer classes unramified outside the old and defining places.
The basis may depend on \(X\) and the duplicated primes but is
fixed before the final prime sum. The first-form calculation
uses only those classes and their cup primitives, with extraneous
odd inertia removed as in Theorem G. Inactive primes in the
common twist contribute only constants by additivity. The colour
partitions have already served their purpose and impose no new
test on the last prime.

Consequently (GR8) applies with the same proof. The final fields
have bounded degree and discriminant polynomial in the largest
duplicated scale, and each contributing faithful quotient ramifies
at its selected prime by the reversal. Diagonals, collisions,
exceptional fields and box summation cost in total
\(O_{C,t,d,\mathbf a}(k^j e^{-c\sqrt U})\) when the active
logarithms exceed \(U\). Take \(U=k^{12}\) for growing \(k\)
and \(U=L_{\rm size}^2\), \(L_{\rm size}=\log\log X\), for bounded
\(k\). The discarded mass is \(o(1)\) by (GR4).

\paragraph{Reading the distribution.}
For \(k\ge t\), Fourier inversion on this fixed finite ring
now replaces \(f(m)\) by a uniform lift of \(z(m)\), retaining
the observations, at total variation cost \(o(1)\).
Indeed exactly the characters of order at most two factor through
the reduction and the other estimates are uniform against tests
of modulus at most one. For \(k=t-1\) use the same conclusion
modulo \(2^{t-1}\), which suffices for earlier survival and all
nonconstant coefficients of (T1).

In the basis \(v_I\) reduction modulo two gives the basis \(u_I\).
By the first row the unconditional model thus has precisely
the independent coefficients in (T1). The event \(E_t\) means
\(P\equiv0\bmod2^{t-2}\) everywhere. Subset summation is
unitriangular over the integers, so this is coefficientwise
divisibility. At digit \(l-2\), for \(2\le l<t\), we must set
one fresh bit to zero for each \(|I|\le l-1\), including the
constant. This costs \(n_{l-1}\) bits. With the earlier digits
zero the next table is the ordinary polynomial divided by
\(2^{t-2}\) and reduced modulo two, giving degree at most \(s\)
and the stated uniformity. This degree bound holds pointwise.

In particular the only test on \(z(m)\) for survival is
\(z(m)\in\mathfrak a^s\), and its degree \(s\) coordinates are
exactly the top coefficients. All lower coefficients come from
independent higher digits. Given the observations the law of the
top coefficients is uniform up to the stated averaged error on
a coset of the image of \(J_K\cap\mathfrak a^s\) in degree \(s\).
Indeed the other survival tests cost a fixed proportion independent
of \(z(m)\), and \(E_t\) has positive limiting probability.

\paragraph{Frequencies inside one sample.}
For a uniform divisor, its binary pairing is uniform on the span
of the prime increments translated by \(z(1)\). With probability
tending to one they span \(\mathfrak a\). Indeed for any proper
hyperplane, (GR2) with the halved prime density bounds the chance
that they all lie in it by \(O(2^{-k})\). For any higher order
character above, square the divisor average using independent subsets
of positions. Except with probability \(o(1)\) the first has
at least \(j\) private positions in the last half. Apply the same
estimate there to the first subset, retaining the second as a
weight missing all active positions. The product cutoff is still
on the entire sample and (GR4) gives the same size cut. Thus these
means tend to zero in mean square, giving the indicated frequencies.

\paragraph{Minimum degree, including a statistic of the coefficients.}
Take \(1\le s\le d\). The size \(s\) coefficients form a vector in
\[
  U_s=\mathfrak a^s/\mathfrak a^{s+1}=\bigwedge^s G .
\]
Indeed \(g\mapsto g-1\bmod\mathfrak a^2\) identifies \(G\)
with \(U_1\) and the monomials \(u_I\) give the exterior algebra,
with \(U_0=\F_2\). For any nonconstant function \(f\) of this
vector let \(\Lambda\subset U_s^\vee\) annihilate its periods,
as in Proposition~\ref{prop:paircost}. Put
\[
 D_i=\{x\in U_i:\lambda(xy)=0\text{ for all }y\in U_{s-i},
                     \ \lambda\in\Lambda\},\qquad
 b_i=\dim U_i/D_i.
\]
We prove the more general minimum
\[
                 6\cdot2^{\,4\sum_{i=0}^s b_i+b_1+b_s}.          \tag{T3}
\]
For the whole vector \(b_i=\binom di\), by extending any \(i\)-set
to an \(s\)-set. For one coordinate \(b_i=\binom si\), by the
same argument inside that set.

If the field determines \(f\), the image of
\(J_K\cap\mathfrak a^s\) in \(U_s\) consists of periods by the
coset law and uniformity on all of \(U_s\). Conversely this
suffices exactly since the coset containment is pointwise.
Thus the \(\lambda\)'s lift linearly to functionals on \(R\)
killing \(J_K\) and \(\mathfrak a^{s+1}\), by extending from
\(\mathfrak a^s+J_K\). They may include lower terms.
Let \(D\) be the common radical of the tests
\((x,y)\mapsto\widetilde\lambda(xy)\) on \(R\).
Every \(x\in D\cap\mathfrak a^i\) projects into \(D_i\),
by testing against \(\mathfrak a^{s-i}\). Thus
\(\dim R/D\ge\sum b_i\), whatever the lifts.

Commute \(N\cap P\) with \(P\). Its evaluation image lies in the
common radical of the commutator forms, since \(N\cap Z\subseteq J_K\).
By the cup law this costs four times the scalar codimension,
from two copies of \(V\). Next commute \(N\) with \(P\).
The residual projection is trivial and each \(g\) in the
\(G\)-projection must have \(g-1\in D\), costing at least \(b_1\)
bits. Finally retain the residual factor six and at least
\(\dim\Lambda=b_s\) central bits. Counting in
\(Z\subset P\subset\Gal(M/\Q)\) proves divisibility of
\([M\cap K:\Q]\) by (T3).

For equality choose a basis of \(G\) adapted to \(D_1\) and
use the corresponding variables \(g_i-1\) to grade \(R\).
Lift the functionals by taking just the homogeneous degree \(s\)
part. The radical is now exactly the sum of the \(D_i\) and
all higher degrees, by testing one homogeneous component at a
time. It is an ideal. Project the evaluations to \(R/D\) in
each scalar position, the centre to the \(b_s\) tests, and the
base to \(S_3\times(G/D_1)\). The cup law descends and the
discarded generators act trivially by the adapted choice.
In this quotient normalisation recovers the retained prime
increments, since one minus the three-cycle with translation
is still invertible. Add the increments to the known initial
value. On \(\mathfrak a^s\) the choice of grading does not affect
the tests, which determine \(f\). This proves (T3).
\end{proof}

\paragraph{Independent exponents after height \(d\).}
Condition on \(E_{d+1}\) and retain no prime labels. In (T1) every
monomial now occurs. After dividing the coefficients by
\(2^{d-1}\) they are independently uniform modulo \(2^{t-d}\),
for \(t\ge d+1,\ k\ge t\). Subset summation preserves this law,
so the remaining digits at different vertices are independent.
For any prescribed \(h_x\ge d+1\), with \(k\ge\max_x h_x\) in
the stated range, the limiting frequency \emph{before conditioning}
of simultaneous rank zero and exact two-primary groups
\((\Z/2^{h_x})^2\) is
\[
           2^{\,1-d2^{d-1}-\sum_x(h_x-d)} .                     \tag{T4}
\]
Indeed \(\sum_{i=1}^{d-1}n_i=d2^{d-1}-1\), and the first one
at \(h_x\) costs \(h_x-d\) bits by (CU6). For every \(h_x=d+1\)
this gives \(1/128\) on a square and \(1/524288\) in dimension
three. For \(k\to\infty\), conditionally on \(E_{d+1}\), the
whole vector of stopping heights converges in total variation
to independent variables of masses \(2^{d-h}\), \(h\ge d+1\).
Indeed the limiting upper bound for any vertex to pass height
\(H\) is \(2^d 2^{d-H}\) by a union bound, and one can take
\(H\) to infinity after \(X\). This also disposes of infinite
survival. It requires no estimate uniform in the lifting height.

The same number of faces can require very different fields.
Take \(d=4,\ t=3\). Let \(b_{ij}\) be the sum of the four third
bits on the \(ij\)-face through the origin. For \(b_{12}+b_{13}\)
the three dimensions in (T3) are \(1,2,1\), since the alternating
form is decomposable. For \(b_{12}+b_{34}\) they are \(1,4,1\).
Thus the second sum costs \(2^{10}\) times as much as the first,
even given the earlier survival at all sixteen vertices.

\paragraph{When a field loses the last bit.}
Fix \(2\le h\le t\), \(k\ge t\). On a specified set \(U\) of
vertices still alive at height \(h\), the next bits can be
replaced by independent fair bits even retaining the entire
earlier history and any fixed field observation, for every
earlier history of positive limiting probability, exactly when
\[
  \text{polynomials of degree at most }h-2
       \text{ on }\F_2^d\text{ restrict onto }\F_2^U .           \tag{T5}
\]
As before the error is in joint total variation. Indeed in (T1)
keep \(z(m)\) and the coefficients of \(P\) modulo \(2^{h-2}\).
These determine the earlier history and all carries. The fresh
coefficient digits in position \(h-2\) now give exactly a uniform
polynomial of degree at most \(h-2\), including its constant. The terms of degree \(h-1\) at that digit are fixed by \(z(m)\).
Under (T5) the same argument works at every subsequent step on
the remaining vertices. Conversely consider \(E_h\), of positive
limiting probability. There are no earlier carries on that event
since all lower coefficient digits vanish. A field reading the
top coefficients then fixes every parity annihilating the
evaluation in (T5).

In particular (T5) holds for \(|U|<2^{h-1}\). At equality it
fails only on an affine \((h-1)\)-space, with just the sum as
relation. This is the binary minimum-weight calculation of
\href{https://arxiv.org/pdf/1001.2554\#page=2}{Delsarte--Goethals--MacWilliams,
as in Leducq, Theorem 1}. Directly, a nonempty relation against
constants needs two points. A hyperplane cutting a relation
against degree \(r\ge1\) leaves on each side a relation against
degree \(r-1\), by multiplication by the side indicator. Induction
gives \(2^{r+1}\) points. At equality every cut balances, so
every nontrivial character on the affine span has sum zero.
Fourier inversion fills that span. Conversely summation over
such a space kills every monomial of degree at most \(r\).

On an affine space at equality the parity can be read even
if vertices outside it died early. Translate the origin to it
and use adapted coordinates. This multiplies group coefficients
by signs and changes the generators. Hence the binary element
remains known. On the chosen face the earlier digits vanish
coefficientwise, so its parity is the coefficient of the face
monomial in \(z(m)\) in this basis. A field of the single-coordinate
degree suffices by the quotient in (T3), projecting onto the face
directions. It is necessary already on \(E_h\). Thus on the
square at height three, losing even one vertex leaves no
predictable bit among the survivors.

\subsubsection{The twenty-ninth twist}\label{sec:twentyninth}

What if we know that certain vertices survived, but learned
nothing about the others? The information in the missing
histories can amount to exactly one bit.

Take \(d=6\) in Theorem~\ref{th:fieldcube}, with the full trace
condition (T) and \(5\le k\le C\log\log X\). Write \(j(x)\) for
the Hamming weight of \(x\), and take the \(28\) vertices
\[
             U=\{x:j(x)\in\{0,1,4,5\}\}.
\]
Condition on the planes at these vertices lifting to
\(32\)-Selmer. This event has positive limiting probability,
since it contains \(E_5\). With no restriction on the other
vertices, the \(28\) fifth bits are asymptotically independent
and fair, even retaining the ordered observations in any fixed
field \(K\) of the theorem. If we require just one more vertex
to survive to the same height, a fixed field determines their
sum. Its least degree is \(6\cdot2^{119}\).

\paragraph{The missing carry.}
In (T1), survival on \(U\) means \(8\mid P(x)\) there and
\(B_5(x)=P(x)/8\bmod2\). With \(f\bmod2=z(m)\) fixed,
we may add \(8x_I\) for each \(|I|\le3\), including the constant.
These translations give all even changes of the \(28\) bits.
Indeed the indicator of \(U\) is \(1+\binom{j(x)}2\bmod2\).
Its product with any cubic has degree at most five and hence
sums to zero over the six-cube. A second relation would split
\(U\) into two nonempty relations, each of size at least \(16\)
by the argument following (T5).

One more translation is available. Add
\[
              4\binom{j(x)}2=4\sum_{i<l}x_ix_l
\]
to \(P\), increasing each pair coefficient \(f_{\{i,l\}}\) by
two. On \(U\) the increments are \(0,0,24,40\) in order of
weight. They preserve survival and flip the bit at exactly
\(\binom64+\binom65=21\) vertices. This odd change completes
the space of translations. They preserve the uniform lift law
of (T1), so the assertion holds in joint total variation.
At the other weights the same translation changes a lower digit.

\paragraph{Restoring the sum.}
Take the extra vertex \(y=(1,\ldots,1)\). Any point outside
\(U\) can be sent there by an affine permutation preserving
\(Q(x)=1+\binom{j(x)}2\bmod2\). For two such points differing by
\(v\), the involution \(x\mapsto x+(1+Q(x+v)+Q(x))v\)
interchanges them. An affine change permutes the character
columns up to sign.

Write \(H_xf=\sum_g(-1)^{x\cdot g} f(g)=2P(x)\), where \(f(g)\)
is the group basis coefficient. Put \(w(x)=(j(x)-2)(j(x)-3)/2\).
The transform \(\sum_x w(x)(-1)^{x\cdot g}\), divided by \(16\),
takes values \(3,-1,1,0\) at weights \(0,1,2,\ge3\), respectively,
by expanding \(w=3-2j+\binom j2\). The weights \(w\) are odd on
\(U\), vanish at weights two and three, and equal six at \(y\).
Since \(16\mid H_xf\) on \(U\), the transform first gives
\(8\mid H_yf\). Thus \(y\) has reached height four. Dividing
the weighted sum by \(16\) and reducing modulo two gives
\[
 B_4(y)+\sum_{x\in U}B_5(x)
      =\sum_{j(g)\le2}z(m)(g).
\]
Survival of \(y\) to height five sets \(B_4(y)=0\).
This is precisely the bit that the translation above could change.

\paragraph{The price of the sum.}
The right side is the identity coefficient of \(b z(m)\) in
\(R=\F_2[G]\), with
\[
 b=\sum_{j(g)\le2}g=\sum_{i<l}u_i u_l,\qquad u_i=1+g_i .
\]
Multiplication by \(b\) has rank \(28\). Indeed the alternating
matrix with all off-diagonal entries one is nonsingular in
dimension six. In a symplectic basis \(b\) is the sum of three
disjoint pair products. Multiplication is the differential on
the tensor product of three complexes, each sending \(1\) to
the pair product and leaving the two singletons in homology.
Splitting off the contractible pairs gives homology dimension
\(2^3\), hence rank \((64-8)/2\). On degree one the map is
injective, since each variable has a distinct product with a
disjoint pair.

On full survival \(E_5\), \(z(m)\in\mathfrak a^4\).
The test pairs its degree-four part with \(b\) into the top
degree. By perfect pairing of complementary degrees the ranks
\(b_i\) in (T3) are the ranks of multiplication by \(b\) in
each degree. Thus \(\sum b_i=28,\ b_1=6,\ b_4=1\).
Already on this subevent the degree must be divisible by
\(6\cdot2^{4\cdot28+6+1}\).
For the upper bound keep the test on the entire ring.
Its multiplication pairing has radical \(\operatorname{Ann}(b)\)
since taking the identity coefficient gives a perfect pairing on
the group algebra. In the quotient construction of (T3) retain
all of \(G\), the four evaluations modulo this ideal and the
one central test. The cup law descends, and normalising over a
three-cycle recovers the test without requiring full survival.
This gives the same degree on the stated event.

\section{Prime twists and octic spins}\label{sec:spin}

Let \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\) and \(A_r=A^{(r)}\).
Use the \hyperref[sec:prime-pairings]{first opposite plane}. The admissible
primes are \(r\equiv1\bmod8\), nonzero squares at \(431,73,79,239,743\),
with \(t^3-t-8\) irreducible modulo \(r\). Write \(\mathcal P\) for those
of first bit zero. This last set has prime density \(1/384\).
All pairings below are on the marked plane of dimension two.

There are two ways to get rid of a field varying with \(r\).

\begin{itemize}
\item \emph{Algebraic.} Use two quadratic residues of \emph{one moving element
  of a fixed octic field}. The numerator and both denominators
  depend on the same prime. This gives a spin, with a fixed Frobenius
  correction. Its incidence relation has a directed edge without the
  reverse edge. Under the short real character sum conjecture below,
  the bit is fair even after any fixed Frobenius test. This would
  rule out every finite governing field.
\item \emph{Analytic.} A fixed ternary theta combination gives an exact
  ratio of central values. Under the separately specified rank-zero
  BSD input, its valuation reads every lifting stage. This does not
  imply a prime distribution for the higher stages.

\end{itemize}
The spin identity, the bilinear estimate, and the central-value ratio
do not assume either conjectural input. In particular the conditional
density argument does not use BSD. The \hyperref[th:bias]{distribution of differences}
by itself leaves an arbitrary function on individual primes.

\subsection{A four-coordinate lift}

Write \(V=A[2]\), with additive Weil pairing \(e\).
Use inhomogeneous cochains throughout. Products of two vector
cochains include the pairing, in the order written. Identify
\(\mu_2\) with \(\mathbb F_2\), and use additive notation also
for \(\mu_4\), distinguishing its Galois action from the trivial
action on \(\mathbb Z/4\). Binary local invariants take values in
\(\mathbb F_2\) by doubling the numerator of the invariant in
\(\tfrac12\mathbb Z/\mathbb Z\).

Let \(\Sigma\) consist of infinity, 2, 431 and the four vertices.
The base has all lifting bits zero by the
\hyperref[th:primebits]{point at the origin of the cube}.
Choose four-Selmer cocycles \(x_4,y_4\) lifting a basis \(x,y\)
of two-Selmer on \(A\). Choose
\[
 d\gamma_4=y_4\smile x_4,\qquad \gamma=\gamma_4\bmod2 .
\]
This is possible since the local Kummer subgroups are self-annihilating
and the Brauer group injects into the sum of its local groups.
One may keep \(\gamma_4\) unramified outside \(\Sigma\).
At an extra odd prime its inertia restriction is a homomorphism
into \(\mu_4\) since the right side is unramified. It factors
through tame inertia and is a multiple of the Kummer cocycle of
that rational prime there. Subtract these multiples. The lifts,
the primitive and the torsion action factor as functions through
one fixed finite Galois group.

For a fixed Frobenius representative at \(r\) choose \(x_4,y_4\)
zero locally. Indeed \(g-1\) is invertible on four-torsion for that
three-cycle lift \(g\). Change by coboundaries and change the
primitive by the corresponding cup products with zero-cochains.
There are only finitely many such normalisations, all through the
fixed group. On the local group \(\gamma_4\) is then an unramified
character since \(r\equiv1\bmod4\). By the
\hyperref[th:jointpair]{first-pairing formula}
its reduction on Frobenius is zero exactly on \(\mathcal P\).
In fact the two normalised residual cocycles vanish locally, so the
local correction to the primitive is zero. In what follows take
\(r\in\mathcal P\), and let \(\chi\) be the character of \(r\).

Use the four-dimensional binary module \(D\) with action
\[
 g(a,v,c)=(a,gv+a x(g),c+e(y(g),gv)+a\gamma(g)).
 \tag{OS1}
\]
The primitive identity gives the group law. A cocycle
\((\chi,U,S)\) in this module means
\[
 dU=x\smile\chi,\qquad dS=y\smile U+\gamma\smile\chi .
 \tag{OS2}
\]
We require it unramified away from \(\Sigma,r\), with \(U\) locally
Kummer on \(\Sigma\), and \(S\) unramified at \(r\) in the normalisation
above. The character is zero at \(\Sigma\).

\begin{lemma}[One central evaluation]\label{th:spineval}
These data exist, and for every such choice
\[
           B_2(r)=\gamma_4(g)/2+S(g)\quad\text{in }\mathbb F_2 .
 \tag{OS3}
\]
In this formula \(g\) denotes a local arithmetic Frobenius also on
the varying cocycle. Only the first term uses the fixed group.
\end{lemma}

\paragraph{Proof.} Put \(R=\operatorname{Res}_{\mathbb Q(\sqrt r)/\mathbb Q}A\)
with the product polarisation after splitting. Record a point of
\(R[2^i]\) by the sum of its two coordinates and the second coordinate.
The action on \((a,b)\) is
\((ga,\chi(g)ga+(-1)^{\chi(g)}gb)\), using the integer lift
\(0,1\) of \(\chi\). By \hyperref[th:pairlaw]{the sum and diagonal sequence (R)}
there are two-Selmer lifts \(X=(x,u),Y=(y,v)\) on \(R\).
The first pairing on \(X,Y\) is \(B_2(r)+B_2(1)=B_2(r)\).
The proof there applies with the additional product empty, and
any lifts work because the diagonal lies in the radical.
Arrange the first coordinates exactly as written by coboundaries.

Pointwise multiplication gives \(U=u+\chi x\), so that
\(dU=x\smile\chi\). Conversely any such \(U\) with the indicated
conditions gives a permissible \(X\). At \(r\) local first cohomology
of \(V\) and of \(R[2]\) vanishes. At the old places the restriction
splits. Everywhere else the condition is unramified. The right side
for \(dS\) is a cocycle. Locally it is exact by the Kummer pairing
at the old places, by the normalisation at \(r\), and by
unramifiedness elsewhere. Apply Brauer injectivity again and remove
extra odd inertia by quadratic characters. Adding \(\chi\) if needed
makes \(S\) unramified at \(r\).

Here are the cochain signs in (OS3). Lift \(X\) as a cochain to
\(f=(x_4,\widetilde U+\chi x_4)\) on \(R[4]\). Its differential
is \((0,2b)\) with
\[
 2b=d\widetilde U-x_4\smile\chi
       +2(\chi x)\smile\chi+2\chi\smile U .
\]
This follows by expanding \(\chi(gh)=\chi(g)+\chi(h)-2\chi(g)\chi(h)\).
Take an arbitrary \(\mu_4\)-lift \(\widetilde S\) of \(S\). A primitive
for \(y\smile b\) is
\[
 \epsilon=
 \frac{-y_4\smile\widetilde U-\gamma_4\smile\chi+d\widetilde S}{2}
    + S\smile\chi+y\smile(\chi U+U).
 \tag{OS4}
\]
The numerator reduces to zero by (OS2). For the differential use
\(d\chi=2\chi\smile\chi\) integrally and, in binary cochains,
\[
 d(\chi U+U)=\chi\smile U+U\smile\chi+(\chi x)\smile\chi.
\]
These two identities give \(d\epsilon=y\smile b\).

Use \href{https://arxiv.org/pdf/2103.08530v3}{Morgan--Smith, Definition 3.2 and Theorem 1.3}
with the other argument on the left of the cup. To see the order
change directly, the homotopy for a two-cocycle \(b\) is
\(K(g,h)=e(b(g,h),y(gh))\). Its differential interchanges the two
products by addition. When \(b=dl\) locally, \(K\) differs from
\(l\smile y+y\smile l\) by the differential of \(e(l(g),y(g))\).
The diagonal pairs against the sum coordinate, which explains the
appearance of \(y\) alone.

At every place take a local four-Kummer lift of \(X\) with sum
\(x_4\). At the split places this uses the ordinary point Kummer
lifts on each factor. At \(r\) take the coboundary of a diagonal
lift since \(U\) is a coboundary there. Elsewhere unramified lifts
with the prescribed sum exist by choosing the value on Frobenius.
Indeed the projection of \(R[4]\) to its sum and its reduction to
\(R[2]\) jointly surject onto the fibre product over \(V\).
The local terms subtract the cup of \(y\) with the diagonal
difference. Thus in (OS4) one may replace the second coordinate
of \(f\) by that of the local lift when computing the invariant.

At \(\Sigma\), the numerator with this substitution represents
zero in \(H^2(\mu_4)\) by Kummer isotropy, so its half represents
zero in \(H^2(\mu_2)\) by the Brauer injections. The remaining
term \(y\smile U\) also vanishes in cohomology. At all good
places away from \(r\) use unramified cochains. At \(r\), \(y_4=0\),
\(\gamma_4\) is even and \(\widetilde S\) may be taken unramified.
Only \((\gamma_4/2+S)\smile\chi\) contributes. The invariant of an
unramified character against a uniformiser is its Frobenius bit.
This proves (OS3).

\subsection{A spin in degree eight}

Act by (OS1) on the eight points \(\Omega=\{(1,v,c)\}\).
The action is transitive. Over the residual field the two independent
cocycles surject jointly onto \(V^2\), by the evaluation argument in
\hyperref[th:jointpair]{Theorem G}.
Indeed the normal subgroup of order three in \(S_3\) has no fixed
vector, so \(H^1(S_3,V)=0\), and \(\operatorname{End}_{S_3}(V)=\mathbb F_2\).
Commuting two evaluations produces the independent central flip.
Let \(L\) be the degree-eight field of \(o=(1,0,0)\).
At a normalised prime the cycles have lengths \(1,1,3,3\),
with the two fixed points \(o\) and \((1,0,1)\). Mark a place in
the normal closure realising the chosen Frobenius. Write
\(\mathfrak r\) for the prime at \(o\) and
\(\mathfrak r_1,\mathfrak r_3\) for the linear and cubic primes
corresponding to \(c=1\).

\begin{theorem}[Octic residue formula]\label{th:spinresidue}
Within each normalisation and each occurring narrow ray class of
\(\mathfrak r\) modulo the places over \(\Sigma\) (use 8 at two and
exponent one at the odd primes), choose one marked reference
\(\mathfrak b\mid b\) in that class. For \(r\ne b\) take
\[
       (\alpha)=\mathfrak r/\mathfrak b,\qquad
       \alpha\equiv1\text{ on the finite modulus},\qquad \alpha\gg0 .
\]
There is a fixed finite Frobenius correction \(\eta_b\) on the
marked primes such that
\[
 (-1)^{B_2(r)}
  =\eta_b(r)
     \left(\frac{\alpha}{\mathfrak r_1}\right)_L
     \left(\frac{\alpha}{\mathfrak r_3}\right)_L .             \tag{OS5}
\]
The product is independent of the allowed generator. The choices of
marked prime and reference do not change the corrected expression.
\end{theorem}

\paragraph{Proof.} Fix a solution \(T_b=(\chi_b,U_b,S_b)\) of (OS2) at the
reference as in the lemma. Take the Kummer cocycle of \(\alpha\)
in the permutation module on \(\Omega\), with one square root per
embedding. Push it by the equivariant map sending each basis
element to its point in \(D\). Add the result to \(T_b\).
The first coordinate is \(\chi_r\) since \(N\alpha=r/b\).
At the old places the added cocycle is a coboundary by the ray
conditions. Its middle component there is a coboundary plus a
multiple of \(x\), hence Kummer. At \(b\) the inertia value of the
added cocycle on a tame generator is \(o\), exactly the inertia of
\(T_b\) in these coordinates. At \(r\) it too is \(o\), and
elsewhere outside \(\Sigma\) there is no ramification.
Here the middle component of \(T_b\) at \(b\) is locally a
\(V\)-coboundary, with trivial inertia, by the three-cycle action.

At \(r\) the last coordinate of the sum is unramified. Its added
value on Frobenius sums the Kummer signs over the two orbits
with \(c=1\). On each orbit this telescopes to the symbol in its
residue field, including the orbit of length three. Apply (OS3)
with \(\eta_b(r)=(-1)^{\gamma_4(g)/2+S_b(g)}\). These functions
factor through fixed finite groups. Formula (OS3) proves all the
choice assertions. In particular this spin uses other primes above
the \emph{same} rational prime, even though its construction involves
a reference.

\subsection{A conditional distribution theorem}

Use the following short-sum assumption, denoted here by (C). For every
fixed \(k\ge3\), every interval of length at most \(B\), and every
nonprincipal real Dirichlet character of modulus at most \(B^k\),
the sum on the interval is \(O_k(B^{1-\delta_k})\) for some
\(\delta_k>0\), uniformly in the initial point. This is
\href{https://arxiv.org/pdf/1809.09597\#page=7}{Conjecture \(C_k\) in Koymans--Milovic, \S{}2.5}
with \(Q=B^k\), decreasing the saving to absorb epsilon.
We use it only in the linear sums below. A fixed finite list of
fields requires just one sufficiently large \(k\).

\begin{theorem}[Individual second bits under short character sums]\label{th:spinsums}
Assume (C). On \(\mathcal P\) both second bits have relative
natural density \(1/2\), also on every nonempty Frobenius refinement
of positive density in any fixed finite Galois extension. Thus
each occurs infinitely often. Among all rational primes the set
of admissible primes giving rank zero and exact primary group
\((\mathbb Z/4)^2\) has density \(1/768\). No fixed finite
extension governs the individual bit even up to a set of relative
density zero. The other half survives to eight-Selmer.
No assertion of exact exponent eight follows from survival.

We give the analytic argument because
\href{https://arxiv.org/pdf/1809.09597\#page=2}{Koymans--Milovic, Theorem 1}
assumes a Galois field and excludes inverse pairs in the set of
automorphisms. Here we have a relation on embeddings of a possibly
nonnormal field. Some edges occur in both directions. The proof
uses the linear and bilinear sums of
\href{https://www.math.uci.edu/~krubin/preprints/spin.pdf}{Friedlander--Iwaniec--Mazur--Rubin}.
A square sieve on the product of the differences will separate the
asymmetric edges from all reciprocal pairs.
\end{theorem}

\subsubsection{The relation on embeddings}

\paragraph{Proof.} Take a finite Galois extension \(M/\mathbb Q\) containing
all the fixed data in (OS5), including normal closures of the ray fields,
the normalisations, all reference solutions and any prescribed extra
Frobenius test. Discard its ramified primes and the finitely many
references. Fix a conjugacy class in the required stratum and choose
a representative \(g\). Use the normalisation for this element.
Put \(J=M^{\langle g\rangle}\), of degree \(n\), with distinguished
embedding \(i_0\). Then \(L\subset J\). Count degree-one primes
\(\mathfrak p\) of \(J\) with Artin symbol \(g\) for \(M/J\).
Each rational prime in the conjugacy class has exactly
\(|C_{\operatorname{Gal}(M/\mathbb Q)}(g)|/|\langle g\rangle|\)
such primes, by counting cosets. This symbol is a ray condition
since \(M/J\) is cyclic. The prime below in \(L\) is \(\mathfrak r\)
and its ray class is fixed by \(g\).

On the \(n\) embeddings introduce the invariant directed relation
\(\mathcal I\) whose row at \(i_0\) consists of all embeddings
restricting to points of \(\Omega\) with last coordinate one.
The row is invariant under \(\langle g\rangle\), so translation
defines all rows. There are no loops. Crucially
\(\mathcal I\ne\mathcal I^t\). Over the residual field choose an
element \(h\) with \(e(y(h),x(h))=1\) and \(\gamma(h)=1\) using
the central flip. Then \(\gamma(h^{-1})=0\). The edge from \(i_0\)
to \(hi_0\) has no reverse. This argument survives every enlargement
of \(M\).

For \(z\in J\) put \(P(z)=\prod_{i_0\to j} z_j\in J\), where \(z_j\)
is its \(j\)-th conjugate. Partition \(\mathfrak p\) by ordinary
ideal class and choose a fixed integral inverse representative
\(\mathfrak c\), prime to the fixed moduli. Write
\((\pi)=\mathfrak c\mathfrak p\).
Now \(N_{J/L}\mathfrak c\cdot\mathfrak b\) is principal, with
generator \(d_0\). We may take
\(\alpha=u N_{J/L}(\pi)/d_0\) for a unit \(u\) of \(L\).
The unit needed to impose the ray conditions can be chosen from
a finite list by the residues and real signs of \(\pi\).
Taking norms of the residues in (OS5) to \(\mathbb F_r\) gives
\[
           w(\pi)\left(\frac{P(\pi)}{\mathfrak p}\right)_J .
 \tag{OS6}
\]
Indeed the conjugates restricting to each chosen point multiply
to the corresponding conjugate of \(N_{J/L}\pi\).
The constant product from \(u/d_0\) is in \(J\) since the row is
stable, so its symbol is a fixed quadratic ray character of
\(\mathfrak p\). This and the other restrictions give a bounded
weight \(w\) depending on finite residues and signs of \(\pi\).
All fixed local characters on \(\mathfrak p=(\pi)/\mathfrak c\)
can be read this way, allowing fixed valuations at the modulus.
Off the required ray classes take weight zero.

It remains to show cancellation in (OS6). We prove the estimate for
any such invariant loopless relation with one asymmetric edge.
Use a fixed finite set \(S\) of rational primes containing 2,
the ramified primes and all fixed supports and moduli. Count ideals
prime to \(S\). Whenever \(\mathfrak c\mathfrak a\) is principal,
extend (OS6) to \(\mathfrak a\) by averaging over its generators
\(\pi\) modulo squares of units, using zero off that class.
The weights may be taken invariant under squares of units by
averaging over their finite image in the residue and sign data.
This leaves the required prime values unchanged by (OS5), since
\(P\) carries squares to squares. Use the symbol zero at common
factors. Write \(s(\mathfrak a)\) for this bounded sequence.

\subsubsection{Linear sums}

On a dyadic norm interval \([X,2X]\) write \(B=X^{1/n}\).
We prove, uniformly over subintervals and integral ideals \(\mathfrak d\)
of norm \(\le B^\kappa\), for sufficiently small fixed \(\kappa>0\),
\[
   \sum_{\mathfrak d\mid\mathfrak a}s(\mathfrak a)
            \ll X B^{-\epsilon_0},\qquad \epsilon_0>2\kappa .
 \tag{OS7}
\]
Constants and positive exponents below may depend on the fixed data.
Generators can be counted once per unit-square orbit in a box of
side \(O(B)\) in a fixed integral basis beginning with 1. Along lines
parallel to 1 the domain consists of boundedly many intervals.
Here is one justification. Choose the representative of least Euclidean
length in the Minkowski embedding, breaking ties lexicographically.
The logarithmic unit lattice for squared units balances all absolute
values to within constant factors of \(B\). Hence for a minimal
representative each is \(O(B)\) and, by the norm, also \(\gg B\).
Inside these bounds only finitely many unit multipliers can compete.
The comparisons, sign restrictions and norm cut are polynomial
inequalities of bounded degree on each line.

Write \(\pi=a+\beta\) with the first coordinate removed from
\(\beta\). Discard \(\beta\)'s with coincident conjugates at cost
\(O(B^{n-2})\) such lines. Modulo \(\mathfrak a\) replace \(P(\pi)\)
by
\[
 c(\beta)=\prod_{i_0\to j}(\beta_j-\beta_{i_0}),\qquad
 D(\beta)=N_{J/\mathbb Q}c(\beta)=\prod_{i\to j}(\beta_j-\beta_i).
\]
The congruence follows from the polynomial expansion in \(\pi\)
with integral coefficients in \(J\). By quadratic reciprocity the
symbol becomes \((\pi/(c(\beta))_{S^c})_J\) up to a factor fixed
on each line and each of finitely many residue and sign classes.
In fact \((\pi)_{S^c}=\mathfrak a\) and the missing local Hilbert
symbols are fixed once the local square classes of \(\pi\) at \(S\)
are fixed. Common factors give zero on both sides.

Call a prime \(\ell\notin S\) bad for this line if, at a chosen
place of \(M\) over it, two distinct unordered pairs of conjugates
collide modulo the place. This is independent of the chosen place.
Increase \(S\) by fixed primes as necessary. For a good prime
dividing \(D(\beta)\) just one unordered pair collides. Frobenius
preserves the pair. If it exchanges the two indices, the common
residue still lies in \(\mathbb F_\ell\). Thus the local factor
away from the forbidden residue \(a=-\beta_i\bmod\ell\) is the
Legendre symbol of \(a+\beta_i\) to the power \(v_\ell(D(\beta))\).
This follows by taking residue norms, including degree two in
the exchanged case. At the forbidden residue it is zero.
An even exponent therefore gives only an exclusion.

Here are two exceptional-set estimates. Write \(m=n-1\).
In the estimates \(\tau>0\) is small and fixed later.

\begin{enumerate}
\item Outside \(O(B^{m-\tau/2})\) lines the product of the distinct
   bad primes is at most \(B^\tau\). Indeed the index form
   \(F=\prod_{i<j}(\beta_i-\beta_j)/\sqrt{\operatorname{disc}J}\)
   is an integral polynomial up to sign by the change-of-basis
   determinant. Its linear factors over \(M\) are pairwise
   nonproportional on the complement of 1. Choose a primitive
   integral direction nonzero on each and use it as last coordinate.
   Bad primes divide both \(F\) and its last derivative. The
   resultant in the other variables is nonzero and the leading
   coefficient is a nonzero constant. Thus there are
   \(O(\ell^{m-2})\) bad residues modulo \(\ell\). For
   \(B^\tau<\ell\le B\) sum this bound by boxes. For \(\ell>B\)
   each nonzero resultant value has \(O(1)\) such prime factors
   and each allows \(O(1)\) last coordinates. Zero resultant
   values cost \(O(B^{m-1})\) lines by the polynomial zero bound.
   If all bad primes are small but their product is too large,
   select a squarefree divisor in \((B^\tau,B^{2\tau}]\).
   Summing \(O(B^m C^{\omega(d)}/d^2)\) for these divisors proves
   the estimate for \(2\tau<1\).

\item Outside \(O(B^{m-\epsilon_1})\) lines there is a good prime
   of \emph{odd} exponent in \(D(\beta)\) not dividing \(N\mathfrak d\).
   Otherwise, after the first exclusion, \(D(\beta)=d z^2\)
   for a signed squarefree integer \(|d|\ll B^{\tau+\kappa}\).
   For fixed \(d\) apply the square sieve using completely split
   primes in \(M\) in \([B^{1/4},2B^{1/4}]\), omitting divisors
   of \(d\). There are \(\gg B^{1/4}/\log B\) by Chebotarev.
   For a nonzero square \(dD(\beta)\) all but \(O(1)\) of the
   corresponding symbols equal one. Bound the count by summing
   the square of their sum over the full box and dividing by a
   constant times the squared number of primes. The diagonal
   costs \(O(B^{m-1/4}\log B)\). At a split prime the complete
   character average is \(O(\ell^{-1/2})\). To see this, restore
   the translation coordinate, making the \(n\) conjugates
   independent variables over \(\mathbb F_\ell\). Hold all but
   the endpoints of one asymmetric edge fixed. The remaining
   sum has kernel \((\frac{x-y}{\ell})\) between two bounded
   weights. Its operator norm is \(\sqrt\ell\) by quadratic
   character orthogonality. For two distinct primes the complete
   averages multiply. Partitioning the box modulo their product
   costs another \(O(B^{m-1/2})\) per normalised average.
   This proves the claimed saving for \(\tau+\kappa<1/8\).

\end{enumerate}
On the remaining lines, restrict \(a\) to progressions modulo
a fixed integer times the product of bad primes and \(N\mathfrak d\),
using the least common multiple. This fixes the ideal divisibility
test \(\pi\in\mathfrak c\mathfrak d\) and the bad local factors,
which depend only on residues. Absorb the fixed support of
\(\mathfrak c\) into the fixed integer. By the Chinese remainder
the good odd-exponent factors away from this modulus form one
shifted nonprincipal real character with modulus
\(\le |D(\beta)|\ll B^{n(n-1)}\). Expand the good even-exponent
exclusions by inclusion-exclusion, at cost \(B^{o(1)}\) terms.
Each resulting progression still has step coprime to this character
modulus. Its affine argument becomes a shift after factoring out
the step. Apply (C) with \(k>n(n-1)+1\) and a constant multiple
of \(B\). The bound per line is
\(O(B^{1-\delta_k+\tau+\kappa+o(1)})\).
Choose \(\tau<\min(1/32,\delta_k/4)\), then \(\kappa\) sufficiently
small compared with \(\tau\). The exceptional lines have trivial
bound \(O(B)\) each, proving (OS7).

\subsubsection{Bilinear sums and prime isolation}

For dyadic factors with norms \(M_1\le M_2\), \(M_1M_2\asymp X\)
and \(M_1\ge B^{\kappa/2}\), we claim unconditionally that
\[
 \sum_{\mathfrak a,\mathfrak b}
   a_{\mathfrak a} b_{\mathfrak b}\,s(\mathfrak a\mathfrak b)
              \ll X^{1-\epsilon_2}                                      \tag{OS8}
\]
for weights bounded by fixed powers of divisor functions and logarithms.
The extension field denoted by \(M\) remains fixed.

Partition by ordinary ideal classes. Choose generators \(\alpha,\beta\)
of the two ideals times fixed inverse representatives. Include the
supports of all these representatives in \(S\) from the start, excluding
only finitely many target primes. Choose generators of size
\(O(M_i^{1/n})\) in all coordinates as above. The generators for
the product in the sum defining \(s\) are
\(\xi\alpha\beta\) modulo unit squares for finitely many fixed
\(\xi\), all units away from \(S\). Partition by fixed local data of
the generators at \(S\), including signs. Multiplicativity separates
all factors except
\[
       (P(\beta)/\mathfrak a)_J\ (P(\alpha)/\mathfrak b)_J .
\]
By reciprocity the second factor can be replaced by
\((P^t(\beta)/\mathfrak a)_J\) up to fixed local signs, where \(P^t\)
uses the transposed relation. For each orbit of directed pairs,
work over the fixed field of the stabiliser of a representative
pair. The two projections give embeddings of \(J\). The norm of
the second copy of \(\beta\) to the first copy is the product for
that orbit. The norm identity for residue symbols upstairs,
quadratic reciprocity there and projection to the other copy give
the assertion, including simultaneous zeros at common divisors.
This argument needs no automorphism of \(J\) realising that orbit.

The cross term is therefore a multiplicative function
\(K_{\mathfrak a}(\beta)\), periodic modulo \(N\mathfrak a\)
in all coordinates, including its zeros. If a rational prime
divides \(N\mathfrak a\) exactly once, the corresponding character
on units is nontrivial. Indeed the unique distinguished index over
this prime is fixed by Frobenius. The factors in its row and column
are norms from the other Frobenius orbits, with an odd multiplicity
on at least one orbit by asymmetry and transitivity. The residue
algebra is a product of finite fields and the norms are surjective.
The period assertion can also be seen from these residue algebras
at arbitrary primes of the ideal, since only reduction modulo each
rational prime is used.

For detail on the bilinear saving, raise the inner sum over \(\beta\)
to a fixed power \(k_0>4n\), using Hölder in \(\mathfrak a\).
The products \(z=\beta_1\cdots\beta_{k_0}\) lie in a box of side
\(O(H)\) where \(H=M_2^{k_0/n}\), with coefficients \(O(X^{o(1)})\).
Indeed the factorizations of \((z)\) give this bound by the divisor
estimate and there is one chosen generator per ideal.
Cauchy--Schwarz in \(z\), enlarging the unweighted second moment
to the whole integral box, gives for the original sum \(S'\)
\[
 |S'|^{2k_0}\ll X^{o(1)} M_1^{2k_0-2} M_2^{k_0}
 \sum_{\mathfrak a,\mathfrak a'}
 \left|\sum_{z\ {\rm in\ box}}
   K_{\mathfrak a}(z)K_{\mathfrak a'}(z)\right| .
\]
If \(N(\mathfrak a\mathfrak a')\) has a prime dividing exactly
once, the complete average vanishes by the preceding observation.
Box completion costs \(O(H^n M_1^2/H)\) per pair. Otherwise
that norm is squarefull. There are \(O(M_1^{1+o(1)})\) such pairs
by writing squarefull integers as \(u^2v^3\) and bounding ideal
divisors. Their trivial bound \(O(H^n)\) proves (OS8).
A product interval cutoff costs only a logarithm. For instance
insert the truncated Perron integral for each half-integer
endpoint at real part \(1/\log X\) and height \(X^4\).
The norm products are integers at distance at least \(1/2\) from
the endpoint, so the truncation error per term is \(O(X^{-3})\)
on this dyadic range. The imaginary powers separate.

Finally on ideals let \(1\) be the constant function, \(\mu\)
the Möbius function and \(\Lambda=\mu*\log N\).
Split \(\mu,\Lambda\) at \(U=B^{\kappa/2}\), with subscripts
\(s,l\) for the two pieces. The convolution identity
\[
 \Lambda=\Lambda_s+\mu_s*\log N-\mu_s*1*\Lambda_s
                         +(\mu_l*1)*\Lambda_l
\]
follows from \(1*\Lambda=\log N\).
Use (OS7) and partial summation for the middle terms since the small
product has norm at most \(B^\kappa\), and (OS8) on dyadic blocks
of the last term. Dyadic endpoints can shorten these intervals or
halve the lower bound for \(M_1\), without changing the savings.
Prime powers and prime ideals of higher residue degree contribute
\(O(X^{1/2}\log^2 X)\). Removing the logarithm and summing dyadically
proves cancellation with a power saving for (OS6). Returning through
the constant fibre count and summing the finitely many Frobenius
strata proves the theorem. A proposed finite governing field can
itself be included in \(M\), contradicting balance on each of its
occurring classes.

For the bare half-density result the construction has a fixed
finite maximum degree \(n\), so only one fixed instance of (C)
is needed. Ruling out \emph{all} proposed governing fields by this
argument uses (C) for arbitrarily large fixed exponents. The
square sieve and bilinear estimate do not remove the need for
short sums in (OS7).

\subsection{A fixed-divisor test for prime spins}

The conditional proof uses a power saving in (OS7). We can isolate the part of that estimate still needed for the prime law.
For each \emph{fixed} divisor it suffices to improve a bound
\(O(R/\log R)\) to little-oh. The rate may depend on the divisor.

Fix one field and one sequence \(s\) from
the construction of (OS6), including the
class and residue restrictions. Denote the field by \(F\), its degree
by \(n\), and ideal norm by \(N\). Put \(a=s\xi\) for \emph{any}
completely multiplicative ideal weight \(|\xi|\le1\). Write
\[
 S_{\mathfrak d}(R,t)=
 \sum_{\substack{R<N\mathfrak n\le t\\\mathfrak d\mid\mathfrak n}}
        a(\mathfrak n)\log N\mathfrak n,\qquad
 P(R,t)=\sum_{R<N\mathfrak p\le t}a(\mathfrak p)\log N\mathfrak p ,
\]
where \(\mathfrak p\) runs over prime ideals.

\begin{theorem}[Prime isolation with a summable divisor tail]\label{th:spin-tail}
There are constants \(C,\eta,\epsilon>0\) depending only on the fixed
data such that for \(R\) sufficiently large, \(R<t\le2R\) and
\(1\le U,D\le R^\eta\),
\[
 \begin{split}
 \sum_{D\le N\mathfrak d<2D}|S_{\mathfrak d}(R,t)|
    &\ll R\,(\log(2D))^C/\sqrt D,\\
 P(R,t)&=\sum_{N\mathfrak d\le U}\mu(\mathfrak d) S_{\mathfrak d}(R,t)
     +O\left(R\,\frac{(\log(2U))^C}{\sqrt U}+R^{1-\epsilon}\right).
 \end{split}                                                     \tag{OS8a}
\]
The first bound uses a common endpoint \(t\). Both are uniform in
\(\xi\). The theorem uses neither (OS7) nor (C).
\end{theorem}

To compare, \href{https://arxiv.org/pdf/1110.6331\#page=24}{Friedlander--Iwaniec--Mazur--Rubin, Proposition 5.2}
takes power estimates on congruence sums and bilinear sums and gives
a power estimate on primes. Here the aim is to leave just the small
divisors in the main term. When the short factor has norm \(M\),
a loss of \(\log R\) instead of \(\log(2M)\) would prevent us from
taking \(U\) fixed. We pay for the prime weight by an upper-bound
sieve on the \emph{long} generators after squaring.

\subsubsection{The short factor}

Take \(V_0=R^{1/(200n)}\). For dyadic norms
\(N\mathfrak a\asymp M,\ N\mathfrak b\asymp B\), with
\(1\le M\le 4V_0^2\), \(MB\asymp R\), consider
\[
 \sum_{R<N(\mathfrak a\mathfrak b)\le t}
     u_{\mathfrak a} v_{\mathfrak b}\, a(\mathfrak a\mathfrak b).
\]
Here the dyadic ranges are contained in \([M,2M)\) and
\([B,2B)\) respectively and may be shortened.
Allow \(u_{\mathfrak a}\) bounded by a fixed power of the ideal
divisor function times a fixed power of \(\log(2M)\), and either
\(|v_{\mathfrak b}|\le1\) or \(|v_{\mathfrak b}|\le\Lambda(\mathfrak b)\).
We claim a bound
\[
                  \ll R\,(\log(2M))^C/\sqrt M .                 \tag{OS8b}
\]
In this estimate \(C\) can also depend on the fixed coefficient powers.

Use the class and local partitions and reciprocity of
the bilinear calculation.
All factors except \(K_{\mathfrak a}(\beta)\) enter one or the other
coefficient, including the two factors of \(\xi\).
Here \((\beta)=\mathfrak c\mathfrak b\) with a fixed inverse class
representative supported over the fixed set of primes. The chosen
generators for different \(\mathfrak b\) are distinct lattice points
in an integral coordinate box of side \(O(B^{1/n})\).
Two properties are essential. The kernel is bounded by one and
periodic modulo \(N\mathfrak a\) in each coordinate. The product
\(K_{\mathfrak a}\overline{K_{\mathfrak a'}}\) has complete mean
zero modulo \(H=N(\mathfrak a\mathfrak a')\) unless \(H\) is
squarefull. In fact at a rational prime of exponent one the asymmetric
edge gives a nontrivial quadratic character in one residue-field
coordinate, and the other kernel is constant at that prime.

The number of squarefull pairs, counted with
\(|u_{\mathfrak a}u_{\mathfrak a'}|\), is
\(O(M(\log(2M))^C)\). For fixed norm product \(j\) the weight is
at most \((\log(2M))^C\tau_c(j)\) for some fixed \(c\), by ideal
factorisation above each rational prime. Write \(j=u^2v^3\)
and use \(\tau_c(u^2v^3)\le\tau_{c'}(u)\tau_{c'}(v)\)
with a larger fixed index. Indeed one can divide an ordered
decomposition of twice an exponent into two ordered decompositions
of that exponent, and likewise for three. Fixed powers of divisor
functions are also bounded by a higher divisor function, by common
refinement. Now use \(\sum_{u\le Y}\tau_{c'}(u)\ll Y(1+\log Y)^{c'-1}\)
and \(\sum_v\tau_{c'}(v)v^{-3/2}<\infty\).

\subsubsection{Keeping the logarithm on prime ideals}

For the unweighted case use the entire box with weight one.
For the prime case discard powers of exponent at least two at a
cost \(O(M(\log(2M))^C\sqrt B(\log B)^2)\), within (OS8b).
We need a nonnegative weight \(w(\beta)\) on the box, at least
one on the selected prime generators, with
\[
 \sum_\beta w(\beta)\ll B\,\frac{(\log(2M))^C}{\log R},\qquad
 \left|\sum_\beta w(\beta) K_{\mathfrak a}(\beta)
                   \overline{K_{\mathfrak a'}(\beta)}\right|
       \ll B^{1-1/n} M^2 Z^6                                    \tag{OS8c}
\]
for nonsquarefull \(H\), where \(Z=R^{1/(25n)}\).
For weight one the corresponding bounds are \(O(B)\) and
\(O(B^{1-1/n} M^2)\), by tiling with complete periods.

Take the divisor-closed set \(\mathcal D\) of squarefree ideals of
norm at most \(Z\), supported outside the fixed primes and above
rational primes greater than the upper endpoint of the short range.
Write \(\phi(\mathfrak l)=|(\mathcal O_F/\mathfrak l)^\times|\)
with value one at the unit ideal. Put
\[
 G=\sum_{\mathfrak l\in\mathcal D}1/\phi(\mathfrak l),\qquad
 \sum_{\substack{\mathfrak d\in\mathcal D\\\mathfrak l\mid\mathfrak d}}
       \frac{\lambda_{\mathfrak d}}{N\mathfrak d}
        =\frac{\mu(\mathfrak l)}{\phi(\mathfrak l)G}
       \quad(\mathfrak l\in\mathcal D).
\]
Möbius inversion gives \(\lambda_1=1\) and
\(|\lambda_{\mathfrak d}|\le N\mathfrak d\). The Selberg square
\[
          w(\beta)=\left(\sum_{\mathfrak d\in\mathcal D,\ \beta\in\mathfrak d}
                                \lambda_{\mathfrak d}\right)^2
\]
equals one on the required generators since \(N\mathfrak b>Z\)
and we excluded the support of \(\mathfrak c\).

For completeness \(G\gg\log Z/(\log(2M))^C\).
The reciprocal norm sum up to \(Z\) is \(\gg\log Z\).
Already principal ideals give this by counting generators in dilates
of a fixed archimedean box away from the coordinate hyperplanes.
Choose geometrically separated scales so the norm ranges are disjoint.
The unit ratios in each box belong to a fixed finite set. Removing
all prime ideals above the excluded primes costs at most their Euler
product, \(O((\log(2M))^C)\) by the rational Mertens bound and the
fixed degree. Group the remaining ideals by their radical and sum
all powers of its primes. The weight of one radical \(\mathfrak l\)
is then at most \(1/\phi(\mathfrak l)\).

On expanding the square, membership in
\(\mathfrak j=[\mathfrak d,\mathfrak e]\) has density \(1/N\mathfrak j\)
and period \(N\mathfrak j\le Z^2\) in each integral coordinate.
The main coefficient for the first sum of (OS8c) is
\[
 \sum_{\mathfrak d,\mathfrak e}
    \frac{\lambda_{\mathfrak d}\lambda_{\mathfrak e}}
         {N[\mathfrak d,\mathfrak e]}
 =\sum_{\mathfrak l\in\mathcal D}\phi(\mathfrak l)
      \left(\sum_{\mathfrak l\mid\mathfrak d}
                \frac{\lambda_{\mathfrak d}}{N\mathfrak d}\right)^2
 =1/G
\]
by expanding the norm of the gcd. In the second sum the main
coefficient is zero term by term since \(N\mathfrak j\) is coprime
to \(H\). Tile the box with periods of side at most \(O(M^2 Z^2)\).
The boundary costs \(O(B^{1-1/n}M^2 Z^2)\) per pair of divisors.
There are \(O_F(Z)\) ideals up to norm \(Z\), by the same balanced
generator boxes in finitely many classes. Summing the absolute
weights costs at most \(O_F(Z^4)\). This proves (OS8c).

To impose the product interval without a loss in \(R\), order the
short ideals by norm, breaking ties arbitrarily. Each long generator
selects an interval in this list. Pad the list to a power of two and
write any interval as at most two binary blocks at each depth. Its
squared sum is bounded by \(O(\log(2M))\) times the sum of squared
sums over \emph{all} blocks of this tree. At each depth every ordered
pair of short ideals occurs together at most once. Apply (OS8c)
after expanding these block squares. With the prime weight,
\[
 \sum_\beta w(\beta)
     \max_{\mathcal I}
     \left|\sum_{\mathfrak a\in\mathcal I}
                  u_{\mathfrak a} K_{\mathfrak a}(\beta)\right|^2
       \ll \frac{BM(\log(2M))^C}{\log R}.
\]
Indeed the squarefull pairs use the first bound of (OS8c). All other
pairs cost at most \(O(B^{1-1/n}M^4 Z^6(\log(2M))^C)\), absorbed
since \(M\le4R^{1/(100n)}\) and \(B\asymp R/M\). With weight one
the bound is \(BM(\log(2M))^C\). Cauchy--Schwarz over the long ideals
now gives (OS8b). In the prime case use
\(\sum_{N\mathfrak b\asymp B}\Lambda(\mathfrak b)\ll_F B\)
by the rational Chebyshev bound and pay at most \(\log(2R)\)
in the second moment. This is precisely the factor saved in (OS8c).

\subsubsection{Two uses of the short-factor estimate}

\paragraph{Proof of (OS8a).} In the first sum choose phases on the divisors
of norm in \([D,2D)\) to turn the sum of absolute values into
one sum. Call these coefficients \(u\), zero elsewhere. The weight
on \(\mathfrak n\) is
\[
           (u*1)\log N=(u\log N)*1+u*1*\Lambda .
\]
Here \(*\) denotes ideal convolution and plain products are pointwise.
Apply (OS8b) to the first term. In the second, for
\(N\mathfrak l\le V_0\) in the \(\Lambda\)-variable combine
\(\mathfrak d\mathfrak l\) as the short factor. Its coefficient
is bounded by the logarithm of its norm since \(1*\Lambda=\log N\).
Its norm lies between \(D\) and \(2DV_0\). For \(N\mathfrak l>V_0\),
use \(u*1\) as the short coefficient when its argument has norm at
most \(V_0\). It is divisor bounded and the long weight is now
\(\Lambda\). In both uses of (OS8b) sum the geometric tail
\[
 \sum_{j\ge0}\frac{(\log(2^{j+1}D))^C}{\sqrt{2^jD}}
                    \ll \frac{(\log(2D))^C}{\sqrt D}.
\]
When both variables exceed \(V_0\), (OS8) saves a fixed power after
dyadic partition and the product cutoff. Its proof works for a
lower endpoint \(R^{1/(200n)}\) since the exponent of the inner
moment can be any fixed integer greater than \(4n\). This last cost
is \(O(R^{1-\epsilon})\) for some fixed \(\epsilon>0\). Take
\(0<\eta<\min(1/(200n),\epsilon)\) to absorb it in the first
bound of (OS8a).

For the second assertion put \(\mu_U=\mu\,\mathbf1_{N\le U}\) and
\(\Lambda_V=\Lambda\,\mathbf1_{N\le V_0}\). On norms above \(R\)
there is an exact identity
\[
 \Lambda-(\mu_U*1)\log N
   = ((\mu-\mu_U)*1)*(\Lambda-\Lambda_V)
                       - (\mu_U*\Lambda_V)_{>U}*1 .            \tag{OS8d}
\]
Indeed distribute \(\log N\) over convolution as before and use
\(\mu*\Lambda=-\mu\log N\), obtained by differentiating
\(\mu*1=\mathbf1_{\mathfrak n=1}\) in this sense. The term
\(\Lambda_V\) alone vanishes here. Below or at \(U\) the two
truncated factors of \(\mu_U*\Lambda_V\) give the full convolution,
so these terms cancel.

In the first convolution on the right, the first factor vanishes
up to \(U\) and is divisor bounded. The second vanishes up to
\(V_0\). Apply (OS8b) up to \(V_0\) in the first variable, then (OS8).
In the last convolution the first variable lies in \((U,UV_0]\)
and its coefficient is at most its log norm in absolute value.
Apply (OS8b) again. The same geometric sum starting at \(U\)
gives the second bound of (OS8a) after removing higher prime powers.

\subsubsection{The remaining boundary for individual primes}

For the unweighted sum on multiples of each fixed \(\mathfrak d\)
partial summation in (OS8a) gives, uniformly in \(t\),
\[
 \sum_{\substack{R<N\mathfrak n\le t\\\mathfrak d\mid\mathfrak n}}
                  s(\mathfrak n)\xi(\mathfrak n)
                     = O_{\mathfrak d}(R/\log R).                \tag{OS8e}
\]
Suppose for \(\xi=1\) this is little-oh for every \emph{fixed squarefree}
\(\mathfrak d\) in the finitely many sequences for the desired
Frobenius strata. Then the two bits have equal relative natural
density on those strata. Indeed take \(U\) fixed first. By partial
summation each term on the right of (OS8a) before the error is \(o(R)\).
Take the limsup after division by \(R\), then let \(U\) tend to
infinity. This proves \(P(R,t)=o(R)\). Discard the higher residue
degrees, undo the constant fibre count of (OS6), and sum dyadically
before removing the log weight. Chebotarev gives the positive
denominator on each occurring stratum. To exclude every finite
governing field by this test one needs the improvement separately
after each fixed refinement. For the unrefined density one only
needs the original fields. Failure of balance therefore forces
a positive limsup of the absolute sum in (OS8e), divided by
\(R/\log R\), for one sequence and one fixed squarefree divisor.

\subsection{The range without a short-sum hypothesis}

A long character sum on one generator line is harmless. The shift in
the linear sums records the value of \emph{two} conjugates
at every prime of the primitive conductor. We use both congruences to
bound repetitions of a shift, and their difference to bound repetitions
of a conductor. This gives an unconditional range and a necessary
condition for failure of the prime law.

Return to one field \(J\) and one sequence (OS6), with \(n=[J:\mathbb Q]\ge8\),
\(R=B^n\), \(\xi=1\), and a fixed squarefree ideal \(\mathfrak d\).
Remove the fixed rational primes in \(S\) and those under \(\mathfrak d\).
For a line \(\pi=a+\beta\) with distinct conjugates of \(\beta\), let
\(q=q_\beta\) be the product of the remaining good primes of odd exponent
in \(D(\beta)\). At each \(\ell\mid q\) let \(z_\beta\bmod\ell\) be the
common value of the colliding conjugates. Put
\[
 \chi_q(x)=\prod_{\ell\mid q}\left(\frac{x}{\ell}\right),\qquad
 \rho=\frac{n}{3n-4},\qquad
 \theta=\frac{n(1+\rho)}2=\frac{2(n+\rho)}3,\qquad
 H=\lfloor B^{1-\rho}\rfloor .
\]
Thus the character on the line is \(\chi_q(a+z_\beta)\), before
the remaining residue tests. All conductors are \(\le C_J B^k\),
where \(k\) can be taken to be the number of unordered pairs with
just one directed edge. Indeed a good odd collision uses such a
pair. The product of its conjugate differences over \emph{all} such
pairs, oriented by their edges, is a nonzero rational integer
divisible by \(q\). In particular \(k\le n(n-1)/2\).

\begin{theorem}[Conductor range without short sums]\label{th:spin-range}
For any sufficiently small fixed \(\varepsilon>0\), the part of (OS8e)
on lines with \(q_\beta\le B^{\theta-\varepsilon}\) is
\(O(R^{1-\delta})\) for some \(\delta>0\), uniformly in \(t\).
One can sum absolute values across lines in the balanced generator box of (OS7).
Lines with coincident conjugates can be included at trivial cost.
The cutoff in terms of the ideal norm scale is
\(R^{2(n-1)/(3n-4)-\varepsilon/n}\). It exceeds \(B^4\) for small
\(\varepsilon\), even at \(n=8\). The same saving holds at larger conductors
with at most one prime factor above \(B^{1-\varepsilon}\) and
none above \(B^{2(1-\varepsilon)}\).
\end{theorem}

\begin{theorem}[Necessary large values for a prime bias]\label{th:spin-required}
If the relative half-density fails on the original stratum or on a
specified fixed positive-density Frobenius refinement, there is a
single sequence and fixed divisor as above and a constant \(c>0\)
with the following property. For every sufficiently small fixed
\(\varepsilon>0\) there are arbitrarily large \(B\) and one dyadic
range \(Q\le q<2Q\) in
\[
                 B^{\theta-\varepsilon}\le q\le C_J B^k
\]
(allow truncated end ranges) for which
\[
 \left|\sum_{h=1}^H\chi_q(z+h)\right|> c\,H/\log H                 \tag{OS8f}
\]
holds for at least \(B^{n+\rho-\varepsilon}\) distinct pairs
\((q,z\bmod q)\), involving at least \(B^{n/2-\varepsilon}\)
distinct odd squarefree \(q\). All these moduli occur on the actual
lines and each has a prime factor exceeding \(B^{2(1-\varepsilon)}\)
or two exceeding \(B^{1-\varepsilon}\). Each counted shift has the form
\((a+z_\beta)/(m u)\bmod q\) with \(|a|\ll B\),
\(m\le(\log B)^{O(1)}\), \(1\le u\le B^\rho\), and \(m u\) a unit
modulo \(q\).
\end{theorem}

Consequently, for the desired fixed fields, it would suffice to
bound \emph{either} exceptional count by a power less than its indicated
limiting exponent, for every fixed \(c>0\) and a sufficiently small
cutoff loss. This test permits exceptional conductors and asks for
one interval length. It remains open. The count of shifts is an
absolute count in a very sparse family, so a small exceptional
\emph{proportion} among all shifts would not by itself suffice.

\subsubsection{Passing to progressions without losing a logarithm}

We prove the two conductor assertions together. Write \(T\) for the upper cutoff on products
of bad primes. It will be a small power of \(B\) for the first
assertion and \((\log B)^{10}\) for the second. The first
exceptional-set estimate with \(B^\tau=T\) costs
\(O(B^n T^{-1/2})\) in the sum. This holds also for the logarithmic
choice, by summing \(C^{\omega(d)}/d^2\) above \(T\) and using the
same resultant bound for primes bigger than \(B\). The second
exceptional-set estimate discards \(q=1\) at power cost, using any
small fixed power cutoff majorising \(T\).

For each remaining line write \(E_\beta\) for the squarefree product
of good primes of positive even exponent outside the fixed support.
In inclusion-exclusion keep \(e\mid E_\beta\) up to \(T\).
For a given \(e\) only one residue modulo \(e\) is excluded at all
its prime factors simultaneously. Its term therefore costs
\(O(B/e+1)\) before cancellation. For squarefree \(e\le B\),
\[
 \#\{\beta:e\mid E_\beta\}
   \ll B^{n-1} C^{\omega(e)}/e .
\]
Indeed the nonzero index form has bounded degree and at most
\(C\ell^{n-2}\) zeros modulo \(\ell\) outside fixed primes. Use
the Chinese remainder theorem and count full or partial boxes.
The terms \(e>B\) and all the \(+1\)'s cost \(B^{n-1+o(1)}\)
by the divisor bound on \(D(\beta)\). Thus truncation costs
\(O(B^n T^{-1/2}+B^{n-1+o(1)})\), and importantly
\[
             \sum_\beta\sum_{e\mid E_\beta,\ e\le T}1/e
                         \ll B^{n-1}.                          \tag{OS8g}
\]

Let \(L_\beta\ll_{\mathfrak d} T\) be the product of the bad
primes outside the fixed support times a fixed modulus for the
remaining local conditions. For each retained \(e\) the sum splits
into \(O(L_\beta)\) boundedly weighted progressions of step
\(m=eL_\beta\), prime to \(q\), over intervals inside \([-CB,CB]\).
This includes the bounded number of intervals from the archimedean
conditions. If all the progression sums on a line are at most
\(\Delta B/m\) in absolute value, the retained contribution is
\(\ll\Delta B\sum_{e\mid E_\beta,e\le T}1/e\). On any exceptional
line we may bound the original sum by \(O(B)\). Hence the total
over any set of lines is bounded in absolute value, even with
independent phases on the lines, by
\[
 \ll B^n(T^{-1/2}+\Delta)+B^{n-1+o(1)}
       +B\,\#\{\beta:\text{some progression exceeds }\Delta B/m\}.
                                                                  \tag{OS8h}
\]
The mean in (OS8g) lets us take \(\Delta\) a small constant times
\(1/\log B\) when testing a persistent bias.

\subsubsection{Repetitions of a conductor}

Fix an odd squarefree \(q\) in the range and specify the colliding
pair at a chosen place over each \(\ell\mid q\). There are
\(B^{o(1)}\) specifications. In the integral basis, consider the
lattice of \(x\in\mathcal O_J\) satisfying the prescribed equalities
between the two conjugates at each of those places. Let the lattice
points in a box of radius \(CB\) span a space of dimension \(r\).
Intersect the lattice with that space and write \(V\) for its
covolume in the space. We have
\[
                V\gg q^{\max(0,2r/n-1)}.                       \tag{OS8i}
\]

Indeed form the \(n\)-by-\(r\) matrix of conjugates of a basis of
this intersection. Every maximal minor is \(O_J(V)\) by the fixed
linear map on exterior powers. The nonzero minors form a
Galois-stable collection up to signs, so the square of their product
is a nonzero rational integer. By transitivity each row occurs
in a proportion \(r/n\) of the nonzero minors. At least a proportion
\(2r/n-1\) of them contain \emph{both} colliding rows,
so vanish at the chosen place. The primes are unramified. Comparing
divisibility of the squared product at every \(\ell\mid q\) with
its size proves (OS8i).

The number of lattice points in the box is \(O(B^r/V)\). To see
this, take \(r\) independent points in it and pack translates of
their fundamental parallelepiped in an enlarged box, one coset at
a time. The number of cosets is its volume divided by \(V\).
For \(q\ge B^{n/2}\), (OS8i) gives \(O(B^{n/2})\) points, including
the case \(r\le n/2\). Each line gives \(\gg B\) such points by
varying the first coordinate in a sufficiently large box. Thus
\[
       \#\{\beta:q_\beta=q\}\le B^{n/2-1+o(1)}
                       \qquad(q\ge B^{n/2}).                   \tag{OS8j}
\]

\subsubsection{Repetitions of a shift}

Take \(Q\le q<2Q\), with \(Q\ge B^{1/2}\). Fix \(m\) and select one
offending progression of that step on each offending line. Choose
an amplification bound \(U\ge1\) with \(mUH=o(\Delta B)\).
Use \(u=1\) for bounded \(U\), or \(1\le u\le U\) coprime to \(q\)
when \(U\) grows. There are at least \(U B^{-o(1)}\) such integers
uniformly, by inclusion-exclusion with error \(O(2^{\omega(q)})\)
and the choice 1 if that error dominates.

Translating the summation variable by \(muh\) changes the sum
by at most \(2uh\) endpoint terms. Average over \(1\le h\le H\)
and factor out \(\chi_q(mu)\). For each \(u\) at least
\(\gg\Delta B/m\) of the integers \(a\) on the progression give
\[
 z=(a+z_\beta)/(mu)\pmod q,\qquad
           \left|\sum_{h=1}^H\chi_q(z+h)\right|> c_0\Delta H       \tag{OS8k}
\]
for a fixed small \(c_0>0\). This follows by the triangle inequality
since the progression has at most \(C'B/m\) terms.

For a fixed \(q,z,m\) and a specification of pairs, two contributing
fractions \(x=(a+\beta)/u\), \(x'=(a'+\beta')/u'\) have
\[
       q^2\mid N_{J/\mathbb Q}\big(u'(a+\beta)-u(a'+\beta')\big).
\]
In fact both conjugates defining the pair reduce to \(mz\) for each
fraction, giving two vanishing factors in the norm at a single
unramified place. Thus distinct fractions are separated by
\(\gg Q^{2/n}/U^2\) in the largest archimedean coordinate.
On \(u\asymp U'\le U\) use \(U'\) in place of \(U\). Packing in a
box of radius \(O(B/U')\) gives \(O((1+BU'/Q^{2/n})^n)\) fractions.

Require additionally that \(u\) be coprime to one chosen nonzero
integral coordinate of \(\beta\) after the first. The same count of
\(u\)'s holds with \(q\) multiplied by this coordinate in the coprimality
test, since the product remains polynomially bounded. Now \(u\) is
the reduced denominator of the fraction in the integral basis, so
each fraction accounts for at most one triple \((\beta,a,u)\).
In particular, when \(Q\ge B^{n/2}\) and \(U\le Q^{2/n}/B\), the
multiplicity of (OS8k) at a fixed pair \((q,z)\) is \(B^{o(1)}\)
after summing the dyadic denominator ranges and specifications.
When \(Q<B^{n/2}\) use just \(u=1\), giving multiplicity at most
\(B^{o(1)} B^n/Q^2\).

\subsubsection{The unconditional range}

For fixed \(l\ge2\) the complete moment bound of
\href{https://campus.lakeforest.edu/trevino/Explicit\_Burgess\_for\_composite\_moduli.pdf\#page=3}{Hasanalizade, Lin, Luna Martínez, Martin and Treviño, Theorem 1.3}
gives
\[
 \sum_{z\bmod q}\left|\sum_{h=1}^H\chi_q(z+h)\right|^{2l}
 \ll_l B^{o(1)}(qH^l+\sqrt q\,H^{2l}).
\]
Here \(q>1\) is odd squarefree, so the character is primitive and
the modulus cubefree. Their factor involving divisor functions is
\(B^{o(1)}\) for fixed \(l\). Take \(l\) large enough that
\(H^l\ge\sqrt q\) throughout. The number of pairs satisfying (OS8k)
in the dyadic range is at most
\(B^{o(1)}\Delta^{-2l} Q^{3/2}\).

Take \(T=B^\nu\), \(\Delta=B^{-\nu}\), with \(\nu>0\) sufficiently
small in terms of \(n,l,\varepsilon\). For \(1<q<B^{1/2}\) the
sum on a progression is at most \(q\) by periodicity, below the
threshold. For the other ranges use
\[
 U=\max(1,Q^{2/n}/B).
\]
Since \(Q\le B^{\theta-\varepsilon}\) and \(m\ll B^{2\nu}\),
the endpoint requirement holds if \(3\nu<2\varepsilon/n\)
and \(3\nu<\rho\). Divide the number of large pairs times their
multiplicity by the contribution \(\gg U B^{-o(1)}\Delta B/m\)
per offending line. Summing over the possible \(m\), the fraction
of offending lines relative to \(B^{n-1}\) is at most
\[
 B^{(2l+5)\nu+o(1)}
 \begin{cases}
 Q^{-1/2}, & B^{1/2}\le Q\le B^{n/2},\\
 Q^{3/2-2/n}/B^{n-1}, & B^{n/2}<Q\le B^{\theta-\varepsilon}.
 \end{cases}
\]
Split the dyadic ranges at the boundaries. The identity
\(\theta(3/2-2/n)=n-1\) gives a power saving in both cases on
decreasing \(\nu\). Summing the ranges and using (OS8h) proves the
first conductor range.

We can also discard a class of conductors of \emph{arbitrary} size up
to \(C_J B^k\). Write \(P_1(q)\ge P_2(q)\) for the largest two
prime factors, padding with 1. Consider the remaining \(q\) with
\[
       P_2(q)\le B^{1-\varepsilon},\qquad
       P_1(q)\le B^{2(1-\varepsilon)} .
\]
We use \href{https://arxiv.org/pdf/2601.10927\#page=3}{Cochrane, Granville and Zheng, Corollary 2}
with their definition of \(\mathcal N(y)\) in \S{}1.1. Here are the
uniformity details. For each of finitely many fixed exponents
\(\delta'>0\) the corollary has a fixed exceptional integer
\(M(\delta')\). Remove those prime divisors from \(q\) and call the
remainder \(q'\). More precisely choose a finite mesh of exponents
such that for every
\(v=\log q/\log B\in[\theta-\varepsilon,k+1]\) some mesh point has
\[
          1-3\varepsilon/4 < v\delta' < 1-\varepsilon/2 .
\]
This is possible by compactness. Use that point's exceptional
integer. Since \(q\) is squarefree, \(q/q'=O(1)\). For large \(B\)
we have
\[
       B^{1-\varepsilon}\le y=(q')^{\delta'}
                                \le B^{1-\varepsilon/2}.
\]
Thus \(q'\in\mathcal N(y)\), with at most one prime above \(y\),
of size at most \(y^2\). Split the progression variable modulo
\(q/q'\). Each resulting sum is, up to a constant of modulus at
most one, a shifted interval sum of the primitive character modulo
\(q'\), since the new step is coprime to \(q'\). Lengths below
\(B^{1-\varepsilon/4}\) save a power trivially. All other lengths
are at most \(CB<q'\) and at least \(y^{1+\varepsilon/8}\), so
Corollary 2 saves a fixed power. On decreasing \(\nu\) once more,
every sum is below \(\Delta B/m\). This proves the additional
range with the same truncation argument.

\subsubsection{What a persistent bias forces}

By the fixed-divisor test,
failure of half-density gives a fixed divisor and a sequence of
scales on which (OS8e) has magnitude at least \(c_1B^n/\log B\)
for some \(c_1>0\). By the first assertion the same holds, with half
the constant, on the remaining conductors above \(B^{\theta-\varepsilon}\)
outside the smooth range. In (OS8h) choose
\(T=(\log B)^{10}\) and \(\Delta=c_2/\log B\) with \(c_2>0\)
sufficiently small independently of \(\varepsilon\). There must be
\(\gg B^{n-1}/\log B\) offending lines. One dyadic conductor range
and one step \(m\) retain \(B^{n-1-o(1)}\) such lines. By (OS8j) they
use at least \(B^{n/2-o(1)}\) different conductors.

Now take \(U=B^{\rho-2\varepsilon/n}\). We have \(mUH=o(\Delta B)\)
and \(U\le Q^{2/n}/B\). The shift count gives at least
\(B^{n+\rho-2\varepsilon/n-o(1)}\) different pairs satisfying (OS8k),
and every selected conductor contributes. As \(\log H\sim
(1-\rho)\log B\), this proves (OS8f) with a fixed positive \(c\).
The gain in this argument comes from the two congruences, which
permit amplification up to \(Q^{2/n}/B\). It does not bound the
number of large shifts above the cutoff. Neither infinitude of both
individual outcomes nor exclusion of a finite governing field is
deduced unconditionally here.

\subsection{An independent coefficient test}

Return to \emph{all} admissible primes, before imposing the first bit.
Let \(n_r=17447r,\ D_r=-n_r\), and use a star for \(r_*=19417\).
Write \(\Omega_r\) for the integral of the absolute minimal Néron
differential over \(A_r(\mathbb R)\).

Use the definite quaternion algebra ramified at \(431,\infty\),
a maximal order and its right ideal classes. Denote the left orders
by \(O_i\), and put \(w_i=|O_i^\times|/2\). Write \(f_i\) for the
primitive integral \emph{function} on the ideal classes on the Hecke
line of \(E\). In divisor notation its coordinates are \(f_i/w_i\).
Take the sign giving positive value at the class with \(w_i=3\).
For \(n>0\) put
\[
 R_i(n)=\#\{v\in(2O_i+\mathbb Z)\cap B^0:\operatorname{nrd}(v)=n\},
 \qquad C(n)=\sum_i\frac{f_i}{2w_i}R_i(n),\qquad C_r=C(n_r),
 \tag{OS9}
\]
where \(B^0\) is the trace-zero subspace. This is one fixed
combination of ternary theta coefficients, equivalently a fixed
automorphic period sampled at varying quadratic discriminants.

\begin{theorem}[Central ratios and the finite prime calculation]\label{th:theta}
For any admissible \(r\),
\[
 \frac{L(A_r,1)/\Omega_r}{L(A_*,1)/\Omega_*}
        =\left(\frac{C_r}{120}\right)^2 .                       \tag{OS10}
\]
When \(C_r\ne0\) the rank is zero and the whole Tate--Shafarevich
group is finite. For admissible primes up to 500000 the exact counts are

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccccc@{}}
\toprule
\(v_2(C_r)\) & 2 & 3 & 4 & 5 & 6 & 7 & infinite\\
\midrule
Count & 100 & 62 & 26 & 14 & 11 & 3 & 7\\
\bottomrule
\end{tabular}
\end{center}

The first bit is one exactly in the first column in this range by
a separate two-descent calculation. Thus 116 of the 123 first-bit
survivors have certified rank zero and finite primary group containing
\((\mathbb Z/4)^2\). This last conclusion uses no leading-term formula.

\end{theorem}
\paragraph{Proof.} Each \(D_r\) is a negative fundamental discriminant, one
modulo eight, prime to 431, with \((D_r/431)=-1\).
Apply \href{https://msp.org/ant/2014/8-10/ant-v8-n10-p05-p.pdf}{Cai--Shu--Tian, Theorem 1.2, pp. 2526--2527}
to the weight-two newform of \(E\) of prime level 431 and trivial
class character of conductor one over \(\mathbb Q(\sqrt{D_r})\).
The nonsplit set is exactly \(431,\infty\), with conductor exponent
one at 431. The shared-prime count is zero, the unit index is one
and there is no ring conductor factor. Quadratic induction gives
\(L(E,1)L(A_r,1)\), with the local factors included.

For clarity, the class sum in that formula is \(C_r/2\).
The trace-zero vectors in (OS9) correspond to embeddings of the
maximal quadratic order by sending \(\sqrt{D_r}\) to \(v\).
Indeed \(v=2a-\operatorname{tr}(a)\) and its odd norm forces
the trace of \(a\) to be odd. Each orbit under conjugation by
\(O_i^\times\) has size \(w_i\) since the stabiliser consists
of the quadratic units. There are two packets of embeddings.
To see the count, fix an embedding and represent the pairs of
an ideal class and an embedding up to left-order units by
the double quotient of the finite adelic transporters by the
rational quadratic multiplicative group on the left and the
maximal compact order units on the right. This follows by
conjugacy of rational embeddings. At each split quaternion place
the allowed local lattices are fractional ideals of the local
maximal quadratic order, hence a single orbit under the quadratic
multiplicative group. At 431 the division order is unique and the
unramified quadratic multiplicative group has even quaternion
valuation. There are exactly two orbits there. Each packet is
therefore a copy of the quadratic class group, with local unit
stabilisers. Precomposing by quadratic conjugation exchanges the
two packets without changing the ideal class, since the nontrivial
automorphism of the unramified quadratic extension is implemented
by an odd-valuation element. The two class sums agree. Thus
\(\sqrt{n_r}L(E,1)L(A_r,1)\) is a fixed positive multiple of
\(C_r^2\).

The minimal discriminant is \(-431D_r^6\). The odd fundamental
twist is integral with this discriminant (use the usual odd
twist with \(D_r\equiv1\bmod4\)), and every valuation is below
12. Explicitly one can multiply the three roots of the completed
cubic by \(D_r\) and subtract \((x+1)^2/4\) again. The discriminant
is negative, so there is one real component. Comparison with the
twist by \(-1\) on completed cubics over the reals gives
\(\sqrt{n_r}\Omega_r\) constant, since the differential scales
by \(1/\sqrt{n_r}\). The checker gives \(C_*=120\), so neither
factor at the reference vanishes. This proves (OS10). Apply
\href{https://smf.emath.fr/system/files/filepdf/AST\_2004\_\_295\_\_117\_2.pdf\#page=120}{Kato, Corollary 14.3}
as in \hyperref[th:jointpair]{the rank-zero argument}
to each nonvanishing twist. These elliptic curves are modular
by quadratic twisting and are isogenous to modular quotients.
The passage to the primary subgroup uses the finite Selmer group
including 2. Alternation and the two-dimensional residual Selmer
space then give two equal cyclic factors, and a zero first bit
forces both to have order at least four.

There is already a limitation on a class-number test. At \(15193\)
and \(19417\) the fields \(\mathbb Q(\sqrt{-r})\) both have class
number 68. The geometric certificates give opposite second bits.
This excludes a function of that class number valid everywhere.

\subsubsection{Replaying the table}

The checker \texttt{check\_\allowbreak{}prime\_\allowbreak{}spin.py}
uses the right ideals and Hom lattices at 431 from \texttt{check\_\allowbreak{}raised\_\allowbreak{}brandt.py}.
The 37 inequivalent classes exhaust the mass \(430/12\).
Counting norm-\(\ell\) maps and dividing by the source unit
count gives the action on functions by summing over index
\(\ell^2\) subideals. The \(-1\)-eigenspace for \(T_2\) has
dimension two and imposing \(T_3=3\) leaves dimension one.
These are the coefficients of \(E\), so the Hecke line is
identified by the existence statement of Cai--Shu--Tian.
The resulting primitive vector has \(w_i\mid f_i\) for each \(i\).

To count exactly, let \(G\) be a reduced norm Gram matrix with
top row \(a,b,c\). Put \(l=ax+by+cz\). Completing the first
square gives
\[
    an=l^2+431(Ay^2+2Byz+Cz^2),\qquad AC-B^2=4a .
\]
The three minors and the determinant are checked integrally.
The enumerator \texttt{prime\_\allowbreak{}spin\_\allowbreak{}theta.cpp}
uses one of the opposite nonzero roots modulo 431, counting
\(R_i(n)/2\). For each \(l\) it tests the two possible signs of
\(Cz+By\), the congruence for \(x\), and counts a zero root only
once. Integer comparisons certify the square roots. The loop
bounds follow from the two completed squares. It returns
\(C_{15193}=C_{331217}=0\) and \(C_{19417}=120\), agreeing with
the \hyperref[th:primebits]{geometric examples}. For the first
form alone we use the third entry of PARI's ellrank, as in that
calculation. No numerical evaluation of a central value is used.

\begin{verbatim}
sage -python replay/check_prime_spin.py --jobs 4 --table
\end{verbatim}

The checker also counts primitive reduced forms, using
\(0\le b\le\sqrt{|D|/3}\), \(ac=(b^2-D)/4\) and \(b\le a\le c\),
counting both signs of \(b\) except at \(b=0,b=a,a=c\).
This gives the two class numbers above and
\[
 h(-17447\cdot27457)=h(-17447\cdot60737)=21864,
 \qquad (C_{27457},C_{60737})=(0,-8).
\]
Here \(h\) is the class number for the displayed discriminant.
Thus the full twist discriminant class number does not even
decide central vanishing on the first-zero set. Under the next
hypothesis it too misses the second bit.

\subsection{Reading every stage under the rank-zero BSD input}

\begin{corollary}[Vanishing and indefinite survival]\label{th:spinrank}
For every admissible prime the rank of \(A_r\) is two when
\(C_r=0\) and zero otherwise. In the first case every lift survives
and the entire two-primary Tate--Shafarevich group is trivial. The
seven primes through 500000 in the first case are
\[
 2393,\ 15193,\ 27457,\ 251561,\ 331217,\ 413417,\ 418073 .
\]
\end{corollary}

\paragraph{Proof.} By (OS10) the central value vanishes exactly for \(C_r=0\).
Use \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/On-the-Birch-and-Swinnerton-Dyer-Conjecture-for-elliptic-curves-over-Q-December-19-2026/paper.pdf}{OpenAI, rank equality, Theorem 1.1}
over the rationals. A vanishing central value gives positive rank.
The residual plane has dimension two with no rational two-torsion.
By \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026/paper.pdf}{finiteness, Theorem 1.1}
the two-torsion dimension of Sha is even by the perfect alternating
Cassels--Tate pairing on the elliptic curve. Kummer thus forces rank
two and zero two-primary group. Rational points lift at every stage.
For the nonzero coefficients rank zero and finiteness force a finite
first failure. The seven values follow by taking the zero rows in
the computation above.

Assume (BSD0) for these twists. When the full two-power Selmer
corank is zero, the central value is nonzero and the \emph{two-part}
of the rank-zero leading-term formula holds for the full real
period and all finite Tamagawa factors. This is the specialisation
at corank zero of \href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/Exact-Birch-Swinnerton-Dyer-Formula-from-Low-Selmer-Corank-October-7-2026}{Exact Birch--Swinnerton-Dyer Formula from Low Selmer Corank, Theorem 1.1}.

It is a separate hypothesis here. The exact integral comparison
in that preprint has not been independently audited. Kato's
finiteness implication alone supplies neither direction of this
valuation identity.

\begin{corollary}[Conditional higher filtration from one coefficient]\label{th:spinfilter}
Assume (BSD0), independently of (C). If \(C_r\ne0\), the first
nonzero bit is at \(h=v_2(C_r)-1\), and the full two-primary
group is \((\mathbb Z/2^h)^2\). If \(C_r=0\) all bits vanish.
In particular on \(\mathcal P\) the second bit is one exactly for
\(C_r\equiv8\bmod16\). The conditional count up to 500000 is
\(62/123\). At \(11497\) the coefficient is \(-128\), giving
a conditional pair of order 64.
\end{corollary}

\paragraph{Proof.} At 431 the reduction is multiplicative of discriminant
valuation one and the Tamagawa number is one. At \(73,239,r\)
twisting good reduction by a uniformiser gives type \(I_0^*\).
The three outer components other than the identity component
are permuted as the three residual roots, by the cubic step
of Tate's algorithm. Frobenius is a transposition at 73 and 239
and a three-cycle at \(r\), giving factors \(2,2,1\).
At two we have good reduction. There is no rational two-torsion.
Thus the Tamagawa product is four throughout, the torsion
denominator is odd, and the rank-zero regulator is one.

Whenever \(C_r\ne0\), finiteness gives the required corank zero
and the two-primary group is a pair of equal cyclic factors.
At the reference the \hyperref[th:primebits]{direct obstruction}
gives order 16 for the whole primary group. Taking valuations in
(OS10) under (BSD0) gives
\[
    v_2|\Sha(A_r)[2^\infty]|=4+2(v_2(C_r)-3)=2(v_2(C_r)-1).
\]
Thus the comparison needs no unknown Manin factor or period
unit. The zero-coefficient case already follows from
Corollary~\ref{th:spinrank}.

For any finite \(h\) the exact rank-zero pair of exponent \(2^h\)
therefore corresponds to the single congruence
\(C_r\equiv 2^{h+1}\bmod 2^{h+2}\). The distribution of these
congruences beyond \(h=2\) is unresolved here. The counts in the
table and the half-density for the second bit under (C) cannot
establish successive independent halvings. In particular a fixed
half-integral-weight coefficient formula does not by itself give
a finite Frobenius rule at squarefree indices.

\section{Saving a twisting prime}\label{sec:saving}

Take \(E=[1,-1,1,-9,-8]\) and \(A=E^{(-17447)}\). Write \(A_m=A^{(m)}\).
Use the \hyperref[sec:prime-pairings]{opposite plane at 73 and 239}.
The primes in \(\mathcal P\) are one modulo eight, nonzero squares
at \(431,73,79,239,743\), with \(t^3-t-8\) irreducible modulo the
prime and first pairing zero on that plane. This is a fixed Frobenius
set of prime density \(1/384\). All products here are squarefree.

The first failure at height \(h\) means that the entire plane survives
through \(2^h\)-Selmer and none of it lifts to \(2^{h+1}\)-Selmer.
\hyperref[th:secondpair]{Theorem H}
gives infinitely many such products with \(h\) primes in conductor
order. We can replace the last \emph{two} primes in the differencing
argument by \emph{one} prime under the \hyperref[th:spinsums]{short real character sum conjecture (C)}.

The resulting law uses successive prime limits. It needs no
leading-term formula for central values. For \(h\ge3\) one can even
require \emph{each prime separately} to give rank zero and exact
two-primary group \((\mathbb Z/4)^2\). The table gives the same
frequencies after this restriction for \(s=h-1\ge2\).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
First failure & Primes under (C) & Limiting frequency & Two-primary group\\
\midrule
2 & 1 & \(1/2\) & \((\mathbb Z/4)^2\)\\
3 & 2 & \(1/4\) & \((\mathbb Z/8)^2\)\\
4 & 3 & \(1/8\) & \((\mathbb Z/16)^2\)\\
\(h\ge2\) & \(h-1\) & \(2^{1-h}\) & \((\mathbb Z/2^h)^2\)\\
\bottomrule
\end{tabular}
\end{center}

The issue is the second pairing on the auxiliary varieties.
Even a proof of half-density on \(A_r\) alone would leave this
step open. We need a spin for a linear combination of pairings
on radicals that can be proper subspaces. We first give the
algebraic reduction without (C). The \hyperref[th:reversal]{third-pairing example}
shows exactly what the resulting distribution leaves undetermined.

\subsection{The comparison varieties}

Write \(V=E[2]\), with additive Weil pairing \(e\). Take a finite set
\(D\subset\mathcal P\) and pairwise disjoint nonempty subsets
\(D_1,\ldots,D_d\) of \(D\). Put \(a_i=\prod_{p\in D_i}p\). For
\(J\subseteq[d]\) let \(K_J=\mathbb Q(\sqrt{a_i}:i\in J)\).
Allow a finite list of varieties \(B_i\), each the Weil restriction
from some \(K_{J_i}\) of \(A\) twisted by a product supported in \(D\).
Use their product principal polarisations in geometric coordinates.
The fields are independent in their specified square classes.
On two-torsion the module and its coordinate sum are
\[
 W_J=V[\operatorname{Gal}(K_J/\mathbb Q)],\qquad \pi_J:W_J\to V .
\]
An empty \(J\) gives the original module. The same proof allows
the different graph curves of Theorem H with common residual pairing
and individually admissible primes, using the common old places.

For a twist by \(m\) supported outside \(D\) on the permitted primes,
write \(F_{i,t}(m)=2^{t-1}\operatorname{Sel}_{2^t}(B_i^{(m)})\)
and \(B_{i,t}(m)\) for its alternating lifting form. The notation
\(B_t(m)\) without a list index refers to \(A_m\).
The radical at step \(t\) is \(F_{i,t+1}\).
We use the \hyperref[th:secondpair]{comparison and its local conditions}.
In particular \(F_{i,1}\) is fixed. The augmentation filtration
has factors \(V\), so there are no global invariants and local
\(H^1\) vanishes at every auxiliary prime, even one in \(D\).
The original places \(\Sigma=\{\infty,2,431,73,79,239,743\}\)
split in each quadratic change. The sum of the origin divisors
descends. The compatibility of the Selmer conditions and pairings
with restriction of scalars is \href{https://arxiv.org/pdf/2206.13403\#page=13}{Morgan--Smith, Theorem 4.5 and Example 4.6}.

Fix all first forms for a moving prime \(r\in\mathcal P\setminus D\).
They are Frobenian by the first step of Theorem H. In using
\href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
one must include the terms at \(D\) from its cochain calculation,
as in \hyperref[th:cubediff]{the difference formula}.
There the local inputs are coboundaries and the extra terms
use only the local square class of \(r\). Refine by those labels
and any fixed finite Frobenius test. On such a stratum put
\(L_i=F_{i,2}\), and take \(t_i\in\bigwedge^2 L_i\). We study
\[
 b(r)=\sum_i B_{i,2}(r)(t_i),\qquad
 t_*=\sum_{J_i=[d]}(\wedge^2\pi_{J_i})t_i
                \quad\text{in }\bigwedge^2 H^1(\mathbb Q,V).
 \tag{SP1}
\]
The maps on cohomology are understood. Only the terms involving
\emph{all} the comparison indices enter \(t_*\).

\subsection{The local term at a reference prime}

\begin{lemma}[A spin on the surviving subspaces]\label{th:survivingspin}
If \(t_*\ne0\), up to a set of arbitrarily small upper prime density
the stratum is a finite union of Frobenius pieces on each of which
\((-1)^{b(r)}\) is a fixed Frobenius factor times a residue symbol
of the form in \hyperref[th:spinsums]{equation (OS6)}
with a loopless asymmetric relation. All fields are fixed on each
piece. No character sum estimate is needed for this identity.
\end{lemma}

\paragraph{Proof.} Express the wedges as sums of simple wedges, making a
separate copy of the corresponding variety for every summand.
On their product \(B\) take the two input vectors \(x,y\) of
Selmer classes and write \(W=B[2]\) with orthogonal sum pairing \(e_W\).
Now \(b(r)=B^B_2(r)(x,y)\). Choose a prime \(p\) on this stratum,
discarding empty strata and finitely many exceptional primes.
Use \(C=B^{(p)}\) as base and the character \(\chi\) of \(pr\)
to get \(B^{(r)}\). The classes \(x,y\) lift to four-Selmer on both
sides by the choice of the stratum. We do not require the other
classes to lift.

Choose four-Selmer cocycles \(x_4,y_4\) on \(C\) and a primitive
\(d\gamma_4=y_4\smile x_4\) in \(\mu_4\). Kummer isotropy, Brauer
injectivity and subtraction of Kummer characters give the primitive
unramified outside \(\Sigma,D,p\), as in
\hyperref[th:spineval]{the four-coordinate lift}.
Normalise both cocycles to zero at \(r\), changing the primitive
accordingly. Frobenius minus one is invertible on \(W\) by the
filtration and hence on four-torsion. This needs only finitely many
normalisations through a fixed finite group. Write \(\gamma=\gamma_4\bmod2\).

We arrange \(\gamma(g_r)=0\), where \(g_r\) denotes arithmetic
Frobenius at a marked place over \(r\). This need not follow from
the first forms alone when \(p\) is present. Choose any \(k\)
distinct fresh odd primes \(\ell\) with \((\ell/p)=-1\),
unramified in all fixed fields so far. The \(k\) quadratic
characters of these positive primes are independent over those
fields by inertia. Outside a relative fraction \(2^{-k}\) by
Chebotarev, at least one has \((\ell/r)=-1\). Partition by these
labels. If necessary add the fourth-root Kummer cocycle of such
an \(\ell\) to \(\gamma_4\). Its reduction flips \(\gamma(g_r)\).
Quadratic reciprocity gives \((pr/\ell)=1\), so \(\chi\) is
trivial there. Include the chosen place among the old places.
These primes are only used to choose a primitive. None divides
the twisting parameter. The integer \(k\) may be arbitrarily
large before taking prime limits.

Put \(S_0=\Sigma\cup D\cup\{\ell\}\), omitting an unused \(\ell\).
The character \(\chi\) is trivial on \(S_0\). At \(p\) fix the label
\((r/p)\), hence the entire local character. Use the module
\[
 g(a,v,c)=(a,gv+a x(g),c+e_W(y(g),gv)+a\gamma(g)).
 \tag{SP2}
\]
We need a cocycle \(T_r=(\chi,U,S)\), equivalently
\[
 dU=x\smile\chi,\qquad dS=y\smile U+\gamma\smile\chi .
 \tag{SP3}
\]
Require \(U\) locally Kummer on \(S_0\), \(S\) unramified at \(r\),
and the tuple unramified outside \(S_0,p,r\).

Pass to \(R=\operatorname{Res}_{\mathbb Q(\sqrt{pr})/\mathbb Q}C\).
The sum-and-difference isogeny on paired four-Selmer lifts gives
\(X,Y\in\operatorname{Sel}_2(R)\) above \(x,y\) under coordinate
sum \(\pi\). Any two choices over \(x\) differ by a diagonal
Selmer class. Indeed the kernel in cohomology is diagonal by
exactness, and its preimage is Selmer by splitting on \(S_0\),
local vanishing at \(p,r\) and unramifiedness elsewhere. By
\href{https://arxiv.org/pdf/2103.08530v3\#page=5}{naturality, Morgan--Smith, Theorem 1.3(ii)}
a diagonal class \(\Delta z\) pairs against \(Y\) by
\(B^C_1(z,y)=0\), since \(y\) lies in the radical. Likewise for
\(X\). The isogeny has adjoint composite \([2]\), so \emph{any}
such lifts give
\[
 B^R_1(X,Y)=b(r)+b(p).                                          \tag{SP4}
\]
This is where using surviving inputs, rather than assuming a
vanishing first form on the whole space, matters.

Write \(X=(x,u)\) in sum and second coordinates. Then \(U=u+\chi x\)
gives the first equation of (SP3). Conversely every such \(U\)
with the stated conditions works. The right side in the second
equation is locally exact on \(S_0\) by Kummer isotropy and at
\(r\) by normalisation. At all remaining places other than \(p\)
it is unramified. Reciprocity forces the invariant at \(p\) to
vanish too. Brauer injectivity gives \(S\), and quadratic characters
remove extra odd inertia and then the inertia at \(r\).
There is no prescribed value of \(S\) at \(p\).

With these conventions the local computation gives
\[
 b(r)+b(p)=\gamma_4(g_r)/2+S(g_r)+c_p(T_r|_{G_p}) .             \tag{SP5}
\]
Here \(c_p\) is a function of actual local cochains with the
fixed inputs on this piece. To check (SP5), use the cochain
\(f=(x_4,\widetilde U+\chi x_4)\) and the primitive
\hyperref[th:spinresidue]{in equation (OS4) of the spin calculation}.
The identities there use only the bilinear pairing and the
sum and second coordinate action. They apply componentwise to
\(W\). At a split place use a local four-Kummer lift with prescribed
sum \(x_4\). The invariant vanishes by isotropy, including for the
half of the \(\mu_4\) numerator since \(H^2(\mu_2)\to H^2(\mu_4)\)
is injective locally. At good places use unramified lifts. At
\(r\) only the cup of the displayed unramified bit with \(\chi\)
remains, and \(v_r(pr)=1\). At \(p\) the same primitive with the
local lift subtracted defines \(c_p\). More explicitly one may
take a coboundary lift there. The class \(X\) is a coboundary and
so is \(x_4\) since the torsion modules have filtrations by \(V\).
The two primitives of degree zero have matching reductions under
coordinate sum by absence of invariants. Lift them jointly using
\(R[4]\twoheadrightarrow R[2]\times_W C[4]\).
Thus identical \(T_r|_{G_p}\) give identical local terms, using
the same sections for the cochain lifts. We have not set that
term to zero.

\paragraph{Holding the local term fixed.} Take the orbit \(\Omega\) of
\(o=(1,0,0)\) under (SP2) and its point field \(L\). We need no
transitivity on the larger affine space. The normalised \(g_r\)
fixes \(o\) and preserves the last coordinate. The place
\(\mathfrak r\) at \(o\) has degree one. Refine by the narrow
ray class of this place, using the modulus above \(S_0,p\),
with modulus 8 at two and one at odd finite places.
These are finite marked Frobenius data, using normal closures of
ray fields. For each occurring class fix one marked prime
\(\mathfrak b\mid b\) in the piece, and a solution \(T_b\) of (SP3)
with character of \(pb\). Use identical normalisations at \(b,r\).
Take a totally positive generator
\[
 (\alpha)=\mathfrak r/\mathfrak b,\qquad
 \alpha\equiv1\pmod{\text{finite modulus}} .
\]
The norm is \(r/b\). Take its Kummer cocycle in the permutation
module on \(\Omega\) and map a basis element to its point in (SP2).
Add the image to \(T_b\). At \(p\) every component of \(\alpha\)
in \(L\otimes\mathbb Q_p\) is a square. Choose the conjugate
square roots locally at the marked place over \(p\), one per
decomposition orbit and then by transport. This is a choice of signs
of global algebraic square roots for all embeddings. It makes the
permutation cocycle \emph{identically zero} on \(G_p\). Thus the
last term of (SP5) equals the reference term.

At the other old places the added cocycle is a coboundary,
whose middle entry is a coboundary plus a multiple of \(x\).
At \(b\) and \(r\) its tame inertia value is \(o\), cancelling
the reference inertia at \(b\) and prescribing exactly the new
inertia at \(r\). Here the middle entry of \(T_b\) at \(b\) has
trivial inertia by local vanishing and the normalisation.
This proves the required local properties of the constructed
\(T_r\). Its added last coordinate at \(g_r\) is unaffected by
any change of root signs, since \(g_r\) preserves the last coordinate.
Telescoping round each Frobenius orbit \(\mathcal O\) in \(\Omega\)
with last coordinate one gives the symbol
\[
        \prod_{\mathcal O}
              \left(\frac{\alpha}{\mathfrak r_{\mathcal O}}\right)_L .
 \tag{SP6}
\]
The other sign in (SP5) involves only \(b(p)\), \(\gamma_4(g_r)/2\),
\(S_b(g_r)\) and the frozen \(p\)-term. Include the finitely many
reference data in one fixed Galois field \(M\), discarding its
ramified primes. For a chosen Frobenius representative \(g\)
in this group, pass to \(M^{\langle g\rangle}\) as in
\hyperref[th:spinsums]{the relation on embeddings}.
The embeddings above the points with last coordinate one form
the distinguished row, invariant under \(\langle g\rangle\).
Taking norms gives exactly the directed symbol there, with fixed
residue and sign weights. There is no loop since \(o\) has last
coordinate zero. This argument counts marked primes with the
constant fibre factor for the conjugacy class. One can first fix
the representative in the smaller field and extend it for each
class in the enlarged field. No new reference solution is needed.

\paragraph{Finding an asymmetric edge.} Let \(N\) be the kernel of the
joint action on \(V\) and the quadratic fields of the \(D_j\).
On \(N\) the two evaluations are homomorphisms. Put
\(Q(h)=e_W(y(h),x(h))\). The cochain identity gives
\[
               \gamma(h^{-1})+\gamma(h)=Q(h).
 \tag{SP7}
\]
It suffices to find \(Q(h)=1\). The edges from the distinguished
embedding towards \(h\) and \(h^{-1}\) then have opposite indicators,
and by translation one direction has no reverse.

The evaluation of \(N\) on the span of all projected inputs
surjects onto the space of linear maps from that span to \(V\).
Indeed \(H^1(S_3,V)=0\) by the normal subgroup of order three,
\(V\) is simple with endomorphisms \(\mathbb F_2\), and a proper
evaluation submodule in a sum of copies would give a linear
dependence. Passing to the quadratic compositum loses no
evaluations since this module has no trivial quotient.
Choose \(v,w\in V\) with \(e(v,w)=1\), and linear functionals
\(\lambda,\mu\) with \((\lambda\wedge\mu)(t_*)=1\).
Choose \(h_1,h_2\in N\) evaluating on the projections by
\(v\lambda,w\mu\) respectively.

Start at \(h_1\) and commute successively with inertia at one
prime of each \(D_j\), obtaining \(c\in N\). For \(d=0\) set
\(c=h_1\). Conjugation of evaluations on \(N\) is equivariant.
Hence each commutator applies a permutation difference to the
values of both cocycles. The product kills every proper subset
module, and on a full module gives the diagonal of the coordinate
sum, since \(\prod_j(1+\sigma_j)\) is the group norm.
Thus \(Q(c)=0\) since all its entries are multiples of \(v\).
Expanding the two cross terms gives
\[
                 Q(h_2 c)+Q(h_2)=(\lambda\wedge\mu)(t_*)=1 .
\]
One of these two elements supplies (SP7). Only the action on the
orbits is needed, so their images work in every enlargement of
the fixed field. This proves the lemma.

\subsection{From a single spin to all heights}

\begin{theorem}[One fewer moving prime]\label{th:saving}
Assume (C). Prescribe the earlier forms through height \(j-1\)
on the list, \(j\ge2\). Use a character of the \(j\)-th forms
given by wedges on \(F_{i,j}\) for which (SP1) has \(t_*\ne0\).
Extend the sign by zero off the prescribed history. Its average on
products of \(s\ge j-1\) distinct primes tends to zero in successive
prime limits. Each prime may range in its own fixed positive-density
Frobenius subset of \(\mathcal P\).

Specifically use independent uniform choices up to \(X_1,\ldots,X_s\)
in the respective sets, omitting \(D\) and repeated primes. For
the average \(M\) the assertion is
\[
 \limsup_{X_1\to\infty}\cdots\limsup_{X_s\to\infty}|M|=0 .
 \tag{SP8}
\]
Thus the last range grows first. No assertion that the inner
limits exist for each fixed choice of the earlier primes is needed.
In fact (SP8) holds uniformly after multiplying the sign by
\[
           \prod_{i=s-j+2}^{s} w_i(\mathbf p_{\widehat i}),
              \qquad |w_i|\le1.
\]
Each weight can use every prime except the indicated one and can
depend on the cutoffs. The last \(j-1\) positions are the active
ones. For \(s=j-1\) this permits any bounded number of factors
each depending on a proper subset, by grouping them according to
one omitted position.
\end{theorem}

\paragraph{Proof.} For \(j=2,s=1\), the lemma and the
\hyperref[th:spinsums]{directed-relation estimate}
give cancellation on each fixed piece. The proof of that estimate
uses (C) for the short progressions, and the asymmetry in both
the square sieve and the bilinear sum. It allows arbitrary fixed
degree and finite Frobenius tests. The original spin theorem of
\href{https://arxiv.org/pdf/1809.09597}{Koymans--Milovic, Theorem 1 and \S{}2.5}
has additional Galois and inverse exclusions, so it is their
short-sum conjecture that we use here. Take the prime limit for
each fixed \(k\) in the lemma, then let \(k\) tend to infinity.
The only weight at this step omits the moving prime, so is
constant. A finite partition by histories costs nothing.
For any surplus positions \(s>j-1\),
freeze the first \(s-j+1\) primes and absorb them as twists,
enlarging \(D\) without changing the comparison subsets.
The two-Selmer spaces and coordinate sums are unchanged. The
weights on the remaining variables still omit their indicated
positions. It therefore suffices to do the induction with \(s=j-1\).

For \(j>2\) use the orthogonal comparison
\hyperref[th:secondpair]{of Theorem H, equation (*)}.
Here are the details that allow the shorter average. Give repeats
value zero and use the independent product measure. This changes
the normalised average by \(o(1)\) in (SP8). Apply Cauchy--Schwarz
in the last \(s-1\) variables, discarding \(w_1\) before
expanding the square in the first prime. Each remaining product
\(w_i(a,\cdot)\overline{w_i(b,\cdot)}\) omits its \(i\)-th
variable. Thus the weights have exactly the required form with
one fewer active position. The diagonal costs at most the reciprocal of the number
of first choices. Fix two distinct first choices \(a,b\).
For each variety include its twists by \(a,b\) and
\[
 \operatorname{Res}_{\mathbb Q(\sqrt{ab})/\mathbb Q}
                    (B_i^{(a)})_{\mathbb Q(\sqrt{ab})}.
\]
Adjoin \(\{a,b\}\) as the last comparison subset. Partition the
remaining product by the enlarged list's forms through \(j-2\).

On each part, the two original history indicators use only
height \(j-1\) forms on the two twists. If they hold, the sum of
the two original \(j\)-th readings is evaluated on the new
height \(j-1\) form using lifts orthogonal to the kernel of
the new coordinate sum. For clarity, paired \(2^j\)-lifts \(u\)
of a common input give \(2^{j-2}\phi u\) for the sum-and-difference
isogeny \(\phi\). This projects to the input since
\(\phi^\dagger\phi=[2]\). Pairing it against a kernel element
gives zero by adjunction, and pairing two such lifts gives
the sum of the old readings. Two orthogonal choices differ
in the radical of the kernel restriction. This calculation
requires no full survival on the restriction.

Extend the product of signs to formal tuples of height \(j-1\)
forms by zero if either history or any required lift fails.
Translate just the full-index forms by the pullback of a common
alternating form \(\beta\) on the projected span. The history
tests do not change. The added forms factor through the new sum,
so the orthogonality tests do not change either. Coordinate
sums compose, hence the sign changes by \((-1)^{\beta(t_*)}\).
One may take \(\beta\) on the ambient cohomology space, extending
from the finite span of old and new projected classes. Therefore
in the finite Fourier expansion every occurring character is
nontrivial under the full-index translations, which is exactly
the nonzero wedge condition at height \(j-1\). If the projected
span is too small to see the translation the function is zero.

By induction the weighted cross average vanishes uniformly in the remaining
\(s-1\ge j-2\) ranges. There are finitely many pairs for fixed
\(X_1\), so no uniform bound in \(a,b\) is required. Now let
\(X_1\) grow to remove the diagonal. This proves (SP8).

\begin{corollary}[Exact primary groups]\label{th:shortprimary}
Under (C), for \(s\ge1\) and the successive sampling in (SP8),
the first failure on \(A_m\) has the following law through
height \(s+1\).
\[
 \Pr(\text{first failure at }h)\longrightarrow 2^{1-h}
 \quad(2\le h\le s+1),\qquad
 \Pr(\text{survival to }s+2)\longrightarrow 2^{-s}.
\]
For \(s\ge2\) this still holds if each individual prime must give
first failure at height two. In particular infinitely many products
of \(h-1\) distinct
primes give rank zero and \(\Sha(A_m/\mathbb Q)[2^\infty]
\simeq(\mathbb Z/2^h)^2\).
\end{corollary}

\paragraph{Proof.} The first form is zero by additivity and the
\hyperref[th:primebits]{point on the base}.
On the surviving plane the unique nonzero wedge gives, by (SP8),
equal masses for stopping and surviving, without conditioning
on a density-zero event. Iterate. A first failure at \(h\)
excludes a rational point of infinite order since its primitive
class would survive. With rank zero, Kummer identifies the plane
with primary two-torsion. Its two generators lift from order
\(2^h\), while no element of order \(2^{h+1}\) can exist.
This gives the exact group. Every finite set of primes can be
excluded. These twists introduce squared conductor primes.

For the restriction on the individual primes, each single-prime
indicator has mean tending to \(1/2\) under (C). At heights
\(3\le j\le s+1\) each such weight omits at least one of the
last \(j-1\) positions. At height two we need a separate check
because the last prime itself carries a weight. Freeze every
prime except the last two \(a,r\), writing \(m=uar\). Apply
Cauchy--Schwarz in \(r\) to remove its weight and pair distinct
choices \(a,b\). By \hyperref[th:pairlaw]{the quadratic law}
\[
      B_2(uar)+B_2(ubr)= B_2(ua)+B_2(ub)+B_2(a)+B_2(b)
                            +D_a(r)+D_b(r),
\]
where \(D_a(r)=B_2(ar)+B_2(r)\). The last two differences are
independent fair bits on \(\mathcal P\) by the
\hyperref[th:primebits]{prime difference calculation}.
This cross term vanishes in the inner limit and the diagonal
disappears as the penultimate range grows. Here all positions
range over \(\mathcal P\) before the individual restrictions.
If a position also has a fixed Frobenius condition, multiply
its weight by that indicator before applying Cauchy--Schwarz.
Thus the same signed estimates hold with the indicators inserted.
Divide by the limiting mass of the Frobenius restrictions and
then by \(2^{-s}\) for the individual failures within those sets. In particular
among pairs with both individual groups exactly \((\mathbb Z/4)^2\)
and rank zero, the product has rank zero and exact group
\((\mathbb Z/8)^2\) with successive frequency \(1/4\).

For graph curves with a common admissible set the same argument
applies on the branch of any fixed first history obtained from
the prime labels. At each subsequent step it gives uniform
alternating pairings when the projected exterior squares are
independent, by Fourier inversion. For instance on the three
planes of the four-cycle the initial triple is \(011\).
Choose the first prime to change it by \(011\) and all remaining
primes to change it by \(000\), positive-density choices by
\hyperref[th:jointpair]{Theorem G}.
Both choices lie in \(\mathcal P\). Since the three wedges are
independent, two such primes give all three exact primary groups
\((\mathbb Z/8)^2\) simultaneously with limiting probability
\(2^{-6}\) under (C), within those labels.

\subsection{What labels on all smaller products miss}

\begin{corollary}[A last bit invisible on every proper subproduct]\label{th:lastbit}
Assume (C). Take \(h\ge3\) and \(s=h-1\) primes in \(\mathcal P\).
Give each proper subtuple an arbitrary label in a set of bounded
finite size. Even given all labels and survival of the full
product to \(2^h\)-Selmer, every binary predictor of the full
\(h\)-th bit has success probability tending to \(1/2\) in (SP8).
This includes labels recording the entire histories through any
fixed height on the proper products. One may also require first
failure two on every individual prime.
\end{corollary}

\paragraph{Proof.} Sum over label patterns. For each pattern its indicator
is a product of proper-subtuple weights. The predictor sign is
constant there since survival specifies the entire earlier history
on the full plane. The highest-step estimate in (SP8) kills every
term uniformly. The number of patterns is bounded independently
of the ranges, so the total correlation tends to zero. Survival
has limiting probability \(2^{2-h}\), or joint probability
\(2^{-s}2^{2-h}\) with the individual restrictions, which are
themselves proper-subtuple tests. Division proves the claim.
The assertion concerns predictions from separately evaluated
labels. It imposes no bound on a procedure using the primes
jointly or sending an unbounded label.

\subsection{Two fixed multipliers}

\begin{theorem}[Third pairings modulo simultaneous reversal]\label{th:reversal}
Assume (C). Fix \(n\) distinct multipliers from \(\{1\}\cup\mathcal P\).
For a single moving \(r\in\mathcal P\) the \(n\) second bits
\(B_2(ar)\) are independent fair bits in relative natural density.
Conditional on any of their patterns, on the surviving coordinates
the third bits are uniform \emph{modulo adding the constant one}.
The latter assertion holds even after a fixed finite Frobenius
refinement on which the prescribed pattern has positive density.

In particular the relative density of seeing both third outcomes
among the survivors is
\[
                        1-2(3/4)^n+2^{-n}.                        \tag{SP9}
\]
For \(a=15193,331217\) this gives \(1/8\). Both original multipliers
have \hyperref[th:primebits]{points forcing indefinite survival}.
On this event one of the two curves \(A_{15193r},A_{331217r}\)
has rank zero and exact two-primary group \((\mathbb Z/8)^2\),
while the other retains the entire plane at 16-Selmer.
\end{theorem}

\paragraph{Proof.} The differences \(D_a(r)=B_2(ar)+B_2(r)\) for \(a>1\)
are independent Frobenius bits by the
\hyperref[th:pairlaw]{fixed-multiplier calculation}.
Under (C) the \hyperref[th:spinsums]{individual spin law}
makes \(B_2(r)\) fair on each of their joint strata. This proves
the first assertion, including when multiplier one is omitted.

On the surviving coordinates take any nonempty even subset.
Group it into disjoint pairs \(\{a,b\}\). For each use
\[
 R_{ab}=\operatorname{Res}_{\mathbb Q(\sqrt{ab})/\mathbb Q}
                              (A_a)_{\mathbb Q(\sqrt{ab})}.
\]
The two full planes at \(ar,br\) survive through height three.
The \hyperref[th:cubediff]{full-survival calculation (CU2)}
applies with common twist \(ar\) and quadratic change \(ab\).
The old places split and \(H^1\) vanishes at every auxiliary prime,
including \(a,b\) when prime. Overlap between the common twist and
the changing field is therefore harmless. The coordinate sum on
two-Selmer is onto, and the second form on \(R_{ab}^{(r)}\) is
the pullback of \(B_3(ar)+B_3(br)\). In particular we may use
any two fixed lifts of the marked plane basis on this factor.

Partition by all first forms for the restrictions and twists.
Discard parts on which a required lift is unavailable. The prescribed
\emph{second} bits on the elliptic factors are still conditions.
Expand their indicators into signs. Every resulting character
contains the chosen second evaluation on each paired restriction
and possibly some second evaluations on elliptic factors. In
the asymmetric-edge argument for (SP7), commute with inertia at
one prime of the first pair only. That difference is the norm
on this pair and kills all other modules by disjointness.
Thus the cross term is the original plane wedge, regardless
of the other signs. This is the proof of the spin lemma with
only this pair tested, even though the other pairs have their
own fields. The directed estimate gives mean zero on every
part, including any fixed Frobenius refinement. The nontrivial
characters of the quotient by simultaneous reversal are exactly
these nonempty even subsets. Fourier inversion gives the claim.

The number \(k\) of survivors is binomial with parameters
\(n,1/2\) in the limit. For \(k>0\) the probability of agreement
is \(2^{1-k}\), and for \(k=0\) the mixed event is empty.
Averaging gives (SP9).

Two qualifications matter. First, at most one fixed multiplier
can have a third bit governed by a finite Frobenius field on its
survival set, even allowing relative density-zero errors. Otherwise
the compositum would predict their difference on a common survival
set of relative density \(1/4\). The same argument excludes two
multipliers each missing one outcome except on finitely many
primes. \emph{Multiplier one could still be exceptional.} The quotient
law never selects the missing common sign. Second, the unconditional
spin identity only reduces the prime-sum problem. Cancellation
in the \hyperref[th:spinsums]{linear sums (OS7)} is
still needed even to infer unconditional half-density at height
two from this method.

\subsection{Checks and scope}

Run the following from the extracted archive.

\begin{verbatim}
python3 replay/check_prime_pairing.py
python3 replay/check_selmer_line.py --pairings
python3 replay/check_prime_shorter.py
\end{verbatim}

The first replay verifies the fixed point and obstruction inputs.
The second replays the first forms at the base, eight primes and
28 products. The third first tests the cochain primitive in (SP5) on 16,384
tetrahedra with fixed seed 431. With coefficients transported to
one frame, random vertex potentials give two degree-one cocycles
on four-torsion and the twisting character, and the two binary
edge lifts receive independent high bits. It tests the two
divisibilities by two and the differential of the primitive in
dimensions 2, 4, 8 and 16. It then checks all 1098 alternating forms on spaces
of dimensions two through five projected onto a plane. In 264 cases
the two orthogonal lifts exist and their pairing reverses, and in
834 both lift tests fail to give a pair. It also checks the norm
on every subset module through six indices, 4096 cross terms,
the three wedge restrictions and (SP9) through nine multipliers.
These tests do not compute a third pairing or test (C). The arithmetic identity, the directed
estimate under (C), and the passage to successive limits are
written arguments. No unconditional individual-prime distribution,
conductor-ordered shorter count, or single-prime law at all heights
is claimed.

\section{Hidden arithmetic in randomly labelled graphs}\label{sec:hidden}

Randomly labelling the graph removes the obstruction from any prescribed
initial subgraph. It does not automatically remove atypical rows. There is
an observable test which attains the full total variation distance up to
\(o(1)\). It needs no knowledge of the underlying primes.

\par\smallskip\noindent\(\bullet\)\enspace The distance is a Gaussian crossing probability with shifts given by
  \emph{odd} harmonic prime sums. This reduction and the law of the test
  are unconditional. For a graph on \(k\) vertices it suffices to
  estimate the sums for odd sets of primes of product at most \(k\).
  The reduction does not evaluate these sums.
\par\smallskip\noindent\(\bullet\)\enspace Absolute pairwise row correlations have the usual extreme-value law.
  The maximum absolute degree deviation has a possibly defective
  extreme-value law, involving only the singleton shifts.
\par\smallskip\noindent\(\bullet\)\enspace Independent fair vertex switches in addition to the permutation give
  unconditional convergence, with all vertices kept. For the graph
  itself we obtain convergence under the short character sum hypothesis
  (C) of the \hyperref[sec:spin]{prime spin calculation}.
  The proof keeps the spin field fixed as the set of small primes grows.
  The unconditional yes-or-no question for the actual graph remains open. See \hyperref[sec:origin]{changing the origin} for unconditional laws of the polar matrix and the subproducts containing a marked prime.

The comparison in \href{https://arxiv.org/pdf/2503.19069\#page=9}{Elimelech and Huleihel, Theorem 1}
plants a fixed subgraph by changing independent edge probabilities in
the dense regime. Here the hidden set, the graph inside it and the
joint law of its incident edges are all random. In particular a bias
in a product of three rows may have no effect on a single degree.

\subsection{The population and a test using only the graph}

Use \hyperref[sec:growing]{the 431 opposite plane}
on \(A=[1,-1,1,-9,-8]^{(-17447)}\). The prime set \(\mathcal P\) has
density \(\delta=1/384\). We require \(p\equiv1\bmod8\), a nonzero
square at \(431,73,79,239,743\), irreducibility of \(x^3-x-8\bmod p\)
and zero first pairing. Sample uniformly the squarefree products of
\(k\) of these primes up to \(X\) and permute the vertices uniformly
and independently. The conductor bound is \(N(A)X^2\). Write \(P\)
for this graph law, \(Q=G(k,1/2)\), and \(s_{ij}=(-1)^{B_2(p_i p_j)}\)
for its edge signs. The vertices in the observed graph are all present.
Total variation after permutation is precisely total variation on
isomorphism classes, since both laws are uniform within each class.

Set \(L=\log\log X\), \(\lambda=\log k\), \(h=\lceil(\log\lambda)/8\rceil\),
\(w=\lambda^{1/3}\), with natural logs. For the sharp test take
\[
                  k\longrightarrow\infty,\qquad k\le L/20.
\]
This covers the whole typical range \(k=(\delta+o(1))L\) and more.
The constant \(1/20\) is a convenient choice for the estimates.

For each nonempty set \(I\) of \(s\le h\) vertices compute
\[
 R(I)=\frac{1}{2(k-s)}
    \sum_{\varnothing\ne J\subset I}
       \left(\sum_{v\notin I}\prod_{i\in J}s_{iv}\right)^2 .
\]
Throughout, subsets may be equal to the containing set.
This is half the Pearson statistic of the \(2^s\) column counts
against uniform. For one vertex the inner sum is \(k-1-2\deg(i)\).
\emph{Reject} when some \(R(I)>s\lambda+w\). This is an existence
test, with no claim of efficient implementation at large \(k\).

\subsubsection{The arithmetic parameter}

Let \(Y=\exp(D\lambda^2)\), for a sufficiently large fixed \(D\)
as in the \hyperref[sec:growing]{row estimate},
and \(H=\sum_{q\le X,\,q\in\mathcal P}1/q=\delta L+O(1)\).
Make an auxiliary set \(C\) by including each eligible \(p\le Y\)
independently with probability
\[
               \frac{\rho}{p+\rho},\qquad \rho=(k-1)/H.
\]
Take the crossing event below to be false if \(|C|>h\), a case of
probability \(o(1)\). For \(\varnothing\ne J\subset C\) of odd size set
\[
 b_J=\frac{\sum_{Y<q\le X,\,q\in\mathcal P} q^{-1}
                      \prod_{p\in J}(-1)^{B_2(pq)}}
                 {\sum_{Y<q\le X,\,q\in\mathcal P} q^{-1}}.
\]
Use \emph{one} independent standard normal \(Z_J\) for each such subset,
reusing it wherever the subset occurs. Put
\[
 F_I=\frac{k}{2}\sum_{\substack{J\subset I\\ |J|\ {\rm odd}}} b_J^2
       +\sqrt{k}\sum_{\substack{J\subset I\\ |J|\ {\rm odd}}} b_J Z_J,
 \qquad
 p_X=\Pr\{\exists\,\varnothing\ne I\subset C:\ F_I>|I|\lambda\}.
 \tag{HG1}
\]
Write \(p_X^{(1)}\) for the corresponding probability scanning only
singletons. These are functions of \(k\) as well as \(X\).

\begin{theorem}[Optimal hidden-row test]\label{th:shuffled-test}
Uniformly in the above range,
\[
 Q(\mathrm{reject})=o(1),\qquad
 P(\mathrm{reject})=p_X+o(1),\qquad
 \boxed{d_{\rm TV}(P,Q)=p_X+o(1).}                         \tag{HG2}
\]
For \(Z=dP/dQ\), the permutation-averaged likelihood ratio,
\[
              \mathbb E_Q|Z\,{\bf1}_{\rm accept}-(1-p_X)|=o(1).
 \tag{HG3}
\]
Both \(p_X\) and \(p_X^{(1)}\) are unchanged up to \(o(1)\) if we
replace \(Y\) by \(k\) in the arithmetic parameter and set \(b_J=0\)
for \(\prod_{p\in J}p>k\). By unique factorisation this leaves at most
\(k\) distinct prime averages. The orthogonality argument
below proves this cutoff.
\end{theorem}

In particular the test is asymptotically optimal among all graph tests.
Along any subsequence with \(p_X\to p\) the test under \(P\) thus
converges to a Bernoulli variable of parameter \(p\). Under \(Q\)
the likelihood ratio tends in probability to \(1-p\). Under \(P\)
its limiting law on the extended half-line has mass \(1-p\) at
\(1-p\) and mass \(p\) at infinity.

Consequently any failure of convergence is witnessed on a subsequence
by this single permutation-invariant statistic. The criterion for
convergence is \(p_X\to0\). For example it suffices that with probability
\(1-o(1)\) over \(C\), simultaneously for every nonempty \(I\subset C\),
the deterministic part of \(F_I\) be at most
\((1-\epsilon)|I|\lambda\) for some fixed \(\epsilon>0\). The opposite
inequality with \(1+\epsilon\) for some \(I\), on a positive proportion
of sets, prevents convergence. These assertions follow from Gaussian
tails, since \(\operatorname{Var}F_I=2\mathbb E F_I\) conditional on
\(C\), and \(2^h=O(\lambda^{0.087})\).
A fixed odd set of primes with harmonic mean bounded away from zero
on a subsequence suffices for failure there when \(k/L\) stays positive.
It occurs with probability bounded below. Conversely, convergence
there forces the harmonic mean of each fixed odd set to be at most
\((1+o(1))\sqrt{2|I|\log k/k}\) in absolute value.
No nonzero limiting shift for the arithmetic graph is presumed.

\subsection{What permutation does to the conductor sample}

We give details of the probability model because replacing all prime
factors by independent primes without correcting the product cutoff
can lead to an incorrect test. In this section the core consists of
the \emph{actual} sampled primes \(\le Y\). Write \(m\) for its size.

\subsubsection{Random edges away from the core}

Replacing all edges with both primes \(>Y\) by fresh fair coins,
independent of the entire retained graph and the core identities,
costs \(o(1)\) in total variation. To check this, use the decreasing
row proof of \hyperref[sec:growing]{the growing graph theorem}
with the cut \(p_i>Y\) instead of \(i>h\). For indices \(i\le\lambda\)
the cut implies the required lower bound on \(\log p_i\) after
increasing \(D\). For \(i>\lambda\) impose
\(\log p_i\ge D_0(i+\log(k+1)+\lambda)^2\) at cost \(o(1)\)
by (GR4) there, for any fixed \(k\le C_0 L\). A term using a fresh
edge has its largest smaller endpoint outside the core, so the two
free primes in (GR5) there do not change any retained identities.
All earlier permitted weights and intervals are unchanged.
This assertion concerns observable edges, and does not condition
on the numerical values of the large primes.

\subsubsection{A distinguished prime}

Up to \(o(1)\) in total variation on the sampled primes, the following
procedure is exact. Draw \(k-1\) independent primes with masses
\(1/(pH)\) up to \(X\). Require distinctness and
\(v=\sum\log p/\log X<1\). Given their product \(d\), add a prime
\(q\le X/d\) with weights \(\log q\) on the eligible primes.
The last prime can be required to exceed \(Y\) and avoid collisions.

Indeed bias the original sample by \(\log n/\log X\), where \(n\)
is its product. This costs \(o(1)\) by the counting estimate (GR2)
of \hyperref[sec:growing]{the growing graph theorem}
applied at \(X^{1-\epsilon}\) and \(X\), then letting \(\epsilon\)
decrease. Distinguish a prime with weights \(\log q\) and order
the others uniformly. Against the independent draws this gives
weight proportional to
\[
 {\bf1}_{\rm distinct}\frac{d}{X}
       \sum_{\substack{q\le X/d,\ q\in\mathcal P\\q\nmid d}}\log q.
\]
It is bounded, and converges uniformly to \(\delta\) on distinct
draws with \(v\le1-\epsilon\) by the fixed-field prime theorem.
The zone \(|v-1|\le\epsilon\) has mass \(O_{C_0}(\epsilon+1/L)\):
weight by \(v\), single out one summand and use
\(\sum_{a<p\le b}(\log p)/p\ll1+\log(b/a)\). The normalisation
stays bounded below by the lower construction of (GR2) there.
These arguments also justify the restrictions on the last prime.

Two consequences will be useful. For the first keep the \emph{exact}
log-biased law, discarding the negligible event that the last
prime is small. Given a proposed core \(C\), the subprobability
of that core and any restrictions on the remaining columns is
dominated by a constant times
\[
  \pi(C)\ \times\ \text{the law of } k-1-m
      \text{ independent harmonic draws above }Y
\]
followed by \emph{one arbitrary column} and a uniform permutation.
Here \(\pi(C)\) is the independent inclusion law in (HG1). In fact
the coefficient before the large draws is at most a constant times
\[
 (k-1)_m \prod_{p\in C}(pH)^{-1}
                 (1-H_Y/H)^{k-1-m},\qquad
 H_Y=\sum_{p\le Y,\,p\in\mathcal P}1/p .
\]
Divide by \(\pi(C)\) and use
\(\prod_{p\le Y,\,p\in\mathcal P}(1+\rho/p)\le\exp(\rho H_Y)\)
and \(mH_Y/H=o(1)\) for \(m\le h\).
The arbitrary column can depend on all the other draws.

For the second consequence put \(Z_0=X^{1/k^4}\). Separate the
\(k-1\) draws into core, middle and large (\(>Z_0\)). The core and
large counts at individual primes before conditioning can be replaced
jointly by independent Poisson counts of means \(\rho/p\).
Indeed the probability of falling in their union on each draw is
\(O(\lambda/L)\). Coupling a Bernoulli to a Poisson with this mean,
then allocating the marks, costs \(O(k\lambda^2/L^2)=o(1)\).
Off the core collisions cost \(O_{C_0}(\sum_{p>Y}p^{-2})\).
Conditioning the core counts to be at most one gives exactly \(\pi\).
The constraint \(v<1\) can be tested using just the large draws,
since the others contribute at most \(k^{-3}\) and the boundary
estimate applies. All conditioning together has probability bounded
below. The large count is \(O_{C_0}(\lambda)\) with high probability,
and the core mean before conditioning is at most
\((2k/L)\log\lambda+O_{C_0}(1)\). Hence \(m\le h\) with high
probability for \(k\le L/20\). For general fixed \(C_0\) one may
take \(h=\lceil(2C_0+1)\log\lambda\rceil\) in the model.

Thus for the purposes of column sums we can take \(C\sim\pi\)
and use \(k\) independent draws above \(Y\), allowing changes to
\(O_{C_0}(\lambda)\) columns with probability \(1-o(1)\).
Indeed conditional on the counts the middle primes are independent
harmonic draws on \((Y,Z_0]\). Coupling to the extended range
changes \(O_{C_0}(\lambda)\) further columns with high probability by
the binomial tail bound. These changes are \emph{only a coupling for
sums}. We use the one-column domination, not a deletion of these
vertices, for likelihoods.

\subsection{Proof of the optimal test}

\subsubsection{Even moments of a column}

For a fixed core let \(b_J\) initially be the true harmonic means
for all \(J\), including \(b_\varnothing=1\). Uniformly over
nonempty even \(J\),
\[
                     |b_J|\ll_{C_0,D} (1+\lambda^2)/L.         \tag{HG4}
\]
To see this discard \(q\) up to \(W=\exp(\exp(\lambda^2))\)
only in this harmonic sum. Its contribution has the displayed
bound. Above \(W\) pair the endpoints of \(J\) and use the even
character argument of \hyperref[sec:growing]{the switching proof}.
There are \(O_{C_0}(\log\lambda)\) bounded-degree fields with
log discriminants \(O(1+\lambda^2)\). Their compositum has degree
and log discriminant at most a fixed power of \(\lambda\).
The reversing central commutator at one chosen endpoint fixes
the other factors. In particular its two Chebotarev terms have
the same exceptional-zero contribution, as checked there.
The relative-to-trivial interval errors at height \(R\ge W\)
are \(O(\exp(-(\log R)^{1/4}))\) after summing classes, by the
same proof since \(\log R\ge\exp(\lambda^2)\). Partial summation
gives (HG4). This does not treat an odd set, even a singleton.

\subsubsection{The two sides of the scan threshold}

Under \(Q\), for each \(I\) the vector of all nonconstant column
characters has mean zero and covariance the identity by orthogonality.
Its norm is at most \(2^{h/2}\). For the normalised sum over
\(k-s\) columns, take a \(1/\lambda\)-net of the unit sphere of
size at most \((1+2\lambda)^{2^s}\) by packing balls. The exponential
moment of any unit projection at parameter \(t=O(\sqrt{h\lambda})\)
is at most
\(\exp(t^2/2+O(|t|^3 2^{3h/2}/\sqrt{k-s}))\) by Taylor expansion.
Thus
\[
  Q(R(I)>s\lambda+w)
    \le \exp(-s\lambda-w+O(h+2^h\log\lambda)+o(1)).
\]
Sum over at most \(k^s\) choices at each size. This proves the
null bound.

Under \(P\), for the moment scan only subsets of the true core.
Their statistics differ negligibly near the threshold from those
computed with \(k\) independent harmonic columns. For the latter
write \(b\) for the full nonconstant mean vector, \(d=2^m-1\),
and \(U\) for the centred sum divided by \(\sqrt k\).
The coupling changes each normalised sum by \(O(\lambda/\sqrt k)\),
including columns at other core vertices and the change of
normalisation. Also \(\mathbb E\|U\|^2\le d\), so
\(\|U\|^2\le w/8\) with probability \(1-o(1)\). If
\(\sqrt k\|b\|>4\sqrt{h\lambda}\), the full core already crosses
the upper threshold with probability \(1-o(1)\), as does (HG1)
by (HG4). The empty core is interpreted as no crossing.

In the other case put \(a=\sqrt k b\) and use subscripts \(I\)
for restriction to nonempty subsets of \(I\). Simultaneously
\[
 R(I)=\tfrac12\|a_I\|^2+a_I\cdot U_I+\tfrac12\|U_I\|^2+o(1)
\]
on the indicated high-probability event. The even coordinates in
the first two terms contribute \(o(1)\) by (HG4).
We give the Gaussian comparison explicitly. To test that all
linearised scores are below their barriers, sandwich the indicators
using products of smooth one-variable cutoffs transitioning over
an interval \(w\), with derivatives of orders \(j\le3\) bounded
by \(O(w^{-j})\). The third derivative in operator norm of the
product is \(O((d\sqrt{h\lambda}/w)^3)\) by the product rule.
Replace the \(k\) centred summands successively by Gaussians of
the same covariance. Taylor terms through order two cancel, and
the sum of the third moment errors is
\(O((d\sqrt{h\lambda}/w)^3 d^{3/2}/\sqrt k)=o(1)\).
The covariance entries are \(b_{J\triangle K}-b_J b_K\), so the
operator distance to the identity is
\(O(d\sqrt{h\lambda/k})\). Coupling by its positive square root
changes all scores by \(o_{\Pr}(1)\).

In (HG1) the probability that \emph{any} linearised score lies within
\(4w\) of its barrier is \(o(1)\). For variance at least
\(\lambda/4\) use the normal density bound \(O(w/\sqrt\lambda)\),
otherwise the mean is at most \(\lambda/8\) and the upper tail
exponentially small in \(\lambda\). Sum over at most \(d\) tests.
This proves that either barrier \(s\lambda\pm w\) gives crossing
probability \(p_X+o(1)\) on the true core. It does not assert
that the columns at a large prime are independent bits.

\subsubsection{Averaging the likelihood}

Use the graph with fresh outside edges, the log bias, and the
restriction to \(m\le h\) and a distinguished prime outside the
core. All substitutions to this point cost \(o(1)\) in total
variation. Keep the subprobability \(P_-\) on which every true
core score is at most \(s\lambda-w\). It has mass
\(m_-=1-p_X+o(1)\). We show
\[
        \mathbb E_Q\left(\frac{dP_-}{dQ}-m_-\right)^2=o(1).     \tag{HG5}
\]
This truncation matters. Rare large likelihoods can prevent an
untruncated second moment argument.

Fix prime identities \(C\) and an injection of them into the
observed vertices. Give the injection uniform weight when averaging,
and include the probability of \(C\) in its sublikelihood. It
depends only on edges touching the image. For two injections the
expectation of the product under \(Q\) is the inner product of
their projections onto the shared edges, by independence elsewhere.

Suppose their images meet in \(s\ge1\) vertices. For the first
projection retain initially just the \(s\) rows to the outside of
its own core. By one-column domination its density is bounded by
\[
 \mathrm{const}\cdot\pi(C)\,2^s\,
       \exp\bigl(N\,D_{\rm KL}(\widehat\nu\Vert{\rm unif})\bigr),
 \qquad N=k-m-1 ,
\]
taking the worst deletion of one column for the empirical law
\(\widehat\nu\). Indeed, average the possible positions of the
exceptional column and maximise the iid likelihood on the remaining
columns over their common law. Truncation permits only arrays
extendible to the low scores. Restoring or deleting \(O(h+1)\)
columns changes the square root of the Pearson statistic by
\(O((h+1)2^{h/2}/\sqrt k)\) at this scale. The largest relative
cell deviation is \(O(\sqrt{2^h h\lambda/k})\). Taylor expansion
of the entropy thus gives
\[
                N D_{\rm KL}\le s\lambda-w+o(1).
\]
There are only \(O(h^2)\) further shared bits, increasing the
upper bound by at most \(2^{O(h^2)}\). Integrate the other
projection at its mass. Two independent uniform injections meet
in at least \(s\) places with probability at most
\((2h^2/k)^s\). Summing over the prime sets using \(\sum\pi=1\),
the total overlap contribution is \(o(1)\).

For disjoint injections the shared entries are the rectangular
array between the two cores. Under either sublaw conditional on
its full column histogram, the columns to the other core are
a sample without replacement by permutation symmetry. The full
core score bound gives relative cell errors at most
\(O(\sqrt{2^h h\lambda/k})\). Each rectangle therefore has
probability \(1+o(1)\) times its uniform probability, uniformly
in its entries, also after mixing the histograms. Indeed multiply
at most \(h\) successive ratios with additional relative errors
\(O(h2^h/k)\). This yields the disjoint contribution
\(m_-^2+o(1)\), proving (HG5).

The low measure assigns \(o(1)\) mass to rejection by (HG5).
All except \(o(1)\) of the complementary measure rejects by the
true-core calculation. Undoing total variation approximations
gives (HG2) and (HG3). Since the null rejection probability vanishes,
the likelihood on rejection escapes every fixed bound in
alternative probability, in the sense that
\(P(Z\le B,\mathrm{reject})\le B Q(\mathrm{reject})\).
Together with (HG3) this gives the stated laws.

\subsubsection{Only products at most the graph size matter}

There is a shorter, asymptotically equivalent version of (HG1). Use
only the primes \(p\le k\) in the random set. Use the same inclusion
probabilities and set \(b_J=0\) whenever \(\prod_{p\in J}p>k\).
In the remaining averages the lower cutoff on \(q\) can be \(k\)
instead of \(Y\). The error is \(o(1)\) in both crossing
probabilities. The reduction concerns the \emph{parameter} in (HG1).
The observed graph and the scan still use all vertices.

First move the lower cutoff in all the means to \(W\) from (HG4).
This changes each mean by \(O((1+\lambda^2)/L)\). Such changes
cost \(o(1)\) in crossing probability. Indeed, writing the scores
as half a squared shift length plus its inner product with the
Gaussian vector, the whole shift changes in norm by
\(O(2^{h/2}\sqrt{k}(1+\lambda^2)/L)\). For shift norm at most
\(4\sqrt{h\lambda}\) the scores change by \(o_{\Pr}(1)\) and the
normal density estimate applies. Above it the full set crosses
with high probability for either choice. For the singleton
probability use just the singleton coordinates in this argument.

For \emph{all} odd sets \(J\) of at most \(h\) eligible primes
\(\le Y\), let \(f_J(q)\) be the row product in the mean, on
the probability space of harmonic primes \(W<q\le X\). The
functions have norm one. Two different ones have inner product
the mean for their nonempty even symmetric difference of size
at most \(2h\). The above-\(W\) estimate in (HG4), also valid for
this doubled size, bounds this by
\(O(\exp(-\tfrac12\exp(\lambda^2/4)))\). There are at most
\(\exp(O_D(\lambda^2\log\lambda))\) functions. The absolute
off-diagonal row sums of their Gram matrix are therefore \(o(1)\).
Taking inner products with the constant function gives
\[
      \sum_J |\mathbb E f_J|^2\le 1+o(1).
\]
In fact the synthesis map sending the coordinate vectors to
\(f_J\) has squared norm equal to the Gram norm, and its adjoint
on the constant function gives these means.

Now average over the independent core. Put \(d_J=\prod_{p\in J}p\).
For \(d_J>k\) the inclusion probability is at most \(20^h/k\),
since \(\rho\le20\) eventually. Hence
\[
 \mathbb E_C\!\left[k\!\sum_{\substack{J\subset C\\ d_J>k}}
                    |\mathbb E f_J|^2\right]
       \le (1+o(1))20^h=O(\lambda^{0.375}),
\]
where the sum still ranges only over the odd sets above.
With probability \(1-o(1)\) the deleted squared shift length
is at most \(\lambda^{0.39}\). The change in \emph{each} score
is bounded in absolute value by half this quantity plus
\(\lambda^{0.195}\|Z\|\), with \(\mathbb E\|Z\|^2\le 2^h\) on
the retained cores. Thus all changes are \(O_{\Pr}(\lambda^{0.39})\).
The normal density bound still works since
\(0.39+0.087<1/2\). No independence of overlapping tests was used.
A vertex \(p>k\) now contributes zero to every shift. Removing
it from a proposed crossing only lowers the barrier. A set of
only such vertices cannot cross. The discarded event \(|C|>h\)
still costs \(o(1)\). Moving the lower cutoff back down to \(k\)
on the remaining sets has the same negligible cost as before.
This proves the reduction.

\subsection{Degrees and row correlations}

\begin{corollary}[Two different extreme-value laws]\label{cor:shuffled-extremes}
Use the sharp test range. Write \(D_i=\sum_{v\ne i}s_{iv}\),
\(C_{ij}=\sum_{v\notin\{i,j\}}s_{iv}s_{jv}\),
\(N=\binom k2\), and set
\[
 b(n,x)=2\log n-\log\log n+x,\qquad
 G(x)=\exp(-e^{-x/2}/\sqrt\pi).
\]
For each fixed real \(x\),
\[
 \begin{split}
 P\bigl(\max_i D_i^2/(k-1)\le b(k,x)\bigr)
    &=(1-p_X^{(1)})G(x)+o(1),\\
 P\bigl(\max_{i<j} C_{ij}^2/(k-2)\le b(N,x)\bigr)
    &=G(x)+o(1).
 \end{split}                                                   \tag{HG6}
\]
Under \(Q\) both right sides are \(G(x)+o(1)\). Moreover the
maximum-degree-deviation test at \(D_i^2/(k-1)>2\lambda+2w\)
has rejection probability \(p_X^{(1)}+o(1)\) under \(P\) and
\(o(1)\) under \(Q\). In particular degree tests can miss a
signal on a larger set.
\end{corollary}

To verify the reference laws, a sum of \(m\sim k\) independent
fair signs standardised by \(\sqrt m\) has absolute tail at
\(\sqrt{b(n,x)}\), for \(n=k\) or \(N\), asymptotic to
\(e^{-x/2}/(n\sqrt\pi)\). Indeed Stirling's formula on the
lattice of mesh \(2/\sqrt m\) gives the normal density times
the mesh with relative error \(o(1)\) through \(\log k\)
standard deviations, and the rest is negligible by the
exponential moment bound. Shifts of \(O(h+1)\) in the unscaled
sum and omission of \(O(h+1)\) terms preserve this equivalent.

For fixed factorial moments of exceedance counts, disjoint endpoint
sets give independent sums on omitting their endpoints from the
summation, so their contribution tends to the corresponding power
of \(e^{-x/2}/\sqrt\pi\). For \(t\) distinct pairs sharing any
endpoint, the \(t\) products in a fresh column have identity
covariance by character orthogonality. For any choice of tail signs,
the normalised sum in their signed direction divided by \(\sqrt t\)
must exceed \(\sqrt{t b(N,x)}-O_t((h+1)/\sqrt k)\). The same
Taylor exponential bound as for the net gives joint probability
\(k^{-2t+o(1)}\). There are \(O_t(k^{2t-1})\) such lists. This
proves the no-exceedance formulas by the alternating finite
inclusion-exclusion bounds, then letting their order grow.

Apply this calculation to the fresh outside graph, omitting the
\(m\le h\) possible core contributions per sum. It is independent
of the retained data. The true-core calculation for singletons has
the same crossing probability at the thresholds in (HG6) and at
\(2\lambda+2w\), since their half-thresholds are within \(2w\)
of \(\lambda\). For this assertion apply the Gaussian comparison
to the singleton coordinates alone. If some \(\sqrt{k}|b_{\{p\}}|\)
exceeds \(4\sqrt{h\lambda}\) the crossing is certain up to \(o(1)\).
Otherwise the off-diagonal covariances are small by (HG4), regardless
of the higher odd shifts. For two core endpoints use (HG4) and the
harmonic coupling. An iid sign sum of mean \(O(\lambda^2/L)\)
per term crosses the pair barrier with probability
\(k^{-2+o(1)}\), with an overall coupling error \(o(1)\).
For one core endpoint, condition on the retained rows and use
the fresh independent signs to get the same bound. The \(O(hk)\)
affected pairs are therefore negligible.

\subsection{Hiding the entire core in a wider range}

\begin{proposition}[Small bias and switching]\label{prop:shuffled-switches}
For any fixed \(C_0\) take \(k\to\infty\), \(k\le C_0 L\), with
\(h=\lceil(2C_0+1)\log\lambda\rceil\).
If all nonconstant harmonic column means on cores of size at most
\(h\) are \(O((1+\lambda)^B/L)\) for some fixed \(B\), then
\(d_{\rm TV}(P,Q)=o(1)\). The same conclusion holds
\emph{unconditionally} after applying independent fair vertex switches
\(s_{ij}\mapsto\epsilon_i s_{ij}\epsilon_j\) as well as permuting.
Equivalently the two graphs approach one another in total variation
on switching classes up to isomorphism.
\end{proposition}

Here the number of cells may be a large power of \(\lambda\),
so we give a separate proof. For switched observations condition
on the core switches and randomise every outside switch. The fresh
outside graph stays independent and uniform. A column is multiplied
by a fair common sign, killing every odd coefficient, while (HG4)
bounds the even coefficients. Thus in either case the iid harmonic
column law has all probabilities \(2^{-m}(1+O(\lambda^{B'}/L))\)
by Fourier inversion. Its first \(k-m-1\) independent columns
can be replaced in the dominating measure by fair ones at cost
\(o(1)\) since the product chi-square distance is bounded by
\(\exp(O(k\lambda^{2B'}/L^2))-1=o(1)\).
More explicitly, on the joint space before forgetting the
distinguished column, retain the bounded density against the
dominating law and the same conditional rule for that column,
and replace the independent part of the dominating law.
The bounded density ensures the same \(o(1)\) error. Average
over outside positions. Truncate to relative histogram errors
at most \(k^{-1/4}\) at negligible cost by the binomial variance
bound and a union bound, also allowing the exceptional column.
For disjoint injections the rectangle proof of (HG5) now applies.
For any nonempty overlap even the whole incident array has
density at most \(\mathrm{const}\cdot\pi(C)\,2^{m+\binom m2}\),
paying for the exceptional column and internal edges. This is
\(\pi(C)k^{o(1)}\), while the overlap probability is \(O(h^2/k)\).
The proof of (HG5) therefore applies with mass \(1-o(1)\).

In particular, independent of any hypothesis on individual prime
twists, no statistic invariant under permutation \emph{and} switching,
including the full array of triangle parities up to relabelling,
has asymptotic distinguishing power in this range. The earlier
\hyperref[sec:growing]{forced prefix}
is an obstruction when the labels are known.

\subsection{Odd rows on a fixed field}

\begin{theorem}[Conditional convergence for the actual graph]\label{th:shuffled-spin}
Assume \hyperref[sec:spin]{the short real character sum hypothesis (C)},
in the form of \href{https://arxiv.org/pdf/1809.09597\#page=7}{Koymans--Milovic, \S{}2.5}.
For any fixed \(C_0\) the permuted arithmetic graph approaches
\(G(k,1/2)\) in total variation whenever \(k\to\infty\),
\(k\le C_0 L\). No vertex switches are needed. In particular
the same conclusion holds when sampling without fixing the size and comparing
with the uniform graph at its observed size, \emph{still assuming (C)}.
\end{theorem}

The quantifier over the small primes is important. Qualitative
equidistribution on each fixed Frobenius stratum would not give
this theorem. We prove that the *varying* odd tests twist the
fixed spin estimate by ray characters of small conductor.

\subsubsection{The variable characters}

For \(a\in\mathcal P\) the \hyperref[sec:prime-pairings]{sum and diagonal calculation}
writes \(D_a(q)=B_2(aq)+B_2(q)\) as the first pairing on
the restriction of scalars from \(\mathbb Q(\sqrt a)\).
Write \(V=A[2]\), and \(W_a\) for the binary module of that
restriction. The lifts \(X_a,Y_a\) on \(W_a\) can be taken to
project under coordinate sum to fixed basis cocycles \(x,y\)
on \(V\), by modifying by coboundaries. Its diagonal \(V\) is
isotropic and is the kernel of coordinate sum. For the twisting
prime \(q\), \href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3 and (3.5)--(3.6)}
give the moving term
\[
  \gamma_a(\sigma)+
    e_{W_a}((\sigma-1)^{-1}X_a(\sigma),Y_a(\sigma)),\qquad
           d\gamma_a=X_a\smile Y_a .
\]
Here \(\sigma\) is Frobenius at \(q\). In addition there is a
constant and possibly a multiple of the bit of \((q/a)\).
The displayed proposition assumes local triviality at all fixed
bad places. At \(a\) one must use the extra coboundary calculation
in the linked sum and diagonal proof, which gives just this local
term. The primitive can be taken unramified outside \(a\) and
the original fixed places. In particular there is no growing
set of other exceptional primes depending on \(a\).

Use the fixed Galois field \(M\), representatives \(g\) and
fields \(J=M^{\langle g\rangle}\) of
\hyperref[sec:spin]{the spin proof}
with \emph{no varying Frobenius refinements}. For a fixed admissible
representative, normalise \(x,y\) to vanish on \(g\) as in that proof.
Their action and cocycles factor through \(M\), so they vanish on
\(G_J\). Use these normalisations in the choice of lifts for
every \(a\). On \(G_J\) the two lifted cocycles consequently take
values in the diagonal. Their cup is identically zero there as a
cochain. Thus \(\gamma_a|_{G_J}\) is a quadratic character.
The inverse in the displayed term preserves the diagonal because
\(g-1\) is invertible there, and the term involving the pairing
vanishes. The Legendre term is itself a rational quadratic
character pulled back by norm. We have proved on the selected
degree-one primes of \(J\) a formula
\[
             (-1)^{D_a(q)}=c_{a,g}\,\xi_{a,g}(\mathfrak q)
\]
for a constant sign and a quadratic ray character. Its conductor
divides a fixed modulus times the product of primes above \(a\)
by local reciprocity, since the new odd ramification is tame and local
quadratic conductors at the fixed places are bounded. This argument
does not require a fixed field governing \(B_2(q)\).

\subsubsection{Uniformity of the spin estimate}

For odd \(I\) the product of the row signs at \(q\) is
\((-1)^{B_2(q)}\prod_{a\in I}(-1)^{D_a(q)}\).
The product of the new characters on \(J\) has finite conductor
norm at most \(O_M(\prod_{a\in I}a^{[J:\mathbb Q]})\). Its logarithm
is \(O_{C_0,D,M}(\lambda^2\log\lambda)\). For \(R\ge W\) as in
(HG4), this norm is \(R^{o(1)}\) uniformly. Crucially, the field
degree in the spin argument has not changed.

Here are the changes to the estimates for the fixed sequence
of ideals in that proof. Extend a ray character by zero off the
ideals coprime to its finite conductor \(\mathfrak f\).

\par\smallskip\noindent\(\bullet\)\enspace In \hyperref[sec:spin]{the linear estimate (OS7)},
  put \(B_0=R^{1/[J:\mathbb Q]}\). Include \(N\mathfrak f\)
  in the line progression modulus. This determines the character
  of the ideal from its generator and signs, with the fixed
  inverse-class ideal removed. At primes dividing that fixed
  ideal take the residues to the extra fixed precision needed for
  division, including those places in the fixed set throughout.
  This costs \(B_0^{o(1)}\) progressions. In the good odd-exponent
  prime test there, exclude divisors of \(N\mathfrak f\) along
  with those of the Type I modulus. The exceptional squarefree
  multiplier bound becomes \(B_0^{\tau+\kappa+o(1)}\). Thus the
  same square sieve works with strict inequalities on the
  parameters. The remaining nonprincipal character on each
  progression is coprime to its step. The short sum hypothesis
  is used at the same fixed exponent, and one retains a power
  saving with room for summing the Type I moduli.
\par\smallskip\noindent\(\bullet\)\enspace In \hyperref[sec:spin]{the bilinear estimate (OS8)}
  split the ray character multiplicatively into the two arbitrary
  coefficients. The bound is unchanged. Prime isolation and
  passage from degree-one primes to rational primes have the
  same fixed constants as before.

This gives \(O(R^{1-\epsilon})\) on subintervals of \([R,2R]\)
for some fixed \(\epsilon>0\). As in (HG4), the omitted harmonic
range below \(W\) costs \(O((1+\lambda^2)/L)\). Hence the
small-bias proposition applies to all odd sets as well.
For random size now use \hyperref[sec:extremes]{the typical conductor count}
and average total variation at the same observed size. Without
(C), (HG2) likewise gives the distance at random size by averaging
\(p_X\) over that size, with \(o(1)\) error.

\subsection{What information is missing?}

The independent-difference argument alone cannot decide (HG2).
For example fix one eligible \(a\), put \(c(a)=0\) and set
\(c(q)=B_2(aq)\) at every other eligible prime. Adding
\(c(p)+c(q)\) to the edge bits makes \(a\) isolated whenever
sampled, while leaving every triangle unchanged. At \(k/L\to c>0\)
the limiting probability of including \(a\) is
\(c/(\delta a+c)\). The chance of \emph{any} isolated vertex in
this modified graph tends to precisely that value. Conditional
on missing \(a\) all its nonempty column characters have the
even-moment estimate by adjoining \(a\) for odd tests. The
small-bias proof works with that fixed exclusion, and outside
edges can still be replaced by (GR5) of the growing graph proof
using the two separate sign weights. A uniform graph has no
isolated vertex with probability tending to one.
This is a synthetic switch, not a computed arithmetic bias.

For the actual graph the outstanding question is whether the odd
harmonic shifts in (HG1) cross the scan threshold with nonvanishing
probability. The reduction requires neither a density for
\(B_2(q)\) nor an independent prime limit in each row. It needs
quantitative bounds at a moving scale. Determining only a fixed
row's limiting density, even if it is one half, would leave the
critical window unresolved.

\subsubsection{A detectable triple with ordinary degrees}

\begin{proposition}[Triple test for a synthetic switch]\label{prop:shuffled-triple}
Take \emph{three} distinct fixed eligible primes
\(T\). Set the switch to zero on \(T\) and to
\(\sum_{a\in T}B_2(aq)\) at each other prime \(q\).
If all three are present, their signed row product is identically
one on every outside vertex. The event that *some* triple has this
property has null probability at most \(\binom k3 2^{-(k-3)}\).
For \(k/L\to c\in(0,1/20]\) the switched event converges in law
to Bernoulli with parameter
\[
                       \prod_{a\in T} \frac{c}{\delta a+c}.
\]
Indeed conditional on any proper intersection with \(T\), every
nonempty odd core test becomes, up to sign, an even test on the
symmetric difference with \(T\), necessarily nonempty. Even
tests stay even. The proof of the small-bias proposition applies
on that part, with the switched sign weights in the tail bound.
The independent inclusion model gives the parameter, which
therefore also equals the limiting total variation distance.
Even when all three occur, no singleton test has a nonzero main
shift, so both extreme-value laws in (HG6) are the null laws.
This gives a concrete obstruction to inferring the answer from
pairwise orthogonality or the degree law. Like the singleton
switch, it is a control for the reduction, not a result of
evaluating the original odd sums.
\end{proposition}

\subsubsection{Finite checks}

Run the likelihood checker (\texttt{check\_shuffled\_graph.py})
with Python 3. It enumerates graphs on four through six vertices
for a uniform hidden triple conditioned to have positive column
products. It compares the Walsh and histogram expressions, checks
the single-row and two-row marginals across the cut, and computes
the second moment both by likelihood averaging and by the rank of
the combined parity constraints. At six vertices the distance is
\(1011/4096\) and the second moment \(7/5\). Two disjoint triples
there give factor \emph{two} in the overlap calculation, since their
shared rectangle imposes a redundant equation. Disjoint hidden sets
need not give independent likelihoods at finite size. These checks
concern finite graph identities only.

\section{Changing the origin of a Selmer pairing}\label{sec:origin}

For the 431 graph there is a way to randomise the entire table of
second pairings by arithmetic. Mark a uniformly chosen prime factor
of a typical squarefree product. Look at \emph{all subproducts containing
that factor}, using the other factors in random order. Even if the
marked prime is revealed, the table is asymptotically a uniform
quadratic polynomial with its constant term prescribed. No hypothesis
on short character sums is needed.

At the original origin there is a different unconditional result.
Allow products of primes as a basis of squareclasses. The full
quadratic form in a uniform basis has the uniform law up to vanishing
total variation. This gives the limiting fluctuations of the largest
dimension surviving to 8-Selmer, including the last one-dimensional
ambiguity beyond the rank of the polar matrix.

The extension to both first colours
uses a shared pivot. It also gives the law of the number of rank-zero
twists with exact two-primary group of type \((4,4)\) in one cube.

Neither operation is a permutation alone at the original origin.
The \hyperref[sec:hidden]{odd prime averages}
in that problem remain unevaluated.

\subsection{One quadratic polynomial}

Use \(A=[1,-1,1,-9,-8]^{(-17447)}\) and the
\hyperref[sec:prime-pairings]{opposite plane}.
The eligible set \(\mathcal P\) consists of primes \(1\bmod8\) which
are nonzero squares at \(431,73,79,239,743\), with \(x^3-x-8\)
irreducible modulo the prime and first pairing zero on that plane.
Its prime density is \(1/384\). The empty product and every subproduct
have the same two-Selmer plane surviving to four-Selmer. For such a
product \(m\), write \(B_2(m)\) for its second alternating bit.
A zero means survival to eight-Selmer. A one gives rank zero and exact
two-primary Tate--Shafarevich group \((\mathbb Z/4)^2\).

Let \(n\le X\) be uniform among squarefree products of \(k\) eligible
primes, put \(L=\log\log X\), and take \(k\to\infty\), \(k\le C_0 L\)
for any fixed \(C_0>0\). Logarithms are natural. This includes the
typical conductor range by the \hyperref[sec:extremes]{product count}.
Uniformly permute the factors \(p_i\). For any eligible prime \(p\)
and distinct pair \(p,q\) write
\[
 t_p=B_2(p),\qquad e_{pq}=B_2(pq),\qquad M_{pq}=e_{pq}+t_p+t_q.
\]
Extend \(M\) by zero on the diagonal. By the
\hyperref[sec:prime-pairings]{quadratic identity (Q)}
the function on the cube is
\[
 Q(x)=B_2\Big(\prod_{x_i=1}p_i\Big)
      =\sum_i t_{p_i}x_i+\sum_{i<j} M_{p_i p_j}x_i x_j .
 \tag{OR1}
\]
Its polar matrix is \(M\). If a further eligible prime \(a\nmid n\)
is required in every subproduct, the function becomes
\[
 Q_a(x)=B_2\Big(a\prod_{x_i=1}p_i\Big)
       = t_a + \sum_i (e_{ap_i}+t_a)x_i
                    +\sum_{i<j}M_{p_i p_j}x_i x_j.             \tag{OR2}
\]
These are products in the original prime population. There is no
extra restriction \((p_i/a)=1\). The identity at a three-cycle prime
uses vanishing of local first cohomology and allows either symbol.
In particular we do not claim a sampling theorem for primes subject
to that extra restriction.

Let \(U_k\) denote a polynomial with independent fair bits on the
\(k+\binom{k}{2}\) nonconstant squarefree monomials of degree at most
two and with zero constant. All comparisons below are in total
variation. For joint laws with auxiliary data the reference uses
their actual law and a fresh independent polynomial or matrix.

\begin{theorem}[One marked prime in conductor order]\label{th:selmer-marked-face}
Sample \(k+1\) eligible factors with product at most \(X\) instead,
mark a uniformly chosen factor \(a\), and permute the remaining \(k\).
Then
\[
 d_{\rm TV}\big(\mathcal L(a,Q_a+t_a),\mathcal L(a,U_k)\big)=o(1).
 \tag{OR3}
\]
One may also reveal the unordered set of the remaining factors up
to \(Y=\exp(D_*(\log k)^2)\) for sufficiently large fixed \(D_*\),
without their positions in the permutation. In particular the
single and double evaluations \(B_2(ap_i),B_2(ap_i p_j)\) are
jointly within \(o(1)\) of independent fair bits, even given
\(a\) in averaged total variation. The other evaluations follow
by interpolation. The conclusion
holds also without fixing the number of factors, at the observed
size. All the subproducts used have twist conductor at most
\(N(A)X^2\).
\end{theorem}

\begin{theorem}[The original polar matrix]\label{th:selmer-polar-law}
In the \(k\)-factor sample the randomly permuted \(M\) is within
\(o(1)\) of a uniform alternating matrix. This still holds jointly
with the unordered set of primes up to \(Y\) as in (OR3).
In particular the polar graph itself has the uniform limit
without switching coins. Its entries are the sums of three actual
second pairings. The original edges \(e_{pq}\) alone have a
different testing problem.
\end{theorem}

We prove the two assertions together. Later we quantify the number
of exceptional choices from a much smaller list of marked primes,
and return to \(Q\) at its original origin.

\subsection{Revealing the mark without revealing its incident edges}

Write \(\lambda=\log k\) and call the factors up to \(Y\) the core
\(C\), of size \(m\). We may restrict to
\(m\le h=\lceil(4C_0+3)\log\lambda\rceil\) at cost \(o(1)\),
by the \hyperref[sec:hidden]{distinguished-prime model}.
This is a restriction on the sample. No core vertex is deleted.
In the marked sample the chance the mark belongs to the core is
\(o(1)\), and \(a>\sqrt X\) has probability at most \(1/(k+1)\).

In the original sample we can replace every polar entry between
two outside primes by a fresh fair bit, independently of the
other polar entries and core identities, with error \(o(1)\).
This is the \hyperref[sec:hidden]{cutoff row replacement}
with the individual bits retained, followed by (OR1).

In the marked sample we can simultaneously replace

\par\smallskip\noindent\(\bullet\)\enspace all \(M_{pq}\) with \(p,q>Y\) different from \(a\), and
\par\smallskip\noindent\(\bullet\)\enspace all \(e_{aq}\) for \(q>Y\) different from \(a\),

keeping \(a\), the core identities, the polar entries touching
the core and the marks on the core. Keeping the \emph{value} of \(a\)
requires a separate argument. The replacement does not keep the
numerical values of the other outside primes.

Order the \(k+1\) factors by size and fix the position of the
mark. Use the \hyperref[sec:growing]{row expansion and box estimate (GR5)}
on the remaining rows in decreasing order of their larger endpoint
\(q\). Put the bit \(e_{aq}\) in row \(q\), even if \(a>q\).
Also expand on the retained polar entries from the core to \(q\).
Terms using only retained bits cancel. For a test bounded by one,
each Walsh coefficient is bounded by one.

If a term uses an outside polar entry, choose the largest smaller
endpoint \(p\) used in that row. Freeze the other primes including
\(a\). The coefficient comes from earlier rows and can depend on
\(p\), but no longer on \(q\). The other factors in this row are
weights in \(q\), including a possible \(e_{aq}\). The extra
\(t_p,t_q\) are separate weights. Thus (GR5) there applies. There
are at most \(2^{i+1}\) terms for \(p\) in position \(i\) of the
full tuple. As in that proof we may impose
\(\log p_i\ge D_0(i+2\log(k+2))^2\) at \(i>\lambda\) with
error \(o(1)\) by (GR4) there. For earlier outside positions use
\(p_i>Y\), increasing \(D_*\).

Otherwise the term uses \(e_{aq}\) and possibly core entries
only. Freeze all primes except \emph{\(a,q\)}. The entire dependence
of the coefficient on the revealed mark and on earlier rows is
a bounded weight in \(a\). The core factors are a bounded weight
in \(q\). There are at most \(2^h\) such terms. Apply the same
estimate with smaller endpoint at least \(Y\). In both cases the
core cut, order, size bounds and product cut give interval tests
on the free primes. One can first split by the core size, costing
at most \(h+1\). The two-position trivial mass is \(O_{C_0}(k^2)\)
in units of the tuple count. Summing rows and positions costs
a further polynomial in \(k\), absorbed by the exponential saving
in \(i+\lambda\) in the first case and in \(\lambda\) in the second.
The constants \(D_0,D_*\) can be taken sufficiently large in that
order. Averaging over the mark position gives the replacement
with the mark value still observed. We now forget its position.

\subsection{Why the core does not select a polar graph}

The crucial column at an outside prime \(q\) consists of
\[
                  M_{pq}=D_p(q)+t_p,\quad p\in C,\qquad
                  D_p(q)=B_2(pq)+B_2(q).
\]
Every nonconstant character of this column is Frobenian, including
an \emph{odd} product. We give the estimates needed both here and
for the short list of marks below.

Put \(W=\exp(\exp(\lambda^2))\). For a nonempty set \(J\) of
at most \(2h+2\) eligible primes \(\le Y\), the signed product
\[
                 \chi_J(q)=(-1)^{\sum_{p\in J} D_p(q)}
\]
has mean \(O(\exp(-\tfrac12\exp(\lambda^2/4)))\) on eligible
harmonic primes in \((W,X]\), and also on eligible primes
\(\le R\) with weights \(\log q\) for any \(R\ge W^2\).
In the latter statement assign arbitrary bounded signs at
coincidences. Indeed each \hyperref[sec:prime-pairings]{comparison with 1}
uses a bounded-degree extension with log discriminant
\(O(1+\log p)\). The double commutator from inertia at any one
endpoint flips just its character and fixes the other fields
and eligibility. The compositum has degree and log discriminant
bounded by a fixed power of \(\lambda\). Apply the
\hyperref[sec:growing]{paired class estimate}
above \(W\). The same central commutator cancels the exceptional
zero, with no parity requirement on the number of comparisons
with 1. Partial summation gives the two estimates, since the
range below \(W\) in the log-weighted sum costs \(O(W/R)\)
after normalisation.

In particular, at one independent harmonic draw in \((Y,X']\)
for \(\sqrt X\le X'\le X\), every nonconstant column mean is
\(O((1+\lambda^2)/L)\), by discarding the initial harmonic mass
up to \(W\). The same holds with upper limit
\(Z=(X')^{1/k^4}\), as \(\log\log Z=\log\log X'-4\lambda\).
By Walsh orthogonality the chi-square distance to uniform is at
most \(2^h O((1+\lambda^2)^2/L^2)\). Even the product of \(k\)
independent such columns has distance \(o(1)\) in total variation,
since its chi-square distance is bounded by
\(\exp(O(k2^h(1+\lambda^2)^2/L^2))-1=o(1)\).

\subsubsection{The product cutoff}

For the unmarked sample take \(X'=X\). After the marked replacement
we can condition on the revealed \(Y<a\le\sqrt X\). The other
primes have exactly the \(k\)-factor law with \(X'=X/a\), omitting
\(a\). This is a statement about the retained data, after integrating
out the replacement coins. For \(a\le\sqrt{X'}\), dropping this omission costs
\(O_{C_0}(1/a)\) by (GR3) of the product count. For \(a>\sqrt{X'}\)
instead use at most \(X'/a\) products and (GR2) there, giving
\(o(1)\) uniformly. In either range we can give arbitrary
column values at coincidences.

We detail the passage to independent columns. In particular it would
be unsafe to ignore an arbitrary final column if it could enforce a
parity condition on the histogram of all the others. Apply the
\hyperref[sec:hidden]{distinguished-prime model}
at \(X'\). Draw \(k-1\) independent harmonic primes conditioned
on distinctness and \(v=\sum\log p/\log X'<1\). Complete their
product \(d\) by a log-weighted prime up to \(R=X'/d\).
The model costs \(o(1)\), and \(R\ge W^2\) except with probability
\(o(1)\) by the boundary estimate for \(v\). The last column can
therefore be replaced by an independent uniform column, using the
log-weighted estimate above, even given \emph{all} the draws. Excluding
the draws and primes up to \(Y\) from this last distribution costs
\(o(1)\) by their total log weight.

In the first \(k-1\) draws distinguish leaders \(>Z\), core primes
and middle primes in \((Y,Z]\). Ignore collisions outside the core
and test \(v<1\) using only the leaders. These changes cost \(o(1)\)
by the same model, uniformly for the cutoffs here. The conditioning
probability stays bounded below. Given the identities of the core
and leaders and the category counts, the middle draws are independent.
The column estimate makes their columns independent fair bits up
to \(o(1)\). There are \(O_{C_0}(\lambda)\) leaders with high
probability.

After permuting the outside positions, even arbitrary fixed columns
at these leaders disappear in total variation. Indeed in \(N=k-m\)
iid uniform columns on \(b=2^m\) letters, prescribe \(l=O(\lambda)\)
letters at a uniform injection of positions. Two independent
injections meeting in \(s\) positions have joint likelihood moment
at most \(b^s\), and the chance of at least \(s\) meetings is at
most \((2l^2/N)^s\). The second moment is at most
\(1+\sum_{s\ge1}(2bl^2/N)^s=1+o(1)\).
This works for any mixture of prescribed letters independent of the
fresh uniform columns. The preceding completion step ensures this
independence. Thus \emph{all} the cross entries are fair up to \(o(1)\)
even keeping the identities of the core and its injection. This
conclusion includes any additional independent fair linear marks
already supplied by row replacement.

Only a prescribed internal graph and possibly linear marks on a
uniform injection of \(m\) vertices remain. The same overlap
calculation now costs \(2^{s+\binom s2}\) at \(s\) meetings,
against probability at most \((2h^2/k)^s\). Its sum for \(s\ge1\)
is \(o(1)\). Forgetting the injection proves both theorems.
In (OR3) the evaluations at singletons and pairs are invertible
affine coordinates for the nonconstant coefficients given \(a\).
Averaging at the observed size gives the variable-size assertion.

\subsection{How small can the list of marks be?}

\begin{theorem}[Exceptional arithmetic translations]\label{th:selmer-exceptional-marks}
Take the original \(k\)-factor sample up to \(X\). For each
\(a\in\mathcal P\) up to \(Y\) use the sample conditional on
\(a\nmid n\). Let \(d_a\) be the total variation distance of
\(Q_a+t_a\) in random prime order from \(U_k\). For each fixed
\(\epsilon>0\),
\[
 \#\{a\in\mathcal P:a\le Y,\ d_a>\epsilon\}=O_{\epsilon,C_0,D_*}(k).
 \tag{OR4}
\]
If we ask only about the graph with edges \(B_2(ap_i p_j)\),
and \(k\le L/20\), the bound improves to
\(O_{\epsilon,D_*}(k/\log k)\).
\end{theorem}

Thus any lists of marks with size divided by \(k\)
tending to infinity give (OR3) when sampled uniformly, with \(X\)
now the cutoff on the unmarked part. For just the graph one can
use \emph{any} list of size \(\gg k\) in the sharper range. For example
eligible primes up to \(k\log k\) suffice for the graph by the
fixed-field prime theorem. This does not select a fixed prime
that works for all \(X\).

\paragraph{Proof.} Write \(\tau(q)=(-1)^{t_q}\). For a set \(B\) of
at most \(h+1\) eligible primes up to \(Y\) put
\[
           u_B=\mathbb E_q\,\tau(q)\chi_B(q).
\]
Here \(q\) is harmonic on \((W,X]\), harmonic on \((W,Z]\)
with \(X'=X\), or log-weighted up to any \(R\ge W^2\).
Use the same measure for every \(B\). For the last measure give
the \(D_p\) arbitrary values at coincidences. The estimates for
\(\chi_{B\triangle B'}\) show that the Gram matrix of
\(\tau\chi_B\) has norm \(1+o(1)\) uniformly. Indeed there are
at most \(\exp(O_{D_*}(\lambda^2\log\lambda))\) entries per row
and the off-diagonal bound beats this number. By taking inner
products with the constant function,
\[
                         \sum_B |u_B|^2\le 1+o(1).             \tag{OR5}
\]
There is no assertion of cancellation for any one \(u_B\).

The product count and distinguished-prime model still hold
uniformly on excluding one \(a\le Y\). The exclusion has probability
bounded below by the lower product construction, omitting that
prime from the draws. In the core model the independent inclusion
probabilities are \(\rho/(p+\rho)\) with
\(\rho=(k-1)/\sum_{p\le X,\,p\in\mathcal P}1/p\),
conditioned on omitting \(a\), up to \(o(1)\) in total variation.
These are bounded by some \(\alpha<1\) depending only on \(C_0\).
For a core avoiding \(a\), form the energy
\[
                     H_a(C)=\sum_{J\subseteq C}|u_{J\cup\{a\}}|^2 .
\]
Use zero for cores larger than \(h\). For the independent core
laws \(\pi_a\) the key bound is
\[
 \sum_a \mathbb E_{\pi_a} H_a(C)
 \le\sum_{B\ne\varnothing}|B|\alpha^{|B|-1}|u_B|^2=O_{C_0}(1).
 \tag{OR6}
\]
The weight counts each possible distinguished member of \(B\).
The other members must all have been sampled.

Consider the full polynomial. Average over \emph{any} nonempty list of
\(M_0\) distinct such marks. The original outside polar replacement
still holds after exclusion, keeping the individual labels \(e_{aq}\)
by the finite-alphabet version of the row estimate. A column at \(q\)
now has the polar entries from the core and the one extra bit \(e_{aq}\).
Its characters involving this bit are precisely, up to fixed signs,
\(\tau(q)\chi_{J\cup\{a\}}(q)\). For the middle draws the chi-square
distance per column is at most
\[
         2H_a(C)+O\big(2^h(1+\lambda^2)^2/L^2\big)
\]
using \((W,Z]\) in (OR5) and paying for the omitted initial segment.
The product total variation cost is at most a constant times the
square root of the product of \(k\) and the one-column chi-square distance,
using the trivial bound one if the product exponent exceeds one.
We may compute this bounded cost in the independent core model.
By (OR6) and Cauchy--Schwarz its average is \(O(\sqrt{k/M_0})+o(1)\).

For the completion prime the upper cutoff \(R\) depends on the earlier draws.
Use the \emph{same unconditioned list of draws for every mark}
before imposing distinctness, the product bound and exclusion of
\(a\). Their normalising probabilities are uniformly bounded below.
For each realised list with \(R\ge W^2\) and fixed core \(C\)
the sets \(J\cup\{a\}\), for \(a\notin C,\ J\subseteq C\), are
all different. Thus (OR5) bounds the sum of the completion energies
over those marks by \(1+o(1)\), regardless of the value of \(R\).
The invariant polar characters already have negligible means.
The completion cost averaged over marks is \(O(M_0^{-1/2})+o(1)\).
This order of averaging avoids a supremum over cutoffs inside (OR5).
The two overlap arguments apply with alphabet size \(2^{m+1}\)
and with the linear marks on the core prescribed.
Consequently
\[
                  M_0^{-1}\sum_{a\ {\rm on\ list}} d_a
                         \ll \sqrt{k/M_0}+o(1).
\]
Taking the list of exceptions proves (OR4).

For the graph alone (OR2) switches the original edges by \(D_a(p_i)\)
and adds the same constant \(t_a\) everywhere. Use the
\hyperref[sec:hidden]{optimal hidden-row test}.
Its proof applies uniformly to these switches. The switch factors
are separate prime weights in the row estimate, even column
characters are unchanged up to sign, and deleting the prime
\(a\le Y\) conditions only the core model as above. Odd shifts
for \(J\subseteq C\) are now \(\pm u_{J\cup\{a\}}\) using
\((W,X]\), up to \(O((1+\lambda^2)/L)\). Here take the smaller
core cap \(h_0=\lceil(\log\lambda)/8\rceil\) of that test.
If \(kH_a(C)\le\lambda/2\), the entire deterministic shift score
is at most \(\lambda/4+o(1)\). The variance of each Gaussian
term is at most \(\lambda/2+o(1)\). A union bound over
\(2^{h_0}\) tests gives crossing probability \(o(1)\).
Thus an exceptional mark has
\(\mathbb E_{\pi_a}H_a(C)\gg\epsilon\lambda/k\), uniformly for
large \(X\). Equation (OR6) proves the graph bound.

\subsection{Changing basis without translating the origin}

We can also randomise the quadratic table within the original
cube, keeping the empty product fixed. The following short
argument supplies the orbit estimate and works with a pivot
when both first colours occur.

Start with the uniformly permuted sample. Split its coordinates into
\(\lfloor k/l\rfloor\) consecutive blocks as equal as possible and
apply independent uniform invertible binary changes of basis within
the blocks. For \(l\asymp\log k\) the sizes are \(l,l+1\) for large
\(k\). We observe the new polynomial and the partition.
The change-of-basis matrices are hidden. Every prime still occurs in the resulting basis, and
each direction uses at most \(l+1\) primes. Directions may overlap.

\begin{theorem}[Uniform quadratic table in sparse coordinates]\label{th:selmer-sparse-basis}
With \(l=\lceil(1+\eta)\log_2 k\rceil\) for any fixed \(\eta>0\),
the resulting polynomial is within \(o(1)\) of \(U_k\). The conclusion
also holds in a uniform basis of the whole space. In the typical
range \(k\le L/20\), it suffices to take any \(l\asymp\log k\)
such that
\[
                               2^l/(kl)\longrightarrow\infty .
 \tag{OR7}
\]
The same upper bounds hold if the individual \(t_p\)'s in (OR1)
are first replaced by arbitrary deterministic prime labels, leaving
the polar matrix unchanged. For this robust statement the scale
in (OR7) is sharp in order. With all singleton values set to zero,
if \(2^l/(kl)\to0\) for \(l\asymp\log k\), the distance tends to
one. This last assertion is a control using the actual polar matrix,
not a lower bound for the original singleton readings.
\end{theorem}

\subsubsection{How to erase prescribed linear coefficients}

First consider \(d\) coordinates with specified singleton values,
all internal polar entries independent and fair, and a fixed
\(m\times d\) matrix \(B\) of pairings with external coordinates.
We may change basis by a uniform element of
\(H_B=\{g\in{\rm GL}_d(\mathbb F_2):Bg=B\}\).
Let \(r=\operatorname{rank} B\). The chi-square distance of the
resulting polynomial from \(U_d\) is at most
\[
 \sum_{s=1}^d \ \sum_{\substack{|S|=|T|=s}}
       \Pr_{g\in H_B}(gP_Sg^t=P_T),                         \tag{OR8}
\]
where \(P_S\) is the diagonal indicator matrix of \(S\).
Indeed the original density against the uniform quadratic law is
\(\prod_i(1+(-1)^{Q(e_i)+t_i})\). Expand the product, average
the density over bases and take its squared norm. Uniform forms
are invariant under invertible changes. Evaluation at \(v\) as
a linear functional of their coefficients has vector the upper
triangle of \(vv^t\), including the diagonal since \(v_i^2=v_i\).
Thus character orthogonality leaves just the displayed coincidences
with their signs. Rank forces equal sizes. The empty term accounts
for the mean, and omitting the other signs gives (OR8).

For a prescribed ordered independent \(s\)-tuple of columns the
probability of those images under \(H_B\) is at most
\(c^{-1}2^{-(d-r)s}\), where
\(c=\prod_{j\ge1}(1-2^{-j})>0\). In fact a uniform linear map
satisfying \(Bg=B\) has independent column increments in \(\ker B\).
It induces the identity on the quotient and is invertible with
probability at least \(c\) by restriction to the kernel.
In (OR8) the image columns span exactly the coordinate space of
\(T\), by taking images of the rank \(s\) matrices. In that space
the ordered columns form an orthonormal basis. There are at most
\(2^{s(s+1)/2}\) such choices by successive orthogonality.
Hence the contribution of rank \(s\) is at most
\[
         c^{-1} d^{2s}2^{-(d-r)s+s(s+1)/2}.
\]
For \(r=O(\log d)\) the sum at \(s\ge2\) is
\(O(d^5 2^{-2(d-r)})\). Indeed the exponent including \(2s\log_2 d\)
is convex, so its maximum is at \(2\) for large \(d\).
At rank one we have the sharper bound
\[
 c^{-1} 2^{r-d}\#\{(i,j):B_i=B_j\},                         \tag{OR9}
\]
where \(B_i\) are the columns. This uses the necessary equality
\(ge_i=e_j\).

\subsubsection{Applying the estimate without conditioning on unknown spin}

Use the outside replacement for (OR1) \emph{retaining the entire list of
singleton values}, the core, its positions and all polar entries
touching it. Only the core prime identities are kept. Replacement
is valid with arbitrary prime labels by the row proof. In a block
leave the core coordinates still and use (OR8) on its \(d\) outside
coordinates, with \(B\) the polar entries from the entire core.
This preliminary operation is absorbed by the final independent
uniform changes in the blocks, even when its subgroup depends on
the retained data. It preserves all the chosen cross entries.
The matrices between different outside blocks are independent
uniform rectangular matrices and remain so after conditioning
on these preliminary changes. Thus we can multiply the internal
chi-square factors \(1+\chi^2\) over the blocks.

Here \(m=O(\log\log k)\) and \(d\ge l-m\).
For \(l=\lceil(1+\eta)\log_2 k\rceil\), (OR8) and the trivial
pair count \(d^2\) in (OR9) give total chi-square bounds summed
over blocks of \(k^{-\eta+o(1)}\). Thus every outside singleton
value can be replaced by an independent fair bit, jointly with
the polar entries. This refers to the law \emph{after} the preliminary
changes, before the final uniform ones.

For (OR7) use \(m\le h_0\) with high probability. The higher ranks
still contribute \(o(1)\) in total. The at most \(m\) blocks
meeting the core contribute at most \(O(m l^2 2^{2m-l})=o(1)\)
at rank one. On the other blocks we need only show that the
sum of (OR9) tends to zero \emph{in probability}. It is a function
of the cross entries and positions alone. For this check we
can forget the old singleton values. The cross-entry calculation
above then permits a uniform \(m\)-row array at cost \(o(1)\)
in total variation. In that model the expected pair count per
block is \(d+d(d-1)2^{-m}\). As \(2^m=O((\log k)^{0.087})\),
the expected sum is \(O(kl/2^l)=o(1)\). Markov's inequality
transfers the probability estimate. Using total variation bounded
by one on the exceptional event proves the replacement. No
estimate on cross entries conditional on all singleton bits
has been assumed.

After replacing the outside linear coefficients, the only
prescriptions are those on the core and its cross entries.
Integrate out the old singleton labels. The cross-entry and
hidden-injection arguments following (OR3) now give \(U_k\)
up to \(o(1)\), even with prescribed individual bits on the
core. Final independent basis changes preserve the comparison.
A further uniform change on the entire space proves the
unrestricted basis assertion.

\subsubsection{Necessity for the zero-singleton control}

Use the polar theorem to replace \(M\) by a uniform alternating
matrix. In each block of size \(d\), use the basis-invariant
sum \(\sum_{v\ne0}(-1)^{Q(v)}\) within that block. In the zero
control its mean is \(d\) and its variance at most \(2^d\).
Indeed supports of size at least two give different nonempty
sets of pairs and hence orthogonal characters. Under \(U_k\)
the mean is zero and the variance again at most \(2^d\).
The block sums are independent in each uniform matrix model.
Their total has means \(k\) and zero respectively and variance
\(O(k2^l/l)\). Testing at \(k/2\) proves the lower assertion.

\subsection{The exact size of a largest surviving subspace}

Let \(D\) be the largest dimension of a linear subspace of
squareclasses all of whose elements survive to 8-Selmer on the
given plane. This is a question about \emph{all} subproducts in
the subspace, without the disjoint-support requirement. Write
\(R=\dim\ker M\) and \(b=(k-R)/2\).

\begin{corollary}[Fluctuations of the maximum]\label{cor:selmer-cube-fluctuations}
The joint law of \((R,D)\) differs in total variation by \(o(1)\)
from the following experiment. On \(r\ge0\) of parity \(k\) use
\[
 \Pr(R=r)=
 \frac{\prod_{i\ge1}(1-2^{1-2i})}
      {2^{r(r-1)/2}\prod_{i=1}^{r}(1-2^{-i})}.
 \tag{OR10}
\]
Given \(r\), take
\[
 \boxed{\quad D=(k+r)/2-1+\operatorname{Bernoulli}(2^{-r-1}).\quad}
 \tag{OR11}
\]
In particular \(D-k/2\) is tight with explicit parity-dependent
limits. For even \(k\) the probability of falling strictly below
\(k/2\) tends to half the infinite product in (OR10), approximately
\(0.20971\). For odd \(k\) the probability of attaining only
\(\lfloor k/2\rfloor\) tends to three halves of that product,
approximately \(0.62913\). In the sample with size unspecified
use the law at the observed size.
\end{corollary}

\paragraph{Proof.} Both statistics are invariant under the basis change.
For \(U_k\), first choose the radical and then a nondegenerate
alternating form on the quotient. Counting ordered bases and
symplectic bases gives the exact mass in (OR10) with numerator
replaced by
\[
 \prod_{j=k-r+1}^k(1-2^{-j})\prod_{i=1}^{(k-r)/2}(1-2^{1-2i})
\]
for \(r\le k\), zero otherwise. Indeed the number of \(r\)-spaces
is \(\prod_{i=0}^{r-1}(2^k-2^i)/(2^r-2^i)\), and a symplectic
basis has \((2^{2b}-1)2^{2b-1}\) choices for the first pair before
passing to its orthogonal complement. Divide the number of ordinary
bases by this recursive symplectic count to count forms, then
divide the total by \(2^{\binom{k}{2}}\).
The summable bound \(c^{-1}2^{-r(r-1)/2}\) gives (OR10) in total
variation. This is the classical zero-diagonal matrix law of
\href{https://arxiv.org/pdf/1211.0504\#page=18}{Fulman and Goldstein, \S{}5, (24) and (27)}
at two, expressed in terms of the full nullity.

Conditional on the polar form the refinement is uniform. On
the radical its linear restriction vanishes with probability
\(2^{-r}\). If nonzero, a zero subspace has dimension at most
\(r-1+b\) by projecting onto the symplectic quotient. This is
attained by lifting a Lagrangian and taking the kernel of the
linear restriction to its preimage.

If the restriction is zero, pass to the quotient. In symplectic
coordinates the form is \(\sum_{i=1}^b (x_i y_i+u_i x_i+v_i y_i)\)
with independent fair \(u_i,v_i\). Its sign sum is
\(2^b(-1)^{\sum u_i v_i}\). A positive sign gives maximal zero
dimension \(b\), a negative one \(b-1\). Indeed a nonzero zero
vector splits off a hyperbolic plane by choosing a partner pairing
to one and adding the zero vector to that partner if necessary.
The sign sum shows there is such a vector until dimension two,
where the negative case has none. Splitting along the first vector
of any putative maximal zero space also gives the upper bound in
the negative case. The positive sign has probability
\((1+2^{-b})/2\), including \(b=0\). Hence for finite \(k\)
the Bernoulli parameter is \(2^{-r-1}(1+2^{-b})\).
The correction vanishes in the limit, proving (OR11).

\subsection{Removing the first-bit restriction}

Now take all admissible primes \(\mathcal U_0\) in the definition
above, omitting the first-pairing test. Put \(b_i=B_1(p_i)\).
The first bit is linear, so its zero space is
\(K=\{x:\sum b_i x_i=0\}\). By
\hyperref[sec:overlap]{overlap reciprocity},
\(B_2\) is quadratic on \(K\). We make no extension of \(B_2\)
to failed twists.

\begin{theorem}[All first colours]\label{th:selmer-pivot-law}
For the uniform \(k\)-factor sample on \(\mathcal U_0\) with the
same growth assumptions, with probability \(1-o(1)\) there is a
prime of first bit one. Take the smallest such prime \(p\) as
pivot. In random order on the other positions, use the basis
\[
                        w_i=e_i+b_i e_p\qquad (p_i\ne p),     \tag{OR12}
\]
where \(e_i,e_p\) here denote coordinate vectors. Then the polar
matrix on \(K\) approaches uniform alternating in dimension \(k-1\).
The change of basis in blocks of size about
\((1+\eta)\log_2 k\) gives the full uniform quadratic law there,
and each new direction uses at most \(l+2\) primes including the
pivot. The joint law (OR10)--(OR11) holds with \(k\) replaced by \(k-1\).
\end{theorem}

There is also a marked version. In a sample of \(k+1\) factors
choose a uniform mark \(a\), choose the pivot among the remaining
factors, and require \emph{both} inclusion of \(a\) and vanishing
of the first bit. In the coordinates
\(w_a+\sum_{p_i\ne a,p}x_iw_i\) the second bit differs from its
constant by a polynomial approaching \(U_{k-1}\), jointly with
the marked prime, pivot and constant as in (OR3). These statements
allow arbitrary conventions on the negligible missing-pivot event.
The typical number of factors now has leading term \(L/192\).

\paragraph{Proof.} We need a small pivot, fair polar readings with a
shared pivot, and independent outside entries. The fixed degree
of the comparison fields in the column proof is important here.

\par\smallskip\noindent\textit{1.}\enspace Choose a slightly larger core cutoff \(Y_1\) by setting
\[
          \log\log Y_1=\Lambda=4(1+L/k)\log\lambda .
\]
This is \(o(L)\) on the double logarithmic scale, and
\(\log Y_1\ge\lambda^4\) for large \(k\). The prime sets of
either first colour have half the density within \(\mathcal U_0\).
The distinguished-prime model works with harmonic mass
\(H=L/192+O(1)\). In the \(k-1\) draws the expected number
below \(Y_1\) is \(4(1+k/L+o(1))\log\lambda+O_{C_0}(1)\),
and asymptotically half this number have first bit one.
The binomial bounds for size and absence of that colour give
\(m=O_{C_0}(\log\lambda)\) and a pivot in the core with high
probability, even after conditioning since the denominator is
bounded below. This applies also at \(k+1\) and after excluding
the uniform mark, which lies outside the core with high probability.
The pivot selection then sees only the core.

\par\smallskip\noindent\textit{2.}\enspace In (OR12), quadratic evaluations on two different outside
coordinates use the three twists \(w_i,w_j,w_i+w_j\).
Only the last one sees both primes. For a requested entry split
by \(b_i,b_j\). The last twist is the product of those two primes
with at most the inactive pivot. Apply the
\hyperref[sec:growing]{uniform face bound (GR8)}
at height two with these two active indices and one block,
using the two separate colour indicators as weights.
On that colour stratum the last twist passes the first test.
Everything else in the row expansion omits at least one of the
two active primes, exactly as in the
\hyperref[sec:linear]{tail polar argument}.
For the marked linear term use \(w_a+w_j\) with active indices
\(a,j\) and allow a weight in \(a\). The pivot stays fixed in
both applications. The cut defining the core and its colours
involves only inactive identities and single-position tests.
The estimates sum as in the proof of (OR3), since the minimum
outside log size dominates \(D_*\lambda^2\). This replaces
the same entries as before. In the unmarked argument the
single-coordinate values \(B_2(w_i)\) may be retained, being
functions of one outside prime once the core is fixed.

\par\smallskip\noindent\textit{3.}\enspace For each nonpivot core prime \(u\) put \(d=u p^{b_u}\).
This is a nonempty first-zero direction with its own prime
\(u\). On the restriction of scalars from \(\mathbb Q(\sqrt d)\)
choose two fixed Selmer lifts of the plane basis by coordinate
sum. They exist by \hyperref[sec:cubes]{full survival at height two}
at \(1,d\). Write \(C_d(v)\) for their \emph{first} pairing on
twisting the restriction by \(v\). The lifts are available for
every admissible twist by local vanishing and splitting at the
original places. For \(v\in K\) the same comparison gives
\(C_d(v)=B_2(v)+B_2(dv)\), with products taken in squareclasses.
Consequently the polar entry against \(w_q=q p^{b_q}\) is
\[
 C_d(qp^{b_q})+C_d(1)
      = C_d(q)+C_d(1)+ b_q\big(C_d(p)+C_d(1)\big).            \tag{OR13}
\]
The right hand side uses first forms, defined even at first
colour one. It follows by first-form additivity. At a shared
ramified prime this is exactly the
\hyperref[sec:overlap]{local coboundary calculation for overlapping supports}.
In particular no coprimality of \(p,d\) is assumed.

The term \(C_d(q)\) uses bounded-degree fields ramified at most
at the original places and \(u,p\). Indeed the two binary lift
cocycles, torsion action, cup primitive and local quadratic
characters have bounded targets, with odd extraneous ramification
removed as in the first-form calculation. The extra term with
\(b_q\) uses only the fixed first-colour field. To reverse a
nonempty character of the column choose one of its private
primes \(u\). Inertia there swaps just the coordinates in the
restriction for \(d\), acting trivially on the other fields.
The double commutator with residual evaluations (P14)
fixes all cocycles and quadratic labels and translates the
primitive by the pulled-back wedge on this restriction only.
Indeed inertia minus identity acts as diagonal after coordinate
sum. On the two lifted inputs the coordinate sums are the
independent plane classes. Take two residual evaluations on the
plane with values \((v,0),(0,w)\), \(e(v,w)=1\), fixing the
quadratic fields, as in the proof for one marked prime. The
commutator reverses (OR13) and preserves the first colour.
Sharing \(p\) does not identify any private inertia with another.

The compositum for a column now has degree \(\lambda^{O_{C_0}(1)}\)
and log discriminant at most
\(\lambda^{O_{C_0}(1)}\exp(\Lambda)\). Use \(W_1\) with
\(\log\log W_1=\lambda^2(1+\Lambda)\) instead of \(W\).
Above this cutoff the same paired class estimate applies since
\(\log W_1\) dominates every fixed power of both bounds and
the exceptional contribution cancels as before. The discarded
harmonic mass fraction is
\(O_{C_0}(\lambda^2\log\lambda/k)\), which still gives
\(o(1)\) product chi-square error for \(k\) draws on
\(2^m=\lambda^{O_{C_0}(1)}\) letters. The leader, completion
and hidden-injection proofs are unchanged, with the pivot
removed from the coordinates but retained in (OR13). This
proves the two matrix and marked assertions. The sparse basis
proof only needs the core size, the outside replacement with
singleton values retained, and the cross-entry estimate after
forgetting those values. These were just proved, giving the
remaining conclusions.

\subsubsection{Counting exact primary groups in the whole cube}

\begin{corollary}[Imbalance across the whole cube]\label{cor:selmer-cube-imbalance}
In either original population let \(d=\dim K\), taking \(K\)
to be the full space in the first-zero population. Count the
elements of \(K\) giving rank zero and exact two-primary group
\((\mathbb Z/4)^2\), and call the count \(Z_4\). These are
precisely the ones with \(B_2=1\) by the lifting filtration.
The sign sum in the proof of (OR11) also gives the fluctuations
of this count. With \(r\) drawn from (OR10) for parity \(d\),
the limiting rule in joint total variation is
\[
 \frac{2^d-2Z_4}{2^{d/2}} =
 \begin{cases}
 0 &\text{with probability }1-2^{-r},\\
 +2^{r/2} &\text{with probability }2^{-r-1},\\
 -2^{r/2} &\text{with probability }2^{-r-1}.
 \end{cases}
\]
Here the probabilities are conditional on \(r\). A nonzero
restriction to the radical pairs off opposite signs. Otherwise
each quotient sign contributes \(2^r\) copies, and the two
signs have asymptotically equal probability. The positive case
is precisely the larger maximum in (OR11). The \(2^d\) twists
in this experiment belong to a single sampled cube. This
is not a count of individual prime twists. The \hyperref[sec:counting]{exact eight count}
retains this imbalance and adds a Gaussian fluctuation at the next step.
\end{corollary}

\subsection{Finite checks and scope}

Run \texttt{check\_selmer\_origin.py}
with Python 3.10 or later and assertions enabled. It searches all
subspaces for every binary quadratic form through dimension five,
including the zero-dimensional case. It compares with the finite
counts before passing to (OR10)--(OR11). In dimension two the split
and nonsplit nondegenerate counts are three and one, and the zero
polar matrix gives three nonzero linear forms and the zero function.
In dimension five there are 374 subspaces and 32,768 forms.

The same checker recovers all 2,048 tables on the translated
four-dimensional face, each with 16 preimages in five variables.
It compares direct averaging over bases with the signed identity
behind (OR8) for all 16 constraint row spaces and eight labels in
dimension three. The count test also checks the zero sign sums
and the sign of the imbalance against the maximum. All 80 choices
of nonzero first colour vector and compatible pivot in dimension
five give the stated kernel and marked faces. The polar identity
is checked on every monomial of degree one or two, using an ambient
polynomial extension. This checks the algebra in (OR13), leaving
the Selmer interpretation to the proof.
These are exact checks of finite algebra, with
no assertion of numerical prime equidistribution. None of the
arguments here evaluates a fixed odd row mean or establishes the
prime distribution of \(t_p\).

\subsection{Choosing a mark after observing a row}\label{sec:fixed-marks}

Theorem~\ref{th:selmer-exceptional-marks} bounds the number of
exceptional marks. Can we find one by searching for a long run
of positive signs? Keep the primes \(\mathcal P\) and the plane
at \(431\) of (OR1). For distinct primes in this set write
\[
 t_p=B_2(p),\qquad z_a(q)=(-1)^{B_2(aq)+t_a},\qquad
 m(p,q)=(-1)^{B_2(pq)+t_p+t_q}.
\]
Fix the probes \(q_i\) first and let the mark \(a\) vary.
Now each sign compares two twists of \(a\), so we can prescribe
the differences without knowing the individual bit \(B_2(a)\).

\begin{theorem}[Prescribing the initial row]\label{th:fixed-mark-force}
Given any distinct \(q_1,\ldots,q_s\in\mathcal P\) and signs
\(\epsilon_i\), the marks \(a\in\mathcal P\) outside that list
satisfying
\[
                        z_a(q_i)=\epsilon_i\quad(1\le i\le s)
\]
have relative density \(2^{-s}\) within \(\mathcal P\).
This also holds within each prescription of the \(s\) symbols
\((a/q_i)\). No rank-zero leading term or short-sum assumption
is needed.

There is an absolute \(c>0\) for this family with the following
uniform version. For \(a\in(R,2R]\), \(s\le c\log\log R\) and
the first \(s\) primes of \(\mathcal P\), the relative frequency
of \emph{each} word is
\[
           2^{-s}\left(1+O\left(e^{-(\log R)^{1/4}}\right)\right)
\]
among the eligible marks, also conditional on any one prescription
of those symbols. In particular there are arbitrarily long initial
segments of maximum possible signed bias. The mark is chosen
afresh for each segment.
\end{theorem}

\paragraph{Proof.} By symmetry of the twist parameter,
\[
           z_a(q_i)=(-1)^{B_2(q_i a)+B_2(a)}=(-1)^{D_{q_i}(a)}.
\]
Use the \hyperref[sec:prime-pairings]{comparison with 1}
at each \emph{fixed} \(q_i\). Its double commutator flips that
difference, fixes eligibility and all the quadratic labels, and is
trivial on every other comparison field by unramifiedness at
\(q_i\). The corresponding central translations preserve the sizes
of conjugacy classes. Chebotarev gives the first assertion. In
particular, making all the signs positive forces every \(B_2(aq_i)\)
to equal the \emph{unknown} \(B_2(a)\). The construction does not
choose this common value.

For uniformity take the compositum \(E\) of these bounded-degree
Galois fields, the fixed eligibility field and the label fields.
Its degree \(d\) and
\(H=\log(|\operatorname{disc}E|d^d)\) satisfy
\[
             d+H\le \exp(O(s+1)).
\]
Indeed the fixed prime theorem gives \(q_s\ll s\log(2s)\). Each
factor has log discriminant \(O(1+\log q_s)\) by the ramification
bound in the comparison. Multiply degrees and use submultiplicativity
of root discriminants. Choose \(c\) small enough that
\(d+H\le(\log R)^{1/4}\) eventually.

To change one specified bit, pair conjugacy classes by the
corresponding central translation
\(z\), retaining the quadratic labels. We detail why this gives an
error smaller than even the mass of one word. Use
\href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf\#page=6}{Thorner--Zaman, Theorems 1.4 and 3.1}
with the abelian subgroup \(\langle g,z\rangle\) for the classes of
\(g,zg\). The log conductor parameter is \(O(H)\) by
conductor--discriminant and the intermediate field degree is at
most \(d\). As in the
\hyperref[sec:growing]{paired class estimate},
a real zero at distance \(\gg 1/H\) costs
\(O(\exp(-c_1\log R/H))\) relatively to the trivial main term.
Any closer exceptional zero is simple and contributes equally to
the two classes. Indeed write \(z=[b,h']\). In the factorisation
for \(\langle b,z\rangle\) the unique vanishing character is
invariant under \(h'\) and therefore kills \(z\). Thus the zero is
already in the zeta function of \(E^{\langle z\rangle}\), so the
vanishing character in the factorisation for \(\langle g,z\rangle\)
kills \(z\) as well. This works with the same small constant in
the simple-zero region for both subgroups.

The two class counts agree to \emph{relative} error
\(O(\exp(-c_2(\log R)^{3/8}))\) even on the interval \((R,2R]\).
This follows from the multiplicative errors in Theorem 1.4 since
\(\sqrt{\log R/d}\ge(\log R)^{3/8}\). In the only delicate case
the common main term apart from the class proportion is
\(M(x)=\operatorname{Li}(x)-\operatorname{Li}(x^\beta)\),
\(\beta>1/2\). The error at the endpoints is harmless because
\[
 M(R)\le\frac{2R}{\log R}(1-R^{\beta-1}),\qquad
 M(2R)-M(R)=\int_R^{2R}\frac{1-t^{\beta-1}}{\log t}\,dt
 \ge\frac{R}{\log(2R)}(1-R^{\beta-1}).
\]
Thus we need no prime theorem giving the expected mass of each
moving prescription of quadratic symbols. That prescription
is nonempty by inertia at the \(q_i\) in the label compositum
over the eligibility field. Summing paired classes preserves the
relative estimate. The two counts for words differing in one
bit therefore have ratio \(1+O(\exp(-c_2(\log R)^{3/8}))\).
At most \(s\) flips connect any two words. Normalising these
counts proves the assertion. \(\square\)

For fixed \(p\) outside the probes the same conclusion applies
to the mixed scores \(z_a(q_i)m(p,q_i)\), by changing the target
word. In the growing statement one can take any \(p\) outside the
probes and the sampling interval. Thus even a perfect run on a finite sample
can result from the choice of mark. Persistent bias would require
keeping the same mark as the sample grows.

\division{III}{Extremal laws and fluctuations}
\section{The largest surviving Selmer subspaces}\label{sec:extremes}

We now compare three choices of directions. With a fixed partition the
tests are indexed by subsets of the blocks. Choosing disjoint supports
after seeing the pairings gives more candidates. Allowing overlaps
changes the counting problem again. In the first two cases we use
the populations, scales and estimates of Section~\ref{sec:growing}.
For arbitrary linear subspaces the integral description in
Section~\ref{sec:overlap} replaces the partition.
\subsection{The extremal laws in conductor order}

\begin{theorem}[Largest surviving cubes]\label{th:largest} Take \(k\to\infty\),
\(k\le CL\). The following equivalents hold in probability.
The first row uses \(\mathcal P\), and the rest work for either
population. Here \(j\ge2\) is fixed. Sizes are numbers of
directions, so a cube of dimension \(r\) has \(2^r\) twists.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.56\linewidth}c@{}}
\toprule
Allowed selection & Maximum, to first order\\
\midrule
Primes with every two-prime bit zero & \(2\log_2 k\)\\
Surviving through \(j\), choose from a prescribed partition of fixed size \(s\ge j\) & \((j!\log_2 k)^{1/(j-1)}\)\\
Surviving through \(j\), choose arbitrary disjoint blocks of size at most fixed \(s\ge j\) & \((s\,j!\log_2 k)^{1/(j-1)}\)\\
Surviving through \(j\), arbitrary disjoint nonempty blocks & \(\big((j-1)!\, k\log_2 k\big)^{1/j}\)\\
\bottomrule
\end{tabular}
\end{center}

In the last row the leading constant is attained using equal block
sizes, allowing unused primes. Disjoint supports are essential to
the question answered by that row. We discuss unrestricted linear
subspaces separately below.
\end{theorem}

\subsubsection{Independent sets and a prescribed partition}

In a uniform labelled graph on \(n_0\) vertices the chance a specified
\(r\)-set is independent is \(2^{-\binom r2}\).
Two such events intersecting in \(a\) vertices have probability
ratio \(2^{\binom a2}\) relative to independence. For
\(r>(2+\epsilon)\log_2 n_0\) the first moment tends to zero.
For \(r=\lfloor(2-\epsilon)\log_2 n_0\rfloor\) the excess
second moment divided by the squared first moment is at most
\[
           \sum_{a=1}^r (r^2/n_0)^a 2^{a(r-1)/2}=o(1).
\]
Use the union bound on \(a\) prescribed common vertices. This is
the elementary first-order clique argument applied to the
complement. The tail theorem transfers it, since \(h=o(\log k)\)
deleted vertices affect the answer by at most \(h\).

For cubes put
\[
 g(r)=\sum_{t=t_0}^j\sum_{d=1}^t\binom rd
      =r^j/j!+O_j(r^{j-1}).
\]
A specified surviving \(r\)-set of blocks costs \(g(r)\) bits.
For two \(r\)-sets with \(a\) common blocks the cost is exactly
\(2g(r)-g(a)\) in the model. The same second moment argument
works with \(g(a)\le a g(r)/r\), since \(g(a)/a\) is increasing.
Use \(r\) a fixed factor below or above the indicated threshold.

To transfer moments at this scale delete only blocks meeting
the first \(O_{C,j}(\log\log(k+3))\) positions. Require later
primes to have log at least \(U=(1+\log k)^{10}\), a
probability \(1-o(1)\) event by (GR4). In its conditional population
the absolute errors from (GR8) for one or two cubes are
\(O_j(k^{O_j(1)}e^{-c_j\sqrt U})\), negligible even relative to
\(2^{-2g(r)}\). Indeed process the union of the two collections of
tested subsets in decreasing size, counting a shared test once.
The deleted count is \(o(r)\) for every fixed \(j\). This proves
the second row, without assuming that (GR7) holds on this longer tail.

\subsubsection{Allowing the blocks to move}

For blocks of size at most \(s\) there are at most
\((O_s(k^s))^r\) choices. For the upper bound keep just the top
test on each \(j\)-subset, together with the lower-history
requirements. These tests cost at least \(\binom rj\) bits up to
the additive errors of (GR8), using one active prime per block.
In detail, in the survival event replace each top zero indicator
by half its availability plus half the sign. Availability on
this subset follows from lower-degree requirements on proper
subsets. No requirement involving the other \(j\)-sets contains
all the active primes. After the replacements bound the remaining
probability by one. This works even for singleton blocks, for
which an isolated higher bit need not have a known law.
The preceding short deletion and first moment prove the upper
bound in the third row.

For the lower bound choose \(r\) disjoint labelled blocks of
size \(s\) uniformly from the remaining \(n_0\sim k\) positions.
For a second choice let \(a\) be the number of its blocks lying
entirely in the union of the first choice. Retain all first
requirements. In the second choice process every face involving
a block with a private prime, in decreasing size. Use this prime
as one active coordinate, and meet every other block of the
face. Each factor from the first choice omits that prime, so
(GR8) applies. All proper-face requirements needed to drop the
availability remain. Drop the \(g(a)\) remaining tests on the
second side at the end of this stage, and process the first
choice. The joint probability is at most
\(2^{-2g(r)+g(a)}\) plus the same negligible error.
The probability of at least \(a\) wholly contained blocks is
at most \(\binom ra(sr/n_0)^{sa}\). Thus the second moment
ratio exceeds one by at most
\[
       o(1)+\sum_{a=1}^r
       \big[r(sr/n_0)^s\,2^{g(r)/r}\big]^a .
\]
This tends to zero a fixed factor below the third threshold.

\subsubsection{Arbitrary disjoint directions}

Now take \(U=k^{2j+4}\) and drop \(O_{C,j}(\log k)\) positions
as in (GR7). Write \(n_0\sim k\) for the remaining size, and use
the conditional population satisfying the size cutoff. All errors
from polynomially many applications of (GR8) are negligible even
after multiplication by \(\exp(O_j(k\log k))\). In (GR8) the active
positions may be chosen at will. Inactive primes stay in the
common multiplier, so the use of (GR8) here is uniform even when
block size tends to infinity.

There are at most \((r+1)^{n_0}\) systems of \(r\) labelled
blocks. The upper argument with \(\binom rj\) bits gives the
threshold
\[
         r_*=\big((j-1)!\, n_0\log_2 n_0\big)^{1/j}
\]
since \(\log r_*\sim(\log n_0)/j\). Test just
\(r=\lceil(1+\epsilon)r_*\rceil\), as a larger cube contains
one of that size. Restoring the dropped primes adds at most
their number to the maximum, by disjointness.

For the lower bound take \(r=\lfloor(1-\epsilon)r_*\rfloor\)
and a fixed \(\eta>0\) with \((1-\epsilon)^j<1-\eta\).
Use \(r\) equal blocks of size \(s=\lfloor(1-\eta)n_0/r\rfloor\).
Two independently chosen labelled systems give a bipartite
multigraph, one vertex per block on either side. Each shared
prime gives an edge. A vertex with an unused prime on the other
side has degree below \(s\). Call a component closed if all its
degrees are \(s\). A closed component has equally many vertices
on both sides and equal prime unions. Write \(a\) for the total
number of vertices on \emph{one} side of the closed components
and \(c\) for their number.

The required probability estimate, relative to \(2^{-2g(r)}\),
is at most \(1+o(1)\) if \(a=0\). Otherwise it is at most
\[
            2^{\binom{c+j-1}{j}+O_j(a^{j-1})}+o(1).           \tag{GR9}
\]
Bounding the loss by \(g(a)\) alone would be too expensive
when one large component is closed.

\begin{itemize}
\item Remove a vertex of degree below \(s\) by processing all its
  remaining faces in decreasing size on that side. A private
  prime relative to the remaining opposite side exists. Include
  it among the active primes exactly as above. Once those tests
  are removed, delete the vertex and its edges. This removes
  every nonclosed component, since a neighbour of a deleted
  vertex loses an edge. All these tests pay their full cost.
\item For the remaining tests of size \(j\), form a new bipartite
  graph on the two lists of \(j\)-subsets. Join two subsets
  if they can be matched by shared primes. In each component
  drop the test at one root for an upper bound. Traverse a
  spanning tree outwards. For the current test choose the \(j\)
  matching primes to its already removed parent. No remaining
  test on the opposite side sees them all, since their endpoints
  are exactly that parent. No other test on the same side sees
  them all either. Apply (GR8) to obtain the factor \(1/2\).
  The lower tests are still present for availability. Finally
  drop all remaining smaller tests at cost \(O_j(a^{j-1})\)
  bits on the two sides together.
\item Each closed component has a perfect matching by regularity
  and Hall's condition. Identify the two sides by these
  matchings. On \(j\)-subsets one may move a single occupied
  position across a contracted edge to an empty position, keeping
  every other match fixed. Both orientations are available by
  traversing the subset graph in either direction. On a connected
  graph these moves connect any configurations with equal counts.
  Indeed edge transpositions generate all permutations, and
  transpositions of two equal occupancy bits can be skipped.
  Thus the subset graph has at most \(\binom{c+j-1}j\) components,
  by distributing \(j\) tokens over \(c\) components. This proves
  (GR9), including the vacuous case \(a<j\).

\end{itemize}
We finish the second moment estimate explicitly. For closed
component sizes \(a_1+\cdots+a_c=a\), specifying the two sets of
labels in each part costs at most \(r^{O(a)}\) choices including
compositions. Conditional on the first system the probability of
the required union equalities is
\[
                 \frac{(n_0-sa)!\prod_i(sa_i)!}{n_0!}.
\]
By the log factorial estimate, the negative binary logarithm is
at least
\[
 s\big[a\log_2(1/(1-\eta))+(c-1)\log_2 r\big]
                       -O((c+1)\log n_0).
\]
Indeed discard the nonnegative complementary entropy term and
use \(\sum_i a_i\log_2(r/a_i)\ge(c-1)\log_2 r\), minimised
at \(a-c+1,1,\ldots,1\) for fixed \(a,c\). Now
\(r^{j-2}=o(s)\), so the lower-degree cost in (GR9) and the label
costs are \(o(sa)\) uniformly. Also for some fixed \(\gamma>0\)
\[
 \binom{c+j-1}j
 \le (c-1)r^{j-1}/j!+O_j(a^{j-1})
 \le (1-\gamma)(c-1)s\log_2 r+O_j(a^{j-1}).
\]
The last inequality is the choice of \(\eta\). The total
contribution with \(a>0\) is therefore bounded by a sum of
\(2^{-\Omega_\eta(sa)}\) over \(1\le c\le a\le r\), hence
is \(o(1)\). A single configuration passes with probability
\((1+o(1))2^{-g(r)}\). Applying the second moment to the fraction
passing proves the last row.

\subsection{Typical conductors and the meaning of a cube}

In the unrestricted squarefree population supported on the chosen
prime set, \(k/L\to\delta\) in probability. Sum (GR2) in the
central range to get a lower bound of order
\(X e^M/\log X\). The log-weight upper bound outside
\(|k-M|\le\epsilon M\) is smaller by the Poisson tail estimate
with mean \(M+O(1)\), and products \(\le\sqrt X\) count just
once. Thus all the extremal equivalents apply with \(k\) replaced
by \(\delta L\). The graph on \(\mathcal P\) fails full labelled
total variation convergence even when compared to the uniform
graph with the same random size. Use the same forced prefix on
the central range. For \(\mathcal U_0\) one may instead retain only
the \(\mathcal P\) vertices for the graph. Their number is
\((1/384+o_{\Pr}(1))L\), by the same upper bound with the two
prime colours summed separately, giving two Poisson tails.
Condition on the product \(d\) of the other colour. The retained
product has cutoff \(X/d\) and its usual conditional law at its
size. With high probability \(\log\log(X/d)\sim L\). Indeed
retained products \(\le Y=\exp((\log X)^{1-\epsilon})\)
contribute at most
\(O(X(\log X)^{1/384-1}(\log Y)^{1/384})\) by counting the
other colour and summing the retained reciprocal Euler product.
This is negligible. Hence the same graph conclusions apply.

The \hyperref[th:pairlaw]{quadratic law}
gives two further distinctions in the \(\mathcal P\) population.

\begin{itemize}
\item On an independent set every \emph{even} subproduct survives the
  second test. For every subproduct to survive, the individual
  \(t_i\)'s there must also vanish. On the tail, if the number
  \(m\) of zero labels tends to infinity in probability, the
  largest such prime-coordinate set has size
  \((2+o_{\Pr}(1))\log_2 m\), by the joint tail theorem. This
  does not predict \(m\).
\item If arbitrary independent square classes are allowed to share
  primes, the largest linear subspace surviving the second
  test has dimension \(k/2+O_{\Pr}(1+\log\log(k+3))\).
  In fact the polar matrix of the quadratic law has off-diagonal
  entries \(e_{ij}+t_i+t_j\). Its tail is asymptotically uniform
  alternating even given the labels, in averaged total variation.
  A uniform alternating matrix in size \(n\) kills each nonzero
  vector with probability \(2^{1-n}\), so its expected kernel
  size is below three. The full nullity is at most the tail
  nullity plus \(h\). For polar rank \(2a\) the maximum isotropic
  dimension is \(k-a\) by symplectic reduction. The quadratic
  function restricts to a linear function there, so one further
  equation suffices. This argument concerns height two only.

\end{itemize}
These are asymptotic statements in maximum conductor, with no
individual-prime equidistribution assumption. They do not determine
higher lifting on arbitrary overlapping square classes or the
untrimmed conditional law on exponentially rare full histories.

\subsection{Context and checks}

\href{https://arxiv.org/pdf/1702.02325\#page=59}{Smith, Theorem 6.4}
controls residue symbols on prime boxes subject to size and
separation hypotheses, with a permutation average. Here we retain
increasing labels, and treat the moving second pairing and the
residue symbols together. The classical comparison for the first
extremal row is the clique problem in the complement, discussed
by \href{https://combinatorica.hu/~p\_erdos/1976-05.pdf\#page=1}{Bollobás and Erdős}.
Only the elementary leading estimate is used and proved above.

Run the finite checker \texttt{check\_\allowbreak{}growing\_\allowbreak{}pairings.py}
with Python 3. It enumerates all 32,768 graphs on six vertices,
checking the triangle fibres and the independence histogram. It
also fixes one partition up to relabelling and runs all 945, 2,800
and 15,400 second partitions for \((r,s,n_0)=(4,2,9),(3,3,10),
(4,3,12)\). It counts components using actual matchings and tests
the loss bound by binary ranks for independent homogeneous forms
at heights two, or two and three. These are finite checks of the
combinatorics. They neither compute new arithmetic pairings nor
certify the analytic estimates.

\subsection{Allowing arbitrary intersections}\label{sec:linear}
We now use the full space of prime squareclasses and the filtration
from Section~\ref{sec:overlap}. Every point on a successful subspace
must pass all the tests through the specified height.

\subsection{A deterministic extension bound}

\begin{proposition}[Every choice of primes]\label{prop:cube-extension}
Fix \(j\ge2\). Any \(d\)-space in \(K\) passing through \(j\) extends by one dimension if
\[
  \dim K-d>\sum_{i=0}^{j-1}(2^{j-i}-1)\binom di .
                                                               \tag{LS2}
\]
For fixed height this gives
\(M_j\ge ((j-1)!\,k)^{1/(j-1)}-O_j(1)\) when \(j\ge3\),
and \(M_2\ge k/2-O(1)\).
\end{proposition}

\paragraph{Proof.}
Let \(v_1,\ldots,v_d\) be a basis and vary \(x\) in a complement.
For \(I\subseteq[d]\) let \(\Delta_I\) denote the product of its
differences. The new coset passes exactly when every
\(\Delta_I a(x)\) vanishes modulo \(2^{j+1}\), by integer Boolean
inversion. This holds at zero. Subtract the value there. For
\(i=|I|\ge j\) the resulting difference already has \(j+1\)
factors of two. For \(i<j\) the condition is
\[
  \sum_{g:\,g(v_l)=1\ (l\in I)} c_g\,g(x)=0\pmod {2^{j-i}},
\]
with binary values lifted to integers. Choose nonnegative
representatives for the coefficients. For this sum \(s\) and
\(m=j-i\), the zero indicator is
\([Z^{2^m-1}](1+Z)^{2^m-1+s}\bmod2\), by binary factorisation
of the power. Its Boolean degree is at most \(2^m-1\), since each
factor \((1+Z)^{c_g g(x)}\) equals
\(1+g(x)((1+Z)^{c_g}-1)\) over the binary field. Under (LS2) the
product of the indicators has degree below the dimension of the
complement. Its sum there is even by summing monomials. Zero
contributes one, so another solution exists. The leading term of
the cost for \(j\ge3\) is \(d^{j-1}/(j-1)!\). \(\square\)

This parallels the extension argument for ordinary polynomials in
\href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol040-approx-random2015/LIPIcs.APPROX-RANDOM.2015.680/LIPIcs.APPROX-RANDOM.2015.680.pdf\#page=2}{Cohen--Tal, Theorems 1 and 19}.
Here extension must handle the carries in (OC1). Applying an ordinary
constant-subspace bound successively on smaller spaces would lose
the desired power of \(k\).

\subsection{The arithmetic law}

\begin{theorem}[Largest linear Selmer cubes]\label{th:maximal-linear-cubes}
Fix \(j\ge3\) and \(C>0\). Sample \(p_1<\cdots<p_k\) uniformly
with product at most \(X\) from either \(\mathcal P\) or
\(\mathcal U_0\), with \(k\to\infty\), \(k\le C\log\log X\).
With probability tending to one,
\[
 (j!k)^{1/(j-1)}-O_{C,j}(1)
 \ \le M_j\le\
 (j!k)^{1/(j-1)}+O_{C,j}(\log k).                              \tag{LS3}
\]
At height two \(M_2=k/2+O_{\Pr,C}(\log k)\) in either population.
For a uniform squarefree product up to \(X\) on the same prime set,
the leading equivalents hold with \(k\) replaced by
\(\delta\log\log X\), respectively \(\delta=1/384,1/192\).
The ordering is by the ambient product, equivalently by the
conductor of the twist by that product.
\end{theorem}

In particular the 16-Selmer maximum has leading constant \(\sqrt6\).
The disjoint-support maximum at the same height is only
\((2k\log_2 k)^{1/3}(1+o_{\Pr}(1))\) by the
\hyperref[sec:extremes]{disjoint extremal law}.

\subsubsection{The arithmetic input}

Take \(t_0=2\) on \(\mathcal P\) and \(1\) on \(\mathcal U_0\).
Drop the first \(h=\lceil H_{C,j}\log(k+1)\rceil\) positions and
put \(n=k-h\). Condition on \(\log p_{h+1}\ge k^{2j+4}\). By
\hyperref[sec:growing]{(GR4) in the product count}
this has probability \(1-o(1)\) for \(H_{C,j}\) large. Write
\(\mathbb E\) for expectation in this conditional population. In
the tail space \(\mathbb F_2^n\) write
\(f_t(x)={\bf1}_{F_t(x)=S}(-1)^{B_t(x)}\), zero where undefined.
The only cancellation input is
\[
 \left|\mathbb E f_t(x)\prod_{i\in J}w_i\right|
 \le \epsilon_k=\exp(-c_{C,j} k^{j+2}),                        \tag{LS4}
\]
for \(t_0\le t\le j\), \(J\) any \(t\) distinct positions in the
support of \(x\), and \(|w_i|\le1\) independent of the \emph{value}
of prime \(i\) when the other primes are fixed. Indeed take the
entire support as one block in
\hyperref[sec:growing]{the uniform face estimate (GR8)}
and those positions as the active primes. The size cut is an
individual interval. Absorb polynomial factors and the conditioning
denominator into the exponential. Any number of factors each
missing some active position can be grouped into these \(t\)
weights. This applies to tests at other twists whose supports
overlap almost completely with that of \(x\).

\subsubsection{Upper bound with no genericity restriction}

For any \(d\)-space choose a basis with private pivot positions
by row reduction. For each \(j\)-subset of rows take their sum
\(x\). Its \(j\) pivots are not all used by any other such sum.
Passing everywhere implies every one of these tests is defined
and zero. Bound its indicator by \((1+f_j(x))/2\), including at
undefined inputs. On expanding the product, every nonconstant
term costs (LS4) by choosing one of its tests. The probability is
at most \(2^{-\binom dj}+\epsilon_k\). There are at most \(2^{dn}\)
spaces. For \(d=\lceil(j!n)^{1/(j-1)}\rceil+j+1\),
\(\binom dj/d\ge(d-j+1)^{j-1}/j!\), proving the tail upper
bound. Intersecting with the tail costs at most \(h\) dimensions.

\subsubsection{How to isolate one evaluation}

Write \(\mathcal B_t(W)\) for the space of degree at most \(t\)
Boolean functions on \(W\) vanishing at zero. Its dimension in
\(d\) variables is \(m_t(d)=\sum_{i=1}^t\binom di\).
For a list of one or two linear tail spaces \(W_i\) take the \emph{direct sum}
of these function spaces, even if the domains intersect.
For \(J\) of size \(t\) write \(P_J(x)=\prod_{a\in J}x_a\)
in ambient prime coordinates. Suppose each set of at most \(j\)
coordinates restricts independently to each \(W_i\). Let \(r_t\)
be the rank of the vectors
\[
              (P_J|_{W_i})_i,\qquad |J|=t .
\]

\begin{lemma}[Distribution on restrictions]\label{lem:cube-restrictions}
Fix \(t_0\le t\le j\). Let \(E_{t-1}\) denote full passage of every listed space through
\(t-1\). On this event the tuple of \(B_t\)'s belongs to the direct
sum above. For any linear functional \(\lambda\) on that sum which
does not kill all the indicated vectors,
\[
 \left|\mathbb E\,{\bf1}_{E_{t-1}}(-1)^{\lambda((B_t|_{W_i})_i)}
       \right|\le\epsilon_k.                                  \tag{LS5}
\]
Consequently \(\Pr(E_t)\le 2^{-r_t}\Pr(E_{t-1})+\epsilon_k\).
When the vectors span the whole sum, the bound is an equality
up to additive error at most \(\epsilon_k\), also for any specified
tuple of polynomials in place of zero.
\end{lemma}

\paragraph{Proof.}
Choose \(J\) on whose vector \(\lambda\) takes value one. On each
space make the \(t\) selected coordinates the first \(t\) variables.
A degree at most \(t\) polynomial supported on their all-ones
fibre is a constant multiple of their product. Indeed it is the
product times a function of the remaining variables, and degrees
add. In degree less than \(t\) it must be zero.

It follows first that \(E_{t-1}\) can be tested using only points
outside those fibres. Induct on earlier heights. The lower tests
there give full earlier survival everywhere by this same vanishing
argument, so reciprocity applies before each new test. For the
height \(t\) character, on each summand subtract one evaluation on
the fibre if its functional takes value one on \(P_J\). What remains
annihilates the kernel of restriction to the outside points, hence
is a linear combination of evaluations there. Exactly \emph{one} fibre
evaluation was used, because there are at most two summands and
the sum of the bits is one. All other evaluations and all earlier
conditions omit a selected prime. Extend individual outside signs by
one where undefined and include the outside survival indicators.
For the one inside evaluation use \(f_t\). Now (LS4) gives (LS5).
Fourier inversion leaves at most a fraction \(2^{-r_t}\) of
characters without this saving. Only the trivial character remains
when the rank is full. \(\square\)

The single-space version gives a conditional coefficient law on
sufficiently spread out overlapping directions. The two-space
version controls dependencies without a joint random-polynomial
assumption on the whole prime cube.

\subsubsection{Counting the tests lost by a pair}

Call a \(d\)-space good if the independence condition above holds
and every nonzero vector has Hamming weight greater than
\(2d(j-1)\). For \(d\asymp n^{1/(j-1)}\), \(j\ge3\), almost
every \(d\)-space is good. Take a \(d\) by \(n\) matrix with
independent fair entries. Failure of coordinate independence
costs \(O_j(n^j2^{-d})\) by summing small column relations. A
nonempty row sum of weight at most \(2d(j-1)\) costs in total
at most \(2^{d-n} n^{O_j(d)}\), including failure of row rank.
Conditioning on goodness gives a uniform good space.

On a single good space the \(P_J\) span \(\mathcal B_t\). Indeed
even after deleting fewer than \(t\) coordinates the remaining
coordinate forms span the dual, since there is no nonzero vector
supported on the deletions. Write any monomial of positive degree
at most \(t\) as a product of \(t\) linear forms, repeating a
factor by idempotence. Expand one factor at a time in coordinates,
excluding all already used in that term. This gives the claim.
It only requires minimum weight at least \(t\).

For two good spaces \(W,W'\), put \(U=W+W'\) and let \(Z\)
be the span in \(U\) of words of weight less than \(j\). Put
\[
 b=\dim Z,\qquad a=2d-\dim U+b .
\]
Then \(a\) is the intersection dimension of the images of the
two spaces in \(U/Z\). Indeed \(Z\) lives on at most
\(b(j-1)\le2d(j-1)\) positions by choosing a basis of short words.
Thus both spaces inject, and \(0\le a\le d\). Furthermore
\[
                    r_t\ \ge\ 2m_t(d)-m_t(a).                 \tag{LS6}
\]
To see this, every linear form on \(U/Z\) pulled back to \(U\)
is in the span of coordinates outside *any* deletion of fewer
than \(t\) positions. The annihilator of those coordinates is
contained in \(Z\). Repeat the factor expansion, now for polynomials
on \(U/Z\). The restrictions of such polynomials give all pairs
agreeing on the intersection. Extend a basis of the intersection
separately on the two sides and use the union as a basis of the
sum. Add the two coordinate polynomials and subtract their common
part. This proves (LS6).

For independent uniform good spaces and \(1\le l\le d\),
\[
 \Pr(a\ge l)\ \le\ 2\big(2^{2d-n}\textstyle\sum_{i<j}
                                \binom ni\big)^l .             \tag{LS7}
\]
Stack the two independent random matrices before conditioning.
The span of row combinations whose images have weight less than
\(j\) has dimension \(a\) in the coefficient space of dimension
\(2d\). It includes the full kernel. Choose \(l\) independent
combinations in at most \(2^{2dl}\) ways. Their images are
independent uniform words. The conditioning probability exceeds
one half for large \(n\). This estimate handles pairs with zero
intersection but almost coincident directions.

\subsubsection{Closing the lower bound}

Write \(g(d)=\sum_{t=t_0}^j m_t(d)\).
For a single good space (LS5) gives passage probability
\(2^{-g(d)}+O_j(\epsilon_k)\), uniformly. At any height \(t\)
conditioned on previous passage on this space its coefficient
vector is therefore uniform up to total variation
\(O_j(2^{g(d)}\epsilon_k)\). These statements are for the
size-conditioned sample. We do not divide the discarded
\(o(1)\) probability by a rare survival probability.

For a pair, (LS5) and (LS6) give the upper bound
\(2^{-2g(d)+g(a)}+O_j(\epsilon_k)\). Average the passing indicator
over all good spaces to get \(Y\). Using (LS7),
\[
 \frac{\mathbb E Y^2}{(\mathbb E Y)^2}
 \le 1+o(1)+O_j(1)
     \sum_{l=1}^d 2^{-l(n-2d-O_j(\log n))+g(l)} .              \tag{LS8}
\]
All additive errors are negligible even after multiplication
by \(2^{2g(d)}\). Now \(g(l)/l\) is nondecreasing, since
\(\binom li/l=\binom{l-1}{i-1}/i\). Take
\(d=\lfloor(j!n)^{1/(j-1)}\rfloor-D_j\). As
\[
 g(d)/d=d^{j-1}/j!+O_j(d^{j-2}),
\]
a sufficiently large fixed \(D_j\) leaves
\(n-2d-O_j(\log n)-g(d)/d\ge d^{j-2}\) for large \(n\).
The sum tends to zero. Hence \(\Pr(Y>0)\to1\).
Since \(n=k-O_{C,j}(\log k)\), replacing \(n\) by \(k\) in
the centre changes it by \(o(1)\). Removing the size conditioning
costs \(o(1)\) on this existence event. This proves (LS3).

\subsubsection{Heights one and two}

The first maximum is exactly \(\dim K\). For height two we give
the argument also when first colours are unrestricted. On the
tail fix a first-colour pattern \(b\). If it is nonzero choose
one pivot \(p\) with \(b_p=1\). A basis of its kernel is
\(w_i=e_i+b_i e_p\) for \(i\ne p\). For the zero pattern simply
take all \(e_i\). Polarise the quadratic \(B_2\) there. Each
off-diagonal entry is
\[
             B_2(w_i+w_l)+B_2(w_i)+B_2(w_l).
\]
In any nontrivial Fourier test of the entries choose one requested
pair \(i,l\). Only its first term sees both primes, and on the
colour event it is available. The pattern indicator factors over
single positions. Apply (LS4) with these two active indices, using
the same extension convention as in (LS5). Summing over at most
\(2^{O(k^2)}\) patterns, characters and outputs, the joint law is
within \(o(1)\) in total variation of the actual first colours
followed by a uniform alternating matrix in the corresponding
dimension. No claim about the linear part is used.

In dimension \(m\) a uniform alternating matrix kills a fixed
nonzero vector with probability \(2^{1-m}\) by basis change.
Thus its expected kernel size is below three. At polar rank
\(2s\) the maximum isotropic dimension is \(m-s\), by splitting
off symplectic pairs. There the quadratic is linear and costs
at most one dimension. This gives \(n/2+O_{\Pr}(1)\) on the tail.
Restore at most \(h\) dimensions. For \(\mathcal P\) the
\hyperref[sec:extremes]{earlier quadratic estimate}
has the smaller error \(O_{\Pr}(1+\log\log(k+3))\). The \hyperref[sec:origin]{pivot calculation} gives exact limiting fluctuations in both populations.

Finally the \hyperref[sec:extremes]{typical product count}
gives \(k/\log\log X\to\delta\) in probability. The estimates
above are uniform in the central range, giving the asserted
squarefree equivalents. \(\square\)

\subsection{Scope and finite checks}

The proof counts arbitrary linear subspaces of the ambient prime
space. It does not assert uniform coefficients on every prescribed
sparse space. Even a single coordinate at height two would require
the individual prime law. The calculation of \(\sqrt6\) uses the
leading cost \(d^3/6\) against \(d k\) choices in binary logarithms.
The pair estimate is what makes that balance attainable. The height
is fixed throughout.

Run the finite checker (\texttt{check\_overlapping\_cubes.py})
with Python 3. It tests the weighted differences and coset indicators,
the cost of deleting one fibre from an evaluation matrix, and the
rank loss for two spaces including short relations. With Python 3.12.3
and seed 431 the run checked 16,384 coset decisions at heights two
through five, 65 fibre ranks and 1,073 pair ranks including 641
cases with a nonzero short-word span. These are checks of
the algebra only. The arithmetic estimate and the limit arguments
use the written proofs.

\section{The 16-Selmer threshold and its Poisson law}\label{sec:sixteen}

There is a rounding effect in the \hyperref[sec:linear]{largest surviving subspace}.
Write \(n\) for the dimension after the first pairing. The transition
occurs at
\[
             \theta(n)=\frac{\sqrt{24n+49}-9}{2}.
\]
Away from equality the largest dimension is its floor with probability
tending to one. At equality the number of spaces attaining that dimension
has a Poisson limit. In particular a nontrivial probability of dropping
one dimension persists along an infinite sequence of ambient dimensions.

\subsection{The arithmetic statement}

Use \(A=[1,-1,1,-9,-8]^{(-17447)}\). An admissible prime is one
modulo eight, a nonzero square at \(431,73,79,239,743\), with
\(X^3-X-8\) irreducible modulo the prime. Take a uniform squarefree
product of \(k\) such primes up to \(X\), either imposing first
pairing zero at every prime (population \(\mathcal P\)) or allowing
both colours (\(\mathcal U_0\)). Let \(k\to\infty\) with
\(k\le C\log\log X\) for any fixed \(C>0\). In the prime squareclass
space let \(K=\ker B_1\) for the first lifting bit. Use
\[
 n=k\quad(\mathcal P),\qquad n=k-1\quad(\mathcal U_0).
\]
In the latter case \(\dim K=n\) except with probability \(o(1)\).

Call \(W\le K\) successful if for \emph{every} \(x\in W\) the image of
\(8\operatorname{Sel}_{16}(A_x)\) is the common residual plane,
where \(A_x\) is the twist by the corresponding subproduct.
Supports can overlap. Let \(N_d\) count successful \(d\)-spaces and
\(M_3\) be the largest successful dimension. These statistics concern
lifting the plane, with no rank-zero requirement.

\begin{theorem}[Exact 16-Selmer threshold]\label{th:sixteen-threshold}
Put \(d=\lfloor\theta(n)\rfloor\) and
\(\mu=\prod_{i\ge1}(1-2^{-i})^{-1}=3.4627466\ldots\).

\par\smallskip\noindent\(\bullet\)\enspace If \(d^2+9d+8<6n\), then \(M_3=d\) with probability \(1-o(1)\).
\par\smallskip\noindent\(\bullet\)\enspace If \(d^2+9d+8=6n\), then \(N_d\) tends in total variation to
  \(\operatorname{Poisson}(\mu)\). The probabilities of \(M_3=d\)
  and \(M_3=d-1\) tend respectively to \(1-e^{-\mu}\) and
  \(e^{-\mu}=0.03134355\ldots\). With high probability the successful
  \(d\)-spaces together form a direct sum.

Both statements apply along the indicated subsequences. Equality
occurs for \(n=(d+1)(d+8)/6\), \(d\equiv1,2\bmod3\).
For a uniform product up to \(X\) without fixing the number of primes,
one can use the observed \(k\) and the same two probability rules,
with \(o(1)\) error in total variation for the joint law of \(k,M_3\).
This last assertion is an average over the actual count law.
In fact, writing \(m_X=\delta\log\log X\) with \(\delta=1/384\)
or \(1/192\), respectively, and \(Z_0\) standard normal,
\[
 M_3=\lfloor\theta(n)\rfloor\quad\text{with probability }1-o(1),
 \qquad
 d_{\rm TV}\!\left(\mathcal L(M_3),
 \mathcal L\!\left(\left\lfloor\sqrt{6m_X}-\tfrac92+
             \sqrt{3/2}\,Z_0\right\rfloor\right)\right)\to0 .
\]
\end{theorem}
The Poisson exception matters when the prime count is fixed at
a critical size. Those sizes have vanishing total mass in the
unrestricted count.

\paragraph{Idea of proof.} Write \(m_t(d)=\sum_{i=1}^t\binom di\) and
\[
 g(d)=m_2(d)+m_3(d)=\frac{d^3+3d^2+8d}{6}.
\]
A typical fixed space costs \(g(d)\) independent binary conditions.
There are \(\genfrac{[}{]}{0pt}{}{n}{d}_2\sim\mu\,2^{d(n-d)}\) choices, by counting
ordered bases. Equating the two exponents gives the stated root.
The issue is whether atypical spaces change the answer. Losing a
whole direction to small primes can lose about \(d^2/2\) cubic tests,
more than the entropy cost of forcing that direction. We recover
the mixed tests by taking a difference along the small primes \emph{before}
averaging over two large ones. At the threshold we count direct sums
and their first failures of independence. This avoids a moment
assumption about large clusters.

For comparison, \href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol040-approx-random2015/LIPIcs.APPROX-RANDOM.2015.680/LIPIcs.APPROX-RANDOM.2015.680.pdf\#page=2}{Cohen--Tal, p. 681 and footnote 2}
give the one-space count for an ordinary random polynomial.
\href{https://arxiv.org/pdf/1805.03778\#page=4}{Chen--Greenhill, Theorem 1.1}
give a Poisson theorem for patterns in independent point samples
with fixed size parameters. Here the dimension grows, the
individual points are dependent, and the third test is available
only on the zeros of the second. We give the counting proof below.

\subsection{Reading the cubic on a quadric}

Write \(Q=B_2|_K\). By \hyperref[sec:overlap]{overlap reciprocity, (OC1)}
this is a zero-constant quadratic. There is a zero-constant Boolean
cubic \(P\) (degree at most three) such that on \(Z=\{Q=0\}\)
\[
                 B_3(x)=P(x)+\widetilde Q(x)/2\bmod2,           \tag{ST1}
\]
where \(\widetilde Q\) lifts the squarefree coefficients of \(Q\)
to zero and one. Indeed \(a/4\bmod4\) exists on \(K\), reduces to
\(Q\), and has zero fourth differences modulo four by the character
formula for \(a\). Hence its squarefree expansion modulo four has
degree at most three. Subtract \(\widetilde Q\) and divide by two.
The origin lifts at every stage. We never define \(B_3\) off \(Z\).
On any linear space in \(Z\), \(B_3\) is itself a zero-constant
cubic by the same reciprocity theorem.

The next fact allows simultaneous tests on any fixed number of
spaces, even if they do not fit inside a single successful space.

\begin{lemma}[Deleting a fibre of the quadric]\label{lem:sixteen-fibre}
Suppose the polar rank of \(Q\) is at least 18. Fix \(s=2\) or
\(3\) coordinate positions \(J\). On \(Z\), a cubic vanishing
outside the fibre \(x_i=1\ (i\in J)\) agrees with
\[
                         x_J L(x),\qquad x_J=\prod_{i\in J}x_i,
               \qquad \deg L\le 3-s .
\]
\end{lemma}

\paragraph{Proof.} Multiply the cubic by \(1+Q\) in the Boolean ring.
The product, of degree at most five, is supported on that fibre
on the entire cube. It equals \(x_J R\) with \(R\) on the other
variables of degree at most \(5-s\). For the restricted quadratic
\(q\) on the fibre, \(qR=0\) and the polar rank is at least
\(18-2s\). We claim \(R=(1+q)L\) with the indicated degree.

The graded ring of Boolean degree is exterior. Multiplication by
the top form \(\omega=\sum_{i=1}^r u_i v_i\) of \(q\) in symplectic
coordinates is a differential, exact in degrees below \(r\).
Indeed each pair contributes the two-term isomorphism
\(1\mapsto u_iv_i\) and the two isolated degree-one classes
\(u_i,v_i\). Tensoring, every summand containing such an isomorphism
is contractible, and radical variables only raise degrees.
The top term of \(R\) is killed by \(\omega\). Its degree is
below \(r\), so subtract \((1+q)\) times a lift of a preimage
two degrees lower. This keeps \(qR=0\) and decreases degree.
In degrees zero and one the kernel is zero. This proves the claim
and the assertion on \(Z\). \(\square\)

\subsection{Which prime averages are needed}

Use increasing prime positions. In the two-colour case take the
first colour-one prime as pivot and use the basis
\(w_i=e_i+B_1(p_i)e_{\rm pivot}\) from
\hyperref[sec:origin]{the pivot law}.
In the first-zero case use \(w_i=e_i\). In these coordinates
a nonpivot prime occurs exactly when its coordinate is one.

Put \(L_X=\log\log X\) and \(\eta=12(1+L_X/k)\log k\).
Call positions with \(\log\log p\le\eta\) small, the others tail,
and those with \(\log\log p>2\eta\) late. The intermediate tail
positions are called middle. Use only samples having \(O_C(\log k)\)
small and middle positions in total (a sufficiently large fixed
multiple), with a small pivot if needed. These size and colour
cuts have probability \(1-o(1)\). Indeed \(\eta=o(L_X)\) and
in the \hyperref[sec:hidden]{distinguished-prime count}
the independent harmonic draws have expected count
\(O_C(\log k)\) below the second cut and expected count
\(\gg\log k\) of colour-one primes below the first cut in
\(\mathcal U_0\). Use the two fixed prime densities, binomial
tails, the bounded reweighting there and at most one completion
prime. Write \(H\) for the small coordinate space, omitting the pivot.

Require also that

\par\smallskip\noindent\textit{1.}\enspace the polar form on the tail has rank at least \(n/3\),
\par\smallskip\noindent\textit{2.}\enspace each nonzero \(u\in H\) pairs nontrivially with more than
   two tail coordinate vectors.

These events hold with probability \(1-o(1)\). For the second,
\hyperref[sec:origin]{the full polar law}
and its pivot version suffice despite the size ordering. Test the
permutation-invariant event that \emph{some} nonzero word of weight
\(O_C(\log k)\) has polar image of weight \(O_C(\log k)\).
In a uniform alternating matrix a fixed such image is uniform
in the perpendicular hyperplane. The union bound costs
\(2^{-n+O_C(\log^2 k)}\). The rank assertion follows likewise from
the tight nullity and deletion of \(O_C(\log k)\) rows and columns.
Denote the conjunction of all cuts by \(\mathcal G\).
We estimate probabilities \emph{on} this common event, discarding
its complement just once.

For a fixed size split, first colours and pivot we will use the
following cancellations with the original sample denominator.
Bounded weights omitting at least one active prime each are allowed.
All constants can be decreased to give error \(\exp(-c k^6)\).

\par\smallskip\noindent\(\bullet\)\enspace A second sign on two active tail positions in its support,
  or a third sign on three active tail positions in its support,
  extended by zero when unavailable, has this saving. This is
  \hyperref[sec:growing]{the uniform face estimate (GR8)}
  with one block, since the minimum active log size exceeds
  \(e^\eta\ge k^{12}\). The pivot, even if present, is inactive.
\par\smallskip\noindent\(\bullet\)\enspace For \emph{two late} positions \(i,j\), take \(x\) supported on the
  tail with \(x_i=x_j=1\), and \(0\ne u\in H\). The same saving
  holds for
  \[
       {\bf1}_{Q(x)=Q(x+u)=0}(-1)^{B_3(x)+B_3(x+u)}.           \tag{ST2}
  \]
  The second estimate is proved next. All claims about signs
  with indicators mean zero extension.

\subsubsection{The mixed difference}

Freeze all but the two primes \(p,q\) in late positions, on
dyadic scales \(P_0\le R_0\). Denote the actual squareclass of
\(u\) by \(D\). It is nontrivial, supported on small primes,
and \(\log D=O_C(e^\eta\log k)\). Let \(a\) be the inactive
multiplier of \(x\), including the pivot if required. The four
twists given by \(x,x+u\) and their copies after replacing \(p\) by
\(p'\) form a square with directions \(D,pp'\). For \(p\ne p'\)
these are independent, and \(p,p'\) have the same first colour.
Each twist lies in the first kernel. Write \(z=apq\) and
\(z'=ap'q\) as squareclasses.

Let \(R_D\) be the restriction from \(\mathbb Q(\sqrt D)\).
On the twist by \(z\) its first form is the pullback by coordinate
sum of \(Q(z)+Q(Dz)\), in plane-bit notation. This is
\hyperref[sec:cubes]{(CU2) of higher reciprocity}
at height two. The coordinate sum is onto. On equality of the bits
the whole two-Selmer space of \(R_D\) lifts, and we may evaluate
its second form on two fixed preimages of the plane basis. Write
this bit as \(C(z)\). The spaces and preimages are common by
local vanishing. If both bits are zero then \(C(z)\) is precisely
the exponent in (ST2), by the same identity at height three.

Expand the last zero test \emph{before Cauchy--Schwarz}. Formula (ST2)
is the average over \(\epsilon=0,1\) of
\[
             {\bf1}_{Q(z)=Q(Dz)}(-1)^{C(z)+\epsilon Q(z)}.      \tag{ST3}
\]
The two terms cancel when both bits are one. Apply Cauchy--Schwarz
separately for each \(\epsilon\), dropping the \(q\)-only weight and
duplicating \(p\). Off the diagonal the same \(\epsilon\) occurs
on both copies. Both indicators are first-form tests on \(R_D\).
On these indicators, \(C(z)+C(z')\) is a first form on the double
restriction with directions \(D,pp'\), evaluated on preimages
of the two chosen inputs. This is (CU2) of higher reciprocity again,
now applied to the two twists of \(R_D\) at height two. Likewise
\(Q(z)+Q(z')\) is a first form on the single restriction for \(pp'\).
If the two indicators can never hold the term is zero. Otherwise
surjectivity follows at one such twist, and fixed lifts work
throughout the sum. No first-form test for \(Q(z)=0\) alone
was asserted.

Three uniform bounds finish the reduction. The field degree must
stay bounded even when \(D\) has many factors. The sign change
must preserve the two indicators. Finally the exceptional fields
must account for few enough primes.

\paragraph{Bounding the field.} The relevant first forms, with twists by \(p\) or \(p'\) absorbed
  into the base, depend on \(q\) through bounded-degree fields
  ramified only at the original places, \(D,p,p'\) and possibly
  the pivot. Keep the inactive multiplier in the moving twist
  \(aq\). First-form changes are additive over the admissible
  primes, including shared ramification by
  \hyperref[sec:overlap]{the local coboundary calculation}.
  Thus \(a\) affects only constants. For clarity about growing
  support of \(D\), only boundedly many fixed inputs are used,
  each on at most four copies of the residual module. Their
  cocycles, actions and cup primitives have bounded targets.
  Primitives can be cleared of extraneous odd ramification as in
  the first-form calculation (\ref{th:secondpair}).
  For each evaluation the product of the local signs at the
  defining primes is \emph{one} quadratic character of \(q\).
  Indeed each term there is a fixed local character paired with
  the class of the unit \(q\). Only the product need be adjoined.
  The log discriminant is \(O(1+\log D+\log P_0+e^\eta)=O(\log P_0)\)
  by tameness and the fixed degree.
\paragraph{Changing one sign.} For inertia \(g_D\) at any nonpivot prime of \(D\) and inertia
  \(g_p\) at \(p\), use the translation
  \([ [g_p,[g_D,h]],h']\) of Theorem H. Here \(h,h'\) fix the
  residual and quadratic fields and evaluate dually on the two
  residual plane classes with Weil pairing one. They exist by
  the residual evaluation argument (P14).
  Indeed the two different inertia operators interchange their
  own coordinates. The product of their differences on the double
  restriction is diagonal after coordinate sum, and on every
  shorter list it is zero. The final commutator fixes the input
  cocycles and quadratic labels and changes the cup primitive on
  the double restriction by the wedge of the two evaluations.
  The projected inputs give the original basis. Thus it reverses
  just the double sign, fixing both indicators, the extra sign and
  the first colour of \(q\). This is the calculation of
  \((\ast\ast)\) in Theorem H, requiring only one private inertia in
  each direction. It works also when \(a\) and \(D\) share the pivot.
\paragraph{Averaging over the last prime.} The reversing element is central in the simultaneous governing
  field since it fixes actions and cocycles and translates the
  primitives. Every contributing irreducible character sees
  inertia at \(p\), as killing that inertia kills the commutator.
  The \hyperref[sec:growing]{faithful quotient estimate}
  therefore applies verbatim with fixed degree and discriminant
  at most \((2P_0)^B\) for a fixed \(B\). Explicitly,
  \href{https://arxiv.org/pdf/2405.08383\#page=3}{Lemke Oliver--Smith, Definition 1.8 and Theorem 1.9}
  with sufficiently small fixed parameter exclude at most
  \(O(P_0^{1/4})\) fields, each accounting for boundedly many
  \(p\)'s in this box. The remaining endpoint sums at scale
  \(R_0\ge P_0\) save \(\exp(-c\sqrt{\log R_0})\) relatively,
  since the endpoint exceeds any fixed power of the log
  discriminant. Ordering and product cutoffs leave an interval.
  Diagonals cost \(O(\log(2P_0)/P_0)\) before taking roots.
  Summing boxes costs \(O_C(k^2)\) in trivial mass by the
  \hyperref[sec:growing]{product count}.
  As \(\log P_0\gg e^{2\eta}\), this proves the required saving.

\subsection{Restrictions to a list of spaces}

Use \(\mathcal B_t(V)\) for Boolean polynomials of degree at most
\(t\) vanishing at zero. For any fixed number of \(d\)-spaces
\(W_i\) in the \(n\) coordinates, put \(U=\sum W_i\),
\(D_0=\dim U\), and set
\[
 r_t=\operatorname{rank}\big(\mathcal B_t(K)\longrightarrow
                         \bigoplus_i\mathcal B_t(W_i)\big).
\]
Here \(d\asymp\sqrt n\). For the given size and colour split let
\(b\) be the dimension in \(U\) of the span of words of \emph{tail}
weight at most two, including words supported on the small positions.
Write \(l=\log k\).

\begin{proposition}[Joint restriction estimate]\label{prop:sixteen-joint}
On each such stratum \(S_0\) satisfying the size and pivot cuts,
the probability of joint success and \(\mathcal G\cap S_0\) is at most
\[
 \Pr(S_0)\,2^{-r_2-r_3+O_C(D_0 l^2+l b^2+l^3)}
                         +O(\exp(-c' k^6)).                    \tag{ST4}
\]
For \(b=0\) omit the loss in (ST4). For a direct sum with \(b=0\)
one has the sharper equality
\[
  2^{-r_2-r_3}\big(\Pr(\mathcal G\cap S_0)
                    +O(2^{-\Omega(n^2)}\Pr(S_0))\big)
           +O(\exp(-c' k^6)).                                  \tag{ST5}
\]
Constants may depend on the fixed number of spaces. Errors are
absolute, with the original denominator.
\end{proposition}

\paragraph{Proof.} First fix the entire table of \(Q\), regular as in
\(\mathcal G\) and zero on each \(W_i\). Take a Fourier character
of the tuple of third bits on the spaces. Represent it by a linear
combination of point evaluations. Write \(\lambda\) for its induced
functional on ambient zero-constant cubics. By (ST1), changing the
point expression while preserving its functional on cubics
restricted to \(Z\) introduces only a known sign depending on \(Q\).

If \(\lambda(x_i x_j x_s)=1\) for distinct tail positions, the
fibre lemma represents the character by \emph{one} inside evaluation
and evaluations outside. Indeed on the kernel of restriction to
the outside, its functional agrees with evaluation at any inside
zero. An inside zero exists since the restricted quadratic has
nonzero polar rank. Any functional killing this kernel extends
from the outside values by linear algebra. The outside signs
each omit an active prime, as do the entries testing the prescribed
\(Q\) by evaluating it at singletons and pairs. Use the triple
estimate. Individual signs outside may be extended by one when
unavailable, since the table test ensures availability.

Now assume all these triple values vanish. For distinct late \(i,j\)
with \(\lambda(x_i x_j)=0\), put
\[
        u=(\lambda(x_i x_j x_s))_{s\ {\rm small}}\in H.
\]
If \(u\ne0\), the character can be represented by the two inside
evaluations in (ST2) and outside evaluations. In fact choose \(x\)
on the tail with \(x_i=x_j=1\) and
\[
                  Q(x)=0,\qquad {\rm pol}_Q(x,u)=Q(u).
\]
The latter affine constraint is soluble after fixing \(i,j\) by
the second regularity cut. On that slice the polar rank drops by
at most six, so a zero exists. On \(x_ix_j\) times an affine
linear form the sum of evaluations at \(x,x+u\) is precisely
\(\lambda\), since the tail triple values and the pair value
vanish. Apply the fibre lemma again. In testing the prescribed
\(Q\) omit the \(ij\) coefficient, the only one involving both
active primes. The condition \(Q(x)=0\) in (ST2) forces its prescribed
value once the others agree. Hence all remaining weights are
legal in (ST2). This proves cancellation in this case too.

We count the functionals left over. A functional from the list
is a sum of evaluations on \(U\). For distinct tail \(i,j\) the
word \((\lambda(x_i x_j x_s))_s\) lies in \(U\) and is supported
on the tail only at \(i,j\). Both entries equal
\(\lambda(x_i x_j)\) by idempotence. The union \(E\) of tail
supports of all words of tail weight at most two in \(U\) has
size at most \(2b\), by taking a basis. Consequently the tail
pair values vanish outside pairs inside \(E\). For a late pair
outside those pairs the mixed cubic values with one small
coordinate vanish by (ST2). Thus only the following data are needed.

\par\smallskip\noindent\(\bullet\)\enspace Pure tail triples vanish, and tail pairs and their mixed
  values with one small position inside the exceptional list
  take \(O((1+l)b^2)\) bits.
\par\smallskip\noindent\(\bullet\)\enspace Cubics involving at least two small or middle positions take
  \(O_C(l^2 D_0+l^3)\) bits. For each fixed two positions the
  remaining linear factor need only be read on \(U\).
  This includes the mixed cases with a middle endpoint.
  Singles and pairs with a small endpoint cost \(O_C((1+l)D_0+l^2)\)
  including all singleton values.

If \(b=0\) the only remaining functional is zero. Indeed the
tail coordinates still span \(U^\vee\) after deleting any two.
Expand a product of three linear factors one factor at a time,
avoiding repeats, using idempotence first to raise shorter
monomials to three factors. All restrictions are thus spanned by
distinct tail triples.

Fourier inversion gives the upper factor \(2^{-r_3}\) times
the stated loss since the fraction of characters inducing zero
is \(2^{-r_3}\). To obtain (ST5) we need that every character
inducing zero contributes with \emph{positive} sign. We need no compatibility of the
carry on arbitrary lists. For direct sums there is no issue, since \(r_3\)
is then the full sum of dimensions.

Finally, on \(S_0\) the off-diagonal tail coefficients of \(Q\)
may be replaced by independent fair bits with the other coefficients
retained. In any Walsh character involving one of those coefficients
only the evaluation on that pair uses both active primes.
Apply the estimate for a second sign on two tail primes. Summing over the \(2^{O(k^2)}\)
tables and characters still leaves error \(O(\exp(-c' k^6))\).
The rank of their restrictions is at least \(r_2-O_C((1+l)D_0+l^2)\)
by counting the omitted monomials as before. For \(b=0\) it is
\(r_2\) by the factor expansion, so passage has probability
\(2^{-r_2}\) regardless of the retained values. The cut on small
words against the tail depends only on retained entries. The
tail rank cut costs \(2^{-\Omega(n^2)}\) even after the
\(O(n)\) restriction conditions. Indeed on a tail of size \(N\)
a fixed \(s\)-dimensional subspace of the radical costs
\(s(N-s)+\binom s2\) bits, against at most \(\mu 2^{s(N-s)}\)
choices. Take \(s=\lfloor n/2\rfloor\). This proves (ST4) and (ST5)
after summing the third-bit estimates over \(Q\). \(\square\)

\subsection{The Poisson law at the critical dimension}\label{sec:critical}

We give details of the critical window, since a two-space estimate
alone does not imply a Poisson limit. Use \(d=\theta(n)+O(1)\)
in what follows. Write
\[
             \nu=\genfrac{[}{]}{0pt}{}{n}{d}_2\,2^{-g(d)} .
\]
For \(m\ge1\) fixed let \(I_m\) count ordered tuples of \(m\)
successful spaces in direct sum. Set \(I_0=1\). Work throughout
under the sample conditional on \(\mathcal G\).

First, the losses in (ST4) disappear on averaging over the orientations
of any fixed list under \({\rm GL}_n(\mathbb F_2)\). The span is
uniform of dimension \(D_0\le(m+1)d\), with ranks unchanged.
The chance of \(b\ge t\) is at most
\[
          2^{-t(n-D_0-O_C(\log k))}\,O(1),\qquad 1\le t\le D_0.
                                                               \tag{ST6}
\]
Indeed there are \(2^{O_C(\log k)}\) candidate short words
including arbitrary small coordinates. Count independent lists of
\(t\) of them and multiply by the probability of containing a
fixed \(t\)-space, at most \(\mu 2^{-t(n-D_0)}\).
For \(b\ge1\) the loss exponent in (ST4) is \(o(nb)\) uniformly.
Thus the total exceptional contribution is negligible relative
to \(2^{-r_2-r_3}\). This averaging is purely over the subspaces,
not a symmetry imposed on the arithmetic. For each size and
colour stratum we may count the same list of subspaces in its
own coordinates. Summing uses \(\sum\Pr(S_0)\le1\) for the
exceptional term and \(\sum\Pr(\mathcal G\cap S_0)=1-o(1)\) for
the main term. All additive errors remain negligible after
\(2^{O_m(k^2)}\) choices.

Independent uniform \(d\)-spaces are in direct sum with probability
\(1-o(1)\) by a union bound for intersection with the preceding
span. On such lists the ranks add, since a polynomial on one
summand extends by projection, vanishing on all others. Consequently
\[
                     \mathbb E I_m=(1+o(1))\nu^m.              \tag{ST7}
\]

\subsubsection{The first dependent space}

Fix \(m\) spaces \(W_i\) in direct sum \(U_0\) and add a distinct
\(d\)-space \(W\). Put
\[
      a=\dim(W\cap U_0),\quad a_i=\dim(W\cap W_i),\quad
      t=a-\sum a_i .
\]
The loss in \(r_2+r_3\) from \((m+1)g(d)\) is at most
\[
                          2t+\sum_i g(a_i).                   \tag{ST8}
\]
For degree one the loss is \(a\). On the graded piece of degree
\(s\ge2\) the dual restriction maps are exterior inclusions.
The intersection of \(\bigwedge^s W\) with
\(\bigoplus_i\bigwedge^s W_i\) is exactly
\(\bigoplus_i\bigwedge^s(W\cap W_i)\). To check this contract a
tensor by any linear functional killing \(W\). The components of
the result lie in independent summands because \(s-1\ge1\).
Each component therefore vanishes separately. In a basis extending
\(W\), vanishing of every such contraction says that the tensor
belongs to \(\bigwedge^s W\). Apply this to each component, then
use a basis adapted to the two spaces. Summing the graded ranks
gives a lower bound for the actual rank by lifting independent
vectors degree by degree. This proves (ST8). Equality can fail,
since higher monomials can impose linear conditions after restriction.

For a uniform \(W\), the probability of this intersection pattern
is at most a constant depending on \(m\) times
\[
  2^{\sum_i a_i(d-a_i)-(\sum_i a_i)(n-d)
                            -t(n-(m+1)d)}.                    \tag{ST9}
\]
Choose the indicated intersections in each summand. In the quotient
by their sum choose \(t\) more dimensions in the image of \(U_0\),
in at most \(\mu 2^{tmd}\) ways. The resulting \(a\)-space must
lie in \(W\), costing at most \(\mu 2^{-a(n-d)}\).

Suppose now \(d\le\theta(n)\). Write
\(\Delta=n-d-g(d)/d\ge0\). Multiplying (ST9) by two to the power
(ST8), each \(a_i\) contributes exponent
\[
       -a_i\left(\Delta+\frac{(d-a_i)(d+a_i-3)}6\right).
\]
Since \(W\) is distinct, \(a_i\le d-1\), and every positive
\(a_i\) thus saves \(\Omega(d^2)\). Positive \(t\) saves
\(\Omega(n)\) as well. There are only polynomially many patterns.
Average over orientations as in (ST6) within each pattern. Hence
\[
       \mathbb E\big[(N_d-m) I_m-I_{m+1}\big]=o(\nu^{m+1}).
                                                               \tag{ST10}
\]
The random variable on the left counts precisely the first
dependent extensions and is nonnegative.

\subsubsection{Finishing the proof}

Above \(\theta\), \(\nu\to0\) since
\(n-d-g(d)/d\) is an integral multiple of \(1/6\).
Apply (ST7) for \(m=1\) at the first integer strictly above.
Success is hereditary. At the last integer strictly below,
\(\nu\to\infty\), and (ST7), (ST10) at \(m=1\) give
\(\mathbb E[N_d(N_d-1)]\sim\nu^2\). Thus a space exists with
high probability.

At equality \(\nu\to\mu\). For \(0\le s\le1\) put
\(G_m(s)=\mathbb E[I_m s^{N_d-m}]\), setting terms with
\(N_d<m\) to zero. Then \(G_m(1)\to\mu^m\) and
\[
             0\le G'_m(s)-G_{m+1}(s)\le o(1)
\]
uniformly for fixed \(m\), by (ST10), with equality of the two
functions for \(m=0\). Integrate back from one, iterating \(r\)
times. The error after the terms of order \(0,\ldots,r-1\)
has limit superior at most \(\mu^r(1-s)^r/r!\) by (ST7).
Letting \(r\to\infty\) gives \(G_0(s)\to e^{\mu(s-1)}\).
Tightness follows from (ST7), and uniqueness of power series gives
convergence of point masses, hence total variation. With \(N_d\)
bounded, any failure of directness gives a first dependent
extension of bounded size. Use (ST10) and then tightness.
Removing the common conditioning costs \(o(1)\) on these events.
We do not infer convergence of unconditioned moments from that step.

For variable \(k\) use the
\hyperref[sec:extremes]{typical product count}
to restrict to \(k\sim\delta L_X\) in probability with \(\delta=1/384\)
or \(1/192\), respectively. The estimates are uniform along every
sequence in this range.

\subsection{When only the conductor is bounded}

For completeness the prime count in the last assertion has
\((k-m_X)/\sqrt{m_X}\Rightarrow Z_0\). Here is a proof using
only the same product estimates. Bias a product \(m\le X\) by
\(\log m/\log X\), costing \(o(1)\) in total variation by the
lower count \(\gg X e^{m_X}/\log X\) and discarding \(m<X^{1-\epsilon}\)
for each fixed \(\epsilon>0\). Distinguish a prime with weights
\(\log q\) and call the remaining product \(D\). Relative to
independent inclusion of each eligible \(p\le X\) with probability
\(1/(p+1)\), the law of \(D\) has weight proportional to
\[
             W(D)=\frac{D}{X}
               \sum_{\substack{q\le X/D\\q\nmid D}}\log q ,
\]
where the sum uses eligible primes. The reference mass of \(D\)
is proportional to \(1/D\). Thus \(W\) is bounded and has mean
bounded below by the lower count and
\(\prod_{p\le X}(1+1/p)\asymp e^{m_X}\) on these primes.
For \(v=\log D/\log X\le1-\epsilon\) the weight is uniformly
\(\delta+o(1)\) by the fixed-field prime theorem, since the
omitted log sum is at most \(\log D\). For \(v>1\) it vanishes.
The independent probability of \(|v-1|\le\epsilon\) for
\(0<\epsilon<1/2\) is \(O(\epsilon+1/\log X)\). Weight the
indicator by \(2v\), single out one prime and sum
\((\log p)/p\) over an interval of log length \(2\epsilon\log X\)
after fixing the remaining product. In summing first over that
product one may drop the exclusion of \(p\) since all terms are
nonnegative.

Put \(Y=X^{1/(\log\log X)^2}\). The expected contribution to
\(v\) from \(p\le Y\) is \(O((\log\log X)^{-2})\). By the boundary
estimate and Markov's inequality, \(W(D)\) differs in mean absolute
value by \(o(1)\) from \(\delta\) times the indicator that the
product of the primes above \(Y\) is at most \(X\). This last
weight is independent of the smaller primes. The expected number
above \(Y\) is \(O(1+\log\log\log X)\), also after bounded
reweighting with mean bounded below. Below \(Y\) the sum of
independent indicators has mean and variance
\(m_X+O(1+\log\log\log X)\). Its centred normalised characteristic
function tends to \(e^{-t^2/2}\) by Taylor expansion of the
logarithms, with total cubic error \(O_t(m_X^{-1/2})\).
Adding the larger primes and the distinguished prime changes the
normalised count by \(o_{\Pr}(1)\). This proves the claimed limit.

Consequently \(\theta(n)-(\sqrt{6m_X}-9/2)\) tends to a centred
normal of variance \(3/2\) by Taylor expansion, even allowing the
pivot. Its distribution functions converge uniformly by continuity.
In a fixed bounded window about the moving centre, the finitely
many integer atoms therefore have total mass \(o(1)\) and the
probabilities of the unit intervals converge uniformly to the
corresponding Gaussian probabilities. Tightness controls the
rest. This proves both the disappearance of exact ties and the
rounded law in total variation. \(\square\)

\subsection{Finite controls and scope}

The checker (\texttt{check\_exact\_sixteen.py})
uses only Python 3. Its Python 3.12.3 run checked 32 fibre deletions,
including the obstruction when a prescribed difference cannot fit
inside the fibre. With two fixed disjoint three-spaces in seven
dimensions it checked all 11,811 choices of a third three-space.
The graded loss bound was strict in 21,406 of the 23,622 single-degree
tests. It also checked 27,120 dual tests annihilating the tail
triples on three-spaces in six dimensions.

For scale, the table is a second, purely combinatorial control.
In the model of independent uniform zero-constant quadratic and cubic
polynomials, the mean is exactly \(\nu\) and the relative second
factorial moment is
\[
 \frac{\mathbb E[N_d(N_d-1)]}{\nu^2}
 =\frac{\sum_{a=0}^{d-1}\genfrac{[}{]}{0pt}{}{d}{a}_2\genfrac{[}{]}{0pt}{}{n-d}{d-a}_2
                 2^{(d-a)^2+g(a)}}{\genfrac{[}{]}{0pt}{}{n}{d}_2}.
\]
Indeed the two restrictions agree on the intersection and are
otherwise free by an adapted basis. Choose the intersection and
the image in the quotient, then a graph into the first space
modulo the intersection. The checker uses integer counts and
rational division before rounding.

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccc@{}}\toprule
\(n\)  &  \(d\)  &  Mean  &  Relative second factorial moment\\\midrule
10  &  4  &  3.203391  &  2.313432\\
13  &  5  &  3.342975  &  1.596915\\
20  &  7  &  3.435348  &  1.049628\\
24  &  8  &  3.449185  &  1.011835\\
33  &  10  &  3.459366  &  1.000366\\
38  &  11  &  3.461056  &  1.000046\\
\bottomrule\end{tabular}\end{center}

In particular the first two critical sizes have substantial
overlap effects even in this control. The table gives no finite
conductor predictions. The arithmetic result uses the written
mixed comparison and the orientation count. It neither samples
individual prime twists nor requires an individual prime spin law.

\section{Counting exact primary groups in a cube}\label{sec:counting}

How many twists in one cube have rank zero and
\(\Sha[2^\infty]\simeq(\mathbb Z/8)^2\)? After the first pairing
vanishes, about a quarter do. There are two fluctuations of the
\emph{same order}. Counting how many twists get through the second
test gives a discrete shift. Counting how many stop at the third
adds an independent Gaussian in the limit. Even the locations of
the largest 16-Selmer spaces at the critical dimension can be
retained in this comparison.

There is also a finite test at every height.
A nonsingular six-dimensional slice forces an odd number of exact
eight groups. The distribution on six-spaces
is binomial conditioned on odd parity. The corresponding dimension for exact sixteen is fourteen.
The conductor counts distinguish individual
twists from their appearances across different cubes.

\subsection{Which twists count}

Use \(A=[1,-1,1,-9,-8]^{(-17447)}\). Choose uniformly a squarefree
product at most \(X\) of \(k\) primes congruent to one modulo eight,
nonzero squares at \(431,73,79,239,743\), with \(X^3-X-8\)
irreducible modulo each prime. Use either all these primes
(\(\mathcal U_0\)) or only those with zero first pairing
(\(\mathcal P\)). Let \(k\to\infty\), \(k\le C\log\log X\) for any
fixed \(C\). In each sample count \emph{all subproducts}, including
the empty one. Write \(A_x\) for the corresponding twist.

By the \hyperref[sec:overlap]{lifting filtration}
the marked residual Selmer space is a fixed plane. Set
\[
 K=\ker B_1,\qquad n=\dim K,\qquad Q=B_2|_K,\qquad
 Z=\{x\in K:Q(x)=0\},\qquad M=|Z|.
\]
Here \(n=k\) in \(\mathcal P\) and \(n=k-1\) with high probability
in \(\mathcal U_0\). For \(Y\subseteq Z\) let \(Z_8(Y)\) count the
rank-zero twists in \(Y\) with the exact group above. Then
\[
 Z_8=Z_8(Z),\qquad Z_8(Y)=\#\{x\in Y:B_3(x)=1\},\qquad
 Z_4=2^n-M,                                                    \tag{EC1}
\]
where the unsubscripted argument is omitted for counts in the whole
sampled cube and \(Z_4\) uses \((\mathbb Z/4)^2\).

Indeed no twist has rational two-torsion. The finite Selmer groups
identify with the corresponding torsion of the \(2^\infty\)-Selmer
group, by the multiplication sequences globally and the Kummer
condition locally. The dimension of its image
\(F_i=2^{i-1}\operatorname{Sel}_{2^i}\) counts cyclic summands of
length at least \(i\), counting divisible summands at every step.
This uses the structure of a cofinitely generated two-primary group.
On \(Z\), \(F_3\) is the plane, and \(B_3=1\) says \(F_4=0\) by
alternation and the radical identity. Thus exactly two length-three
summands occur, with no divisible part. Kummer gives rank zero and
the asserted group. The converse follows by the same sequences.
Outside \(Z\) the plane has already stopped. The origin passes
at every step and never contributes. No BSD assumption is used.

\subsection{Counting law}

The history \(\mathscr H\) records the first colours, the coarse
prime size ranges specified below and the entire quadratic table
\(Q\) in prime coordinates. It does not record the primes themselves.
Write \(\Phi\) for the standard normal distribution function.

\begin{theorem}[Exact eight count]\label{th:eight-count}
On histories of total probability \(1-o(1)\), uniformly in \(t\),
\[
 \Pr\left(\left.\frac{2Z_8-M}{\sqrt M}\le t\ \right|\mathscr H\right)
                    =\Phi(t)+O_C(n^{-1/4}).                     \tag{EC2}
\]
In particular \(Z_8=2^{n-2}+O_{\Pr}(2^{n/2})\). Its fraction of all
\(2^k\) twists tends to \(1/4\) in \(\mathcal P\) and \(1/8\) in
\(\mathcal U_0\). Along either parity of \(n\),
\[
 \left(\frac{2^n-2Z_4}{2^{n/2}},\frac{4Z_8-2^n}{2^{n/2}}\right)
                   \ \Longrightarrow\ (D,D+\sqrt2\,G),          \tag{EC3}
\]
where \(G\) is standard normal independent of \(D\). Draw \(R\)
of that parity by
\[
 \Pr(R=r)=\frac{\prod_{i\ge1}(1-2^{1-2i})}
                  {2^{r(r-1)/2}\prod_{i=1}^{r}(1-2^{-i})}.
\]
Given \(R=r\), the variable \(D\) is zero with probability
\(1-2^{-r}\), and takes each of \(\pm2^{r/2}\) with probability
\(2^{-r-1}\). With only the product bound, the same approximation
applies using the sampled \(k\) and corresponding parity, averaged
over the prime count. This follows by restriction to the
\hyperref[sec:extremes]{typical prime counts}.
These are distributional statements within the cube. They give no
distribution for \(B_3\) at an individual prime.
\end{theorem}

\paragraph{How to use the law.} Given the number \(Z_4\) stopping one step
earlier, centre at \((2^n-Z_4)/2\) with scale
\(\sqrt{2^n-Z_4}/2\). The error bound in (EC2) is on regular histories.
Averaging over the other data gives convergence in probability of
the conditional distribution given just \(Z_4,n\), by boundedness.
Centring at a quarter of \(2^n\) instead retains the shift in (EC3).

\subsection{A conditional moment estimate}

Use the \hyperref[sec:sixteen]{size split and cuts}.
Order the primes increasingly, removing the first colour-one pivot
in the two-colour case by using \(e_i+B_1(p_i)e_{\rm pivot}\).
In the first-zero case use \(e_i\). Put
\(\eta=12(1+(\log\log X)/k)\log k\). Small positions have
\(\log\log p\le\eta\), tail positions have \(\log\log p>\eta\),
and late positions have \(\log\log p>2\eta\). The following
regularity conditions hold with probability \(1-o(1)\).

\par\smallskip\noindent\(\bullet\)\enspace Only \(O_C(\log n)\) positions are not late, and the pivot is
  small when required.
\par\smallskip\noindent\(\bullet\)\enspace The tail polar rank is at least \(n/3\), and every nonzero
  small word pairs with more than two tail coordinate vectors.
\par\smallskip\noindent\(\bullet\)\enspace The probability of this particular history is at least
  \(\exp(-n^4)\). Adding this cut costs at most
  \(2^{O(n^2)}\exp(-n^4)\) since \(Q\) is quadratic.

For \(Y\subset Z\) nonempty define
\(T(Y)=(2Z_8(Y)-|Y|)/\sqrt{|Y|}\). One can select subsets using
the history. One may also first prescribe third bits at any specified
points in \(U\cap Z\) for a history-selected subspace \(U\le K\)
of dimension \(d_0\le B\sqrt n\) whose nonzero words each use at
least three tail coordinates. Only consistent prescriptions are
allowed. Subsets may depend on these prescribed values.

\begin{proposition}[Counts on selected subsets]\label{prop:eight-moments}
On each regular history, under the optional conditioning above,
take \(1\le s\le\sqrt n\), with repetitions allowed among
\(Y_1,\ldots,Y_s\). Put \(M_a=|Y_a|\), \(M_*=\min_a M_a\).
The expectation of \(\prod_a T(Y_a)\) differs from the centred
Gaussian moment with covariance
\[
                      \frac{|Y_a\cap Y_b|}{\sqrt{M_aM_b}}
\]
by at most
\[
 2^{O_C(s^2+s d_0+(s+d_0)\log n)} M_*^{-1/2}
                   +O(\exp(-c n^6)).                           \tag{EC4}
\]
The constants are uniform for fixed \(B,C\). In particular (EC2)
holds with \(T(Y)\) for any \(|Y|\ge 2^{\gamma n}\), with the
constant also depending on \(\gamma>0,B\). For a fixed number of
subsets with a limiting covariance matrix there is joint normal
convergence whenever the bound tends to zero for every fixed
moment order. With \(d_0=0\), sizes growing faster than every power
of \(n\) suffice.
\end{proposition}

For instance choose a largest linear space in \(Z\) by a fixed
tie rule. Its dimension is \(n/2+O_{\Pr}(1)\) by the
\hyperref[sec:origin]{quadratic law}.
The standardized count there and the standardized count on \(Z\)
have independent standard normal limits. Their covariance in the
Gaussian comparison is the square root of the fraction occupied
by the space.

\subsubsection{Which signs cancel}

On \(Z\) the third bit is an ambient zero-constant Boolean cubic
plus the fixed carry \(\widetilde Q/2\bmod 2\) of
\hyperref[sec:sixteen]{(ST1) in the threshold proof}.
For a sum of point evaluations on \(Z\), write \(\lambda\) for its
functional on ambient zero-constant cubics. The carry contributes
a known sign. The conditional mean of the sign of this sum of
third bits is \(O(\exp(-c n^6))\) in either case below.

\par\smallskip\noindent\textit{1.}\enspace \(\lambda(x_ix_jx_l)=1\) at distinct tail positions.
\par\smallskip\noindent\textit{2.}\enspace All such values vanish, and distinct late \(i,j\) satisfy
   \(\lambda(x_ix_j)=0\) but \(\lambda(x_ix_jx_h)=1\) at some
   small position \(h\).

Here we use the character argument in the
\hyperref[sec:sixteen]{joint restriction proof},
before its count of the undetected characters. To see the uniformity
in the number of evaluations, delete the all-ones fibre in the
active positions. On cubics supported there, the functional in
case 1 is represented by one inside zero. In case 2 it is represented
by two inside zeros differing by the small word with entries
\(\lambda(x_ix_jx_h)\), as constructed by the polar cuts there.
The fibre lemma leaves only outside evaluations. Each of those
omits an active prime. Testing \(Q\) at singletons and pairs does
also, after omitting the forced pair in case 2. Thus the same
bounded-weight estimate applies regardless of the initial list.
Dividing by the history probability absorbs at most \(\exp(n^4)\).

The restrictions of distinct tail triples span all zero-constant
cubics on \(U\). Indeed deleting any two tail positions still
leaves linear forms spanning \(U^\vee\). Expand three factors
successively avoiding previous positions, repeating factors first
by Boolean idempotence for degrees one and two. Consequently every
nonzero functional \(\nu\) from the prescribed points on the
restricted cubic space is detected by case 1. If their evaluation
map has rank \(b\), each table consistent with the carry has
probability \(2^{-b}+O(\exp(-c n^6))\) by Fourier inversion. For
the conditional mean of a further sign, expand the prescription
in the same \(2^b\) characters. Unless \(\lambda+\nu\) escapes
both tests for some \(\nu\), the mean is still exponentially small
since \(b=O(d_0^3+d_0)\). At most one \(\nu\) can escape, by the
triple test. We always evaluate \(\nu\) after restriction to \(U\).

\subsubsection{Why only paired rows contribute at leading order}

The full-cube moment method of
\href{https://arxiv.org/pdf/1805.05224\#page=27}{Dalzell, Harrow, Koh and La Placa, Appendix C, Theorem 8}
uses trilinearly orthogonal column spaces for uniformly random
binary cubics. Here the coefficients need not be uniform.
We have only the two cancellations above, a quadratic restriction
and possibly some already observed values. We give the column
argument with these changes.

Expand the moment using \(s\) rows \(x_a\in Y_a\). The summand has
sign \((-1)^{s+\sum_a B_3(x_a)}\). Write \(c_i\in\mathbb F_2^s\)
for column \(i\) of the rows, \(w_i\in\mathbb F_2^{d_0}\) for the
same column of a fixed basis of \(U\), and \(L_i\) for the linear
form it represents there. For an escaping tuple the triple test
says, at distinct tail positions,
\[
 \tau(c_i,c_j,c_l)+\nu(L_iL_jL_l)=0,\qquad
                   \tau(a,b,c)=\sum_h a_h b_h c_h .              \tag{EC5}
\]
Choose a basis among the late columns \((c_i,w_i)\), remove its
positions, and repeat twice more. The three spans are nested.
For the third span \(H\), put \(L=\{a:(a,0)\in H\}\), \(\ell=\dim L\).
Use one basis per argument of (EC5). Multilinearity then gives
\(\tau(L,L,L)=0\), even on repeated vectors. Thus \(L\) is
self-orthogonal since \(\tau(a,a,b)=a\cdot b\), and \(2\ell\le s\).

At equality, \(L=L^\perp\), so \(L\) contains the all-ones vector
and is closed under coordinatewise products. It consists of all
words constant on the classes of a partition. Indeed the indicators
of the classes of equal coordinate evaluations can be built by
multiplying words and their complements. Each class has even size
by self-orthogonality. There are \(s/2\) classes, hence all are pairs.

For \emph{each} tail position \(i\), express \((a,0)\) twice using two
of the three bases avoiding \(i\). Equation (EC5) gives \(a\cdot c_i=0\)
for all \(a\in L\), hence \(c_i\in L\). Now all pure tail triple
values of \(\lambda\) vanish, forcing \(\nu=0\). The late pair
values vanish too. The mixed test therefore forces
\(\tau(c_i,c_j,c_h)=0\) for distinct late \(i,j\) and every small
\(h\). Using two bases as before gives \(c_h\in L\). Thus the rows
are paired as actual twists, including their small primes. Pure
late triples alone would leave the small columns undetermined.

\subsubsection{Counting the loss below equality}

There are at most \(2(s+d_0)\) removed late positions before
the third span. Specify them, \(L\), and all row entries at those
and the \(O_C(\log n)\) nonlate positions. On remaining positions
\(c_i\bmod L\) is a linear function of \(w_i\), since the columns
belong to \(H\). Specify any extension of this function to the
whole \(d_0\)-space. The total cost so far is
\(O_C(s^2+s d_0+(s+d_0)\log n)\) bits.

Choose \(\ell\) row indices whose projection on \(L\) is bijective.
Their complement contains another such set. Indeed any word of
\(L\) supported on the first set is perpendicular to every pattern
there and hence zero. Use the cheaper of the two sets, with cost
in choices at most
\[
           \sqrt{\prod_{a=1}^s M_a}\ M_*^{-(s-2\ell)/2}.
\]
These rows determine the remaining entries uniquely. When
\(2\ell<s\) this proves the first error in (EC4) after normalization.
The exponentially small terms cost at most \(2^{ns}\) choices and
are absorbed in the second error.

For a pairing of row indices, equal rows give sign one. Counting
each pair independently gives exactly the Gaussian pairing formula
after normalization. The only overcount comes from coincidences
between pairs. Joining two pairs costs at least a factor \(M_*\)
against the upper bound \(\sqrt{M_aM_bM_cM_d}\), since their
fourfold intersection has size at most the smallest size. Summing
over matchings and collisions costs \(2^{O(s\log(s+1))}/M_*\),
covered by (EC4). Odd orders have no pairings.

\subsubsection{From moments to distribution functions}

For fixed lists the moment assertion implies joint convergence by
normal moment determinacy, also for singular covariance. For one
subset of size at least \(2^{\gamma n}\), take even
\(s\asymp_{\gamma,B,C}\sqrt n\) with a sufficiently small constant.
All errors up to order \(s\) are \(\le e^{-c_\gamma n}\).
Taylor expansion to order \(s-1\) bounds the difference of the
characteristic functions at \(t\) by
\[
 e^{-c_\gamma n}(e^{|t|}-1)+
            \frac{3|t|^s}{2^{s/2}(s/2)!}.
\]
Integrating divided by \(|t|\) up to \(T=c_0\sqrt s\) in both
directions gives \(o(1/T)\) for small absolute \(c_0>0\).

Apply
\href{https://arxiv.org/pdf/2602.06234v2\#page=6}{Vershynin, Theorem 3.3}
with the standard normal as comparison law. Its density is bounded
by \(1/\sqrt{2\pi}\), so the smoothing error is \(O(1/T)\).
Since \(s\asymp\sqrt n\), the Kolmogorov distance is
\(O(n^{-1/4})\). \(\square\)

\subsection{Why the whole count is not Gaussian}

Apply (EC4) with \(Y=Z\). Squaring the quadratic sign sum and
summing first over translations bounds its absolute value by
\(2^{n-\rho/2}\) for polar rank \(\rho\). Hence \(M\sim2^{n-1}\)
uniformly on the regular histories. This proves (EC2). The
\hyperref[sec:origin]{whole-cube imbalance}
gives the stated law for \(D_n=(2M-2^n)/2^{n/2}\). The identity
\[
          \frac{4Z_8-2^n}{2^{n/2}}=D_n+2\sqrt{M/2^n}\,T(Z)
\]
proves (EC3) and the assertions on size, since \(D_n\) is known
from the history and (EC2) is uniform there. \(\square\)

The first three even moments of the second limiting coordinate
are \(3,27,405\), just like a Gaussian of variance three. Its
eighth moment is \emph{8535}, compared with \emph{8505} for that Gaussian.
Indeed
\[
 \mathbb E D^{2j}=\mathbb E\,2^{(j-1)R}
       =\sum_{a=0}^{j-1}\genfrac{[}{]}{0pt}{}{j-1}{a}_2\,2^{a(a+1)/2}
                       \quad(j\ge1).
\]
Here the bracket counts binary subspaces. In the uniform alternating
matrix model giving the law of \(R\), count maps from a
\((j-1)\)-space into the radical by their rank \(a\). Choose
the kernel, then inject the quotient in \(\prod_{i<a}(2^n-2^i)\)
ways. The radical condition costs \(an-a(a+1)/2\) bits. Passing
to the limit is justified by the same uniform bound one moment
higher. This gives \(1,3,15,135\) before the independent Gaussian
is added. These calculations are for the \emph{limit law}. Dropping
rare histories in the arithmetic sample does not by itself give
unconditional moment convergence.

\subsection{Observing the critical 16-Selmer spaces}

At the integer threshold we can retain more information than
the number of successful spaces. Let \(d^2+9d+8=6n\) and
\(\Xi\) be the unordered set of all \(d\)-spaces in \(Z\)
with zero third bit everywhere. Use the fixed \(k\) populations
along the critical subsequences, discarding the exceptional
pivot failure. Given the history, draw a Poisson variable of mean
\(\mu=\prod_{i\ge1}(1-2^{-i})^{-1}\). Independently sample that
many uniform \(d\)-spaces in \(Z\) meeting the polar radical only
at zero, ignoring repeats. Denote the resulting set by \(\Xi^*\).
Use an empty set on exceptional histories if necessary.

\begin{corollary}[Critical locations and the exact count]\label{cor:eight-critical}
The joint laws of \((\mathscr H,\Xi)\) and
\((\mathscr H,\Xi^*)\) differ by \(o(1)\) in total variation.
Moreover
\[
  \mathbb E\sup_t
  \left|\Pr\big(T(Z)\le t\mid\mathscr H,\Xi\big)-\Phi(t)\right|=o(1).
                                                                    \tag{EC6}
\]
Thus even observing that the maximum drops by one dimension
leaves the Gaussian part of the count law unchanged in the limit.
\end{corollary}

\paragraph{Proof.} Work on the regular histories. Write
\(m_j(d)=\sum_{i=1}^j\binom di\), \(N=|\Xi|\), and let \(I_r\)
count ordered direct \(r\)-tuples from \(\Xi\), with \(I_0=1\).
By \hyperref[sec:critical]{(ST7) and (ST10) of the threshold proof},
for fixed \(r\)
\[
 \mathbb E I_r\longrightarrow\mu^r,\qquad
 \mathbb E[(N-r)I_r-I_{r+1}]=o(1).                              \tag{EC7}
\]
The extra cut on history mass is harmless even here since all
these counts are at most \(2^{O_r(n^2)}\).

For each regular \(Q\) the number \(L_Q\) of spaces eligible for
the independent sampling is uniformly
\[
       (1+o(1))\genfrac{[}{]}{0pt}{}{n}{d}_2\,2^{-m_2(d)}.
\]
To extend a totally singular \(i\)-space disjoint from the radical,
take its polar perpendicular, of codimension \(i\). There the
polar rank is at least \(n/3-2i\), so half the vectors are zeros
up to exponentially small error by the sign sum bound. Excluding
the old span plus the radical costs an exponentially small fraction.
Multiply these counts for \(0\le i<d\) and divide by the number of
ordered bases. The same count starting with any prescribed first
vector bounds each atom of the first vector of a uniform basis
by \(O(2^{-n})\). By basis symmetry this holds for any fixed
nonzero combination of that basis.

Take \(r\) independent spaces with independent bases. With
probability \(1-o(1)\) their sum is direct and has no nonzero word
of tail weight at most two. Indeed each nontrivial combination has
maximum atom \(O(2^{-n})\) by conditioning on the other bases.
Union bound over \(2^{rd}\) combinations and \(2^{O_C(\log n)}\)
short words including zero. Call such tuples good.

On a good tuple, vanishing on all its spaces has conditional
probability \(2^{-r m_3(d)}+O(\exp(-c n^6))\). Each restriction
is cubic on its space by overlap reciprocity. The fixed carry
restricts to a cubic there too, by subtracting the ambient cubic.
All these restrictions can be prescribed independently in the
cubic evaluation space by projection on the direct summands.
Apply the conditioning argument preceding (EC5) with \(d_0=rd\).
Given success the normal estimate for \(T(Z)\) still holds uniformly.
Since \(L_Q2^{-m_3(d)}\to\mu\) uniformly by the critical equality,
the good tuples exhaust the first expectation in (EC7). The other
direct tuples have negligible total expected count.

For the passage to the whole configuration, fix \(m\ge0\). Give
each ordered direct \(r\)-tuple, \(r\ge m\), weight
\(f\,{\bf1}_{T(Z)\le t}\), with \(|f|\le1\) and the threshold
\(t\) both allowed to depend on the history and its first \(m\)
spaces. Let \(G_r(z)\) be the expectation of the sum of these
weights times \(z^{N-r}\), taking an empty sum as zero. The good
tuple computation gives
\[
       G_r(1)=\mu^r\mathbb E^*[f\Phi(t)]+o(1)
\]
uniformly in these choices, where the star uses the same history
and \(m\) independent draws. For \(0\le z\le1\),
\(|G'_r(z)-G_{r+1}(z)|\) is at most the second expectation in (EC7),
because extensions preserve the weight. Integrate back from one,
iterating \(l\) times. The remainder has limit superior at most
\(\mu^{m+l}/l!\) by the first part of (EC7). Hence
\(G_m(0)=e^{-\mu}\mu^m\mathbb E^*[f\Phi(t)]+o(1)\).

With high probability the whole configuration is direct by (EC7)
and tightness, and the same is true of the draws. Use symmetric
weights and thresholds, divide by \(m!\) and sum over bounded
\(m\), then let the cutoff tend to infinity. Taking \(t=+\infty\)
gives the total variation assertion. Replacing the model law for
locations by the actual law now costs \(o(1)\). Choose the threshold
and the sign of \(f\) separately on each history and configuration
to approach the absolute supremum. This proves (EC6) after removing
the regularity conditioning. The maximum drops precisely on the
empty configuration up to probability \(o(1)\), and that event
has positive limiting probability. \(\square\)

\subsection{A finite count congruence at every height}

A different feature is invisible at the Gaussian scale. On \emph{every}
six-dimensional affine slice of \(K\), the parity of the exact-eight
count is determined by the second pairing alone. In particular a
nonsingular polar form forces an odd count, regardless of the third
readings. There is a version for every exponent.

\begin{theorem}[Lowest count bit]\label{th:eight-digit}
Let \(j\ge2\) and put \(L=2^{j-1}\). In any affine \(m\)-space
\(W\subseteq K\), let \(N_j(W)\) count twists with rank zero and
exact two-primary group \((\mathbb Z/2^j)^2\). Write \(B\) for the
polar form of \(Q\) restricted to the direction space of \(W\). Then
\[
  2^{\max(0,\lceil(m-(2L-2))/L\rceil)}\mid N_j(W).
\]
At \(m=L(h+1)-2\), \(h\ge1\), one has the sharper formula
\[
       N_j(W)\equiv 2^{h-1}{\bf1}_{B\ {\rm nonsingular}}
                                         \pmod {2^h}.             \tag{EC8}
\]
In particular when \(n=4h+2\),
\[
 \Pr\big(v_2(Z_8)=h-1\big)\ \longrightarrow\
             \prod_{i\ge1}(1-2^{1-2i})=0.41942\ldots
\]
in the growing populations along that dimension sequence. Use
\(v_2(0)=+\infty\).

If \(Q\) has polar rank \(\rho\ge 2^j-2\), then
\[
                        N_j(K)\ge 2^{n-(2^j-2)} .               \tag{EC9}
\]
Indeed \emph{every coset} of a nonsingular \((2^j-2)\)-space has odd
count. One can choose this space on coordinate positions. Thus in
a typical cube every height from two through
\(\lfloor\log_2(\rho+2)\rfloor\) occurs simultaneously, with
\(\rho=n-O_{\Pr}(1)\). This is an existence conclusion for many
twists, not a Gaussian approximation at growing heights.
\end{theorem}

\paragraph{Proof.} By \hyperref[sec:overlap]{integral overlap reciprocity (OC1)},
\(S=a/4\bmod L\) is defined on \(K\) and reduces to \(Q\) modulo
two. We count exactly \(S=L/2\bmod L\), by the argument for (OC1)
at height \(j\). In affine coordinates on \(W\), the integral
squarefree expansion of \(S\) has coefficients of degree \(d\)
divisible by \(2^{\max(d-2,0)}\). Indeed before dividing by four
each difference of an integral character sum contributes a factor
two, including after any affine substitution.

Write \(C_i\) for the binary digit of \(S\) of weight
\(2^{i-2}\), \(2\le i\le j\). These are functions on the whole slice,
even when later lifting pairings are undefined. We claim that
\(C_i\) has degree at most \(D_i=2^{i-1}\). Its degree-\(D_i\)
part is the sum of products of \(2^{i-2}\) disjoint quadratic
edges of \(Q|_W\), counting each unordered matching once.

To see this take the coefficient of \(t^{2^{i-2}}\) in
\((1+t)^S\) over the binary Boolean ring modulo \(t^L\).
This gives the digit by binary expansion. Each bit of weight
\(2^v\) in the coefficient of a monomial \(x_J\) supplies a factor
\(1+x_J t^{2^v}\). We have \(|J|\le v+2\le2\cdot 2^v\), with
equality throughout only at \(v=0,\ |J|=2\). Thus attaining the
degree bound requires precisely the disjoint edges asserted.

The divisibility now agrees with the binary Ax--Katz bound for
the simultaneous equations \(C_2=\cdots=C_{j-1}=0,\ C_j=1\)
(\href{https://arxiv.org/pdf/2305.01304\#page=2}{Clark--Schauz, Theorem 1.1(b)}).
We give the count since the equality terms matter. Lift each
digit to its zero-one integer value by expanding the exclusive
sum of its monomials. Each nonempty selection of \(b\) distinct
monomials gives their product times \((-2)^{b-1}\), by expanding
the product of their signs. Use the integer indicator
\(C_j\prod_{i<j}(1-C_i)\), with \(i\) starting at two.
For a term choosing \(b_i\) monomials at digit \(i\), let \(u\)
be the number of uncovered coordinates. Its contribution after
summing has valuation
\[
  c=u+\sum_{b_i>0}(b_i-1),\qquad
  m\le u+\sum_i b_iD_i\le (2L-2)+Lc .
\]
This proves the divisibility. For (EC8) only equality with \(c=h-1\)
can contribute. It requires \(u=0\), every digit present, exactly
one monomial per lower digit and \(h\) at the top. They have full
degree, disjoint supports and cover all coordinates.

By the digit calculation we have to count perfect matchings of
quadratic edges with their edges grouped into one batch of each
size \(1,2,\ldots,2^{j-3}\) \emph{in powers of two} (empty list for
\(j=2\)) and \(h\) unordered batches of size \(L/2\). For each
matching the grouping count is odd. Indeed with \(b=L/2\) it is
\[
 \frac{(bh+b-1)!}{h!\,(b!)^h\prod_{a=0}^{j-3}(2^a)!}.
\]
The two valuations agree by \(v_2(t!)=t-s_2(t)\), with \(s_2\)
the binary digit sum, since \(s_2(bh+b-1)=s_2(h)+j-2\).
Consequently the remaining bit is the parity of perfect matchings,
equal to \(\det B\) over the binary field. In the determinant
expansion cycles longer than two cancel by reversal and diagonal
entries vanish. This proves (EC8).

The probability assertion uses the zero-nullity term of the
\hyperref[sec:origin]{polar law}.
To obtain (EC9), select a nonsingular principal minor of size
\(2^j-2\) by pivoting on a nonzero off-diagonal entry and repeating
on the alternating Schur complement. Applying (EC8) at \(h=1\)
on its cosets gives (EC9). In the prime basis the coset containing
zero therefore supplies a witness supported on at most \(2^j-2\)
primes plus a possible pivot. \(\square\)

\subsection{Counting by conductor}

There are two natural totals. Count each twist once, or count its
occurrences as a subproduct of different sampled products. For
\(\mathcal S=\mathcal P,\mathcal U_0\) respectively let
\((\delta,\alpha)=(1/384,1/4),(1/192,1/8)\). All sums here run over
squarefree \(d\le X\) supported on \(\mathcal S\). Define
\[
 c_z=\frac1{\Gamma(z\delta)}
 \prod_p (1-p^{-1})^{z\delta}
          (1+z{\bf1}_{p\in\mathcal S}/p),\qquad z=1,2
\]
in increasing prime order. Write \(E_8(d)\) for the exact-eight
rank-zero indicator of \(A^{(d)}\), and \(Z_8(d)=\sum_{b\mid d}E_8(b)\).

\begin{corollary}[Distinct twists and occurrences]\label{cor:eight-totals}
As \(X\to\infty\),
\[
 \sum_d E_8(d)\sim\alpha c_1 X(\log X)^{\delta-1},
 \qquad
 \sum_d Z_8(d)\sim\alpha c_2 X(\log X)^{2\delta-1}.             \tag{EC10}
\]
Thus the mean count per sampled product is asymptotic to
\(\alpha(c_2/c_1)(\log X)^\delta\). For the first total the conductor
cutoff is \(N(A)X^2\), since the primes are odd, good and the twist
is trivial at two. For the second it is a bound on the largest
conductor in the cube.
\end{corollary}

\paragraph{Proof.} With \(k\to\infty,\ k\le C\log\log X\), test the \emph{full}
product by the \hyperref[sec:growing]{uniform estimate (GR8)}
using one block of all \(k\) primes. For each of heights one through
three take the last one, two or three primes respectively as active,
starting at height two for \(\mathcal P\). With high probability the
last three satisfy \(\log p\ge k^{12}\) by the size cut above.
Impose those individual cutoffs and apply (GR8) with the original
denominator. The sign of each test multiplied by its availability
has mean \(o(1)\). Hence each test halves the mass still available
up to \(o(1)\), giving \(\mathbb E E_8(d)=\alpha+o(1)\).
For the second total use (EC2)--(EC3) and boundedness to get
\(\mathbb E[Z_8(d)/2^k]=\alpha+o(1)\) at each such \(k\).

Here are details on the normalizations. For \(w(d)=z^{\omega(d)}\)
on this support and zero elsewhere,
\[
           \sum_{d\le X} w(d)\sim c_z X(\log X)^{z\delta-1}.
\]
For \(z=1\) compare \href{https://arxiv.org/pdf/1508.02095\#page=6}{Bella\"iche--Soundararajan, Theorem 6}
with trivial group. To cover both weights directly, put \(b=z\delta\).
The fixed-field prime theorem with its integrable error gives
convergence of the product for \(c_z\) to a positive constant
by partial summation of \(({\bf1}_{p\in\mathcal S}-\delta)/p\).
Factoring out \(\zeta(1+s)^b\) therefore gives
\(\sum w(d)d^{-1-s}\sim c_z\Gamma(b)s^{-b}\) as \(s\downarrow0\).
It follows that \(H(X)=\sum_{d\le X}w(d)/d\sim(c_z/b)(\log X)^b\).
Indeed give \(t=\log d/\log X\) probability proportional to
\(w(d)e^{-t}/d\). The moments of \(e^{-t}\) tend to
\((1+l)^{-b}\) at each integer order \(l\), those from the density
\(t^{b-1}e^{-t}/\Gamma(b)\) on \(t>0\). Polynomial approximation
on \([0,1]\) gives convergence, so one can integrate
\(e^t{\bf1}_{t\le1}\) since the limit has no atom at one.

Now distinguish a prime in the sum weighted by \(\log d\). This gives
\[
 \sum_{d\le X} w(d)\log d=
 z\sum_{a\le X}w(a)
       \sum_{\substack{p\le X/a,\ p\in\mathcal S\\p\nmid a}}\log p
                       \sim b X H(X).
\]
For \(a\le X^{1-\epsilon}\) the inner sum is uniformly
\((\delta+o(1))X/a\), since omissions cost at most \(\log a\).
The rest costs \(O(X(H(X)-H(X^{1-\epsilon})))\). Let
\(\epsilon\downarrow0\) and use partial summation to remove the log.
Finally under either weight \(k\sim b\log\log X\) in probability.
As in the \hyperref[sec:growing]{product bound (EC2)},
the large-product upper bound after weighting is proportional to
the Poisson weights at \(k-1\) with mean \(b\log\log X+O(1)\)
times \(X(\log X)^{b-1}\). Products below \(\sqrt X\) contribute
\(O(\sqrt X\log X)\) by the divisor bound. Weighting leaves the
conditional law at each \(k\) unchanged. This proves (EC10).
\(\square\)

\subsection{The full count law on six-dimensional subspaces}

\begin{corollary}[Odd binomial counts]\label{cor:eight-odd}
Inside a sampled growing cube, list the six-dimensional linear
subspaces \(U\) of \(K\) with nonsingular restricted polar form.
Separate them by \(b=|(U\cap Z)\setminus\{0\}|\), either 35 or 27.
For each type the fraction of these spaces with \(N_3(U)=l\)
converges in probability to
\[
             \begin{cases}
                2^{1-b}\binom bl & l\ \text{odd},\\
                0               & l\ \text{even}.
             \end{cases}                                      \tag{EC11}
\]
In particular every possible odd count of each type occurs with
high probability in a single cube. All directions including ones
with overlapping prime supports are counted.
\end{corollary}

\paragraph{Proof.} Fix a regular history. First take such a space with
minimum tail weight at least three. By the prescription argument
before (EC5), the third table on its \(b\) points is uniform up to
\(O(\exp(-c n^6))\) in total variation on a translate of the
restrictions of zero-constant cubics. Every such cubic has even
weight there. Multiply by \(1+Q|_U\) and sum over the binary
six-space, where every monomial of degree at most five sums to zero.

There is only one dependency. Extend a relation on the \(b\)
points by zero elsewhere and choose its value at the origin so
it kills constants too. As a function on the full six-space
it is orthogonal to all cubics, hence is quadratic of degree at
most two. Indeed all quadratics are orthogonal by the same
degree bound and the dimensions add to \(22+42=64\). This
quadratic \(R\) satisfies \(qR=0\) for \(q=Q|_U\). To see directly
that \(R\) is a multiple of \(1+q\), use symplectic coordinates
where the top part of \(q\) is the sum of three disjoint edges.
In degree four of \(qR\), a cross edge of \(R\) times the third
disjoint edge can occur only once. Thus all cross coefficients
vanish. The three parallel coefficients agree by comparing each
pair of whole edges. Subtract the corresponding multiple of
\(1+q\). A remaining linear term would give a nonzero cubic term
against a disjoint edge, and a remaining constant must vanish too.
This gives codimension one. By (EC8) the translate is exactly the
odd tables. Thus a single such space has the law in (EC11) up to
the stated error.

Both types have proportions bounded below among all six-spaces.
For a random ordered basis the six singleton and fifteen polar
entries are jointly asymptotically uniform. At step \(i\) exclude
a span meeting the ambient radical nontrivially, at exponentially
small cost by the rank bound. Prescribing pairings with the previous
vectors cuts an affine slice of codimension \(i-1\). On it the
remaining quadratic has rank at least \(n/3-2(i-1)\), so its
value is balanced up to exponentially small error. On a
nonsingular six-space the sign sum has absolute value eight by
squaring, giving the two stated sizes. Both occur by adding
linear forms to the sum of three disjoint edges, for instance
zero or the sum of both variables of the first edge.

Two independent uniform spaces of either specified type are in
direct sum with no nonzero word of tail weight at most two in
that sum except with probability \(2^{-n+O_C(\log n)}\). This
follows by counting the short words for two unrestricted random
bases and then conditioning on the types. On a good pair the
two cubic restrictions can be prescribed independently by
projection. The preceding calculation therefore gives conditional
variance \(2^{-n+O_C(\log n)}\) or smaller for each empirical
frequency. This proves (EC11) on removing the regularity cuts.
\(\square\)

\subsection{Reproduction and limits}

Run \texttt{check\_eight\_count.py}
with Python 3.10 or later and assertions enabled. It enumerates the
maximal paired column spaces in even lengths two through eight
(counts \(1,3,15,105\)) and tests all 10,368 mixed-column choices
for three disjoint bases in four rows. Exactly 2,592 survive.

There is also a finite control with a nonzero carry. For
\(Q=x_1x_2+x_3x_4\), the 16,384 zero-constant cubic coefficient
lists give each of 512 third tables on the ten zeros exactly 32
times. The count histogram is \(32\binom9i\). For \(Q=0\) instead,
every cubic has even weight on the sixteen points. Independent
fair point bits off the origin would give the wrong answer. The
checker also computes the four limiting even moments above.
It checks the parity assertion for all 32,768 polar tables in six
variables with two different lifts each, including 13,888 nonsingular
tables. Exact convolutions on disjoint edges test (EC8) on 72 more
models through height seven, with both singular and nonsingular
polar forms. All 64 linear shifts of the six-variable symplectic
example have restriction rank 34 on 35 points or 26 on 27 points
and odd carry. These are finite algebra checks. They do not sample primes, prove
the cancellations or give a local limit law for individual counts.

\subsection{Two marked primes on the same cube}\label{sec:two-marks}

Fix two distinct primes \(a,b\) and vary a common multiplier \(x\).
The twists by \(ax\) and \(bx\) share every quadratic coefficient
in their second pairing tables. Does knowing where one twist stops
help predict where the other stops?

There are two experiments. We can fix \(a,b\) in advance and sample
one product \(x\), or choose the marks at random in a larger cube
and keep the tables on all its subproducts. In the first experiment
the stopping probabilities factor once three primes move. In the
second, the shared quadratic part is visible even in the limiting
law. In both experiments adding the twists by \(x\) and \(abx\)
reveals a four-way constraint.

Use \(A=[1,-1,1,-9,-8]^{(-17447)}\) and
\hyperref[sec:origin]{the first-zero population}
\(\mathcal P\). Its primes are one modulo eight, nonzero squares
at \(431,73,79,239,743\), with \(X^3-X-8\) irreducible modulo the
prime and first lifting bit zero. Write \(A_m=A^{(m)}\). On this
plane use three outcomes for a product \(m\).

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccc@{}}\toprule
Outcome  &  Pairing test  &  Arithmetic meaning\\\midrule
4  &  \(B_2(m)=1\)  &  Rank zero and exact \((\mathbb Z/4)^2\)\\
8  &  \(B_2(m)=0,\ B_3(m)=1\)  &  Rank zero and exact \((\mathbb Z/8)^2\)\\
\(16+\)  &  Both zero  &  The whole plane lifts to 16-Selmer\\
\bottomrule\end{tabular}\end{center}

The entries in the last column follow from the
\hyperref[sec:counting]{radical criterion}. The groups shown are
the two-primary Tate--Shafarevich groups. Positive rank is possible
in the last row. All samples below are uniform
on squarefree products up to \(X\) with the specified number of
prime factors, \(L=\log\log X\), and fixed \(C>0\).

\subsubsection{Two fixed primes and one common twist}

\begin{theorem}[Simultaneous stopping at two fixed marks]\label{th:two-marks-fixed}
Fix distinct \(a,b\in\mathcal P\). Draw \(m\le X\) with \(k\)
prime factors in \(\mathcal P\) outside \(\{a,b\}\). For
\(3\le k\le CL\) the limiting frequencies for \(am,bm\) are

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccc@{}}\toprule
\(am\) down, \(bm\) across  &  4  &  8  &  \(16+\)\\\midrule
4  &  \(1/4\)  &  \(1/8\)  &  \(1/8\)\\
8  &  \(1/8\)  &  \(1/16\)  &  \(1/16\)\\
\(16+\)  &  \(1/8\)  &  \(1/16\)  &  \(1/16\)\\
\bottomrule\end{tabular}\end{center}

With only two moving primes the second bits are independent fair
bits in the limit. Together the two opposite outcomes
\((8,16+)\) and \((16+,8)\) have frequency \(1/8\). The argument does not determine the two
individual frequencies.

When \(k\to\infty\), the displayed frequencies also hold in
probability \emph{inside one sample}, replacing \(m\) by all
\(2^k\) divisors \(x\mid m\) and always using the same \(x\)
on both sides. Both limits also hold without prescribing \(k\) by
\hyperref[sec:extremes]{concentration of the prime count}
at \(L/384\). The fixed exclusions preserve concentration by
the lower construction there. For a common upper bound on the two conductors
\(T\), use \(X=\sqrt{T/N(A)}/\max(a,b)\).
\end{theorem}

\paragraph{Proof.}
We reduce the table to three cancellation estimates. The indicator
of outcome \(4\) is the second bit itself. On its zero set the
third sign separates \(8\) from \(16+\).

Use \(q_d(x)=B_2(dx)\), \(d=a,b\), and let \(s_d(x)\) be the
third sign \((-1)^{B_3(dx)}\) on \(q_d=0\), extended by zero.
By the \hyperref[sec:prime-pairings]{quadratic identity}
\[
 q_a(x)+q_b(x)=t_a+t_b+\sum_{p\mid x}\big(M_{ap}+M_{bp}\big),
 \qquad t_d=B_2(d),\quad M_{dp}=B_2(dp)+t_d+t_p .             \tag{TM1}
\]
The increment is a fair fixed-field bit on \(\mathcal P\) by
the difference law of Section~\ref{sec:secondpair}, proved in P14.
This is an affine function with multiplicative sign up to a constant.

On the full product the sign in (TM1) has mean \(o(1)\). For detail,
distinguish a prime with log weights as in the
\hyperref[sec:hidden]{product model}.
The fixed-field prime theorem cancels its sign conditionally on
the preceding draws whenever the completion range is at least
\(X^\epsilon\). Exclusions have log weight \(O_{a,b}(\log X)\).
The remaining boundary costs \(O_C(\epsilon+1/L)\). The model
applies also for fixed \(k\) by the same logarithmic weighting, reciprocal
draws and product lower bound, with two primes removed. On the
divisors the mean is exactly zero unless every prime has zero
increment, an event of probability \(o(1)\) as \(k\to\infty\).
Indeed the first \(k-1\) independent harmonic draws have both
colours with probabilities tending to \(1/2\), before conditioning
of probability bounded away from zero.

For every other required mean use the following tests.

\par\smallskip\noindent\textit{1.}\enspace For a second sign \((-1)^{q_d(x)}\) use two active primes of \(x\).
\par\smallskip\noindent\textit{2.}\enspace For a single third sign \(s_d(x)\) use three. To restrict also
   to \(q_{d'}(x)=0\) or \(1\), insert the corresponding test on
   (TM1), since \(q_d=0\) on the support. Its sign factors prime by
   prime and so is an allowed weight.
\par\smallskip\noindent\textit{3.}\enspace For \(s_a(x)s_b(x)\) use two active primes and the mixed
   difference below.

The first two estimates follow from the \hyperref[sec:growing]{one-block estimate (GR8)}
with \(d\) fixed in the inactive multiplier. To specify this
application, freeze the selected inactive primes and keep their
product times \(d\) in the common twisting variable. All primes
are admissible and none of the active or duplicated primes divide
this multiplier. It changes only the constants of the final first
forms, exactly as in the uniformity argument there. The additional
exclusions are fixed individual tests. Normalise using the
\(k\)-factor count outside \(a,b\), comparable to the unrestricted
count by \hyperref[sec:growing]{the lower construction}.
No probability of sampling either particular mark is divided out.

\paragraph{Why the product of two third signs needs only two moving primes.}

Take \(D=ab\) and \(z=ax\), using squareclasses so \(Dz=bx\).
Use the \hyperref[sec:sixteen]{mixed difference calculation}
with these data. Here is the specialization, including the shared
prime in \(z,D\). On the restriction of scalars from
\(\mathbb Q(\sqrt D)\) the first form is pulled back from
\(q_a+q_b\) by coordinate sum. When the bits agree the whole
space lifts and one can evaluate the second form on fixed preimages
of the plane basis. Denote the bit by \(c(z)\). When both bits vanish
it equals the sum of the two third bits. Thus
\[
 s_a(x)s_b(x)=\tfrac12\sum_{\epsilon=0,1}
       {\bf1}_{q_a=q_b}(-1)^{c(z)+\epsilon q_a(x)} .             \tag{TM2}
\]
The terms on the right cancel when both second bits are one.
\hyperref[sec:overlap]{Overlap reciprocity}
applies at \(a,b\), where the local cohomology vanishes.
In particular we retain the local first-form correction there.
\href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
assumes local triviality at the excluded places. The extra local
calculation is necessary for these products.

Write \(p,q\) for the active primes with dyadic scales \(P\le R\).
Apply Cauchy--Schwarz separately for each \(\epsilon\), duplicating
\(p\) by \(p'\). The two indicators are first-form tests. On
them the sum of the two \(c\)'s is a first form on the double
restriction with directions \(ab,pp'\), by the same comparison
at height two. The extra \(\epsilon\)-term uses the single
restriction for \(pp'\). For \(p\ne p'\) the two directions have
private inertias at \(a,p\), respectively. The commutator
\([[g_p,[g_a,h]],h']\) with dual plane evaluations as in the
mixed difference proof flips just the double sign. In particular
it fixes the two indicators, the extra term and eligibility.
The multiplier on the inactive primes again contributes only constants.
The fields have bounded degree and log discriminant
\(O_{a,b}(1+\log P)\). Killing inertia at \(p\) kills the reversing
element. These are precisely the inputs of the faithful quotient
estimate in that proof. It saves \(\exp(-c\sqrt{\log P})\)
relatively after decreasing \(c>0\), including the diagonal.
No relative size bound on the inactive factors is used.

\paragraph{Passing from signs to simultaneous counts.}

For the full product take the last two or three primes as needed.
When \(k\to\infty\) the last half all have \(\log p\ge k^{12}\)
with high probability by \hyperref[sec:sixteen]{the size cut}.
For bounded \(k\) one may instead impose \(\log p\ge L^2\) on
every prime at cost \(o(1)\) by the same size bound (GR4).
The preceding estimates beat the polynomial box costs in both
ranges. Thus \(q_a,q_b\) have three vanishing nonconstant sign
means in the limit. On their joint zero set we have cancellation
for the product of the third signs and also for each separately
when three primes move. Fourier inversion gives the table and
the two-prime assertion.

For the empirical version take the second moment of each sign
average over divisors. Two independent uniform subsets \(x,y\)
of the \(k\) positions have at least three positions in
\(x\setminus y\) in the last half except with probability
\(\exp(-\Omega(k))\). Fix the subsets, use those private positions
in the preceding estimates for \(x\), and freeze the whole test
on \(y\). All size cuts are individual and the product constraint
still ranges over the original \(k\) primes. This gives \(o(1)\)
second moments for the three kinds of tests. Equation (TM1) was
handled directly. This proves convergence in probability of the
joint empirical frequencies. \(\square\)

For \(a=19417,b=2393\) the two first triples on the cycle are
\(000,001\) by the arithmetic checks in Section~\ref{par:cyclepair}.
Both first bits on our plane vanish. With only one moving prime
the \hyperref[sec:saving]{comparison of two fixed multipliers}
has different hypotheses and leaves the common third sign undetermined.
Here the averaging takes place over products of primes.

\subsubsection{Keeping the original and doubly marked twists too}

For \(3\le k\le CL\) and fixed \(a,b\) the law extends to \emph{all four} twists
\(x,ax,bx,abx\). Write \(c=M_{ab}\), and use the same sampling,
with \(x=m\) or all divisors of \(m\) in the growing case.
The second bits are uniform in the limit subject to sum \(c\).
At positions with second bit zero, the third bits are independent fair bits
in the limit. All four groups therefore have type \((8,8)\)
with frequency \(1/128\) if \(c=0\). This is impossible if \(c=1\).

Here are details. Put \(L_d(x)=\sum_{p\mid x}M_{dp}\) for \(d=a,b\).
The four second bits are determined by \(B_2(x),L_a(x),L_b(x)\)
and the three fixed second bits of the nonidentity multipliers.
The two increments at a moving prime are jointly uniform by the
\hyperref[sec:prime-pairings]{fixed-multiplier calculation}.
Use the logarithmic weighting argument on each nonempty sum of increments.
With either or both increment tests inserted, the common second
sign still cancels by the two-position estimate. This proves the
second-bit assertion. To impose the pattern in a nonempty third
character it suffices to impose the two increments and the zero at
one selected face. In sign notation each increment test factors over the primes.

One and two selected faces are covered by the proof above. For
two, replace \(ab\) in the mixed difference by the symmetric
difference of the two translating products. Either \(a\) or \(b\)
still supplies private inertia.

For three selected faces use the matrix difference in
Theorem~\ref{th:fieldcube} on the three elliptic factors at once,
starting with no fixed direction. The two test primes also split
on \(a,b\), so all three factors use the same test basis. On
one face the third sign extended by zero off second survival is
\(\cos(2\pi(L_{12}/2)/8)\) by the reading rule. Expand the
three cosines. Each frequency is odd. Partition by all three
first-form increments before each of two duplications. On the final
double restriction the three binary inputs coincide and the common
moving prime has the same first-form increment in all three
pairings by additivity. Thus it occurs an odd number of times.
The same commutator reverses the resulting sign. The estimates
of (GR8) apply, including the private-position argument for divisors.
This needs no trace hypothesis on the square.

Four selected faces require \(c=0\). Conversely when \(c=0\)
the second-bit law just proved supplies a translate with all
four second bits zero. This proves (T) for the fixed square.
Theorem~\ref{th:fieldcube} gives the whole third table on that
event, including the divisor assertion. In particular the degree-two term of (T1) reads
the sum of the four third bits as a first pairing on the double
restriction, with exact minimum governing degree \(3\,145\,728\).

\subsubsection{Two random marks and the entire tables}

Sample \(k+2\) primes from \(\mathcal P\) with product at most \(X\),
mark a uniform ordered pair \(a,b\) and randomly order the remaining
\(k\) primes. Here \(k\to\infty\), \(k\le CL\). Use one common order
on all four faces \(d=1,a,b,ab\). Regard \(x\) as both a binary
vector and the corresponding subproduct. Write
\[
 q_d(x)=t_d+P(x)+\ell_d(x),\qquad
 P(x)=\sum_{i<j} M_{p_ip_j}x_ix_j,\qquad t_d=B_2(d).
\]
Then \(\ell_1=\sum_i t_{p_i}x_i\) and
\[
 \ell_a=\ell_1+M_a,\quad \ell_b=\ell_1+M_b,\quad
 \ell_{ab}=\ell_1+M_a+M_b,\qquad
 M_d(x)=\sum_i M_{dp_i}x_i\quad(d=a,b).                         \tag{TM3}
\]
In particular the sum of the four face values at \emph{every} \(x\)
is the one bit \(c=M_{ab}\).

\begin{theorem}[Two marked tables]\label{th:two-marks-tables}
Choose any two distinct faces among \(a,b,ab\). Jointly with the
numerical values of the marks, the law of the two tables differs
by \(o(1)\) in total variation from the following experiment.

\par\smallskip\noindent\(\bullet\)\enspace Keep the actual marks and constants.
\par\smallskip\noindent\(\bullet\)\enspace Draw one uniform alternating matrix for \(P\).
\par\smallskip\noindent\(\bullet\)\enspace Given \(P\), draw two independent uniform linear terms.

One may also reveal the unordered set of remaining primes up to
\(Y=\exp(D_*(\log k)^2)\) for sufficiently large fixed \(D_*\),
without their positions. The error is averaged over the revealed data.
It gives no uniform estimate for two prescribed small primes.

The total variation distance from two independent quadratic tables
with the same constants is \(1-2^{-\binom{k}{2}}+o(1)\). Indeed the common-matrix
law conditions the independent model on equality of the matrices.
There are \(2k+\binom k2\) fresh bits in the joint model. A third
translated face would reveal the original linear term by (TM3).
No uniform law for that term in the original prime coordinates
is presumed.
\end{theorem}

\paragraph{Proof.} We replace both rows at once. Applying the
\hyperref[sec:origin]{one-mark law}
twice would not justify conditioning on the other mark.

Use the core of primes at most \(Y\), of size \(m=O_C(\log\log k)\)
with high probability. Both marks are outside it with high
probability. We may impose \(ab\le\sqrt X\) at cost \(O(1/k)\)
by averaging \(\log(ab)\). Replace simultaneously

\par\smallskip\noindent\(\bullet\)\enspace the unmarked outside-to-outside polar entries,
\par\smallskip\noindent\(\bullet\)\enspace the two polar rows from \(a,b\) to the unmarked outside primes,

by fresh independent fair bits, keeping all other polar entries,
the marks, the core identities and \emph{all} singleton bits. For this
step keep the positions too. Order by size and perform the
\hyperref[sec:origin]{decreasing row expansion}
on unmarked rows, putting both marked entries incident to \(q\)
in row \(q\) even if the marks exceed \(q\).

If a character uses a fresh unmarked edge, free its largest
smaller endpoint and \(q\). Freeze both marks. The marked entries
in the character depend only on \(q\), and the earlier rows omit
\(q\). If it uses only fresh marked entries and retained entries,
free \(q\) and \emph{one used mark}. Freeze the other mark. Even
the character using both marks leaves the other edge as a weight
in \(q\) alone. For arbitrary tests of the revealed data, split
by the singleton bit at \(q\) before taking this estimate. Then
the earlier rows, revealed mark values and remaining singleton
list are a weight in the other free endpoint. In each case the
edge sign has the \hyperref[sec:growing]{two-position bound (GR5)}.
Relative to one mark, the Walsh count per row grows by at most
a factor two and the position choices cost at most an extra
polynomial in \(k\). The lower cut on outside positions and
sufficiently large \(D_*\) absorb these costs as in the one-mark
proof.

Given the retained information, (TM3) turns the two fresh rows
into either requested pair of linear terms on the outside
coordinates by an invertible binary map and translation. We
can now forget the unmarked outside singleton values. Conditional
on the two marks, the unmarked sample has cutoff \(X'=X/(ab)\)
and avoids the marks. The omissions can be dropped at \(o(1)\)
cost uniformly by the \hyperref[sec:origin]{product cutoff} argument,
applied once per mark. The core-to-outside column argument there
is unchanged. It uses only unmarked polar entries and independent
linear coins. There remain prescribed internal core edges and
two linear bits per core vertex hidden on a uniform injection.
Two injections meeting in \(i\) vertices have likelihood second
moment at most \(2^{2i+\binom i2}\) and probability at most
\((2m^2/k)^i\) of at least \(i\) meetings. The sum over positive
\(i\) tends to zero. This proves the assertion. \(\square\)

\subsubsection{What happens if both marks must be present?}

The \(ab\) face alone has the one-mark uniform law, with its own
constant. Alternatively on the full \(a\)-face, keeping \(b\)
as a visible coordinate, one sees the \(a\) and \(ab\) tables.
Their difference is an affine function with uniform linear part
in the comparison. Two such full faces for \(a\) and \(b\) agree
identically on their overlap. At \(k\) free positions, the
unmarked singleton list can be recovered from these two full faces
since they include all three nonempty translations. The distinction
between seeing the overlap and omitting it matters.

\subsubsection{A bound on the number of marks}

The same proof works with \(s\le(1-\epsilon)\log_2 k\) uniform
ordered marks in a \(k+s\) sample, observing the \(s\) single-mark
tables, each on the same \(k\) remaining primes. More generally
one may take any invertible binary combinations of the marks as
the translating products. In fact the marked rows receive exactly
that invertible linear change with a common translation by
\(\ell_1\). The probability of a core mark is \(O(sm/k)+o(1)\),
and the product cutoff costs \(O(s/k)\). Average over the ordered
mark positions instead of summing over them. For each fixed
choice the row expansion costs an extra \(2^s\), still polynomial,
and the two-position bound uses a single free mark. The completion
and column estimates use only the \(m\) core rows since the
additional linear coins are already fresh. Finally the overlap
cost becomes \(2^{si+\binom i2}\), still summable against the
same meeting probabilities. The assertion holds for fixed
choices of the invertible combinations or choices depending only
on the revealed marks and core.

The leading constant one is sharp \emph{with the core identities
revealed} if \(k/L\) stays bounded away from zero. For
\(s=\lceil(1+\epsilon)\log_2 k\rceil\) the core is nonempty
with high probability by the \hyperref[sec:hidden]{core model}.
Use, for example, its smallest prime. All \(s\) linear values
there are computable from the revealed primes and must occur
as one column of the tables. The reference probability is at
most \(k2^{-s}=o(1)\). This proves distance tending to one.

\subsubsection{Four faces at the same subproduct}

\begin{corollary}[A four-way dependence]\label{cor:two-marks-four}
In the random two-mark sample, up to \(o_{\Pr}(1)\) in empirical
frequencies over the same \(x\), use the following experiment.

\par\smallskip\noindent\textit{1.}\enspace Choose four second bits uniformly with sum \(c=M_{ab}\).
\par\smallskip\noindent\textit{2.}\enspace On their zero positions draw independent fair third bits.

In particular any two or three distinct faces have the product
outcome law with weights \(1/2,1/4,1/4\). The fraction giving
\emph{four} exact eight groups is
\[
                        {\bf1}_{c=0}/128+o_{\Pr}(1).             \tag{TM4}
\]
For \(c=1\) simultaneous survival of all four second tests is
impossible for every \(x\). The bit \(c\) itself is asymptotically
fair before the marks are revealed, by the polar law. Thus the
average in (TM4) is \(1/256+o(1)\), even though this value is
atypical in a single cube.
\end{corollary}

\paragraph{Proof.} By the \hyperref[sec:origin]{original polar law}
the unmarked polar rank is \(k-O_{\Pr}(1)\) and \(M_a,M_b\)
are independent as linear forms with high probability. Fixing
their two values cuts an affine slice of codimension two. The
polar rank drops by at most four, so \(q_1\) is balanced on each
slice up to \(o_{\Pr}(1)\) by the quadratic sign sum. This proves
step 1 by (TM3), without knowing the law of \(\ell_1\).

Use the \hyperref[sec:counting]{regular history and sign tests}
on the entire \(k+2\) sample, fixing the ordered positions of the
marks independently of the primes. Both positions lie in the
tail with high probability. Given the history, fix a second-bit
pattern and take any nonempty subset of its surviving positions.
Average the sign of the sum of those third bits over \(x\),
multiplying by the pattern indicator and normalising by \(2^k\).
In its second moment discard pairs \(x,y\) with fewer than three
unmarked tail coordinates in \(x\setminus y\). They cost
\(\exp(-\Omega(k))\) by the binomial tail. On every other pair
the character is detected by a distinct tail triple.

Indeed for an odd number of chosen faces use three private
coordinates. For two faces use a mark distinguishing them and
two private coordinates. For four faces use \emph{both marks and
one private coordinate}. In each case the triple monomial sums
to one on the selected points above \(x\) and to zero above
\(y\). Step 2 follows by the sign estimate and Fourier inversion.
This argument uses actual subproducts on the common coordinates,
without a change of basis. \(\square\)

\subsubsection{How the four separate counts fluctuate}

There is more independence in counts than in whole tables.
For a face \(d\) put \(M_d^0=\#\{x:q_d(x)=0\}\), let \(Z_d\)
count its exact eight groups, and define
\[
 D_d=\frac{2M_d^0-2^k}{2^{k/2}},\qquad
 V_d=\frac{4Z_d-2^k}{2^{k/2}} .
\]
Here \(M_d^0\) is a number, while \(M_a,M_b\) in (TM3) are rows.

\begin{theorem}[Joint fluctuations at two marks]\label{th:two-marks-counts}
For the random marks, use the following limit along each parity
of \(k\). Draw the common polar nullity \(r\) by the
\hyperref[sec:origin]{alternating law (OR10)}
in that parity. On \(\mathbb F_2^r\) draw three independent
uniform vectors \(u_1,u_a,u_b\), and set \(u_{ab}=u_1+u_a+u_b\).
With fresh independent uniform signs \(\sigma_d\) and independent
standard normals \(G_d\) use
\[
                D_d^*=2^{r/2}\sigma_d{\bf1}_{u_d=0},\qquad
                V_d^*=D_d^*+\sqrt2\,G_d.                        \tag{TM5}
\]
The joint limit of the four pairs \((D_d,V_d)\) is (TM5).
In particular, exactly three nonzero quadratic imbalances are
impossible, and conditional on \(r\) the chance all four are
nonzero tends to \(2^{-3r}\). For two faces the shifts are
independent given \(r\), but their magnitudes retain the same
random scale. These assertions also hold in averaged conditional
law given the two numerical marks, using total variation for the
discrete variables and bounded continuous tests for the joint
limit.
\end{theorem}

\paragraph{Proof.} First randomise only the unmarked basis.

Here count invariance permits a change of basis on the \(k\)
unmarked coordinates. After a common uniform invertible change,
the four tables have, up to \(o(1)\) in total variation, the
following joint model with the actual marks. Use uniform \(P\),
three independent uniform linear terms \(\ell_1,\ell_a,\ell_b\)
independent of \(P\), and recover \(\ell_{ab}\) by (TM3).
Keep all four actual constants.

To check the extra linear term, stop after the outside replacement
in the two-mark proof. The two outside polar rows from the marks
are fresh, even retaining the original singleton list, the whole
core and the entries touching the core. On the \(d'=k-m\)
unmarked outside coordinates use the
\hyperref[sec:origin]{stabiliser estimate (OR8)--(OR9)}
with external matrix the core rows. Its rank is at most
\(m=O_C(\log\log k)\). The preliminary random basis fixing these
rows erases the outside singleton list in total variation since
the bound is \(O((d')^2 2^{m-d'}+(d')^5 2^{2(m-d')})\).
The independent uniform marked polar rows stay independent
uniform under this operation. Forget the old singleton list.
The core column calculation now applies as before. Hiding the
injection costs \(2^{3i+\binom i2}\) at \(i\) coincidences,
still negligible after weighting. The final uniform basis change
absorbs the preliminary one, and preserves the reference
distribution of a uniform quadratic and two independent linear
differences. This proves the model for counts. We never apply a
separate basis change on each face.

\paragraph{The discrete part.}

Conditional on the common polar matrix, split off its radical
of dimension \(r\). The linear restrictions of \(q_d+t_d\)
there have the law of the four \(u_d\) in (TM5), since adding
the same linear function on the radical to all four preserves
the relation. A nonzero restriction gives zero imbalance.
Otherwise the normalized imbalance is \(2^{r/2}\) times a sign.

On the symplectic complement of dimension \(l=k-r\), choose a
fixed quadratic refinement \(q\) and represent linear shifts by
pairing against vectors \(v_d\). Given the radical data the vectors
\(v_1,v_a,v_b\) are independent uniform with
\(v_{ab}=v_1+v_a+v_b\). Completing the square gives the signs
\((-1)^{q(v_d)}\) up to a common fixed sign and the constants.
Any three of the vectors are independent, with individual sign
mean of absolute value \(2^{-l/2}\). For the product of all four
the exponent reduces to the symplectic pairing of
\(v_1+v_a,v_1+v_b\), two independent uniform vectors, giving
mean \(2^{-l}\). Fourier inversion and tightness of \(r\) give
the asserted independent limiting signs. The impossibility of
exactly three nonzero imbalances in fact follows directly by
restriction to the radical for any sample.

\paragraph{The continuous part.}

On a regular history take the four disjoint subsets of the zeros
of the full quadratic given by the four mark patterns. Their
sizes are \(M_d^0\sim2^{k-1}\), since deleting two positions
reduces the polar rank by at most four. The
\hyperref[sec:counting]{selected-subset moments}
therefore give independent standard normal limits for
\((2Z_d-M_d^0)/\sqrt{M_d^0}\), conditionally on the history.
The desired normalisation follows from
\[
              V_d=D_d+2\sqrt{M_d^0/2^k}\,
                         (2Z_d-M_d^0)/\sqrt{M_d^0}.
\]

We give the extra argument for revealing the two prime values.
Use the moment proof with no prescribed third readings. Against
any bounded function of both marks the pure triple cancellation
still holds, since at least one of the three active positions is
omitted by the function. In the mixed cancellation use only late
pairs \emph{neither of which is marked}. In the three disjoint bases
argument choose the bases among unmarked late columns. This costs
only two more exceptional positions in the count below equality.
At equality all tail columns, including marked ones, still belong
to the paired space by the pure triple test. The mixed test with
two unmarked bases then forces pairing on every small column as
before. Use histories where both marks are in the tail.

For each fixed history and tuple of rows, take the bounded test
of the marks to be the sign of the conditional character mean
given the marks and that history. Thus the absolute error for a
detected tuple, \emph{averaged} over the marks given the history,
has the same exponential bound after dividing by the history
mass. There is no division by the mass of a particular large prime.
Sum by the triangle inequality over the moment expansion. The
conditional mixed moments therefore converge in probability
to the Gaussian ones on regular histories with the marks revealed.
By the subsequence criterion and normal moment determinacy the
conditional laws converge weakly in probability. Boundedness
gives the averaged assertion. Combining with the discrete
calculation is legitimate since the imbalances are measurable
from the history and mark positions. \(\square\)

\subsubsection{Computing the mixed bit over a quadratic field}

The comparison in the proof of Theorem~\ref{th:pairlaw} also gives
a test on a single field. It needs two classes with independent
traces. There is no need to find rational four-coverings.

\begin{lemma}[A trace basis for a difference of second pairings]\label{lem:tracebit}
Let \(K=\mathbb Q(\sqrt u)\), with involution \(\sigma\), and
let \(B/\mathbb Q\) be an elliptic curve with \(B(K)[2]=0\).
Suppose \(B,B^{(u)}\) have the same binary Selmer plane \(S\)
under the identification of their two-torsion, and
\(\operatorname{Sel}_2(B/K)^\sigma=\operatorname{res}S\).
Suppose the first form for \(B\) vanishes. If \(X,Y\) in
\(\operatorname{Sel}_2(B/K)\) trace to a basis of \(S\), the first
form for \(B^{(u)}\) also vanishes and
\[
  B_{1,K}(X,Y)=B_{2,\mathbb Q}(B)+B_{2,\mathbb Q}(B^{(u)}).
\]
On the right the two entries are bits.
\end{lemma}

\paragraph{Proof.}
On two-torsion the two traces agree. For either twist the first
pairing on the traced basis is \(B_{1,K}(X,(1+\sigma)Y)\)
by adjunction \cite[Corollary 4.9]{IV-MSfield}. Restriction and norm
of points preserve the Kummer conditions. Thus both first forms vanish.

Lift the trace of \(X\) to four-Selmer on each rational curve.
Add their restrictions over \(K\), identifying the two curves there.
The doubles agree, so the sum is killed by two. It comes from a
unique binary Selmer class \(Z\) by the Kummer sequence and
\(B(K)[2]=0\). Under ordinary trace the first summand gives
its double and the second gives zero by anti-invariance.
Thus \(\operatorname{Tr}Z=\operatorname{Tr}X\), first in
four-Selmer and hence in binary Selmer. Now \(Z-X\) is invariant,
so it pairs to zero by the invariant hypothesis and
adjunction. Pair the sum with \(Y\) and apply adjunction to each
summand with its own sign. This gives exactly the two second
pairings by their definition. \(\square\)

\begin{corollary}[Four-way frequency at 19417 and 2393]\label{cor:two-marks-pair}
For \(a=19417,\ b=2393\) the mixed bit \(M_{ab}\) is zero.
In the fixed-mark sample of Theorem~\ref{th:two-marks-fixed}
the four twists by \(m,am,bm,abm\) simultaneously have rank zero
and two-primary group \((\mathbb Z/8)^2\) with limiting frequency
\(1/128\).
\end{corollary}

\paragraph{Proof.}
Use \(K=\mathbb Q(\sqrt b)\) with \(B=A,A_a\) in turn.
The local verification for (R) applies. In particular the original
places split, and at \(a,b\) the three-cycle or its square gives
zero local cohomology on two-torsion. Both first bits vanish. We retain all places in both symbol
products, including those above the other mark.
The following calculation gives first bit zero on a trace basis
over \(K\) in each case. Thus \(B_2(b)=B_2(1)=0\) and
\(B_2(ab)=B_2(a)=1\) by Lemma~\ref{lem:tracebit} and the point
and pencil calculations. Their sum is zero. The fixed-mark law
gives \(2^{-3}2^{-4}=1/128\).

Here is how to check the two bits, using the same conventions in higher degree.
Put \(I=417,\ J=17118\) and \(\phi^3-3I\phi+J=0\).
The model \(y^2=x^3-27Ix-27J\) is the curve of conductor 431
after completing the square, translating and scaling by 6.
Use Fisher's cubic invariants \(z_i=r_i+s_i\phi\)
\cite[\S2 and Theorem 3.1]{IV-FisherQuartic}. The three rows
\((r_i,s_i)\) in \texttt{check\_trace\_pairings.py} give quartics
\(g=kX^4+cX^2Z^2+lXZ^3+eZ^4\) by
\[
 k=3s_i/4,\quad c=-r_i/(2s_i),\quad
 e=(I-c^2)/(12k),\quad l^2=(6cI-8c^3-J)/(27k).
\]
The program checks both invariants and \(z_1z_2z_3=M^2\ne0\)
in \(K[\phi]\). For twist \(t\) use \(g(X,tZ)/t\).
Replacing \(\phi\) by \(t\phi\) leaves \(z_i\) unchanged.
The norms of the \(z_i\) to \(\mathbb Q(\phi)\) have valuation
parities \(10,01,11\) at the quadratic primes above \(73,239\).
These places split on adjoining \(K\), so the first two norm
classes stay independent upstairs. Multiplication of the cubic
invariants represents addition, hence restriction of trace gives
these norm classes and proves the basis test.

Write \(\gamma=[\phi^2](H_1z_2z_3/M)\) for Fisher's quadratic
form in (4)--(5). Evaluate \((tk_2,\gamma(X,Z))_v\) where
\(t g_1(X,Z)\) is a nonzero square. Indeed the twisted projection
at \((X,Z/t)\) is \(\gamma(X,Z)/t^2\).
Take \(M\) with positive constant coefficient at the first
real embedding in increasing root order. Both real products are positive.
The rational primes with negative product over the places above them are
\[
\begin{array}{c|l}
t& p\\\hline
-17447&7,17,179,239,311,467\\
-17447a&7,23,179,239,311,467 .
\end{array}
\]
The program checks local points on all three quartics at the real
places, above \(2,3,5,7\) and at the supports of the respective
nonzero coefficients and discriminants, including \(tk_2,\gamma\)
for the first quartic. Elsewhere good reduction and the Hasse bound
give a point avoiding the at most four points above the zeros of
\(\gamma\). Hensel lifting gives unit symbol arguments
\cite[Remark 3.3]{IV-FisherQuartic}. Both products are \(+1\).
\(\square\)

The ternary coefficients \(C(17447m)\) at \(m=a,b,ab\) are
\(120,0,168\), reproduced by the \texttt{--theta} option of
\texttt{check\_two\_marks.py}. The proof above uses no
leading-term formula.

\subsubsection{Finite checks for the two marks}

Run \texttt{check\_two\_marks.py}
with Python 3.10 or later and assertions enabled. It enumerates the
32,768 zero-constant quadratic tables on five variables. For each
of the three ways to retain two nonempty faces, all 4,096 signatures
(constants, common polar matrix and two linear terms) have eight
preimages. All three faces together recover the input. The counts
with zero, one, two or four nonzero imbalances are respectively
5,992, 1,344, 21,840 and 3,592.

The checker tests the two inertia differences on the double and
shorter permutation modules, the indicator expansion in (TM2) and
106 private-coordinate rank increments.
Removing triples containing both marks drops the four-face rank
from four to three. It checks all four-way probabilities in the
finite comparison and the symplectic sign products through
dimension six. These are finite binary checks. They do not sample primes.
The first triples and their changes on 28 pairs are tested by
\texttt{check\_selmer\_line.py} with \texttt{--pairings}. For the
obstruction at \(19417\) and the controls at \(15193,331217\) use
\texttt{check\_prime\_pairing.py}. The argument leaves open the
common third sign when only one prime moves.

\section{Every lifting history at fixed height}\label{sec:histories}

A third pairing is defined only where the second is zero.
An independent polynomial at each stage therefore loses part
of the problem. On the surviving set, an earlier coefficient can
contribute to a later bit through an integer carry. We first
recover the possible carries, then prove a probability law for
the bits that can actually be read.

The law holds on a subspace of logarithmic codimension. The
counts and the largest surviving spaces below concern the
entire cube. Finally we ask how many different histories one
sample contains. Through height four, for instance, the pattern
\(x_1+2x_2+4x_3\) prescribes four groups of type \((4,4)\),
two of type \((8,8)\) and one of type \((16,16)\). The remaining
vertex is the origin. With probability tending to one the same
sample contains this pattern and every other admissible history
on three directions.

\subsection{The experiment and the law}

Use \(A=[1,-1,1,-9,-8]^{(-17447)}\) and the \hyperref[lem:pointplane]{431 plane}.
Choose a uniform squarefree product up to \(X\) of \(k\) primes,
\(k\to\infty\), \(k\le C\log\log X\) with \(C\) fixed. The primes are
\(1\bmod8\), nonzero squares at \(431,73,79,239,743\), with
\(X^3-X-8\) irreducible. Use either this set or its subset on which
the first pairing is zero. In the first case take the kernel \(K\)
of the first bit and in the second take the whole space \(K\).
Write \(n=\dim K\), respectively \(k-1\) with high probability or
\(k\). An element \(x\) specifies the subproduct twisting \(A\).
Every point of \(K\) starts with the same residual plane lifting to
four-Selmer. Write \(Z_2=K\). At \(x\in Z_t\) the alternating
pairing has one bit \(B_t(x)\), with \(Z_{t+1}\) its zeros in \(Z_t\).
The origin survives indefinitely because its plane comes from points. The history through \(J\) consists
of the sets \(Z_2,\ldots,Z_{J+1}\), equivalently all bits where defined.

In dimension \(d\) choose independent coefficients in
\[
 S(x)=\sum_{\varnothing\ne I\subseteq[d]} s_I x_I
       \pmod {2^{J-1}},\qquad x_I=\prod_{i\in I}x_i,\qquad
 s_I\ \text{uniform in }2^{(|I|-2)_+}\mathbb Z/2^{J-1}.        \tag{UH1}
\]
Use ordinary integer arithmetic on zero-one coordinates. Put
\(Z_t=\{S=0\bmod 2^{t-2}\}\) and read \(B_t=S/2^{t-2}\bmod2\)
there. For example, at height four an earlier quadratic and cubic
give a carry on the surviving set, to which one adds a fresh quartic
of degree \emph{at most} four. Outside that set no fourth bit is observed.
This convention avoids choosing values for unavailable pairings.

\begin{theorem}[Universality at fixed height]\label{th:history-law}
Fix \(J\ge2\). In the basis of increasing prime positions, omit
the first colour-one pivot when needed, adding it to every other
colour-one position. Choose a subspace \(W\le K\) of codimension
\(o(n)\) such that every nonzero word uses at least \(J\) tail
positions, as defined below. The choice and its basis may depend
on the first colours and the size cuts. Then the \emph{joint history}
on \(W\) has total variation distance \(o(1)\) from (UH1) in
dimension \(\dim W\). This holds conditionally on those initial
data in mean, with the corresponding model for each dimension.
One can take codimension \(O_{C,J}(\log n)\), keeping every prime
available in some direction. One can also count by product alone,
using the observed prime count.

More precisely, at step \(3\le t\le J\), condition on the \emph{whole}
earlier history on \(K\) in addition to the initial data. On histories
of total probability \(1-o(1)\), choose any compatible weighted lift
\(S_0\) as in (UH1). On \(W\cap Z_t\) the next table is within
\(\exp(-k^{J+1})\) in total variation of
\[
    \left.\left(S_0/2^{t-2}+P_t\right)\right|_{W\cap Z_t}
       \bmod2,\qquad
    P_t\ \text{uniform of degree at most }t,\quad P_t(0)=0.    \tag{UH2}
\]
Here \(W\) may even be selected from the earlier history. One may
add to the conditioning the available step-\(t\) bits at \emph{all}
points of tail weight below \(t\), with the same typical-history
qualification. A prescription on a subset of \(W\cap Z_t\) has
model probability zero if inconsistent with (UH2), and otherwise
\(2^{-r}\), where \(r\) is the binary rank of the nonconstant
monomials through degree \(t\) evaluated there.
\end{theorem}

This extends the \hyperref[th:uniformcube]{uniform coefficients on fully surviving cubes}
to partial survival. It does not assert a fair joint law in the
original prime coordinates. Already a singleton at height two
involves the \hyperref[sec:spin]{individual spin problem}.

\subsection{How much of the carry is determined?}

By \hyperref[th:overlap-reciprocity]{integral overlap reciprocity (OC1)}
the arithmetic history has a lift of the form (UH1), without any
randomness assertion. Take \(S=a/4\). Each difference costs a
factor two before division by four. The origin contributes zero
at the precision used here. The coefficient divisibilities in (UH1)
are invariant under linear substitution. Indeed a parity has
integer coefficients divisible in degree \(b\) by \(2^{b-1}\),
by expanding the product of signs. Products and reduction
\(x_i^2=x_i\) give the assertion. Translation also works if a
constant is allowed. Uniform measure projects to uniform measure
under restriction to linear subspaces, by extension along a
linear projection. Conditional on the entire previous \emph{coefficient}
precision, (UH1) adds a fresh \(P_t\) at step \(t\). We must show
what survives when only earlier \emph{zeros} are known.

Write \(\mathcal B_s\) for the zero-constant Boolean polynomials
of degree at most \(s\). The polar rank below is that of
\(Q=S\bmod2\). A sufficient polar rank throughout the algebra argument
is \(8(2^J+J)\). We make no attempt to minimise it.

\begin{lemma}[Carry and fibre]\label{lem:history-carry}
Suppose the polar rank meets this bound. For \(3\le t\le J\)
the coset in (UH2) on \(Z_t\) is the same for all weighted lifts of
the earlier history. For \(2\le t\le J\), if a polynomial of degree
at most \(s\le t\) on \(Z_t\) vanishes outside the all-ones fibre
of \(b\le t\) coordinates, then on \(Z_t\) it equals the product
of those coordinates times a polynomial of degree at most \(s-b\).
A negative bound means zero. Here a polynomial on a subset means
a restriction.
\end{lemma}

\paragraph{Proof.} Set \(M=2^{t-2}\), \(D=2(M-1)\) and let
\(C_i=\binom S{2^{i-2}}\bmod2\) for \(2\le i<t\). These functions
are defined everywhere and give the binary digits by expansion of
\((1+z)^S\) over the binary field. Use nonnegative coefficient
representatives. The integral polynomial \(\binom S m\) has
coefficients in degree \(b\) divisible by \(2^{(b-2m)_+}\).
Indeed expand the binomial of a sum. For a monomial of degree
\(d\) with coefficient \(c\), selecting \(v\ge1\) copies contributes
\(\binom cv\), with valuation at least
\(d-2-v_2(v)\ge d-2v\). Equality at the largest possible degree
modulo two requires distinct disjoint quadratic terms, each taken
once. This is also the \hyperref[th:eight-digit]{matching calculation for the count bit}.

The graded algebra of Boolean degree is exterior. Take symplectic
coordinates for the polar form, with \(R\) pairs \(u_a,v_a\)
and possibly radical variables. Write \(\omega_m\) for the
elementary symmetric sum of degree \(m\) in the pairs \(u_av_a\).
The top of \(C_i\) is \(\omega_{2^{i-2}}\) in degree \(2^{i-1}\).
The indicator \(I=\prod_{i=2}^{t-1}(1+C_i)\) of \(Z_t\) has top
\(\omega_{M-1}\) in degree \(D\). The coefficient is odd because
the binary digits are distinct. These descriptions also apply
on a coordinate fibre, where the polar rank drops by at most \(2b\).

Here are the two exterior calculations we need. Fix the single
variables from the pairs with just one member present, and fix
the radical variables present. In the remaining \(N\) pairs the
basis in pair degree \(a\) is indexed by \(a\)-subsets. Multiplication
by \(\omega_m\) is the up-inclusion to \(a+m\). Use
\href{https://bpb-us-w2.wpmucdn.com/sites.udel.edu/dist/a/6387/files/2017/09/10.1007\_s10801-017-0791-1-187zi2i.pdf\#page=7}{Bier's basis, Plaza--Xiang, Theorem 8 and \S{}2.2}.
A basis vector is the sum of all \(a\)-sets containing a fixed
ballot set \(B=\{b_1<\cdots<b_h\}\), \(b_i\ge2i,\ h\le a\).
The same index at \(a+m\) gets multiplier
\(\binom{a-h+m}m\) by counting intermediate sets. For completeness
the basis follows by induction on \(N\). Below the middle, separate
sets containing the last point. Columns avoiding it give the
basis on the rows avoiding it, and columns using it give the
basis on the remaining rows. For \(N=2a\) the first block is
on \(N-1\) points at size \(a\). Complement those rows. Containment
becomes disjointness, the sum modulo two of the containment columns
over all subsets of \(B\). These are ballot, giving a triangular
change from size \(a-1\). This proves the middle step too, starting
at size zero. All degrees used here are below the middle or at it.
Indeed total degrees up to \(2D+2t\) suffice, and the number of
singles plus twice the target pair degree is at most that total,
less than the number of symplectic pairs even on the fibre.

The multiplier is odd exactly when \(a-h\) and \(m\) have disjoint
one-bits, by binary expansion. Thus in the degrees used here

\begin{itemize}
\item the kernel of multiplication by \(\omega_{M-1}\) is the sum
  of the images of the \(\omega_{2^{i-2}}\), \(2\le i<t\).
  A killed index has some such bit set in \(a-h\), so subtracting
  that bit gives its preimage.
\item the common kernel of those individual multipliers is the image
  of \(\omega_{M-1}\). Now all those bits are set.
\end{itemize}

Consequently any Boolean polynomial of degree at most \(s\le t\)
vanishing on \(Z_t\) is a sum \(\sum C_i L_i\) with
\(\deg L_i\le s-2^{i-1}\). Multiply by \(I\) and apply the first
kernel assertion to its leading term, then subtract the indicated
multiples and descend in degree. Dually any polynomial of degree
at most \(D+t\) supported on \(Z_t\) equals \(I L\) with
\(\deg L\le\deg(I L)-D\) for a nonzero product, by applying the
second assertion to its leading term. Both arguments work on a
fibre. For the fibre claim multiply the given polynomial by \(I\).
It is supported on the fibre even in the full cube, so factors as
the coordinate product times a polynomial on the remaining variables
of degree at most \(D+s-b\). That polynomial is supported on
the surviving part of the fibre. The dual assertion there proves
the claim. For \(t=2\) this is just Boolean factorization.

Finally let \(S'\) be another lift and \(E=S'-S\). It is even
everywhere and zero modulo \(M\) on \(Z_t\). For \(s=3,\ldots,t-1\)
suppose \(2^{s-2}\mid E\) everywhere. Then \(E/2^{s-2}\bmod2\)
has degree at most \(s\), by the coefficient divisibilities and
integer Boolean inversion. It vanishes on \(Z_t\). Use the first
assertion just proved and subtract from \(E\)
\[
                 2^{s-2}\sum_{i=2}^{t-1}
                     \binom S{2^{i-2}}\widetilde L_i .
\]
Tildes lift binary coefficients to integers. This subtraction
preserves the divisibilities by the binomial estimate. On \(Z_t\)
it is zero even modulo \(2M\), since the binomial is divisible
by \(2^{t-i}\) and a term can occur only for \(s>i\).
It raises the global divisibility by one step. At the end
\(E/M\bmod2\) is of degree at most \(t\), is zero at the origin
and gives the difference of the two proposed next bits on \(Z_t\).
This proves the lemma. \hfill\(\square\)

\subsection{From prime averages to a joint history}

Take \(L=\log\log X\) and \(\eta= (4J+16)(1+L/k)\log k\).
Call positions with \(\log\log p\le\eta\) small, the others tail.
Call positions past \(2\eta\) late. The initial data specify these
three ranges and the first colours in increasing order. As in the
\hyperref[sec:sixteen]{size cuts for the cubic},
all but \(O_{C,J}(\log k)\) positions are late, with a small pivot
when needed, except with probability \(o(1)\). Indeed the cutoffs
are \(o(L)\) and the harmonic sample has \(O_{C,J}(\log k)\)
expected positions below the second cut and \(\gg_J\log k\)
expected colour-one positions below the first cut in the two-colour
case. The bounded reweighting and single completion prime there
give the same conclusion here. A pivot permits identifying the
other \(n\) coordinates with \(K\). Tail weight always counts
nonpivot tail coordinates.

Write \(f_t(x)={\bf1}_{Z_t}(x)(-1)^{B_t(x)}\), extended by zero.
Fix initial data meeting the size cuts. For a set \(I\) of \(t\)
distinct tail positions with \(x_I=1\), the expectation of \(f_t(x)\)
times any product of bounded weights, each of modulus at most one
and omitting at least one active prime in \(I\), is at most
\(\exp(-c k^{2J+7})\) in absolute value. Include the initial data
indicator with the \emph{original} denominator. This is the
\hyperref[sec:growing]{one-block estimate (GR8)}
with minimum active log size \(e^\eta\). Pivot use is fixed on
the stratum. Individual colour and range tests are permitted for
\(t\ge2\). Weights missing the same prime combine into one.

At every step omit conditioning atoms of mass below
\(\exp(-k^{J+2})\). Their total mass is negligible even relative
to \(2^{-O(n^2)}\). Indeed (UH1) bounds the number of histories,
including any specified subtable of the current step, by
\(2^{O_J(k^J)}\) including the initial data. At step two, in
every nontrivial character of the off-diagonal tail coefficients
of \(Q\), choose a selected pair. Only evaluation at that pair
uses both primes. Thus these coefficients are jointly fair up
to exponentially small error conditional on the diagonal entries,
the pairs outside the tail block and the initial data. Use the
atom cut above and expand the indicators
on singletons and pairs. In particular the polar rank exceeds
\(n/3\) with high probability. Use the alternating matrix count
in the \hyperref[prop:sixteen-joint]{joint restriction proof}.
An \(o(n)\)-codimension restriction loses at most \(o(n)\) rank.

Fix a whole earlier history with this rank. For a sum of evaluations
on \(Z_t\) write \(\lambda\) for the corresponding functional on
\(\mathcal B_t(K)\). The coset lemma says that different expressions
for the same functional differ in their signs by a \emph{known} factor
on this history. If \(\lambda(x_I)=1\) for some \(t\) distinct
tail coordinates, the mean of the sign on this atom is
\(O(\exp(-c' k^{2J+7}))\). To see this, delete the all-ones fibre
of \(I\).

\begin{enumerate}
\item Earlier histories can be tested using only evaluations outside.
   At each earlier step \(s\) the difference from the prescribed table
   is a degree at most \(s\) restriction by the lemma (at step two
   directly). Since \(s<t\), that difference must vanish if supported
   on the deleted fibre. Induct starting with the entire quadratic.
\item On \(Z_t\) the kernel of restriction to the outside, for degree
   at most \(t\), is spanned by \(x_I\). Thus \(\lambda\) equals
   one inside evaluation plus outside evaluations on this space.
   An inside point exists by the nonzero value of \(\lambda\).
   This is elementary duality, subtracting an evaluation that agrees
   on the kernel and extending the remaining functional from the
   image of the outside restriction.
\item Use \(f_t\) for that inside point and group all the outside
   tests as legal weights, checking prescribed bits only where
   prescribed to be available. Unavailable signs may be extended
   arbitrarily with modulus at most one in the outside weights.
   All the optional short words in the theorem are outside too.
   Divide by the atom probability.
\end{enumerate}

To finish the proof of universality, the distinct tail products of
degree \(t\) span \(\mathcal B_t(W)\). After deleting \(t-1\)
tail positions the remaining coordinates still span \(W^\vee\),
by the weight condition. Express a monomial as a product of \(t\)
linear forms, repeating factors by Boolean idempotence. Expand one
factor at a time avoiding positions already used. Thus every
nontrivial character on the image in (UH2) cancels. There are only
\(2^{O_J(k^J)}\) characters to sum. Fourier inversion gives (UH2),
including consistency on its entire domain. At step two the same
argument uses the independent tail pairs. The coset lemma on \(W\)
makes (UH2) depend only on the earlier history on \(W\). The model
has precisely that transition because we can condition first on
coefficient precision and then forget it. Successive coupling,
charging the probability of discarded arithmetic histories just once
per height, proves the joint statement.

For a concrete dimension bound choose a random kernel of
\(h=1+\lceil (J+2)\log_2 n\rceil+\#\{\text{small positions}\}\)
binary checks on \(K\). The union bound on words of tail weight
less than \(J\) costs \(O_J(n^{-3})\). The probability that any
fixed nonzero coordinate functional is in the check span is at
most \(2^{h-n}\). This includes the pivot functional when another
colour-one prime occurs, as happens with high probability in the
two-colour sample. Hence suitable choices exist using only the
initial data. For unrestricted prime count use
\hyperref[sec:growing]{concentration at \(\delta L\)}
with \(\delta=1/384\) or \(1/192\) as appropriate. All conclusions
involving the observed \(k\) below have this same interpretation.
\hfill\(\square\)

\subsection{Why the small primes can be kept in the counts}

Pure tail tests leave a possible ambiguity. Two rows can be equal
on every large prime yet differ at small primes. We need an average
for their \emph{difference}, followed by a check that a suitable pair
of survivors actually exists when one conditions on earlier bits.

\begin{lemma}[One small displacement]\label{lem:history-small}
Let \(u\ne0\) be supported on small nonpivot coordinates. Suppose
\(x\) uses only tail coordinates and \(x_I=1\) for \(t-1\)
distinct late positions, \(3\le t\le J\). Then
\(f_t(x)f_t(x+u)\) has the same weighted saving as the one-block
estimate above, with these \(t-1\) active primes.
\end{lemma}

\paragraph{Proof.} We spell out the change to the \hyperref[sec:sixteen]{height-three comparison}.
Let \(D\) represent \(u\) as a squareclass, including its possible
pivot. Its log size is \(O_{C,J}(e^\eta\log k)\). Use the two curves
\(A,A^{(D)}\) and the restriction of \(A\) from
\(\mathbb Q(\sqrt D)\), all with the common twist represented by
\(x\). The possible shared pivot causes no change to the comparison
isogeny. It can be absorbed as a fixed twist on the three objects.
The sum-and-difference isogeny has adjoint composite \([2]\).
By \hyperref[th:secondpair]{the orthogonal comparison (*)},
using \href{https://arxiv.org/pdf/2103.08530v3\#page=5}{Morgan--Smith, Theorem 1.3(ii) and Example 1.4},
the sum of the two bits on their common domain is a height
\(t-1\) form on the restriction, evaluated on lifts orthogonal
to the kernel of coordinate sum. This needs no full survival on
that restriction. It applies to squareclasses since the isogeny
uses only the ratio character.

Partition by all earlier forms through \(t-2\) on this list. The
two remaining availability tests are height \(t-1\) conditions
on the curves. Adding a form pulled back by coordinate sum on
the restriction preserves the tests and the orthogonal choices
and can reverse the sign by taking value one on the plane.
Extend by zero on formal tuples with impossible lifts. Fourier
expansion of this function of the last forms therefore uses only
characters nontrivial under the full translation. This is the first
comparison of the one-block proof, performed \emph{before} averaging.
In particular we have not inserted a separate unrestricted
height-\((t-1)\) sign as a weight.

Now use the \hyperref[sec:growing]{box proof of (GR8)}
on the \(t-1\) active positions. For clarity, after each of
\(t-2\) Cauchy--Schwarz steps a new pair of primes gives a new
quadratic direction. Include both twists and the new restriction
for each previous object. The same orthogonal calculation makes
the product odd under the enlarged translation, so all surviving
characters see every direction. Diagonals and collisions have
the same bounds as there. Here are the uniformity checks for the
initial direction \(D\).

\begin{itemize}
\item A prime dividing \(D\) other than the pivot interchanges just
  its own two coordinates, as does a prime in each new comparison
  pair. All directions split at the original places. The
  augmentation filtration has bounded length depending only on
  \(J\). At every extra prime the residual graded piece has zero
  local cohomology in degrees zero through two. Allowing all these
  primes does not enlarge global degree-one cohomology of the
  graded piece, by local vanishing and inflation. Exactness then
  bounds the dimensions on the list uniformly as in
  \hyperref[sup:fixedcount]{P14, the moving lists}.
\item In the final first-pairing calculation keep the common inactive
  tail multiplier in the moving twist. It affects only constants.
  At defining primes the extra term pairs the varying unit with
  a fixed local character, by the
  \hyperref[sec:overlap]{local coboundary calculation}.
  For each reading their product uses a single quadratic character.
  Thus degree remains bounded. For largest duplicated scale \(P\),
  log discriminants are \(O_J(\log P)\), since
  \(\log D+\log p_{\rm pivot}=o(\log P)\) when a pivot occurs.
  Here and below constants may depend on \(C\).
\item The nested commutator of the first-form proof uses private inertia
  in each direction and the two dual residual evaluations. Their
  availability is unchanged by the quadratic fields. The product
  of inertia differences is the group norm on the full restriction
  and zero on each shorter one. The final commutator reverses the
  selected character while fixing eligibility and the quadratic
  labels. Every contributing irreducible constituent therefore
  sees the inertia in the largest duplicated box. Pass to its
  faithful quotient. By \href{https://arxiv.org/pdf/2405.08383\#page=3}{Lemke Oliver--Smith, Definition 1.8 and
  Theorem 1.9}, with
  sufficiently small fixed parameter for this degree and discriminant
  bound, at most \(O(P^{1/4})\) fields are exceptional. Each has
  boundedly many ramified primes of that scale. The remaining
  final interval sums save \(\exp(-c_J\sqrt{\log P})\) relatively,
  exactly as in the \hyperref[sec:growing]{faithful quotient estimate}.
  The last scale is at least \(P\) and exceeds the required fixed
  power of the log discriminant.
\end{itemize}

Taking boundedly many roots and summing boxes with the same
\(O_{C,J}(k^{t-1})\) mass bound proves the saving. \hfill\(\square\)

\subsubsection{Keeping enough pairs after conditioning}

Identify the small nonpivot space with \(H\) and its coordinate
complement with the tail. Call a history before step \(t\ge3\)
regular if the initial cuts and atom bounds up to then hold, the
tail polar rank exceeds \(n/3\), and the following reserves hold.
For every \(0\ne u\in H\), and every set \(J'\) of at most \(J\)
late positions, there are at least \(c_t 2^{n-\dim H}\) tail
words \(x\) with all these positions one and \(x,x+u\in Z_t\).
Choose \(c_3=2^{-J-4}\), \(c_{t+1}=c_t/8\).

On a regular history let \(\lambda\) be a sign test as before.
Besides pure tail detection, we now have cancellation if all
pure tail \(t\)-values vanish and, for \(t-1\) distinct late
positions \(I\),
\[
 \lambda(x_I)=0,\qquad
             u=(\lambda(x_I x_h))_{h\ {\rm small}}\ne0.        \tag{UH3}
\]
Indeed pick a reserved pair for \(I,u\). On the kernel of deletion
of this fibre, spanned by \(x_I\) times affine functions by the
lemma, the two evaluations sum to \(\lambda\). All outside factors
omit an active position. Check the prescribed earlier bits outside
the fibre. Through \(t-2\) this suffices. At \(t-1\) the only
possible discrepancy is a multiple of \(x_I\) on \(Z_{t-1}\).
The indicator in \(f_t(x)f_t(x+u)\) forces the prescribed zero
at \(x\), removing that last ambiguity. The small displacement
lemma gives the same exponential conditional cancellation.
Here we do not condition on optional current-step short words.

\begin{proposition}[Simultaneous survival on a direct sum]\label{prop:history-reserve}
We give a relative probability check because a typical-history
argument alone would not justify the threshold below. Fix a
bounded list of linear spaces in direct sum \(U\), \(\dim U=o(n)\),
with minimum nonzero tail weight at least \(J\). Include the
empty list. At step two require the quadratic to vanish on the
listed spaces. At each subsequent step require the same for the
next bit. Under these successive tests, keeping regularity costs
a factor \(1-o(1)\) \emph{relative to the product of the uniform
restriction probabilities}. More explicitly if the dimensions
are \(d_i\), the probability of success through \(s\) and the
regular cuts before all steps through \(s\) is
\[
           (1+o(1))2^{-\sum_i\sum_{t=2}^s m_t(d_i)},\qquad
           m_t(d)=\sum_{a=1}^t\binom da .                       \tag{UH4}
\]
Spaces here may be chosen by initial stratum, with the same
dimensions. The estimates on each stratum use its original mass,
discarding the global negligible atoms. The relative assertion
after summation uses strata of total mass \(1-o(1)\).
We can impose the next regular cut too if \(s<J\).
\end{proposition}

\paragraph{Proof.} At step two the tail pairs span all restrictions simultaneously
by the factor expansion and projection onto summands. The
condition costs \(\sum_i m_2(d_i)=o(n^2)\) bits independently
of every retained coefficient. The tail rank cut loses
\(2^{-\Omega(n^2)}\) before these conditions, hence still has
negligible cost. With high probability every nonzero small word
has polar image of tail weight greater than \(J\). This last cut
uses only retained coefficients, so its original \(o(1)\) loss
is multiplied by the same restriction probability. To verify the
unconditioned cut, the existence of a word of weight \(O_{C,J}(\log n)\)
with polar image of that weight is permutation invariant. Use the
\hyperref[sec:origin]{polar and pivot laws}
as in \hyperref[sec:sixteen]{the exact cubic proof}.
For a uniform alternating matrix a specified nonzero word has image
uniform in its perpendicular hyperplane. The union bound costs
\(2^{-n+O_{C,J}(\log^2 n)}\). Thus the equation
\(Q(x+u)+Q(x)=0\) cuts the chosen tail fibre in half. The
quadratic on that slice has rank at least \(n/3-2(J+1)\), so
half its values up to exponentially small error are zero, by
squaring its sign mean. This gives the first reserves.

At step \(t\ge3\), conditional on any regular earlier history
with the listed spaces alive, the prescribed restrictions cost
\(\sum_i m_t(d_i)\) bits, up to negligible relative error. Indeed
the restrictions of the actual bits are in \(\mathcal B_t\)
by overlap reciprocity and pure tail tests detect all nontrivial
characters. This alone proves the transition cost. To propagate
reserves, take two tail words \(x,y\) from a reserved set. Except
for a fraction \(2^{-\Omega(n)}\) of ordered pairs,

\begin{itemize}
\item \(U+\langle x,y\rangle\) is direct with minimum nonzero tail
  weight at least \(J\),
\item each word has at least \(J\) late positions missing from the
  other.
\end{itemize}

For the first exclusion count words at tail distance below \(J\)
from a projection of \(U\), for \(x,y,x+y\). For the second,
the chance of fewer than \(J\) private late positions for independent
uniform tail words is at most \(n^{O_J(1)}(3/4)^{n-O_{C,J}(\log n)}\).
Restriction to a reserved set costs a bounded factor.

For the remaining pairs the four next bits at \(x,x+u,y,y+u\)
are jointly fair to exponential accuracy even after the listed
tests. In a character including those tests, pure tail products
see \(x,x+u\) as one point and \(y,y+u\) as one point. By
the first exclusion and projection they detect every nontrivial
list character or odd selection in either pair. Otherwise a
nonempty choice of whole pairs is detected by (UH3), taking private
positions of a chosen pair. Fourier inversion proves the claim,
since there are only \(2^{O_J(n^J)}\) characters. The same proof
works with one pair. Thus the fraction of the reserve surviving
in pairs has mean \(1/4+o(1)\) and variance \(2^{-\Omega(n)}\).
Chebyshev and a union bound over polynomially many reserves work
at each step. The tiny atom exclusions cost at most
\(2^{O_J(k^J)}\exp(-k^{J+2})\) in the original measure, negligible
also relative to (UH4). This proves the assertion and in particular
regularity with high probability. \hfill\(\square\)

\subsection{Fluctuations on the whole cube}

\begin{theorem}[Successive exact counts]\label{th:history-fluctuations}
Write \(R_t=|Z_t|\) and \(N_t=R_t-R_{t+1}\). Thus \(N_t\) counts
the rank-zero twists with exact two-primary Tate--Shafarevich group
\((\mathbb Z/2^t)^2\), by the \hyperref[sec:counting]{radical argument}
with \(t\) in place of three. For every fixed \(J\ge3\),
\[
 \frac{N_t}{2^n}\xrightarrow{\Pr} 2^{1-t}\quad(2\le t\le J),
 \qquad
 \left(\frac{2N_t-R_t}{\sqrt{R_t}}\right)_{3\le t\le J}
       \Longrightarrow \mathcal N(0,I_{J-2}).                 \tag{UH5}
\]
Each innovation is asymptotically standard normal conditionally
on the entire earlier history, in probability. In particular
the Gaussian vector is asymptotically independent of the preceding
quadratic count fluctuation, with the latter's parity-dependent
law as in \hyperref[cor:selmer-cube-imbalance]{the quadratic imbalance theorem}.
The centring in (UH5) is random. The raw counts need not be
independent or Gaussian.
\end{theorem}

\paragraph{Proof.} The quadratic rank gives \(R_3\sim2^{n-1}\) in
probability. At a fixed subsequent step condition on a regular
history with \(R_t\gg_J 2^n\). Expand any fixed moment of the
normalized sum of minus the signs on \(Z_t\). We extend the \hyperref[th:eight-count]{three-column argument}
of the exact-eight count, related to
\href{https://arxiv.org/pdf/1805.05224\#page=27}{Dalzell et al., Appendix C, Theorem 8}
for uniform cubics.

Use \(s\) rows and columns \(c_i\in\mathbb F_2^s\).
For a tuple escaping the pure tail tests the sum of entries
of every product of \(t\) distinct tail columns is zero.
Take a basis among late columns, remove its positions and
repeat, taking \(t\) bases in all. Their spans are nested.
On the final span \(L_0\) the same multilinear test vanishes
even with repetitions by using one basis per slot. Thus
\(L_0\subseteq L_0^\perp\). If its dimension is below \(s/2\),
there are at most \(2^{n\dim L_0+O_{s,C,J}(\log n)}\) tuples,
by specifying the exceptional positions, their columns and
the span. This is negligible after normalization.

At equality the span is self-dual and closed under pointwise
products, by the trilinear test obtained by repetition. It
contains the all-ones vector by even weight. Hence it consists
of all vectors constant on classes of a partition, since
class indicators are products of words or complements.
The classes are even and number \(s/2\), hence are pairs.
Every tail column belongs to this same span by testing it
against \(t-1\) copies of an arbitrary element using bases
avoiding its position. The values on late \((t-1)\)-products
therefore vanish. For every small column, test it against
\(t-1\) distinct late columns. The result is zero by (UH3)
for an escaping character. Repeating the basis argument puts
that column too in \(L_0\). Thus the rows are paired as
\emph{actual twists}. This last step would fail with pure tail
tests alone.

Paired tuples have sign one. Their normalized count tends to
\((s-1)!!\) for even \(s\), with collisions of pairs costing
\(O_s(1/R_t)\), and is zero for odd \(s\). All detected signs
together contribute at most \(2^{ns}\exp(-c' k^{2J+7})\).
The normal law is moment determinate. This gives the conditional
limit uniformly under the stated size bound. Since
\(R_{t+1}=(R_t-(2N_t-R_t))/2\), the size bound propagates in
probability and \(R_t/2^n\to2^{2-t}\). Successive conditioning
of bounded characteristic functions gives the joint assertion.
\hfill\(\square\)

\subsection{The exact threshold at every fixed height}

\begin{theorem}[Largest surviving spaces]\label{th:history-threshold}
Fix \(j\ge3\), take \(J=j\) and put
\[
 g(d)=\sum_{t=2}^j m_t(d),\qquad
 b_j(d)=d+g(d)/d,\qquad d_*=\max\{d\ge1:b_j(d)\le n\}.
\]
Write \(M_j\) for the largest dimension of a linear subspace
contained in \(Z_{j+1}\) and \(L_d\) for the number of such
\(d\)-spaces. Then

\begin{itemize}
\item if \(b_j(d_*)<n\), \(M_j=d_*\) with probability tending to one.
\item if \(b_j(d_*)=n\), \(L_{d_*}\) tends in total variation to
  \(\operatorname{Poisson}(\mu)\), where
  \(\mu=\prod_{i\ge1}(1-2^{-i})^{-1}=3.4627466\ldots\).
  The corresponding spaces are in direct sum with high probability.
  The maximum is \(d_*\) or \(d_*-1\) with probabilities tending
  to \(1-e^{-\mu}\) and \(e^{-\mu}\), respectively.
\end{itemize}
\end{theorem}

The alternatives refer to the indicated subsequences of prime
counts. Infinitely many dimensions are critical at each fixed
height, for instance \(d\equiv1\bmod j!\) gives integral \(b_j(d)\).
At height three this recovers the \hyperref[th:sixteen-threshold]{16-Selmer theorem}.
At height four the plane must lift to \emph{32-Selmer}, and
\[
                     b_4(d)=\frac{d^3+2d^2+47d+46}{24}.
\]
Thus \((d,n)=(5,19),(7,34),(11,89)\) are critical sizes.
These examples illustrate the rounding rule. The probability estimates are asymptotic.

\paragraph{Proof.} We supply the changes to the
\hyperref[sec:sixteen]{direct-sum count}.
Use \(d=d_*+O(1)\), hence \(n\sim d^{j-1}/j!\). Condition on the
common regular event through the start of step \(j\). Consider a
fixed number of \(d\)-spaces \(W_i\) with span \(U\) of dimension
\(D_0=O(d)\). Write \(r_t\) for the rank of restriction of
\(\mathcal B_t(K)\) to the list. Let \(b\) be the dimension of
the span in \(U\) of words of tail weight below \(j\).
Set \(\ell=\log n\).

For each initial stratum the probability of joint success and
regularity, using the original denominator, is at most the
stratum mass times
\[
  2^{-\sum r_t+O_{C,j}(\ell^2(1+D_0)^{j-2}+\ell b^{j-1})}.    \tag{UH6}
\]
The implicit constant can also depend on the list length.
Omit the loss when \(b=0\). Negligible additive errors of size
\(O(\exp(-c k^{J+2}))\) are allowed throughout. For direct sums
with \(b=0\) the matching main term after averaging is (UH4).

To prove the bound, take the stages in order on live lists and
regular earlier histories. At step two use the fair tail pairs.
At later steps a character of the restrictions induces a functional
\(\lambda\) on ambient polynomials, with a possible fixed sign.
Fourier inversion needs only the number of such functionals
escaping cancellation. Each has fraction \(2^{-r_t}\) of the
list characters. There is no need to specify the carry on a list
when the restrictions have dependencies.

For \(b=0\) the distinct tail products span by expansion.
Otherwise the union \(E\) of tail supports of the short words has
size at most \((j-1)b\), by taking a basis of them. For
\(3\le t\le j\), pure tail \(t\)-values of an escaping functional
are zero. Given \(t-1\) distinct tail indices \(I\), the word
\((\lambda(x_I x_h))_h\) belongs to \(U\) because the functional
is a sum of point evaluations there. Its tail is supported on
\(I\), with entries \(\lambda(x_I)\) on \(I\). Hence that bit
vanishes unless \(I\subseteq E\). When \(I\) is late and this
bit vanishes, (UH3) kills the mixed values with one small position.
This leaves \(O_{C,j}((1+\ell)b^{t-1})\) bits for the exceptional
sets. Degree \(t\) products with at least two nonlate positions
require \(O_{C,j}(\ell^2(1+D_0)^{t-2})\) bits, by fixing two such
positions and reading the remaining polynomial on \(U\).
Shorter products with one small position and all products through
degree \(t-2\) fit this bound too. Step two loses at most
\(O_C((1+\ell)D_0)\) bits when \(b>0\), counting linear terms
and products with a small factor. Multiplying the successive
bounds proves (UH6).

Average orientations in each initial stratum. For a uniform
orientation the chance of \(b\ge a\) is at most
\(O(1)2^{-a(n-D_0-O_{C,j}(\log n))}\), by containing \(a\)
independent short words from the polynomial-size list.
For \(b\ge1\) the loss in (UH6) is \(o(nb)\) uniformly since
\(D_0=O(d)\), \(n\asymp d^{j-1}\). Thus exceptional orientations
cost \(o(1)\) relatively. This averaging counts subspaces and
requires no symmetry of the prime sample. For direct sums the
lower estimate (UH4) applies uniformly on the other orientations,
since only the initial small-word polar cut can have nonuniform
cost by stratum and it is independent of the prescribed tail-pair
tests up to the stated errors. The discarded atom bounds tolerate
all \(2^{O(n^2)}\) lists.

Consequently for \(I_m\) counting ordered successful direct
\(m\)-tuples, \(\mathbb E I_m\sim\nu^m\) at each fixed \(m\),
where \(\nu=\genfrac{[}{]}{0pt}{}{n}{d}_2\,2^{-g(d)}\sim\mu\,2^{d(n-b_j(d))}\).
For the first dependent extension by a distinct \(W\) put
\(a_i=\dim(W\cap W_i)\) and
\(v=\dim(W\cap\sum W_i)-\sum a_i\). The rank loss from the full
\((m+1)g(d)\) is at most
\[
                        (j-1)v+\sum_i g(a_i).
\]
Indeed degree one loses \(v+\sum a_i\) at each stage. For each
higher graded piece the dual is exterior inclusion. Contract a
sum of tensors on the \(W_i\) lying in the exterior power of \(W\)
against any linear form killing \(W\). Independence of the
positive-degree summands forces each contraction to vanish, so
each component lies on \(W_i\cap W\). Summing the graded ranks
bounds actual rank from below. By counting the \(a_i\)-spaces,
then \(v\) more dimensions in the sum modulo them and requiring
containment in \(W\), the probability cost is at most
\[
 O_m(1)2^{\sum_i a_i(d-a_i)-(\sum_i a_i)(n-d)-v(n-(m+1)d)}.
\]
For \(b_j(d)\le n\), after crediting the lost tests, each positive
\(a=a_i<d\) saves at least
\[
             a\left(g(d)/d-g(a)/a-(d-a)\right)=\Omega_j(n)
\]
bits. In fact \(g(s)/s\) is a polynomial with leading term
\(s^{j-1}/j!\). Its divided difference between \(d\) and \(a\)
is at least \(c_j d^{j-2}\) for large \(d\), uniformly. A positive
\(v\) also saves \(\Omega(n)\). There are polynomially many
patterns. Hence
\(\mathbb E[(L_d-m)I_m-I_{m+1}]=o(\nu^{m+1})\).

Now \(b_j(d)\) has denominator dividing \(j!\), so strict
inequalities send \(\nu\) to zero or infinity. Use the first
moment above and the second moment below, with heredity. At
equality the \hyperref[sec:sixteen]{generating-function argument}
applies verbatim. Indeed the derivative of
\(\mathbb E[I_m z^{L_d-m}]\) differs from the next function by
\(o(1)\) uniformly on \([0,1]\), ignoring zero terms. Integration
from one gives the exponential series with limiting remainder
bounded by \(\mu^r/r!\) after \(r\) steps. Tightness gives total
variation and the first-dependent bound gives directness.
Removing the common regularity cut costs \(o(1)\) in probability.
\hfill\(\square\)

\subsection{Why the carry is necessary}

On any nonsingular \(2^t-2\) dimensional linear slice of \(Q\)
with \(t\ge3\), sum \(B_t\) over the surviving points of that
slice. The answer is \emph{one} by the \hyperref[th:eight-digit]{lowest count bit}.
Every polynomial of degree at most \(t\) alone would give \emph{zero}.
Indeed the survivor indicator has degree at most \(2^{t-1}-2\)
and \(t+2^{t-1}-2<2^t-2\). Every monomial of less than full
degree sums to zero. Thus dropping the carry would put the next
table in the wrong coset at \emph{every} height from three on.
The rank condition in the universality proof supplies such slices
with high probability for every fixed \(t\).

\subsection{Every allowed history in one arithmetic sample}

Call a history on \(d\) labelled directions admissible at height \(j\)
if some choice of coefficients in (UH1) with \(J=j\) produces it.
This is a finite test on a proposed list of nested sets, independent
of arithmetic existence. Equivalently, on words still alive require
the successive congruences \(S(x)\equiv 2^{t-2}B_t(x)\bmod 2^{t-1}\).
These are linear congruences in the integer coefficients with the
indicated divisibilities. They test even low-rank and very atypical
target histories.

\begin{theorem}[Simultaneous realisation]\label{th:history-all}
Let \(U_j\) be the largest dimension in which \emph{every} admissible
history occurs by an injective linear substitution into the same
sampled \(K\). Then \(U_2/n\to1/2\) in probability. For each fixed
\(j\ge3\), with high probability,
\[
 \begin{array}{ll}
 d_*-O(\sqrt{d_*})\le U_3\le M_3\le d_* & (j=3),\\
 d_*-1\le U_j\le M_j\le d_* & (j\ge4\text{ fixed}).
 \end{array}                                                     \tag{UH7}
\]
Here \(d_*\) uses the indicated height. In particular the sharp
leading constant is \((j!)^{1/(j-1)}\) on the scale \(n^{1/(j-1)}\)
for \(j\ge3\). Every smaller target extends by ignoring the extra variables. At an equality size \(b_j(d_*)=n\)
for \(j\ge4\), the event \(L_{d_*}=0\) forces \(U_j=d_*-1\)
up to a vanishing exception. We do not decide whether a surviving
space at the endpoint suffices for universality.
\end{theorem}

At each stopped vertex the first failure specifies a rank-zero
twist and its exact primary group. Continuing vertices impose
only finite Selmer conditions. The embeddings may differ between
targets.

For comparison, \href{https://arxiv.org/pdf/1902.00767\#page=2}{Kazhdan--Ziegler, Definition 1.1(4) and Theorem 1.4}
study universality by affine restriction of field-valued polynomials
under a high nonclassical rank hypothesis. Their opening convention
requires degree below the field size. Here the maps are linear
injections, the control polynomial has values modulo a power of two,
and we need a dimension bound with the leading constant. We give
the probabilistic argument.

\paragraph{Proof.} The all-zero target gives \(U_j\le M_j\). For the
lower bound take the logarithmic-codimension subspace of the
universality law. In dimension \(N=n-O_{C,j}(\log n)\) it suffices
to prove the result for (UH1), since containing every history is one
event of the visible table. In this model we prove the stronger
conclusion of containing every \emph{polynomial} (UH1), with all
coefficient digits. We do not transfer the latter assertion about
unobserved arithmetic lifts.

Here is the amplification step. Reserve several disjoint copies of
the target domain. For each pair of copies use the same free space
to vary a graph of maps. The coefficients involving \emph{both} copies
are private to the pair. Even pairs sharing one copy then give
independent trials after the other coefficients have been exposed.

Fix \(j\ge3\), \(d\sim(j!n)^{1/(j-1)}\). Set
\(r=\lceil B\sqrt d\rceil\) with \(B\) a sufficiently large
constant. Use \(r\) coordinate blocks \(V_i\) of dimension \(d\)
and a common space of dimension \(N-rd\). Expose the entire
quadratic \(Q\). With high probability the common space contains
a subspace \(V\) of dimension \(m\ge N-rd-O(\log n)\) with
nonsingular polar form, by the alternating matrix count. Use this
same \(V\) throughout. We require
\[
                       m-b_j(d)\ge n/d .                       \tag{UH8}
\]
For \(j\ge4\) take \(d=d_*-1\). The gap between consecutive
\(b_j\)'s is \((j-1+o(1))n/d\) and \(d^{3/2}=o(n/d)\).
For \(j=3\) take \(d=d_*-\lceil B'\sqrt{d_*}\rceil\) with \(B'\)
sufficiently large in terms of \(B\), using
\(b_3(d)=(d^2+9d+8)/6\). These choices give (UH8).

Expose also all coefficient digits supported on the common space
and at most one block. Ignore terms meeting three or more blocks.
For each block pair \(i,l\) consider the embeddings
\[
              x\longmapsto (Lx,x,x)\in V\oplus V_i\oplus V_l
                                                              \tag{UH9}
\]
and fix a target polynomial \(T\). The shared data determine the
condition that (UH9) gives \(T\bmod2\). Completing the quadratic
on \(V\) turns this into
\[
                  Q|_V((L+L_0)x)=q(x)
\]
for a fixed linear map \(L_0\) and a zero-constant quadratic
\(q\). Indeed the polar form represents each cross functional,
and \(Q|_V(L_0 x)\) is absorbed into \(q\). Use only \(L\) with
\(L+L_0\) injective.

There are \((1+o(1))2^{md-m_2(d)}\) such maps, uniformly.
After fixing their restriction to any \(a\)-space, the number
of completions is at most
\((1+o(1))2^{m(d-a)-m_2(d)+m_2(a)}\).
To see both estimates, extend a basis starting with the fixed
space. After \(i\) independent images, the next one has \(i\)
independent polar conditions, then one quadratic value on the
affine slice of rank at least \(m-2i\). Remove at most \(2^i\)
dependent choices. The relative errors are exponentially small
since \(d=o(m)\). This argument also gives \(U_2\ge(1/2-o(1))n\)
at height two by using the nonsingular part of the full space
with no reserved blocks, taking for instance \(d=\lfloor m/2-\sqrt m\rfloor\).
The choice at each step is possible for every target. The upper
bound follows from the quadratic polar rank.

Put \(h(d)=g(d)-m_2(d)\). For an eligible map the private digits
hit \(T\) with probability \(2^{-h(d)}\). For a pair of maps
\(L,L'\), with \(a=\dim\ker(L-L')\), the joint probability is
\[
                       2^{-2h(d)+h(a)}.                        \tag{UH10}
\]
Here is the required surjectivity check. At precision \(2^{t-1}\),
\(3\le t\le j\), one can add \(2^{t-2}\) times any binary
monomial of degree at most \(t\) meeting both blocks, leaving
all previous digits unchanged. On the two graphs one can add
the same monomial of any positive degree up to \(t\) by using
the two identical projections, repeating a factor when necessary.
To vary the first graph alone, take a monomial vanishing on
\(D=\ker(L-L')\) in domain coordinates adapted to \(D\).
One factor is a linear form vanishing on \(D\), hence of the
form \(b(L-L')x\). Produce it by
\(b(v)+bL'(x_i)\) on the ambient variables. Use the remaining
factors on \emph{both} copies, padding by repeats of domain factors
if necessary so that the total number of factors is at least
three and at most \(t\). Even a linear monomial works by repeating
that same domain form on both copies. Expanding yields only private
monomials. This gives arbitrary changes vanishing on \(D\), since
these monomials span that kernel. Binary forms on \(V\) extend
to the common space. Thus all pairs agreeing on \(D\) are
available at every digit. Any lower-digit carries already agree
there because the two maps coincide there. Independent fair
coefficient bits at successive precisions prove (UH10).

Let \(Y\) count hits in one block pair. For two independent
eligible maps the proportion agreeing on some \(a\)-space is
at most \(O(1)2^{a(d-a)-ma+m_2(a)}\) by the completion bound
and the Gaussian binomial count. Thus
\[
 \frac{\operatorname{Var}Y}{(\mathbb EY)^2}
 \ll \sum_{a=1}^d 2^{-a(m-d+a)+g(a)}
 \le 2^{-c_j n}.                                                \tag{UH11}
\]
For \(a=d\) use (UH8). For \(a<d\) use the divided difference
estimate in the threshold proof. The bound is uniform in all
exposed data satisfying the rank cut and in \(T\).

Conditional on the exposed data different block pairs use disjoint
coefficient digits. Chebyshev and independence bound the miss
probability by \(2^{-c_j n\binom r2}\). There are \(2^{g(d)}\)
possible targets, with \(g(d)\le nd\). Choosing \(B\) large
enough proves simultaneous coverage. The rank cut is charged
only once. This proves (UH7). \hfill\(\square\)

\supplements
\setcounter{section}{13}
\section{Theorem H and the limits of prime labels}\label{sup:fixedcount}

Fix \(s\ge1\). In the notation of Theorem G write
\(\Lambda=\Gal(A_\Sigma/K_2)\) for the group of local square
labels on \(\mathcal U\). Each label has prime density
\(\alpha=1/(3|\Lambda|)\). With the product label trivial the
number of admissible \(m\le Y\) with \(\omega(m)=s\) is
\[
 N_s(Y)\sim |\Lambda|^{s-1}\alpha^s
       \frac{Y}{\log Y}\frac{(\log\log Y)^{s-1}}{(s-1)!}.
\]
For individually admissible factors omit \(|\Lambda|^{s-1}\).
We prove the translation assertion \((**)\) of Theorem H at
step \(j\le s\) with errors \(o(N_s(Y))\) for either count.
This includes the unweighted first step of Theorem G. The same
asymptotics hold after excluding any fixed finite set of primes.
For maximum conductor \(X\) take \(Y=(X/\max_i N(E_i))^{1/2}\).

\paragraph{The moving lists.}
Use the lists of restrictions of scalars and the notation
\(D,d,J,W_J,\pi_J\) of Theorem H. Allow the two primes of
each pair to have any \emph{equal} labels, so their product
is square at \(\Sigma\). Fix the label of each remaining variable,
without requiring their sum to be zero. Their product now has a
fixed local square class at \(\Sigma\). Hence for each variety
on the list its two-Selmer space is constant as the variables
move. At \(\Sigma\) compare two choices by their locally square
ratio. At the varying primes and at \(D\) use the vanishing
of local \(H^1\) for \(W_J\), and elsewhere unramified conditions.

All bounds below are uniform for bounded list size and bounded
\(|D|\), with the original curves and \(s\) fixed. Indeed
\(H^1(G_{\Q,\Sigma\cup D},V)=H^1(G_{\Q,\Sigma},V)\) by the
same local vanishing and trivial inertia on \(V\) at \(D\).
Here \(G_{\Q,T}\) allows ramification only at \(T\).
The augmentation filtration thus bounds
\(\dim H^1(G_{\Q,\Sigma\cup D},W_J)\) uniformly by exactness.
So the numbers of histories, forms and Fourier characters at
the finitely many steps are bounded independently of the primes.

\paragraph{One large prime.}
Put \(Z=Y^{1/\log\log Y}\). Suppose all primes in \(D\) are
at most \(Z\), and let \(\sqrt Y<\ell\le x\), \(Y^{3/4}\le x\le Y\).
Fix its label. For any first-form character nontrivial under
\((**)\) we claim a signed sum \(o(x/\log x)\), uniformly.
Any further small factors already fixed can be included in \(D\)
and in the twists of the list.

Compare the twist by \(\ell\) to the twist by a reference prime
\(r\) of the same label outside \(D\), chosen from a sufficiently
large fixed finite set for each label. The character of \(r\ell\)
is trivial at \(\Sigma\). At \(v\in D\cup\{r\}\) use the
coboundary lift of Theorem H in \cite[(3.5)--(3.6)]{IV-MorganTwist}.
For \(a=dP_v\) the extra invariant pairs this character with
\(P_v\cup b+\gamma_{ab}\), a fixed local character.
This works also at \(r\) where the twist is ramified, since
the lift is a coboundary and the only varying input is the
square class of the unit \(\ell\). These terms require just
quadratic labels. At \(\ell\) the primitive formula applies
since Frobenius minus one is invertible on every graded piece.

Thus, including the constant from the reference twist, the
sign is a class function of Frobenius at \(\ell\).
It factors through a Galois field \(L/\Q\)
cut out by the actions on the \(W_J\), the quadratic labels,
the input cocycles and their primitives. As in Theorem G remove
unwanted odd inertia of the primitives by quadratic characters.
The degree is bounded since the actions, labels and cocycles
take boundedly many values and each primitive on their joint
kernel is a binary character invariant under conjugation.
The field is unramified outside \(\Sigma\cup D\cup\{r\}\), so
\(\log|\operatorname{disc}L|\ll 1+\log Z\) by tameness at
large primes and bounded local discriminants at the others.

The commutator \(z=[b_d,h']\) in the first-form proof of
Theorem H can be chosen to reverse this sign. Inertia still
interchanges just its own pair and the evaluation argument uses
only quadratic fields alongside the residual field. The element
\(z\) fixes all actions, labels and cocycles. Thus \(z\) is
central by the conjugation invariance just proved. Multiplication
by \(z\) pairs the allowed conjugacy classes with equal sizes.

\Needspace{6\baselineskip}
\paragraph{Why an exceptional zero does not bias the sign.}
For a pair represented by \(g,zg\) use the \emph{same} abelian
subgroup \(B=\langle g,z\rangle\) in Thorner--Zaman
\cite[Theorem 1.4]{IV-TZuniform}. For \(K=L^B\), \(n_K=[K:\Q]\),
their parameter \(|\operatorname{disc} K|\,Q_B n_K^{n_K}\),
with \(Q_B\) the maximum conductor norm, is at most
\(|\operatorname{disc} L|\,[L:\Q]^{[L:\Q]}\) by conductor--discriminant.
Its logarithm is \(o(\log x)\) uniformly. Both class estimates
therefore have error \(o(x/\log x)\). The main terms agree.
The only possible difference is the factor \(\chi(g)\) versus
\(\chi(zg)\) on a term involving \(\operatorname{Li}(x^\beta)\)
for a real character of \(B\). We may discard
\(1-\beta\ge c/(1+\log|\operatorname{disc} L|)\) for fixed
\(c>0\), since that term is already \(o(x/\log x)\).

For \(c\) sufficiently small the remaining zero of \(\zeta_L\)
is simple by \cite[Theorem 3.1]{IV-TZuniform} and bounded degree.
In the factorisation over the fixed field of \emph{any} abelian
subgroup exactly one character vanishes there, since all factors
are holomorphic at \(\beta<1\). Take
\(B'=\langle b_d,z\rangle\). Conjugation by \(h'\) normalises
\(B'\) and sends \(b_d\) to \(z^{-1}b_d\). It preserves the
Hecke \(L\)-functions up to permuting characters, so the unique
vanishing character is trivial on \(z\). The product of the
factors trivial on \(z\) is \(\zeta_{L^{\langle z\rangle}}\).
This zeta function therefore vanishes at \(\beta\). Factoring
it now over \(K\) shows \(\chi(z)=1\) for the exceptional
character of \(B\) as well. The two secondary terms therefore agree. This proves
cancellation, and
discarding primes up to \(\sqrt Y\) costs \(o(x/\log x)\).

\paragraph{One small prime for each reduction.}
Fix \(0<\epsilon<1\). Give the \(s-1\) small primes disjoint
intervals \([P,(1+\epsilon)P)\) in \([\log Y,Z]\) with fixed
labels, excluding \(D\). Each has size tending uniformly to
infinity by the prime number theorem for the fixed label fields.
Use the independent large-prime range above. Freeze \(s-j\)
small primes and order the remaining variables as
\(\mathbf p=(p_1,\ldots,p_j)\) with \(\ell\) last.
In the normalised character sums for \((**)\) allow weights
\[
            \prod_{i=1}^j w_i(\mathbf p_{\widehat i}),
              \qquad |w_i|\le1 ,
\]
where the hat omits a coordinate. This includes multiplicative
weights for \(j\ge2\). At \(j=1\) the weight is constant.
Use the uniform large-prime estimate in this case.

For \(j>1\) apply Cauchy--Schwarz in the last \(j-1\) variables,
removing \(w_1\) before expanding the square in the first.
The diagonal costs the reciprocal of the first interval's prime
count. For a cross term \(p,q\) the remaining weights are
\(w_i(p,\cdot)\overline{w_i(q,\cdot)}\) for \(i>1\).
Each still omits coordinate \(i\), exactly the induction hypothesis
at \(j-1\). The labels of \(p,q\) agree. Add them
to \(D\) as a pair and include the two twists and their Weil
restriction as in \((*)\). The partition by earlier forms and
the orthogonal lift test are unchanged by \((**)\) on the
enlarged list. The product of signs reverses under one such
translation, so its Fourier expansion uses only nontrivial
characters of these translations. The bounded number of terms
and uniform induction at \(j-1\) give \(o(1)\) for each cross
average. This proves the box assertion.

\paragraph{Returning to conductor order.}
Discard \(m\le\sqrt Y\). The largest prime is now at least
\(Y^{1/(2s)}\). For the product \(a\) of the others there
are \(O_s(Y/(a\log Y))\) choices. By Mertens the harmonic
mass of primes up to \(Y\) outside \([\log Y,Z]\) is
\(O(\log\log\log Y)\), hence negligible compared to
\(\log\log Y\). Partition that range geometrically as above.
The final incomplete interval and repetitions of an interval
also give negligible totals, since each interval has bounded
harmonic mass. These bounds apply to absolute values of weights.
For the remaining prefixes \(Y/a\ge Y^{3/4}\) eventually, and
largest primes below \(\sqrt Y\) cost at most \(\sqrt Y Z^{s-1}\).
On each box freeze the cutoff \(Y/a\) at its minimum. By the
prime number theorem the loss is at most
\((O_s(\epsilon)+o(1))Y/(a\log Y)\) per prefix. Sum the
uniform box estimates and then send \(\epsilon\) to zero.

For \(s=1\) there is no prefix and the argument uses only
the last prime. For the unsigned count each small label contributes harmonic
mass \(\sim\alpha\log\log Y\) and the last label contributes
\(\sim\alpha Y/(a\log Y)\) choices. Order the small primes,
sum over \(|\Lambda|^{s-1}\) label assignments with the last
forced (one assignment for individual admissibility), and
divide by \((s-1)!\). This gives the stated count and completes
the fixed-prime proof.

\subsection{What prime labels cannot recover}\label{sup:primelabels}

\paragraph{The price of a governing field.}
We prove the \hyperref[cor:primelabels]{corollary on prime
labels} and compute the least degree for any statistic of the
observed pairings.
A field observes the conjugacy class of Frobenius at \(r\).
All fields used for observation are finite Galois over \(\Q\).
None of the data in Theorem G is supplied to the observer beyond
the stated prime conditions. We minimise degree, allowing finitely
many exceptional primes. A minimum degree need not give a least field by inclusion.

We treat two vectors \(z\) in parallel. In the first problem take
the joint change of first forms in \(L^\vee\) from Theorem G, with
\(S=U\) there. In the second take a single curve,
\(S=\operatorname{Sel}_2(E)\), \(L=\bigwedge^2 S\), and fix distinct admissible primes
\(p_0,\ldots,p_t\) with the same first form. Prescribe \(B_1(r)\)
as the admissible prime \(r\) varies and put
\[
 F=\operatorname{rad}(B_1(p_0)+B_1(r)+B_1(1)),\quad
 z=(B_2(p_i r)+B_2(p_0r))_{i=1}^t\in\operatorname{Alt}(F)^t .
\]
This is the common radical by Theorem G. We allow \(p_0=1\)
when the fixed first forms equal \(B_1(1)\).

\begin{proposition}[Minimum degree and conditional law]\label{prop:paircost}
The vector \(z\) is uniform in relative prime density. Given any observation of positive
relative density in a fixed field \(K\), it is uniform on a coset
of a subspace \(J_K\) independent of the observed class.

For any nonconstant function \(f(z)\), let \(\Lambda\) be the
annihilator of its periods
\(\{u:f(z+u)=f(z)\ \text{for all }z\}\), and \(k=\dim\Lambda\).
View a wedge as a map from the dual space by contraction.
The minimum degree governing \(f\) divides every governing degree
and equals
\[
                      6\cdot 2^{2(d+b)+a+k}.
\]
For first forms \(d=\dim\sum_{\lambda\in\Lambda}\operatorname{im}\lambda\)
and \(a=b=0\). For differences, writing
\(\beta=(\beta_i)\in\Lambda\subseteq(\bigwedge^2 F)^t\), take
\[
\begin{aligned}
 a&=\operatorname{codim}_{\F_2^t}
   \{c:\textstyle\sum_i c_i\beta_i=0\text{ for every }\beta\in\Lambda\},\\
 d&=\dim\sum_{\beta\in\Lambda,\,i}\operatorname{im}\beta_i,\qquad
 b=\dim\sum_{\beta\in\Lambda}
     \operatorname{im}\big(F^\vee\xrightarrow{(\beta_i)_i}F^t\big).
\end{aligned}
\]
\end{proposition}

For all differences and \(m=\dim F\ge2\) take
\((a,d,b,k)=(t,m,tm,t\binom m2)\).
On a plane any \(k>0\) independent tests cost \(96\cdot64^k\),
since \(a=k,\ d=2,\ b=2k\). Even a nonlinear statistic can
cost as much as the whole vector. On one space the first
radical dimension has no nonzero period, as a unique form
has full radical. On the four-cycle, testing whether all three
first bits vanish costs \(6\cdot2^{8+3}=12288\) by the three
wedges in Section~\ref{sec:secondpair}.

\paragraph{Several comparisons with a common prime.}
We first justify using fixed lifts throughout the given population.
In the second problem let \(A_i\) be the restriction of scalars of
\(E^{(p_0)}\) from \(\Q(\sqrt{p_0p_i})\), with coordinate sum \(\pi_i\)
on the pair module. Its two-Selmer space \(T_i\) is unchanged by
twisting by \(r\), by the filtration argument of Theorem H.
In fact
\[
 F\subseteq\pi_i T_i,\qquad \ker(\pi_i|_{T_i})=\operatorname{diag}S .
\]
The second equality follows from the torsion exact sequence.
A diagonal preimage satisfies the Kummer conditions by splitting
at \(\Sigma\), vanishing of local \(H^1\) at the added primes
and injectivity on inertia homomorphisms elsewhere. Conversely
the diagonal morphism preserves Kummer conditions.
For the inclusion, \((*)\) gives lifts perpendicular to this kernel.
The kernel is isotropic since the adjoint on two-torsion kills it.
Thus \emph{any} linear lifts of \(F\) work for every \(r\) on
the conditioning. Evaluating the first form on these fixed lifts
gives the difference. Off the conditioning keep the same entries,
without interpreting them as second differences.

Use the primitive formula of Theorem G to vary all these first
forms. At each prime \(p\) dividing \(p_0p_i\), the coboundary calculation
in Theorem H, from \cite[(3.5)--(3.6)]{IV-MorganTwist}, adds a fixed
multiple of the binary Legendre symbol of \(r\) at \(p\).
Absorb this in the primitive by adding the corresponding multiple
of the character of \(\sqrt p\), since \(r\equiv1\bmod4\).
This permits either splitting behaviour at the fixed primes.

\paragraph{Coordinates in the joint field.}
In the first problem omit all terms involving \(F\), setting \(t=0\).
Choose cocycles linearly on \(S\). By subtracting coboundaries arrange
that the lifts have exactly these coordinate sums on \(F\).
Write the evaluations as \(x\) on \(S\) and
\((x|_F+u_i,u_i)\) on the lifts. Put
\[
 W=\operatorname{Hom}(S,V)\oplus\operatorname{Hom}(F,V)^t,\quad
 Z=L^\vee\oplus\operatorname{Alt}(F)^t .
\]
Call the first summand of \(Z\) old. Write \(C=\F_2^t\) for the
characters of the square roots of \(p_0p_i\) evaluated together,
and \(H\) for the remaining old quadratic labels of Theorem G,
choosing a complement to the residual sign in the character space.
The joint field \(M\) of these labels,
the residual action, cocycles and corrected primitives has group
\[
 \Gamma=P\rtimes(S_3\times C\times H),\qquad
                   P=W\times Z\ \text{as a set}.
\]
The action on \(W\) is the action on values in \(V\) and the commuting
shears \(u_i\mapsto u_i+c_i x|_F\). It fixes \(Z\).
In \(P\) add the coordinates with an extra term \(B(w,w')\) in
\(Z\) from the ordered cups. An old pair \(s,s'\) gives
\(e(x(s),x'(s'))\), using basis wedges from individual spaces.
A new pair in \(F\) gives on index \(i\)
\[
 e(x(s),x'(s'))+e(x(s),u'_i(s'))+e(u_i(s),x'(s')) .
\]
These tensors are invariant. The cocycle and primitive equations
therefore give a homomorphism to this group.

It is onto. The \(p_i\) for \(i>0\) give independent shears
by inertia. Over the residual and quadratic fields Theorem G gives
all \(x\). Commuting with the individual shears gives all pure
\(u_i\) modulo \(Z\). In \(P\) commutators use \(B+B^{\rm op}\),
so commuting a pure \(u_i\) with an \(x\) gives the decomposable
dual wedges on just the \(i\)-th summand by choosing values
along vectors pairing to one. These span the new translations.
Commuting two \(x\)'s gives all old ones modulo the new ones.
Hence \([P,P]=Z\). This double commutator with inertia proves
the ramification assertion for each \(p_i\), \(i>0\), since it changes only the \(i\)-th difference and lies in the
normal closure of inertia at \(p_i\). It therefore fixes every
Galois field unramified there. When \(p_0\) is prime, choose
another reference index. This is an invertible linear change
of the tuple of differences.

Above a three-cycle, one minus the action on \(W\) is invertible
even with a shear, by the filtration. Conjugate by \(P\) to put the
evaluation at zero. Each such normalised representative has
\(|W|\) conjugates under \(P\). The primitive formula now reads
just the central vector plus fixed constants. Chebotarev gives
joint uniformity before fixing the old form, hence uniformity on
the conditioning. Admissibility here fixes only the three-cycle
class and \(H=0\), leaving all the shears available.

\paragraph{What a field observes.}
Let \(N=\Gal(M/(M\cap K))\), the normal subgroup of \(\Gamma\)
induced by elements fixing \(K\). If its residual projection is
nontrivial, it contains a lift of a three-cycle. Commuting with
\(P\) fills \(W\) modulo \(Z\), then commuting again gives
\(Z\subseteq N\). All translations are invisible. In particular
the same holds if \(\Gal(K/\Q)\) has derived length at most three:
the first derived subgroup of \(\Gamma\) contains \(P\) and
projects onto the three-cycles, the second contains \(P\) by the
same calculation and the third contains \(Z\).

For trivial residual projection of \(N\) put
\[
 J=\{z'\in Z:(0,z';1,c,0)\in N\text{ for some }c\in C\}.
\]
A shift in \(J\) has a lift to \(MK\) acting trivially on \(K\).
Multiplication by this lift preserves admissibility and the
observation at normalised representatives. It permutes their
lifts without changing the fibre sizes. Each normalised
representative has the same number \(|W|\) of conjugates under
\(P\), and the conjugations lift to \(MK\) preserving the
observed class. Thus the bijections preserve Chebotarev weights.

Conversely, align two observations by conjugating in \(MK\) to
agree on \(K\). Normalise the first by conjugating both.
Their quotient lies in \(N\). Write \(W_N\) for the image of
\(N\cap P\) in \(W\). Every element of \(N\) has evaluation in
\(W_N\): commute with a pure three-cycle \(\rho\) and invert
\(\rho-1\) on this invariant subspace. Thus one can normalise
the second by an element of \(N\cap P\), since the operator with
shear is likewise invertible there. The quotient now has zero
evaluation, trivial residual action and zero old quadratic labels.
Its central coordinate belongs to \(J\). This proves the coset
law with \(J_K=J\) for first forms and
\(J_K=\{u:(0,u)\in J\}\) for differences.

\paragraph{Lower bound.}
Governing \(f\) means exactly that \(J_K\) consists of periods,
since all arguments occur. We may assume trivial residual
projection of \(N\). For differences, each \(\beta\in\Lambda\)
lifts to a test \((\alpha,\beta)\) killing \(J\). Indeed its
value on the new part of an element of \(J\) depends only on
the old part, so extend that functional. Choose the lifts
linearly. Allowing arbitrary such \(\alpha\) accounts for
information supplied by conditioning.

For each test the commutator form on \(W\) is the perfect pairing
on \(V\) tensored with a binary alternating matrix. For first
forms this is just the contraction matrix. For differences,
symmetrising the cups gives on \(S^\vee\oplus(F^\vee)^t\)
\[
 \begin{pmatrix}
 \alpha+\sum_i\beta_i &\beta_1&\cdots&\beta_t\\
 \beta_1&0&\cdots&0\\
 \vdots&\vdots&&\vdots\\
 \beta_t&0&\cdots&0
 \end{pmatrix},
\]
using restriction to \(F\) and inclusion into \(S\).
The common radical \(R\) on \(W\) has codimension at least
\(2(d+b)\). Indeed the lower rows impose \(d\) conditions on
the first scalar coordinate. For any allowed first coordinate
the upper rows impose \(b\) independent conditions on the rest
if consistent, by transposing the stacked maps. Tensoring doubles
both counts. Equality holds for \(\alpha=0\) since the first
coordinate already kills every \(\beta_i\). For first forms
the codimension is simply \(2d\).

Commuting \(N\cap P\) with \(P\) gives \(W_N\subseteq R\).
Commuting \(N\) with \(P\) puts each corresponding shear difference
\((0,(c_i x|_F)_i)\) in \(W_N\) for all \(x\), forcing
\(\sum c_i\beta_i=0\) for all tests. Finally \(N\cap Z\subseteq J\)
has codimension at least \(k\) in \(Z\). Counting along
\(Z\subset P\subset\Gamma\) proves the stated divisibility of
\([\Gamma:N]\), hence of \([K:\Q]\).

\paragraph{Attainment.}
Take \(\alpha=0\) and divide \(Z\) by the common kernel of the
requested tests. The preimage \(\widetilde R\) of \(R\) in the
resulting \(P\) is central there. It is elementary abelian:
squaring induces an equivariant linear map from \(R\) to the
retained bits, zero since a three-cycle has no fixed vectors
on \(R\). Divide out the complement
\((\rho-1)\widetilde R\) to those bits. It maps isomorphically to
\(R\), is stable under \(S_3\) by normality of the order-three
subgroup and is stable under the commuting shears.

Discard \(H\) and the shears acting trivially on \(W/R\).
Their shear space has codimension \(a\) by the matrix above.
Each such shear can now only add a linear map from \(W/R\)
to the retained bits. This map commutes with \(\rho\), hence
vanishes, so the discarded factors are normal.
The quotient has the claimed order. Conjugate normalised
elements there have identical retained bits, since the base
action fixes the centre and an evaluation conjugating one to
another must be fixed by the three-cycle with shear on \(W/R\).
The resulting field governs all requested tests. It cannot
reveal a further independent test, since increasing \(k\) cannot
decrease the other dimensions. \(\square\)

On a plane this gives a sharp prediction bound. With degree at
most \(B\ge1\) let \(q\) be the largest \(1\le k\le t\) with
\(96\cdot64^k\le B\), or zero if none. The best limiting success
probability for predicting all \(t\) differences is \(2^{q-t}\):
the conditional cosets have at least \(2^{t-q}\) points, and
a minimum field for \(q\) tests attains the bound (use \(\Q\)
when \(q=0\)). With one difference on an initial plane, first
discard \(H\). Of the two central coordinates one is fixed by
conditioning. Factoring out the line of that coordinate or the
diagonal line gives two distinct minimum fields, since either the
difference or its sum with the fixed bit recovers the answer.
Their intersection forgets both coordinates.

\paragraph{Labels of proper subproducts.}
More generally fix \(s\ge j\ge2\) and any history of positive
relative density in Theorem H on products of \(s\) primes.
Order the primes increasingly. Give every subtuple of at most
\(j-1\) primes an arbitrary label in a fixed finite set. Even
given these labels and the history, every binary predictor of
a step-\(j\) entry of nonzero total wedge has success frequency
\(1/2+o(1)\) in conductor order. Indeed expand its sign by the
finitely many label patterns. On each box the order is fixed.
Every indicator involves at most \(j-1\) active variables,
so assign it to one omitted coordinate in the weight above.
The signed average vanishes asymptotically for each pattern,
uniformly even for labels depending on the cutoff. Divide by
the positive history frequency. In particular at \(s=j\) even
all proper subproducts together, with bounded information per
subproduct, cannot decide the next lift on a surviving plane.
Here the earlier forms must all vanish on that plane when it
is the whole initial space. This event has frequency \(2^{1-j}\).
The next radical is the plane or zero, giving the two answers.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\phantomsection

\clearpage
\endgroup


\begingroup
\volumeheading{V}
\title{Tate--Shafarevich Groups\\and the Limits of Reconstruction}
\runningtitle{V. Tate--Shafarevich Groups and the Limits of Reconstruction}
\author{Roy van Rijn}
\date{}
\bookstart{V}{0}{V. Tate–Shafarevich Groups and the Limits of Reconstruction}
\maketitle
\newcommand{\division}[2]{%
 \par\Needspace{10\baselineskip}\bigskip
 \phantomsection\addcontentsline{toc}{section}{\protect\textsc{Part #1. #2}}%
 \begin{center}\raleway{10.5}\caps[80]{Part #1. #2}\end{center}}
\begin{abstract}
We give a pairing criterion for prescribed rational Kummer
lines on common twists. Using the low-corank Selmer converse
preprint, we obtain an explicit family of Kummer surfaces with
Hasse failures of relative density \(11/100\) among locally
soluble prime inputs.
For a fixed elliptic curve over \(\Q\), rational character
twists of rank zero with two-primary Tate--Shafarevich group
\((\Z/4)^2\) can give exponent \(4n\) over a totally real
multiquadratic field of degree \(n=2^r\). This is sharp.
Even the groups, pairings, restrictions and traces over all
proper subfields can leave the exponent undetermined. For fixed
blocks of admissible primes we give the conditional group law
in degrees four and eight.
For an elliptic curve over \(\Q\) with full \(S_3\) image on
two-torsion, rank zero and finite two-primary group, we prescribe
arbitrary doubled finite two-groups on all nontrivial characters
of one totally real multiquadratic tower. Over every finite subfield
of degree \(n\), this determines all cyclic factors of order
greater than \(n\). In the same tower we realise least obstructing
Brauer orders \(2^hn\) on fixed curves of period two, one for
each \(h\ge1\). If the initial two-Selmer group is zero, a second
tower has zero two-Selmer on every rational character twist and
exponent \(n\) upstairs.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\begin{readingguide}
Volume III supplies the squarefree level results and the retention of Selmer classes. Volume IV supplies the marked pairings, cube reciprocity and the two relaxed primes.
A prefix I.\(j\) indicates paper \(j\) of Volume I. Other Roman
prefixes indicate volumes. The P numbers identify supplementary proofs.
\end{readingguide}

\section*{Introduction}\label{intro:higher}
\paragraph{Which square root produces an element of order eight?}
Start with \(E=[1,-1,1,-9,-8]\) of conductor \(431\).
Put \(A=E^{(-17447)}\), \(T=A^{(19417)}\) and
\(X(B/K)=\Sha(B/K)[2^\infty]\). The pencil at 19417 gives
\(X(T/\Q)=(\Z/4)^2\) (Theorem~\xref{IV}{th:primebits}).
Over \(\Q(\sqrt{145})\) the group becomes \((\Z/4)^4\).
Put \(F=\Q(\sqrt{145},\sqrt d)\). Changing just the second
square root gives
\[
\begin{array}{c|c}
\sqrt d & X(T/F)\\\hline
\sqrt{1793}&(\Z/4)^8\\
\sqrt{785}&(\Z/2)^2\oplus(\Z/4)^4\oplus(\Z/8)^2
\end{array}
\]
Both groups have order \(2^{16}\). One has exponent four,
the other eight. Every quadratic subfield on either side gives
\((\Z/4)^4\), and every rational character twist gives \((\Z/4)^2\).
A first Cassels--Tate pairing over each full field distinguishes
the two answers (Proposition~\ref{prop:explicitfields}).

In degree eight we can match the groups, actions, pairings,
restrictions and traces over all seven quadratic and seven quartic
subfields. The full groups can still be \((\Z/4)^{16}\) and
\((\Z/2)^2\oplus(\Z/4)^{12}\oplus(\Z/8)^2\).
A fourth pairing on auxiliary twists detects the difference.
Theorem~\ref{th:properfields} constructs pairs in every degree
\(2^r\) with \(r\ge2\).

\paragraph{How often do the two answers occur?}
Choose three disjoint labelled blocks of \(s\ge2\) admissible
primes, using their products as radicands. Fix \(s\), order by
the product of all \(3s\) primes and impose the same rational
lifting history at every character, so each rational primary
group is \((\Z/4)^2\). In this ordering each of the two
degree-eight types above has limiting probability \(1/32\).
Two other types account for the remaining \(15/16\)
(Theorem~\ref{th:octiclaw}). Here we sample prime tuples
without conditioning on the proper subfields. Section~\ref{sec:fieldlaw} also treats
the largest possible exponent in this family as the number of
blocks grows, taking the prime limit first.

\paragraph{How large can the exponent become?}
Fix \(n=2^r\) with \(r\ge1\). Suppose every character twist
\(T^\chi\) of a totally real multiquadratic field \(F\) of degree
\(n\) has rank zero and \(X(T^\chi/\Q)\simeq(\Z/4)^2\).
How large can an element of \(X(T/F)\) be? Theorem~\ref{th:maxsha}
gives the sharp answer
\[
               \boxed{\max_F\exp X(T/F)=4n.}
\]
Infinitely many fields attain it. Already for \(n=4\) we obtain
\((\Z/16)^8\). The choice of primes matters. If we use only
the admissible three-cycle primes of Section~\xref{IV}{sec:cubes},
the maximum in degree four is eight (Theorem~\ref{th:equalfour}).
Transposition primes move the initial Selmer planes. Three-cycle
primes let us vary their higher pairings.

\paragraph{A route through the argument.}
Sections~\ref{sec:exact}--\ref{sec:lifting} work over the rationals
at squarefree conductor. Section~\ref{sec:marked-kummer} asks
which of several marked classes can come from rational points
after a common twist. The test is a relation among first
pairings. Two explicit quartics make the obstruction visible
on a surface. The obstruction uses no rank converse. The
positive answers and the frequency calculation use the
low-corank Selmer converse preprint.

For change of field, begin with
Section~\ref{sec:multiquadratic}. The signed traces give a bound
on the exponent. The last nonzero layer then counts the cyclic
factors attaining it (Section~\ref{sec:multiplicity}).
The auxiliary pairing test of Lemma~\ref{lem:auxpair}
serves both the distribution in Section~\ref{sec:fieldlaw} and the construction of
the two fields in Section~\ref{sec:properfields}. The last two
chapters fix the curve and vary the ground field. None of the
tower statements uses a conjectural estimate for individual primes.

\paragraph{An elliptic curve with exponent eight.}
At conductor \(431\cdot3643\cdot98299\), a choice of product sign
allows a further halving. On the resulting cover the norm of
a section certifies the next obstruction. For the curve of
Theorem~\ref{th:eight} this gives
\[
     \operatorname{rank} A(\Q)=0,\qquad
     \Sha(A/\Q)[2^\infty]\simeq(\Z/8)^2.
\]
Proposition~\ref{th:raisedtransport} transports the old Selmer space
through infinitely many raises under its local conditions. It does
not assert the same exponent at all of those levels.

\subsection*{One curve over larger fields}
The intersection of quadrics at \(19417\) gives a class of order
four. Double it and take the corresponding genus-one curve \(C\).
Over the first three fields of Theorem~\ref{th:brauertower} we get
\[
\begin{array}{l|ccc}
 &\Q & \Q(\sqrt{721}) & \Q(\sqrt{721},\sqrt{14017})\\ \hline
 \text{period of }C &2&2&2\\
 \text{index of }C &2&2&2\\
 \text{least obstructing Brauer order}&4&8&16
\end{array}
\]
The curve has points over every completion. The last row measures
the least order of a Brauer class that rules out a global point.
It is \(4[F:\Q]\) over every finite subfield of a single infinite
totally real multiquadratic extension. Corollary~\ref{cor:brauerfour}
obtains the same growth in a second tower with all the rational
primary groups fixed at \((\Z/4)^2\).

\paragraph{All the characters at once.}
Under the rank and finiteness hypotheses of
Theorem~\ref{th:prescribetower}, choose any doubled finite
two-group for each nontrivial character, before choosing the field.
Over every finite subfield of the resulting tower, the character
groups determine precisely the cyclic factors of order greater
than the degree. In the same tower Corollary~\ref{cor:allmultipliers}
gives fixed curves whose least obstructing orders are
\(2[F:\Q],4[F:\Q],8[F:\Q],\ldots\).

\paragraph{Back to the untwisted curve.}
We began with \(E\), for which the rational two-Selmer group is
zero. Can the exponent grow even if the two-Selmer group of
\emph{every} rational character twist is zero? In the tower of
Theorem~\ref{th:pathtower}, every finite subfield \(F\) satisfies
\[
       \operatorname{rank}E(F)=0,\qquad
       \exp X(E/F)=[F:\Q].
\]
The quantifier over \(F\) is essential. The proof must also
handle fields generated by products of the chosen square roots.

\division{I}{Constructing exact groups}
\section{Exact Tate--Shafarevich groups at squarefree conductor}\label{sec:exact}
\label{intro:squarefree}
Return to squarefree level. Under the hypotheses of
Theorem~\xref{III}{th:semimulti}, strict dimension zero forces the relevant
primary group to be killed by two. At \(431q\), the branch in
Theorem~\xref{III}{th:singleorbit} has a single contributing
local orbit of binary dimension \(j-2\). The exact depths \(j=7,9,9\)
for \(q=2131,8447,38921\) thus give dimensions \(5,7,7\). These
are primary components of higher-dimensional varieties. At
\(q=30253\) the depth reaches ten. The positive split sign gives
one contributing local orbit of totally ramified degree nine and
primary group \((\Z/2)^8\) (Theorem~\xref{III}{th:depthten}).

What changes when the strict dimension rises to one?
At \(431\cdot31\cdot211\cdot1741\) the connected and global
lines coincide. The resulting Selmer plane belongs to a single
elliptic curve. To determine the exponent we need a class of
order four and an obstruction to dividing it by two.
Theorem~\ref{th:exponentfour} supplies both from one intersection
of quadrics.

\section{Elements of order four and eight}\label{sec:fourandeight}
\subsection{Exponent four at squarefree level above 431}\label{app:four}
The strict dimension zero hypothesis of Theorem~\xref{III}{th:semimulti}
matters even for elliptic factors. Here the strict dimension is one.
An intersection of two quadrics gives a class of order four. A single
Hilbert reciprocity test on its tangent planes proves that the class
cannot be halved again.

\begin{theorem}[A squarefree factor of exponent four]\label{th:exponentfour}
Let \(A/\mathbb Q\) have Weierstrass coefficients
\([1,-112,1,-218274,-33716537]\). It is semistable of conductor

\[
 N=431\cdot31\cdot211\cdot1741=4\,908\,176\,711 .
\]

Its two-torsion is that of \(E=[1,0,0,0,-1]\) of conductor \(431\).
All three added primes are transvections with \(U_q=1\), and \(31\)
is eligible. The root number is positive. For \(Q=\{31,211,1741\}\)
one has \(b_Q=1\), \(W_A=D_Q\) and

\[
 \operatorname{rank} A(\mathbb Q)=0,\qquad
 \Sha(A/\mathbb Q)[2^\infty]\simeq(\mathbb Z/4)^2 .
\]

This is one rational newform. In particular \(\lambda=(2)\) and four
is the exponent as an abelian group. No auxiliary twist is used.
\end{theorem}
\subsubsection{The Selmer plane}

\noindent\emph{Proof of Theorem~\ref{th:exponentfour}.} Write \(K=\mathbb Q[y]/(y^3-y-8)\). The abscissae of
nonzero two-torsion on \(E\) and \(A\) are the conjugates of
\((y^2-1)/4\) and \((447y^2+1189y)/8\), respectively. Matching the
three nonzero points gives an isomorphism of Galois modules. This
also explains the search. Use \((a y^2+b y+c)/8\) in the same cubic,
complete the square and retain integral models with one formal root at
two. The change of cubic discriminant is a square coming from the
product of the three differences. For \(c=0\) the resulting elliptic
discriminant is \(-431((b^3-a^2 b-8a^3)/64)^2\).

Here the discriminant is \(-431(31\cdot211\cdot1741)^2\).
The conductor and local coefficients are checked directly. We get
\(a_2=1,\ a_{431}=-1,\ a_q=1\) for \(q\in Q\). Thus \(W_{431}=+1\)
and each added sign is negative. Modularity follows from
\href{https://annals.math.princeton.edu/1995/141-3/p01}{Wiles, Theorem 0.4}.
An isogeny to the optimal curve makes no difference at two. After
factoring out multiplications by two, the kernel has odd order by
irreducibility of the two-torsion.

Here are the two binary matrices for Theorem~\xref{III}{th:selmerline} and Section~\xref{III}{ch:17}.
Use columns

\[
 13-6y,\quad 31(y^2+3y+5),\quad 211(6y^2+14y+23),\quad
 1741(-4y^2+4y+13).
\]

They exhaust the norm kernel with the allowed valuations. The field
has class number one and the first column generates the norm-positive
units modulo squares. At \(q\) the last three columns have disjoint
valuation parities, each supported at the degree-two place above its
own prime. The valuations there and at the linear place are \(1,2\).
For the three odd rows read the nonsquare bit of the local unit after
stripping these powers of \(q\). The norm identifies the two bits.
The added local line is represented by the rational uniformiser in
the quadratic component and a square in the linear component.
For the dyadic rows read the bit of residue \(3\bmod 4\) at the
roots \(24,13,27\bmod32\), in order. The matrices are

\[
 M=\begin{pmatrix}1&1&1&1\\0&1&1&1\\0&1&1&1\end{pmatrix},
 \qquad
 U=\begin{pmatrix}0&1&0&0\\1&1&0&0\\1&0&0&0\end{pmatrix}.
\]

The first column of \(M\) checks eligibility. The kernel of \(M\)
is a plane and its image under \(U\) is the line \((1,1,0)\), with
kernel generated by the sum of the last two columns in the domain.
The formal root of \(A\) is the third one, by valuations \(0,0,-2\).
Thus the connected line is exactly the image line. This proves
\(\dim\operatorname{Sel}_2(A)=2\).

\subsubsection{The class and its double}

In \(\mathbb P^3\) take the curve \(C\) cut out by \(z^t M_i z=0\)
for the symmetric matrices

\[
 M_0=\begin{pmatrix}
 38&73&-98&70\\73&6&-3&-133\\-98&-3&266&105\\70&-133&105&424
 \end{pmatrix},\qquad
 M_1=\begin{pmatrix}
 12&23&-31&22\\23&2&-1&-42\\-31&-1&84&33\\22&-42&33&134
 \end{pmatrix}.
\]

Then \(\det(1741 M_1-(550+x)M_0)=1741^2 g(x)\), where

\[
 g=-363x^4-1454x^3-801x^2+2030x-271 .
\]

The polynomial is irreducible. The discriminant of the original
pencil \(\det(M_1-xM_0)\) is \(-2^8\cdot431(31\cdot211\cdot1741)^2\).
This gives a smooth genus-one intersection and good reduction
outside \(2N\). At every good prime a smooth point exists by the
Hasse bound and lifts. At the remaining primes the smooth residues
below suffice, dividing both forms by two at two. Over the reals
set \(z=(x,y,2,1)\). The resultant eliminating \(x\) has two real
roots by Sturm's test and the linear elimination recovers \(x\)
at both.

\paragraph{The curve of rulings.}\label{par:rulings}
The curve of rulings of the pencil is \(\operatorname{Pic}^2(C)\).
Indeed over the algebraic closure, a degree-two pencil and its
complement in the hyperplane class \(H\) give the two rulings.
Multiplication of their sections is an isomorphism onto \(H^0(H)\)
unless the two pencils agree, by the base point free pencil trick.
Conversely each ruling cuts out such a pencil. The resulting double
cover extends over the four cones, where the rulings coincide.
The two rulings on a smooth quadric surface are separated by the
square root of its determinant, so the cover is \(D:s^2=g(x)\).
Its Jacobian is \(A\). Indeed \(I=c_4(A),\,J=2c_6(A)\), hence the
model \(Y^2=X^3-27IX-27J\) of
\href{https://arxiv.org/pdf/2208.14977\#page=2}{Fisher, \S2}
is the short form of \(A\) scaled by six. In particular
\([D]=2[C]\) as torsors under \(A\).

\subsubsection{One obstruction to halving a genus-one intersection}

Let \(L=\mathbb Q[\theta]\) with \(g(\theta)=0\). Take a linear
form \(\ell\) for the tangent plane at a smooth \(L\)-point of the
cone over \(\theta\). On \(C\) its divisor of zeros is twice
a degree-two divisor \(D_\theta\), since a tangent plane cuts a
double ruling on the cone. The four conjugate classes form the
torsor of halves of \(H\) in \(\operatorname{Pic}^2\).

We use the tangent-plane construction of
\href{https://mathe2.uni-bayreuth.de/stoll/papers/Stamminger-8descent.pdf\#page=28}{Stamminger, explicit 8-descent, \S\S3.2--3.6}.
Only a necessary condition is needed. If \([C]\in2\Sha\),
there is an everywhere locally soluble torsor \(Y\) and a map
\(f:Y\to C\) of type multiplication by two. This follows by pushing
the torsor out by \([2]\). Pullback kills the differences of the four
classes \(D_\theta\), since these are two-torsion and \(f^*\) on
degree zero is dual to \([2]\). Their common pullback class is
Galois invariant. It is represented by a rational divisor \(D_0\)
on \(Y\). Indeed the obstruction in \(\operatorname{Br}(\mathbb Q)\)
vanishes at every place by local solubility, hence vanishes globally by
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=250}{Milne, VIII, Theorem 4.2}.

Choose a rational hyperplane \(h\) and a function \(a\) over
\(\mathbb Q\) with divisor \(2D_0-f^*H_h\), where \(H_h\) is its
section of \(C\). Choose \(s\) over \(L\) with divisor
\(f^*D_\theta-D_0\). Comparing divisors gives

\[
 f^*(\ell/h)=\alpha\, a\,s^2,\qquad \alpha\in L^\times .
\]

Thus for some local points \(P_v\in C(\mathbb Q_v)\), the values
\(\ell(P_v)\) agree with a single global class modulo local rational
scalars and squares. We can avoid all exceptional divisors by
moving the points on \(Y\) locally. For any \(\delta\in L^\times\)
of square norm this forces

\[
 \prod_v \epsilon_v(P_v)=1,\qquad
 \epsilon_v(P)=\prod_{\mathfrak p\mid v}
       (\delta,\ell(P))_{L_{\mathfrak p}} .
\]

The projection formula removes the rational scalars, and Hilbert
reciprocity removes \(\alpha\). This direction requires no converse
about the fake Selmer set.

Two shortcuts make this test exhaustive.

\begin{itemize}
\item Over a local field the same pullback argument with a chosen
  origin shows that \(\ell(P)\) modulo scalars and squares is
  constant on each translate of twice the local elliptic curve.
  Use the map \(R\mapsto P_0+2R\) for each translate. This also
  follows from \href{https://mathe2.uni-bayreuth.de/stoll/papers/Stamminger-8descent.pdf\#page=38}{Stamminger, Theorem 3.6.5}.
\item If \(\delta\) is locally a rational scalar times a square,
  only the square class of \(\operatorname{Norm}\ell(P)\) matters.
  This is constant modulo the fourth power of the projective scale
  and squares. The four classes \(D_\theta\) sum to \(2H\), since
  the elements of \(A[2]\) sum to zero. Consequently
  \(\operatorname{Norm}(\ell/h)\) is a constant times a square
  over \(\mathbb Q(C)\), by taking the half divisor and descending
  a function for it.
\end{itemize}

\subsubsection{Local certificate}

Use the integral test element \(\delta\) and tangent coefficients
given in \texttt{check\_\allowbreak{}squarefree\_\allowbreak{}four.py}.
The checker identifies \(\theta\) in the quartic field, verifies
\(\ell^t=(1741M_1-(550+\theta)M_0)w\) for a vector \(w\)
with \(\ell w=0\) and \(\ell\ne0\), and checks

\[
 N_{L/\mathbb Q}(\delta)=(11\cdot1741)^2,\quad
 N_{L/\mathbb Q}(\text{coefficient ideal of }\ell)=3\cdot5\cdot11^2 .
\]

Both real values of \(\delta\) are positive. Away from the table
and infinity the symbol is trivial. Here is also why one point
suffices at the good prime 5. At any good odd prime away from
\(3,11,1741\), use primitive projective coordinates and divide
each tangent by its local content. The cone has rank three on the
special fibre, and its vertex misses the curve by smoothness.
On projecting away from the vertex the primitive tangent becomes
a tangent on a smooth integral conic. Its contact point is integral
by properness. Over the local integers the conic with this section
is a projective line and the primitive tangent restricts to a unit
times the square of a primitive linear form. Thus the valuation
of the evaluation has the parity of the removed content. Since
\(\delta\) is a unit, this determines the symbol.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rllc@{}}\toprule
Place & Smooth residue for \(z\) & Reason the sign is fixed & \(\epsilon_v\)\\\midrule
\(2\) & \((0,0,1,1),(0,1,0,1)\) & all lifts modulo eight & \(-1\)\\
\(3\) & \((2,2,2,2)\) & \(-\delta\) square locally & \(-1\)\\
\(5\) & \((3,1,4,2)\) & content & \(-1\)\\
\(11\) & \((5,2,0,2)\) & \(-\delta\) square locally & \(+1\)\\
\(31\) & \((19,18,30,6)\) & \(\delta\) square locally & \(+1\)\\
\(211\) & \((160,202,187,161)\) & \(\delta\) square locally & \(+1\)\\
\(431\) & \((311,259,57,372)\) & \(-\delta\) square locally & \(+1\)\\
\(1741\) & \((1191,1325,1680,524)\) & two distinct images & \(+1\)\\
 & \((1536,1377,1715,1263)\) &  & \\\bottomrule\end{tabular}\end{center}

At two the divided quadrics have exactly 32 primitive solutions
modulo eight as vectors. The tangent takes unit values and eight
fixes their local square classes. There is also a direct check of
the negative symbol, independent of the Hilbert-symbol routine.
For each value \(a\), the conic \(X^2-\delta Y^2=aZ^2\) has no
primitive solution modulo \(8\mathcal O_L\). The ring has 4096
elements and 112 squares. Since it is local and both coefficients
are units, one may scale either \(Z\) or \(X\) to one. The two
resulting tests are intersections of translated sets of squares.

At \(1741\) the two lifted values
are distinct even modulo rational scalars and squares. The checker
tries all four scalars \(1,2,1741,3482\) modulo squares. Since
Frobenius is a transposition, \(\#A(\mathbb Q_{1741})[2]=2\).
The local quotient by doubling has the same size, as doubling
is bijective on an open pro-\(1741\) subgroup. Thus both images
together exhaust it. At each finite prime the precision check
requires the absolute ideal precision to exceed the valuation of
the evaluation by more than twice the valuation of two.

The product is \(-1\) for every possible choice. Therefore
\([C]\notin 2\Sha\).

\subsubsection{Why the answer stops at four}

Since \(4[C]=0\) by the rational hyperplane bundle,
\([C]\) has nonzero image in the two-primary group modulo its
divisible subgroup. The two-primary group is cofinitely generated
by finiteness of its two-torsion. On its finite quotient the
Cassels--Tate pairing is nondegenerate and alternating for elliptic
curves, as recalled by \href{https://arxiv.org/pdf/math/9911267\#page=2}{Poonen and Stoll, \S1}.
A nonzero such group needs at least two generators. Both are already
accounted for by the Selmer plane. More explicitly the divisible
subgroup splits off, and the Kummer sequence bounds the sum of
the Mordell--Weil rank, the divisible corank and the finite
two-rank by two. Hence the rank and corank vanish and the primary
group is \((\mathbb Z/2^m)^2\) for some \(m\ge1\).

If \(2[C]=0\), then \(D\) has a rational point. Now
\(A(\mathbb Q)/2=0\), so the degree-two pencil on \(D\) has
a rational half in degree one, by translating the chosen point.
The unique effective representative would be a rational
ramification point, impossible since \(g\) is irreducible.
Thus \([C]\) has order four. In \((\mathbb Z/2^m)^2\) every
class outside the doubles has order \(2^m\), giving \(m=2\).
\hfill\(\square\)

\subsubsection{Replay and scope}

To search for such certificates, start with a binary quartic from
two-descent. In its root field search for \(\beta\) with norm in the
square class of the leading coefficient. Locally require
\(\beta\equiv t-\theta\) modulo scalars and squares for some soluble
quartic argument \(t\). This gives two quadrics by imposing
\(\beta z^2\in\langle 1,\theta\rangle\) for \(z\in L\). Here the
chosen norm was \(-3\). On a singular pencil member solve the ternary
conic after projection from its vertex to get a tangent. Search for
a test element among square-norm classes of units away from
\(2,3,11,31,211,431,1741\), trying ratios of the local readings
\(t-\theta\) modulo scalars and squares. Only the displayed matrices,
tangent and test element enter the verification, so completeness
of either search is unnecessary.

As a separate check, the central-value routine from
\texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py}
uses 280232 Fourier coefficients and gives
\(14.03184<L(A,1)<14.03185\). For the positive sign, sum
\(2a_n e^{-2\pi n/\sqrt N}/n\) with outward rounding. The tail
after \(B\) is at most \(4t^{B+1}/(1-t)\) for
\(t=e^{-2\pi/\sqrt N}\) by the divisor bound on \(a_n\).
Neither a BSD order nor analytic finiteness is used above.

The obstruction is specific to this curve. Positive strict dimension
alone does not imply a lift. Section~\ref{sec:exponent-eight} gives exponent eight at another
squarefree conductor. Infinitude for either prescribed exponent
remains open here.

\subsection{An elliptic primary group of exponent eight}\label{sec:exponent-eight}
The tangent-plane calculation in Section~\ref{app:four} stops a
lift at four. Here a second explicit cover lets us carry out one more
halving and certify where the process stops.

\begin{theorem}[Exact exponent eight above 431]\label{th:eight}
The elliptic curve

\[
 A:\quad y^2+xy+y=x^3-360x^2+301928x-386838623
\]

is semistable of conductor \(154\,342\,503\,767=431\cdot3643\cdot98299\).
Its two-torsion is isomorphic over \(\mathbb Q\) to that of
\([1,0,0,0,-1]\) of conductor \(431\). It satisfies

\[
 \operatorname{rank} A(\mathbb Q)=0,\qquad
 \Sha(A/\mathbb Q)[2^\infty]\simeq(\mathbb Z/8)^2 .
\]
\end{theorem}

The key is to do two different things with the same four labels. A
global square-class match \emph{with a choice of product sign} halves an
intersection of quadrics. On the resulting cover a section with even
zero divisor gives a reciprocity obstruction to halving again. We
certify evenness by taking a norm down to the original intersection
and excluding two zeros in one fibre. This keeps the largest displayed
equations in four variables.

The exact checker \texttt{check\_\allowbreak{}squarefree\_\allowbreak{}eight.py}
contains the long coefficients and all local witnesses. The proof uses
no analytic order formula.

\subsubsection{The available two dimensions}

\paragraph{Proof.} In \(K=\mathbb Q[t]/(t^3-t-8)\) the abscissae of the
nonzero two-torsion are conjugate to \((t^2-1)/4\) on the base curve
and to \((1439t^2-507t)/8\) on \(A\). Matching the three points is
linear over \(\mathbb F_2\). The field discriminant is \(-431\) and
the action is the full \(S_3\). Direct reduction gives discriminant
\(-431(3643\cdot98299)^2\) for the displayed equation, split
multiplicative reduction at all three odd bad primes and \(a_2=1\).
Both added Frobenius elements on the residual space are transvections.
The modular interpretation uses
\href{https://annals.math.princeton.edu/1995/141-3/p01}{Wiles, Theorem 0.4}.
Irreducibility at two makes passage to the optimal curve harmless
since an isogeny kernel of even order contains the full two-torsion
and we can remove a multiplication by two.

Use Theorem F~(\xref{III}{th:selmerline}) with the
\hyperref[app:four]{cubic calculation for the exponent-four example}.
The norm-positive unit and the two ramified columns are
\[
 13-6t,\qquad 3643(-11t^2+9t+33),\qquad 98299(15t^2+17t+45).
\]
The class number is one and the first unit is fundamental. At its
own prime each of the last two columns has valuations \(2,1\) at
the linear and quadratic places and norm the fourth power of the
prime. Thus they supply the two allowed valuation bits. Reading
the odd unit bits after removal of these powers and the three
dyadic residues modulo four in root order \(24,13,27\bmod32\) gives
\[
 M=\begin{pmatrix}1&1&0\\1&1&0\end{pmatrix},\qquad
 U=\begin{pmatrix}0&1&1\\1&0&1\\1&1&0\end{pmatrix}.
\]
The strict kernel has dimension one. The image \(U(\ker M)\) is
spanned by \((1,1,0)\), exactly the connected line since the three
abscissa valuations are \(0,0,-2\). Thus \(\dim\operatorname{Sel}_2(A)=2\).

\subsubsection{The order-four candidate}

Let \(C\subset\mathbb P^3\) have equations \(z^t M_i z=0\) with
\[
 M_0=\begin{pmatrix}
 -1267&-93&-155&709\\-93&-1947&587&1513\\-155&587&372&1792\\709&1513&1792&-60
 \end{pmatrix},\quad
 M_1=\begin{pmatrix}
 613&45&75&-343\\45&942&-284&-732\\75&-284&-180&-867\\-343&-732&-867&29
 \end{pmatrix}.
\]
Then \(\det(98299 M_1+(47559-x)M_0)=98299^2 g(x)\), where
\[
 g(x)=-972x^4+1552x^3-2771x^2+5740x-568 .
\]
This quartic is irreducible. The discriminant of the original binary
pencil determinant is \(2^8\Delta_A\). Thus \(C\) is a smooth
genus-one intersection with good reduction outside \(2N\), where
\(N\) is the conductor. The rational hyperplane class \(H\) has degree four, so \(4[C]=0\).
By the \hyperref[par:rulings]{ruling argument},
\(\operatorname{Pic}^2(C)\) is the smooth model of \(s^2=g(x)\).
The invariants \(I=c_4(A), J=2c_6(A)\) identify
the Jacobian with \(A\) by \href{https://arxiv.org/pdf/2208.14977\#page=2}{Fisher, \S{}2}.
We will prove \(2[C]\ne0\) after excluding a further halving.

\subsubsection{A reusable halving criterion}

\begin{proposition}[Oriented halving with persistent labels]\label{th:halving}
Let \(X\) be an everywhere locally soluble genus-one torsor under
an elliptic curve \(E/\mathbb Q\), and \(H\) a rational divisor class
of degree \(2d>0\). Index its four halves in \(\operatorname{Pic}^d\)
by their étale algebra \(L\). Choose conjugate sections \(\ell_i\)
of \(H\) cutting out \(2D_i\), one effective divisor \(D_i\) in each
half class. Such choices exist. Over each field of definition the
curve is everywhere locally soluble, so the Brauer obstruction to
representing a rational class by a divisor vanishes locally and
hence globally by \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=250}{Milne, VIII, Theorem 4.2}.
Use Riemann--Roch in positive degree. The sum of the four half
classes is \(2H\), since the elements of \(E[2]\) sum to zero.

Here is an exact test for \([X]\in2\Sha(E)\). Seek \(\alpha\in L^\times\)
and a rational section \(q\) of \(2H\) such that, with \(l_i=\ell_i/\alpha_i\),
\[
 \prod_i l_i=q^2.
\]
At every place require a point \(z\in X(\mathbb Q_v)\) off the zeros,
a scalar \(c\in\mathbb Q_v^\times\) and \(u\in(L\otimes\mathbb Q_v)^\times\)
such that in one trivialisation
\[
             u_i^2=c\,l_i(z),\qquad \prod_i u_i=c^2q(z).                 \tag{E1}
\]
The sign of \(q\) is chosen globally. The product condition selects
one of two components of the projective square roots. The class
is divisible by two in \(\Sha\) if and only if the test succeeds.
On the resulting half there is a class of twice the original
degree whose four halves carry the same Galois action.
\end{proposition}

\paragraph{Proof of the criterion.} To see sufficiency, take the smooth completion \(Y\) of (E1) with
projective coordinates \([u]\) in the projectivisation of \(L\).
Over the algebraic closure, adjoining the square roots of the three
ratios \(l_i/l_1\) gives an étale cover of degree four. Indeed the
half divisors of the ratios represent the three nonzero classes of
\(E[2]\), with just the one relation given by their sum. Even
valuations give étaleness. The sign fixes the dependent root.
Thus \(Y\) is geometrically connected of genus one. Pullback on
Jacobians kills \(E[2]\) and has degree four. It factors uniquely
through \([2]\) by an isomorphism defined over the ground field.
Dualising identifies \(\pi:Y\to X\) with a map of torsors of type
\([2]\). In particular \(2[Y]=[X]\). The local conditions put
\([Y]\) in \(\Sha\).

Conversely, given such a locally soluble half, the four pullbacks
\(\pi^*D_i\) have a common rational class \(H'\) of degree \(4d\),
represented by a rational divisor as above. Fix an isomorphism
\(2H'\simeq\pi^*H\) of line bundles over the ground field. Choose
conjugate sections of \(H'\) with divisors \(\pi^*D_i\). Their
squares differ from the pulled-back \(\ell_i\) by constants,
giving \(\alpha\). Their product descends to a section \(q\) of
\(2H\). Indeed \(\sum D_i\sim 2H\) over the ground field and the
product differs from the pullback of a section with that divisor
by a rational constant. Local points can avoid finitely many
zeros. This proves necessity. On the constructed cover the same
sections are recovered from the projective roots by their ratios,
whose divisors are \(\pi^*(D_i-D_j)\). In the application the
four \(\ell_i\) span the linear forms, so the projective roots
have no common zero and give \(H'\) directly.

\paragraph{The labels persist.} The halves of \(H'\) have the same Galois
set as the halves of \(H\). Choose geometric origins compatible
with \(\pi=[2]\), and use the sum coordinate on each Picard variety.
If \(D_i\) has coordinate \(d_i\), its pullback has coordinate
\(2d_i\), by summing the four preimages of each point. Thus the
halves upstairs again have coordinates \(d_i\). If the two origins
move by \(t_Y,t_X\) under Galois then \(2t_Y=t_X\), so the affine
translations on these coordinates are \(2d\,t_Y=d\,t_X\).
The identification also respects change of compatible origins.
In particular the test can be iterated in the same étale algebra.
At every successful step the order of a nonzero two-primary class doubles.

\subsubsection{The half at this level}

For \(X=C\) the four halves of \(H\) are the rulings of the cones.
Write
\[
 \begin{aligned}
 L&=\mathbb Q[w]/(w^4-1459w^2-29144w-162732),\\
 \theta&=(-115w^3+1608w^2+144610w+1361780)/52974 .
 \end{aligned}
\]
Then \(g(\theta)=0\), and \(\operatorname{disc}L=-16\cdot431\cdot3643^2\).
The checker uses the labels \(w_i\) conjugate to \(w\). The section
called ll is a tangent plane to the cone at \(\theta\). Its row is
\(v^t(98299 M_1+(47559-\theta)M_0)\) for an isotropic vector \(v\)
outside the vertex. Thus its zero divisor on \(C\) is twice a
ruling. The four rows are independent. The checker uses a0 of norm
\(-2140\) as \(\alpha\), and qvec in monomial order
\(z_1^2,z_1z_2,\ldots,z_4^2\) by rows as \(q\). It verifies
\(\prod l_i=q^2\ne0\) in the homogeneous ring of \(C\).

At the real place set \(z=(x,y,1,1)\). Sturm's test gives two real
roots of the resultant in \(y\) and a linear elimination recovers
\(x\). Move off the zero divisors. There are two real embeddings of
\(L\), and the two real radicands have the same sign by the norm.
Choose \(c\) accordingly and adjust one real root to get (E1).

At \(p=2,431,3643,98299\) the checker supplies \(c,z,u\) in
witnesses. It verifies both equations on \(C\) modulo \(p^n\) and
computes the minimum valuation \(s\) of the two-row Jacobian minors.
With \(n>2s\) the two-variable Hensel lemma corrects \(z\) modulo
\(p^{n-s}\). Take \(h=14\) at two and \(6\) otherwise. Here
\(n-s\ge h+4\). At each place of ramification index \(e\) over \(p\),
both \(u\) and \(\alpha\) are integral of valuation at most \(e\).
The square equation holds to precision \((h+2)e\), still so after
correcting \(z\). Hensel at \(u\) loses at most \(2e\). Hence its
norm is correct modulo \(p^h\). The same holds for \(c^2q(z)\)
by the displayed precision and the denominators of qvec. Its
valuation is less than \(h-1\), distinguishing the two signs.
This proves (E1), including at two.

At all other odd primes \(p\), \(L\) is étale locally over the
integers and the pencil is smooth as an intersection. The content
ideal of ll divided by \((\alpha)\) has even valuation at every
place here. This is the vertical order of \(l_i\), since a primitive
linear form cannot vanish on the entire special fibre. All
horizontal orders are even as well. After unramified splitting,
each ratio defining the cover is a unit times a square locally
on the smooth integral model, by factoriality of regular local
rings. Adjoining the square roots of the units extends the cover
by finite étale normalisation. The smooth proper special fibre is
geometrically connected by constancy of geometric components, and
has genus one. Hasse and Hensel give a local point. We have proved
that \(Y\) is everywhere locally soluble and \(2[Y]=[C]\).

\subsubsection{Certifying a second tangent by its norm}

We now test whether \([Y]\) has a half. The construction of
\href{https://mathe2.uni-bayreuth.de/stoll/papers/Stamminger-8descent.pdf\#page=97}{Stamminger, \S{}\S{}3.2--3.6 and \S{}8.4}
suggests looking at the points of fourfold hyperplane contact on
\(C\). Here we certify the resulting sections directly, without
requiring any assertion about the completeness of a search for them.

In the notation of (E1) set \(c=1\) geometrically. Let \(\mu_i\)
be the conjugates of the row m0 evaluated on \(z\). The checker
constructs linear forms \(\nu_i\) with \(\mu_i^2=l_i\nu_i\)
on the corresponding cones. The sections \(V_i=\mu_i/u_i\) of
\(H'\) are regular since \(V_i^2=\nu_i\). When working with a
general representative in (E1), use \(V_i=c\mu_i/u_i\).

Fix a label \(i\). Use the two rows aa and bb in the checker,
evaluated at \(w_i\), as \((d_0,\ldots,d_3)\) and
\((e_0,\ldots,e_3)\). Set
\[
 (a_i,b_i)=(d_0,e_0),\qquad
 (a_j,b_j)=\sum_{k=0}^2(d_{k+1},e_{k+1})w_j^k\quad(j\ne i).
\]
Our test section and its four summands are
\[
 f_i=\sum_j y_j,\qquad y_j=a_j u_j+b_j V_j,\qquad
 h_j=y_j^2=a_j^2l_j+2a_jb_j\mu_j+b_j^2\nu_j .
\]
Thus \(f_i\) is defined over the \(i\)-th copy of \(L\). The deck
translations act through even changes of signs modulo simultaneous
negation. Multiply the four evaluations, taking representatives
that keep sign \(i\) positive. The resulting section of \(2H\) is
\[
 F_i=2\sum_j h_j^2-\left(\sum_j h_j\right)^2+
          8\frac{\prod_j(a_jl_j+b_j\mu_j)}{q}.
\]
Indeed \(u_j y_j=a_jl_j+b_j\mu_j\) and \(\prod u_j=q\).
Changing the distinguished positive coordinate negates two of
the four representatives and preserves the product.

Two checks suffice to prove that every zero of \(f_i\) is even.

\begin{enumerate}
\item The checker proves \(qF_i=q\,z^t D z\) modulo both quadrics
   with \(D\) symmetric of rank one over \(L\). It uses the
   cubic algebra of the other three roots over \(L\) to take
   traces and determinants. It first solves for a quadratic
   representative, then adds a pencil member, linearising the
   two-row minors. The final rank and identity are checked again.
   Since \(q\ne0\) on the generic point, \(F_i\) has even zeros.
\item If two sheets give zero at the same \(z\), subtracting their
   evaluations shows that one pair of summands cancels and so
   does the complementary pair. Thus \(h_i=h_j\) for some
   \(j\ne i\). This argument extends across zeros of \(u_j\)
   by regularity of the sections and the sign action. The checker
   intersects the norm hyperplane (the first row of \(D\)) with
   \(h_i=h_j\) and restricts both quadrics to the resulting
   line. At the split prime \(13873\) they have no common
   projective zero, by a polynomial gcd and the point at infinity,
   for every ordered pair of distinct roots. Properness excludes
   a common zero in characteristic zero.

\end{enumerate}
The order of \(F_i\) at a zero is the sum of the orders on the
four sheets, since the map is étale. Only one sheet contributes.
Consequently \(\operatorname{div}_0 f_i=2D'_i\) with
\(2[D'_i]=H'\). A square norm alone would not have sufficed.

\subsubsection{Why a further half is impossible}

Take \(\gamma\) from gamma0. It is integral, positive at both
real places, and has norm \(98299^2\). For any local point \(P\)
of \(Y\) off the exceptional divisors form the sign
\[
 \epsilon_v(P)=\prod_{\mathfrak p\mid v}
                    (\gamma,f(P))_{L_{\mathfrak p}} .
\]
The square norm makes this independent of a common rational local
scale. If \(Y\) has an everywhere locally soluble half, the
necessity argument for (E1) applied to the \(D'_i\) gives
\(f(P_v)=\beta c_v s_v^2\) for suitable points simultaneously,
with \(\beta\in L^\times\), \(c_v\in\mathbb Q_v^\times\).
Even if some classes coincide the pullback argument still works,
since their differences are killed by two. The projection formula
and Hilbert reciprocity would then give \(\prod_v\epsilon_v(P_v)=1\).

\paragraph{Local variation at the bad primes}

At \(431,3643\), respectively, \(\gamma,3643\gamma\) are squares
locally in \(L\). The norm of \(f\) is a constant times a square
in a rational trivialisation. Indeed \(\sum D'_i-2H'\) represents
a rational two-torsion class, necessarily zero. Thus one evaluation
suffices at each of these primes.

For \(2,98299\) we transfer variation to the cheaper evaluation
of the original tangent ll on \(C\). Here are details of the transfer.

\begin{itemize}
\item The labels form a transitive set of four by irreducibility of
  \(g\). The permutation image surjects onto \(S_3\) on differences.
  Its order is divisible by twelve, and \(A_4\) has no such quotient.
  It is \(S_4\). By the persistence of the labels, the map
  \(i\mapsto[D'_i]\) to the halves of \(H'\) is an equivariant
  self-map of this set. A point stabiliser fixes only that point,
  so it is the identity.
\item Choose local origins on the two curves and identify them by
  translation in the common elliptic coordinates, independently
  of the degree-four map. The differences \([D'_i-D_i]\) are the
  same for every \(i\) by the sum-coordinate description. Represent
  this invariant class by a local rational divisor \(D_*\), using
  the local origin. After trivialising the bundles by rational
  sections with divisors \(H'_0,H_0\), the ratio of the two
  evaluations has divisor
  \(2(D'_i-D_i-D_*)+(2D_*-H'_0+H_0)\).
  The first summand is twice a principal divisor over the local
  label field and the second is rational principal. Thus the
  ratio is constant modulo rational scalars and squares up to a
  fixed tuple of constants. Constancy of the symbol for ll
  implies constancy for \(f\), possibly with a different value.

\end{itemize}
Here is why just four images of ll at two, and two at \(98299\),
are exhaustive. Over \(k=\mathbb Q_p\) the projective square class
of ll is constant on translates of \(2A(k)\) by the pullback
argument applied to \(R\mapsto P_0+2R\). At \(98299\) the quotient
has size two by transvection and invertibility of two on an open
pro-\(p\) subgroup. At two its size is eight, since all two-torsion
is rational and doubling has index two on a sufficiently small
formal subgroup. Forgetting the product sign identifies pairs here.

For the last assertion choose any origin \(O\in C(k)\) off the
zeros, and take the projective square roots of
\(\ell_i(P)/\ell_i(O)\). The component through the all-ones point
is \([2]:A\to C\) with origin \(O\). Its deck group is the
even signs modulo the diagonal, identified with \(A[2]\).
The other component is its twist by the odd signs modulo the
diagonal. These four odd signs are indexed by the exceptional
coordinate. Their torsor is exactly the torsor of halves of \(H\).
Indeed the identification of even signs with differences of
labels is equivariant (the pair and its complement have the same
difference), and agrees with the deck identification because the
only automorphism commuting with the global \(S_3\) is the identity.
For this last use of global equivariance one can use \(Y\to C\)
over \(\mathbb Q\) first. Over the algebraic closure, coordinatewise
rescaling identifies it with the component through the all-ones
point over \(O\), over the identity of \(C\). Such identifications
differ by translations and preserve the actions on the Jacobian
and by the even signs.

In coordinates based at \(O\), the odd-sign torsor therefore
represents the Kummer class of \(h=[H-4O]\). It is nontrivial
since neither dyadic place of \(L\) has degree one. The two
fibres over \(P\) have torsor classes \(\partial(P-O)\) and
\(\partial(P-O)+\partial h\), where \(\partial\) is the local
Kummer map. A rational projective root on either component
is exactly equality modulo scalars and squares. Thus \(O\)
and \(O+h\), and likewise their translates by doubling, have
the same image. We may start at any \(O\), and changing \(O\)
does not change \(h\bmod 2\). This gives at most four images.

The routine classes exhibits the indicated numbers of distinct
images, testing all rational scalar square classes in each case.
Their symbols for ll are all \(-1\). The routine point evaluates
the actual \(f\) on (E1), giving \(+1\) at all four bad places.
For precision, in units of the valuation of \(p\) the errors of
\(u\) have order at least \(h\) with \(h=14,6\) as above.
The denominator in \(\mu\) costs at most one, and inversion of
\(u\) costs at most two. The rows aa and bb are integral. The
checker requires the remaining precision to exceed the valuation
of each evaluation by more than twice that of two. This fixes
the square class. At infinity positivity gives \(+1\).

\paragraph{All good places, including primes dividing the large coefficients}

Fix a good odd \(p\) and a place \(\mathfrak p\mid p\) of \(L\).
Write \(m_{\mathfrak p}\) for the minimum valuation of the entries
of the rank-one matrix \(D\) above. Then
\[
          v_{\mathfrak p}(f_i(P))\equiv m_{\mathfrak p}/4\pmod2
\]
for a common normalisation. To see this, work over an unramified
splitting extension. Use primitive \(z\) and a chart on which
one coordinate is a unit. Each \(l_j\) is locally a square times
a unit on the integral model. Hence \(c\) can be taken to be a
unit after common scaling. Locally one may adjoin its square
root étale, so the convention \(c=1\) costs only a unit. At the
generic point of the special fibre all four translates of \(f_i\)
have the same order, since the special fibre upstairs is
geometrically integral and the sign changes extend over the
model. Their product has order \(m_{\mathfrak p}\). Indeed the
primitive reduction of a rank-one quadratic form is a nonzero
multiple of a linear square and the special curve lies in no
hyperplane. This computes the vertical order. Every horizontal
order of \(f_i\) is even, also across the apparent denominators
in \(V_j\). In the regular local ring at a specialisation, removing
the vertical factor therefore leaves a unit times a square.
This proves the parity assertion for all evaluations off the zeros.

Here \(\gamma\) is a unit, so a negative symbol occurs precisely
when this vertical order is odd and the residue of \(\gamma\)
is nonsquare. Factoring the fractional ideal of the entries of
\(D\) gives exactly three such places, of norms
\[
                             5,\qquad 109^2,\qquad 191 .
\]
The global sign is \(-1\) for every choice of points. Hence
\([Y]\notin 2\Sha(A/\mathbb Q)\).

\subsubsection{The whole primary group}

The two-primary group is cofinitely generated since its two-torsion
is finite. The image of \([Y]\) in the quotient by its divisible
subgroup is nonzero modulo doubles. The Cassels--Tate pairing on
that finite quotient is perfect alternating for elliptic curves
(\href{https://arxiv.org/pdf/math/9911267\#page=2}{Poonen--Stoll, \S{}1}).
Thus it needs at least two generators. The Kummer sequence bounds
the sum of this two-rank, the divisible corank and the Mordell--Weil
rank by the two available dimensions. Consequently both ranks
vanish and the entire primary group is \((\mathbb Z/2^m)^2\).

Now \(A(\mathbb Q)/2=0\) by rank zero and irreducibility. If
\(2[C]=0\), then \(s^2=g(x)\) has a rational point. With that
origin the degree-two pencil has a rational half of degree one
since \(A(\mathbb Q)/2=0\). Its unique effective representative
would be a rational branch point, impossible by irreducibility.
Hence \(C\) has order four and \(Y\) has order eight. Every class
outside the doubles of \((\mathbb Z/2^m)^2\) has order \(2^m\).
This gives \(m=3\) and proves the theorem.

\subsubsection{Reusing the construction}

\paragraph{Finding the section.} For a label \(i\) take the four geometric
points \(P_a\) with \(2P_a\sim D_i\) on \(C\). They have
\(4P_a\sim H\). The divisors \(\pi^*P_a\) all have the same class
\(B_i\) since their differences pull back from two-torsion.
Thus \(2B_i=H'\). The four sections \(s_a\) cutting them out
form a geometric basis of \(H^0(B_i)\). Indeed their lines are
eigenlines for the translations of the cover, after linearising
by one pullback bundle. Their characters are distinct since an
invariant ratio would descend with divisor \(P_a-P_b\).
For \(a\ne b\), \(P_a+P_b\) belongs to one of the other three
pencils. Thus \(s_as_b\) can be found up to scale in its
two-dimensional space of pulled-back sections. These mixed terms
suggest working in the six coordinates of the exterior square.
Two independent decomposable bivectors with wedge product zero
represent planes meeting in a line. To search for this line solve
the Plücker quadric and its polar equation on a second point of
the same quadric. Squaring a section on the common line gives
a candidate \(f_i\). This describes the search motivation. All
scaling and descent issues for the candidate are checked directly
by the rational identities and the even-divisor test above.

\paragraph{Stopping at any height.} Starting with a locally soluble class
of exact order four, (E1) is a necessary and sufficient test for
that class to lift to order eight. In a finite two-primary
group with two generators and perfect alternating pairing this is
equivalent to exponent at least eight. More generally, for \(h\ge2\)
one can seek a chain of \(h-2\) successes followed by a negative
reciprocity product. For an irreducible residual representation
and a Selmer plane, it suffices to start with a pencil as above
with irreducible quartic. The same final Kummer argument proves
rank zero and exact group \((\mathbb Z/2^h)^2\). The obstruction
is sufficient for stopping. Failure to find a negative product
is inconclusive. The four labels persist, but the divisor degrees
and the sections used to read them change.

\paragraph{A fixed finite search through the tower}

One can bound the number of global choices in (E1) \emph{before}
finding the sections on the next cover. For this pencil put
\(S=\{2,431,3643,98299,\infty\}\). The bound is sixteen oriented
choices at each stage. If a stage succeeds, exactly four isomorphism
classes of everywhere locally soluble covers occur over that stage.

Here is the reduction, valid more generally after enlarging \(S\)
to contain two, the archimedean places, the primes of bad reduction
of \(X\), those ramifying in \(L\) and enough primes to kill the
class group of \(L\) away from \(S\). Work on the smooth proper
model away from \(S\). Extend \(H\) by closing up a divisor and
scale the rows \(\ell_i\) by a single element of \(L^\times\)
to have vertical order zero everywhere outside \(S\). The latter
uses principality of fractional ideals over the ring of \(S\)-integers.
At an outside prime, evaluation in an integral generator of the
bundle has even order at every place above that prime. This follows
from the even horizontal divisor and regularity, just as in the
good-prime proof above. Thus (E1) forces the valuation parities
of \(\alpha\) over that prime to agree. Remove the common odd
parities by a rational scalar, and the remaining even valuations
by a square in \(L\), again using principality. It suffices to search
\[
  \mathcal O_{L,S}^{\times}/
       \big(\mathcal O_{\mathbb Q,S}^{\times}
                       \mathcal O_{L,S}^{\times 2}\big).
\]
Changing \(\alpha\) by \(b v^2\) changes the matching \(q\) by
\(1/(b^2 N(v))\) and the projective roots by \(1/v\). Conversely
each candidate satisfying the section identity has automatic local
points outside \(S\) and again gives good reduction there, by the
étale extension argument. The same \(S\) works inductively.

There are nine finite places of \(L\) above \(S\). The class
group has order two and is generated by a place above two.
The checker certifies the class group and computes the norm map on
the twelve binary unit generators using sign and the four rational
valuation parities. It has rank four. The five rational unit bits
inject since the point stabiliser \(S_3\) in \(S_4\) lies in no
index-two subgroup. They are in the kernel of the norm on square
classes. The identity \(\prod_i(\ell_i/\alpha_i)=q^2\) fixes one
norm square class, since \(\sum D_i\sim2H\) rationally.
This leaves \(12-5-4=3\) bits and the two choices of sign of
\(q\). In particular this bound concerns global candidates, not
the cost of constructing sections or solving the local equations.

Finally, given one everywhere locally soluble cover of type \([2]\), all others over
the same base curve are twists by \(H^1(\mathbb Q,A[2])\).
Indeed over the algebraic closure they are isomorphic over the
base and the deck translations are exactly \(A[2]\). A twist has
a local point precisely when its image in \(H^1(\mathbb Q_v,A)\)
vanishes, by translating the local origin on the original cover.
Thus the everywhere locally soluble twists are indexed by \(\operatorname{Sel}_2(A)\),
of size four. The criterion represents all of them. At our first
step one witness therefore forces four locally soluble covers over \(C\).
At the next step the negative sign excludes all choices over \(Y\).

\subsubsection{Infinitely many raises preserving the old Selmer space}

\begin{proposition}[Transporting the Selmer space at squarefree level]\label{th:raisedtransport}
Start at either of the squarefree examples of exponent four or eight.
There are infinitely many choices of one additional transvection
prime \(q\) and a semistable elliptic curve of conductor \(Nq\)
with the same marked two-torsion such that
\[
  \operatorname{Sel}_2(A_{\rm old})\subset
  \operatorname{Sel}_2(A_{\rm new}),
\]
\[
  \dim\operatorname{Sel}_2(A_{\rm new})-
  \dim\operatorname{Sel}_2(A_{\rm old})=
   \begin{cases}1&\text{split multiplicative at } q,\\
                 0&\text{nonsplit multiplicative at } q .
   \end{cases}
\]
The inclusion is inside the same cohomology group. The construction
can be repeated, with the old local equations preserved to any
prescribed finite precision at their bad primes and at two.
\end{proposition}

\paragraph{Proof.} Write \(x_t=(at^2+bt)/8\), and take the monic cubic on
the conjugate abscissae as the right side after completing the square.
Subtract \((x+1)^2/4\) to recover \(a_1=a_3=1\). Put
\[
 B=b-at,\qquad F(a,b)=N_{K/\mathbb Q} B=b^3-a^2 b-8a^3,\qquad
 \Delta=-431(F(a,b)/64)^2 .
\]
The last formula follows by taking differences of the three
abscissae. The seeds \((a_0,b_0)\) are \((447,1189)\) and
\((1439,-507)\) respectively. Use subscripts zero for old data,
including \(B_0,F_0\). Let \(S_0\) consist of two and the old
bad primes. It contains every prime dividing \(F_0\).

Choose \(D\) a sufficiently divisible positive integer supported
on \(S_0\) with \(|F_0|\mid D\). Take
\((a,b)=(a_0,b_0)+D(m,n)\). Over each prime in \(S_0\) require
\(B/B_0\) to be as close to one as needed, in particular a square
at every place above it. This follows by increasing the exponents
in \(D\). The translated cubic
\[
               -F(a_0+Dm,b_0+Dn)/F_0
\]
is integral and has constant term \(-1\), hence is primitive
with no fixed prime divisor. The homogeneous form before
translation, \(-\operatorname{sgn}(F_0) F\), is primitive and
irreducible by the minimal polynomial of \(t\). Apply
\href{https://ora.ox.ac.uk/objects/uuid\%3Af9bbed32-c170-427e-b683-8fd72a426827/files/m98f5c889f0f41496bdbd5f3cfca2b711}{Heath-Brown and Moroz, Theorem 1}
to obtain infinitely many prime values \(q\notin S_0\).

Write \(\xi=B/B_0\), of norm \(-q\). In particular
\(q\equiv-1\bmod431\) by our choice of precision, so
\((-431/q)=(q/431)=-1\). The valuation of \(F\) at \(q\)
is one, hence \(a\) is a unit there and \(r=b/a\bmod q\)
is the unique linear root of the cubic for \(t\). The other
two roots have the same new abscissa modulo \(q\) since their
sum is \(-r\). The linear root has a different abscissa since
\(3r^2-1\ne0\). This gives a node with discriminant valuation
two. The old reductions stay unchanged by closeness, and
the equation is integral at two by the same choice of \(D\).
This gives the required conductor and permits iteration.

Use ordinary two-descent in the fixed norm-square kernel in
\(K^\times/K^{\times 2}\), as in \href{https://www.impan.pl/shop/en/publication/transaction/download/product/83397}{Stoll, \S{}4, Proposition 4.2, Lemmas 4.3--4.4 and Proposition 4.6}
.
A square rescaling of the abscissae clears dyadic denominators
without changing any square classes. The local Kummer subspaces
at \(S_0\) are unchanged for sufficiently high precision. Indeed
represent their finitely many elements by points off the roots
and infinity. At fixed \(x\) the nonzero square giving the ordinate
after completing the square stays a square, and \(x-x_t\) retains
all its local square classes. The local dimensions are unchanged
since the étale algebra is fixed. At infinity the norm kernel
is trivial. At other good odd places the condition is even valuation.

The principal fractional ideal of \(\xi\) is the degree-one prime
\(\mathfrak q\) above \(q\). For any old Selmer representative \(z\)
the valuations away from \(S_0\) are even, and its real sign is
positive by the square norm. Apply Hilbert reciprocity~\cite{V-MilneCFT}
over \(K\) to \((z,\xi)\). At the old places \(\xi\) is square,
at infinity \(z\) is square, and away from these and \(\mathfrak q\)
both valuations are even. Thus \(z\) is a square at \(\mathfrak q\).
At the quadratic place over \(q\) it has even valuation and square
norm, hence is square there too, by the residue-field norm. This
proves the inclusion, independently of the sign at \(q\).

There is just one possible new valuation bit, at the quadratic
place, as the norm forces even valuation at \(\mathfrak q\).
Its candidate is \(Z=-q\xi\) of norm \(q^4\), square at all old
places, with valuations \(2,1\) above \(q\). Its linear component
is square. To see this, write \(\xi_1,\xi_2\) for the two local
components. Then \(Z_1=\xi_1^2 N(\xi_2)\). The norm of the
quadratic unit reduces modulo \(q\) to
\[
      a^2(3r^2-1)(b_0-a_0r)/F_0 .
\]
Here the derivative is the product of the differences from the
other two roots. Apply the same reciprocity argument to
\(( (3t^2-1) B_0/F_0,\xi)\). The first entry is positive at the
real place and supported on \(S_0\), since the derivative has
norm \(4\cdot431\). This proves the claimed squareness.

Finally the new local Kummer image at \(q\) has size two.
A point reducing away from the node gives trivial image.
For an integral abscissa away from the node the quadratic component is a unit of
rational residue, hence square, and the norm gives the linear
component. Near infinity the leading term gives the same conclusion
by removing a square (the ordinate squared is asymptotic to \(x^3\)
in the local field). At the node the two conjugate differences
have equal positive valuations and differ by an element of
valuation one, so each has valuation one. The linear component
has residue the double abscissa minus the simple one. This is a
square precisely in the split case, by the tangent cone.
Consequently \(Z\) has the required local image exactly in that
case. The norm and the valuation determine the quadratic
component once the linear square class is specified. Any class
meeting the conditions away from \(q\) differs from an old
Selmer class by zero or \(Z\), since removing the new valuation
bit restores the old good-prime condition at \(q\). All old
classes vanish locally there. This proves the dimension formula.

This construction preserves both initial mod-two classes at
arbitrarily many squarefree levels. It does not identify their
higher lifts or even exclude new rational points. Those depend
on the new curve. Infinitude at either exact exponent and
existence for every \(h\) remain open here. The twist constructions
of Theorems G and H use squared conductor primes and do not supply
this step.

\subsubsection{Replay}

Run from the extracted archive with SageMath 10.9 and PARI/GP 2.15.4.

\begin{verbatim}
sage -python replay/check_squarefree_eight.py
\end{verbatim}

The checker uses the cubic and central-value routines \texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py}.
As a separate check, the positive-sign sum
\(2\sum a_n t^n/n\), \(t=\exp(-2\pi/\sqrt N)\), through
\(B=1\,571\,456\) terms gives \(24.5723<L(A,1)<24.5724\),
including the tail bound \(4t^{B+1}/(1-t)\) from the divisor
bound on \(a_n\). The rank and primary group above were obtained
algebraically.

\section{Higher lifting at squarefree conductor}\label{sec:lifting}

Changing the two coefficients of a cubic can keep the residual representation
and change the four-torsion. For the two known Selmer planes we can measure
this change by one quadratic residue in a \emph{fixed} extension of the cubic
field. At every later step we can test the obstruction at one \emph{fixed}
old conductor prime. The extension used to construct the later test varies.

The \hyperref[th:exponentfour]{exponent-four} and
\hyperref[th:eight]{exponent-eight} curves supply the starting
planes. The results below give a stopping test and finite examples.
Infinitude at any prescribed exponent in this construction is open.

\subsection{A prime value and two signs}

Write \(K=\mathbb Q(t)\), \(t^3-t-8=0\). Its class number is one.
Use the following data, with \(p\) reserved for the last column.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Seed exponent & \(a_0\) & \(b_0\) & \(d_0\) & \(p\)\\
\midrule
4 & 447 & 1189 & \(31\cdot211\cdot1741\) & 1741\\
8 & 1439 & -507 & \(-3643\cdot98299\) & 98299\\
\bottomrule
\end{tabular}
\end{center}

Put \(B=b-at,\ F(a,b)=N B=b^3-a^2b-8a^3\), with subscript zero for
seed values, so \(F_0=64d_0\). Take
\[
 D=2^{10}\cdot431\,d_0^2,\qquad
 (a,b)=(a_0,b_0)+D(m,n),\qquad q=-F(a,b)/F_0
\]
with \(m,n\) integers and \(q\) a positive prime. Our curve \(A\) is
\[
 y^2+xy+y=\prod_{i=1}^3(x-\lambda_i)-(x+1)^2/4,\qquad
 \lambda_i=(a t_i^2+b t_i)/8 ,
\]
where the \(t_i\) are the conjugates of \(t\). Let \(V=A[2]\), marked
by the three roots, and identify its first cohomology with the
norm-square kernel in \(K^\times/K^{\times2}\). For the first row put
\[
 z_1=31(t^2+3t+5),\quad z_2=211(6t^2+14t+23),
\]
\[
 z_3=1741(-4t^2+4t+13),\qquad X=z_1z_2,\quad Y=z_2z_3 .
\]
For the second row put
\[
 X=(13-6t)3643(-11t^2+9t+33),\qquad Y=X\cdot98299(15t^2+17t+45).
\]
In each case \(X,Y\) give a basis of the seed Selmer plane \(W\) by
the odd and dyadic matrices in the seed proofs. In particular at \(p\)
the first class is zero and the second generates the local Kummer line.
Indeed \(p\) is split multiplicative with discriminant valuation two,
and the valuation on the quadratic factor detects that line.

There is just one preliminary norm to solve per seed. The exact polynomials
\(U,V_0\) are the two corresponding rows of CERT in the
checker \texttt{check\_\allowbreak{}squarefree\_\allowbreak{}lifting.py}.
They satisfy
\[
 U^2-XV_0^2=Y,\qquad \beta=U+V_0\sqrt X .
\]
The denominators are supported at primes of \(2d_0\). Both real values
of \(\beta\) are positive since \(U>0\) there and \(Y\) has square norm.
Write \(r=b/a\bmod q\), and define bits \(\sigma,d\) by
\[
 \sigma=\mathbf1_{-a(3r^2-1)/8\ \mathrm{square}\bmod q},\qquad
 (-1)^d=\left(\frac{U(r)+V_0(r)\sqrt{X(r)}}q\right).
 \tag{LF1}
\]
The square root in the second test exists, and either choice works.

\begin{theorem}[First lifting bit at a binary cubic prime]\label{th:liftbit}
Infinitely many distinct primes \(q\) occur. The curves are semistable of
conductor \(431|d_0|q\) with the fixed irreducible 431 two-torsion. We have
\[
 W\subseteq\operatorname{Sel}_2(A),\qquad
 \dim\operatorname{Sel}_2(A)=2+\sigma,\qquad
 B_1^A(X,Y)=d ,
\]
where \(B_1\) is the binary Cassels--Tate pairing on two-Selmer.
If \(\sigma=0\), the bit \(d=1\) gives rank zero and exactly
\((\mathbb Z/2)^2\) in the two-primary Tate--Shafarevich group.
For \(\sigma=d=0\) the entire plane lifts to four-Selmer.
\end{theorem}

\paragraph{Proof.} Write \(S_0\) for the finite places dividing \(862d_0\).
Use the \hyperref[th:raisedtransport]{squarefree transport argument}.
In particular the translated polynomial has constant coefficient \(-1\)
and is a primitive affine translate and rescaling of an irreducible binary
cubic. \href{https://ora.ox.ac.uk/objects/uuid\%3Af9bbed32-c170-427e-b683-8fd72a426827/files/m98f5c889f0f41496bdbd5f3cfca2b711}{Heath-Brown and Moroz, Theorem 1}
gives the prime values. Here \(q\equiv-1\bmod 8\cdot431|d_0|\).
The coefficients stay integral since the product has denominators
dividing 512 before cancellation and \(2^{10}\mid D\). The odd old
reductions are unchanged. The discriminant is \(-431(d_0 q)^2\).
The unique linear root at \(q\) is \(r\), since \(q\nmid a\) and
\((-431/q)=-1\). The double abscissa minus the simple one is
\(-a(3r^2-1)/8\). Thus \(\sigma=1\) is precisely split reduction.
Equivalently test \(-D(mb_0-a_0n)/(8F_0)\), since
\((3r^2-1)(b_0-a_0r)/F_0\) is square by the transport proof.

Put \(\xi=B/B_0\). Its ideal is the linear prime \(\mathfrak q\)
over \(q\). At the old odd places \(\xi\) is one modulo the maximal
ideal since \(B_0\) has valuation at most one there. At two the three
valuations of \(B_0\) are \(0,1,5\) in some order, so \(\xi\equiv1\bmod32\).
These precisions suffice for the local matching proved below. Thus the
two-descent argument of transport applies with this specific \(D\).
In particular \(X,Y\) are locally trivial at \(q\). Indeed Hilbert
reciprocity against \(\xi\) gives squareness at \(\mathfrak q\), then
the norm gives squareness at the quadratic place. This also proves
choice independence in (LF1), since the two possible residues multiply
to \(Y(r)\).

\paragraph{The change in four-torsion}

We use the cochain definition of \href{https://arxiv.org/pdf/2103.08530v3\#page=11}{Morgan--Smith, Definition 3.2}.
Compare \href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
for quadratic twists. In this calculation the change of action has
three permuted entries and need not be scalar.

Write \(P_i=(\lambda_i,0)\) after completing the square and identify
\(v\in V\) with the even-sum triple \(v_i=e_2(P_i,v)\) in additive
notation. The Weil pairing is the dot product on this plane. Set
\(P=\mathbb F_2^3=\operatorname{Ind}_K^{\mathbb Q}\mathbb F_2\)
with its permutation action. For \(h\in P\) let
\[
               Z(h)v=\sum_i h_i v_i P_i .
\]
Then \(\langle Z(h)v,w\rangle=\sum_i h_i v_i w_i\).
Let \(\Xi\) be the permutation cocycle of the three square roots of
\(\xi\). Identify the old and new four-torsion as abstract groups
lifting the marking of \(V\). We can choose this identification so that
\[
             \rho_A(g)\rho_{\rm old}(g)^{-1}=1+2Z(\Xi(g)).
 \tag{LF2}
\]
Here \(2Z\) means reduction to \(V\), application of \(Z\), then
inclusion into four-torsion.

Indeed \(\lambda_i-\lambda_j=(t_i-t_j)(b-at_k)/8\).
Pass from old square roots \(s_{ij}\) of differences to the new ones
by multiplying by \(\sqrt{\xi_k}\), keeping
\(s_{ji}=\sqrt{-1}s_{ij}\) for a fixed orientation. Match the halves
\[
  (\lambda_i+s_{ij}s_{ik},-s_{ij}s_{ik}(s_{ij}+s_{ik}))
\]
of \(P_i\). Changing the sign of \(s_{ij}\) adds \(P_k\) to this
half by the chord law and does the same for \(P_j\). The chosen
half of \(P_k\) stays fixed. To justify simultaneous matching, two
halves above distinct points are a basis. All relations among the
displayed halves, including choices of signs and orderings, are
constant on the family of ordered square roots over \(\mathbb Q(i)\).
After translation its base is the irreducible quadric
\(s_{13}^2=s_{12}^2+s_{23}^2\) with the three zero divisors removed.
Equality of sections of the finite étale four-torsion is open and
closed there. Thus the same reordering rules hold on both sides,
also when \(g\) changes the sign of \(i=\sqrt{-1}\). The residual
sign changes are exactly those in (LF2).

\paragraph{Matching the local conditions}

At \(v\in S_0\) instead use the square roots of the ratios close to one.
They give an equivariant matching differing from the global one by
\(1+2Z(\theta_v)\) for some \(\theta_v\in P\) with
\(d\theta_v=\Xi|_v\). This matching carries the local four-Kummer
subgroup to its counterpart.

\begin{itemize}
\item At two the point with abscissa of valuation \(-2\) is the unique
  formal nonzero two-torsion point. The other two abscissae are
  integral. In its half formula the two possible abscissae are
  \(\lambda_i(1\pm u)\). The two integral abscissae have the same reduction, since the special
  fibre is ordinary and has just one nonzero geometric two-torsion point.
  Thus \(u^2=(1-\lambda_j/\lambda_i)(1-\lambda_k/\lambda_i)\equiv1\bmod8\).
  One abscissa has valuation \(-1\), the other is integral. Matching
  preserves which is which since the two root ratios are one modulo 16
  and the change in \(\lambda_i\) is divisible by 128. This identifies
  the connected subgroups. The isomorphism extends over the integers
  by the ordinary torsor argument~(\xref{III}{th:onedigit})
  (étale quotients and Cartier duals extend, then extend over the
  quotient sections by properness of the isomorphism torsors).
  Use \href{https://arxiv.org/pdf/1301.4724v4}{Česnavičius, Proposition 2.5(d)}
  for multiplication by four.
\item At an old odd bad prime the simple root gives the nontrivial
  two-torsion in the smooth torus. Its halves with smooth reduction
  are matched, since the residues of their coordinates are unchanged.
  These generate the toric four-torsion. In the split case the Kummer
  subgroup is the image of the cohomology of this toric subgroup by
  Tate uniformisation. In the nonsplit case here the prime is 431 with
  discriminant valuation one. The component group is trivial and the
  formal group is uniquely four-divisible. Thus the Kummer subgroup is
  the image of \emph{unramified} toric cohomology. Indeed reduction gives
  the finite-field torus Kummer map, surjective by Lang's theorem,
  and smooth halves and quarters lift over the unramified extension.

\end{itemize}
Passing by multiplication by two gives the two-Kummer matching as well.

\paragraph{The global primitive and its one local term}

Let \(x,y\) be \(V\)-cocycles representing \(X,Y\). There is a
\(P\)-valued one-cochain \(\Gamma\) satisfying
\[
                  d\Gamma_i=(x\smile y)_i
\]
where this product is componentwise in the permutation algebra.
On the distinguished stabiliser its primitive is obtained from
\(\sqrt\beta\). Explicitly, on \(G_K\) write
\(g\sqrt\beta=(-1)^{\gamma(g)}(\sqrt\beta)^{(-1)^{x(g)}}(\sqrt Y)^{x(g)}\),
using the distinguished coordinates. Composition gives
\(d\gamma=y\smile x\), so use \(\gamma(g)+x(g)y(g)\).
Transport this cochain to the three cosets by Shapiro. Concretely, for
representatives \(s_i\) carrying the chosen root to \(i\), evaluate on
\(s_i^{-1}g s_{g^{-1}i}\), with identity representative at the chosen root.
This respects componentwise cup products. The resulting representatives
of the two characters differ from the desired cocycles by coboundaries.
Replacing \(x\) by \(x+da\) adds \(a\smile y\) to the primitive, and
then replacing \(y\) by \(y+db\) adds \((x+da)\smile b\).
These changes vanish on a fixed coordinate where both characters vanish.
The cochains are unramified outside \(S_0\) since \(X,Y,\beta\) are
units there and the residual splitting field is unramified there.

The seed pairing vanishes because its entire plane lifts. Take an old
four-Selmer lift of \(x\) with reduction exactly \(x\), and use the same
cochain \(f\) on the new curve. By (LF2) its differential is
\(Z(\Xi)\smile x\). Therefore
\[
         df\smile_{e_2} y=d\epsilon,\qquad
         \epsilon=\sum_i(\Xi\smile\Gamma)_i .
\]
In the local formula sum the invariants of
\((f-f_v)\smile_{e_2}y-\epsilon\) for local Kummer lifts \(f_v\) of
the same cocycle. At old places use the matched lift. The resulting
term is \(d\sum_i(\theta_v\smile\Gamma)_i\), hence contributes zero.
At good odd places other than \(q\), use unramified lifts. Unramified
degree-two cohomology vanishes.

At \(q\) and infinity write \(x=dR\) locally, and take \(f_v=d\widetilde R\)
for a lift of \(R\). The old difference from the old coboundary is a
\(V\)-cocycle and pairs trivially with the locally trivial \(y\).
The change of coboundary in (LF2) leaves the local term
\[
              \sum_i\big(\Xi\smile(\Gamma+R\smile y)\big)_i .
\]
The second factor is now a cocycle. Under local Shapiro and
corestriction the invariant is the sum over the places of \(K\).
The complex place contributes zero, and the real coordinate contributes
zero by positivity of both values of \(\beta\). At the quadratic place
over \(q\) both characters are unramified. At \(\mathfrak q\) the
characters of \(X,Y\) are zero, so the second factor reads precisely
the sign on \(\sqrt\beta\). The first has odd valuation, and the
invariant is (LF1). This proves the formula. When the plane is all of
two-Selmer, a nonzero alternating form on it is perfect. The radical
is the image of four-Selmer, giving both assertions by Kummer theory.

\subsection{One old prime at all heights}

Suppose now that \(\sigma=0\). Put
\(F_j=2^{j-1}\operatorname{Sel}_{2^j}(A)\subset W\).
The following test works without knowing the rank or assuming
finiteness of the Tate--Shafarevich group. Use the split Tate sequence
at the old prime \(p\) in the table, with projection
\(\pi_l:A[2^l]\to\mathbb Z/2^l\).

\begin{theorem}[Single-place stopping rule]\label{th:liftstop}
Start at \(c_1=X\). While \(F_j=W\), choose any lift \(c_j\)
of \(X\) in \(2^j\)-Selmer. There is a global cohomology class \(C\)
in \(H^1(\mathbb Q,A[2^{j+1}])\) mapping to \(c_j\) and satisfying
the Kummer conditions everywhere except possibly \(p\). There are
exactly four such classes for fixed \(c_j\). The character
\(\pi_{j+1} C_p\) is unramified with values in \(2^j\mathbb Z/2^{j+1}\).
Define
\[
 b_j=2^{-j}(\pi_{j+1} C_p)(\operatorname{Frob}_p)\in\mathbb F_2 .
 \tag{LF3}
\]
It is independent of every lift. If zero, take \(c_{j+1}=C\) and
continue. The first nonzero bit at step \(h\) is equivalent to
\[
 \operatorname{rank}A(\mathbb Q)=0,\qquad
 \Sha(A/\mathbb Q)[2^\infty]=(\mathbb Z/2^h)^2 .
 \tag{LF4}
\]
In particular \(b_1=d\). For exponent four test \(d=0,b_2=1\).
For exponent eight test \(d=b_2=0,b_3=1\).
\end{theorem}

\paragraph{Proof.} Use the exact sequence
\(0\to V\to A[2^{j+1}]\xrightarrow{2} A[2^j]\to0\)
with ordinary Kummer conditions. The sequence of local conditions
is exact by the point Kummer sequences. The induced pairing of
\(c_j\) against \(W\) is the Cassels--Tate pairing on their images
in \(\Sha\) by \href{https://arxiv.org/pdf/2103.08530v3\#page=5}{Morgan--Smith, Theorem 1.3 and Example 1.4}.
It vanishes against \(X\), whose image is \(2^{j-1}\) times that
of \(c_j\), by alternation.

At \(p\) enlarge the middle local condition to the preimage of the
lower Kummer condition and the kernel condition to all of
\(H^1(\mathbb Q_p,V)\). The right dual Selmer group now consists
of the elements of \(W\) locally zero at \(p\), exactly the span of
\(X\). Functoriality in the inclusion of local conditions restricts the
pairing to this line. Its vanishing gives the required global lift
by the left-kernel assertion of the same theorem. The difference
space is the relaxed two-Selmer group since there are no rational
points of order two. Relaxing at \(p\) adds nothing. Indeed by
reciprocity a relaxed class pairs trivially at \(p\) with \(Y\),
and this local condition is its own annihilator by Tate duality.
Thus the difference space has order four.

The kernel of the local projection on cohomology is exactly the
Kummer subgroup by split uniformisation and the Kummer map for
\(\mathbb G_m\). Subtract a genuine local Kummer lift of \(c_j\).
The difference comes from \(H^1(\mathbb Q_p,V)\), so its projection
is a binary character times \(2^j\). In the residual Tate sequence
the extension class is a nonsquare unit modulo squares. Indeed the
Tate period has valuation two and the residual Frobenius is a
transvection. The projected character cups trivially with this unit
by the connecting sequence. Hence it is unramified. Its value in
(LF3) vanishes exactly for the Kummer line and so is the unique
nontrivial linear functional on the quotient by that line. This is
also the local pairing with \(Y\).

In the global Cassels--Tate formula take \(C\) itself as cochain lift
with zero differential. Every term away from \(p\) vanishes and
the term at \(p\) is exactly (LF3). For any other \(c_j\) the difference
in \(\Sha\) is killed by \(2^{j-1}\) and \(Y\) is divisible there by
\(2^{j-1}\) since \(F_j=W\). Thus the answer is unchanged. The resulting
form on \(F_j=W\) is alternating, and its radical is \(F_{j+1}\)
by the left-kernel assertion. Therefore a zero gives the whole plane
and a one gives zero.

For clarity, the Kummer sequence identifies \(\dim F_j\) with the
rank plus the binary dimension of \(2^{j-1}\Sha[2^j]\).
A zero space at \(h+1\) excludes both positive rank and any elements
of order \(2^{h+1}\). The plane at \(h\) then forces exactly two
cyclic factors of order \(2^h\), since the entire group has binary
rank two. The converse follows by the same count. See also
\href{https://www.jmilne.org/math/Books/ADTnot.pdf}{Milne, Arithmetic Duality Theorems, I \S{}6}
for the divisible radical.

\begin{corollary}[Stopping or two rational points]\label{th:decision}
In Theorem~\ref{th:liftstop} run the successive finite tests
and enumerate rational points in parallel. Stop at the first
nonzero bit or upon finding two independent images modulo doubling.
Exactly one branch terminates. The first gives rank zero with the
prescribed primary group. The second gives rank two with trivial
two-primary group.
\end{corollary}

\paragraph{Proof.}
The two-dimensional plane persists or drops to zero. By the
finiteness theorem \cite[Theorem 1.1]{V-OAIsha} the eventual
image is the rational Kummer space. There is no rational
two-torsion. Persistence therefore forces rank two and exhausts the
plane. For independence, test each point and their sum for
divisibility by two over the rationals, a finite calculation on the
fibres of multiplication by two. In rank two enumeration eventually
finds such a pair. Otherwise Theorem~\ref{th:liftstop} gives the
first alternative. This proves termination for each curve without
a uniform bound on the search.

\paragraph{Constructing a relaxed lift}

To construct the lift in (LF3), first remove the obstruction over
the cubic field, then correct ramification and impose the remaining
local conditions. The number of norm equations depends on the
height \(j\). The final binary system has the same rank at every
height. No height bound on the solutions is needed.

\begin{enumerate}
\item \emph{The obstruction.} Choose a set-theoretic lift of a cocycle for \(c_j\). Its
   differential is a two-cocycle in \(V\), locally exact everywhere
   by the local Kummer lifts. Include \(V\) in \(P\), apply Shapiro
   and project to the distinguished coordinate over \(K\). The class
   is zero by the injection of the Brauer group of \(K\) into the
   sum of its local groups. This suffices since the even-sum
   projection \(P\to V\) splits the inclusion. We use
   \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Milne, Class Field Theory}, II \S{}\S{}1--2,
   VII Theorem 7.1 and VIII \S{}4.
\item \emph{Norm equations.} Take \(L/K\) cut out by the action on
   \(A[2^{j+1}]\) and the cocycle \(c_j\), using the affine action.
   This is a two-group extension of degree at most \(2^{1+4j+2j}\).
   The residual stabiliser has order two, the matrix kernel has
   order \(2^{4j}\), and translations have order at most \(2^{2j}\).
   The projected differential \(\alpha\) factors through this group
   for a lift chosen as a function of the cocycle value. As an
   \(L^\times\)-cocycle it is trivial in cohomology by the relative
   Brauer injection. Solve \(db=\alpha\) in \(L^\times\) by at most
   \(6j+1\) quadratic norm equations with Hilbert 90, one per
   index-two step.

   To see this, split the
   extension defined by this factor set first on an index-two normal
   subgroup \(H\), recursively. Conjugation of the splitting by a
   lift of the other coset differs from the prescribed conjugation
   by a one-cocycle of \(H\) in \(L^\times\). Adjust the lift by
   Hilbert 90. Its square divided by the chosen lift of the squared
   coset representative is then fixed by \(H\) and by that representative.
   To make it one solve a norm equation from \(L^H\) to the base.
   Solvability follows from the existence of a splitting of the whole
   group, whose restriction can be conjugated to the chosen splitting
   by the same Hilbert 90 argument.
\item \emph{Returning to binary coefficients.} Now \(b^2\) is a one-cocycle. Write it as \(da\) by Hilbert 90,
   inflate and divide \(b\) by \(d\sqrt a\). This gives a binary
   primitive. Transport it back by Shapiro, correcting the difference
   from the original differential. This last correction is a finite
   binary system since Shapiro already applies to the finite quotient
   on which the original data factor (use a normal closure containing
   the residual field). Project to \(V\) and subtract the primitive
   from the lifted cochain.
\item \emph{Ramification.} Remove any extra ramification outside \(S=S_0\cup\{q\}\).
   At a good odd place the inertia restriction lies in \(V\), is
   tame and is Frobenius invariant. Its permutation coordinates give
   one parity per prime of \(K\) there. Prescribe these valuations
   with no others by principality and project the square class \(z\)
   to \(zN z\). This projection preserves the requested even-sum
   tuple. Only finitely many places of the constructed extension are
   involved.
\item \emph{Local conditions.} The remaining corrections are the norm-square \(S\)-units modulo
   squares of \(K\). Their dimension is
   \(1+\sum_{v\in S}(\#\{w\mid v\}-1)\) by class number one,
   the unit theorem and surjectivity of norm on rational square
   classes. It is eight for the first row and seven for the second.

   Compare at each place other than \(p\) with any local Kummer lift.
   The difference is represented by a residual class modulo the local
   Kummer line or subspace. The ambiguity from the local connecting
   homomorphism on rational torsion lies in that same subspace.
   Thus the correction system has rank six or five, respectively,
   at \emph{every} height, since the solution set is a translate of
   \(W\). Local Kummer lifts can for example be found by listing
   points modulo a sufficiently deep formal subgroup and comparing
   division cocycles. The formal logarithm puts a sufficiently deep
   subgroup inside \(2^{j+1}A(\mathbb Q_v)\).

\end{enumerate}
The field \(L\) in step 2 need not be common to different \(q\).
The construction proves existence and the size of the residual
linear problem. The numerical replay below implements (LF1) and checks the fixed
residues at 431 in (LF5).

\paragraph{Testing failure before solving the correction system}

There is a shortcut if only a yes or no answer is needed. Take \emph{any}
global lift \(C'\) after step 4, unramified outside \(S\). Change the
second basis vector to \(Y'=XY\) in the first row and retain \(Y'=Y\)
in the second. Alternation preserves the answer. Let
\[
  T=\{31,1741\}\quad\text{or}\quad T=\{3643,98299\},
\]
respectively. At 2 take a local point representing \(c_{j,2}\) and
its Kummer class one level higher. Subtract this local lift from
\(C'_2\), pull the difference back to \(H^1(\mathbb Q_2,V)\), and let
\(l_2\) be its local pairing with \(Y'\). Different choices give the
same bit by isotropy. Then
\[
 b_j=l_2+\sum_{v\in T}2^{-j}(\pi_{j+1} C'_v)(\operatorname{Frob}_v)
 \quad\text{in }\mathbb F_2 .
 \tag{LF5}
\]
Here each projection uses the split Tate sequence at the indicated
place. In particular there is no local calculation at the moving
prime after the global lift has been made unramified away from \(S\).

Indeed \(Y'\) vanishes at \(q\) and at infinity. At 431 both components
are square units. For the first row remove the square \(z_2^2\)
from \(XY\). The two residues, up to ordering, are \(38,221\) in the
first row and \(164,246\) in the second, all squares modulo 431.
At the remaining old odd primes the valuation bit detects \(Y'\),
so its nonzero localisations are exactly those in \(T\). The proof of
(LF3) computes their contributions without imposing any other local
conditions on the lift. The terms at good places vanish by unramifiedness.
This proves (LF5) by the same cochain formula. A one certifies the exact
exponent immediately. A zero still requires finding a Selmer lift to
start the next stage.

\subsection{Where the distribution problem starts}

\begin{theorem}[The ambient ray class and the binary restriction]\label{th:liftray}
In either row let \(H=K(\sqrt X,\sqrt Y,\sqrt\beta)\). Among prime ideals
of \(K\) in the narrow ray class of \((\xi)\) modulo
\(8\cdot431|d_0|\) and the real place, the central sign in (LF1) takes
each value with relative natural density \(1/2\). This remains true
in each compatible refinement by a fixed finite abelian extension
of \(K\). The binary prime values require a further restriction.
\end{theorem}

\paragraph{Proof.} The two independent square classes give a biquadratic
extension. If \(\beta\) were square there, then either \(\beta\) or
\(\beta/Y\) would be square in \(K(\sqrt X)\). Their norms are \(Y\)
and \(1/Y\), impossible. The involution changing \(\sqrt X\) lifts
by sending \(\sqrt\beta\) to \(\sqrt Y/\sqrt\beta\), fixing \(\sqrt Y\).
The involution changing \(\sqrt Y\) lifts fixing the other two roots.
Their commutator changes only the sign of \(\sqrt\beta\).
Thus the group is dihedral of order eight and its commutator subgroup
is its centre. Outside \(S_0\) the extension is unramified by the unit
and norm conditions.

The class in question is fixed since \(\xi\) is negative at the real
embedding and one modulo the finite modulus. Its primes split in the
biquadratic field by reciprocity against \(X,Y\), exactly as for
\(\mathfrak q\). In the compositum with the ray field and any further
finite abelian field over \(K\), the nontrivial commutator still acts
trivially on the entire abelian part. Each compatible Frobenius value
therefore has exactly two lifts, both central, of equal density by
Chebotarev. Restriction to degree-one primes does not affect the
answer by the prime ideal theorem. At the linear prime of a binary
value, Frobenius on \(\sqrt\beta\) is exactly (LF1).

The further restriction is that a generator \(\xi\) must give
\(B_0\xi=b-at\) with \emph{zero quadratic coefficient} and the specified
congruences. Neither the ray calculation nor the prime-values theorem
supplies equidistribution on this set. Moreover \(\sigma\) contains
the moving numerator \(mb_0-a_0n\). Even a marginal distribution
for \(d\) alone would not give the needed joint distribution.

\paragraph{Conditional reduction with three additional conductor primes}

Use just the exponent-eight seed. For a fixed \(h\) it suffices to
produce infinitely many distinct prime values with
\[
        \sigma=0,\qquad b_1=\cdots=b_{h-1}=0,\qquad b_h=1.
\]
Then (LF4) holds at each of those levels with exactly three primes
besides 431, independently of \(h\). Equivalently a positive lower
proportion of nonsplit values, followed at each fixed stage by
positive lower conditional proportions for both outcomes among
survivors, would suffice by multiplication of finitely many bounds
(count distinct primes with one chosen representation each).
There is no independence assumption in the stopping test. The
positive proportions, even infinitude with the two prescribed bits
for \(h=1\), are not proved here.

\subsection{Finite checks}

The entries are \((m,n)\). Each row exhibits all four combinations
of the split bit and the first pairing on the old plane.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcccc@{}}
\toprule
Seed & \((0,0)\) & \((0,1)\) & \((1,0)\) & \((1,1)\)\\
\midrule
4 & \((8,-5)\) & \((13,2)\) & \((1,-4)\) & \((9,9)\)\\
8 & \((-9,-16)\) & \((-15,-16)\) & \((-5,-3)\) & \((-5,-7)\)\\
\bottomrule
\end{tabular}
\end{center}

In the second data column the two curves have rank zero and exact
binary group by the first theorem. In the first data column both
classes lift, with higher order and rank undecided by this computation.
In the split columns only the restriction to \(W\) is tested.

For a fixed finite population use every pair with \(|m|,|n|\le100\).
The positive prime values are all distinct, including across rows.
The same tests give the following counts.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc@{}}
\toprule
Seed & \((0,0)\) & \((0,1)\) & \((1,0)\) & \((1,1)\) & Total\\
\midrule
4 & 162 & 153 & 168 & 154 & 637\\
8 & 140 & 140 & 129 & 136 & 545\\
\bottomrule
\end{tabular}
\end{center}

Thus 293 curves have certified rank zero and exact group
\((\mathbb Z/2)^2\) by (LF1). Another 302 have \(F_2=W\) and are
candidates for (LF3) at \(j=2\). The counts are finite and do not
establish an asymptotic law.

Run from the extracted archive with Python 3 and PARI/GP, plus Sage
for the original eight-cover certificate.

\begin{verbatim}
r=replay
python3 "$r/check_squarefree_four.py"
sage -python "$r/check_squarefree_eight.py"
python3 "$r/check_squarefree_lifting.py" --descent --box
\end{verbatim}

The last command checks the fixed norms, certifies primality, constructs
the eight displayed integral equations and checks their conductors,
residual markings, signs and symbols. For the box it tests primality
and computes (LF1) directly, without constructing the curves. The optional PARI two-descent comparison on the four
nonsplit examples returns first three entries \([0,2,0]\) for both
zero bits \(d\) and \([0,0,2]\) for both ones. No BSD or analytic rank
prediction is used.

\section{Rational Kummer images on common twists}\label{sec:marked-kummer}

A class in binary Selmer may represent a rational point or a
nontrivial torsor. We now prescribe which classes come from points
on several twists at once. The distinction matters even for two
quartics. Their product can have points everywhere locally while
one common pairing value prevents a rational point.

\subsection{Which lines can be rational?}
Take an elliptic curve \(E/\Q\) with full \(S_3\) image on
\(V=E[2]\), and a finite list of twists \(t_i\) distinct modulo
the subgroup generated by the discriminant squareclass \(\Delta\).
Include infinity, two, bad reduction and all ramification of the
twists in a finite set \(S\). As in Theorem~\xref{III}{th:keepmarks}, put
\[
  S_i=\operatorname{Sel}_2(E^{t_i}/\Q)\subset H^1(\Q,V),\qquad
  L_i\subseteq S_i,\qquad D=\sum_iL_i,\qquad M_i=D\cap S_i .
\]
Write \(\beta_i\) for the initial binary Cassels--Tate form on
\(S_i\). We use Theorem G of Volume IV
(Section~\xref{IV}{sec:jointpair}) and the following external input on
the sufficiency side. By
\href{https://raw.githubusercontent.com/openai/math/301488868beec11bfd897168433b0a64f5258559/preprints/The-Selmer-converse-for-elliptic-curves-at-every-prime-October-7-2026/main.pdf\#page=3}{OpenAI, Theorem 1.1},
the low-corank Selmer converse over \(\Q\) gives equality of the
algebraic and analytic ranks with the two-primary Selmer corank
when the latter is zero or one, and finiteness of \(\Sha\).
We use this preprint only to pass from the stable Selmer image
to rational points. The obstruction below is independent of it.

\begin{theorem}[A first pairing test for rational lines]\label{th:marked-kummer}
Suppose each \(L_i\) is zero or a line. There exists a common
multiplier \(d\), square throughout \(S\), for which the rational
Kummer images on \(E^{dt_i}\) are exactly \(L_i\) and the
two-primary groups are finite if and only if
\[
 \begin{split}
 \dim S_i&\equiv\dim L_i\pmod2\quad\text{for each }i,\\
 \sum_i\beta_i(w_i)&=0\quad\text{whenever }w_i\in L_i\wedge M_i,\
                         \sum_i w_i=0\text{ in }\bigwedge^2 D.
 \end{split} \tag{K1}
\]
When it passes there are infinitely many such multipliers. With
\(a_i=\dim M_i-\dim L_i\) we can arrange
\(\Sha[2^\infty]\simeq(\mathbb Z/2)^{2a_i}\) on twist \(i\).
These sizes are sufficient. We make no minimality claim.
Both ranks equal \(\dim L_i\) in the construction.
\end{theorem}

\begin{proof}
\emph{Variation on the retained spaces.}
Let \(d\) be square at \(S\), and assume all \(L_i\) survive in
binary Selmer. At each new ramified prime the whole of \(D\)
localises to zero, by transversality, so \(M_i\) survives on curve \(i\).
We claim the changes on \(\bigwedge^2 M_i\) are restrictions of
one functional on \(\bigwedge^2 D\).

Here the new primes can even split completely.
\href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
assumes fixed-point-free Frobenius. Instead use
\href{https://arxiv.org/pdf/2206.13403\#page=35}{Morgan--Smith, \S{}8.2, (8.2)--(8.4)}
on the intersection of the two Selmer groups and compute the sum
of their pairings as in Morgan (3.5)--(3.6). Choose cocycles linearly
on \(D\). For \(a,b\in M_i\) take a primitive \(\gamma_{ab}\) of
their Weil cup product unramified outside \(S\), as in
Theorem G.
At each new ramified \(p\), choose \(P_a\in V\) linearly in \(a\in D\)
with \(a(g)=(g-1)P_a\) on the decomposition group. Such a section
exists by local vanishing. In the induced-module sequence (8.4)
the local lift of \(a\) can be the coboundary of \(1\otimes P_a\),
which projects to \(a\) and belongs to the local condition. Thus
the summand in (3.6) is the local invariant of the twisting
character cupped with the unramified character
\[
           g\longmapsto\gamma_{ab}(g)+e(P_a,b(g)),
\]
where \(e\) is the additive Weil pairing. Indeed the difference
from the cochain \(1\otimes a\) in the kernel is the twisting
character cupped with \(P_a\). The local invariant is the displayed
character evaluated at Frobenius. It is independent of the choice
of \(P_a\) since \(b\) too is locally a coboundary. At \(S\) the
twist is trivial and at other unramified good primes the cochains
and local lifts are unramified, giving zero in either case.

For a zero sum of wedges, the sum of the corresponding tensors
is a sum of squares \(x\otimes x\) in \(D\otimes D\). For each
square use the primitive \(g\mapsto q(x(g))\), where \(q\) is
one off zero and zero at zero on \(V\). It polarises to \(e\)
and is invariant. Since \(x(g)=(g-1)P_x\) locally,
\(q(x(g))=e(P_x,x(g))\). Linearity of the chosen sections therefore
cancels the local corrections with the square primitives. The sum
of the original primitives differs from their replacements by a
global quadratic character unramified outside \(S\). Its sum on
the new Frobenius elements vanishes by reciprocity with \(d\).
This proves the claim without any assertion about the variation
on discarded classes.

\emph{Necessity.}
Perfect alternating duality gives even binary dimension for
finite primary \(\Sha\). By Kummer the Selmer dimension therefore
has the parity of the rational image. Simultaneous retention
shows that twisting subject to the given local conditions
preserves this parity. Rational classes are in the radical. The variation claim then gives (K1).

\emph{Sufficiency.}
Use simultaneous retention with \(\dim N_i=a_i\), possible since
\(\dim S_i-\dim M_i\equiv a_i\bmod 2\). This gives
\(S'_i=M_i\oplus N_i\) with \(D\oplus\bigoplus_iN_i\) direct.

By the variation claim, (K1) still holds with the new forms
\(\beta'_i\). Hence their values on \(L_i\wedge M_i\) define a
single functional on the sum of these subspaces. Extend it to
\(\bigwedge^2 D\). Adding it makes every \(L_i\) radical on \(M_i\).
The changes on \(M_i\otimes N_i\) and \(\bigwedge^2 N_i\) are
independently available because of the direct sum. Set the resulting
forms to pair \(M_i/L_i\) perfectly with \(N_i\), with zero entries
on \(L_i\otimes N_i\) and on \(\bigwedge^2 N_i\). This gives
radical exactly \(L_i\) whatever the form on \(M_i/L_i\). Testing
against \(N_i\) first forces the old component into \(L_i\), then
testing against \(M_i\) kills the new component. Theorem G realises
this single change by a common three-cycle prime. Include \(S\) and
all intermediate ramification among its square conditions. This
extra prescription is available because the governing central
bits are independent of abelian conditions in the proof of G.

After this first step the radical stays \(L_i\) forever
by alternation. There is no rational two-torsion. Hence the image
of \(2^j\)-Selmer in binary Selmer is
\(2^{j-1}\operatorname{Sel}_{2^\infty}[2^j]\) by the multiplication
sequence. Its stable value is the two-torsion of the divisible part,
and each drop counts the cyclic factors of that exact length in the
finite quotient. Thus the full Selmer corank is \(\dim L_i\le1\).
The cited converse gives equality of ranks and finiteness of \(\Sha\).
Kummer now identifies the stable line, when present, with rational
points modulo doubling, and the finite quotient with primary \(\Sha\).
Infinite liftability alone would leave a possible divisible \(\Sha\) class.
\end{proof}

\paragraph{Additional cyclic factors.}
When \(M_i=L_i\), parity alone suffices and the vanishing
assertion follows already from simultaneous retention and the
converse. This special case works even for two different twists
with the same label. With distinct labels one may append
\(B_i\oplus B_i\) to each displayed group for arbitrary finite
abelian two-groups \(B_i\). Enlarge \(N_i\) at the outset by one
plane per cyclic factor. At the first pairing keep these planes
orthogonal to the preceding construction. Give the plane for
\(2^h\) zero form up to step \(h-1\) and a perfect form at step
\(h\), with zero mixed terms throughout. After step one the only
old survivors are the lines \(L_i\) or zero. Every surviving
exterior product therefore involves an added coordinate peculiar
to its own twist. The exterior squares inject jointly, even
when several lines coincide. The fixed-count assertion of
Theorem H (Section~\xref{IV}{sec:secondpair}) therefore implements
the prescription by a common twist. The stable-image argument
gives the assertion.

\paragraph{Retaining the local square conditions.}\label{par:successive-primes}
We detail the existence argument with extra local conditions
since it will also be used for the towers. The first forms
must be jointly attainable under G. At every later step require
joint injectivity on the exterior squares of the surviving spaces.
Choose one three-cycle prime per step up to the greatest
requested height, in
successive doubling intervals. Take each prime locally square
at all fixed finite places, including two, the original bad
places and the support of the provisional twists. Require it to be
a square also at each earlier prime of the tuple. These tuples have positive
relative frequency in successive limits. For fixed earlier primes
each extra square condition at one of them halves the next prime
density, by the Chinese remainder theorem and the sign field.
Here is the verification that the comparison in Theorem H still
gives uniform forms in these limits. Use unnormalised indicators
of the tuple restrictions on independent prime boxes. At step one,
hold all but the last prime fixed. The commutator in the proof
fixes every additional quadratic label, so the last-prime average
of a nontrivial translation character is zero in the limit.
For step \(l>1\) square the average by Cauchy--Schwarz in the
remaining product. The diagonal costs the reciprocal of the number
of first-prime choices. For distinct fixed first primes \(p,q\)
both indicators require every remaining prime to be a square at
\emph{both} places. Add them to the fixed list. The comparison
\((*)\) in Section~\xref{IV}{sec:secondpair} turns the product into
a function of forms through step \(l-1\) on the enlarged list of
Weil restrictions. It changes sign under the translation \((**)\)
there, and the two earlier histories are unchanged by this
translation. The induction applies on each earlier history,
since the additional square conditions affect only the prime
labels. In particular the moving twist is trivial at every prime
of a differencing pair, as required in Morgan's
\cite[Proposition 3.3]{V-MorganTwist}. Take limits from last interval
to first. Each off-diagonal term vanishes before the diagonal
is sent to zero. Finite Fourier inversion at each step gives
positive frequency for the prescribed history. This argument
needs neither a uniform estimate for moving fields nor the
conductor ordering.

\paragraph{An application at 431.}
On \(E=[1,-1,1,-9,-8]\) at 431 start with \(b\) independent
vertices, meaning an edgeless graph. Fix any finite list of vectors
\(x_i\in\mathbb F_2^b\), repetitions allowed. We can prescribe these
as the rational point classes on the original vertex coordinates,
with zero meaning rank zero. For vector \(i\) attach its own new
vertices with incidence columns a basis of \(x_i^\perp\) for the
dot product. Use no edges within this new set. On the old vertices
and this set the adjacency kernel is exactly \(\langle(x_i,0)\rangle\),
since the columns are independent. Include a separate isolated edge
per set to ensure distinct supports. Choose all primes by
the graph theorem (Theorem~\xref{III}{th:selmergraph})
and take the signed products congruent to one modulo four. By
the whole-space calculation (Section~\xref{IV}{sec:graphsha})
these are precisely the binary Selmer spaces on the same vertex
classes. Their labels are distinct even modulo \(-431\), so the
preceding construction applies with any \(B_i\). One may also attach the requisite
even numbers of private isolated vertices before applying G and H.
This prescribes arbitrary linear dependencies \emph{across} curves.

\subsection{Two quartics at 431}\label{sec:twoquartics}
For which \(t\in\Q^\times\) does the following equation have a
rational solution? Denote this assertion by \(\Phi(t)\).
\[
 z^2=17447\,t F(x)G(y),                                      \tag{KS1}
\]
\[
  \begin{aligned}
  F(x)&=-55x^4+106x^3+1323x^2+1262x-1323,\\
  G(y)&=-23y^4-537y^3-2274y^2+11435y-821 .
  \end{aligned}
\]
The prime inputs already distinguish local solubility, global
solubility and the effect of multiplying the parameter by 937.
For instance \(\Phi(1)\) holds and \(\Phi(937)\) fails, although
both surfaces have points everywhere locally. We shall see why
the proportion of failures among locally soluble inputs is
\(11/100\) for primes and tends to zero for squarefree integers.

\paragraph{Identifying the two coverings.}
Take as base curve \(A=E^{(-17447)}\) with \(E=[1,-1,1,-9,-8]\)
and \(\Delta_E=-431\). Use \(K=\mathbb Q(u)\), \(u^3-u-8=0\),
\(\alpha=(3u^2+7u)/8\). The marks
\[
           a=73(9-4u),\qquad b=239(2u^2+2u-13)
\]
are norm-square classes in \(K^\times/K^{\times2}\).
They give the basis with ramified parities \(10,01\) of the
plane of Lemma~\xref{IV}{lem:pointplane}.
Indeed if \(P,Q\) are the two points there, the abscissae of
\(P-Q,Q\) minus \((-17447)\alpha\) give \(a,b\) modulo squares,
as checked in the certificate. Thus the original pairing is zero.
Write \(D=-17447\) and put
\[
  A_2=-3D/4,\quad A_4=-17D^2/2,\quad A_6=-31D^3/4 .
\]
The monic model of \(A\) is \(Y^2=X^3+A_2X^2+A_4X+A_6\).
For \(P=(h,k)\) on this model and \(c=3h+A_2\), use the three
quartics
\[
 g_1=-239F,\quad
 g_2=x^4-2cx^2+8kx+c^2-4(3h^2+2A_2h+A_4),\quad
 g_3=-73G .
\]
Their invariants \(I,J\) are \(c_4(A),2c_6(A)\). The coordinates
\(36X+12A_2,216Y\) identify the curve with Fisher's model.
In \href{https://arxiv.org/pdf/2208.14977\#page=3}{Fisher, \S{}\S{}2--3, in particular Theorem 3.1}
identify \(\phi\) with \(-12D\alpha-4A_2\). The cubic invariants
\(z_i=z(g_i)\) give \(a,a+b,b\), respectively. Here the addition
of classes is multiplication of representatives. To see the
normalisation, for the quartic of a rational point as in \(g_2\)
one gets \(z_2=16(h-D\alpha)\). Equivalently, setting \(x\) equal
to the slope of a line through \(P\), the discriminant of the
residual quadratic in \(X-h\) is \(g_2(x)\). Its involution
interchanges the two remaining intersections whose sum is \(-P\).
The same construction for \(P-Q,Q\) gives soluble representatives
of the other two invariants.

Here the invariant also identifies the fixed-point torsor before
one knows solubility. For leading coefficient \(a_0\), quadratic
coefficient \(c_0\) and a partition \(12|34\) of the roots \(r_i\),
put \(\phi=3a_0(r_1r_2+r_3r_4)-c_0\). The three such values
satisfy \(\phi^3-3I\phi+J=0\) by expansion, and
\[
           z(g)=a_0^2(r_1+r_2-r_3-r_4)^2 .
\]
An origin among the four roots chooses the pair containing it
in each partition. Translation by a two-torsion element changes
that choice precisely when it pairs nontrivially with the
difference of the two roots in the pair. Thus the three signs of
the square roots give the Weil image of the torsor cocycle. The
cubic module identification is unique since the centraliser of
the full binary image is trivial. This proves the claimed marking
also for \(g_1,g_3\). Multiplying \(g_3\) by \(t\) twists the
covering with its mark unchanged. Taking the product of the
square roots gives the invariant coordinate in (KS1).

Here \(P,Q\) are the points of Lemma~\xref{IV}{lem:pointplane}
on the monic model with positive ordinates. For direct verification
substitution gives
\[
  z_1/a=(2151u^2+5019u+10516)^2,\qquad
  z_3/b=(292u^2+584u+1095)^2.
\]
The discriminants of \(F,G\) are \(-2^8\cdot431\) times
\(73^6,239^6\), respectively.
The two identities with \(P-Q,Q\), and the invariant calculations,
are included in the quartic certificate in the computational index.

Put \(S(d)=\operatorname{Sel}_2(A^d/\Q)\), and let \(X_t\) be
the smooth Kummer surface of the two coverings
\(Y_1^2=g_1(x),\ Y_3^2=tg_3(y)\). Blow up their product at the
sixteen fixed points of simultaneous sign change, then take the
quotient. The product \(Y_1Y_3\) is the coordinate \(z\) in (KS1).
Neither branch set has a rational point since both marks are
nonzero. Thus a rational point on \(X_t\) lies off the exceptional
divisors and lifts to a simultaneous twist by some \(d\).
Equivalently, \(a,b\) come from rational points on \(A^d,A^{dt}\),
respectively. Conversely these nonzero Kummer images give positive
rank on each factor since there is no rational two-torsion.
The soluble coverings therefore have dense sets of rational
points, giving Zariski density on \(X_t\) and a solution to (KS1).
Locally one can likewise move into the free open by smoothness.

Write \(S=\{2,73,239,431,\infty\}\). For \(p\notin S\) call the
prime \emph{allowed} if at least one of \(F,G\) has a projective
root over \(\mathbb F_p\), and \emph{common} if both do, with no
requirement that the roots agree. These tests are respectively
the union and intersection of the two conditions
\(a_p=0,\ b_p=0\) in local cohomology. Indeed the four roots are
the fixed torsor of the mark, and both forms have unit discriminant
away from \(S\). Always use the signed squarefree representative
of a nonzero squareclass in divisibility conditions.

\begin{lemma}[Local choices and distances]\label{lem:quartic-local}
At the finite places of \(S\) the following are exactly the local
squareclasses \(d\) for which each mark belongs to the Kummer
condition on \(A^d\).

\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
Place & \(a\) & \(b\) \\\midrule
2 & \(1,5\) & All units \\
73 & All units & All classes \\
239 & All classes & All units \\
431 & \(1,-1,431\) & All classes \\
\bottomrule\end{tabular}
\end{center}
At two the distances between the Kummer subspaces of any two
unit twists are even. At 431 the condition for \(-431\) differs
by distance one from that for \(431\).
\end{lemma}

\paragraph{Proof.} Use the local rules for twists
and \href{https://arxiv.org/pdf/0904.3709\#page=7}{Mazur--Rubin, Lemmas 2.10 and 2.11}.
At 73 the class \(b\) is locally zero and at 239 the class \(a\)
is locally zero. In each case the other mark has odd valuation
in the quadratic component. On the good curve \(E\) the unramified
line and the unique ramified line are transverse, and \(A\) already
uses the ramified line there. At 431 the class \(b\) vanishes
and \(a\) does not. The form \(g_1\) has unit values of both
characters at 0 and 1. Its only root modulo 431 is 191, of
multiplicity two. Every lift gives \(g_1/431\equiv90\bmod431\),
a nonzero square. The leading coefficient is a unit. This gives
the stated three choices and distinguishes the two ramified lines
of possible twist parameters. The local Kummer spaces here have
dimension one since \(E(\mathbb Q_{431})[2]\) does.

At two, \(g_1\) on primitive pairs takes only unit classes \(1,5\)
by reduction modulo eight. The values of \(g_3\) on even affine
arguments already give all unit classes. The valuations on
primitive pairs are \(0,2,4,6,8\) by reduction modulo 512, with no
zero residue. For the distance assertion note \(D\equiv1\bmod8\).
Order the split cubic coordinates as in Lemma~\xref{IV}{lem:pointplane}.
The initial local image has dimension three, all valuations even
and the second odd part \(1\bmod4\). It stays fixed for \(d=5\)
by good reduction. For \(d=3,7\) the point of abscissa 1 on the
monic twist by \(d\) has odd valuations in the first and third
coordinates. The point of abscissa 55 for \(d=3\), or 7 for \(d=7\),
has even valuations and second odd part \(3\bmod4\). Thus both
images have distance at least two from the initial one. Both
contain the nonzero unramified class \(b_2\), so the distances
are two. Three-Lagrangian parity finishes the proof.

\paragraph{Local solubility.}
For any nonzero rational \(t\), the surface is everywhere locally
soluble precisely when its representative is odd and all its prime
factors outside \(S\) are allowed.
\paragraph{Proof.} The covering criterion is the existence at each place
of a \(d_v\) meeting the first column for \(d_v\) and the second
for \(d_vt\). At infinity both classes vanish. The table leaves
just the condition at two. At a good odd prime dividing \(t\)
exactly one twist must be ramified. The corresponding unramified
mark must vanish by transversality. Conversely put the ramification
on a side where the mark vanishes. Elsewhere away from \(S\) take
both twists unramified.

\subsection{An exact test for the two surfaces}

Consider the following subgroups of positive squareclasses of
even valuation at 431.

\begin{itemize}
\item \(\mathcal U\) consists of odd representatives supported outside
  \(S\) only on allowed primes. The primes 73 and 239 are permitted.
\item \(\mathcal R\) consists of representatives prime to \(2\cdot73\cdot239\cdot431\),
  supported only on common primes, congruent to \(1\bmod4\) and
  square modulo 431.
\end{itemize}

Thus \(\mathcal R\subset\mathcal U\). Both contain 937. For
\(t\in\mathcal R\) both marks lie in \(S(t)\). Write
\(\epsilon(t)=\beta_{A^t}(a,b)\) for their first binary
Cassels--Tate pairing. On \(S(1)\) the pairing is zero, since
both marks come from rational points.

Put
\[
            B(x)=52603020x^2+499770936x+1001493943 .
\]
\begin{lemma}[The residue product]\label{lem:quartic-residue}
Let \(d\) be any signed squareclass such that \(a,b\in S(d)\).
Then its support avoids \(2,73,239\) and uses only common primes
outside \(S\). For \(t\in\mathcal R\) both marks also lie in \(S(dt)\)
and
\[
 (-1)^{\beta_{A^d}(a,b)+\beta_{A^{dt}}(a,b)}
       =(-1)^{\epsilon(t)}
       =\left(\frac{t}{239}\right)\prod_{p\mid t}\lambda_p . \tag{KS2}
\]
For \(p\ne5\) common, take \emph{any} projective root of \(F\bmod p\)
and use the quadratic character of the homogenisation of \(B\)
there for \(\lambda_p\). Put \(\lambda_5=1\).
Thus \(\epsilon\) is a character in additive notation, and
\(\epsilon(937)=1\).
\end{lemma}

\paragraph{Proof.}
The support and survival assertions follow from transversality
and the table. Use \cite[Theorem 3.1]{V-FisherQuartic} with all three
\(s g_i\) for \(s=d,dt\). All three coverings are locally soluble.
Take the square root of \(z_1z_2z_3\) before twisting given by
\[
 m=\frac{1298840}{133953}\phi^2-\frac{54231137005604}{3616731}\phi
       -\frac{8381165415972700372}{1205577}.
\]
Direct reduction modulo \(\phi^3-3I\phi+J\) gives coefficient
\(2B/10850193\) at \(\phi^2\) in Fisher's \(H_1 m/z_1\).
Under twisting, \(\phi,z_i,H_1,m\) scale by \(s,s^2,s^2,s^3\)
respectively. Hence this coefficient scales by \(s\) and the
leading coefficient of \(sg_2\) is \(s\). By alternation we
may pair \(a\) with \(a+b\). Discard the common rational
factor \(2s/10850193\) by Hilbert reciprocity.
Consequently the multiplicative pairing is the product over
places of
\[
       (s,B(x_v,z_v))_v,\qquad s g_1(x_v,z_v)\text{ square},
\]
using homogeneous forms, with \(B(x_v,z_v)\ne0\).

At 431 and infinity one can take the same local arguments for
both twists, giving cancellation. At two, when \(s\) is a
nonsquare unit use \(x=0\), since \(g_1(0)\equiv5\bmod8\) and
\(B(0)\) is odd. At 73 the same argument works for nonsquare
units. At 239 for a nonsquare unit take \(x=130\).
Then \(g_1(130)/239^2\) is a nonsquare unit and \(B(130)\)
has valuation one. The local sign is therefore \((s/239)\).
At all these places a square first argument gives sign one.

At \(p\notin S\) not dividing \(s\) one can take \(B\) a unit,
as in the following count. For \(p\ge11\) use Hasse on
the smooth double cover, which has more than four residue points.
At three and seven lift the simple root zero and at five use
zero for a nonsquare unit \(s\). If \(p\mid s\), take the lift
of a projective root of \(F\) and perturb if necessary. Then
\(B\) is a unit for every such choice except possibly at five.
Indeed
\[
  \operatorname{Res}(B,g_1)=(5\cdot73^2\cdot239^2\cdot2195879972119)^2 .
\]
At the last prime \(G\) factors as two irreducible quadratics,
so this prime is never common.

At five the only projective root of \(F\) is at infinity.
Here \(g_1(1,5j)/5\) and \(B(1,5j)/5\) are both \(4+j\bmod5\).
Choose \(j\) so this is a unit with the character of \(s/5\).
Then \(sg_1(1,5j)\) is square locally and the symbol is one
since \(-1\) is square at five. This proves the claimed product
by using matching choices at common prime factors of \(d,dt\),
then setting \(d=1\). Independence of the root at a prime in
the product follows by changing only that choice in Fisher's
formula. Every common prime occurs in some such \(t\), as shown
below. The value at 937 follows from the unique root \(303\) of \(F\bmod937\), with \(B(303)\equiv767\) a nonsquare and \((937/239)=1\).

\subsection{The Brauer obstruction}\label{sec:crossclass}
The equality of the two pairing changes can be tested on the
surface itself. The following construction explains the negative
answers even if we make no assumption on Selmer converses.

\begin{lemma}[The cross term]\label{lem:quartic-brauer}
There is a class in \(\operatorname{Br}_1(X_t)/\operatorname{Br}_0(X_t)\)
killed by two. On an everywhere locally soluble surface choose a
representative \(\mathcal B\) killed by two. If both marks lie in
both \(S(d),S(dt)\), every adelic point lifted from the simultaneous
twist by \(d\) satisfies
\[
 \sum_v\operatorname{inv}_v\mathcal B
   =\tfrac12\bigl(\beta_{A^d}(a,b)+\beta_{A^{dt}}(a,b)\bigr)
     \quad\text{in }\Q/\Z.                                  \tag{KS3}
\]
\end{lemma}

\begin{proof}
Write \(Y\) for the product of the coverings, \(Z\) for its fixed scheme and \(V=E[2]\). Choose geometric origins to write \(Z(\overline{\mathbb Q})=V^2\)
with affine Galois action \(z\mapsto\sigma z+(a(\sigma),b(\sigma))\). Let \(D_z\)
be the corresponding exceptional divisor on \(\bar X_t\). We use two
facts about the geometric Picard group.

\begin{itemize}
\item It is torsion-free by \href{https://arxiv.org/pdf/1612.05993\#page=6}{Skorobogatov--Zarhin, Proposition 2.3}.
\item For any affine binary function on \(Z\), half the sum of the
  \(D_z\) on its support is integral in this Picard group. On the
  free open its pullback to the product represents the linear part
  in \(\operatorname{Pic}^0(\bar Y)[2]\) under Weil duality. This is
  \href{https://www.math.univ-paris13.fr/~harpaz/Kummer\_second\_descent.pdf\#page=16}{Harpaz, Lemma 3.12 and Remark 3.13},
  on geometric points, before the assumption of rational two-torsion.
\end{itemize}

Take \(Q(z)=e(z_1,z_2)\), lift its values to zero and one and set
\(L=\tfrac12\sum_z Q(z)D_z\) in the rational Picard group. Then
\(\sigma L-L\) is integral. Indeed \(\sigma Q+Q\) is affine with
linear part
\[
           e(z_1,b(\sigma))+e(z_2,a(\sigma)).
\]
Whole exceptional divisors restrict to zero on the free open.
Changing origins also changes \(L\) by an integral class. The
cocycle \(\sigma L-L\) thus defines a canonical class killed by
two in \(H^1(\mathbb Q,\operatorname{Pic}\bar X_t)\), hence in
\(\operatorname{Br}_1(X_t)/\operatorname{Br}_0(X_t)\) by Hochschild--Serre
and \(H^3(\mathbb Q,\overline{\mathbb Q}^{\,*})=0\).

On a simultaneous twist the same fixed points and the same linear
parts occur. Pullback on the free open therefore gives the tuple
of cocycles \(b,a\) in the dual abelian variety under the product
principal polarisation. Removing the fixed points changes
neither Picard nor Brauer group of the smooth product by purity.
The equality modulo constants holds on the blow-up as well by
restriction to the generic point. For locally soluble coverings
the adelic sum for this pullback pairs the product torsor with
the image of \(b,a\), by the
\href{https://www.math.univ-paris13.fr/~harpaz/Kummer_second_descent.pdf\#page=13}{homogeneous-space definition of the Cassels--Tate pairing}.
Additivity and symmetry on binary classes give (KS3).

Finally twice a representative is constant. Evaluation at local
points gives local halves of that constant, zero almost everywhere.
Their invariant sum is zero or one half. In the latter case change
one finite-place half by the class of invariant one half.
Brauer reciprocity now gives a global half to subtract.
\end{proof}

\paragraph{Matching evaluations.}
Given an adelic point, choose a finite set \(T\) containing \(S\),
the support of \(t\) and all places where the evaluation might
be nonzero. Properness and spreading out give such a set. By
local constancy move into the free open at these places. Take
the local squareclasses \(d_v\) of the lifts there.
Complex conjugation is a transposition on \(V\), so its fixed line
is also the image of \(1+\mathrm{conj}\). Thus \(H^1(\mathbb R,V)=0\)
and a real fixed tuple exists. For either sign all the covering
curves have connected real loci, by the negative discriminant.
Their product stays connected on blowing up the finite fixed set.
Indeed the complement of the real centres is connected in dimension
at least two and is dense in the real blow-up. Both images contain
the exceptional projective space above our fixed tuple, since the
involution acts by a scalar on the tangent space. Local constancy
therefore gives the same evaluation for either sign.

At the finite places of \(T\) match the classes by a signed
product of the primes with odd prescribed valuation and one
auxiliary prime. Prescribe this last prime modulo eight and the
odd primes in \(T\) to match the unit parts. While retaining that
cyclotomic action, arrange zero unramified evaluations for both
marks there by
\href{https://arxiv.org/pdf/0904.3709\#page=9}{Mazur--Rubin, Lemma 3.5}
and Chebotarev. Elsewhere the unramified conditions suffice.
Thus \(a\in S(d), b\in S(dt)\) and the twisted product has an
adelic point giving all the original evaluations.

\begin{theorem}[The four outcomes]\label{th:quartic-outcomes}
For every positive rational \(t\) of even valuation at 431,
the two assertions, in order, have the following truth values.
\[
 (\Phi(t),\Phi(937t))=
 \begin{cases}
 (0,0)& t\notin\mathcal U,\\
 (1,1)& t\in\mathcal U\setminus\mathcal R,\\
 (1-\epsilon(t),\epsilon(t))&t\in\mathcal R.
 \end{cases}                                                       \tag{KS4}
\]
Every positive answer gives Zariski density on the corresponding
smooth surface. In the last row each negative answer is explained
by an algebraic Brauer class of order two.
\end{theorem}

\paragraph{Proof.} The first row is local. For the last row, whenever
\(a\in S(d), b\in S(dt)\), both marks lie on both curves.
At a prime of \(t\) outside \(S\) both marks are zero locally.
At the other good odd primes the conditions agree on unramified
marks, even if both twists are ramified. At 73 and 239 the line
only depends on ramification. At two both twists are unramified
and at 431 the ratio is square.

If both marks are rational on their respective curves they
annihilate the two pairings, forcing \(\epsilon(t)=0\) by (KS2).

For every adelic point match evaluations as above. The same
local argument puts both marks on both curves, so (KS3) and
(KS2) give invariant sum \(\epsilon(t)/2\). In particular when
\(\epsilon(t)=1\) the obstruction has exact order two.

For sufficiency in the second and third rows we need simultaneous
Selmer membership, \emph{odd dimensions on both sides} and the
first pairing condition. We give the local choices explicitly.
Include the primes of \(t\) with the old places. At the new
support put ramification on a side with zero local mark, as in
the local solubility test. At two take \(d=1\) locally. At 73 take \(d=1\),
and at 239 take \(dt=1\). Here and below these equations refer
to squareclasses.

At 431 use the following choices.

\begin{center}
\begin{tabular}{@{}lccc@{}}\toprule
Local unit class of \(t\) & \(d\) & \(dt\) & Distance \\\midrule
Square & \(1\) & \(1\) & 0 \\
Nonsquare & \(431\) & \(-431\) & 1 \\
\bottomrule\end{tabular}
\end{center}

Match these choices by the same auxiliary-prime construction.
At infinity either sign works.
By quadratic distance parity (as in Theorem~\xref{III}{th:keepmarks})
the dimensions have equal parity. Indeed the distance at two
is even. At odd primes other than 431, use the good base curve
\(E\). Only a change of ramification at a transposition contributes
odd distance. At a split prime the two ramified planes are
transverse to one another as well as to the unramified plane.
The sign from all these odd distances is
\[
             \prod_{p\mid t}\left(\frac{-431}p\right)
                    =\left(\frac{t}{431}\right)
\]
by positivity and reciprocity. The 431 row cancels this sign.
Changing the real sign of \(d\) while retaining the finite
prescriptions negates the prescribed residue of the auxiliary
prime at 431. This flips the transposition parity of that prime,
hence both dimensions. Choose the odd alternative.

Now apply the test in Theorem~\ref{th:marked-kummer}
to \(A^d,A^{dt}\), including the auxiliary prime in the old set.
If \(t=1\) in squareclasses we already have both points on \(A\).
Otherwise the labels are distinct even modulo the negative
discriminant. For two independent marks the only possible relation
in that test is the equality of the two occurrences of \(a\wedge b\).
It occurs exactly when both marks belong to both Selmer groups.
In the last row of (KS4) it passes precisely for bit zero.

In the middle row at least one of the following prevents this
relation.

\begin{itemize}
\item At a prime of \(t\) outside \(S\) that is allowed but not common,
  the nonzero local mark fails on the ramified side.
\item At 73 or 239 dividing \(t\), the nonzero local mark fails on
  the side unramified relative to \(E\).
\item If \(t\equiv3\bmod4\), the first mark fails on the second
  curve at two.
\item For a nonsquare unit \(t\) at 431, the deliberate choice
  \(dt=-431\) excludes the first mark on the second curve.
\end{itemize}

Thus the test passes there without a pairing condition. Its
sufficiency proof gives a further common twist with both marks
rational. Finally \(937\in\mathcal R\) changes just the bit in
the last row by (KS2). This proves (KS4).

Here sufficiency uses the low-corank preprint through the rational
line criterion. We restrict the global assertion to the stated
domain. For example, a negative ratio locally square at 431
with odd representative makes the product of transposition signs
negative while the 431 conditions agree. Two odd Selmer dimensions
can no longer be imposed in this way.

\subsection{Counting the exceptional parameters}

\begin{lemma}[The sign above the common primes]\label{lem:quartic-sign}
The splitting group of the two quartics together is
\(\Gamma=V^2\rtimes S_3\) with \(V=E[2]\). The allowed primes
have density \(25/32\) and the common primes density \(15/32\).
Each common prime occurs in some \(t\in\mathcal R\). On these
primes, up to finitely many exceptions, the signs
\[
                        \lambda_p(p/239)
\]
are Frobenian, with mean zero even on fixing the conjugacy class
in \(\Gamma\) and the value of \((-1/p)\).
\end{lemma}

\paragraph{Proof.} Over the residual splitting field the two torsor
cocycles become homomorphisms to \(V\). Restriction is injective
on their span since \(H^1(S_3,V)=0\) by the normal three-cycle
subgroup. Their joint image is \(V^2\), for a proper submodule
would give a nonzero binary relation by simplicity and
\(\operatorname{End}_{S_3}V=\mathbb F_2\). This proves the group
claim. For fixed linear part \(\sigma\), each translation is
independent and uniform. A fixed letter exists if the translation
belongs to \((\sigma-1)V\). Thus the conditional proportions are

\begin{center}
\begin{tabular}{@{}lcccc@{}}\toprule
Linear part & Weight & One specified root test & Union & Intersection \\\midrule
Identity & \(1/6\) & \(1/4\) & \(7/16\) & \(1/16\) \\
Transposition & \(1/2\) & \(1/2\) & \(3/4\) & \(1/4\) \\
Three-cycle & \(1/3\) & \(1\) & \(1\) & \(1\) \\
\bottomrule\end{tabular}
\end{center}

Chebotarev gives the asserted densities. The abelianisation
of \(\Gamma\) has order two since the coinvariants of \(V\)
vanish. It records \((-431/p)=(p/431)\), so adjoining \(i\)
gives an independent bit. For each common \(p\) we may choose
a different common prime with the same two bits. Their product
belongs to \(\mathcal R\). In particular (KS2) proves that the
quadratic character is the same at all projective roots in
that formula.

Adjoin \(i,\sqrt{-239}\) and the square roots of \(B(r)\) at
all four affine roots \(r\) of \(F\) to the joint splitting field.
Away from finitely many primes the action on the square root over
a fixed letter gives \(\lambda_p\), and \(\sqrt{-239}\) records
\((p/239)\). The sign over any fixed letter is independent of
the choice for \emph{every} element above a common class, by the
preceding root independence and Chebotarev.

For the balance take Frobenius at 937. This prime is unramified
in the enlarged field by the discriminants, leading coefficients
and resultant. Its image in \(\Gamma\) has order three, since
\(1+\sigma+\sigma^2=0\) on \(V\) for this linear part.
It fixes \(i,\sqrt{-239}\), and changes the sign over the
unique fixed letter by the calculation at 937.
Its cube thus fixes both quartic splitting fields and the two
added quadratic fields and reverses the sign over one letter.
By independence at the identity of \(\Gamma\) it reverses all
four. Multiplication by this cube pairs off the signs as claimed.

\begin{theorem}[Prime and squarefree frequencies]\label{th:quartic-frequencies}
For primes, the densities of the four rows
\((0,0),(1,1),(1,0),(0,1)\) of the joint test are respectively
\(28/128,78/128,11/128,11/128\). In particular \(\Phi(p)\)
holds with density \(89/128\). For positive squarefree \(t\le X\)
prime to 431, let \(U(X)\) count everywhere locally soluble
surfaces and let \(H(X)\) count those among them with no rational
points. Put
\[
 c(f,\mu)=\frac{1}{\Gamma(\mu)}
       \prod_p(1+f(p)/p)(1-1/p)^\mu .
\]
Here \(\Gamma(\mu)\) denotes the gamma function. Use the prime
indicators \(u\) of allowed primes outside \(S\) together with
73 and 239, and \(v\) of common primes outside \(S\). Set
\(\chi(p)=(p/431)\). Then
\[
\begin{aligned}
 U(X)&=c(u,25/32)\frac{X}{(\log X)^{7/32}}
             +O\left(\frac X{(\log X)^{39/32}}\right),\\
 H(X)&=\frac{c(v,15/32)}8\frac{X}{(\log X)^{17/32}}
      +\frac{c(v\chi,7/32)}8\frac{X}{(\log X)^{25/32}}
             +O\left(\frac X{(\log X)^{49/32}}\right).
\end{aligned}                                                       \tag{KS5}
\]
All three constants are positive. The counts for the two
single-yes rows differ by \(O_A(X/(\log X)^A)\) for every fixed
\(A>0\). Thus among locally soluble inputs the failure rate
decays like a positive constant times \((\log X)^{-5/16}\).
\end{theorem}

\paragraph{Proof.} A prime in \(\mathcal R\) is common with even linear
part and \(p\equiv1\bmod4\). Its density is
\((1/3+1/96)/2=11/64\). The sign lemma halves this, and the
union density gives the remaining two rows by (KS4).

Extend the prime functions multiplicatively on squarefree
integers, setting them to zero on higher prime powers.
Write \(\chi_4\) for the nontrivial character modulo four and
\(w(p)=v(p)\lambda_p(p/239)\) on common primes, zero elsewhere.
The indicator of failure among the locally soluble inputs is
\[
              \tfrac18(v-w)(1+\chi_4)(1+\chi)
\]
on the integers. The prime means of \(v,v\chi\) are \(15/32\)
and \(1/3+1/96-1/8=7/32\). All the other terms have prime
mean zero by independence of \(\chi_4\) in the unsigned count
and the sign lemma in the signed count.

For clarity the analytic inputs are
\href{https://arxiv.org/pdf/1904.12845\#page=9}{Loughran--Matthiesen, Lemma 2.4(3)}
for the fixed-field prime sums and
\href{https://arxiv.org/pdf/2010.12929\#page=3}{de la Bretèche--Tenenbaum, Theorem 1.2 and (1.10)}
for summation over integers. In the zero-mean case add a constant
to the prime function and subtract its prime sum. This gives
the prime error with any fixed logarithmic saving. For the
second theorem take \(r=1,\ \sigma=3/4\) in (1.11), valid by
boundedness and squarefree support. The leading coefficient is
\(c(f,\mu)\), with the product converging in prime order by
partial summation. Its factors are positive in all three nonzero
mean cases. At mean zero every expansion coefficient vanishes
by \(1/\Gamma(-j)=0\), so any fixed logarithmic saving is
available. This also applies to the signed difference of the
two single-yes rows. Keeping the two nonzero means in the failure
indicator gives (KS5).

\division{II}{Arithmetic over multiquadratic fields}
\section{Integral arithmetic over multiquadratic fields}\label{sec:multiquadratic}

The character decomposition is only a rational isogeny. Taking the
direct sum of the groups over \(\mathbb Q\) would generally give
the wrong elementary divisors. We first determine the part that
survives multiplication by the degree. Then we give a family in
which the remaining factors can also be found.

\subsection{What the character maps recover}

Write \(X(B/K)=\Sha(B/K)[2^\infty]\) for an elliptic curve over
a number field. For a multiquadratic extension \(F/K\) of degree
\(n\), with group \(G\), put
\[
 X=X(B/F),\qquad Y=\bigoplus_{\chi\in G^\vee}X(B^\chi/K)(\chi).
\]
The parentheses give the action on the summand. Choose the twist
isomorphisms over \(F\). Write \(i:Y\to X\) for the sum of signed
restrictions and \(t:X\to Y\) for the joint signed trace.

\begin{proposition}[The image of multiplication by the degree]\label{prop:degreeimage}
Suppose all the rational character groups in \(Y\) are finite.
Then \(X\) is finite. For \(D=\ker i\), with orthogonality taken
in the sum of the Cassels--Tate pairings,
\[
 tX=D^\perp,\qquad
 \boxed{nX\simeq D^\perp/(D\cap D^\perp)}
                  \quad\text{over }\Z_2[G].
\]
The isomorphism by \(i\) identifies the quotient pairing with
\((nx,ny)\mapsto n\langle x,y\rangle_X\).

For any power \(a\) of two, including one, put \(D_a=D\cap aY\)
and \(\beta_a(d,e)=\langle\widetilde d,e\rangle_Y\) on \(D_a\),
where \(a\widetilde d=d\). Then
\[
             |anX|=|aY|/(|D_a|\,|\operatorname{rad}\beta_a|).
\]
If the character twists have rank zero and \(B(F)[2]=0\),
then \(i\) identifies \(Y\) with \(nX\) if and only if their
two-Selmer spaces are in direct sum in \(H^1(K,B[2])\).
\end{proposition}

\begin{proof}
On the \(\chi\)-twist, restriction and corestriction preserve
Kummer conditions by functoriality and the norm of points. They
are adjoint by Morgan and Smith \cite[Theorem 1.3 and Example 1.4]{V-MSct},
\cite[Corollary 4.9]{V-MSfield}, applied at finite torsion levels.
Transport across the twist isomorphism preserves the polarisation.
Thus \(i_\chi t_\chi=\sum_{g\in G}\chi(g)g\), and \(it=n\).
In particular \(nX\) is finite, as is \(X[n]\) by finite descent.
The primary pairings are now perfect. Adjointness gives
\(tX=D^\perp\), and application of \(i\) gives the quotient.
The pairing follows from
\(\langle tx,ty\rangle_Y=n\langle x,y\rangle_X\).

The form \(\beta_a\) is alternating and independent of division
since \(Y[a]\perp aY\). Multiplication by \(a\) identifies
\(Y/(D^\perp+Y[a])\) with \(aY/aD^\perp\). The former has order
\(|D_a|\) by duality. A division of \(d\in D_a\) can be adjusted
into \(D^\perp\) exactly when it annihilates \(D_a\), since
\(D_a^\perp=D^\perp+Y[a]\). Hence
\(D\cap aD^\perp=\operatorname{rad}\beta_a\), giving the count.

In the last case the character decomposition of rationalised
points gives rank zero upstairs. All point groups have odd order.
Kummer identifies the groups killed by two with two-Selmer.
The signs disappear on \(B[2]\), and restriction on residual
cohomology is injective by inflation--restriction. Thus \(D[2]\)
is exactly the space of relations between these subspaces.
It vanishes if and only if \(D=0\).
\end{proof}

In particular the number of cyclic factors of order \(n2^j\),
\(j\ge1\), is the number of order \(2^j\) in \(nX\). The formula
alone says nothing about the factors killed by \(n\).

\subsection{A family with one integral relation}

Recall the conventions of Section~\xref{IV}{sec:cubes}, including
equations (CU1)--(CU8). Here \(A=E_1^{(-17447)}\), where
\(E_1=[1,-1,1,-9,-8]\). Each \(u_i\) is the product of a
nonempty block of admissible primes, with no prime reused.
For a set \(J\) of blocks, \(h_J\) is the first nonzero
pairing bit for the twist by \(\prod_{j\in J}u_j\), or
\(\infty\) if every bit vanishes. By (CU6), a finite
\(h_J\) gives two cyclic factors of order \(2^{h_J}\) over
\(\mathbb Q\). We now compute the change in those orders
over the compositum.

\begin{theorem}[Integral change of field]\label{th:fieldchange}
Use \(r+1\) blocks labelled \(0,1,\ldots,r\), with \(r\ge1\).
Set
\[
 B=A^{(u_0)},\qquad F=\mathbb Q(\sqrt{u_1},\ldots,\sqrt{u_r}),
 \qquad G=\operatorname{Gal}(F/\mathbb Q).
\]
Suppose the first failures \(h_{\{0\}\cup I}=a_I\), \(I\subseteq[r]\),
are finite, \(a_\varnothing\ge r\), and \(a_I<a_J\) whenever
\(I\subsetneq J\). Then \(B(F)\) has rank zero and
\[
 \boxed{\displaystyle
 \Sha(B/F)[2^\infty]\simeq
   \bigoplus_{I\subseteq[r]}
       (\mathbb Z/2^{\,a_I+2|I|-r})^2 .}                       \tag{CU9}
\]
An exponent of zero contributes nothing. This gives an isomorphism
of abelian groups. The \hyperref[th:equivariant]{equivariant pairing}
also gives the action by a single relation. Its proof works
unchanged with \(A^{(u_0)}\) in place of \(T\).
\end{theorem}

\paragraph{Proof.}
By (CU6) all the character twists have rank zero and finite
primary groups. Thus \(B(F)\) has rank zero and
\(X=X(B/F)\) is finite by Proposition~\ref{prop:degreeimage}.
To get (CU9) we need the individual invariants as well. Write
\(R=\operatorname{Res}_{F/\Q} B_F\). Kummer and Shapiro identify
\(X\) with the primary group of \(R/\Q\), with its pairing by
\cite[Theorem 4.5 and Example 4.6]{V-MSfield}.

\paragraph{Integral character subgroups.}
For a character \(\chi=\chi_I\) of \(G\), the map from the
corresponding twist \(B_\chi\) to \(R\) is the diagonal with
signs \(\chi(g)\) in geometric coordinates. We claim its image
identifies
\[
 \Sha(B_\chi/\mathbb Q)[2^\infty]
       \simeq X^{G,\chi}=\{x:gx=\chi(g)x\ \text{for all }g\}.
                                                                    \tag{CU10}
\]
Indeed the residual image over \(F\)
is still \(S_3\), since the only possible common quadratic field
is imaginary and \(F\) is totally real. Thus \(B(F)[2^\infty]=0\).
Inflation--restriction identifies global cohomology on the twist
with the signed invariants over \(F\). Under Shapiro this is the
signed diagonal, by evaluation in the identity coordinate.
To descend the local conditions, the original places split
completely. At every added prime the local \(H^1\) is zero at
each precision by the filtration by \(V\). At every other place
the extension is unramified and the good Kummer condition is
unramified, detected on the unchanged inertia group. This proves
the Selmer identification and (CU10) by passage to the direct limit.

The pairing on \(X\) is perfect, since \(X\) is finite and \(R\)
has its product principal polarisation. It is \(G\)-invariant.
It identifies the signed coinvariants \(X_\chi\) with the dual
of (CU10). Moreover the norm \(N_G=\sum_{g\in G}g\) maps \(X\)
onto \(X^G\). For the trivial character the adjoint to the diagonal
is trace. It is surjective on the primary groups by injectivity
of (CU10), perfectness and naturality. Its composite with the
diagonal on the target is \(N_G\). This is the saturation step.

\paragraph{Two relations over the group ring.}
Put \(\Lambda=\mathbb Z_2[G]\). Since \(\dim X_G/2X_G=2\), choose
a surjection \(\Lambda^2\to X\) by Nakayama and call its kernel
\(Y\). It is free over \(\mathbb Z_2\) of rank \(2|G|\).
The map on invariants is onto by norm surjectivity. Hence
\(H^1(G,Y)=0\), as a regular lattice has zero first cohomology.
It follows that \((Y/2Y)^G=Y^G/2Y^G\) has dimension two.
The binary dual of \(Y/2Y\) has two generators over
\(\mathbb F_2[G]\) and dimension \(2|G|\), so is free. The
regular module is self-dual. Lift a free basis and use Nakayama
and equality of ranks. This proves an exact presentation
\[
              0\longrightarrow\Lambda^2
               \xrightarrow{M}\Lambda^2\longrightarrow X
               \longrightarrow0 .
\]
By right exactness of signed coinvariants and (CU6), (CU10), each
specialisation is \(M_I=2^{a_I}U_I\) with
\(U_I\in{\rm GL}_2(\mathbb Z_2)\).

\paragraph{The integral elementary divisors.}
Index rows and columns of the character table by subsets,
\(H_{J,I}=(-1)^{|J\cap I|}\), and suppress tensoring scalar
matrices with \(I_2\). The integral convolution matrix is
\(2^{-r}H\operatorname{diag}(M_I)H^{\rm tr}\). By inclusion
and exclusion on rows, a unimodular operation, \(H\) becomes
\(((-2)^{|J|}\mathbf1_{J\subseteq I})_{J,I}\). Apply the transpose
operation to the columns of the convolution matrix. Up to signs
block \((J,K)\) becomes
\[
          2^{|J|+|K|-r}\sum_{I\supseteq J\cup K} 2^{a_I}U_I .
\]
Put \(b_J=a_J+2|J|-r\). Each diagonal block is \(2^{b_J}\)
times an invertible matrix by strict increase. Each off-diagonal
entry has valuation strictly greater than \((b_J+b_K)/2\),
since \(2a_{J\cup K}>a_J+a_K\) for distinct \(J,K\).
Pivot on a least \(b_J\). Both eliminations are integral and
each correction in the remaining \((K,L)\) block has valuation
strictly greater than
\((b_K+b_J)/2-b_J+(b_J+b_L)/2=(b_K+b_L)/2\).
This preserves both assertions, so induction proves (CU9).

\subsubsection{An explicit quadratic field and a fixed curve}

\begin{corollary}[A pair of order-eight classes]\label{th:ordereight}
Fix \(T=A^{(19417)}\). For every \(p\in\mathcal U_0\) with
\(B_1(p)=1\) put \(F_p=\mathbb Q(\sqrt{19417p})\). Then
\[
       \operatorname{rank}T(F_p)=0,\qquad
       \Sha(T/F_p)[2^\infty]\simeq(\mathbb Z/8)^2 .
\]
These primes have density \(1/384\) among all primes by Theorem G.
For example \(p=3593\) gives \(F_p=\mathbb Q(\sqrt{69765281})\).
\end{corollary}

\paragraph{Proof.}
The first triple (\xref{IV}{sec:secondpair})
at 3593 is \(100\). In general \(C=A^{(p)}\) has first failure
one by assumption. The pencil at 19417 (\xref{IV}{th:primebits})
gives first failure two on \(T\). The twist of \(C\) by
\(19417p\) is \(T\), so over \(F_p\) the curves are isomorphic.
The prime \(p\) occurs on both sides of this twisting identity.
Disjointness was used to count tuples, but is unnecessary for
(CU10). Indeed all original places split and at \emph{both} ramified
primes the residual action is unramified with three-cycle
Frobenius, even though \(C\) has bad reduction at \(p\).
Over the ramified quadratic local extension the residue degree
is one, so local vanishing persists there too.

Here is a direct account of the integral step. Both rational
ranks vanish, so the quadratic isogeny gives rank zero and a
finite primary group \(X=\Sha(C/F_p)[2^\infty]\). With \(g\)
the involution, (CU10) gives
\(X^+=\ker(1-g)\simeq(\mathbb Z/2)^2\) and
\(X^-=\ker(1+g)\simeq(\mathbb Z/4)^2\).
The norm \(1+g\) maps onto \(X^+\), so \(|X|=64\). For
\(x\in X[2]\), \((1-g)x\) lies in \(X^-[2]=2X^-\).
Choose \(y\in X^-\) with \(2y=(1-g)x\). Then \(x-y\in X^+
\subset X^-\), hence \(X[2]=X^-[2]\). Finally \(2X\subset X^-\)
since \(X^+\) is killed by two. Thus \(X\) has two generators
and exponent at most eight, proving the assertion. This example
uses only the rational first and second descents and the
integral descent in (CU10). It is independent of the higher
distribution estimate.

\subsubsection{A family in every degree \(2^r\)}

Take \(n=r\), the common twist \(u_0=v\) with \(b=r+1\)
smallest primes, and prescribe \(a_I=r+1+|I|\). Formula (CU7a)
works for \emph{every} \(s\ge1\), so even \(2r+1\) twisting primes
in total suffice. The origin costs \(r+1\) bits and each other
vertex costs \(r+2\). For every \(r\ge1\) the specified profile
has limiting probability \(2^{-((r+2)2^r-1)}\) and gives
\[
 \operatorname{rank}B(F)=0,\qquad
 \Sha(B/F)[2^\infty]\simeq
   \bigoplus_{k=0}^r
       (\mathbb Z/2^{\,1+3k})^{\,2\binom rk}.                  \tag{CU11}
\]
For \(r=3\) the four blocks of four primes, with the first block
occupying the smallest four positions, give a degree-eight field
and the group
\[
       (\mathbb Z/2)^2\oplus(\mathbb Z/16)^6\oplus
       (\mathbb Z/128)^6\oplus(\mathbb Z/1024)^2 .
\]
This sufficient event has probability tending to \(2^{-39}\)
in the full population, also attainable with just seven primes.
If instead one imposes full survival to four on the entire
original cube, (CU7) gives \(2^{-28-20}=2^{-48}\) for that more
restrictive event with the four full blocks in any fixed positions.
These are lower bounds on the limiting lower frequency of the group,
since other profiles could give it too. Both the field and the curve vary.
Any fixed finite set of primes can be excluded without changing
the law. Thus infinitely many disjoint choices are possible.
All these constructions use quadratic twists with squared conductor
primes over \(\mathbb Q\).

\subsection{Checks and boundaries}

Run the checker \texttt{check\_\allowbreak{}pairing\_\allowbreak{}cubes.py}
from the extracted archive with Python 3.12.3 and PARI/GP 2.15.4.

\begin{verbatim}
python3 replay/check_pairing_cubes.py
\end{verbatim}

It replays the base point using \texttt{check\_\allowbreak{}pairing\_\allowbreak{}graph.py}
and first-pairing data \texttt{check\_\allowbreak{}selmer\_\allowbreak{}line.py}
on the cycle, eight primes and their 28 pairs. It runs the
pencil and local obstruction \texttt{check\_\allowbreak{}prime\_\allowbreak{}pairing.py}
at 19417 and checks the twists and splitting conditions over the
explicit quadratic field. The passage from the rational inputs
to the group over that field uses (CU10). It then tests all
32,768 origin-zero tables on four directions. For each of six
choices of the first two differences it checks the affine test
in the other two directions. Exactly 16,384 tables pass, with
weight counts \(1,105,1365,5005,6435,3003,455,15\) in order of
even weight. It checks the Boolean inversion and exponent counts
through eight directions. Finally it computes the Smith invariants
of 15 integral matrices in the field-change argument for
\(1\le r\le5\), including non-scalar specialisations.

The higher tables and matrices in this replay are finite algebra
tests. No numerical sixteen-curve third descent or sampling of
the limiting law enters the proof. In particular (CU3) and (CU11)
are existence results without a named tuple of sixteen primes.
The estimates do not settle the singleton fifth bit on a block
of four primes. No sparsity assertion there follows from the
law for larger subsets.

The sign estimate used here is the three-cycle argument of H and
P14. \href{https://arxiv.org/pdf/2207.05674v2\#page=33}{Smith I, Definition 4.19}
uses active positions with identity Frobenius, which these primes
cannot supply. The restriction comparison and weighted estimate
are prior inputs from this project. The additional steps are
full survival in (CU2), the subset elimination (CU4), and the passage
from the character groups to (CU9).

\section{Unbounded exponent with fixed rational groups}\label{sec:equal-four}

Fix \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\) and
\(T=A^{(19417)}\). Write \(X(B/K)=\Sha(B/K)[2^\infty]\).
The pencil at 19417 (\xref{IV}{th:primebits})
gives first failure two, so \(T\) has rank zero and
\(X(T/\mathbb Q)=(\mathbb Z/4)^2\).

Use the prime set \(\mathcal U_0\) of Section~\xref{IV}{sec:cubes}.
Its members are \(1\bmod8\), nonzero squares at
\(431,73,79,239,743\), with \(X^3-X-8\) irreducible modulo the
prime. Use positive square classes supported on these primes,
omitting 19417 from the new choices. For \(r\) independent
classes \(u_i\) put
\[
 F=\mathbb Q(\sqrt{u_1},\ldots,\sqrt{u_r}),\quad
 G=\operatorname{Gal}(F/\mathbb Q),\quad \Lambda=\mathbb Z_2[G],
 \quad X=X(T/F).
\]
Call the field \emph{admissible} here. The rational condition is
\[
 \operatorname{rank} T^\chi(\mathbb Q)=0,\qquad
 X(T^\chi/\mathbb Q)\simeq(\mathbb Z/4)^2
 \quad\text{for every character of }G.                         \tag{EF1}
\]
The superscript denotes the quadratic twist, including \(T\) for the
trivial character. Over \(F\) all these curves are isomorphic.

\begin{theorem}[Sharp exponent in the admissible family]\label{th:equalfour}
For every \(r\ge1\) the maximum exponent of \(X\) under (EF1) is
\[
 \boxed{2^{2+D_r}},\qquad
 D_r=\max_{0\le k\le r}\{\min(2k,r-k)-v_2(k!)\}.                 \tag{EF2}
\]
Infinitely many totally real fields of degree \(2^r\) attain it for
this \emph{fixed} \(T\), with rank zero over the field. In fact one can
take disjoint blocks of a common sufficiently large even size and
obtain positive lower proportion in the product ordering of
the cube law (\xref{IV}{sec:cubes}).

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Degree & 2 & 4 & 8 & 16 & 32 & 64 & 128 & 256 & 512\\
\midrule
Maximum exponent & 4 & 8 & 16 & 16 & 16 & 32 & 32 & 64 & 128\\
\bottomrule
\end{tabular}
\end{center}

In particular \(D_{3k}\ge 2k-v_2(k!)=k+s_2(k)\), where \(s_2\)
counts binary ones. Taking the maximum in (EF2) gives
\(D_r=r/3+O(\log(r+2))\). The unboundedness holds even if one
allows arbitrary totally real multiquadratic fields. The sharp upper
bound uses local descent and is asserted in the indicated family.
\end{theorem}

Three steps prove the theorem. Alternation gives a single integral
relation. Its inverse controls the exponent. To realise the necessary
coefficients of the relation, we move to three auxiliary twists where
a third pairing is defined. The auxiliary directions are discarded
before forming the field in the theorem.

\subsection{One relation determines the integral action}

\begin{proposition}[Equivariant pairing]\label{th:equivariant}
Let \(F/\mathbb Q\) be totally real and multiquadratic, split at \(2,73,239,431\), and ramified only at good odd
primes of \(T\) acting by three-cycles on \(T[2]\).
These conditions give the common binary Selmer plane.
Suppose every character has finite first failure
\(h_\chi\) on the common plane, so its rational group is
\((\mathbb Z/2^{h_\chi})^2\) by the lifting rule (\xref{IV}{sec:cubes}).
Then for a non-zero-divisor \(f\in\Lambda\),
\[
 X\simeq(\Lambda/(f))^2,\qquad v_2(\chi(f))=h_\chi .            \tag{EF3}
\]
The ideal is intrinsic. Specialising any of the generators of
\(G\) to \(+1\) or \(-1\) gives the corresponding relation over the
smaller field for the indicated twist. In particular
\(|X|=2^{2\sum_\chi h_\chi}\).
\end{proposition}

\paragraph{Proof.}
Character decomposition gives rank zero. Finiteness of \(X\)
follows from Proposition~\ref{prop:degreeimage}. The residual \(S_3\) field
has imaginary quadratic subfield and hence trivial intersection
with \(F\). There is no two-torsion over \(F\). At the specified split
places the local conditions agree, and at good odd unramified
places the Kummer condition is detected on inertia.
At a ramified prime the residue degree in every intermediate field
is one or two. The three-cycle or its square still has no invariants.
Local duality and the local Euler characteristic give zero first
cohomology on \(V=T[2]\), hence at all two-power precisions.
This also covers the old twist prime 19417. In particular every
rational twist has the same binary local conditions as \(T\).
Thus for \emph{every}
subgroup \(H\) and sign character \(\eta\) of \(H\), restriction
from the corresponding twist over \(F^H\) identifies its primary
group with \(X^{H,\eta}\) by inflation--restriction. The intermediate
twist has rank zero and finite primary group by the same isogeny.

Signed trace is adjoint to signed restriction and therefore induces
an isomorphism from signed coinvariants to that intermediate group,
by perfectness of the alternating Cassels--Tate pairings. We use
\href{https://arxiv.org/pdf/2103.08530v3\#page=5}{Morgan--Smith, Theorem 1.3(ii) and Example 1.4}
and \href{https://arxiv.org/pdf/2206.13403\#page=13}{their Shapiro comparison, Theorem 4.5 and Example 4.6}.
In particular \(N_G X=X^G\). Choose \(x,y\) mapping to generators
under ordinary trace to \(\mathbb Q\). They generate \(X\) over
the local ring \(\Lambda\) by Nakayama.

Write the pairing as \(\langle\ ,\ \rangle\) with values in
\(\mathbb Q_2/\mathbb Z_2\). Form
\[
 L(v,w)=\sum_{g\in G}\langle v,gw\rangle g
        \quad\text{in }\mathbb Q_2[G]/\Lambda .
\]
This is bilinear over \(\Lambda\) since all group elements are their
own inverses. It is alternating even at two. Indeed for \(g\ne1\),
\(\langle v,(1+g)v\rangle\) is the self-pairing of the trace to
\(F^{\langle g\rangle}\), hence zero. Subtract the identity term.

Lift \(L(x,y)\) to \(b\in\mathbb Q_2[G]\) and set
\(I=\{z\in\Lambda:zb\in\Lambda\}\). Pairing a relation between
\(x,y\) against both of them gives exactly the two conditions
that its coefficients belong to \(I\). The converse uses
perfectness, taking the identity coefficient. Thus the kernel of
\(\Lambda^2\to X\) is \(I\oplus I\).

Here principality needs proof. The map on invariants is onto by
\(N_G X=X^G\), so \(H^1(G,I)=0\) by the regular source.
The full lattice \(I\) has invariant rank one. Thus
\(\dim_{\mathbb F_2}(I/2I)^G=1\). Its binary dual has cyclic
coinvariants and is cyclic by Nakayama. Dimension \(|G|\) forces
that dual to be regular. Dualising back and lifting a basis makes
\(I\) free of rank one over \(\Lambda\). For a generator \(f\),
signed coinvariants now give (EF3). The order follows by taking the
determinant of multiplication by \(f\) over \(\mathbb Q_2\).
The same coinvariant argument gives specialisation, including the
group action of the complementary factors. The annihilator of
\(X\) is \((f)\), proving uniqueness up to a unit.

There is also a finite way to recover the relation. Modulo
\(\mathbb Z_2\), \(\chi(b)\) is the pairing of the two signed
traces, generators on the rational twist. Thus its valuation is
\(-h_\chi\). In particular \(bf\in\Lambda\) has odd augmentation
and \(b^{-1}\) is itself a generator of \(I\). For (EF1) take any two
classes in \(\operatorname{Sel}_{2^{r+2}}(T/F)\) whose traces
generate on \(T\). This precision suffices since the sum of
the signed restriction--trace operators equals \(2^r\) and each
trace is killed by four. The finite Selmer group identifies with
\(X\) at that precision by rank zero and absence of two-torsion.
Compute the \(2^r\) pairing entries of \(L(x,y)\), lift and invert.
This determines the integral action even when the small set of
bits below only determines the largest elementary divisor. \(\square\)

\subsection{The first ambiguity is biquadratic}

Write \(g_i\) for the generator acting on \(\sqrt{u_i}\) alone,
\(t_i=1-g_i\), \(t_D=\prod_{i\in D}t_i\), and \(f=\sum f_Dt_D\).
These monomials form an integral basis and \(t_i^2=2t_i\).
Under (EF1) scale by an odd constant to take \(f_\varnothing=4\).
The values at the characters are all \(4\bmod 8\). Taking
differences gives \(4\mid f_i\) and \(2\mid f_{ij}\).
The bits
\[
        p_{ij}=f_{ij}/2\bmod2,\qquad q_{ijk}=f_{ijk}\bmod2       \tag{EF4}
\]
are unchanged by multiplying \(f\) by any unit. Indeed lower
coefficients contribute zero at the required precision and
overlapping factors contribute an extra two.

For \(r=1\) this gives \((\Lambda/4)^2\). For \(r=2\) there are
exactly two possibilities. Write \(f=4V+2p_{12}t_{12}\) with
\(V\) a unit. Dividing by \(V\) multiplies \(t_{12}\) by an odd
scalar since both \(g_i\) act on it by \(-1\). The residual
multiple of \(4t_{12}\) can be removed by multiplying by a unit
\(1+at_{12}\), as \(t_{12}^2=4t_{12}\).
Hence the full list, with both rows realised below, is

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
\(p_{12}\) & \(X\) over \(\Lambda\) & underlying group\\
\midrule
0 & \((\Lambda/4)^2\) & \((\mathbb Z/4)^8\)\\
1 & \((\Lambda/(4+2t_{12}))^2\) & \((\mathbb Z/2)^2\oplus(\mathbb Z/4)^4\oplus(\mathbb Z/8)^2\)\\
\bottomrule
\end{tabular}
\end{center}

Indeed multiplication by \(t_{12}\) in the \(t\)-basis has only
one nonzero row, \((1,2,2,4)\). The second relation has Smith
valuations \(1,2,2,3\) on one copy. Both groups have order \(2^{16}\).
The form of the second row alone supplies no arithmetic example.

\subsection{How large can the denominator be?}

At a character put \(z_i=t_i/2\in\{0,1\}\) and write \(z_D\) for the
squarefree monomial. In the algebra of functions on the character cube,
\[
 U=f/4=1+\sum_{D\ne\varnothing}c_D z_D,\qquad
 v_2(c_D)\ge\max(1,|D|-2).
\]
Here \(c_D=2^{|D|-2} f_D\). Evenness follows by Boolean inversion
from the odd values of \(U\). Write \(U^{-1}=\sum_D d_D z_D\).
The least \(a\) with \(2^a/f\in\Lambda\) is exactly
\[
 a=2+\max_D\bigl(|D|-v_2(d_D)\bigr),                            \tag{EF5}
\]
including \(d_\varnothing=1\) and putting \(v_2(0)=+\infty\).
This is the logarithm to base two of the exponent by (EF3).

Expand \(U^{-1}\) as a convergent geometric series in \(U-1\).
Group terms by the set of \emph{distinct} nonconstant monomials used,
say \(z_{S_i}\) for \(1\le i\le k\), with union \(D\).
For multiplicities \(j_i\ge1\) of sum \(n\), their contribution is
\[
 (-1)^n\frac{n!}{\prod j_i!}\prod c_{S_i}^{j_i}.
\]
It has valuation at least
\(\sum v_2(c_{S_i})+v_2(n!)\), since \(v_2(j_i!)\le j_i-1\).
Subtracting this bound from \(|D|\) gives at most
\(\min(2k,r-k)-v_2(k!)\). Indeed \(|S_i|-v_2(c_{S_i})\le2\)
and each nonzero coefficient costs at least one.
This proves the upper bound in (EF2).

If every \(c_{S_i}\) has valuation one, the sum for this fixed set
has valuation \emph{exactly} \(k+v_2(k!)\). Divide by the term at
\(n=k\). For \(n\ge k+2\) all terms are even. At \(n=k+1\)
the ratio after summation is
\(-(k+1)\sum_i c_{S_i}/2\), even because either \(k+1\) is even
or there are an even number of odd summands.

For \(D_r>0\) let \(r_0\) be the smallest dimension giving the
same maximum. An optimising \(k\) there must have
\(r_0=3k\) or \(3k-1\). If \(r_0>3k\) the same \(k\) worked one
dimension earlier. If \(r_0\le3k-2\), \(k-1\) worked there too.
In particular \(k\) is unique. Partition these \(r_0\) directions
into triples, with a final pair in the second case. Set precisely
the corresponding bits in (EF4) to one, with all other pair and triple
bits zero. Consider \(d_{[r_0]}\) on this face. Equality in the bound
requires \(k\) distinct terms, all of valuation one, of sizes at most
three. Covering the face requires all triples, or triples and one
pair, with at most one repeated index in the all-triples case.
The prescribed bits leave exactly the chosen partition. Its
contribution has the exact valuation just proved and cannot cancel.
Thus (EF5) attains (EF2) already on this face. Extra directions
preserve the lower bound by specialisation.

Abstractly, one can take
\[
 f=4+\sum_{\text{chosen triples }D} t_D+
           2\sum_{\text{chosen pairs }D}t_D .
\]
Each character value is \(4\bmod8\). The module in (EF3) even carries
a perfect alternating pairing, the identity coefficient of
\((v_1w_2-v_2w_1)/f\bmod\Lambda\). Pair against all translates
of the coordinate vectors to see nondegeneracy. The arithmetic
argument will prescribe (EF4). It does not require this particular
lift of those bits.

\subsection{Recovering the bits on three auxiliary faces}

Take two more independent directions \(b,c\) and temporarily enlarge
the field by both square roots. Index its four parallel faces by
\(a=1,b,c,bc\) and put
\[
 T_a(I)=T^{(a\prod_{i\in I}u_i)}.
\]
Assume all first failures are finite, equal to two on the face
\(a=1\) and at least three on the other three. On these last faces
let \(B_a(I)\) be the third pairing bit of \(T_a(I)\), so it is one
exactly at first failure three. Write
\(\partial_D B=\sum_{I\subseteq D} B(I)\) in \(\mathbb F_2\).

Use one generator of the relation (EF3) over the enlarged field.
Its four specialisations are \(f^a=\sum f^a_D t_D\).
For \(a\ne1\), the evaluation of \(f^a/8\) modulo two is \(B_a\).
Taking the integral alternating difference at indices \(D\)
before reduction gives
\[
 \partial_D B_a =
  \begin{cases}
     f^a_D/2\bmod 2 & |D|=2,\\
     f^a_D\bmod 2   & |D|=3 .
  \end{cases}
\]
In fact the integral difference is \(2^{|D|}f^a_D/8\).
The three-index coefficients of all four faces agree modulo two,
since specialisation substitutes zero or two. For a pair \(D\),
\(f^1_D-f^b_D-f^c_D+f^{bc}_D\) is a multiple of four by the
same substitution. All four pair coefficients are even. Therefore
the required bits over the \emph{original} field are
\[
 \boxed{\quad q_{ijk}=\partial_{ijk}B_b,\qquad
 p_{ij}=\partial_{ij}(B_b+B_c+B_{bc}).\quad}                    \tag{EF6}
\]
A single change of face would leave an error at the precision
needed for the pair. Two changes remove it. Only rational pairings
occur on the right.

\subsection{Realising the bits by twists}

\begin{proposition}[Simultaneous prescription of pairs and triples]\label{th:pairtriple}
For any fixed \(r\) and any word in the \(\binom r2+\binom r3\)
bits (EF4), there exist fixed \(b,c\) and disjoint new blocks
\(u_1,\ldots,u_r\) satisfying the hypotheses of (EF6) and giving that
word. For every sufficiently large fixed even block size the new
blocks have positive lower proportion in product order.
\end{proposition}

\paragraph{Proof.}
We specify the distribution input in detail since the three
auxiliary twists have the \emph{same} residual plane \(S\). Treating
their pairings as independent would give an invalid proof.

\subsubsection{The weighted input}

We use the estimate on one subset (\xref{IV}{th:uniformcube})
with fixed initial twists of \(A\). At height \(t\ge2\), take
a nonempty active block set \(I\) with \(|I|\le t\le s|I|\)
and \(s\) primes per block. The following sign has mean \(o(1)\)
against a bounded product of weights each omitting a block of \(I\),
and against additional individual prime weights.

\begin{itemize}
\item Take an \emph{odd} number of fixed admissible twists, each further
  twisted by the product on \(I\). Take the sign of the sum of their
  height-\(t\) bits, extended by zero unless each plane survives
  through \(t\).
\item All primes in the fixed twists are excluded from the variables.
  We may also exclude any fixed finite set.

\end{itemize}
To check this version, place the fixed twisting primes, including
19417, in the excluded set \(D\) of
Theorem H, ``What the induction keeps'' (\xref{IV}{th:secondpair}).
Use its list at \(d=0\). This allows products of primes in \(D\) as
fixed twists, with common coordinate sum the identity on \(S\).
The earlier history is exactly zero on the listed planes. A common
translation by the nonzero alternating form on \(S\) reverses this
character because the list has odd size. Thus the
box estimate of P14 (\xref{IV}{sup:fixedcount})
applies. Choose \(t\) active primes meeting the blocks of \(I\)
and including the largest prime of this subset. Each single-prime
weight omits another active prime. Freezing the outside primes,
imposing order intervals and summing over the product cutoff are
exactly the steps of the one-subset estimate. No uniformity in a
growing \(s\) is used. At height one we only use fixed first-form
labels and their prime densities.

\subsubsection{Choosing the two extra directions}

Use two blocks of four primes for \(b,c\). Require zero first bits
on the two singles, hence also the product, since \(T\) has first bit
zero and changes are additive. These singles have positive limiting
joint probability by the fixed first colours of the primes.
Require first failure three at \(T^{(b)},T^{(c)},T^{(bc)}\).
This still has positive limiting probability. For the pair first
impose third bit one on survival and then second bit zero, using
the identity (CU4) of the cube law (\xref{IV}{th:uniformcube})
in this order to remove the two tests with a factor \(1/4\).
The singleton requirements each omit a block of the pair.
Repeat on the singles, with the first-bit indicators retained
as individual prime weights after binary Fourier expansion.
This gives a factor \(4^{-3}\) conditional on the first bits.
Fix one such \(b,c\).

\subsubsection{Keeping the second pairings constant}

Let the \(r\) new blocks vary outside the fixed support. For each
\(a=b,c,bc\) take the fixed variety
\(R_a=\operatorname{Res}_{\mathbb Q(\sqrt a)/\mathbb Q}T_{\mathbb Q(\sqrt a)}\).
For each block separately require zero \emph{change} on twisting by it
in the first forms of \(T,R_b,R_c,R_{bc}\).
These are additive conditions with values in a fixed binary space
of dimension \(L\le1+3\binom42=19\). Indeed the fixed Selmer
dimensions are two and four by
(CU2) in the cube argument (\xref{IV}{th:cubediff})
at height two. The additivity proof there uses
\href{https://arxiv.org/pdf/2309.02374\#page=10}{Morgan, Proposition 3.3}
with the coboundary adjustment at the fixed admissible bad primes.
In particular each single-prime vector is a fixed Frobenius label.
This use of the restriction of scalars concerns only \emph{first} forms.
There is no assertion that higher forms are determined by prime labels.

For fixed even \(s\) the \(r\) zero sums have limiting probability
at least \(2^{-Lr}\). To see this, the labels in finitely many
prime positions have the limiting product law of their Chebotarev
frequencies. One can use the small-prime boxes in the one-subset
estimate, applying the fixed-set prime number theorem in each
interval and at the final cutoff, then letting the interval ratio
tend to one. For a single block with label law \(\mu\), Fourier
inversion gives \(2^{-L}\sum_\xi \widehat\mu(\xi)^s\ge2^{-L}\).
In subsequent averages the zero-sum indicators are finite sums of
products of single-prime weights.

All first bits on all four faces now vanish by additivity, since
they vanish at the four origins. For every \(I\) and \(a\ne1\),
the first form on the twist of \(R_a\) is
\[
 \pi_a^*\big(B_2(T_1(I))+B_2(T_a(I))\big).
\]
Here bits stand for forms on \(S\). This is exactly the quadratic
comparison (CU2) at height two. The coordinate sum \(\pi_a\) is
surjective and unchanged under the residual identifications.
The form is unchanged from the origin. Consequently the two bits
add to one. It suffices to force \(B_2(T_1(I))=1\) for the
\(m=r+\binom r2\) singles and pairs. The quadratic law on the
first face then gives this value everywhere and zero on the
other faces. This application of the law uses a translated origin
with first bit zero, as is also immediate by taking one difference
and applying additivity to a first form.

The \(m\) conditions cost a factor \(2^{-m}\). Remove the pairs
before the singles by the weighted estimate at height two.
At each removal the history indicator is automatic under the
retained first-form constraints. All other second-bit conditions
omit a block of the current subset. We have reached the required
survival on the three auxiliary faces, without assuming that any
of their nonempty vertices have finite first failure yet.

\subsubsection{Prescribing (EF6) and ensuring finite first failure}

Keep these constraints. Put \(M=\binom r2+\binom r3\).
Every nonconstant Fourier character of the \(M\) requested bits
has negligible average with the constraints. To see this, expand
the differences on the right of (EF6).

\begin{itemize}
\item If a triple is selected, take this triple as \(I\). Its full
  vertex contributes exactly the third sign on the \(b\)-face.
  Every other factor, including all second-bit conditions, omits
  a block of \(I\), apart from the individual prime weights.
\item Otherwise take any selected pair as \(I\). Its full vertex
  contributes the product of the three third signs. On the fixed
  first-form conditions, survival through three on these three
  planes is \emph{equivalent} to the one second-bit condition on \(I\).
  Absorb that condition into the zero extension of the joint sign.
  All remaining subset conditions omit a block of \(I\).

\end{itemize}
In the triple case the zero extension is legitimate since the
pair and singleton conditions imply the entire quadratic law.
In either case signs off their defining histories can be set to
zero. We use the weighted input at \(t=3\) on one or three twists.
It follows by Fourier inversion that the limiting lower proportion
for any word together with these conditions is at least
\[
                         \eta=2^{-19r-m-M}.                    \tag{EF7}
\]
The right sides of (EF6) are defined on this event. We still need the
integral relation over the enlarged field in order to read them as
coefficients.

Choose \(H\ge3\) so large that \(3(2^r-1)2^{-(H-1)}<\eta\)
and use any fixed even \(s\ge H\). For any one nonempty \(I\)
and any fixed \(a\ne1\), the \emph{unconditional} upper proportion
of survival through \(H+1\) on \(T_a(I)\) is at most \(2^{-(H-1)}\).
Indeed test the vanishing bits at heights \(H,H-1,\ldots,2\),
leaving the first survival indicator bounded by one. Here treat
all \(s|I|\) prime positions of \(I\) as \emph{one block}, with the
outside positions frozen and then summed as in the one-subset
estimate. No omitted-block weights from the prescription are kept.
This is why the estimate also works for \(|I|>t\).
A union bound leaves positive lower proportion with all first
failures finite. The auxiliary origins were fixed at height three.
Now (EF3) and (EF6) apply. The selected \(u_i\) give the desired field
without adjoining \(\sqrt b,\sqrt c\). Finitely many previously
used primes can be excluded at each repetition, giving infinitely
many fields. This proves the proposition and, by the partition
argument, the theorem. \(\square\)

\subsection{What is determined}

The auxiliary search is by finite tests. One can enumerate disjoint
blocks for \(b,c\) until their three first failures are three, then
enumerate new blocks, testing the rational faces through \(H\)
and (EF6). The proof gives termination for the indicated block sizes.
It gives no small search bound. In particular the exponent-eight
biquadratic row is an arithmetic existence result, with no numerical
biquadratic radicands certified here. The rational group orders alone
do not select even that row. In higher degree (EF3) gives a full module
test, while the prescription controls specified low coefficients.
Section~\ref{sec:properfields} treats the two lifts above the regular
proper-subfield diagram. Realisation of arbitrary lifts remains open.

For a totally real multiquadratic field outside the local hypotheses,
(EF1) still gives rank zero, finiteness and the general bound \(2^{r+2}\)
from the sum of signed restriction--trace operators. To use (EF3) one
must justify descent of the local conditions. Extra invariant Selmer
classes need not be accounted for by the rational twists by formal
isogeny arguments alone. The \hyperref[th:maxsha]{transposition construction}
attains this larger bound in every degree.

\subsection{Replay}

From the extracted archive run

\begin{verbatim}
python3 replay/check_pairing_cubes.py
python3 replay/check_equal_four.py
\end{verbatim}

The first checker includes the rational input at 19417. The second
tests the two integral biquadratic actions, inverse denominators,
the character specialisations in (EF6) and the finite binary changes
of coordinates used in the prescription. Its variable cubes are
formal. The arithmetic existence argument uses Theorem H and P14,
independently of these finite algebra tests.

\section{Sharp exponent bounds and Galois actions}\label{sec:sha-actions}

Let \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\),
\(T=A^{(19417)}\), \(V=T[2]\), and write
\(X(B/K)=\Sha(B/K)[2^\infty]\). The 19417 calculation (\xref{IV}{th:primebits})
and the lifting rule (\xref{IV}{sec:cubes})
give rank zero and \(X(T/\mathbb Q)=(\mathbb Z/4)^2\).
The residual image is \(S_3\) with quadratic subfield
\(\mathbb Q(\sqrt{-431})\).

\begin{theorem}[Maximum over all totally real multiquadratic fields]\label{th:maxsha}
Let \(n=2^r\), \(r\ge1\). Among totally real multiquadratic fields
\(F/\mathbb Q\) of degree \(n\) for which \emph{every} rational
character twist \(T^\chi\) has rank zero and
\[
                       X(T^\chi/\mathbb Q)=(\mathbb Z/4)^2,
                                                                  \tag{GA1}
\]
the maximum exponent of \(X=X(T/F)\) is \(4n\).
Infinitely many such fields attain it, with \(T(F)\) of rank zero.
One can attain the maximum with
\[
             nX\simeq\bigoplus_{\chi}(\mathbb Z/4)(\chi)^2       \tag{GA2}
\]
over \(\Lambda=\mathbb Z_2[G]\), \(G=\operatorname{Gal}(F/\mathbb Q)\).
Here \(g\) acts by \(\chi(g)\) on the indicated summand.
In particular exactly \(2n\) cyclic factors have order \(4n\)
and every other factor is killed by \(n\).
\end{theorem}

The type of prime matters. Over biquadratic fields made solely
from the admissible primes of the cube argument (\xref{IV}{sec:cubes}),
the maximum is eight. Both integral modules there, and the sharp
bound in every degree in that family, are proved in
\hyperref[th:equalfour]{the equal-four calculation}. Here we first
introduce \emph{transposition} primes. They move the rational Selmer
planes. Three-cycle primes then control the lifting pairings without
moving those planes. Below we give a biquadratic construction with
\(X=(\mathbb Z/16)^8\) and compute the two integral actions.

\subsection{The last doubling is a sum of exterior squares}

The character decomposition gives rank zero under (GA1).
Proposition~\ref{prop:degreeimage} gives finiteness of \(X\)
and the bound \(4nX=0\). No intermediate field has rational
two-torsion since \(F\) is disjoint from the residual field.
Keep the notation \(i_\chi,t_\chi\) for signed restriction and trace.

Put \(S_\chi=\operatorname{Sel}_2(T^\chi/\mathbb Q)\subset H^1(\mathbb Q,V)\).
These are planes. Restriction embeds their span in \(X[2]\) by
inflation--restriction and Kummer. Let \(\omega_\chi\) be the unique
nonzero element of \(\bigwedge^2 S_\chi\). Then
\[
 \exp X=4n\quad\Longleftrightarrow\quad
 \sum_\chi\omega_\chi\ne0
       \quad\text{in }\bigwedge^2\Big(\sum_\chi S_\chi\Big).     \tag{GA3}
\]
Indeed \(x\in X\) induces a binary functional \(l_x\) on this span
by pairing against restriction. Every functional occurs by
perfectness. For \(x,y\in X\),
\[
  \langle 2nx,y\rangle =
       \tfrac12\sum_\chi (l_x\wedge l_y)(\omega_\chi)
                      \quad\text{in }\mathbb Q_2/\mathbb Z_2 .
\]
On each rational \((\mathbb Z/4)^2\) take symplectic generators
with pairing \(1/4\). Pairing their doubles with a trace reads
its two coefficients modulo two in reversed order, proving the
identity. Decomposable functionals separate bivectors.

For independent planes Proposition~\ref{prop:degreeimage} gives
(GA2). The individual signed images need not exhaust the signed
invariants. The descent of the local conditions in (CU10) used
the restrictions on ramification there.

\subsection{Constructing independently moving planes}

We give the local argument because the graph here concerns Kummer
conditions of twists. The graph for raised newforms uses different
local lines.

\subsubsection{A matrix for switching the Kummer conditions}

Fix the original bad places of \(T\), two and infinity as
\(\Sigma_0\). At a fresh good odd prime with transposition
Frobenius, \(H^1(\mathbb Q_p,V)\) is a hyperbolic plane for the
canonical quadratic form. Its two isotropic lines are the
unramified line \(L_p\) and a unique transverse line \(M_p\).
Every ramified quadratic twist selects \(M_p\), regardless of
the unit part. Every unramified twist selects \(L_p\).
These facts use \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v178-n1-p05-p.pdf\#page=17}{Klagsbrun--Mazur--Rubin, Lemma 3.7, Lemmas 5.2 and 5.4 and the proof of Proposition 5.9}.

Here \(p\) denotes the \emph{place}, their coefficient prime is two
and their local fixed dimension is one. The common quadratic form,
including at the unchanged places, permits arbitrary switches of
these lines as Selmer structures before any global twist is chosen.

Choose two auxiliary transposition primes \(R_1,R_2\) with
unramified evaluations dual to a basis \(a_1,a_2\) of
\(\operatorname{Sel}_2(T/\mathbb Q)\). We use
\href{https://arxiv.org/pdf/0904.3709\#page=9}{Mazur--Rubin, Lemma 3.5}
and Chebotarev throughout. For a finite independent list of
classes and a fixed transposition \(\sigma\), their evaluations in
\(V/(\sigma-1)V=\mathbb F_2\) can be assigned arbitrarily while
retaining the action of \(\sigma\) on any fixed finite abelian
extension. Only finitely many cocycle fields are needed at each
choice. We exclude previously used and ramified primes.

Switch both roots \(R_i\) to \(M_{R_i}\), leaving the old places
unchanged. This Selmer group is zero. Pairing with \(a_i\) by
global reciprocity kills the ramified coordinate at \(R_i\).
The remaining class belongs to the original plane and vanishes
at both roots. For any further transposition prime \(q\), switching
also at \(q\) now gives dimension one. It is at most one by
localisation modulo \(L_q\), and odd by
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v178-n1-p05-p.pdf\#page=9}{Klagsbrun--Mazur--Rubin, Theorem 3.9}
since one Lagrangian line changed transversely. Denote the
nonzero class by \(a_q\). It is ramified at \(q\).

Index the roots by \(1,2\). At each vertex take the local line
of the zero Selmer structure as the first coordinate and the other
isotropic line as the second. The classes \(a_v\) have second
coordinates the standard basis vectors. They form a basis after
relaxing precisely these places, since the kernel of all second
coordinates is zero. Their first coordinates form a symmetric
matrix \(M\) by reciprocity. Its diagonal and the entire root
corner vanish. Restoring both roots to \(L\) and switching the
other vertices in a set \(U\) to \(M_q\) therefore gives
\[
 \left\{\sum_{v\in J} z_v a_v : z\in\ker M[J]\right\},
                   \qquad J=\{1,2\}\cup U.                     \tag{GA4}
\]
Every prescribed adjacency matrix with these zero entries occurs.
At a new \(q\), evaluation of the existing independent classes
specifies all off-diagonal entries in its row. Reciprocity fills
the column.

Choose the nonroot primes to be \(1\bmod8\), nonsquares modulo
431 and squares at the other original odd primes, and pairwise
quadratic residues. The labels at 431 ensure transposition
Frobenius since the sign field is \(\mathbb Q(\sqrt{-431})\).
They are compatible with all the evaluations above. Indeed first
choose a residue class by the Chinese remainder theorem, lift its
cyclotomic automorphism to the compositum with the residual
field, and then use Lemma 3.5. The intersection with the abelian
field is exactly the sign field when that field is included.
Quadratic reciprocity gives both directions at earlier nonroots.
An even block product is thus locally square at \(\Sigma_0\)
and at all nonroots outside the block. The root primes themselves
are never twisting primes.

\subsubsection{Two trees and a Boolean incidence matrix}

For each root \(j=1,2\) put \(v_{j,\varnothing}=j\).
For each nonempty \(D\subseteq[r]\) add two vertices
\(w_{j,D},v_{j,D}\) to block \(\max D\). Insert just the edges
\[
       v_{j,D\setminus\{\max D\}}\ \text{---}\ w_{j,D}\
                            \text{---}\ v_{j,D}.
\]
Block \(i\) has \(2^{i+1}\) primes. Let \(d_i\) be their product.
For the twist by \(d_I=\prod_{i\in I}d_i\), (GA4) retains the
roots and exactly the blocks in \(I\). Every \(w\)-coordinate
vanishes, by working backwards from the last generation.
The row at \(w_{j,D}\) copies its parent's \(v\)-coordinate to
\(v_{j,D}\), with an absent parent contributing zero. Thus
\[
  S_I=\langle y_{1,I},y_{2,I}\rangle,\qquad
               y_{j,I}=\sum_{D\subseteq I}a_{v_{j,D}} .         \tag{GA5}
\]
The subset incidence matrix is unitriangular. These \(2n\)
vectors are independent, including those of the original plane.

\subsubsection{Setting the orders without changing the planes}

Process the directions \(i=1,\ldots,r\) once. When processing \(i\),
take the current list of \(2^{i-1}\) curves indexed by
\(\max I=i\), including all earlier adjustments. Multiply \(d_i\)
by a fresh product of two three-cycle primes individually locally
square at \(\Sigma_0\), all the graph primes and all earlier
adjustment primes. We can impose first bit zero and second bit
one on every curve in this list by the \emph{same} product.

Indeed all curves are elliptic, their marked two-torsion is \(V\)
with its Weil pairing, and their Selmer planes are still (GA5).
The adjustment is locally square at the indicated places. At the
two new primes \(H^1(\mathbb Q_p,V)=0\), and everywhere else good
unramified conditions are unchanged. The planes are in direct sum,
so their exterior squares are independent. Apply
Theorems G and H (\xref{IV}{sec:secondpair})
with P14 at exactly two primes (\xref{IV}{sup:fixedcount}).
One may include the whole current cube in the list so that all
graph and earlier adjustment primes are in the bad set, and impose
conditions only on the indicated sublist. The first forms are
uniform there and the second forms are uniform given the zero
first forms there. Equivalently apply the two-prime argument to
the sublist with the enlarged fixed set of square labels, as in
P14. Its first commutator fixes every such quadratic label.
The required proportion is \(4^{-2^{i-1}}\) among those products.

No later step changes a completed twist. The empty vertex already
has first failure two. The lifting rule now gives (GA1) at every
vertex. Take \(F\) generated by the square roots of the adjusted
\(d_i\). Disjoint support gives degree \(n\) and positivity gives
total reality. The direct sum in (GA5) proves (GA2). Fresh choices
at the last step give infinitely many fields since the new primes
ramify. This proves the theorem. \(\square\)

\subsection{A complete biquadratic action at the maximum}

\begin{proposition}[Eight cyclic factors of order sixteen]\label{th:bifield}
There are infinitely many biquadratic examples satisfying (GA1) with
the following integral module. On
\(X=\bigoplus_{\alpha,\beta\in\{0,1\}}(\mathbb Z/16)^2_{\alpha\beta}\)
let \(P,Q_0\) be multiplication by \(\alpha,\beta\) respectively,
and let \(J\) exchange each block with its complementary block
\((1-\alpha,1-\beta)\) by the identity on the two coordinates.
For the generators reversing the two square roots, in order,
\[
                     g_1=1-2P,\qquad g_2=1-2Q_0+8J.            \tag{GA6}
\]
Thus even when every cyclic factor has the largest possible order,
the integral action records more than four scalar character actions.
\end{proposition}

\paragraph{Proof.}
Use a smaller graph in (GA4). For each root \(j\) use two pairs
\(w_{j,i},v_{j,i}\) in blocks \(i=1,2\). Join the root to each
\(w_{j,i}\), join each \(w_{j,i}\) to its \(v_{j,i}\), and join
\(v_{j,1}\) to \(v_{j,2}\). These are two disjoint pentagons.
With neither block, either block, or both, the kernel vectors per
component have supports respectively
\[
  \{j\},\quad \{j,v_{j,1}\},\quad \{j,v_{j,2}\},\quad
                    \{j,w_{j,1},v_{j,1},w_{j,2},v_{j,2}\}.
\]
They are independent. Make the same two-prime adjustments as above.
The graph primes of either block split in the other quadratic
field. Denote the two quadratic fields by \(K_1,K_2\), their
third companion by \(K_3\) and their compositum by \(F\).

\paragraph{Traces at the ramified primes.}
At a graph prime the base curve has good reduction. In a ramified
quadratic local extension at odd residue characteristic the norm
of a point reduces to twice its reduction. The formal subgroup is
uniquely two-divisible. Thus trace on local Kummer images modulo
two is zero. On the other hand every local residual class becomes
unramified after restriction, since inertia acts trivially on \(V\)
and its quadratic tame quotient is killed. At an adjustment prime
the residual cohomology vanishes, also after residue degree two.

Consider \(X(T/K_i)\), \(i=1,2\), and also the version twisted by
the other direction. In both cases the rational plane evaluates
injectively at the four graph primes of block \(i\). For the
untwisted plane the two entries per pentagon at \(w_{j,i},v_{j,i}\)
are \((1,0)\) on its own basis vector. For the other twist they
are \((1,1)\), by the edge joining the two \(v\)'s. The other
component has zero entries. Thus the trace on primary two-torsion
to the corresponding rational group is zero. The quadratic
involution fixes all this two-torsion. Restriction identifies it
with the relaxed rational Selmer group allowing both coordinates
at the four graph primes, by the local observations and splitting
at the original places. For the other twist the primes of the
other block split in \(K_i\) as well.

This relaxed group has dimension four. In (GA4) keep both roots
and both blocks in the ambient space for the other twist, but
impose no equations at block \(i\). For each pentagon the rows
at the root and the other pair give the three independent equations
\(w_1+w_2=0,\ j+v_{3-i}=0,\ w_{3-i}+v_i=0\) in five coordinates,
using vertex names for coefficients. In the untwisted case only
the root and block \(i\) are present and the root row kills \(w_i\).
Thus the four independent restrictions from the two rational planes
exhaust the primary two-torsion in both cases. By the degree-two
case of the trace argument (GA2), each of the four intermediate
groups is \((\mathbb Z/8)^4\).

Over \(K_1\) the four rational vectors giving the two-torsion
of \(X(T/K_1)\) have independent evaluations at the places over
the graph primes of block two, by the two columns \((1,0),(1,1)\)
just computed and splitting. The same holds with the indices
reversed. Thus the trace on \(X[2]\) to either group vanishes and
\(G\) fixes \(X[2]\). Descending to \(\mathbb Q\) now relaxes
all eight graph primes. The root rows alone remain, independent
in ten coordinates. Thus \(\dim X[2]=8\), and (GA2) forces
\(X=(\mathbb Z/16)^8\).

We also need the third quadratic field. For either sign of
\(g_1g_2\), the corresponding curve over \(K_3\) has all eight
relaxed rational classes on its two-torsion Selmer space. Indeed
all graph primes ramify in \(K_3\). Locally the twist by the first
direction is square over \(K_3\) there, because the other direction
is already square at primes of the first and conversely.
At the original places both directions split and the adjustment
primes have zero local cohomology. The eight classes thus restrict
into either signed subgroup. As signed trace is onto by duality
with the injective restriction, we obtain
\[
                   X[2]\subseteq (1\pm g_1g_2)X.               \tag{GA7}
\]
This only uses injectivity on global classes and the indicated
inclusion of local conditions.

\paragraph{Recovering the matrices.}
For \(i=1,2\) the two images \((1\pm g_i)X\) are the two
intermediate groups of order \(8^4\) for the corresponding fixed
field, by signed trace. They are disjoint by independence on
two-torsion. Together they equal \(2X\). Via
\(X/8X\simeq2X\), the matrices
\(P_i=(1-g_i)/2\bmod8\) are therefore complementary to
\(1-P_i\) as projections. Indeed the two summands of \(2x\)
are exactly \((1-g_i)x\) and \((1+g_i)x\).
Commutation of the involutions gives \([P_1,P_2]=0\bmod4\).

Choose a basis diagonalising \(P_1=P\) over \(\mathbb Z/8\).
The off-diagonal blocks of \(P_2\) between its two eigenspaces
are multiples of four, so the two diagonal blocks are idempotent.
Diagonalise these too and lift the basis modulo sixteen. We have
\(P_2=Q_0+4B\bmod8\), with \(B\) binary. Idempotence forces
\(B\) to join only opposite \(Q_0\)-values and hence only
complementary labels. Each common block has rank two. Indeed the
four operators \((1\pm g_1)(1\pm g_2)\) are four times the
respective common coordinate projections modulo sixteen, with
images \((\mathbb Z/4)^2\) by (GA2).

Now \(g_1g_2\) is the diagonal sign of \(\alpha+\beta\) plus
\(8B\). On the half where the diagonal term of \(1\pm g_1g_2\)
is zero, (GA7) requires \(B\) to be invertible. This applies to
both halves. Finally identify the perfect pairing with a unimodular
alternating matrix modulo sixteen. Each \(P_i\) is self-adjoint
modulo eight since \(g_i\) is its own inverse. The reduction of
the pairing is therefore orthogonal between the four blocks and
symplectic on each. In the off-diagonal equation for \(P_2\)
between opposite \(P\)-values the pairing matrix is block diagonal
for \(P\) modulo eight. Dividing by four shows that the two maps
of \(B\) between complementary blocks are adjoints modulo two.
In dimension two over \(\mathbb F_2\) every invertible map is
symplectic, so these maps are inverses. Change bases within blocks
to make both maps identities. This gives (GA6). \(\square\)

\subsubsection{A numerical pair of pentagons before the last adjustments}

There is a concrete starting field for this construction. In cyclic
order the two pentagons are
\[
 (73,4649,24793,14427977,595097),\qquad
 (239,16033,90617,46439297,3278129).
\]
In each cycle the first vertex is the root, the next two belong
to block one and the last two to block two. The products are
\[
 d_1=167460775984153177,\qquad d_2=1307088154233503120719119697.
\]
Both split at \(2,73,239,431,19417\) and at the four graph
primes of the opposite block. Only splitting of each \emph{product}
is needed. Here the two roots are already ramified on \(T\).
The zero structure is obtained by starting on \(E\) with both
roots unramified, then switching both to their transverse lines
to get the plane of \(T\).

For a direct certificate take \(\theta^3-\theta-8=0\) and the
division root \(\alpha=(3\theta^2+7\theta)/8\) of \(E\).
The checker \texttt{check\_\allowbreak{}equal\_\allowbreak{}four.py}
gives the ten cubic classes \(Z_q\) in the power basis, each
of norm \(q^4\), valuations two and one above \(q\) in order of
residue degree, with all dyadic units \(1\bmod4\). These satisfy
the strict dyadic condition. The derivative
\(3\alpha^2-3\alpha/2-17/2\) is a square at the linear prime
modulo \(q\). Thus the split line is the transverse Kummer line
by the 431 twist argument (\xref{IV}{cor:graphsha}).
At the quadratic prime over \(q\), read the nonsquare bit of
\(Z_p/q^{[p=q]}\). The entire matrix is the indicated adjacency
matrix, including zero diagonals, by the
local coordinate calculation~(\xref{III}{th:selmerline}).
At 431 use the unramified condition, and at 19417 local cohomology
vanishes. Thus each kernel supplies two independent Selmer classes
by ramification, with the same four supports per component as above.

For \(m=d_1,d_2,d_1d_2\), PARI/GP 2.15.4
\href{https://pari.math.u-bordeaux.fr/dochtml/html/Elliptic\_curves.html\#ellrank}{ellrank}
on \(E^{(-17447\cdot19417m)}\) gives second and third entries
\(2,0\). There is no rational two-torsion. Hence each plane is
the entire two-Selmer group and all its classes lift to four-Selmer.
The bit at the next stage is \emph{uncomputed} for these three curves.
If all three second bits are one, this field itself gives (GA6).
In all cases the two-prime adjustments prove existence, with the
same planes. The computation alone asserts neither rank zero nor
exponent sixteen for this starting field.

\subsection{The extra invariant classes and the order in every degree}

\begin{proposition}[Signed descent with transposition primes]\label{th:signedfield}
Use the construction above, or any even graph blocks satisfying
the same local splitting conditions and (GA1). Write \(c_i\) for the
number of transposition primes in block \(i\), with the three-cycle
adjustments excluded. For \(H\subset G\), a sign \(\eta\) of \(H\)
and a choice of extension \(\chi\) to \(G\), let \(K=F^H\) and
give \(X\) the action twisted by \(\chi\), denoted by \(X(\chi)\).
There is an exact sequence of \(\mathbb Z_2[G/H]\)-modules
\[
 0\longrightarrow X(T^\chi/K)
  \longrightarrow X(\chi)^H
  \longrightarrow
     \bigoplus_{i:\,g_i\in H}\mathbb F_2[G/H]^{c_i}
  \longrightarrow0 .                                          \tag{GA8}
\]
Here \(g_i\) reverses just the \(i\)-th square root. In particular
\[
 \log_2 |X|=4n+\frac n2\sum_i c_i .                             \tag{GA9}
\]
For the two trees this is \(2n(n+1)\). After the \(2n\) largest
cyclic factors, the remaining group has binary length
\(2n(n-1-r)\) and exponent dividing \(n\). For the two pentagons
(GA9) gives \(32\), accounting for precisely the eight factors of
order sixteen found above.

The order comparison is a two-primary version of
\href{https://arxiv.org/pdf/math/9804163\#page=8}{González-Avilés, Theorem 4.4 and Corollary 4.6}.
His hypotheses (A) and (B) hold here by odd torsion at rank zero
and negative discriminant. His paper also assumes full finiteness
of the Tate--Shafarevich groups. We prove the required primary
statement directly, retaining the permutation modules.
\end{proposition}

\paragraph{Proof.}
Put \(B=T^\chi\) over \(K\). As \(B(F)\) is finite of odd order,
inflation--restriction identifies the primary part of \(H^1(K,B)\)
with the primary invariants over \(F\). Under this identification
\(X(\chi)^H\) allows exactly the local classes killed over \(F\).
All local conditions at the old bad places, infinity and two
descend because they split. At three-cycle primes the local
primary cohomology vanishes. At good odd unramified places use
the unramified Kummer condition, detected on unchanged inertia.

At a graph prime of block \(i\) the decomposition group in \(F\)
is exactly \(\langle g_i\rangle\) by pairwise splitting. If
\(g_i\notin H\), the local step above \(K\) is trivial. Otherwise
the prime splits completely in \(K\), and above each such place
the local extension is ramified quadratic. The kernel of restriction
on local Weil--Châtelet classes has order two. For the untwisted
good curve it is dual by local Tate duality to points modulo norms.
That quotient has order two since norms contain doubles and reduce
to doubles, and the reduction has precisely one rational nonzero
two-torsion point. Equivalently the kernel is the first cohomology
of the local quadratic group on local points upstairs. Its formal
subgroup has zero cohomology by unique two-divisibility. On the
finite reduction group the action is trivial, giving its two-torsion.
For the ramified twist identify the upstairs points with those of
the good curve and negate the action. The same calculation gives
the reduction group modulo doubles, again of order two. Thus
each contributing prime gives one regular binary summand on its
places in \(K\).

To see why \emph{all} these local classes occur, lift a prescribed
finite tuple killed by two to local \(H^1(K_v,B[2])\), taking
zeros elsewhere. Include into \(B[2^j]\) for large \(j\).
The obstruction to a global lift modulo the local Kummer images
pairs against \(\operatorname{Sel}_{2^j}(B/K)\) by finite
Poitou--Tate duality, in
\href{https://arxiv.org/pdf/2103.08530v3\#page=13}{Morgan--Smith, (3.7)}.
Here the Weil dual has the same Kummer conditions by local Tate
duality. By adjunction the pairing uses the image under
\([2^{j-1}]\) in \(\operatorname{Sel}_2(B/K)\). This is zero
for large \(j\), since \(B(K)\) has rank zero and the primary
group is finite by (GA1) and the intermediate character isogeny.
Thus a global class with precisely the given localisations exists.
It becomes everywhere locally trivial over \(F\). This proves (GA8)
without assuming finiteness of any odd primary group.

Finally over any one quadratic step let \(Y\) denote the primary
group at the top and \(Y_+,Y_-\) the two groups at the base.
The kernel of \(1-g_i\) is the unsigned invariant group and its
image is the restricted copy of \(Y_-\) by trace surjectivity.
Thus \(\log_2|Y|\) is the sum of the two lower logarithms plus
one for every graph place ramifying at this step. This applies
recursively with the other directions fixed to either sign.
Indeed the unused graph primes split in every direction retained,
so a twist at them causes no further local kernel. If the current
degree is \(2^j\), there are \(2^{j-1}c_i\) contributing places
per node and \(n/2^j\) nodes. The leaves each contribute four,
which proves (GA9). \(\square\)

\subsection{Determining the action at higher degree}

There is a finite presentation for each field in the construction
that also records any smaller cyclic factors. It uses more input
than the rational planes. Let \(S\) contain infinity, two, the
bad and ramified primes. Put \(m=4n\), \(W=T[m]\), and use
\(U=\operatorname{Ind}_{G_F}^{G_{\mathbb Q}}W\), with the
commuting regular \(G\)-action. Compute the kernel on
\(H^1(G_{\mathbb Q,S},U)\) of the maps, for \(p\in S\), to
\[
 \bigoplus_{v\mid p} H^1(F_v,W)/
                   \operatorname{Kum}_v(T(F_v)/mT(F_v)).
\]
Keep the regular action in taking this kernel. Shapiro, good
unramified conditions outside \(S\), rank zero and the bound \(m\)
identify it with the whole integral module \(X\). This only
requires a finite Galois quotient. Each cocycle together with
the module action maps into \(U\rtimes\operatorname{Aut}(U)\).
Take the compositum of the resulting bounded-degree Galois
extensions unramified outside \(S\), finite by Hermite--Minkowski
and the local discriminant bounds. Equivalently one can work
with \(W\) over \(F\) and keep the conjugation action on cocycles.
For the two trees one can also read off the generator number
\(\dim X[2]^G=4(n-1)\) from the graph. Every graph prime ramifies
and the relaxed space has two independent root equations on
\(2+4(n-1)\) vertices. By perfectness this is the dimension of
the coinvariants modulo two.

One can also keep just a pairing matrix. Choose classes in this
finite kernel pairing dually with a basis of the relaxed invariant
space, of dimension \(d=4(n-1)\) for the trees. They generate by
Nakayama. For generators \(z_i\) take the alternating matrix
\[
  C_{ij}=\sum_{g\in G}\langle z_i,gz_j\rangle g
        \in m^{-1}\Lambda/\Lambda .
\]
Alternation follows from the trace to each involution's fixed
field as in the admissible case, without local descent. Then
\(X=\Lambda^d/\ker C\) as a module, where the matrix maps
\(\Lambda^d\) to \((m^{-1}\Lambda/\Lambda)^d\).
Indeed the kernel tests pairing against every translate of every
generator. This gives a presentation from finitely many readings
at a specified precision. It need not reduce to a single relation.

The finite presentation is a descent procedure. The top part (GA2),
order and generator number do not by themselves determine the lower
layers. We have no closed list of those layers for arbitrary trees.
For the fields using only three-cycle primes the
\hyperref[th:equivariant]{one-relation description}
provides a different answer, including a complete list at degree four.

\subsection{Checks and scope}

The two programs in Section~\ref{sec:equal-four} check the finite
inputs. The second checks the tree kernels, both pentagons, the signed
maps and the alternating form on (GA6). The checker also
uses the ten cubic classes and three rational descents above. The
final field constructions are by Chebotarev and positive-density
twist selection at each fixed stage. No numerical field has been
certified here at the second pairing on every face. The resulting fields are totally real.
The quadratic twists over the rationals can have squared conductor factors.

\subsection{From proper fields to a coefficient of the relation}

We finish the study of the action by asking when the full module
is determined by its proper quotients. The same coefficient will
enter the distribution of exponents. Set \(E=[1,-1,1,-9,-8]\),
\(T=E^{(-17447\cdot19417)}\), \(X(B/K)=\Sha(B/K)[2^\infty]\)
and \(C_m=\Z/m\). Write \(G=\Gal(F/\Q)\simeq C_2^r\),
\(n=2^r\), \(\Lambda=\Z_2[G]\). Order the independent square
roots defining \(F\), let \(g_i\) change the sign of the \(i\)-th
root alone, and put \(t=\prod_i(1-g_i)\).
We first classify the two possibilities when every proper field
has the regular module. A pairing on three auxiliary faces will
then distinguish them.

\subsubsection{The only ambiguity above a regular proper diagram}

Use the admissible fields and equivariant pairing of Proposition~\ref{th:equivariant}.
Their independent positive radicands are supported on primes
\(p\ne19417\) which are \(1\bmod8\), nonzero squares at
\(431,73,79,239,743\), with \(X^3-X-8\) irreducible modulo \(p\).
We use the following consequences of local descent in that result.

\begin{itemize}
\item When every rational character has finite first failure \(h_\chi\)
  on the common plane, the full module is \((\Lambda/(f))^2\)
  with \(v_2(\chi(f))=h_\chi\). First failure means the height
  of the first nonzero lifting pairing. Height two gives \(C_4^2\).
\item Trace identifies \(H\)-coinvariants with the group over \(F^H\),
  also with a prescribed sign on \(H\) for the corresponding
  twist. Under ordinary trace the relation becomes its projection
  in \(\Z_2[G/H]\). These statements hold for arbitrary
  subgroups by the local argument, or by changing the basis of
  square classes. Explicitly \(F^H\) is generated by the roots of
  products whose index vectors belong to \(H^\perp\).
\end{itemize}

\begin{proposition}[Classification over the regular proper diagram]\label{prop:regularfields}
Assume \(r\ge2\), all \(h_\chi=2\), and every proper intermediate
group is killed by four. Then the relation ideal is either
\((4)\) or \((4+2t)\). They have identical proper signed
specialisations. The actions, pairings, restrictions and traces on
all proper subfields can be identified simultaneously.
\end{proposition}

\begin{proof}
Each proper projection of \(f\) generates the ideal
\((4)\). Indeed its quotient has the order of the regular module
modulo four by the character valuations, and is killed by four.
Write \(f=\sum a_g g\). Project to the quotient by each subgroup
of order two. For every distinct \(g,g'\) this gives
\(a_g+a_{g'}=0\bmod4\) by taking the subgroup generated by
\(g^{-1}g'\). Using three distinct elements forces all coefficients
to be the same even residue. Thus \(f=4V+2\epsilon t\),
\(\epsilon\in\{0,1\}\). The augmentation of \(V\) is odd by the
trivial character, so \(V\) is a unit.

Let \(\omega(g_i)=-1\) for all \(i\). Then
\(t=\sum_g\omega(g)g\), \(Vt=\omega(V)t\) and \(t^2=nt\).
After dividing by \(V\), the nonzero case is \(4+2u t\)
with \(u\) odd. It is associated to \(4+2t\), since
\[
 (4+2t)(1+v t)=4+(2+(4+2n)v)t
\]
and \(v=(u-1)/(2+n)\) is integral. The multiplier has augmentation
one. These ideals differ already modulo four.

For any nontrivial \(H\), a signed projection, given by a character
\(\eta\) of \(H\) extended to \(G\), sends \(t\) to zero unless
\(\eta=\omega|_H\). In the latter case its image is \(|H|\) times
a signed sum of the elements of \(G/H\). Hence \(4+2t\) becomes
four times an integral unit. Indeed the correction to one after
division by four has augmentation zero or \(n/2\), both even.
This includes the non-coordinate quotients. Over the full field
multiplication by \(t\) has image \(\Z_2 t\). The vector
\(t-n\cdot1\) is primitive in \(\ker\omega\) since all its
nonidentity coordinates are odd. Complete it to a basis there,
adjoin \(1\), then add \(n\cdot1\) back to obtain a basis beginning
with \(1,t\).
The two-dimensional block for \(4+2t\) is
\(\left(\begin{smallmatrix}4&0\\2&4+2n\end{smallmatrix}\right)\).
It has Smith valuations 1 and 3. All other entries on the diagonal
are four. Taking two copies gives
\(C_2^2\oplus C_4^{2n-4}\oplus C_8^2\), whereas the ideal
\((4)\) gives \(C_4^{2n}\).

Here is the compatibility with pairings. For either chosen generator
\(f\) of the relation ideal, take module generators \(x,y\) with
equivariant pairing \(1/f\bmod\Lambda\). This normalisation is
possible because the pairing value lifted to \(b\in\Q_2[G]\)
has \(bf\) a unit by the equivariant pairing proof. For nontrivial
\(H\) put \(u_H=\operatorname{pr}_H(f)/4\).
The pairing of the two traces has group-ring value
\(\operatorname{pr}_H(1/f)=1/(4u_H)\) modulo the smaller order.
Indeed its coefficient at \(\bar g\) is
\(\langle x,g\sum_{h\in H}hy\rangle\) by adjunction.
Use \(\operatorname{Tr}_H x,u_H\operatorname{Tr}_H y\) as generators.
Now the value is \(1/4\), and the self terms are zero.
The units project compatibly, so between proper fields trace is
the quotient map in these bases. Restriction is its adjoint,
equivalently the sum over cosets. This proves the claimed
identification of the entire proper diagram.
\end{proof}

\subsubsection{Reading the missing bit one height higher}

Put \(j=r+1\). Adjoin two auxiliary square roots of \(b,c\) in
addition to the \(r\) roots of \(u_i\). Take all \(r+2\) classes
independent and the enlarged field admissible as above. Write
\(u_I=\prod_{i\in I}u_i\). Keep the original face \(a=1\) and
use three other faces \(a=b,c,bc\) of twists \(T^{(a u_I)}\).

\begin{lemma}[The auxiliary pairing test]\label{lem:auxpair}
Suppose all three auxiliary faces survive through height \(j\)
at every vertex and have finite first failures. Then the original
face has first failure two throughout. Its relation ideal is
\((4+2\epsilon t)\), where
\[
 \boxed{\displaystyle
 \epsilon=\sum_{a=b,c,bc}\ \sum_{I\subseteq[r]}
                  B_j(T^{(a u_I)})\quad\text{in }\F_2 .}
\]
Here \(B_j\) is the alternating bit on the common Selmer plane.
No lifting above height two on the original face is assumed.
\end{lemma}

\begin{proof}
We use Theorem~\xref{IV}{th:cubediff}
also with a fixed admissible initial twist. Its proof needs
survival at the origin through the height being tested. The
first bit is affine and vanishes on the three faces, so vanishes
on the entire cube. The second bit has degree at most two and is
supported on the original face. In auxiliary Boolean coordinates
\(z_b,z_c\) it therefore has the form
\((1+z_b)(1+z_c)\) times a constant. That constant is one
by the calculation at \(19417\) in Theorem~\xref{IV}{th:primebits}.

Take one integral relation in the enlarged field. On the four
faces write it as \(f^a=\sum_D f^a_D t_D\), where
\(t_D=\prod_{i\in D}(1-g_i)\). Evaluating a character with negative
indices \(I\) gives \(\sum_{D\subseteq I}2^{|D|}f^a_D\).
On an auxiliary face the values are divisible by \(2^j\), with
quotient modulo two exactly the bit \(B_j\). Therefore by integral
inclusion--exclusion
\[
  2^{j-|D|}\mid f_D^a,\qquad
  f_{[r]}^a/2\bmod2=\sum_{I\subseteq[r]}B_j(T^{(a u_I)}).
\]
In particular every proper coefficient is divisible by four.
The two auxiliary variables take values zero or two, so
\(f_D^1-f_D^b-f_D^c+f_D^{bc}\) is divisible by four for every
\(D\). This gives \(f^1\equiv2\epsilon t\bmod4\).
Its augmentation has valuation two because the trivial character
corresponds to \(T\). The unit calculation above finishes the proof. A single high face would give only a congruence
modulo two.
\end{proof}

\section{Counting the factors of maximal order}\label{sec:multiplicity}

Fix \(T=([1,-1,1,-9,-8]^{(-17447)})^{(19417)}\), with residual
module \(V=T[2]\). Write \(n=2^r\), \(r\ge1\). We consider totally real
multiquadratic \(F/\mathbb Q\) of degree \(n\), with every rational
character twist \(T^\chi\) of rank zero and with two-primary
Tate--Shafarevich group \((\mathbb Z/4)^2\), including the original curve.
Write \(X=\Sha(T/F)[2^\infty]\).

The construction in Section~\ref{sec:sha-actions} gives \(2n\)
cyclic factors of order \(4n\) by using independent Selmer planes.
How many survive when the planes meet?

\begin{theorem}[Multiplicity by contraction]\label{th:sha-multiplicity}
Regard
\(S_\chi=\operatorname{Sel}_2(T^\chi/\mathbb Q)\) as planes in
\(H^1(\mathbb Q,V)\). Put \(U=\sum S_\chi\) and
\(\Omega=\sum_\chi \omega_\chi\in\bigwedge^2 U\), where
\(\omega_\chi\) is the unique nonzero bivector of its plane. Then
\[
  2nX=\operatorname{res}(\operatorname{im}(\Omega^\sharp:U^*\to U)),
  \qquad
  \boxed{\#\{\text{cyclic factors of order }4n\}
                      =\operatorname{rank}_{\mathbb F_2}\Omega^\sharp.}
\]
The maximum is attained precisely when the planes are in direct sum.
\end{theorem}

Indeed \hyperref[sec:sha-actions]{the signed trace calculation}
gives finiteness, \(4nX=0\), injectivity of restriction on \(U\), and
\(\langle 2nx,y\rangle=\tfrac12(l_x\wedge l_y)(\Omega)\).
Here \(l_x\) is pairing against restriction in binary coordinates.
Every functional occurs. Perfectness identifies \(2nx\) with restriction
of \(\Omega^\sharp(l_x)\). Only factors of order \(4n\) contribute to
this image, each once. Its rank is at most \(\dim U\le2n\), and in
the direct sum case the matrix is a sum of disjoint hyperbolic blocks.
This proof uses no graph hypothesis.

\section{The distribution of exponents with fixed rational groups}\label{sec:fieldlaw}

Put \(E=[1,-1,1,-9,-8]\), \(T=E^{(-17447\cdot19417)}\).
Use the family of Section~\ref{sec:equal-four} with \(r\)
labelled disjoint blocks of \emph{any fixed size \(s\ge2\)}. Order the
\(rs\) distinct primes by product at most \(Y\), with any fixed
partition of the increasing positions or all labelled partitions.
Use the admissible primes of Section~\xref{IV}{sec:cubes}
\(\mathcal U_0\) excluding 19417. Thus each prime is one modulo eight,
a nonzero square at \(431,73,79,239,743\), with \(X^3-X-8\)
irreducible. Write \(u_i\) for the block products, \(F\) for the
field of their square roots and \(X=\Sha(T/F)[2^\infty]\).

Let \(\mathcal C\) require the \emph{complete marked rational lifting
history} at every vertex of this cube. The common binary plane
survives the first pairing, the second is nonzero and the next
space is zero. This includes the origin. On a plane these are
exactly the histories with rational rank zero and rational primary
group \(C_4^2\), where \(C_m=\Z/m\). The
calculation at \(19417\) in Theorem~\xref{IV}{th:primebits}
gives the origin. This conditioning does not include Selmer lifts
chosen as actual cocycles, auxiliary twists or proper subfield
modules.

Write \(G=\operatorname{Gal}(F/\Q)\), \(\Lambda=\Z_2[G]\),
\(g_i\) for the sign change of just root \(i\), \(t_i=1-g_i\)
and \(t_I=\prod_{i\in I}t_i\). On \(\mathcal C\) the
integral relation of Proposition~\ref{th:equivariant}
gives \(X=(\Lambda/(f))^2\), with augmentation normalised to four.
For \(f=\sum f_I t_I\) put \(p_{ij}=f_{ij}/2\bmod2\),
\(q_{ijk}=f_{ijk}\bmod2\). These bits do not depend on the generator.

\begin{theorem}[Conditional pair and triple law]\label{th:pairtriplelaw}
Put \(m=r+\binom r2\), \(M=\binom r2+\binom r3\).
For every fixed \(r,s\) as above and every word \(v\),
\[
 \Pr_Y(\mathcal C)\longrightarrow 2^{-r-m},\qquad
 \Pr_Y((p,q)=v\mid\mathcal C)\longrightarrow 2^{-M}.             \tag{F1}
\]
If all primes are individually required to have zero first change,
omit the first factor \(2^{-r}\). The conditional law is unchanged.
\end{theorem}

At degree four the two biquadratic groups of Section~\ref{sec:equal-four}
therefore have probability \(1/2\) each. At degree eight all sixteen
words have probability \(1/16\). There is one further test for
the exponent.

\begin{theorem}[Octic law]\label{th:octiclaw}
For \(r=3\), when \(p=q=0\) the bit
\(h=f_{123}/2\bmod2\) is intrinsic and conditionally fair in the
limit. The following are the full limiting elementary-divisor
distributions on \(\mathcal C\).

\begin{center}\small
\begin{tabular}{@{}cclc@{}}\toprule
Degree & Condition & \(X\) & Probability\\\midrule
4 & \(p=0\) & \(C_4^8\) & \(1/2\)\\
4 & \(p=1\) & \(C_2^2\oplus C_4^4\oplus C_8^2\) & \(1/2\)\\
8 & \(q=1\) & \(C_4^{12}\oplus C_{16}^2\) & \(1/2\)\\
8 & \(q=0,\ p\ne0\) & \(C_2^4\oplus C_4^8\oplus C_8^4\) & \(7/16\)\\
8 & \(q=p=0,\ h=1\) & \(C_2^2\oplus C_4^{12}\oplus C_8^2\) & \(1/32\)\\
8 & \(q=p=0,\ h=0\) & \(C_4^{16}\) & \(1/32\)\\
\bottomrule\end{tabular}\end{center}
\end{theorem}

We now refine the existence result of Section~\ref{sec:equal-four}.
The positive lower proportion there becomes an exact law
for fixed block size. A finite matrix suffices even if an auxiliary
rational twist has positive rank. Also we can choose auxiliary
directions \emph{after} matching the lower data. Partitioning by the
choice will cost no density. This second point is essential even
at degree four.

\subsection{A finite matrix at all the characters}

\begin{lemma}[Two relaxed primes]\label{lem:relaxedmatrix}
On any finite cube of admissible directions, including extra
directions, suppose all rational first bits vanish. There is an
element \(a\in(\Z/64)[G]\), using the enlarged group, with
the following properties.

\begin{itemize}
\item For a rational character \(\chi\) surviving to height \(j\),
  \(2\le j\le4\), \(\chi(a)\) is divisible by \(2^j\) and its
  quotient modulo two is \(B_j(\chi)\).
\item Projecting onto any equal-four face gives an associate of
  its \(f\) modulo 64.
\end{itemize}

No finiteness hypothesis on the other faces is used.
\end{lemma}

\begin{proof}
Use Lemma~\xref{IV}{lem:commonmatrix} with \(h=6\) and
\(T=E^{(-17447\cdot19417)}\). This gives the first assertion
with \(a=L_{12}\). To identify the ideal of this entry we need
the integral description from Section~\ref{sec:equal-four}.

On an equal-four face, the same restriction argument identifies
the projected matrix with that of the smaller field. Its kernel
is \(X[64]\). The dual cokernel presentation (transpose with
group inversion, which fixes every element) therefore presents
\((\Lambda/(f,64))^2\) by the integral action and perfect
Cassels--Tate duality on \(X\). Both standard generators form a
minimal pair, since their reductions give a basis. Any generating
pair of this free rank-two module over \(\Lambda/(f,64)\)
is a basis. Thus every entry is a multiple of \(f\) modulo 64.
At augmentation an off-diagonal entry has valuation two, so the
multiplier is a unit. Take \(a=L_{12}\).
\end{proof}

Write \(a=\sum a_D t_D\). For any face surviving to height \(j\)
throughout, integral Boolean differencing gives
\[
  \partial_D B_j = 2^{|D|-j}a_D\bmod2,\qquad |D|\le j,          \tag{F2}
\]
with the coefficient taken after specialisation to that face.
All required divisions are exact. This recovers the
three-face identities of Section~\ref{sec:equal-four}
and the identity one height higher in the proof of Lemma~\ref{lem:auxpair}
through height four without a tail deletion. It also works
in any binary basis, including directions sharing prime factors.

\subsection{Removing the auxiliary conditions}

\begin{proof}[Proof of Theorem~\ref{th:pairtriplelaw}]
We spell out the two estimates from the existing argument that
we use. In the one-subset estimate in Section~\xref{IV}{sec:cubes}
take a set \(I\) of moving blocks and \(|I|\le j\le s|I|\).
The sign of the sum of the \(j\)-th bits on \emph{an odd list}
of fixed admissible translates twisted by \(u_I\), extended by
zero unless all the listed planes survive through \(j\), has
mean \(o(1)\) against bounded products of weights each omitting
one block of \(I\). Individual prime weights are allowed for
\(j\ge2\). Use the odd-list argument in Section~\ref{sec:equal-four},
which uses the simultaneous translation in Theorem H. For
\(j=4\) the same proof takes four active primes. We also use
the first-pairing change on a fixed restriction of scalars as a
sum of finite prime labels. This is the
coboundary version in Section~\xref{IV}{sec:cubes}
of Morgan \cite[Proposition 3.3]{V-MorganTwist}
at old three-cycle primes. The primes in the fixed translates
are excluded from the moving blocks, a cost \(o(1)\) in product
order by the fixed-prime-factor count.

First signs are additive changes, so testing them on the \(r\)
blocks costs \(2^{-r}\), or one with the individual restriction.
On that event \(B_2\) is a quadratic polynomial by (F2).
The second tests on the singles and pairs are jointly fair by
removing pairs first and singles second with the height-two
estimate, retaining the first labels. For a required bit \(b\)
use half the survival indicator plus \((-1)^b/2\) times the
zero-extended sign. This proves the first assertion of (F1) and
allows any prescribed quadratic with constant one.

Fix a space \(H\) of \(2r+4\) disjoint auxiliary directions
with zero first changes and
\[
                 B_2(T^x)=1+Q(x),\qquad x\in H ,
\]
where the polar form of \(Q\) is nonsingular. The last paragraph
provides it, for instance with \(Q=\sum x_{2i-1}x_{2i}\).
On \(\mathcal C\), the mixed polar terms between \(H\) and
the moving directions are individual-block data. In fact for
each fixed \(x\) the height-two difference at \(x\) is a first
form on the restriction of scalars from \(\Q(\sqrt x)\)
by the quadratic comparison (CU2) of Section~\xref{IV}{sec:cubes}.
Its change is a sum of individual prime labels. We may partition
by these labels before averaging. There are finitely many cells
for fixed \(H,r,s\).

The kernel on \(H\) of all mixed terms has codimension at most
\(r\). On it the polar rank is at least four. Thus we can choose
\(b,c\) in the kernel with
\[
                   Q(b)=Q(c)=Q(b+c)=1 .
\]
Indeed on two symplectic planes one either already has such a
plane or has two hyperbolic planes. In the latter case take
\(b=e_1+f_1,\ c=e_1+e_2+f_2\) in hyperbolic bases.
Choose the first suitable pair in a fixed ordering for each
cell. The three nonzero parallel faces now all survive to three.
Writing \(B^x_j(I)=B_j(T^{x+u_I})\) in additive square-class
notation, (F2) gives
\[
 q_{ijk}=\partial_{ijk} B^b_3,\qquad
 p_{ij}=\partial_{ij}(B^b_3+B^c_3+B^{b+c}_3).                 \tag{F3}
\]
Indeed changing an auxiliary sign changes a triple coefficient
by a multiple of two. The mixed second difference in \(b,c\)
changes a pair coefficient by a multiple of four.

For a nonconstant Fourier character of (F3) with a selected
triple, its full triple vertex gives one third sign. All other
factors omit a block of the triple or are individual prime
weights. In the absence of triples a selected pair gives three
third signs. The second test on this pair is exactly survival
of those three vertices on the retained first and mixed labels.
Absorb it in the zero extension. All other factors again have
the required omissions. The height-three estimate applies even
for \(s=2\). Summing over the finite partition gives \(o(1)\)
before division by \(\Pr_Y(\mathcal C)\), proving (F1).
In particular no choice of auxiliary labels is counted more
often because it admits many planes.
\end{proof}

\subsection{The octic bit missed by the cubic polynomial}

\begin{proof}[Proof of Theorem~\ref{th:octiclaw}]
The issue occurs on
\(\mathcal Z=\mathcal C\cap\{p=q=0\}\). A choice of auxiliary
plane useful for (F3) need not have vanished third forms.
We will find three parallel faces where they do vanish, using
only tests on \emph{proper} subsets of the three moving blocks to
choose the plane. Throughout this proof auxiliary spaces are
fixed before \(Y\) grows.

\subsubsection{Fixed directions and a variable kernel}

Take \(H\) now of dimension 16 with nonsingular polar form as
above, and fix \(x_0\in H\) with \(Q(x_0)=1\).
We can adjoin a fixed space \(V_0\) of \(3l\) more disjoint
directions, for any integer \(l\), so that
\[
 \begin{split}
 B_1&=0,\quad B_2(T^{x+v})=1+Q(x) \quad (x\in H,\ v\in V_0),\\
 B_3(T^{x_0+v})&=B_3(T^{x_0})+
               \sum_{j=1}^l v_{3j-2}v_{3j-1}v_{3j}.
 \end{split}\tag{F4}
\]
For this fixed construction alone take four primes per new
direction. Make all first changes and mixed terms with \(H\)
zero by requiring zero sums of the fixed first-form labels.
These have positive limiting probability, since four independent
copies of a finite label can agree. On the \(x_0\) face require
the second tests zero, then the displayed third polynomial.
Apply the one-subset estimate in decreasing subset size.
At each size remove the third indicator first, leaving its
survival requirement, then remove the second if needed. On
triples, second survival follows from the quadratic law. On
pairs and singles the zero extension includes the second test
at that vertex. The lower tests on smaller subsets and the
individual labels are allowed weights. This gives positive
probability by the triangular relation between polynomial
coefficients and vertex values. The quadratic law gives the
first line throughout.

For a moving tuple in \(\mathcal Z\), kill the three mixed
second polar terms with the moving directions on \(H\oplus V_0\).
On the resulting space, the three functions
\[
            x\longmapsto a_{ij}^{\,x}/2\bmod2,\qquad i<j,
\]
are linear. Here \(a_D^{\,x}\) is the coefficient in the moving
variables after setting the auxiliary character to \(x\).
Indeed the constant is zero by \(p=0\), and terms with two
auxiliary indices cost four. Kill these three functions too.
On the remaining subspace of \(H\) the polar rank is at least
\(16-12=4\). Choose \(b_0,c_0\) there with \(Q\) one on all
three nonzero combinations. In \(V_0\) let \(C_0\) denote
the kernel of the three mixed second terms and \(C\subset C_0\)
the smaller common kernel, of codimension at most six in \(V_0\).
The three cosets
\[
        b_0+C,\quad c_0+C,\quad b_0+c_0+C
\]
all have second bit zero throughout their moving cubes. Their
third polynomials on the moving cube have no pair coefficients,
by the linear tests, and no triple coefficient by \(q=0\).
It remains to kill the constants and three singletons on
each of these cosets.

For each of \(x=b_0,c_0,b_0+c_0\), the constant function in
question is \(v\mapsto B_3(T^{x+v})\) on \(C\). It is cubic
with the same degree-three part as (F4) restricted to \(C\).
This follows from (F2) since terms involving another auxiliary
index disappear modulo two at degree three. The three singleton
functions are
\[
               v\longmapsto a_i^{\,x+v}/4\bmod2 .
\]
They are quadratic with polar forms independent of \(x\).
To see this take a basis of \(C\) and use (F2), now on the
combined surviving face. The coefficients with two directions
of \(C\) and one moving direction are independent modulo two
of translation. Select \(x_*\in H\) with \(Q(x_*)=1\) in the
kernel of the three mixed second terms, using only the lower
labels. Such a choice exists by the rank bound. These polars
may therefore be computed at \(x_*\) on
the larger space \(C_0\), using just that one moving direction.

\subsubsection{Why the three polar forms have large rank}

Here one needs more than positive probability of previous
prescriptions. Conditional on the fixed first and mixed second
labels, the three polars on \(C_0\) are independent uniform
alternating forms in the limit, in the following precise sense.
Use the first-pairing changes described below as their proxies
before imposing \(\mathcal Z\). They agree on \(\mathcal Z\).
We only need the unconditional probability of a low-rank exception
with the first and mixed labels fixed, so we never assume their
law after further conditioning.

Fix a possible \(C_0\) and a basis. For every two basis vectors
\(v,w\), take the restriction of scalars of \(T^{x_*}\) from
the biquadratic field of these directions. The original square
survives through three. By twice applying
the difference identity of Theorem~\xref{IV}{th:cubediff},
the first form on this restriction, pulled back to a pair of
lifts of a basis under coordinate sum, reads
\(\partial_{vw}B_3\) on the square. Its \emph{change} on twisting
by \(u_i\) is precisely the desired polar entry. Indeed on
\(\mathcal Z\) that translated square also survives through
three. The two successive coordinate sums are onto. The
identity needs only independent square classes, as the same
two sum-and-difference isogenies apply to any basis. These
first changes are sums of single-prime labels even off the
survival event.

For clarity, the following verifies the independence assertion
using the nested commutator calculation in Theorem~H (\xref{IV}{th:secondpair}).
Take the joint finite field of the first changes, including
the original plane and the one-direction restrictions for the
mixed labels. Inertia at the distinct fixed primes spans the
translation group dual to \(H\oplus V_0\), since the original
fixed blocks are disjoint. Thus for the chosen basis there are
elements \(\tau_v,\tau_w\) acting trivially on the original
two-torsion and flipping just the indicated coordinates, extending
the basis to all fixed directions. They can be products of
inertias. Choose \(h,h'\) fixing all these roots and the residual
field with arbitrary evaluations on the original plane. The
two vertex inertias and their conjugates give these evaluations
as in the relaxed-prime argument.

On a restriction with permutation module \(V[J]\), the evaluation
of a cocycle \(z\) on \([\tau_w,[\tau_v,h]]\) is
\((\tau_w-1)(\tau_v-1)z(h)\), with \(V=T[2]\).
Here the bracket order is chosen for the indicated left action.
This vanishes on all modules in the list except the selected
two-direction module. There it is the constant vector of value
\((\pi z)(h)\), for coordinate sum \(\pi\).
Commuting once more with \(h'\) kills all the input cocycles
and fixes all quadratic labels. In the cup primitive the change
for \(z,z'\) is
\[
 e((\pi z)(h),(\pi z')(h'))+e((\pi z)(h'),(\pi z')(h)),
\]
using the binary Weil pairing \(e\). This follows by expanding
the coboundary on the last commutator, as both entries act
trivially on the module. It can be made one. Thus this
permutation of the Frobenius elements flips exactly the selected
entry, keeping all the lower labels. The coboundary corrections
at the old places are quadratic labels too. This is the
prime translation argument of Section~\xref{IV}{sup:fixedcount}
at two restriction indices. Chebotarev and the fixed-label product
count give joint uniformity. This works for each cell of the
finite partition by the lower labels defining \(C_0\), which
involves no two-direction labels. Only the \emph{values} of the
lower first-form changes and the quadratic labels are fixed,
not Frobenius elements in a larger field.

For a uniform alternating matrix in dimension \(n\), the expected
kernel size is \(1+(2^n-1)2^{1-n}<3\). Apply this to all seven
nonzero combinations. Restriction to \(C\) loses at most six
more in rank. Consequently except for proportion \(o_l(1)\)
in upper limit as \(Y\to\infty\), every nonzero combination
on \(C\) has rank at least \(l\), even if the last three
linear conditions defining \(C\) depend on the forms. This
estimate also holds on intersecting with \(\mathcal Z\), whose
probability tends to a fixed positive number.

\subsubsection{Finding the faces without revealing the last vertex}

Choose \(v,w\) uniformly in \(C\). On the three translates
\(b=b_0+v,\ c=c_0+w,\ b+c\) test the twelve conditions
just described. Their common zero density is \(2^{-12}+o_l(1)\)
on the high-rank event. For a character using only singleton
conditions the quadratic polar on \(C^2\) has at least one
nonzero block of rank at least \(l\). Indeed if the combinations
on the three faces are \(L,M,N\), its blocks are
\(L+N,N,N,M+N\). The binary quadratic bias bound follows by
squaring the mean and averaging differences.

For any character using a constant condition, the cubic part
has in each group of six coordinates the same nonzero cubic
\[
  \alpha v_1v_2v_3+\beta w_1w_2w_3+
                  \gamma(v_1+w_1)(v_2+w_2)(v_3+w_3).
\]
Its third difference is a nonzero trilinear form. On the full
space the eighth power of the bias is at most \(\theta^l\)
for some absolute \(\theta<1\), by three applications of
Cauchy--Schwarz. Indeed the mean of the third difference sign
factors into \(l\) copies, each nonnegative by averaging the
last variable, and strictly less than one. This ignores arbitrary
terms of degree at most two. The bound on bias loses at most
\(2^{12}\) on \(C^2\), by expanding its indicator into linear
characters. This proves the claimed density. In particular a
suitable pair exists for all sufficiently large \(l\) off the
stated exception.

The construction so far proves coverage. For the actual partition
do \emph{not} condition on the matrices used to prove coverage.
Take the first independent pair \(b,c\) in the entire fixed space
for which the three auxiliary faces have first three bits zero
on every proper subset of the moving indices. These tests are
products of bounded proper-subset weights, with finite expansion
of the earlier failed choices. At the full vertex impose survival
through height four on all three faces. This is equivalent,
on the chosen cell with \(\mathcal C\), to imposing \(\mathcal Z\).
In one direction (F3) gives \(p=q=0\). Conversely first and
second bits extend by degree. On each face the remaining third
difference is \(q\) by (F2). The event \(\mathcal C\) itself
can be tested on proper subsets by degree, retaining the first
tests.

On this event (F2) reads
\[
             h=\partial_{123}(B_4^b+B_4^c+B_4^{b+c}).
\]
Indeed the three auxiliary coefficients are even, and their sum
agrees with the original triple coefficient modulo four. On the
original face the lower coefficients are multiples of four,
so the bit survives a change by a unit. The height-four estimate
applies at the full vertex since \(3\le4\le3s\), with the
survival indicators absorbed into the sign. Thus the imbalance
on the covered set tends to zero for fixed \(l\). Now let \(l\)
increase. Coverage and (F1) prove conditional fairness on
\(\mathcal Z\).

Finally one can normalise the octic relation to
\[
     4+2\sum p_{ij}t_{ij}+c\,t_{123},\qquad 0\le c<4.
\]
Kill linear terms by multiplying by \(1+z t_i\), then adjust
pairs by \(1+z t_{ij}\), then the triple by \(1+z t_{123}\).
In each step the coefficient changes by \(z\) times the
character value with exactly those negative signs, four times
a unit. Earlier coefficients are unchanged. Here \(c\bmod2=q\),
and for \(p=q=0\), \(c/2=h\). The
program \texttt{check\_equal\_four\_law.py}
computes the Smith valuations in all 32 cases using
\(t_I t_J=2^{|I\cap J|}t_{I\cup J}\). It gives the table after
doubling the multiplicities. This does not assign a distribution
to the higher digit of \(c\) in the cases where it makes no
difference to the table.
\end{proof}

\subsection{A random polynomial and its inverse}

The order of limits below is \(Y\to\infty\) for each fixed
\(r,s\), then \(r\to\infty\). We also give the corresponding
statement for a random polynomial model without a prime cutoff.

Use Boolean character coordinates \(z_i=t_i/2\) and
\(U=f/4=1+\sum c_I z_I\), normalised at zero. Thus
\(v_2(c_I)\ge\max(1,|I|-2)\). The model chooses independent
fair bits for the pairs and triples of \((U-1)/2\bmod2\).
A simple version sets
\[
                  U=1+2\sum p_{ij}z_{ij}+2\sum q_{ijk}z_{ijk}.
\]
Allow \emph{any} remaining coefficients and higher digits satisfying
the bounds, even as functions of these bits. The simple version
alone loses the octic exceptional case. We will not assume a
Haar distribution on the higher digits.

Write \(U^{-1}=\sum d_I z_I\), and set
\[
 L_r=\max_I\{|I|-v_2(d_I)\}=\log_2\exp X-2,\qquad
 D_r=\max_{k\ge0}\{\min(2k,r-k)-v_2(k!)\}.
\]
The first formula for \(L_r\) is the definition in the model.
The inverse calculation of Section~\ref{sec:equal-four}
gives the equality for \(X\) and the upper bound \(L_r\le D_r\).
Equivalently the least group-basis valuation of \(1/f\) is
\(-2-L_r\).

\begin{theorem}[Fluctuations at the sharp bound]\label{th:expfluctuations}
Let \(J_r=\mathbf1_{D_r>D_{r-1}}\), with \(D_0=0\). In the
model, uniformly over the allowed remaining digits, the total
variation distance satisfies
\[
     d_{\rm TV}\big(\mathcal L(D_r-L_r),
                       \operatorname{Bernoulli}(J_r/2)\big)=o(1).
                                                                    \tag{F5}
\]
The same conclusion holds for the arithmetic distribution
conditional on \(\mathcal C\), with \(\limsup_{Y\to\infty}\)
on the left before taking \(r\to\infty\).
In particular the probability of attaining the sharp maximum is
\(1-J_r/2+o(1)\). With probability tending to one the exponent
is the maximum or half of it, and
\(\log_2\exp X=2+r/3+O(\log(r+2))\) with that probability.
All fixed positive moments of the deficit differ from \(J_r/2\)
by \(o(1)\). In particular its variance is \(J_r/4+o(1)\).
There is no single limiting maximum probability. In the first
\(R\) dimensions its average tends to \(5/6\).
\end{theorem}

The main issue is cancellation in the parity of partitions into
triples. We give the random exterior-algebra argument in detail.
It uses only the top coefficients of the random polynomial.

\subsection{Random partitions into triples}

For an \(n\)-dimensional binary space \(V\) take a uniform
\(q\in\bigwedge^3 V\). Define \(\gamma_k(q)\in\bigwedge^{3k}V\)
by summing over unordered partitions of each \(3k\)-set into
triples the products of the corresponding \(q\)-coefficients.
Put \(\gamma_0=1\). This is intrinsic. For a sum of decomposable
trivectors take the coefficient of \(t^k\) in the exterior
product of \(1+tq_i\). Splitting a decomposable term in one
slot does not change it since the new terms share two slots.
Expanding into coordinate triples and cancelling repeated terms
proves the assertion. This also proves functoriality under
projection and
\[
  \iota_x\gamma_k(q)=(\iota_x q)\wedge\gamma_{k-1}(q),
                  \qquad x\in V^* .                             \tag{F6}
\]

\begin{lemma}[Random triple partitions]\label{lem:randomtriples}
For any fixed \(d\ge1\), in dimension \(3k+d\) the probability
that \(\gamma_k=0\) tends to zero. In dimension \(3k\) the
single bit tends to a fair bit.
\end{lemma}

\begin{proof}
Let \(T_{k,d}\) denote the vanishing probability. Expose one
new variable \(v\), writing \(q=q'+v\wedge B\) with
\(B\) an independent uniform bivector on \(V/\langle v\rangle\)
in a chosen splitting. Then
\[
 \gamma_k(q)=\gamma_k(q')+v\wedge B\wedge\gamma_{k-1}(q').
\]
If \(\gamma_{k-1}(q')\ne0\), the map on \(B\) has rank at
least \(\binom{d+2}2\), by taking pairs complementary to one
nonzero coordinate and projecting to its extensions. Hence
\[
 T_{k,d}\le T_{k-1,d+2}+2^{-\binom{d+2}2}
          \le\sum_{j\ge0}2^{-\binom{d+2+2j}2}.                 \tag{F7}
\]
This handles large slack. To get a limit of zero at *fixed*
positive slack we prove
\[
                T_{k,d}\le T_{k-1,d+3}+o_k(1).                 \tag{F8}
\]

Use the dual \(\phi\in\bigwedge^{d+3}V^*\) of
\(\gamma_{k-1}(q)\) in the volume pairing. On \(\gamma_k=0\),
(F6) implies that every contraction of \(\phi\) down to degree
two belongs to
\[
       K=\ker(\bigwedge^2 V^*\longrightarrow V,\ z\mapsto\iota_z q).
\]
Indeed contract \(\phi\) by \(\iota_xq\) and test against all
remaining arguments. We need the following two facts.

\begin{itemize}
\item For any fixed \(b\), with probability tending to one, all
  subspaces \(U\subset V^*\) of dimension \(a\le b\) satisfy
  \(\dim K_U\le a\), where \(K_U=K\cap\bigwedge^2 U\).
  The number with equality is bounded in probability. For a
  fixed \(U\) and a fixed \(h\)-space of bivectors in it, the
  \(n-a\) outside coordinates give \(h(n-a)\) independent
  conditions. The number of choices of \(U\) is at most
  \(C_b2^{a(n-a)}\), with boundedly many choices inside it.
  Apply the union bound at \(h=a+1\) and the first moment at
  \(h=a\).
\item Under the dimension inequalities through \(b\), no nonzero
  alternating tensor \(\psi\) of degree \(D\ge4\), supported
  on a space of dimension at most \(b\), has all its bivector
  contractions in \(K\). Here support means the smallest
  subspace whose exterior power contains the tensor.
\end{itemize}

To prove the second fact, work inside the support. Call a
subspace tight when equality holds. Sums and intersections
of tight spaces are tight by the dimension formula, since
\(K_{U\cap W}=K_U\cap K_W\) and \(K_U+K_W\subseteq K_{U+W}\).
In particular \(K_{U+W}=K_U+K_W\). Every nonzero contraction
down to a trivector has tight support. Its single contractions
span a space of dimension exactly the support dimension and
are in \(K\). The support of any contraction of degree at
least three is the sum of those trivector supports, hence is
tight, with its \(K\)-space generated by its bivector contractions.

Choose a nonzero trivector contraction and one of its contracting
arguments \(x\), possible since \(D\ge4\). Inside that trivector
support choose a minimal nonzero tight space \(W\). Thus
\(W\subset U_x=\operatorname{supp}(\iota_x\psi)\) and \(x\)
annihilates \(W\). Choose \(y\) nonzero on \(W\).
Both \(U_y,U_{x+y}\) meet \(W\) trivially by tightness and
minimality, since each lies in the kernel of its argument.
But
\[
  0\ne K_W\subseteq K_{U_x}\subseteq
             \bigwedge^2 U_y+\bigwedge^2 U_{x+y}
\]
by linearity of contraction and the generation just proved.
The last space meets \(\bigwedge^2 W\) trivially. Indeed
antisymmetrise into the tensor square and project the first
slot modulo \(U_y\) and the second modulo \(U_{x+y}\).
Both projections are injective on \(W\), also in characteristic
two. This contradiction proves the fact.

Now take \(v\) uniform nonzero independently of \(q\). In the
one-variable exposure the dual of \(\gamma_{k-1}(q')\) is
\(\iota_v\phi\). If the map on \(B\) has rank greater than \(b\),
the probability of \(\gamma_k=0\) in this case is at most \(2^{-b}\).
Otherwise the span of the degree-two contractions of
\(\iota_v\phi\) has dimension at most \(b\), by transposing
the map. On \(\gamma_k=0\) those bivectors belong to \(K\).
Since \(d+2\ge3\), every trivector contraction then has support
of dimension at most \(b\), necessarily tight on the good
event of the first fact.

Fix a tolerance \(\epsilon>0\). Outside an event of probability
at most \(\epsilon+o(1)\), the sum \(U\) of all tight spaces of
dimension at most \(b\) has dimension bounded by a constant
\(B=B(b,\epsilon)\). Thus every such low-rank \(v\) satisfies
\(\iota_v\phi\in\bigwedge^{d+2}U\). This last condition is linear
in \(v\). If a fraction at least \(\epsilon\) of nonzero vectors
satisfy it, its solution space has bounded codimension
\(c\le\lceil\log_2(1/\epsilon)\rceil+1\).
The rank of \(v\mapsto\iota_v\phi\) is therefore at most
\(c+\binom B{d+2}\). This rank is exactly the dimension of
the support of \(\phi\), since the kernel is the annihilator
of that support. Impose the first fact also up to this
fixed larger bound. The second fact forces \(\phi=0\). Thus
\(\Pr(\gamma_k=0,\phi\ne0)\le2^{-b}+2\epsilon+o(1)\).
Letting \(b\) increase and \(\epsilon\) decrease proves (F8).
Iterate (F8) any fixed number of times, then use (F7) and let
the number increase. This proves positive slack. At slack zero
the single bit is linear in \(B\), nonconstant unless
\(\gamma_{k-1}(q')=0\) at slack two.
\end{proof}

\subsection{Attaining the bound}

\begin{proof}[Proof of Theorem~\ref{th:expfluctuations}]

Put \(A(k)=2k-v_2(k!)=k+s_2(k)\) and
\(b(k)=k+v_2(k!)\), where \(s_2\) counts binary ones.
The candidate at \(k\) is \(\min(A(k),r-b(k))\).
Since \(b\) increases strictly, a strict increase of \(D_r\)
has a unique optimiser and is of size one. It occurs at
\(r=3k\) or \(3k-1\). Indeed if \(r>3k\) the same candidate
worked earlier, and if \(r\le3k-2\), \(k-1\) worked earlier.
In either case \(A(k)>\max_{i<k} A(i)\) at a jump at \(3k\),
and a jump at \(3k-1\) is always followed by one at \(3k\).

Recall the bound in the geometric-series argument of Section~\ref{sec:equal-four}.
The contribution to \(d_I\) using exactly \(k\) distinct nonconstant
monomials has valuation at least the sum of their valuations plus
\(v_2(k!)\). For \(k\) terms all of valuation one the contribution
for a fixed set of monomials has valuation \emph{exactly} \(b(k)\),
including repeated multiplicities in the expansion. Thus at a
jump only the full coordinate can attain the bound. There must
be \(k\) terms each of valuation one, each of degree at most
three. At \(3k\) the parity of the surviving contributions is
exactly \(\gamma_k(q)\). At \(3k-1\) it is
\[
           [p\wedge\gamma_{k-1}(q)]_{\rm full}+R(q),
\]
where \(R\) counts modulo two the sets of \(k\) triples covering
the coordinates with one overlap. A singleton cannot occur.
The first term is a nonconstant linear form on the independent
pair bits except when \(\gamma_{k-1}=0\) at slack two. Hence
either jump has maximum probability \(1/2+o(1)\).
The proof is about coefficients of an inverse, distinct from
the zero counts in Hou's criterion for equality in Ax's bound \cite{V-HouAx}.

Away from a jump the latest jump was at \(3k\). Success on
any \(3k\)-subset already attains the bound by specialisation.
Use the lemma at slack one on just \(3k+1\) directions. This
gives success with probability \(1-o(1)\), regardless of the
length of the plateau. The latest such \(k\) goes to infinity.

Finally at a jump, if the preceding dimension was on a plateau
then it already attains \(D_r-1\) with high probability. The only
other case is consecutive jumps at \(3k-1,3k\) since every
\(3k-2\) is a plateau. On the \(3k\) sets of size \(3k-1\) the
vector of tests has linear part \(p\mapsto p\wedge\gamma_{k-1}\).
Its rank is the support dimension of the dual trivector of
\(\gamma_{k-1}\). This tends to infinity in probability. Indeed
if its support has dimension at most \(b\), a random nonzero
vector contracts it to zero with probability at least
\((2^{3k-b}-1)/(2^{3k}-1)\). The unconditional probability of
this is the vanishing probability at slack two by projection.
Thus the chance of failing every test tends to zero, even
with the offsets \(R\). This proves (F5). Every exceptional event
used in the argument depends only on the pair and triple bits.
Equation (F1) therefore transfers the bounds to the stated iterated
arithmetic limit without assuming any law for the higher digits.
For the moments, take \(3\le a\le D_r\) and the last jump of
the form \(3k\le r-a+2\). Its value is at least \(D_r-a+1\),
since at most one unpaired jump precedes that cutoff and each
subsequent step adds at most one. If there is no such jump,
\(D_r<a\). Thus a deficit at least \(a\) forces \(\gamma_k=0\)
with slack at least \(a-2\). By (F7) its probability is at most
\(\sum_{j\ge0}2^{-\binom{a+2j}2}\), also in upper limit in
the arithmetic family. This summable tail with arbitrary fixed
polynomial weights proves convergence of the moments.

Finally \(\sum_{r\le R}J_r=D_R=R/3+O(\log(R+2))\), proving the
averaged assertion.
\end{proof}

For exact finite maximum probabilities at jumps,
at \(3k\) it is \((1-T_{k-1,2})/2\), by exposure. At \(3k-1\)
it is \((1-T_{k-1,2})/2+\Pr(\gamma_{k-1}=0,R=1)\), with \(q\)
in dimension \(3k-1\). For arbitrary fixed dimension the inverse
test uses all relevant digits, and the maximum event on a plateau
need not be inferred just from the success of one smaller face.

\subsection{Finite tests and order of limits}

The program \texttt{check\_equal\_four\_law.py} checks the two tables, inverse denominators at small
jumps and the exterior identities in the proof. The random tensors test the algebra. No arithmetic fields are sampled.
The probability statements use the weighted estimates from
Sections~\xref{IV}{sec:cubes} and~\ref{sec:equal-four}. Neither the finite tests nor positivity in the original
construction prove conditional uniformity by themselves.

The order of limits matters. No error uniform in \(r\) is supplied
by the fixed-list prime estimates. Unlabelled fields with arbitrary
overlapping supports, one-prime directions without enough active
positions, and a simultaneous growth rate \(r=r(Y)\) are outside
the distribution statement.

\division{III}{The limits of reconstruction}
\section{What all proper subfields miss}\label{sec:properfields}

Let \(E=[1,-1,1,-9,-8]\), \(A=E^{(-17447)}\) and \(T=A^{(19417)}\).
Write \(X(B/K)=\Sha(B/K)[2^\infty]\). Already in degree eight one
can have the following two answers for \(X(T/F)\).

\begin{center}\small
\begin{tabular}{@{}ccc@{}}\toprule
Degree of subfield & First construction & Second construction\\\midrule
1 & \(C_4^2\) & \(C_4^2\)\\
2, all seven fields & \(C_4^4\) & \(C_4^4\)\\
4, all seven fields & \(C_4^8\) & \(C_4^8\)\\
8 & \(C_4^{16}\) & \(C_2^2\oplus C_4^{12}\oplus C_8^2\)\\
\bottomrule\end{tabular}
\end{center}

Here \(C_m=\Z/m\). The extra factor of two in the exponent
is detected by a \emph{fourth} Cassels--Tate pairing on auxiliary
twists. The pair and triple bits of the original field are all zero.

\begin{theorem}[Failure of reconstruction from all proper subfields]\label{th:properfields}
For every \(r\ge2\) there are infinitely many pairs of totally real
multiquadratic fields \(F_0,F_1\) of degree \(n=2^r\) with the
following properties. Identify their Galois groups with
\(G=C_2^r\) by ordering the square roots. The ranks of \(T\) over
both fields are zero. For every character \(\chi\) on either side,
\(X(T^\chi/\Q)\simeq C_4^2\), including the trivial twist.

For every nontrivial \(H\le G\) the corresponding fields are
\(F_0^H,F_1^H\), and on both sides
\[
 X(T/F_i^H)\simeq ((\Z/4)[G/H])^2 .
\]
The identifications can simultaneously respect the actions,
Cassels--Tate pairings, restrictions and traces between proper
fields. Over the full fields, with \(\Lambda=\Z_2[G]\),
\(g_i\) the coordinate involutions and \(t=\prod_i(1-g_i)\),
\[
 \begin{aligned}
 X(T/F_0)&\simeq(\Lambda/(4))^2
              \simeq C_4^{2n},\\
 X(T/F_1)&\simeq(\Lambda/(4+2t))^2
              \simeq C_2^2\oplus C_4^{2n-4}\oplus C_8^2 .
 \end{aligned}
\]
One can choose all the fields linearly disjoint, or choose each
pair to share the subfield generated by the first \(r-1\) roots.
\end{theorem}

The proof below is an existence construction by finite pairing
tests. The degree-eight table gives the groups proved to occur.
For an explicit pair of degree four see Proposition~\ref{prop:explicitfields}. At \(r=1\) the
quadratic classification of Section~\ref{sec:equal-four}
in this family gives only the first action.

We use the classification of Proposition~\ref{prop:regularfields}
and the pairing test of Lemma~\ref{lem:auxpair}. It remains to
realise the three auxiliary faces simultaneously and to vary their
last pairing while preserving the original face.

\subsection{Making the three faces survive together}

The three twists have the \emph{same} residual plane. We do not
multiply three probabilities of survival. Instead first find
surviving subspaces in every sufficiently large cube, then use
one sign average on their full vertices.

\begin{lemma}[Disjoint directions with simultaneous survival]\label{lem:disjointfaces}
Suppose the three fixed origins have first failure at least \(r+1\).
There is a finite \(N=N(r)\) such that out of any \(N\) disjoint
nonempty admissible blocks outside the fixed support one can form
\(r\) nonempty disjoint unions of blocks on which all three faces
survive through \(r+1\).
\end{lemma}

\begin{proof}
For three polynomials of degree at most \(k\) over
\(\F_2\) vanishing at zero, define
\[
 L_k(m)=m+3\sum_{d=1}^k(k+1-d)\binom md .
\]
On \(L_k(m)\) variables they vanish together on the span of \(m\)
nonzero vectors of disjoint supports. Suppose \(i\) such vectors
have already been found. For a new vector \(x\) on fresh coordinates,
require vanishing also at \(x+\sum_{\nu=1}^i z_\nu v_\nu\) for every
binary \(z\). The coefficients of the squarefree \(z\)-monomials
of size \(l\) are polynomials in \(x\) of degree at most \(k-l\),
all vanishing at zero. Thus their total degree sum is at most
\(3\sum_{l=0}^{k-1}(k-l)\binom il\).
Allocate one more fresh coordinate than this sum. The number of
common zeros is even, since the product of one plus each equation
has degree less than the number of variables and sums to zero
modulo two. There is a nonzero solution. Summing the allocations
over \(0\le i<m\) gives \(L_k(m)\).

Set \(m_r=r\), \(m_{k-1}=L_k(m_k)\) down to \(k=1\), and take
\(N=m_0\). At height \(k\), on the current span all three planes
survive to that height, and the three bits are polynomials of
degree at most \(k\) by higher reciprocity. They vanish at the
origin. Take the smaller span just constructed. It survives through
\(k+1\). Its new directions are disjoint unions of the old ones.
This induction never extends a higher bit across a failed lift.
\end{proof}

\subsection{Choosing the last pairing}

\begin{proof}[Proof of Theorem~\ref{th:properfields}]
We spell out the analytic input from
the weighted estimate for odd lists in Section~\ref{sec:equal-four},
which uses Theorem~H
and the omitted-coordinate estimate of Section~\xref{IV}{sup:fixedcount}.
Use any fixed number of increasing distinct admissible primes
ordered by their product, excluding a fixed finite set. For the
product \(v\) of selected prime positions, at height \(k\ge2\)
use the sign
\[
  \mathbf1_{\text{all listed planes survive through }k}
       (-1)^{\sum_a B_k(T^{(av)})}.
\]
It is defined to be zero off the indicated history. For one or
three fixed translates on the same plane its average is \(o(1)\)
against a bounded product of bounded weights, each missing at
least one of \(k\) active positions in \(v\). Take the largest
position of \(v\) active. The nonzero simultaneous translation
reverses this sign precisely because the list is odd.

We will group the selected positions into \(d\le k\) nonempty
blocks of possibly unequal sizes, with at least \(k\) primes in
total. Weights omitting a whole block are allowed. Choose one
active prime per block, including the largest selected prime,
and then any remaining active primes. As in the
one-subset estimate in Section~\xref{IV}{sec:cubes},
freeze unused positions, use individual interval weights for
the inherited ordering, and sum the uniform estimates over the
frozen tuples. The cutoff on the selected product is divided
by the frozen product. Bounded remaining cutoffs have negligible
mass and the sum of the unsigned counts is bounded by the full
count times the finite number of shuffles. Nothing requires equal
block sizes. All dimensions and numbers of positions are fixed
before taking the product limit.

\smallskip\noindent\emph{Fix the origins.} Choose \(b,c\) in two disjoint blocks of
   \(j\) primes. Require zero first changes on the singles, hence
   on their product, by additivity. This has positive limiting
   probability by the two first colours of the primes. Require
   first failure exactly \(j\) at all three nonempty vertices.
   For the product vertex remove its prescribed bits from height
   \(j\) down through two. Each step costs a factor \(1/2\) by
   writing the indicator as half the survival indicator plus or
   minus half the zero-extended sign. The singleton conditions
   omit a block and the first colours are individual prime weights
   after Fourier expansion. Then repeat on the singles. This gives
   a further factor \(2^{-3(j-1)}\). Fix any successful pair.

\smallskip\noindent\emph{Count surviving choices.} Partition \(Ns\) fresh prime
   positions into \(N\) blocks of size \(s\ge j\), to be fixed
   below. Let \(\mathcal D\) be the finite set of ordered
   selections of \(r\) disjoint nonempty unions of these blocks,
   with unused blocks allowed. For \(\delta\in\mathcal D\)
   let \(W_\delta\) indicate survival through \(j\) at every
   auxiliary vertex. Pointwise
   \(\sum_\delta W_\delta\ge1\) by the lemma.

\smallskip\noindent\emph{Balance the two outputs.} For each fixed selection the
   average of \(W_\delta(-1)^\epsilon\) is \(o(1)\), defining
   this product as zero when \(W_\delta=0\). Indeed the three
   full vertices give exactly the odd-list sign at \(j=r+1\),
   including their own survival indicators. Every other vertex
   contributes a bounded weight missing a whole selected direction.
   There is no separate condition at the full original vertex.
   Thus for either specified bit, summing over selections, the
   mean number of successes per tuple is at least \(1/2-o(1)\).

\smallskip\noindent\emph{Ensure finite first failures.} Choose an integer \(h>j\)
   with \(3(2^r-1)|\mathcal D|\,2^{-(h-1)}<1/4\) and fix \(s=h\).
   This is noncircular since \(N,\mathcal D\) are independent of
   \(s\). For any fixed selection and nonempty auxiliary subproduct,
   the unconditional upper proportion surviving through \(h+1\)
   is at most \(2^{-(h-1)}+o(1)\). Regard the selected primes of
   that subproduct as \emph{one} block. Remove the zero bits from
   height \(h\) down to two by the single-translate estimate, leaving
   the first-bit condition bounded by one. This tail bound retains
   no other history or weight. The union cost in the count of
   selections is less than \(1/4+o(1)\). Both bits therefore occur
   with all required failures finite. The auxiliary pairing test
   gives the two ideals after discarding \(b,c\).

Take the fields generated by the selected square roots. The prime
supports are disjoint within each selection, giving degree \(2^r\)
and the stated identification of Galois groups. All radicands are
positive. Repeating while excluding earlier supports proves the
linearly disjoint assertion. This gives a finite-search construction
by enumerating prime tuples and testing the rational lifts through
the displayed cutoff. It does not assert a uniform search bound
for the sizes of the primes.

For the common subfield refinement, fix a selection and condition
on the first \(r-1\) selected directions by freezing their prime
positions, and also the unused positions. The sign of the conditional
mean of \(W_\delta(-1)^\epsilon\) is an allowed extra weight, since
it omits the last direction. Here \(\epsilon\) is computed by the
displayed pairing sum whenever survival holds, before imposing
finite failure. Thus the mean \emph{absolute} conditional
imbalance is \(o(1)\). Summed over the finitely many selections,
the mean of the smaller of the two conditional success probabilities
is at least \(1/2-o(1)\) before the tail deletion, by
\(\min(a,b)=(a+b-|a-b|)/2\). The same deletion costs at most
\(1/4+o(1)\). Some common prefix therefore admits both completions.
Their last square classes differ and have support outside the
prefix, so the two fields intersect in exactly that prefix field.
\end{proof}

\subsection{Two explicit biquadratic fields}

\begin{proposition}[A common quadratic field and different exponents]\label{prop:explicitfields}
Take
\[
 F_0=\Q(\sqrt{145},\sqrt{1793}),\qquad
 F_1=\Q(\sqrt{145},\sqrt{785}).
\]
All character twists of \(T\) from either field have rank zero and
two-primary group \(C_4^2\). Both fields give rank zero for \(T\).
In each, every quadratic subfield \(K\) gives
\(X(T/K)\simeq ((\Z/4)[\operatorname{Gal}(K/\Q)])^2\).
With \(g_i\) reversing just the \(i\)-th root, set
\(t=(1-g_1)(1-g_2)\) in \(\Lambda=\Z_2[C_2^2]\). Then
\[
\begin{aligned}
 X(T/F_0)&\simeq(\Lambda/4)^2\simeq C_4^8,\\
 X(T/F_1)&\simeq(\Lambda/(4+2t))^2
              \simeq C_2^2\oplus C_4^4\oplus C_8^2.
\end{aligned}
\]
\end{proposition}

\paragraph{Proof.}
Here the splitting conditions are on the \emph{radicands}.
Their individual prime factors need not belong to \(\mathcal U_0\).
The fields are totally real and split at \(2,73,239,431\).
At \(5,11,29,157,163\) and the old twist prime \(19417\)
Frobenius on the original two-torsion is a three-cycle. In any
of the fields the residue degree is at most two, so the local
vanishing used in Proposition~\ref{th:equivariant} still holds.
At other good odd places unramified descent applies. Thus the
same proof gives the common rational Selmer plane, descent on
invariants at every intermediate step and the integral relation
as soon as the rational stopping heights are known. In particular
the extra congruences at \(79,743\) used to keep other planes
fixed play no role here.

For each field \(L\) in the table, take two binary Selmer classes
\(X,Y\) for \(T/L\) tracing to a basis over \(\Q\). The last
column is their first Cassels--Tate bit.
\[
\begin{array}{l|c}
 L & B_{1,L}(X,Y)\\\hline
 \Q(\sqrt u),\quad u=145,1793,259985,785,4553 & 0\\
 F_0&0\\
 F_1&1
\end{array}
\]
The rows are certified by \texttt{check\_trace\_pairings.py}
using the quartic test following Lemma~\xref{IV}{lem:tracebit}
and Fisher's formula \cite[Theorem 3.1]{V-FisherQuartic}.
In the two quartic fields the coefficient variable is the sum
of the displayed roots. In every row the three norms have
parities \(10,01,11\) at the quadratic primes over \(73,239\).
The third quadratic subfields occur because \(145\cdot1793=259985\)
and \(145\cdot785=5^2\cdot4553\).

Since \(T\) has first failure two, applying that lemma
to the first row gives first failure two for all five rational
twists. This proves the rank assertions by character decomposition.
The classification in Section~\ref{sec:equal-four} gives the
quadratic groups and leaves precisely the two displayed possibilities
over either full field.

To see why one bit distinguishes them, put \(G=\operatorname{Gal}(L/\Q)\)
for a full field. The \(G\)-translates of \(X,Y\) form a binary
basis. Indeed their two orbit sums are independent by restriction
of trace. Any nonzero kernel from two copies of the regular module
would contain an invariant. The dimension is eight by the two
possible groups. On either orbit the pairing vanishes since
pairing a class with its translate by an involution is the
self-pairing of its trace, after subtracting its own self-pairing.
For \(g\ne1\),
\[
 B_{1,L}(X,Y)+B_{1,L}(X,gY)
   = B_{1,L^{\langle g\rangle}}(\operatorname{Tr}X,\operatorname{Tr}Y)=0.
\]
Indeed every element killed by two in \(C_4^4\) is a double.
The cross matrix is therefore constant. The whole first form
has rank zero or two according to the certified bit. Its radical
is the subspace lifting to four-Selmer, which selects the two
groups in the stated order. \(\square\)

\subsection{Scope of the construction}

The proof uses the existing weighted pairing estimates for a fixed
number of positions. The positive lower bound counts successful
selections inside enlarged tuples. It gives no conductor density
for distinct fields and no individual-prime distribution. The
functorial input comes from Morgan and Smith \cite[Theorem 1.3(ii) and Example 1.4]{V-MSct} and
\cite[Theorem 4.5 and Example 4.6]{V-MSfield}.
For the first differences we use the local adjustment in Section~\xref{IV}{sec:cubes}
to Morgan \cite[Proposition 3.3]{V-MorganTwist}
at previously introduced admissible primes. Local squareness there
is not imposed.

The program \texttt{check\_proper\_subfields.py} checks every signed proper projection in ranks
two through five, the maps on the ordinary proper diagrams, both
full Smith forms, the rank-three coefficient classification and
formal auxiliary-face differences. It does not compute a fourth
pairing on numerical twists.

\section{Prescribing character groups and Brauer obstructions}\label{sec:brauer}

In \(\mathbb P(1,1,2)\) take the curve
\[
 C:\quad w^2=19417(192u^4-16000u^3v+149865u^2v^2+
                         1957801uv^3+4557257v^4).
\]
Its period and index stay two in the fields below. The smallest
order of a Brauer class obstructing points starts at four and
doubles with each quadratic step.

\begin{theorem}[One curve in one tower]\label{th:brauertower}
There is an infinite totally real multiquadratic extension
\(F_\infty/\Q\) with first two steps
\[
 \Q\subset\Q(\sqrt{721})
 \subset\ \Q(\sqrt{721},\sqrt{14017}).
\]
For \emph{every} finite subfield \(F\) of \(F_\infty\), put
\(n=[F:\Q]\), \(T=\operatorname{Jac}(C)\), \(c_F=[C_F]\).
Then
\[
 C(\mathbb A_F)\ne\varnothing,\quad C(F)=\varnothing,\qquad
 c_F\in 2n\Sha(T/F)\setminus 4n\Sha(T/F).
\]
A single locally constant Brauer class of order \(4n\) gives
invariant sum \(1/2\) on every adelic point. Its order modulo
constants is also \(4n\). Even the subgroup of \emph{all} classes
whose order modulo constants is not divisible by \(4n\) leaves a
common adelic point. There are infinitely many such fields of
each degree \(2^r\) for \(r\ge1\).
\end{theorem}

The proof uses the trace from the multiquadratic exponent calculation in Theorem~\ref{th:maxsha}. To control a \emph{specified}
class it suffices to kill the other character groups. This gives
a short construction with just two new primes per generator.
We return to this same curve after the general prescription
theorem, this time keeping every rational group equal to
\((\Z/4)^2\).

\subsection{The double of the intersection of quadrics}

Write \(E=[1,-1,1,-9,-8]\) and \(T=E^{(-73\cdot239\cdot19417)}\).
Let \(Y\) be the intersection denoted by \(X\) at \(19417\) in
Section~\xref{IV}{sec:prime-pairings}. Write \(C_0,D_0\) for the two
matrices denoted there by \(C,D\).
The calculation in Theorem~\xref{IV}{th:primebits}
gives local points, rank zero and
\(X_0=\Sha(T/\Q)[2^\infty]=(\Z/4)^2\).
By the \hyperref[par:rulings]{ruling construction}, the smooth
discriminant double cover of the pencil is \(\operatorname{Pic}^2(Y)\).
Here \(\det(2D_0-2tC_0)\) is 16 times the displayed right-hand
side at \((t,1)\). This proves the claimed model and identifies
\(c_{\Q}=2[Y]\) by the Picard torsor law.

The quartic is separable. The hyperplane class gives \(4[Y]=0\).
The four halves of that class are conjugate by irreducibility of
the determinant. If \(2[Y]=0\), then \(Y\) need not have a point,
but its degree-two Picard torsor would have a rational origin.
In that coordinate the halves solve a doubling equation in
\(T(\Q)\), a finite group of odd order since the division
cubic is irreducible. This contradicts irreducibility of the four
halves. Thus \([Y]\) has order four. A local point of \(Y\)
supplies a local degree-two divisor everywhere. For ordinary
projective coordinates \((U,V,W,Z)=(u^2,uv,v^2,w)\) use
\[
 UW=V^2,\qquad
 Z^2=19417(192U^2-16000UV+149865V^2+1957801VW+4557257W^2).
\]

\subsection{Which part of the Brauer group is tested?}

\begin{proposition}[Full torsion and descent]\label{prop:brdescent}
Let \(D\) be a locally soluble genus-one curve over a number field
\(K\), \(J\) its Jacobian, \(d=[D]\). For \(m\ge1\), set
\(B_m=\{\beta\in\operatorname{Br}D:m\beta\in\operatorname{Br}K\}\).
Then
\[
 D(\mathbb A_K)^{B_m}\ne\varnothing
 \ \Longleftrightarrow\
 D(\mathbb A_K)^{\operatorname{Br}(D)[m]}\ne\varnothing
 \ \Longleftrightarrow\ d\in m\Sha(J/K).
\]
No finiteness of the entire Tate--Shafarevich group is needed.
\end{proposition}

\begin{proof}
By Fisher \cite[(9)--(10)]{V-FisherQuartic},
the Brauer quotient is \(H^1(K,J)/\langle d\rangle\), compatibly
with localisation. In particular every class lies in
\(\operatorname{Br}_{1/2}\). The descent subgroup is the inverse
image of the image of \(H^1(K,J[m])\), equivalently of
\(H^1(K,J)[m]\) by Kummer. In contrast a representative \(y\)
for a class in \(B_m\) satisfies only \(my=a d\) for an integer
\(a\). This difference is real here. Over \(\Q\) take
\(m=2\), \(y=[Y]\). Adding \(c_{\Q}\) cannot kill \(2y\).

Suppose \(d=mz\) in \(\Sha\). If \(B_m\) obstructs, then
Creutz \cite[Theorem 4]{V-Creutz}
gives a detecting class in that same subgroup which is constant
modulo the ground field at every completion. Its representative
\(y\) belongs to \(\Sha(J/K)\) since \(d\) is locally zero.
The invariant sum is
\[
 \langle d,y\rangle=\langle z,my\rangle
            =a\langle z,mz\rangle=0
\]
by alternation for elliptic curves. This is a contradiction.
Conversely Creutz \cite[Proposition 18]{V-Creutz}
provides a single locally constant detector killed by \(m\) when
\(d\notin m\Sha\).

For clarity, a class of order dividing \(m\) modulo constants
always has a representative killed by \(m\) here. If \(m\beta=b\)
is constant, evaluating at local points makes \(b_v\) locally
divisible by \(m\), including at real places. Choose divisions with
finite support. Their invariants sum to an \(m\)-torsion element,
which one can cancel at one finite place. Brauer reciprocity now
gives a global division of \(b\). Subtract it from \(\beta\).
Thus the distinction above persists even for actual Brauer torsion.
\end{proof}

\subsection{Forcing divisibility by trace}

\begin{lemma}[A rational character isolated by trace]\label{lem:brtrace}
Let \(F/\Q\) be totally real multiquadratic of degree \(n\).
Suppose every nontrivial character twist of \(T\) over \(\Q\)
has zero 2-Selmer group. With \(i\) restriction and \(X=\Sha(T/F)[2^\infty]\),
\[
             nX=iX_0\simeq(\Z/4)^2 .
\]
\end{lemma}

\begin{proof}
Only the trivial summand in Proposition~\ref{prop:degreeimage}
is nonzero. Its twist has rank zero by the calculation at \(19417\),
and all the others by hypothesis. Also \(T(F)[2]=0\) by the
residual image, so the proposition applies.
\end{proof}

In particular choose \(x\in X\) with \(\operatorname{Tr}(x)=[Y]\).
Then \(2n x=2i[Y]=c_F\ne0\). There is no \(4n\)-division, even in full
\(\Sha\), by projection to its two-primary part. The degree-two map
to the pencil shows the index is two as well. If \(4n\nmid m\)
then \(c_F\) is \(m\)-divisible since odd multipliers act invertibly
on \(X\). The family of \(B_m\) for these \(m\) is directed by
least common multiple. Properness and compactness give one adelic
point orthogonal to their union, since each test is closed.
The proposition at \(m=4n\) supplies a detector of exact order
\(4n\) even modulo constants. Its nonzero invariant is \(1/2\)
since \(c_F\) has order two. Equivalently take a trace lift of a
rational class pairing to \(1/2\) with \(c_{\Q}\) and use
the representative adjustment above.

\subsection{The biquadratic certificate}

\begin{proposition}[A seed and two extension columns]\label{prop:brauerseed}
The three nonidentity twists of \(T\) for the field
\(\Q(\sqrt{721},\sqrt{14017})\) have trivial 2-Selmer
groups. The local matrix below admits two columns which extend
this property to arbitrarily many further pairs of primes.
\end{proposition}

\begin{proof}
Use \(V=E[2]\) and the cubic field
\(K=\Q[y]/(y^3-y-8)\). The local conditions at
\(2,431,19417,\infty\) stay fixed. Both radicands are positive,
1 modulo 8 and squares modulo 431 since each is a product of two
transposition primes with sign field \(\Q(\sqrt{-431})\).
At 19417 a three-cycle has no invariants on the unramified \(V\),
so the local Euler characteristic and duality give \(H^1=0\).
At 73 and 239 the twists retain ramified Kummer conditions.

At any odd transposition prime of good reduction for \(E\), the
local plane has exactly two isotropic lines for the common quadratic
form on \(H^1(\Q_p,V)\). Denote the unramified one by \(L_p\)
and the other by \(M_p\). Unramified twists give \(L_p\), all
ramified twists give \(M_p\), independently of their unit part.
See Klagsbrun, Mazur and Rubin \cite[Lemmas 3.7, 5.2, 5.4 and Proposition 5.9]{V-KMRsha}
and the switching argument in Section~\ref{sec:sha-actions}.
Use the Selmer structure of \(T\) with 73 and 239 switched back
to \(L\) as the reference. It vanishes by Lemma~\xref{IV}{lem:pointplane}.
Indeed at two the twist is locally square, at 431 its parameter
is a unit and at 19417 local cohomology vanishes. The reference
conditions therefore force even valuations everywhere. In the
same notation \(\alpha=(3y^2+7y)/8\) and \(\eta=13-6y\).
The second odd part at two must be \(1\bmod4\), which excludes
\(\eta\).

A single switch at \(q\) from \(L_q\) to \(M_q\) produces a
unique nonzero class \(a_q\). The dimension is at most one by
localisation modulo \(L_q\) and odd by
\cite[Theorem 3.9]{V-KMRsha}.
This applies also to the two restored primes. The classes are
independent since \(a_q\) is ramified at its own vertex
and unramified at the other vertices. For a finite vertex set they form a basis
with those places relaxed, by injectivity of the ramified
coordinates. In the local coordinates \(L_p,M_p\) the latter
coordinates give the identity matrix and the former a matrix
\(H\) with diagonal zero. The local cup products of \(a_p,a_q\)
sum to zero, giving \(H_{pq}=H_{qp}\). Switching at exactly
\(I\) therefore gives \(\ker H[I,I]\).

Here the ordered vertices are \(73,239,7,103,107,131\).
Use the following representatives \(a_q=q w_q\eta^{e_q}\).

\begin{center}\small
\begin{tabular}{@{}ccc@{}}\toprule
\(q\) & \(w_q\) & \(e_q\)\\\midrule
73 & \(9-4y\) & 0\\
239 & \(2y^2+2y-13\) & 0\\
7 & \(2y^2+4y+7\) & 1\\
103 & \(4y^2+8y+15\) & 0\\
107 & \(3y^2+7y+13\) & 0\\
131 & \(-y^2+y+5\) & 1\\
\bottomrule\end{tabular}
\end{center}

Indeed \(w_q\) is integral of norm \(q\). In the splitting
\((1,2)\) the degree-one valuation must be even, so the only
ramified parity is \((0,1)\). The displayed classes have this
parity and no other odd valuations. The dyadic condition determines
the unit correction uniquely, so the single-switch existence proof
identifies them without assuming sufficiency of the valuation tests.

For \(p\ne q\) read \(H_{pq}\) as the nonsquare bit of \(a_q\)
at the degree-two prime over \(p\). This detects the unramified
line because the norm determines the degree-one square class.
As a diagonal check, after removing \(p\) from the degree-two
component of \(a_p\), its bit must equal that of
\(\alpha_{\rm lin}-\alpha\), with \(\alpha_{\rm lin}\) the simple
linear root. Indeed the local rational two-torsion on the ramified
twist gives this difference times the twisting parameter. The
unit part of that parameter becomes square in the quadratic
residue field. We obtain
\[
 H=\begin{pmatrix}
 0&0&0&1&1&1\\
 0&0&1&1&0&1\\
 0&1&0&1&0&0\\
 1&1&1&0&1&1\\
 1&0&0&1&0&0\\
 1&1&0&1&0&0
 \end{pmatrix},\qquad
 s=(1,0,0,0,1,0)^t,\quad t=(0,1,0,0,0,0)^t .
\]
Keep the first two vertices throughout. Include the next pair
for \(721=7\cdot103\) and the last pair for \(14017=107\cdot131\).
Writing \(H_I=H[I,I]\), the checks over \(\F_2\) are

\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
Twist of \(T\) & Size & Rank & \(s_I^t H_I^{-1}t_I\)\\\midrule
1 & 2 & 0 & undefined\\
721 & 4 & 4 & 1\\
14017 & 4 & 4 & 1\\
10106257 & 6 & 6 & 1\\
\bottomrule\end{tabular}
\end{center}
\end{proof}

This already certifies \(c_F\in8\Sha\setminus16\Sha\) and minimum
Brauer order 16 at the biquadratic field. It certifies two factors
of order 16 in \(X\), with all others killed by four. It uses no
assumption about smaller factors and does not exhibit a central
simple algebra by generators and relations.

\subsection{Extending the same field indefinitely}

\begin{proof}[Proof of Theorem~\ref{th:brauertower}]
For each successive pair \(p_i,q_i\), specify their columns on
the six initial vertices to be \(s,t\) respectively. Among new
vertices put no edges of like kind, and set
\[
                     H_{p_i q_j}=[i<j].
\]
This includes zero within each pair. The prescription is symmetric
by filling in the transpose. At each step select one fresh prime
at a time, congruent to 1 modulo 8 and nonsquare modulo 431.
The latter condition means transposition because the quadratic
field is \(\Q(\sqrt{-431})\). The conditions are compatible
in the compositum of the residual and cyclotomic fields, whose
intersection is exactly the quadratic field if the modulus includes
431. For a fixed lift of that automorphism,
Mazur and Rubin \cite[Lemma 3.5]{V-MRtwists}
assigns evaluations of the independent earlier classes arbitrarily
in \(V/(\sigma-1)V=\F_2\) while preserving the abelian and
residual actions. Chebotarev in the finite compositum with their
cocycle fields supplies infinitely many choices. Exclude all
previous primes and the original bad places. Reciprocity determines
the reverse entries. No infinite simultaneous Frobenius prescription
is needed.

There is an effective rule using just the fixed cubic field. Test
candidates in increasing order above 131, skipping used primes and
imposing the two residue requirements. Evaluate the earlier
representatives at the new degree-two prime and take the first
candidate with the required column. For the next step choose a
generator of norm \(q\) of the new degree-one prime (possible
by class number one and a sign change), multiply by \(q\) and
make the unique unit correction at two as before. This describes
the whole tower without constructing the Chebotarev fields.
The first three pairs after the seed are
\[
  (2689,1201),\qquad (9721,149873),\qquad (144593,2801).
\]
The checker also tests all 31 nonempty products through degree
32 directly. The detecting orders along this chain, starting
over \(\Q\), are \(4,8,16,32,64,128\).

For any selected initial mask and any \(k>0\) selected new pairs
in increasing order, the new cross matrix is the strictly upper
triangular all-ones matrix above the diagonal. If \(H_I\) is
invertible, eliminate the initial coordinates. Its inverse is
alternating, so the like-kind blocks stay zero. The cross matrix
acquires a one in every position by the last column of the table.
It is now lower triangular with diagonal one. For the empty initial
mask just the two roots remain. The restricted \(s,t\) are the
two standard basis vectors. Order the roots on opposite sides
before the new vertices, placing vertex 239 with the \(p_i\).
The cross matrix becomes
\[
 \begin{pmatrix}0&\mathbf1^t\\ \mathbf1&([i<j])_{i,j=1}^k\end{pmatrix}.
\]
Expansion along the last row leaves an upper triangular minor
with diagonal one. This proves invertibility in both cases.

Adjoin \(\sqrt{p_i q_i}\) successively to the biquadratic seed.
The disjoint prime supports give independence. Every nonempty
finite product of the radicands now gives a twist of zero
2-Selmer dimension. The characters of any finite subfield are
among these products and the trivial character. Applying the
trace lemma and the full torsion proposition proves the theorem.
In fact no point exists even over the union, since a point would
already be defined over a finite stage.
\end{proof}

\subsection{The finite calculation}

For comparison Biswas, Ramachandran and Samanta \cite[Corollary 1.6]{V-BRS}
obtain unbounded obstruction exponents by varying the variety and
using odd primes. Here the curve and the prime are fixed. The
variable is the ground field.

The program \texttt{check\_brauer\_tower.py} reuses the pencil and
local obstruction at \(19417\) and the cubic field calculation.
It recomputes the two local matrices, the extension columns and the
ranks through degree \(32\). The trace argument and the induction
give the assertion for all finite subfields.

\subsection{Prescribing every cyclic factor above the degree}\label{sec:prescribetower}

The explicit tower starts with a particular curve and a particular
biquadratic field. If we give up the prescribed starting field,
we can choose all the character groups at once. The threshold is
the degree of the field. Below it, even the trivial prescription
leaves room for the phenomenon in the next chapter.

\begin{theorem}[One tower for all character prescriptions]\label{th:prescribetower}
Let \(E/\Q\) have full \(S_3\) image on \(V=E[2]\), rank zero
and finite \(X(E/\Q)\). Put \(W=\bigoplus_{j\ge1}\F_2\).
For each \(0\ne w\in W\) prescribe any finite abelian two-group
\(B_w\), allowing zero. Put \(Y_w=B_w\oplus B_w\) and
\(Y_0=X(E/\Q)\).

There is an embedding \(w\mapsto d_w\) into the positive rational
squareclasses, locally square at two and all bad primes. The field
\(F_\infty=\Q(\sqrt{d_w}:w\in W)\) is totally real. For every
finite subfield \(F\), let \(U\le W\) be its character space,
\(n=[F:\Q]\) and \(\chi_w\) the character of \(\sqrt{d_w}\).
Then \(E(F)\) has rank zero and
\[
 X(E^{d_w}/\Q)\simeq Y_w,\qquad
 \boxed{nX(E/F)\simeq\bigoplus_{w\in U}Y_w(\chi_w)} .
\]
The second isomorphism is by signed restriction. For \(F\subset F'\)
restriction includes the old summands. Trace on these images
multiplies old summands by \([F':F]\) and kills the others.
In particular a cyclic factor of order \(2^j>1\) on the right
counts one of order \(n2^j\) upstairs.
\end{theorem}

For example, over a biquadratic field take \(Y_0=0\) and prescribe
the three nontrivial groups to be \(0,(\Z/2)^2,(\Z/8)^2\).
Exactly four factors have order greater than four, two of order
eight and two of order thirty-two. The prescription does not give
the factors of order two or four.

\begin{proof}
We construct a stronger rational prescription. For any curve with
the given residual image and \emph{even} initial two-Selmer dimension,
all nonempty products will have rank zero and the prescribed groups.
Their binary Selmer spaces, together with the original space, will
be in direct sum in \(H^1(\Q,V)\). The theorem's hypotheses imply
evenness by Kummer and the perfect alternating primary pairing.

\emph{The finite step.}
Suppose the first \(j-1\) generators have been chosen with disjoint
prime supports. Let \(t_x\) be their products indexed by
\(x\in\F_2^{j-1}\), including \(t_0=1\). Choose a common multiplier
\(d\) for this list. We first arrange
\[
 \dim\Sel_2(E^{t_xd}/\Q)=2\dim B_{x+e_j}[2]
\]
with independent spaces avoiding all earlier ones. Here \(e_j\)
is the next basis vector. The distinction between the twists will
come from their unit parts at new split primes.

Let \(\Sigma\) include infinity, two, the original bad primes
and all earlier supports. The labels of the \(t_x\) are distinct
even modulo the discriminant. Indeed every nonempty product
ramifies at a prime of good reduction outside two used by
just one generator, where the discriminant field is unramified.
The old dimensions are even by induction. Apply simultaneous
retention (Theorem~\xref{III}{th:keepmarks}) with all retained
subspaces zero and with the displayed even dimensions for the
new coordinates. The multiplier is square throughout \(\Sigma\).
The resulting spaces are independent even modulo the earlier
spaces, since projection to fresh inertia detects their direct
sum and annihilates all earlier classes. The ray class correction
provides a fresh prime even if every requested space is zero.

\emph{Controlling the exponents.}
For each cyclic summand of order \(2^h\) in \(B_{x+e_j}\)
allocate a plane in the new space. Make its first \(h-1\) forms
zero and its \(h\)-th form perfect, with zero cross terms.
The spaces are independent, so their exterior squares remain
independent upon restriction to any surviving subspaces. Thus
every nontrivial test of the new entries has nonzero total wedge.
Use the \hyperref[par:successive-primes]{successive prime argument}
of Section~\ref{sec:marked-kummer}, retaining squareness at
\(\Sigma\) and on the provisional support. Here every plane
disappears at a finite step, so no low-corank converse is needed.

Multiply \(d\) by this adjustment, omitted for empty spaces.
Local squareness and the vanishing at three-cycle primes preserve
all the new binary spaces. The lifting rule of
Section~\xref{IV}{sec:jointpair} gives rank zero and exactly the
specified primary groups. Earlier products are unchanged.
The resulting generator is positive and has fresh support.

Iterate. Each nonempty product is settled at its last index.
For any finite \(U\), Proposition~\ref{prop:degreeimage} now
applies since the tower is disjoint from the residual field.
Indeed their intersection is abelian and the sign squareclass
does not occur. Restriction is transitive. On a restricted
character summand the relative norm sums its signs, giving the
stated trace after restriction back up. This restriction is
injective by Kummer, odd torsion and inflation--restriction.
\end{proof}

We can now return to the quartic \(C\) at the start of this
chapter. In Theorem~\ref{th:brauertower} we prescribed the first
two fields. Here we prescribe the groups.

\begin{corollary}[A tower with all character groups fixed]\label{cor:brauerfour}
There is an infinite totally real multiquadratic tower in which every
rational character twist of \(T=\operatorname{Jac}(C)\) has
rank zero and two-primary group \((\Z/4)^2\). For every finite
subfield \(F\) of degree \(n\), the same curve \(C_F\) satisfies
the divisibility and Brauer conclusions of Theorem~\ref{th:brauertower}.
\end{corollary}

\begin{proof}
Twisting preserves the full \(S_3\) action on the two-torsion.
At \(19417\), Theorem~\xref{IV}{th:primebits} gives rank zero and
\(X(T/\Q)=(\Z/4)^2\). Apply Theorem~\ref{th:prescribetower}
to \(T\) with \(B_w=\Z/4\) for every \(w\ne0\).
In \(nX(T/F)\) the trivial summand is the restriction of
\(X(T/\Q)\), and every summand has exponent four. Thus
\[
  0\ne [C_F]=2\operatorname{res}_{F/\Q}[Y]\in 2nX(T/F),
  \qquad 4nX(T/F)=0,
\]
since \([Y]\) has order four. Projection to the two-primary
part excludes a \(4n\)-division even in the full group.
The descent and compactness argument in the proof of
Theorem~\ref{th:brauertower} now applies unchanged. Indeed
Proposition~\ref{prop:brdescent} tests only divisibility of \(c_F\),
and the integers \(m\) with \(4n\nmid m\) are closed under
least common multiples.
\end{proof}

\begin{corollary}[All Brauer multipliers in the same tower]\label{cor:allmultipliers}
In Theorem~\ref{th:prescribetower} one can in addition choose,
for every \(h\ge1\), a fixed locally soluble genus-one curve
\(C_h/\Q\) with Jacobian \(E_h\) a quadratic twist of \(E\).
For every finite subfield \(F\), the period and index stay two,
and the least order of a detecting Brauer class, also modulo
constants, is exactly \(2^h[F:\Q]\). The original prescriptions
are unrestricted.
\end{corollary}

\begin{proof}
Apply the construction on \(W\) enlarged by independent indices
\(a_h\), reserving \(W\) alone for the field tower. Prescribe
\(B_{a_h}=\Z/2^h\). Even the other groups \(B_{a_h+w}\),
\(0\ne w\in W\), can be prescribed arbitrarily. Put
\(E_h=E^{d_{a_h}}\), choose a primitive \(y_h\in X(E_h/\Q)\)
and take the torsor of \(2^{h-1}y_h\). Apply
Proposition~\ref{prop:degreeimage} to \(E_h\) over \(F\).
The relevant twists are indexed by \(a_h+U\), so their spaces
are still independent. The restricted class \(c\) satisfies
\[
 c\in 2^{h-1}n X(E_h/F)\ \setminus\ 2^h n X(E_h/F).
\]
Indeed in \(nX\) it is the image of \(2^{h-1}y_h\) in its own
summand. No larger neighbouring summand can divide it.
Thus \(c\) has order two. Its degree-two Picard class gives
a rational divisor since local solubility kills the obstruction
by Brauer reciprocity, hence the index is two.

Apply Proposition~\ref{prop:brdescent} at \(m=2^h n\).
Every smaller two-part allows division in the full Tate--Shafarevich
group since odd multipliers are units on the primary part.
Compactness as above gives one adelic point orthogonal to all
these classes together. At \(m\) a single locally constant class
detects, of exact order \(m\) even modulo constants.
\end{proof}

\section{Maximal exponent with trivial rational Selmer groups}\label{sec:pairedpaths}

At \(431\) the second curve \(E_1=[1,-1,1,-9,-8]\) has trivial
two-Selmer group. Can we keep this true for every rational
character twist in a tower and still attain the exponent bound
over every finite subfield?

We prove this for any elliptic curve \(E/\Q\) with
\(\Gal(\Q(E[2])/\Q)=S_3\) and \(\Sel_2(E/\Q)=0\).
Put \(V=E[2]\) and \(X_F=\Sha(E/F)[2^\infty]\).

\begin{theorem}[A tower with all rational Selmer groups zero]\label{th:pathtower}
There is an infinite totally real multiquadratic extension
\(F_\infty/\Q\) such that for every finite subfield \(F\)
of degree \(n=2^r\),
\[
 \operatorname{Sel}_2(E^\chi/\Q)=0
 \quad(\chi\in\operatorname{Gal}(F/\Q)^\vee),\qquad
 \operatorname{rank} E(F)=0,\qquad \exp X_F=n .
\]
This includes the trivial character. The exponent of the zero group
is one. In the construction, if \(s\) pairs of primes occur in the
characters of \(F\), then \(\log_2|X_F|=ns\).
At the successive stages obtained by adjoining the first \(r\)
square roots there are exactly two cyclic factors of order \(n\)
for \(r\ge1\).
\end{theorem}

A path suffices for the successive stages. A finite subfield
can also correspond to a subspace spanned by products of the
chosen square classes. We add edges to make the same exponent
calculation work on every such subspace.

\subsection{The local coordinates}
\paragraph{The initial zero at 431.}
Lemma~\xref{IV}{lem:pointplane} gives \(\Sel_2(E_1/\Q)=0\).
The three roots of \(y^3-y-8\) label the nonzero points of
\(E_1[2]\). Their splitting field has group \(S_3\) and unique
quadratic subfield \(\Q(\sqrt{-431})\). Thus every totally real
multiquadratic field retains the full residual image. For a general
curve the quadratic subfield might be real. We keep it out of the
tower by our choice of ramification.

\paragraph{Choosing the pairs.}
For the general curve \(E\) the sign field of \(V\) is quadratic
and unramified outside two and the bad places. Take distinct good
odd transposition primes in pairs \((p_i,q_i)\), with \(d_i=p_iq_i\).
Require each \(d_i\) to be square at two, infinity, all the bad
places and every vertex outside its pair. The sign field cannot
occur in this tower since every nonempty product ramifies at a
fresh good place. Thus \(V\) retains full image over every subfield.
In particular residual restriction stays injective.
Write the two local Kummer lines, unramified and ramified respectively,
as \(L_v,M_v\). At a transposition \(\dim V^{\mathrm{Frob}_v}=1\).
Thus the common quadratic plane has exactly one isotropic line
transverse to \(L_v\). Every ramified twist gives this same \(M_v\),
regardless of its unit part \cite[Lemmas 3.7, 5.2, 5.4 and
Proposition 5.9]{V-KMRsha}.

Switching just one line gives a unique nonzero class \(c_v\).
Indeed the dimension increases by at most one by localisation and
changes parity by \cite[Theorem 3.9]{V-KMRsha}.
This is a Selmer structure, without requiring the single prime to
give the desired global twist. Relaxing at all vertices gives these
classes as a basis, since their ramified coordinates are the standard
vectors and the initial structure is zero. In this basis write
\[
           \operatorname{loc}_v(x)=((Mx)_v,x_v)
           \quad\text{in } L_v\oplus M_v .
\]
The matrix \(M\) has zero diagonal by construction and is symmetric
by global reciprocity. Switching at a union \(I\) of pairs gives
the kernel of \(M[I]\), the principal submatrix on those vertices.
Use henceforth graphs in which \emph{every} such matrix is invertible,
including the empty matrix. This proves zero Selmer for every
rational character, hence zero rank and zero primary group there.

To prescribe the graph, set \(m=8\prod_{\ell\mid N_E,\ \ell\ne 2}\ell\)
where \(N_E\) is the conductor. The quadratic sign character factors
through this modulus. Fix a unit class \(u\bmod m\) on which it is
negative. Require each new prime to lie in this class and to be
a square modulo every earlier vertex. The Chinese remainder theorem
permits these conditions and the sign forces a transposition.
A pair product is a local square at the original places, even when
\(u\ne1\bmod8\). It is \(1\bmod4\), so reciprocity makes every
earlier pair product a square at the new vertices as well. At 431
we may take \(u=1\bmod8\) and a nonsquare modulo 431.
By \cite[Lemma 3.5]{V-MRtwists} we can prescribe the evaluations
of the independent earlier classes in
\(V/(\sigma-1)V\) at a transposition \(\sigma\), keeping the
abelian and residual actions fixed. Chebotarev in the finite
compositum with their cocycle fields supplies infinitely many
choices. After a finite seed with the stated product conditions the same
argument works. Its pair products are \(1\bmod4\) by local squareness.

\subsection{Signed descent and the last doubling}

Identify characters with binary selections of the pairs. For a finite
character subspace \(W\) put \(F_W=\Q(\sqrt{d_I}:I\in W)\),
where \(d_I\) is the corresponding product. Identify selections with
their vertex sets and use symmetric difference for addition. Define
\[
   Q_I=\text{the inverse of }M[I]\text{ padded by zero},\quad
   Q_\varnothing=0,\qquad \Omega(W)=\sum_{I\in W}Q_I .
\]

\begin{theorem}[Inverse matrices for the top layer]\label{th:pathinverse}
More generally take an affine space \(v+W\), \(\dim W=r\ge1\),
and \(X=X(E^{d_v}/F_W)\). Let \(s\) count the pairs on which
some element of \(W\) is nonzero. Then
\[
 2^rX=0,\qquad \log_2|X|=2^r s,\qquad
 2^{r-1} X=\operatorname{res}\operatorname{im}
                 \left(\sum_{I\in v+W}Q_I\right).                 \tag{D1}
\]
In the last equality a vertex vector \(z\) represents
\(\sum_u z_u c_u\). Restrict this class to \(H^1(F_W,V)\)
and identify the two-Selmer group with \(X[2]\) by Kummer.
In particular the rank of this binary matrix counts exactly the
factors of order \(2^r\).
\end{theorem}

\subsubsection{The order and the two maps}

\begin{proof}[Proof of Theorem~\ref{th:pathinverse}]
Every rational twist has rank zero and trivial primary group.
Thus all nodes have rank zero and by Proposition~\ref{prop:degreeimage}
the group \(X\) is finite and killed by \(2^r\).
At a quadratic step with involution \(g\) write \(X_+,X_-\) for
the two lower groups (the second on the quadratic twist),
\(i_\pm\) for signed restrictions and \(t_\pm\) for signed traces.
They are adjoints, and
\[
        i_\pm t_\pm=1\pm g,\quad t_\pm i_\pm=2,\quad
        2=i_+t_+ + i_-t_- .                                    \tag{D2}
\]
These are the signed maps of Proposition~\ref{prop:degreeimage}
over the intermediate field.
Each restriction is injective on two-torsion by residual restriction
and the odd Mordell--Weil torsion, hence on the full primary group.
By perfectness each trace separately is surjective. We will
need to keep track of the relation between their values on
the same class.

For the length, at each step
\[
     \ell(X)=\ell(X_+)+\ell(X_-)+t,\qquad \ell=\log_2|\cdot|,
                                                                    \tag{D3}
\]
where \(t\) counts the graph places ramifying in this quadratic step.
Indeed \(X^g\) contains \(i_+X_+\) with one additional binary
coordinate per such place and \((1-g)X=i_-X_-\). Here is why the
signed descent argument of Proposition~\ref{th:signedfield}
still works with zero rational groups. The odd finite point group
permits inflation--restriction on primary Weil--Ch\^atelet classes.
At a newly ramified vertex all previous directions split. The base
local curve is good or its ramified twist. Modulo the uniquely
two-divisible formal group the upstairs point group has trivial or
negative action on the finite reduction group. The resulting local
kernel is its two-torsion or its quotient by doubles, each of order
two. At previously ramified vertices the local step splits, as it
does at the original bad and dyadic places. A vertex constantly
twisted but never varying in this step or before it also splits.
At all other places good unramified conditions descend by inertia.

All the local kernel values occur. Lift them to local classes modulo
two and include into \(2^j\)-torsion for large \(j\). By finite
Poitou--Tate duality \cite[(3.7)]{V-MSct},
the obstruction modulo the local Kummer images pairs against the
image of the lower \(2^j\)-Selmer group under \(2^{j-1}\), which
vanishes by rank zero and finiteness. This proves (D3). A pair first
appearing at step \(k\) contributes \(2\cdot 2^{k-1}\) places
at each of \(2^{r-k}\) nodes, proving the length in (D1).

\subsubsection{The quadratic calculation}

Take two characters \(I,J\) differing by the chosen quadratic
direction. Write \(A=I\setminus J,\ B=J\setminus I,\ C=I\cap J\).
The group over the quadratic field is killed by two, of binary
dimension \(|A|+|B|\), counting vertices. Its class space in
rational coordinates is
\[
   R=\{x:\operatorname{supp}x\subseteq I\cup J,\ (Mx)_C=0\}.
\]
Indeed at the differing vertices both local coordinates become
allowed after ramified restriction. Over the local extension the
curve is good up to the removed twist, and restriction kills the
quadratic inertia character. At the common vertices the extension
splits. The displayed equations are independent by invertibility
on \(C\). Thus the injective residual restriction from \(R\)
already exhausts the group.

In units of \(1/2\), the actual Cassels--Tate form there is
\[
   B_{IJ}(x,y)=\sum_{a\in A}(Mx)_a y_a+
                   \sum_{b\in B}x_b(My)_b .                       \tag{D4}
\]
For the identification let \(P=E^{d_I}\times E^{d_J}\) and
\(Z\) be the restriction of scalars of \(E^{d_I}\) from the
quadratic field. The geometric sum and difference matrix
\(P\to Z\) descends and the transpose \(Z\to P\) is its adjoint
for the product polarisations. Both composites are multiplication
by two. The kernel sequence for \(P\to Z\to P\) is
\[
             0\longrightarrow V\xrightarrow{\Delta}V\oplus V
                          \xrightarrow{+}V\longrightarrow0 .
\]
The quotient local condition is the sum of the two Kummer lines
and the kernel condition their intersection, by the isogeny Kummer
sequence. The identification of the right-hand \(V\) with the
diagonal of \(Z[2]\) sends classes to restriction. Its pairing
against the dual left-hand \(V\) uses the ordinary Weil pairing,
as follows by pairing a lift \((x,0)\) against \((y,y)\).
See Morgan and Paterson \cite[Lemma 4.17 and Remark 4.18]{V-MP}.

The middle variety of the two isogenies is \(Z\), so the pairing
of this sequence is the classical pairing on \(Z\)
\cite[\S6.1]{V-MSct}. Under restriction of scalars it is the
pairing over the quadratic field \cite[Example 4.6]{V-MSfield}.
Now apply \cite[(6.4)--(6.5)]{V-MSct} with the local conditions
in the order \(I,J\). Pair the \(J\)-component of \(x\) against
the \(I\)-component of \(y\). On \(A\) these lie in \(L,M\),
respectively, giving \((Mx)_a y_a\). On \(B\) the lines reverse,
giving \(x_b(My)_b\). Common lines contribute zero. This proves (D4).

The inverse bivector on \(R\), viewed in the ambient coordinates,
is \(Q_I+Q_J\). To check this put \(z=Q_I l+Q_J l\) for a
functional \(l\) on the vertex space. Then \(z\in R\).
In the second sum in (D4) replace \(z_b\) by \((Q_Jl)_b\)
and extend the sum to all of \(J\), using \((My)_C=0\).
By symmetry this contributes \((MQ_J l)^t y\). Together the sums
give \(l^t y\) since the two \(MQ_J l\) terms on \(A\) cancel.
This proves the inverse assertion, including non-coordinate
quadratic directions.

\subsubsection{Recursion and Schur complements}

Split the affine family into two parallel halves, with inverse
sums \(\Omega_+,\Omega_-\). For \(r\ge2\) the two recursions are
\[
  2^{r-1}x=i_+(2^{r-2}t_+x)+i_-(2^{r-2}t_-x),\qquad
  \Omega=\Omega_++\Omega_- .
\]
The first follows from (D2) and the second from partitioning the
characters. To identify their images we need to know how the two
traces are coupled.

For \(x,y\in X\) evaluate \(2^{r-1}\langle x,y\rangle\) by (D2).
It is the sum of the two lower forms multiplied by \(2^{r-2}\)
on their respective traces. Repeat down to the quadratic steps.
Each resulting leaf is a pair \(I,J\) of the affine space, used
once. Equivalently fix a line in \(W\) and pair the characters
along it. Let \(R_*\) be the sum of all the resulting \(R\)'s.
Their restrictions land in \(X[2]\), with the same rational
identification for both signs since negation disappears on \(V\).
Write \(l_x(z)=\iota(\langle x,\operatorname{res}z\rangle)\) for the
binary functional on \(R_*\), where \(\iota\) sends zero to zero and \(1/2\bmod1\)
to one. Extend the functional linearly to all vertices.
Adjunction and (D4) give
\[
  2^{r-1}\langle x,y\rangle
   =\tfrac12\,l_y^t\left(\sum_{I\in v+W}Q_I\right)l_x
                            \quad\text{in }\Q_2/\Z_2 .
\]
Each leaf bivector lives in its own \(R\), so choices of extension
do not matter. Every functional on \(R_*\) occurs by injectivity
of residual restriction and perfectness. Equivalently, for a
\emph{single} functional \(l_x\) the two summands in the first
recursion restrict the vectors \(\Omega_+l_x,\Omega_-l_x\)
respectively. This follows by grouping the leaf pairings by half
and using perfectness against \(y\). It proves (D1) without replacing
the image of a sum by a sum of images.

In particular for \(J=I\sqcup D\), with \(D\) one more pair,
the map of its relaxed coordinates into the common space and the
form on them are
\[
 U=\binom{M[I]^{-1}M[I,D]}{1_D},\qquad
 S=M[D]+M[D,I]M[I]^{-1}M[I,D],\qquad
 Q_I+Q_J=US^{-1}U^t
\]
on \(I\cup D\), padded elsewhere. Here \(1_D\) is the identity.
The two signed restrictions at an intermediate step act on the
last layers by including their images in the common residual
space, and the adjoint traces use the corresponding functionals.
Thus the Schur calculation describes the last doubling, even when
the two images overlap. It need not describe the maps on all
two-torsion.
\end{proof}

\subsection{Paths and the stronger tower}

\begin{proof}[Proof of Theorem~\ref{th:pathtower}]
Order the vertices as \(a_1,b_1,\ldots,a_r,b_r\), writing the
same letters for their rational classes. In the path use edges
\(b_i a_i\) and \(b_i a_{i+1}\). In the second graph use all
\(b_i a_j\) with \(i\le j\). In either case every selection of
whole pairs has invertible cross matrix, upper triangular with
diagonal one in row order \(b\), column order \(a\).

For the path the \(a_i,b_j\) entry of \(Q_I\), \(i\le j\),
is one exactly when the whole interval \([i,j]\) is selected.
This follows by inverting the unit bidiagonal matrix on each run.
For the second graph it is one for a selected diagonal position
and otherwise when \(i,j\) are consecutive in the selected list.
Indeed on that list the all-ones upper triangle has inverse
the unit bidiagonal matrix. All other entries follow by symmetry
or vanish. In either graph summing over \emph{all} selections on a
prefix gives
\[
                   \Omega=a_1\wedge b_r .
\]
Here \(a\wedge b\) denotes \(ab^t+ba^t\). An index outside the
interval would cancel its entry. On the full interval exactly one
selection contributes. For example, on four path vertices the two
lower planes can be taken as \((a_1,b_1)\) and
\((a_1,b_1+b_2)\). On six, varying the last two signs gives
\(b_1,b_1+b_2,b_1,b_1+b_2+b_3\) as second vectors.
This explains the surviving endpoint without a disjointness
assumption.

\emph{Arbitrary subfields.}
A path already fails on the subspace generated by pairs one
and three of a six-vertex path. The middle pair is absent, so
the inverse for the union is the sum of the two separate
inverses and \(\Omega(W)=0\).

For the second graph let \(e_i\in W^*\) read the \(i\)-th bit
of a nonzero finite character space \(W\). Choose a shortest
interval \([i,j]\) whose readings span \(W^*\). If \(i=j\)
the sole nonzero selection contributes at \(a_i,b_i\).
Otherwise deleting either endpoint destroys spanning. Thus
\(e_i,e_j\) form a basis modulo the span of the interior
readings. There is exactly one \(w\in W\) with
\[
           e_i(w)=e_j(w)=1,\qquad e_k(w)=0\quad(i<k<j).
\]
These are precisely the conditions for \(i,j\) to be consecutive
in the selected list. Hence the \(a_i,b_j\) entry of
\(\Omega(W)\) is one.

Construct the second graph indefinitely by the successive prime
choice above. The supports are disjoint and every finite subfield
corresponds to a subspace supported on some finite prefix. Applying
(D1) proves the tower theorem. There are infinitely many choices at
each step.
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.
The author also used Claude (Anthropic) through Claude Code.

\clearpage
\phantomsection

\clearpage
\booktarget{epilogue}
\addcontentsline{toc}{section}{Epilogue. Returning to 431}
\begin{center}
{\raleway{8.3}\caps[132]{Epilogue}\par}\vspace{10pt}
{\displaytitle{Returning to 431}\par}
\vspace{7pt}\rule{26pt}{.4pt}
\end{center}
\medskip
\noindent
We began with two elliptic curves of conductor \(431\) and a question
about the parity of their point counts.
\[
 \begin{aligned}
 E_0\colon\quad &y^2+xy=x^3-1,\\
 E_1\colon\quad &y^2+xy+y=x^3-x^2-9x-8.
 \end{aligned}
\]
At every odd prime of good reduction the two counts have the same
parity. We identified the two Galois modules of points of order two.
Under that identification, does the same nonzero point on each curve
reduce to the identity at two?

The answer was no. In the notation of the first volume the points
are \(P_1\) and \(P_2\). The difference is visible in the integral
Hecke algebra. We can now ask the question in a form that applies
throughout the collection.

\begin{quotation}\itshape
How much arithmetic information survives when we decompose an
integral object into its rational components?
\end{quotation}

\noindent
\textsc{I. Reconstruction.}
Reduce the four systems of eigenvalues at \(431\) separately and
one residual system remains. Reduce the order they generate together
and a four-dimensional algebra remains. Even the good odd traces
account for only three dimensions. The ordinary unit supplies the
fourth. The calculation explains how two points can have the same
residual data and different integral neighbourhoods.

\medskip\noindent
\textsc{II. Geometry.}
At \(431\cdot41\cdot61\) the same rational constituents occur in
an embedded dual, a Shimura Jacobian and an optimal quotient.
The multiplicities of the residual representation in their
torsion killed by the maximal ideal are respectively \(2,8,18\). An isogeny identifies
the rational Tate modules. Its effect on the lattices is part of
what we need to know.

\medskip\noindent
\textsc{III. Rational points.}
The global line at \(431\) is \(\langle P_1\rangle\). It meets the
local condition on \(E_0\) and misses the one on \(E_1\).
Thus the two Selmer dimensions are one and zero
(Theorem~\xref{III}{th:selmerline}). The second curve will be the one
we keep.

\clearpage
\noindent
\textsc{IV. Families.}
A related question arises even before we change the ground field.
On a cube of twists, how much do the individual tests tell us
about their joint behaviour? On a surviving four-dimensional cube
the third pairing bits sum to zero. A test at one vertex can be
forced by the other fifteen. This is a reciprocity law on the
family, with a precise survival hypothesis
(Theorem~\xref{IV}{th:overlap-reciprocity}).

\medskip\noindent
\textsc{V. Change of field.}
For a multiquadratic field \(F\) of degree \(n\), write
\(G=\Gal(F/\Q)\). The character projectors have a denominator.
Clearing it gives the integral identity
\[
  \sum_{\chi\in G^\vee} N_\chi=n\cdot 1,\qquad
  N_\chi=\sum_{\sigma\in G}\chi(\sigma)\sigma .
\]
On a Tate--Shafarevich class, \(N_\chi\) takes the signed trace
to the rational twist and then restricts back. If the rational
two-primary groups all vanish, every summand acts by zero.
Consequently \(n\) kills the group over \(F\). Dividing by \(n\)
would lose the very information we are seeking.

\medskip
We can choose the information on one side of that boundary.
In Theorem~\ref{th:prescribetower} we prescribe a doubled finite
two-group for every nontrivial character of a single tower.
Over each finite subfield the character groups give exactly the
image of multiplication by the degree. What can happen on the
other side, when that image is zero? In a second tower the paired
primes of Section~\ref{sec:pairedpaths} leave a nonzero entry
in a sum of inverse matrices. This gives sharpness even over
subfields generated by products of the chosen square roots.

\paragraph{The return to \(431\).}
By Theorem~\ref{th:pathtower}, there is a single infinite totally
real multiquadratic extension \(F_\infty/\Q\) such that for every
finite subfield \(F\), writing \(G=\Gal(F/\Q)\), we have
\[
 \boxed{\begin{aligned}
 \Sel_2(E_1^\chi/\Q)&=0 &&(\chi\in G^\vee),\\
 \operatorname{rank} E_1(F)&=0,\\
 \exp\bigl(\Sha(E_1/F)[2^\infty]\bigr)&=[F:\Q].
 \end{aligned}}
\]
The first equality includes the trivial character. By the Kummer
sequence it rules out even a single element of order two in the
Tate--Shafarevich group of any of these twists over \(\Q\).

\medskip
\noindent
The two-primary groups of the rational twists all vanish.
Over the fields of the tower the exponent grows without bound.
\clearpage
\endgroup

\newgeometry{hmargin=27.5mm,top=28mm,bottom=26mm,headsep=7mm}
\begingroup
\title{Computational Index}
\subtitle{Levels and reproducible inputs}
\runningtitle{Computational Index}
\author{Roy van Rijn}
\date{}
\bookstart{computations-index}{0}{Computational index}
\maketitle
\noindent Roman numerals identify the volume. In Volume I a second
number specifies the paper. The columns distinguish inputs from
conclusions. All files belong to the computations archive.
\paragraph{Cotangent directions and regular determinants.}
For Conjecture~\xref{I.1}{conj:cubic-cotangent} the level tests use
\texttt{check\_cotangent\_rows.gp} for the field inputs and
\texttt{check\_cotangent\_rows.py} for the total sign, the conditional
count of maps modulo four and the comparison of Theorem~\xref{I.3}{th:row-slice}
with the stored tables. At \(67\cdot7^2\cdot23^2\) use
\texttt{check\_hecke\_witt.py} for Corollary~\xref{I.3}{cor:witt-square}.

\paragraph{Length and signs.}

Put \(u=1+W_N\), where \(W_N\) is Fricke. Write \(s=\dim uA\)
and \(M\) for residual multiplicity as in Theorem~\xref{I.1}{th:free}.
Each row assumes its cited hypotheses. The first
row is the fixed-point count of Theorem~\xref{I.1}{th:frickequot}.
It also gives \(s=4\) for both systems at \(354871\). Thus the
two blocks have the same dimension of congruences between
opposite Fricke signs (Corollary~\xref{I.1}{cor:frickesigns}).

\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llccc@{}}
\toprule
Regime & Result & \(\dim A\) & \(\dim uA\) & Type\\
\midrule
Odd-order dihedral & \xref{I.1}{th:frickequot} & \(2|P|+2s\) & \(s\) & \(2M-1\)\\
Prime, odd class number & \xref{I.1}{th:primenormal} & \(2r\) & \(r-1\) & 3\\
Elementary \(P\), \(S_0(V)=0\) & \xref{I.3}{th:mindih} & \(2r|P|\) & \((r-1)|P|\) & 3\\
Cubic, \(m\ge4\) & \xref{I.3}{th:position} & \(2|P|+8|P|/m\) & \(4|P|/m\) & 3\\
Dihedral, \(m\ge4\) & \xref{I.3}{th:oddorder} & \(2|P|+8|P|/m\) & \(4|P|/m\) & 3\\
Real pair & \xref{I.1}{th:real} & 8 & 4 & 3\\
\(A_5\) at \(212651\) & \xref{I.2}{cor:icosa} & 8 & 4 & 3\\
\(A_5\) at \(169019\) & \xref{I.2}{th:169019} & 18 & 9 & 3\\
Hilbert, norm \(40289\) & \xref{I.1}{th:hilbertfull} & 6 & 1 & 5\\
Cubic, \(3407,83591\) & \xref{I.2}{th:3407} & \(16,24\) & \(7,11\) & 3\\
\bottomrule
\end{tabular}
\end{center}
Type means socle dimension. In the Hilbert row the rank is computed on the order.\normalsize

\paragraph{Prime icosahedral example.}
For \(p=1\,628\,697\,788\,147\) use \texttt{check\_a5\_sextic.py}.
Theorem~\xref{I.2}{th:sextic} gives the class group formula and
Theorem~\xref{I.2}{th:five} applies it. These are field calculations.

\section*{Levels and reproducible inputs}

Scripts are named
\texttt{check\_}\(s\)\texttt{.py}, with \(s\) the stem in the script column.
A field test supplies the inputs to a written proof. A symbol test
constructs an independent Hecke action. A table test reads a stored
algebra. Rows for level changes name the base system.

\begin{center}
\fontsize{9.8}{11.35}\selectfont
\renewcommand{\arraystretch}{1.025}
\setlength{\tabcolsep}{1.35pt}
\begin{tabular}{@{}rlllc@{}}
\toprule
Level & Defining polynomial or system & Claim or input & Script stem & Data\\
\midrule
23 & \(x^3-x-1\) & field, dimension & \texttt{prime\_boundaries} & S\\
67 & \(A_5\), Cor.~\xref{I.2}{cor:67} & signs, square at \(7,23\) & \texttt{sign\_freeness} & S\\
127 & \(T_3^3+T_3^2+1=0\) residually & opposite signs & \texttt{fricke\_127} & S\\
431 & \(x^3-x-8\) & first prime, unit & \texttt{prime\_depth} & S\\
    & degree-\(24\) orbit & integral projectors & \texttt{manin\_431} & S\\
    & \(13,37,41,7\cdot13\) & products, new types & \texttt{squarefree\_431} & S\\
    & \(73,79,239,743\) & cycle and transitions & \texttt{selmer\_line} & S\\
    & \(73,79,239,743\) & pairing and lift tests & \texttt{selmer\_line} & S\\
    & \(13,31,43,37\) & lines and parity & \texttt{selmer\_line} & S\\
    & \(79,113,1327,2963\) & two values and \(\Sha[2]\) & \texttt{selmer\_line} & S\\
    & \(13,31,37\) & signs and depths & \texttt{431\_signs} & S\\
    & tower and \(12653\) & moving residues & \texttt{independent\_flips} & S\\
    & \(13,37,181,373\) & rows, norm at \(37\) & \texttt{431\_raises\_field} & S\\
    & raises at \(181,373\) & symbols, products & \texttt{431\_raises\_symbols} & S\\
503 & \(x^3-13x-20\) & raise at \(37\) & \texttt{raised\_primes} & S\\
    & at \(41\), also base \(431\) & Selmer lines & \texttt{selmer\_line} & S\\
1319 & degree-\(69\) orbit & Manin index \(4\) & \texttt{manin\_1319} & S\\
1559 & \(x^3+x^2-30x+56\) & raise at \(37\) & \texttt{raised\_primes} & S\\
1607 & \(x^3+x^2-18x-40\) & norm at \(11\) & \texttt{raised\_primes} & S\\
1999 & \(x^3-17x-32\) & raise at \(17\) & \texttt{raised\_primes} & S\\
    & all four raises & symbols, products & \texttt{raised\_symbols} & S\\
2351 & \(x^3-x^2+6x+16\) & field, depth & \texttt{prime\_depth} & S\\
2351 & same field & two Wiles defects & \texttt{wiles\_2351} & S\\
      & same system & symbols, length 6 & \texttt{dyadic\_position} & S\\
2631 & \(x^3-x^2+14x-8\) & field, \(Y^2J=J^2\) & \texttt{dihedral\_fields} & S\\
3095 & \(x^3-13x-28\) & unit pattern & \texttt{residue\_patterns} & S\\
3407 & \(x^3-x^2+10x+16\) & unit pattern & \texttt{residue\_patterns} & S\\
     & same system & trace image & \texttt{prime\_boundaries} & S\\
     & same system & cubic, chains & \texttt{cubic\_parity}, \texttt{cubic\_chains} & S\\
3431 & \(x^3-x^2+14x-16\) & ramified bits & \texttt{ramified\_classes} & S\\
     & same system & four products & \texttt{independent\_flips} & S\\
3471 & \(x^3-x^2+6x-24\) & tensor factor & \texttt{genus\_splitting} & S\\
4481 & \(x^3-17x-8\) & symbols, products & \texttt{opening\_operators} & M\\
5603 & \(431\cdot13\) & orbit of degree \(106\) & \texttt{manin\_431} & S\\
5791 & \(x^3-x^2-6x+32\) & field, depth & \texttt{prime\_depth} & S\\
      & same system & symbols, length 8 & \texttt{dyadic\_position} & S\\
6527 & quintic, Cor.~\xref{I.3}{cor:dihedral} & field, \(Y^2J=0\) & \texttt{dihedral\_fields} & S\\
7223 & \(x^3-x^2-2x-32\) & presentation, \(J^3\ne0\) & \texttt{7223\_symbols} & S\\
     & same system & slice rank & \texttt{index\_two\_tables} & T\\
8623 & \(y^3-5y-36\) & field, seed at \(71\) & \texttt{manin\_431} & S\\
10487 & \(x^3-x^2+2x-40\) & quartic reading & \texttt{10487\_field} & S\\
 & four fields in \S\xref{I.3}{sec:fourier} & odd coefficients & \texttt{fourier\_support} & S\\
10567 & \(x^3-x^2-14x-40\) & depth, correction & \texttt{deep\_symbols} & S\\
10799 & \(x^3-x-40\) & depth, correction & \texttt{deep\_symbols} & S\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\begin{center}
\fontsize{9.8}{11.35}\selectfont
\renewcommand{\arraystretch}{1.025}
\setlength{\tabcolsep}{1.35pt}
\begin{tabular}{@{}rlllc@{}}
\toprule
Level & Defining polynomial or system & Claim or input & Script stem & Data\\
\midrule
11321 & \(x^3-29x-44\) & symbols, products & \texttt{opening\_operators} & M\\
12599 & \(x^3+23x-8\) & field, \(Y^2J=0\) & \texttt{dihedral\_fields} & S\\
13823 & \(x^3-x^2+22x+16\) & table, conductor & \texttt{index\_two\_tables} & T\\
      & same system & ramified bits & \texttt{ramified\_classes} & S\\
14351 & \(x^3-x^2-20x-92\) & field, length 48 & \texttt{index\_two\_14351} & S\\
17831 & septic, Cor.~\xref{I.3}{cor:dihedral} & field, length 16 & \texttt{dihedral\_fields} & S\\
      & same system & symbols, pencil & \texttt{17831\_symbols} & S\\
23991 & \(x^3-x^2+28x+96\) & field, length 80 & \texttt{one\_cyclic\_factor} & P\\
26855 & \(x^3-x^2-30x-80\) & field, level marks & \texttt{field\_26855} & P\\
      & same system & kernel, theta & \texttt{kernel\_26855}, \texttt{mixed\_26855} & P\\
36191 & \(x^3+41x-106\) & class characters & \texttt{prime\_directions} & S\\
37087 & \(x^3-x^2+28x+128\) & auxiliary primes & \texttt{separate\_primes} & S\\
38519 & \(x^3-x^2+18x+64\) & field, length 72 & \texttt{one\_cyclic\_factor} & P\\
40289 & norm over \(\Q(\sqrt5)\) & units, comparison & \texttt{hilbert\_40289} & S\\
 & same system & divided products & \texttt{hilbert\_defect} & S\\
59471 & \(x^3-x^2+26x-88\) & Hilbert symbol & \texttt{59471\_field} & S\\
      & same system & symbols, cubics & \texttt{59471\_symbols} & S\\
83591 & \(x^3-x^2-4x+224\) & cubic, chains & \texttt{cubic\_parity}, \texttt{cubic\_chains} & S\\
165783 & \(x^3-x^2-48x-624\) & norm, rank 8 & \texttt{two\_factors} & S\\
169019 & \(A_5\), Prop.~\xref{I.2}{prop:169019} & sieve, three chains & \texttt{a5\_readings} & S\\
212651 & \(A_5\), Cor.~\xref{I.2}{cor:icosa} & both quintics, signs & \texttt{a5\_integral} & S\\
 & raises at \(107,631\) & inertia and traces & \texttt{a5\_transvection} & S\\
231519 & \(x^3-x^2+58x-96\) & lift and powers & \texttt{lift\_231519}, \texttt{powers\_231519} & S\\
      & same system & test rows & \texttt{reciprocity\_231519} & S\\
345991 & \(x^3-x^2+46x-208\) & field, length 32 & \texttt{residue\_patterns} & S\\
354871 & degree 17, App.~\xref{I.3}{app:certificate} & field, inert tests & \texttt{order17\_orbits} & S\\
 & same system & Hilbert functions & \texttt{354871\_symbols} & S\\
 & same system & prime rank counts & \texttt{354871\_ranks} & S\\
433223 & \(x^3-x^2+14x+248\) & field, length 64 & \texttt{index\_two\_complement} & S\\
546431 & \(x^3-x^2-22x-280\) & field, length 32 & \texttt{fricke\_546431} & S\\
893751 & \(x^3-x^2+94x+72\) & field, length 64 & \texttt{dyadic\_position} & S\\
918461 & \(431\cdot2131\) & \(j=7\) & \texttt{918461\_symbols} & S\\
3640657 & \(431\cdot8447\) & \(j=9\) & \texttt{raised\_brandt} & S\\
16774951 & \(431\cdot38921\) & \(j=9\) & \texttt{raised\_brandt} & S\\
67802599 & \(x^3-x^2+210x-3016\) & norm, zero map & \texttt{two\_factors} & S\\
24151183615 & \(x^3-17x-59816\) & six level primes & \texttt{prime\_directions} & S\\
49 digits & Section~\xref{I.3}{sec:normplane} & \(e(A)\ge14\) & \texttt{prime\_fourteen} & S\\
\bottomrule
\end{tabular}
\end{center}

\small\paragraph{Reading the index.}
At \(107,631,3319\) above \(212651\), \texttt{a5\_transvection}
checks fields and cross readings.
At \(212651,5603\), \texttt{hecke\_betti} gives four free covers.
At \(17677,97079\) use \texttt{raised\_depth} for norms and
\texttt{deep\_symbols} for symbols.
\texttt{raised\_reciprocity} checks the P2 readings at
\(7327,97079,175547,17677\). Add \texttt{-{}-single-orbit} for P5.5.
For the predictions at \(7327,175547\) use \texttt{raised\_symbols}.
The octic classes at \(5791,59471\) and the cubic products there
and at \(7223\) use \texttt{cubic\_marks}.
S denotes inputs supplied or constructed by the checker.
Other letters identify files under \texttt{data/}. For M read
\texttt{replay/hecke\_mod2\_}\(N\)\texttt{.json.gz}. For T use
\texttt{named/named\_}\(N\)\texttt{.json} and \texttt{dihedral\_quotient.json}.
P records a prediction in \texttt{pilot/prediction\_}\(n\)\texttt{.json}
with \(n=38519\) for the one-factor script and \(26855\) otherwise.

For \(3283,35443,1736707\) over \(67\) and \(219569,195734561\)
over \(4481\), see \texttt{check\_ramification\_7.py} and
Section~\xref{I.3}{app:slices}. On the four-cycle, \texttt{-{}-pairings}
checks first pairings, \texttt{-{}-lifting} radical counts, isogeny and
orthogonal reduction. Theorem H of Volume IV proves the distribution
separately. For the curve of conductor \(4\,908\,176\,711\), use
\texttt{check\_squarefree\_four.py} with the local certificate in
Section~\xref{V}{app:four}.
\normalsize

\clearpage
\section*{From the local equations to arithmetic}
\noindent
The names below abbreviate \texttt{replay/check\_}\emph{name}\texttt{.py}.
The file \texttt{COMMANDS.md} in the archive gives the complete commands,
including the interpreter, options and any auxiliary programs.

\paragraph{I.1. The length-twelve comparison (\xref{I.1}{th:twelve}).}
Use \texttt{minimal\_cubic\_twelve} for the field tests. The
comparison also requires the paired forms and the conormal
calculation in Section~\xref{I.1}{sec:balanced-signs}.

\paragraph{I.2. Local type and generators (\xref{I.2}{th:scalar}, \xref{I.2}{th:six}).}
Use \texttt{scalar\_raises} for the local rings and the single-prime
checks. For the lower bound of six at \(1884598182272715599\),
\texttt{a5\_six} tests the characters in the sextic field.
It checks ramification at the finite and real places and
the identity matrix on the four probe primes. The probes certify
independence even if there are further characters.

\paragraph{I.3. Powers and comparison maps.}
For the shifts in~\xref{I.3}{th:powers} and~\xref{I.3}{th:fourth}
use \texttt{filtered\_squares} with \texttt{-{}-shared},
\texttt{cubic\_parity} and \texttt{cubic\_chains}.
The calculation over \(\mathbf Q(\sqrt{-7})\)
in~\xref{I.3}{th:obstruction431} uses \texttt{bianchi\_431\_galois},
\texttt{bianchi\_431} and \texttt{bianchi\_coefficients}.
For both discriminants in~\xref{I.3}{th:persist431} run
\texttt{bianchi\_31} with \texttt{-{}-both}. Use
\texttt{bianchi\_marks} for~\xref{I.3}{th:marktrace} and~\xref{I.3}{th:fibre31}.

\begingroup\raggedright
\paragraph{I.3. Testing the missing relation.}
Run \texttt{check\_bianchi\_points.py} on the two Smith tables.
It checks the obstruction at \(-7\) and the finite reductions for
Theorem~\xref{I.3}{th:bianchi-minimum-detector}. For~\xref{I.3}{th:bianchi-full}
use \texttt{check\_bianchi\_full.py} for both trace ranks and the
integral images. It does not verify the local marks.

\paragraph{II. Sign bounds and polarisation.}
Use \texttt{manin\_sign\_bound} for the two finite ranges
in~\xref{II}{th:signsurvey}. For the local kernels at
\(431\cdot41\cdot61\) in~\xref{II}{th:polarisation},
use \texttt{scalar\_polarisation}.

\paragraph{II. The Jacquet--Langlands packet.}
Use \texttt{integral\_jl}, \texttt{jl\_components} and
\texttt{jl\_minima} for the packet and the directed degrees
(\xref{II}{th:jlpacket}, \xref{II}{th:minima}).

\clearpage
\paragraph{III and IV. Local lines and higher pairings.}
For~\xref{III}{th:twoscalar} use \texttt{scalar\_selmer}.
The infinitude assertion in~\xref{III}{th:fixedsigngaps} is separate.
The two prime outcomes and the product law
(\xref{IV}{th:primebits}, \xref{IV}{th:pairlaw}) use
\texttt{prime\_pairing} and \texttt{pairing\_graph}.
Use \texttt{shared\_planes} for~\xref{IV}{th:planes} and
\texttt{selmer\_companionship} with \texttt{-{}-symbols}
for the separation at \(13361\) in~\xref{III}{th:separation}.
For the finite examples in~\xref{III}{th:squareframe} and
\xref{III}{th:fivetwists} use \texttt{selmer\_inverse} and
\texttt{dyadic\_5603}, respectively. The second check concerns
five twists. The rank densities use the finiteness theorem cited in Volume III, Chapter 8.

For~\xref{V}{th:eight}, \texttt{squarefree\_eight} checks the
squarefree conductor \(154342503767\) and the halving data.
For~\xref{III}{th:depthten} use \texttt{raised\_reciprocity}
with \texttt{-{}-through-six} and \texttt{raised\_brandt}
with argument \(30253\).

Use \texttt{pairing\_cubes} and \texttt{growing\_pairings} for
the finite tests in~\xref{IV}{th:uniformcube} and~\xref{IV}{th:largest}.
The routines \texttt{prime\_spin} and \texttt{prime\_shorter}
check finite inputs. The individual prime law in~\xref{IV}{th:spinsums}
uses a short-sum hypothesis.

\paragraph{IV. Overlapping supports and fluctuations.}
Three tests concern the passage from a single pairing to a family.
Use \texttt{overlapping\_cubes} for the character sum,
\texttt{shuffled\_graph} for the likelihood identity and
\texttt{selmer\_origin} for binary quadratic tables.
For Theorems~\xref{IV}{th:sixteen-threshold} and~\xref{IV}{th:eight-count}
use \texttt{check\_exact\_sixteen.py} and \texttt{check\_eight\_count.py}.
For the two marks in Theorem~\xref{IV}{th:two-marks-fixed} use
\texttt{two\_marks}. The Sage run with \texttt{--theta} also
checks the three coefficients. Use \texttt{trace\_pairings} for
the two pairings above 2393 and the seven fields in
Proposition~\xref{V}{prop:explicitfields}.

\paragraph{III--V. Marks, lifting and spins.}
Use \texttt{selmer\_spectrum} for the local matrix and label
calculations in Theorem~\xref{III}{th:keepmarks}. For
Theorem~\xref{IV}{th:marked-completion}, \texttt{graph\_realisation}
counts graph completions and lifts marked isometries on two
planes. The program \texttt{lifting\_universality} checks the
carry and the first small fibres in Section~\xref{IV}{sec:histories}.
For Theorem~\xref{IV}{th:spin-tail}, \texttt{spin\_sieve} checks the
finite convolution identities. These checks do not estimate the
error terms in the distribution theorems.

\paragraph{V. Kummer surfaces.}
The PARI/GP files \texttt{check\_kummer\_quartics.gp} and
\texttt{check\_kummer\_norms.gp} verify the marked quartics,
Fisher's coefficient, local residues and the sign at \(937\).
The second script compares the sign with rank bounds and pairing
data through \(3000\). It treats \(1969\) separately because the
binary Selmer space there is larger than the marked plane.
See Section~\xref{V}{sec:twoquartics} and
Theorem~\xref{V}{th:quartic-outcomes}.

\paragraph{V. From twists to field extensions.}
Use \texttt{squarefree\_lifting}
for~\xref{V}{th:liftbit} and \texttt{equal\_four} for the examples
in~\xref{V}{th:equalfour} and~\xref{V}{th:bifield}.

For the two proper-subfield diagrams in~\xref{V}{th:properfields},
\texttt{proper\_subfields} tests the formal modules in ranks two
to five. The argument choosing primes is separate.
For~\xref{V}{th:octiclaw}, \texttt{equal\_four\_law} checks the Smith
forms in all \(32\) cases. The tensor tests use formal inputs.
For~\xref{V}{th:brauertower}, \texttt{brauer\_tower} verifies the
quartic and the first two radicands \(721,14017\).
For Theorem~\xref{V}{th:pathtower}, \texttt{paired\_paths} checks
the matrix identities on up to six pairs. The argument for
arbitrary subspaces is in Section~\xref{V}{sec:pairedpaths}.
\par\endgroup
\clearpage
\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\itemsep}{.3pt}
\bibitem{I.1-Allen5}
P. B. Allen, \emph{Modularity of nearly ordinary 2-adic residually
dihedral Galois representations},
\href{https://arxiv.org/abs/1301.1113v2}{arXiv:1301.1113v2}.
\bibitem{I.1-AllenWatkins}
P. B. Allen, \href{https://patrick-allen.github.io/research/watkins.pdf}{\emph{Powers of 2 in the modular degree via 2-adic \(R=T\)}}, author's manuscript.
\bibitem{I.1-AvCodepth}
L. L. Avramov, \emph{A cohomological study of local rings of
embedding codepth 3},
\href{https://arxiv.org/abs/1105.3991v2}{arXiv:1105.3991v2}.
\bibitem{I.1-BG}
M. Bhargava and E. Ghate, \href{https://mathweb.tifr.res.in/~eghate/exotic.pdf}{\emph{On the average number of
octahedral newforms of prime level}},
Math. Ann. 344 (2009), 749--768.
\bibitem{I.1-BKM}
G. B\"ockle, C. B. Khare and J. Manning,
\emph{Wiles defect of Hecke algebras via local-global arguments},
with an appendix by N. Fakhruddin and C. Khare,
\href{https://arxiv.org/abs/2108.09729v2}{arXiv:2108.09729v2}.
\bibitem{I.1-CEram}
F. Calegari and M. Emerton, \emph{On the ramification of Hecke
algebras at Eisenstein primes},
\href{https://arxiv.org/abs/math/0311368v1}{arXiv:math/0311368v1}.
\bibitem{I.1-CG}
F. Calegari and D. Geraghty, \emph{Modularity lifting beyond
the Taylor--Wiles method},
\href{https://arxiv.org/abs/1207.4224}{arXiv:1207.4224}.
\bibitem{I.1-CS}
F. Calegari and J. Specter, \emph{Pseudo-representations of
weight one are unramified},
\href{https://arxiv.org/pdf/1906.10473}{arXiv:1906.10473}.
\bibitem{I.1-CesManin}
K. \v{C}esnavi\v{c}ius, \emph{The Manin constant in the semistable case},
\href{https://arxiv.org/abs/1703.02951v3}{arXiv:1703.02951v3}.
\bibitem{I.1-Conrad}
B. Conrad, \href{https://math.stanford.edu/~conrad/papers/kmpaper.pdf}{\emph{Arithmetic moduli of generalized elliptic curves}},
J. Inst. Math. Jussieu 6 (2007), 209--278.
\bibitem{I.1-CI}
J. B. Conrey and H. Iwaniec, \emph{Spacing of zeros of Hecke
\(L\)-functions and the class number problem},
\href{https://arxiv.org/pdf/math/0111012}{arXiv:math/0111012}.
\bibitem{I.1-DDT}
H. Darmon, F. Diamond and R. Taylor, \emph{Fermat's Last Theorem},
in Elliptic Curves, Modular Forms and Fermat's Last Theorem,
International Press, 1997, 2--140.
\bibitem{I.1-Delfs}
C. Delfs,
\href{https://d-nb.info/1093683937/34}{\emph{Isogenies and Endomorphism Rings of
Abelian Varieties of Low Dimension}}, doctoral dissertation,
University of Oldenburg (2015).
\bibitem{I.1-DV5}
L. Demb\'el\'e and J. Voight, \emph{Explicit methods for Hilbert
modular forms}, \href{https://arxiv.org/abs/1010.5727v2}{arXiv:1010.5727v2}.
\bibitem{I.1-DDW}
S. V. Deo, M. Dimitrov and G. Wiese, \emph{Unramifiedness of
weight one Hilbert Hecke algebras},
\href{https://arxiv.org/abs/1911.11196}{arXiv:1911.11196}.
\bibitem{I.1-DL}
B. de Smit and H. W. Lenstra, Jr.,
\href{https://pub.math.leidenuniv.nl/~smitbde/papers/bu-fermat-1995-desmit-lenstra.pdf}{\emph{Explicit construction of universal deformation rings}},
in Modular Forms and Fermat's Last Theorem, Springer, 1997, 313--326.
\bibitem{I.1-DWH}
M. Dimitrov and G. Wiese, \emph{Unramifiedness of Galois representations
attached to weight one Hilbert modular eigenforms mod \(p\)},
\href{https://arxiv.org/abs/1508.07722}{arXiv:1508.07722}.
\bibitem{I.1-DV}
D. S. Dummit and J. Voight, \emph{The 2-Selmer group of a number
field and heuristics for narrow class groups and signature ranks
of units}, appendix with R. Foote,
\href{https://arxiv.org/pdf/1702.00092}{arXiv:1702.00092}.
\bibitem{I.1-FLS5}
N. Freitas, B. V. Le Hung and S. Siksek,
\emph{Elliptic curves over real quadratic fields are modular},
\href{https://arxiv.org/abs/1310.7088v4}{arXiv:1310.7088v4}.
\bibitem{I.1-Ghitza}
A. Ghitza, \emph{Siegel modular forms (mod \(p\)) and algebraic
modular forms}, \href{https://arxiv.org/abs/math/0306224}{arXiv:math/0306224}.
\bibitem{I.1-HPW}
C. Hsu, A. Pozzi and C. Wang-Erickson,
\emph{Universal modularity conjectures for elliptic modular forms:
obstructions}, \href{https://arxiv.org/abs/2612.04287v1}{arXiv:2612.04287v1}.
\bibitem{I.1-HWW1}
C. Hsu, P. Wake and C. Wang-Erickson,
\emph{Explicit non-Gorenstein \(R=T\) via rank bounds I.
Deformation theory},
\href{https://arxiv.org/abs/2209.00536v3}{arXiv:2209.00536v3}.
\bibitem{I.1-HWW2}
C. Hsu, P. Wake and C. Wang-Erickson,
\emph{Explicit non-Gorenstein \(R=T\) via rank bounds II.
Computational aspects},
\href{https://arxiv.org/abs/2209.00556v2}{arXiv:2209.00556v2}.
\bibitem{I.1-KatzST}
N. M. Katz, \emph{Serre--Tate local moduli}, in
\emph{Surfaces alg\'ebriques}, Lecture Notes in Mathematics
868, Springer (1981), 138--202.
\href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf}{Author's copy}.
\bibitem{I.1-KM}
K. S. Kedlaya and A. Medvedovsky,
\href{https://doi.org/10.2140/obs.2019.2.325}{\emph{Mod-2 dihedral Galois representations of prime conductor}},
Open Book Ser. 2 (2019), 325--342.
\bibitem{I.1-KhW}
C. Khare and J.-P. Wintenberger, \href{https://www.math.ucla.edu/~shekhar/papers/results.pdf}{\emph{Serre's modularity
conjecture (I)}},
Invent. Math. 178 (2009), 485--504.
\bibitem{I.1-Kil}
L. J. P. Kilford, \emph{Some non-Gorenstein Hecke algebras
attached to spaces of modular forms},
\href{https://arxiv.org/abs/math/0105181v2}{arXiv:math/0105181v2}.
\bibitem{I.1-KW}
L. J. P. Kilford and G. Wiese, \emph{On the failure of the
Gorenstein property for Hecke algebras of prime weight},
\href{https://arxiv.org/abs/math/0612317}{arXiv:math/0612317}.
\bibitem{I.1-Koeck}
B. K\"ock, \emph{Galois structure of Zariski cohomology for weakly
ramified covers of curves},
\href{https://arxiv.org/abs/math/0207124v2}{arXiv:math/0207124v2}.
\bibitem{I.1-BCKdiff}
F. M. Bleher, T. Chinburg and A. Kontogeorgis,
\emph{Galois structure of the holomorphic differentials of curves},
\href{https://arxiv.org/abs/1707.07133}{arXiv:1707.07133}.
\bibitem{I.1-Kuramoto}
A. Kuramoto, \href{https://arxiv.org/abs/2509.00667v2}{\emph{On triple
quadratic residue symbols in real quadratic fields}}, arXiv:2509.00667v2.
\bibitem{I.1-Liu5}
T. Liu, \href{https://www.math.purdue.edu/~tongliu/pub/2BT.pdf}{\emph{The
correspondence between Barsotti--Tate groups and Kisin modules when
\(p=2\)}}, Theorem 2.2.1.
\bibitem{I.1-Martin}
K. Martin, \emph{Refined dimensions of cusp forms, and equidistribution
and bias of signs}, \href{https://arxiv.org/abs/1609.05386}{arXiv:1609.05386}.
\bibitem{I.1-MartinC}
K. Martin, \emph{Congruences for modular forms mod 2 and quaternionic
\(S\)-ideal classes}, \href{https://arxiv.org/abs/1701.07864}{arXiv:1701.07864}.
\bibitem{I.1-MilneADT}
J. S. Milne, \href{https://www.jmilne.org/math/Books/ADTnot.pdf}{\emph{Arithmetic Duality Theorems}},
2nd ed., BookSurge, 2006.
\bibitem{I.1-MilneANT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic Number Theory}},
version 3.08 (2020).
\bibitem{I.1-MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
version 4.03 (2020).
\bibitem{I.1-Ram}
R. Ramakrishna, \href{https://www.numdam.org/article/CM_1993__87_3_269_0.pdf}{\emph{On a variation of Mazur's deformation functor}},
Compositio Math. 87 (1993), 269--286.
\bibitem{I.1-Saito}
T. Saito, \emph{Hilbert modular forms and \(p\)-adic Hodge theory},
\href{https://arxiv.org/abs/math/0612077v2}{arXiv:math/0612077v2}.
\bibitem{I.1-Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/00M0}{Tag 00M0},
\href{https://stacks.math.columbia.edu/tag/07S7}{Tag 07S7}
and \href{https://stacks.math.columbia.edu/tag/0E97}{Tag 0E97}.
\bibitem{I.1-Stein}
W. Stein, \href{https://wstein.org/books/modform/modform/newforms.html}{\emph{Modular Forms, a Computational Approach}},
Grad. Stud. Math. 79, Amer. Math. Soc., 2007.
\bibitem{I.1-Stevenhagen}
P. Stevenhagen, \emph{R\'edei reciprocity, governing fields and negative Pell},
\href{https://arxiv.org/pdf/1806.06250}{arXiv:1806.06250}.
\bibitem{I.1-NTthesis}
N. Taylor, \href{https://knowledge.uchicago.edu/records/hk2aq-fnz66}{\emph{Lifts of modular forms coming from mod 2 Galois representations}},
Ph.D. thesis, University of Chicago (2021).
\bibitem{I.1-NT}
N. Taylor, \emph{On seven conjectures of Kedlaya and Medvedovsky},
J. Number Theory 231 (2022), 333--348.
References use \href{https://arxiv.org/pdf/2001.01814}{arXiv:2001.01814v1}.
\bibitem{I.1-WWE}
P. Wake and C. Wang-Erickson, \emph{The rank of Mazur's
Eisenstein ideal}, \href{https://arxiv.org/abs/1707.01894}{arXiv:1707.01894}.
\bibitem{I.1-WWEsq}
P. Wake and C. Wang-Erickson, \emph{The Eisenstein ideal with
squarefree level},
\href{https://arxiv.org/abs/1804.06400v3}{arXiv:1804.06400v3}.
\bibitem{I.1-WEinf}
C. Wang-Erickson, \emph{Presentations of non-commutative deformation
rings via \(A_\infty\)-algebras and applications to deformations
of Galois representations and pseudorepresentations},
\href{https://arxiv.org/abs/1809.02484v2}{arXiv:1809.02484v2}.
\bibitem{I.1-Wdi}
G. Wiese, \emph{Dihedral Galois representations and Katz modular
forms}, \href{https://arxiv.org/abs/math/0402163}{arXiv:math/0402163}.
\bibitem{I.1-Wmult}
G. Wiese, \emph{Multiplicities of Galois representations of weight
one}, with an appendix by N. Naumann,
\href{https://arxiv.org/abs/math/0612318}{arXiv:math/0612318}.
\bibitem{I.1-Wone}
G. Wiese, \emph{On Galois representations of weight one},
\href{https://arxiv.org/abs/1102.2302}{arXiv:1102.2302}.
\bibitem{I.1-Tama}
T. Tamagawa, \href{https://doi.org/10.3792/pja/1195571234}{\emph{On unramified extensions of algebraic function fields}},
Proc. Japan Acad. 27 (1951), 548--551.
\bibitem{I.1-Xiao}
S. Y. Xiao, \href{https://ora.ox.ac.uk/objects/uuid:3b384b81-e797-47e2-93f4-119b22885bd8/files/md7981a2ab74cfc3e84bc81578d2e10a7}{\emph{Square-free values of decomposable forms}},
Canad. J. Math. 70 (2018), 1390--1415.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\itemsep}{2pt}
\bibitem{I.2-ARSsat}
A. Agashe, K. A. Ribet and W. A. Stein,
\href{https://www.math.fsu.edu/~agashe/math/moddeg3.pdf}{\emph{The modular degree,
congruence primes, and multiplicity one}}, in \emph{Number Theory,
Analysis and Geometry}, Springer (2012), 19--49.
\bibitem{I.2-AHS}
L. L. Avramov, I. B. Henriques and L. M. \c Sega,
\emph{Quasi-complete intersection homomorphisms},
\href{https://arxiv.org/abs/1010.2143v4}{arXiv:1010.2143v4}.
\bibitem{I.2-BG}
M. Bhargava and E. Ghate, \href{https://mathweb.tifr.res.in/~eghate/exotic.pdf}{\emph{On the average number of
octahedral newforms of prime level}},
Math. Ann. 344 (2009), 749--768.
\bibitem{I.2-BKMin}
S. Bloch and K. Kato, \href{https://virtualmath1.stanford.edu/~conrad/BSDseminar/refs/BKTamagawa.pdf}{\emph{L-functions and Tamagawa numbers of motives}},
in \emph{The Grothendieck Festschrift}, I (1990), 333--400.
\bibitem{I.2-Carayol}
H. Carayol, \href{https://doi.org/10.24033/asens.1512}{\emph{Sur les
repr\'esentations \(\ell\)-adiques associ\'ees aux formes modulaires
de Hilbert}}, Ann. Sci. \'Ecole Norm. Sup. (4) 19 (1986), 409--468.
\bibitem{I.2-CesManin}
K. \v{C}esnavi\v{c}ius, \emph{The Manin constant in the semistable case},
\href{https://arxiv.org/abs/1703.02951v3}{arXiv:1703.02951v3}.
\bibitem{I.2-DDT}
H. Darmon, F. Diamond and R. Taylor, \emph{Fermat's Last Theorem},
in Elliptic Curves, Modular Forms and Fermat's Last Theorem,
International Press, 1997, 2--140.
\bibitem{I.2-DelWeil}
P. Deligne, \href{https://www.numdam.org/item/PMIHES_1974__43__273_0.pdf}{\emph{La conjecture de Weil. I}},
Publ. Math. IH\'ES 43 (1974), 273--307.
\bibitem{I.2-DJRlarge}
L. V. Dieulefait, J. Jim\'enez Urroz and K. A. Ribet,
\href{https://doi.org/10.1007/s40993-015-0003-9}{\emph{Modular forms with large coefficient fields via congruences}},
Res. Number Theory 1 (2015), Article 2.
\bibitem{I.2-DW}
S. V. Deo and G. Wiese, \emph{Dihedral universal deformations},
\href{https://arxiv.org/pdf/1805.05438}{arXiv:1805.05438}.
\bibitem{I.2-KimOta}
C.-H. Kim and K. Ota, \emph{On the quantitative variation of
congruence ideals and integral periods of modular forms},
\href{https://arxiv.org/abs/1905.02926v4}{arXiv:1905.02926v4}.
\bibitem{I.2-KhW}
C. Khare and J.-P. Wintenberger, \href{https://www.math.ucla.edu/~shekhar/papers/results.pdf}{\emph{Serre's modularity
conjecture (I)}},
Invent. Math. 178 (2009), 485--504.
\bibitem{I.2-KhWII}
C. Khare and J.-P. Wintenberger,
\href{https://www.math.ucla.edu/~shekhar/papers/proofs.pdf}{\emph{Serre's modularity conjecture (II)}},
Invent. Math. 178 (2009), \href{https://doi.org/10.1007/s00222-009-0206-6}{doi:10.1007/s00222-009-0206-6}.
\bibitem{I.2-KW}
L. J. P. Kilford and G. Wiese, \emph{On the failure of the
Gorenstein property for Hecke algebras of prime weight},
\href{https://arxiv.org/abs/math/0612317}{arXiv:math/0612317}.
\bibitem{I.2-LHL}
B. V. Le Hung and C. Li, \emph{Level raising mod 2 and arbitrary
2-Selmer ranks}, \href{https://arxiv.org/abs/1501.01344}{arXiv:1501.01344}.
\bibitem{I.2-LingO}
S. Ling and J. Oesterl\'e,
\href{https://doi.org/10.24033/ast.75}{\emph{The Shimura subgroup of \(J_0(N)\)}},
Ast\'erisque 196--197 (1991), 171--203.
\bibitem{I.2-Liu5}
T. Liu, \href{https://www.math.purdue.edu/~tongliu/pub/2BT.pdf}{\emph{The
correspondence between Barsotti--Tate groups and Kisin modules when
\(p=2\)}}, Theorem 2.2.1.
\bibitem{I.2-MartinMaeda}
K. Martin, \href{https://doi.org/10.1090/proc/15328}{\emph{An on-average Maeda-type conjecture in the level aspect}},
Proc. Amer. Math. Soc. 149 (2021), 1373--1386.
\bibitem{I.2-McS}
W. G. McCallum and R. T. Sharifi,
\href{https://www.math.ucla.edu/~sharifi/publ/pairing.pdf}{\emph{A cup product in the Galois cohomology of number fields}},
author version, 2003.
\bibitem{I.2-MilneADT}
J. S. Milne, \href{https://www.jmilne.org/math/Books/ADTnot.pdf}{\emph{Arithmetic Duality Theorems}},
2nd ed., BookSurge, 2006.
\bibitem{I.2-MilneANT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic Number Theory}},
version 3.08 (2020).
\bibitem{I.2-MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
version 4.03 (2020).
\bibitem{I.2-RibComp}
K. A. Ribet, \href{https://math.berkeley.edu/~ribet/Articles/invent_100.pdf}{\emph{On
modular representations of \(\mathrm{Gal}(\overline{\Q}/\Q)\) arising from
modular forms}}, Invent. Math. 100 (1990), 431--476.
\bibitem{I.2-RibRaise}
K. A. Ribet, \href{https://math.berkeley.edu/~ribet/Articles/dpp.pdf}{\emph{Raising
the levels of modular representations}}, in \emph{S\'eminaire de
th\'eorie des nombres, Paris 1987--88}, Progr. Math. 81,
Birkh\"auser (1990), 259--271.
\bibitem{I.2-Rouse}
J. Rouse, \emph{Integers represented by positive-definite quadratic
forms and Petersson inner products},
\href{https://arxiv.org/pdf/1802.03437v1}{arXiv:1802.03437v1}.
\bibitem{I.2-Saito}
T. Saito, \emph{Hilbert modular forms and \(p\)-adic Hodge theory},
\href{https://arxiv.org/abs/math/0612077v2}{arXiv:math/0612077v2}.
\bibitem{I.2-AVS}
A. V. Sutherland,
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes19.pdf}{\emph{The analytic class number formula}},
MIT 18.785, Lecture 19 (2021).
\bibitem{I.2-NTAdj}
J. Newton and J. A. Thorne,
\href{https://arxiv.org/abs/1912.11265}{\emph{Adjoint Selmer groups of automorphic Galois representations of unitary type}},
J. Eur. Math. Soc. 25 (2023), 1919--1967.
\bibitem{I.2-TWweak}
P. Tsaknias and G. Wiese, \emph{Topics on modular Galois representations
modulo prime powers}, in Algorithmic and Experimental Methods in Algebra,
Geometry, and Number Theory, Springer (2018), 741--763.
\href{https://arxiv.org/pdf/1612.05017}{arXiv:1612.05017}.
\bibitem{I.2-Tung}
S.-N. Tung, \emph{On the modularity of 2-adic potentially semi-stable deformation rings},
\href{https://arxiv.org/abs/1908.06174v3}{arXiv:1908.06174v3}.
\bibitem{I.2-VenDH}
A. Venkatesh, \emph{Derived Hecke algebra and cohomology of
arithmetic groups},
\href{https://arxiv.org/abs/1608.07234v3}{arXiv:1608.07234v3}.
\bibitem{I.2-WilesMod}
A. Wiles, \href{https://doi.org/10.2307/2118559}{\emph{Modular elliptic curves and Fermat's Last Theorem}},
Ann. of Math. (2) 141 (1995), 443--551.
\bibitem{I.2-Wmult}
G. Wiese, \emph{Multiplicities of Galois representations of weight
one}, with an appendix by N. Naumann,
\href{https://arxiv.org/abs/math/0612318}{arXiv:math/0612318}.
\bibitem{I.2-Wone}
G. Wiese, \emph{On Galois representations of weight one},
\href{https://arxiv.org/abs/1102.2302}{arXiv:1102.2302}.
\bibitem{I.2-SnowMin}
A. Snowden, \emph{Singularities of ordinary deformation rings},
\href{https://arxiv.org/abs/1111.3654}{arXiv:1111.3654}.
\bibitem{I.2-DGpairs}
M. T. Dibaei and M. Gheibi,
\emph{Sequence of exact zero-divisors},
\href{https://arxiv.org/abs/1112.2353}{arXiv:1112.2353}.
\bibitem{I.2-AllenWatkins}
P. B. Allen, \href{https://patrick-allen.github.io/research/watkins.pdf}{\emph{Powers of 2 in the modular degree via 2-adic \(R=T\)}}, author's manuscript.
\bibitem{I.2-GalVen}
S. Galatius and A. Venkatesh, \emph{Derived Galois deformation rings},
\href{https://arxiv.org/abs/1608.07236v3}{arXiv:1608.07236v3}.
\bibitem{I.2-CaiD}
Y. Cai, \emph{Derived deformation rings allowing congruences},
\href{https://arxiv.org/abs/2108.13135v1}{arXiv:2108.13135v1}.
\bibitem{I.2-FengSH}
T. Feng, \emph{The spectral Hecke algebra},
\href{https://arxiv.org/abs/1912.04413v3}{arXiv:1912.04413v3}.
\bibitem{I.2-MorrowAQ}
M. Morrow, \emph{Pro unitality and pro excision in algebraic
\(K\)-theory and cyclic homology},
\href{https://arxiv.org/abs/1404.4179v2}{arXiv:1404.4179v2}.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\parskip}{1.2pt}\setlength{\itemsep}{0.7pt}
\bibitem{I.3-Allen5}
P. B. Allen, \emph{Modularity of nearly ordinary 2-adic residually
dihedral Galois representations},
\href{https://arxiv.org/abs/1301.1113v2}{arXiv:1301.1113v2}.
\bibitem{I.3-BNcoeff}
J. Bella\"iche and J.-L. Nicolas,
\href{https://doi.org/10.1007/s11139-014-9645-9}{\emph{Parit\'e des coefficients de formes modulaires}},
Ramanujan J. \textbf{40} (2016), 1--44.
\bibitem{I.3-BScoeff}
J. Bella\"iche and K. Soundararajan,
\href{https://doi.org/10.2140/ant.2015.9.1825}{\emph{The number of nonzero coefficients of modular forms (mod \(p\))}},
Algebra Number Theory \textbf{9} (2015), 1825--1856.
\bibitem{I.3-BG}
M. Bhargava and E. Ghate, \href{https://mathweb.tifr.res.in/~eghate/exotic.pdf}{\emph{On the average number of
octahedral newforms of prime level}},
Math. Ann. 344 (2009), 749--768.
\bibitem{I.3-BVrank}
M. Bhargava and I. Varma,
\emph{On the mean number of 2-torsion elements in the class groups,
narrow class groups, and ideal groups of cubic orders and fields},
\href{https://arxiv.org/abs/1402.5738v1}{arXiv:1402.5738v1}.
\bibitem{I.3-BTTstats}
M. Bhargava, T. Taniguchi and F. Thorne,
\emph{Improved error estimates for the Davenport--Heilbronn theorems},
\href{https://arxiv.org/abs/2107.12819v2}{arXiv:2107.12819v2}.
\bibitem{I.3-CEram}
F. Calegari and M. Emerton, \emph{On the ramification of Hecke
algebras at Eisenstein primes},
\href{https://arxiv.org/abs/math/0311368v1}{arXiv:math/0311368v1}.
\bibitem{I.3-CMM}
S. Charlton, L. Mauth and A. Medvedovsky,
\href{https://doi.org/10.1007/s40687-025-00507-9}{\emph{On the parity of coefficients of eta powers}},
Res. Math. Sci. \textbf{12} (2025), article 56.
\bibitem{I.3-DDT}
H. Darmon, F. Diamond and R. Taylor, \emph{Fermat's Last Theorem},
in Elliptic Curves, Modular Forms and Fermat's Last Theorem,
International Press, 1997, 2--140.
\bibitem{I.3-DW}
S. V. Deo and G. Wiese, \emph{Dihedral universal deformations},
\href{https://arxiv.org/pdf/1805.05438}{arXiv:1805.05438}.
\bibitem{I.3-DIT}
W. Duke, \"O. \.Imamo\u{g}lu and \'A. T\'oth,
\href{https://people.math.ethz.ch/~oezlemi/pdf/papers/2018-DIT-KroneckerLF.pdf}{\emph{Kronecker's first limit formula, revisited}},
equations (15)--(19).
\bibitem{I.3-GLrank}
J. Gillibert and A. Levin, \emph{Elliptic surfaces over
\(\mathbb P^1\) and large class groups of number fields},
\href{https://arxiv.org/abs/1811.08166v2}{arXiv:1811.08166v2}.
\bibitem{I.3-HarVen}
M. Harris and A. Venkatesh, \emph{Derived Hecke algebra for
weight one forms},
\href{https://arxiv.org/abs/1706.03417v1}{arXiv:1706.03417v1}.
\bibitem{I.3-KhTh}
C. Khare and J. A. Thorne, \emph{Potential automorphy and
the Leopoldt conjecture},
\href{https://arxiv.org/abs/1409.7007v2}{arXiv:1409.7007v2}.
\bibitem{I.3-KhW}
C. Khare and J.-P. Wintenberger, \href{https://www.math.ucla.edu/~shekhar/papers/results.pdf}{\emph{Serre's modularity
conjecture (I)}},
Invent. Math. 178 (2009), 485--504.
\bibitem{I.3-KW}
L. J. P. Kilford and G. Wiese, \emph{On the failure of the
Gorenstein property for Hecke algebras of prime weight},
\href{https://arxiv.org/abs/math/0612317}{arXiv:math/0612317}.
\bibitem{I.3-KLOSTstats}
P. Koymans, R. J. Lemke Oliver, E. Sofos and F. Thorne,
\emph{Asymptotics for \(6\)-torsion and \(D_6\)-extensions},
\href{https://arxiv.org/abs/2512.21920v1}{arXiv:2512.21920v1}.
\bibitem{I.3-LOTstats}
R. J. Lemke Oliver and F. Thorne,
\emph{The number of ramified primes in number fields of small degree},
\href{https://arxiv.org/abs/1408.1018v4}{arXiv:1408.1018v4}.
\bibitem{I.3-Lemrank}
F. Lemmermeyer, \emph{Class groups of dihedral extensions},
\href{https://arxiv.org/abs/math/0301387v1}{arXiv:math/0301387v1}.
\bibitem{I.3-DKT}
H. Dao, T. Kobayashi and R. Takahashi,
\href{https://www.math.nagoya-u.ac.jp/~takahashi/trace15.pdf}{\emph{Trace ideals of canonical modules, annihilators of Ext modules, and classes of rings close to being Gorenstein}}.
\bibitem{I.3-DSforms}
P. Deligne and J.-P. Serre,
\href{https://www.numdam.org/article/ASENS_1974_4_7_4_507_0.pdf}{\emph{Formes modulaires de poids 1}},
Ann. Sci. \'Ecole Norm. Sup. (4) 7 (1974), 507--530.
\bibitem{I.3-MilneADT}
J. S. Milne, \href{https://www.jmilne.org/math/Books/ADTnot.pdf}{\emph{Arithmetic Duality Theorems}},
2nd ed., BookSurge, 2006.
\bibitem{I.3-MilneANT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic Number Theory}},
version 3.08 (2020).
\bibitem{I.3-MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
version 4.03 (2020).
\bibitem{I.3-RubData}
M. Rubinstein, \href{https://math.uwaterloo.ca/~mrubinst/elliptic_curves/index.html\#mestre}{\emph{Elliptic curves by rank}},
\S4, Mestre rank 17 data, 8 December 2026, line 5474 including header.
\bibitem{I.3-Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/00M0}{Tag 00M0},
\href{https://stacks.math.columbia.edu/tag/07S7}{Tag 07S7}
and \href{https://stacks.math.columbia.edu/tag/0E97}{Tag 0E97}.
\bibitem{I.3-Stevenhagen}
P. Stevenhagen, \emph{R\'edei reciprocity, governing fields and negative Pell},
\href{https://arxiv.org/pdf/1806.06250}{arXiv:1806.06250}.
\bibitem{I.3-AVS}
A. V. Sutherland,
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes19.pdf}{\emph{The analytic class number formula}},
MIT 18.785, Lecture 19 (2021).
\bibitem{I.3-NTindex}
N. Taylor, \emph{The index of \(\mathbb T^{\rm an}_2\) inside
\(\mathbb T_2\)}, \href{https://arxiv.org/abs/2103.00649v1}{arXiv:2103.00649v1}.
\bibitem{I.3-VQ}
J. Voight, \href{https://jvoight.github.io/quat-book.pdf}{\emph{Quaternion algebras}},
Graduate Texts in Mathematics 288, Springer (2021), author edition
v.1.0.7u (2026).
\bibitem{I.3-AllenWatkins}
P. B. Allen, \href{https://patrick-allen.github.io/research/watkins.pdf}{\emph{Powers of 2 in the modular degree via 2-adic \(R=T\)}}, author's manuscript.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\itemsep}{0.5pt}
\bibitem{II-DDT}
H. Darmon, F. Diamond and R. Taylor, \emph{Fermat's Last Theorem},
in Elliptic Curves, Modular Forms and Fermat's Last Theorem,
International Press, 1997, 2--140.
\bibitem{II-SGAsemi}
A. Grothendieck, \emph{Mod\`eles de N\'eron et monodromie},
SGA 7 I, Expos\'e IX,
\href{https://doi.org/10.1007/BFb0068688}{Lecture Notes in Math. 288}, Springer, 1972.
\bibitem{II-GPdiv}
B. H. Gross and J. A. Parson,
\href{https://people.math.harvard.edu/~gross/preprints/divis5.pdf}{\emph{On the local divisibility of Heegner points}},
in \emph{Number Theory, Analysis and Geometry}, Springer (2012), 215--241.
\bibitem{II-LHL}
B. V. Le Hung and C. Li, \emph{Level raising mod 2 and arbitrary
2-Selmer ranks}, \href{https://arxiv.org/abs/1501.01344}{arXiv:1501.01344}.
\bibitem{II-ARSManin}
A. Agashe, K. A. Ribet and W. A. Stein,
\href{https://doi.org/10.4310/PAMQ.2006.v2.n2.a11}{\emph{The Manin constant}},
Pure Appl. Math. Q. \textbf{2} (2006), 617--636.
\bibitem{II-CesManin}
K. \v{C}esnavi\v{c}ius, \emph{The Manin constant in the semistable case},
\href{https://arxiv.org/abs/1703.02951v3}{arXiv:1703.02951v3}.
\bibitem{II-HBMcubic}
D. R. Heath-Brown and B. Z. Moroz,
\href{https://ora.ox.ac.uk/objects/uuid:f9bbed32-c170-427e-b683-8fd72a426827/files/m98f5c889f0f41496bdbd5f3cfca2b711}{\emph{On the representation of primes by cubic polynomials in two variables}},
Proc. London Math. Soc. (3) 88 (2004), 289--312.
\bibitem{II-KW}
L. J. P. Kilford and G. Wiese, \emph{On the failure of the
Gorenstein property for Hecke algebras of prime weight},
\href{https://arxiv.org/abs/math/0612317}{arXiv:math/0612317}.
\bibitem{II-Stein}
W. Stein, \href{https://wstein.org/books/modform/modform/newforms.html}{\emph{Modular Forms, a Computational Approach}},
Grad. Stud. Math. 79, Amer. Math. Soc., 2007.
\bibitem{II-WilesMod}
A. Wiles, \href{https://doi.org/10.2307/2118559}{\emph{Modular elliptic curves and Fermat's Last Theorem}},
Ann. of Math. (2) 141 (1995), 443--551.
\bibitem{II-Wmult}
G. Wiese, \emph{Multiplicities of Galois representations of weight
one}, with an appendix by N. Naumann,
\href{https://arxiv.org/abs/math/0612318}{arXiv:math/0612318}.
\bibitem{II-AUManin}
A. Abbes and E. Ullmo, \href{https://www.numdam.org/item/CM_1996__103_3_269_0.pdf}{\emph{\`A propos de la conjecture de Manin pour les courbes elliptiques modulaires}},
Compositio Math. 103 (1996), 269--286, Appendix A after M. Raynaud.
\bibitem{II-TateManin}
J. Tate, \href{https://people.math.harvard.edu/~ctm/home/text/others/tate/tate-unif/tate-unif.pdf}{\emph{A review of non-Archimedean elliptic functions}},
in Elliptic Curves, Modular Forms, \& Fermat's Last Theorem (1995), 162--184.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\parskip}{2.8pt}\setlength{\itemsep}{2pt}
\bibitem{III-DDT}
H. Darmon, F. Diamond and R. Taylor, \emph{Fermat's Last Theorem},
in Elliptic Curves, Modular Forms and Fermat's Last Theorem,
International Press, 1997, 2--140.
\bibitem{III-BScoeff}
J. Bella\"iche and K. Soundararajan,
\href{https://doi.org/10.2140/ant.2015.9.1825}{\emph{The number of nonzero coefficients of modular forms (mod \(p\))}},
Algebra Number Theory \textbf{9} (2015), 1825--1856.
\bibitem{III-DV5}
L. Demb\'el\'e and J. Voight, \emph{Explicit methods for Hilbert
modular forms}, \href{https://arxiv.org/abs/1010.5727v2}{arXiv:1010.5727v2}.
\bibitem{III-FXgraph}
K. Feng and M. Xiong,
\href{https://www.math.hkust.edu.hk/~mamsxiong/fx2.pdf}{\emph{On Selmer
groups and Tate--Shafarevich groups for elliptic curves
\(y^2=x^3-n^3\)}}, Lemma 1 and p.~15.
\bibitem{III-FGmatrix}
J. Fulman and L. Goldstein, \emph{Stein's method and the rank
distribution of random matrices over finite fields},
\href{https://arxiv.org/abs/1211.0504}{arXiv:1211.0504}.
\bibitem{III-GJSpar}
S. Garai, S. Jha and S. Shekhar, \emph{\(p\)-parity conjecture
for Panchishkin Galois representations},
\href{https://arxiv.org/abs/2611.08316}{arXiv:2611.08316} (2026).
\bibitem{III-HLmoment}
M. H. Hamdar and S.-K. Leung, \emph{Extreme values of central
\(L\)-derivatives and heights of Heegner points},
\href{https://arxiv.org/abs/2609.26786v1}{arXiv:2609.26786v1} (2026).
\bibitem{III-HuaFive}
S. Hua, \emph{Extreme central \(L\)-values of almost prime
quadratic twists of elliptic curves II},
\href{https://arxiv.org/abs/2611.17848v1}{arXiv:2611.17848v1} (2026).
\bibitem{III-HHtwist}
S. Hua and B. Huang, \emph{Extreme central \(L\)-values of almost
prime quadratic twists of elliptic curves}, Sci. China Math.
66 (2023), 2755--2766,
\href{https://arxiv.org/abs/2212.13360v2}{arXiv:2212.13360v2}.
\bibitem{III-KatoSha}
K. Kato, \href{https://www.numdam.org/item/AST_2004__295__117_0/}{\emph{\(p\)-adic Hodge theory and values of zeta functions of modular forms}},
Ast\'erisque 295 (2004), 117--290.
\bibitem{III-KMRsha}
Z. Klagsbrun, B. Mazur and K. Rubin, \emph{Disparity in Selmer
ranks of quadratic twists of elliptic curves}, Ann. of Math.
178 (2013), 287--320,
\href{https://arxiv.org/abs/1111.2321}{arXiv:1111.2321}.
\bibitem{III-KMRmarkov}
Z. Klagsbrun, B. Mazur and K. Rubin,
\emph{A Markov model for Selmer ranks in families of twists},
\href{https://arxiv.org/abs/1303.6507}{arXiv:1303.6507}.
\bibitem{III-Lapid}
E. Lapid and S. Rallis, \emph{On the nonnegativity of
\(L(\frac12,\pi)\) for \(\mathrm{SO}_{2n+1}\)}, Ann. of Math.
157 (2003), 891--917,
\href{https://arxiv.org/abs/math/0402371}{arXiv:math/0402371}.
\bibitem{III-LHL}
B. V. Le Hung and C. Li, \emph{Level raising mod 2 and arbitrary
2-Selmer ranks}, \href{https://arxiv.org/abs/1501.01344}{arXiv:1501.01344}.
\bibitem{III-LiParity}
C. Li, \emph{Level raising mod \(2\) and obstruction to rank lowering},
\href{https://www.math.columbia.edu/~chaoli/raising.pdf}{author's version},
Theorem 3.3 and Remark 3.4.
\bibitem{III-MartinC}
K. Martin, \emph{Congruences for modular forms mod 2 and quaternionic
\(S\)-ideal classes}, \href{https://arxiv.org/abs/1701.07864}{arXiv:1701.07864}.
\bibitem{III-MRtwists}
B. Mazur and K. Rubin, \emph{Ranks of twists of elliptic curves
and Hilbert's tenth problem},
\href{https://arxiv.org/abs/0904.3709}{arXiv:0904.3709}.
\bibitem{III-MWranks}
S. J. Miller and S. Wong, \href{https://doi.org/10.4153/CJM-2011-037-7}{\emph{Moments of the rank of elliptic curves}},
Canad. J. Math. \textbf{64} (2012), 151--182.
\bibitem{III-MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
version 4.03 (2020).
\bibitem{III-MSct}
A. Morgan and A. Smith, \emph{The Cassels--Tate pairing for
finite Galois modules},
\href{https://arxiv.org/abs/2103.08530v3}{arXiv:2103.08530v3} (2023).
\bibitem{III-NekParity}
J. Nekov\'a\v r, \emph{Selmer complexes},
\href{https://www.numdam.org/item/AST_2006__310__R1_0/}{Ast\'erisque 310} (2006).
\bibitem{III-OAImean}
OpenAI, \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-mean-analytic-rank-of-quadratic-twists-of-elliptic-curves-October-6-2026/paper.pdf}{\emph{The mean analytic rank of quadratic twists of elliptic curves}},
preprint, 6 October 2026.
\bibitem{III-OAIsha}
OpenAI, \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026/paper.pdf}{\emph{Finiteness of Tate--Shafarevich groups of abelian varieties over number fields}},
preprint, 19 December 2026.
\bibitem{III-GoldfeldSha}
OpenAI, \href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/Goldfelds-analytic-density-conjecture-and-the-2-converse-for-elliptic-curves-October-7-2026}{\emph{Goldfeld's analytic density conjecture and the \(2\)-converse for elliptic curves}}, preprint, 7 October 2026.
\bibitem{III-ShuCM}
J. Shu, \emph{Selmer ranks in twists of CM abelian varieties},
\href{https://arxiv.org/abs/2504.21274v2}{arXiv:2504.21274v2}.
\bibitem{III-OSnonvan}
K. Ono and C. Skinner, \href{https://uva.theopenscholar.com/files/ken-ono/files/037_8.pdf}{\emph{Non-vanishing of quadratic twists of modular \(L\)-functions}},
Invent. Math. \textbf{134} (1998), 651--660.
\bibitem{III-PacTw}
A. Pacetti, \emph{On the change of root numbers under twisting and applications},
\href{https://arxiv.org/abs/1010.3781}{arXiv:1010.3781}.
\bibitem{III-PoonenStoll}
B. Poonen and M. Stoll,
\href{https://arxiv.org/abs/math/9911267}{\emph{The Cassels--Tate pairing on polarized abelian varieties}},
Ann. of Math. (2) 150 (1999), 1109--1149.
\bibitem{III-SmithSha}
A. Smith, \emph{The distribution of \(\ell^\infty\)-Selmer
groups in degree \(\ell\) twist families I},
\href{https://arxiv.org/abs/2207.05674}{arXiv:2207.05674}.
\bibitem{III-SmithII}
A. Smith, \emph{The distribution of \(\ell^\infty\)-Selmer groups in degree \(\ell\) twist families II},
\href{https://arxiv.org/abs/2207.05143v2}{arXiv:2207.05143v2}.
\bibitem{III-SweetOrd}
N. Sweeting, \href{https://bpb-us-e1.wpmucdn.com/sites.mit.edu/dist/7/2334/files/2026/06/kolyvagin-conj.pdf
}{\emph{Kolyvagin's conjecture, bipartite Euler systems, and higher congruences of modular forms}},
author's version, \S8.1.
\bibitem{III-VQ}
J. Voight, \href{https://jvoight.github.io/quat-book.pdf}{\emph{Quaternion algebras}},
Graduate Texts in Mathematics 288, Springer (2021), author edition
v.1.0.7u (2026).
\bibitem{III-FIMRspin}
J. Friedlander, H. Iwaniec, B. Mazur and K. Rubin,
\href{https://arxiv.org/abs/1110.6331}{\emph{The spin of prime ideals}},
Invent. Math. 193 (2013), 697--749.
\bibitem{III-TZuniform}
J. Thorner and A. Zaman,
\href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf}{\emph{A unified and improved Chebotarev density theorem}},
Algebra Number Theory 13 (2019), 1039--1068.
\bibitem{III-ASvis}
A. Agashe and W. Stein, \href{https://doi.org/10.1006/jnth.2002.2810}{\emph{Visibility of Shafarevich--Tate groups of abelian varieties}},
J. Number Theory 97 (2002), 171--185.
\bibitem{III-RibetLevels}
K. A. Ribet, \href{https://math.berkeley.edu/~ribet/Articles/dpp.pdf}{\emph{Raising the levels of modular representations}}.
\bibitem{III-CNS}
K. \v{C}esnavi\v{c}ius, M. Neururer and A. Saha,
\href{https://webspace.maths.qmul.ac.uk/abhishek.saha/research/manin-paper.pdf}{\emph{The Manin constant and the modular degree}}.
\bibitem{III-Faltings}
G. Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten
\"uber Zahlk\"orpern}, Invent. Math. 73 (1983), 349--366.
\bibitem{III-CesManin}
K. \v{C}esnavi\v{c}ius, \emph{The Manin constant in the semistable case},
\href{https://arxiv.org/abs/1703.02951v3}{arXiv:1703.02951v3}.
\bibitem{III-WieseOne}
G. Wiese, \emph{On Galois representations of weight one},
\href{https://arxiv.org/abs/1102.2302}{arXiv:1102.2302}.
\bibitem{III-HT}
G. Harcos and J. Thorner, \emph{A new zero-free region for Rankin--Selberg \(L\)-functions},
\href{https://arxiv.org/abs/2303.16889v6}{arXiv:2303.16889v6}.
\bibitem{III-CST}
L. Cai, J. Shu and Y. Tian, \emph{Explicit Gross--Zagier and Waldspurger formulae},
\href{https://arxiv.org/abs/1408.1733}{arXiv:1408.1733}.
\bibitem{III-RSmoments}
M. Radziwi\l\l{} and K. Soundararajan, \emph{Moments and distribution of central \(L\)-values of quadratic twists of elliptic curves},
\href{https://arxiv.org/abs/1403.7067}{arXiv:1403.7067}.
\bibitem{III-RSlower}
M. Radziwi\l\l{} and K. Soundararajan, \emph{Conditional lower bounds on the distribution of central values in families of \(L\)-functions},
\href{https://arxiv.org/abs/2308.00169}{arXiv:2308.00169}.
\bibitem{III-Hough}
B. Hough, \emph{The distribution of the logarithm in an orthogonal and a symplectic family of \(L\)-functions},
\href{https://arxiv.org/abs/1109.1783}{arXiv:1109.1783}.
\bibitem{III-Wong}
P.-J. Wong, \emph{On distributions of \(L'\)-values and orders of Sha groups in families of quadratic twists},
\href{https://arxiv.org/abs/2403.18382}{arXiv:2403.18382}.
\bibitem{III-MSfield}
A. Morgan and A. Smith, \emph{Field change for the Cassels--Tate pairing and applications to class groups},
\href{https://arxiv.org/abs/2206.13403}{arXiv:2206.13403}.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\itemsep}{2pt}
\bibitem{IV-BScoeff}
J. Bella\"iche and K. Soundararajan,
\href{https://doi.org/10.2140/ant.2015.9.1825}{\emph{The number of nonzero coefficients of modular forms (mod \(p\))}},
Algebra Number Theory \textbf{9} (2015), 1825--1856.
\bibitem{IV-FisherQuartic}
T. Fisher, \emph{On binary quartics and the Cassels--Tate pairing},
\href{https://arxiv.org/abs/2208.14977}{arXiv:2208.14977}.
\bibitem{IV-KMRsha}
Z. Klagsbrun, B. Mazur and K. Rubin, \emph{Disparity in Selmer
ranks of quadratic twists of elliptic curves}, Ann. of Math.
178 (2013), 287--320,
\href{https://arxiv.org/abs/1111.2321}{arXiv:1111.2321}.
\bibitem{IV-MRtwists}
B. Mazur and K. Rubin, \emph{Ranks of twists of elliptic curves
and Hilbert's tenth problem},
\href{https://arxiv.org/abs/0904.3709}{arXiv:0904.3709}.
\bibitem{IV-MorganTwist}
A. Morgan, \href{https://doi.org/10.1112/plms.70066}{\emph{Hasse principle for Kummer varieties in the case of generic \(2\)-torsion}},
Proc. Lond. Math. Soc. (3) 131 (2025), e70066.
\bibitem{IV-KataiCrit}
V. Bergelson, J. Ku\l aga-Przymus, M. Lema\'nczyk and F. K. Richter,
\emph{A generalization of K\'atai's orthogonality criterion with applications},
\href{https://arxiv.org/abs/1705.07322}{arXiv:1705.07322}.
\bibitem{IV-MSct}
A. Morgan and A. Smith, \emph{The Cassels--Tate pairing for
finite Galois modules},
\href{https://arxiv.org/abs/2103.08530v3}{arXiv:2103.08530v3} (2023).
\bibitem{IV-MSfield}
A. Morgan and A. Smith, \emph{Field change for the Cassels--Tate pairing and applications to class groups},
\href{https://arxiv.org/abs/2206.13403}{arXiv:2206.13403}.
\bibitem{IV-PariRanks}
The PARI Group, \emph{PARI/GP}, version 2.15.4,
\href{https://pari.math.u-bordeaux.fr/dochtml/html/Elliptic_curves.html#ellrank}{\texttt{ellrank}, technical explanation}.
\bibitem{IV-SmithSha}
A. Smith, \emph{The distribution of \(\ell^\infty\)-Selmer
groups in degree \(\ell\) twist families I},
\href{https://arxiv.org/abs/2207.05674}{arXiv:2207.05674}.
\bibitem{IV-SmithII}
A. Smith, \emph{The distribution of \(\ell^\infty\)-Selmer groups in degree \(\ell\) twist families II},
\href{https://arxiv.org/abs/2207.05143v2}{arXiv:2207.05143v2}.
\bibitem{IV-TongTwist}
M. Tong, \emph{Universal relations among Cassels--Tate pairings of simultaneous quadratic twists},
\href{https://hexagonmath.org/pdf/2612.04853v1}{Hexagon 2612.04853v1} (2026).
\bibitem{IV-TZuniform}
J. Thorner and A. Zaman,
\href{https://msp.org/ant/2019/13-5/ant-v13-n5-p02-p.pdf}{\emph{A unified and improved Chebotarev density theorem}},
Algebra Number Theory 13 (2019), 1039--1068.
\end{thebibliography}

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\small
\raggedright
\setlength{\itemsep}{2pt}
\bibitem{V-KMRsha}
Z. Klagsbrun, B. Mazur and K. Rubin, \emph{Disparity in Selmer
ranks of quadratic twists of elliptic curves}, Ann. of Math.
178 (2013), 287--320,
\href{https://arxiv.org/abs/1111.2321}{arXiv:1111.2321}.
\bibitem{V-MRtwists}
B. Mazur and K. Rubin, \emph{Ranks of twists of elliptic curves
and Hilbert's tenth problem},
\href{https://arxiv.org/abs/0904.3709}{arXiv:0904.3709}.
\bibitem{V-MilneCFT}
J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
version 4.03 (2020).
\bibitem{V-MorganTwist}
A. Morgan, \href{https://doi.org/10.1112/plms.70066}{\emph{Hasse principle for Kummer varieties in the case of generic \(2\)-torsion}},
Proc. Lond. Math. Soc. (3) 131 (2025), e70066.
\bibitem{V-MSct}
A. Morgan and A. Smith, \emph{The Cassels--Tate pairing for
finite Galois modules},
\href{https://arxiv.org/abs/2103.08530v3}{arXiv:2103.08530v3} (2023).
\bibitem{V-OAIsha}
OpenAI, \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026/paper.pdf}{\emph{Finiteness of Tate--Shafarevich groups of abelian varieties over number fields}},
preprint, 19 December 2026.
\bibitem{V-FisherQuartic}
T. Fisher, \emph{On binary quartics and the Cassels--Tate pairing},
\href{https://arxiv.org/abs/2208.14977}{arXiv:2208.14977}.
\bibitem{V-Creutz}
B. Creutz, \emph{There are no transcendental Brauer--Manin obstructions on abelian varieties},
\href{https://arxiv.org/abs/1711.01541}{arXiv:1711.01541}.
\bibitem{V-MP}
A. Morgan and R. Paterson, \emph{On \(2\)-Selmer groups of twists after quadratic extension},
\href{https://arxiv.org/abs/2011.04374}{arXiv:2011.04374}.
\bibitem{V-BRS}
M. Biswas, D. C. Ramachandran and B. Samanta, \emph{Pullback method with applications to Severi--Brauer fibrations},
\href{https://arxiv.org/abs/2410.15125}{arXiv:2410.15125}.
\bibitem{V-MSfield}
A. Morgan and A. Smith, \emph{Field change for the Cassels--Tate pairing and applications to class groups},
\href{https://arxiv.org/abs/2206.13403}{arXiv:2206.13403}.
\bibitem{V-HouAx}
X.-D. Hou, \href{https://doi.org/10.4064/aa8405-7-2016}{\emph{Polynomials meeting Ax's bound}},
Acta Arith. 176 (2016).
\end{thebibliography}
\end{document}